\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=20.5mm,right=20.5mm,top=17.5mm,bottom=17.5mm]{geometry}
\usepackage{pict2e}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,array,graphicx,microtype}
\makeatletter
\newcommand{\WPage}[4]{\par\def\WBook{#1}\def\WPdf{#2}\def\WItem{#3}\def\WFolio{#4}\ignorespaces}
\newcommand{\WHead}[3]{%
 \if\relax\detokenize{#2#3}\relax\else
  \par\begingroup\small\noindent\hbox to\linewidth{%
   \if L#1\rlap{#2}\fi\hfil
   \if C#1#2\fi#3\hfil\if R#1\llap{#2}\fi}%
  \par\endgroup\nobreak\smallskip
 \fi\ignorespaces}

\newcommand{\Wadd}[1]{{\small [#1]}}

\newcommand{\WRprod}{\mathop{\mathchoice
 {\scalebox{1.52}{$\displaystyle\varPi$}}{\varPi}{\scriptstyle\varPi}{\scriptscriptstyle\varPi}}}
\newcommand{\Wconj}{\mathrel{\mathpalette\W@conj\relax}}
\newcommand{\W@conj}[2]{\ooalign{\hfil$\m@th#1=$\hfil\cr
 \hfil\scalebox{1}[.86]{$\m@th#1\vert$}\hfil\cr}}
\newcommand{\W@curve}[2]{\begingroup
 \setbox0\hbox{$\m@th#1 A$}\unitlength=.1\ht0
 \def\W@draw{\begin{picture}(5.7,10)(0,0)
 \linethickness{.90\unitlength}
 \qbezier(1.2,9.7)(4.8,9.6)(4.5,7.3)
 \qbezier(4.5,7.3)(4.2,5.4)(.7,5)
 \qbezier(.7,5)(4.6,5.7)(4.6,2.9)
 \qbezier(4.6,2.9)(4.6,.6)(1.1,.3)
 \end{picture}}%
 \if r#2\reflectbox{\W@draw}\else\W@draw\fi\endgroup}
\newcommand{\Wpart}{\mathrel{\mathpalette\W@curve{f}}}
\newcommand{\Wwhole}{\mathrel{\mathpalette\W@curve{r}}}
\newcommand{\WSig}[2]{\par\nobreak\smallskip\noindent
  {\scriptsize #1\hfill #2\hspace*{.14\linewidth}}\par}
\newcommand{\WRule}[1][.22\linewidth]{\par\nobreak\smallskip
  \noindent\makebox[\linewidth]{\rule{#1}{.4pt}}\par\nobreak\smallskip}

\newcommand{\WMark}[1]{\ifmmode\text{\normalfont #1}\else\mbox{\normalfont #1}\fi}
\newcommand{\WNote}[2]{\par\begingroup\footnotesize\noindent
  \if\relax\detokenize{#1}\relax\else\WMark{#1}\,\fi#2\par\endgroup}

\newcommand{\WRight}[1]{\quad\text{#1}}
\newcommand{\Wmod}[1]{\;(\mathrm{mod.}\,#1)}

\newcommand{\Wsum}{\mathop{\varSigma}}
\newcommand{\Wprod}{\mathop{\varPi}}
\providecommand{\pdot}{\mathbin{.}}
\newcommand{\W@repeat}[2]{\begingroup\count@=#1\relax
  \ifnum\count@>0 #2\advance\count@ by -1\relax
  \loop\ifnum\count@>0\kern.16em#2\advance\count@ by -1\relax\repeat\fi
  \endgroup}
\newcommand{\Wdots}[1]{\ifmmode\mathinner{\W@repeat{#1}{{.}}}\else\W@repeat{#1}{.}\fi}
\newcommand{\Wcdots}[1]{\ifmmode\mathinner{\W@repeat{#1}{{\cdot}}}\else
  \ensuremath{\Wcdots{#1}}\fi}
\newcommand{\Wrowdots}[2]{\leavevmode\hbox to #2{\count@=#1\relax
  \hfil\loop\ifnum\count@>0 .\hfil\advance\count@ by -1\relax\repeat}}
\newcommand{\SourceUncertain}[2]{\typeout{W-REVIEW: \detokenize{#2}}%
  \ifmmode{#1}^{\dagger}\else#1\textsuperscript{\ensuremath{\dagger}}\fi}

\makeatother

\usepackage[LGR,T1]{fontenc}
\usepackage{textalpha}
\usepackage[ngerman,french,italian,latin,english,shorthands=off]{babel}
\usepackage{xcolor,booktabs}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\definecolor{Reading}{HTML}{A04119}
\usepackage[unicode,bookmarksopen=true,bookmarksopenlevel=0,hidelinks,plainpages=false,pdfpagelabels,hypertexnames=false,hyperfootnotes=false,pdfpagemode=UseOutlines]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Bernhard Riemann, Collected Mathematical Works and Scientific Remains. AI-transcribed original texts and English AI translation},
 pdfsubject={The 1892 collection, the 1902 supplements and selections from the 1898 French edition. Reading copy. Generated under the coordination of Floris Alderliefste.},
 pdfauthor={Bernhard Riemann, with the contributions of Richard Dedekind, Heinrich Weber, Max Noether, Wilhelm Wirtinger, Charles Hermite, Felix Klein, Léonce Laugel and the other contributors credited in the text},
 pdfcreator={pdfLaTeX},pdfdisplaydoctitle=true,pdfstartview=FitH}
\renewcommand*{\HyperDestNameFilter}[1]{\ifnum\pdfmatch{^(AMS[.]|page[.]|Doc-Start)}{#1}>0 rie-auto-\fi#1}
\pdftrailerid{}
\input{glyphtounicode}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Book}[3]{\hypertarget{#1}{}\bookmark[dest=#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .45pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[100]{#1}}}
\newcommand{\Banner}[2]{\noindent\Series{#1}\par\vspace{7pt}\noindent{\huge\color{Ink}#2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\SectionLine}[1]{\par\addvspace{10pt}\noindent{\sffamily\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\renewcommand{\SourceUncertain}[2]{{\color{Reading}\if\relax\detokenize{#1}\relax\textnormal{[?]}\else#1\fi}}
\colorlet{FlowBlue}{Sea}\colorlet{FlowInk}{Ink}\colorlet{FlowRule}{Hairline}
\input{flow.tex}
\newcommand{\PageRow}[3]{\noindent\makebox[.113\linewidth][l]{\color{Ochre}\sffamily\small #1}%
 \parbox[t]{.665\linewidth}{\raggedright\Go{rie-en-#2}{#3}}\hfill
 \makebox[.092\linewidth][r]{\Go{rie-orig-#2}{\PageFor{rie-orig-#2}}}\makebox[.097\linewidth][r]{\Go{rie-en-#2}{\PageFor{rie-en-#2}}}\par\vspace{6pt}}
\newcommand{\TopRow}{\par\noindent{\footnotesize\color{Ink}\sffamily\bfseries ITEM\hfill ORIGINAL\hspace{13pt} ENGLISH}\par\smallskip\Rule\medskip}
\newcommand{\IndexBottom}{\par\vfill\Rule\medskip\noindent{\small\sffamily\Go{rie-title}{Title}\quad\Go{rie-contents}{Works I--XVII}\quad\Go{rie-rest}{Works XVIII--XXXI}\quad\Go{rie-more}{Supplements and French texts}\hfill\thepage\par}}
\begin{document}

\Book{rie-title}{0}{Bernhard Riemann}
\noindent\Series{BILINGUAL READING COPY}\hfill{\small\sffamily\color{Sea}1892\quad 1898\quad 1902}
\vspace*{16mm}
\par\noindent{\LARGE\color{Ink}Bernhard Riemann}\par
\vspace{6mm}
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Collected Mathematical Works\\and Scientific Remains\par}
\vspace{8mm}\Rule\vspace{6mm}
\noindent{\large Edited by Heinrich Weber with the collaboration of Richard Dedekind\par}
\smallskip
\noindent{\large Supplements edited by Max Noether and Wilhelm Wirtinger\par}
\par\medskip
\noindent With Charles Hermite's preface and Félix Klein's address from L.~Laugel's French edition, and an extract from his translation of paper VI.
\par\vspace{13mm}
\begingroup
\newcommand{\ReadingChoice}[4]{%
  \par\vskip 12pt\noindent
  \Go{#1}{\hbox to\linewidth{%
    \vbox{\hbox{\fontsize{21}{25}\selectfont #2}%
          \kern 5pt\hbox{\large\color{Ink}#3}}%
    \hfil\raisebox{10pt}{\large\sffamily PDF p.~#4\enspace{\Large\(\longrightarrow\)}}}}%
  \par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{rie-orig-R-0007}{AI-transcribed original texts}
  {German, Italian, Latin and French}{\PageFor{rie-orig-R-0007}}
\ReadingChoice{rie-en-R-0007}{English translations}
  {AI translations of the collected works, supplements and French selections}
  {\PageFor{rie-en-R-0007}}
\vskip 12pt
\noindent Select a printed page number in the margin to switch languages at that passage.\par
\vspace{10mm}
\noindent\begin{minipage}[t]{.56\linewidth}
\Series{CONTENTS}\par\vspace{7pt}
\large\raggedright
\Go{rie-contents}{Papers I--XVII}\par\smallskip
\Go{rie-rest}{Papers XVIII--XXXI and appendices}\par\smallskip
\Go{rie-more}{Supplements and French texts}
\end{minipage}\hfill
\begin{minipage}[t]{.40\linewidth}
\Series{EDITORIAL APPENDIX}\par\vspace{7pt}
\large\raggedright
\Go{rie-notation}{Notation}\par\smallskip
\Go{rie-terms}{Glossary}\par\smallskip
\Go{app-R-bib}{English references}\par\smallskip
\Go{rie-misprints}{Misprints of the print}\par\smallskip
\Go{rie-clifford}{An earlier translation beside ours}\par\smallskip
\Go{rie-sources}{Sources and readings}
\end{minipage}\par
\endgroup
\vfill
\Rule\medskip
\begingroup\small\noindent
This reading copy preserves the printed numbering and the editors' notes. A small circle\,\Ring\ marks a misprint. The original keeps it, the English gives the reading that is meant, and the \Go{rie-misprints}{list at the end} gives the reason.\par\medskip
\noindent Generated under the coordination of Floris Alderliefste.\par
\endgroup\clearpage

\Book{rie-contents}{0}{Papers I to XVII}\Banner{COLLECTED WORKS}{Papers I to XVII}
\noindent The columns give PDF pages. The original folios remain in the texts. Each subject heading opens the English text. Notes follow the papers in the order of the printed volume.\par\medskip
\TopRow
\PageRow{}{R-0006}{Frontispiece and signature}
\PageRow{}{R-0007}{Title of the second edition}
\PageRow{}{R-0009}{Preface to the first edition}
\PageRow{}{R-0012}{Preface to the second edition}
\PageRow{}{R-0014}{Contents of the German volume}
\PageRow{I}{R-0019}{Functions of a complex variable}
\PageRow{II}{R-0065}{The distribution of electrostatic charge}
\PageRow{III}{R-0071}{Nobili's colored rings}
\PageRow{IV}{R-0083}{The Gaussian hypergeometric series}
\PageRow{V}{R-0100}{Riemann's notice of paper IV}
\PageRow{VI}{R-0104}{Theory of Abelian functions}
\PageRow{VII}{R-0161}{On the number of primes less than a given magnitude}
\PageRow{VIII}{R-0172}{The propagation of plane air waves of finite amplitude}
\PageRow{IX}{R-0192}{Riemann's notice of paper VIII}
\PageRow{X}{R-0198}{The motion of a homogeneous fluid ellipsoid}
\PageRow{XI}{R-0228}{The vanishing of the theta functions}
\PageRow{XII}{R-0243}{Representation by a trigonometric series}
\PageRow{XIII}{R-0288}{The hypotheses at the foundations of geometry}
\PageRow{XIV}{R-0304}{A contribution to electrodynamics}
\PageRow{XV}{R-0310}{Periods of a single-valued function}
\PageRow{XVI}{R-0314}{Letter to Enrico Betti}
\PageRow{XVII}{R-0317}{The surface of least area with a given boundary}
\IndexBottom\clearpage\normalfont\normalsize
\Book{rie-rest}{0}{Papers XVIII to XXXI and appendices}\Banner{COLLECTED WORKS}{Papers XVIII to XXXI and appendices}
\TopRow
\PageRow{XVIII}{R-0354}{The mechanics of the ear}
\PageRow{XIX}{R-0369}{Integration and differentiation}
\PageRow{XX}{R-0383}{Residual charge in electrical condensers}
\PageRow{XXI}{R-0395}{Linear differential equations with algebraic coefficients}
\PageRow{XXII}{R-0407}{On families of isothermal curves}
\PageRow{XXIII}{R-0440}{A continued fraction for a quotient of hypergeometric series}
\PageRow{XXIV}{R-0447}{The potential of a ring}
\PageRow{XXV}{R-0453}{The propagation of heat in an ellipsoid}
\PageRow{XXVI}{R-0456}{Electricity on cylinders and conformal mapping}
\PageRow{XXVII}{R-0461}{Surfaces of least area}
\PageRow{XXVIII}{R-0471}{Limiting cases of elliptic modular functions}
\PageRow{Note}{R-0482}{Richard Dedekind on the preceding fragments}
\PageRow{XXIX}{R-0495}{A fragment on analysis situs}
\PageRow{XXX}{R-0499}{Convergence of the multiple theta series}
\PageRow{XXXI}{R-0503}{On the theory of Abelian functions}
\PageRow{}{R-0521}{Philosophical fragments}
\PageRow{A. I}{R-0525}{Psychology and metaphysics}
\PageRow{A. II}{R-0537}{Theory of knowledge}
\PageRow{A. III}{R-0542}{Natural philosophy}
\PageRow{}{R-0555}{The life of Bernhard Riemann, by Richard Dedekind}
\bigskip\SectionLine{Notes in the German volume}\noindent \Go{rie-en-R-0062}{I}\quad \Go{rie-en-R-0079}{III}\quad \Go{rie-en-R-0102}{IV}\quad \Go{rie-en-R-0159}{VI}\quad \Go{rie-en-R-0170}{VII}\quad \Go{rie-en-R-0195}{VIII}\quad \Go{rie-en-R-0282}{XII}\quad \Go{rie-en-R-0350}{XVII}\quad \Go{rie-en-R-0421}{XXII}\par
\IndexBottom\clearpage\normalfont\normalsize
\Book{rie-more}{0}{Supplements and French texts}\Banner{ADDITIONAL TEXTS}{Supplements and French texts}
\SectionLine{Leipzig, 1902\quad Nachträge}
\TopRow
\PageRow{}{N-0575}{Title and imprint}
\PageRow{}{N-0577}{Preface by Max Noether and Wilhelm Wirtinger}
\PageRow{}{N-0581}{Contents of the supplements}
\PageRow{I}{N-0583}{Lectures on integrals of algebraic differentials}
\PageRow{II}{N-0649}{Integrals at a branch point}
\PageRow{III}{N-0651}{Lectures on the hypergeometric series}
\PageRow{IV}{N-0677}{Mathematical notes A to G}
\PageRow{V}{N-0691}{Reports on the papers and lectures}
\bigskip\SectionLine{Paris, 1898\quad Selections from the Œuvres mathématiques}
\TopRow
\PageRow{}{F-0006}{Half-title, imprint and title}
\PageRow{}{F-0010}{Dedication}
\PageRow{}{F-0012}{Preface by Charles Hermite}
\PageRow{}{F-0018}{Félix Klein on Riemann and modern mathematics}
\PageRow{VI}{F-0166}{Theory of Abelian functions, extract on pp. 125--128}
\bigskip
\SectionLine{Reading across the editions}
\noindent The supplements have their own item numbers and pagination. The French opening texts include the dedication, Hermite's preface on pp.~VII--XI and Klein's address on pp.~XIII--XXXV. For comparison with paper VI, the selection also gives pp.~125--128 of L.~Laugel's translation. The extract begins and ends within the argument.\par
\SectionLine{Editorial appendix}
\noindent\Go{rie-notation}{Notation}\quad\Go{rie-terms}{Glossary}\quad\Go{app-R-bib}{English references}\quad\Go{rie-misprints}{Misprints}\quad\Go{rie-sources}{Sources and readings}\par
\IndexBottom\clearpage\normalfont\normalsize
\ReadBegin{20.5}%
\def\ThisPrefix{rie-orig-}%
\def\Twin{rie-en-}%
\def\BookName{RIEMANN}%
\def\LangName{Original}%
\def\TwinName{English}%
\def\FrontKey{rie-title}%
\def\Side{orig}\def\Other{en}\def\SideName{Original}\def\OtherName{English}
\bookmark[dest=rie-orig-R-0006,level=0]{Original | Works}
\bookmark[dest=rie-orig-R-0006,level=1]{Frontispiece and signature}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0006}{Portrait}{-}\WHead{N}{}{}}%
\Folio{R-0006}{Works\enspace / \enspace Frontispiece}{rie-contents}{\PrintNumber{R-0006}{Fig.}}%
\begin{center}
\vspace*{2cm}
\includegraphics[height=17cm]{portrait.png}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-R-0007,level=1]{Title of the second edition}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0007}{Title}{-}\WHead{N}{}{}}%
\Folio{R-0007}{Works\enspace / \enspace Title}{rie-contents}{\PrintNumber{R-0007}{Tit.}}%
\begin{center}\vspace*{15mm}\setlength{\parskip}{13pt}
{\LARGE BERNHARD RIEMANN'S}

{\Large GESAMMELTE}

{\Huge MATHEMATISCHE WERKE}

{\small UND}

{\Large WISSENSCHAFTLICHER NACHLASS.}

\WRule[.13\linewidth]

{\small\textbf{HERAUSGEGEBEN}}

{\large UNTER MITWIRKUNG VON RICHARD DEDEKIND}

{\small\textbf{VON}}

{\Large\textbf{\textls{HEINRICH WEBER.}}}

\WRule[.13\linewidth]

{\large ZWEITE AUFLAGE}

{\scriptsize\textbf{BEARBEITET VON}}

{\large\textbf{\textls{HEINRICH WEBER.}}}

\WRule[.13\linewidth]

{\small\textbf{MIT EINEM BILDNISS RIEMANN'S.}}

{\LARGE\textbf{\ooalign{\hfil\raisebox{.75em}{\scalebox{1.9}[.6]{T}}\hfil\cr B\kern-.08em G\cr}}}

{\Large\textls{LEIPZIG,}}

\textbf{\textls{DRUCK UND VERLAG VON B. G. TEUBNER.}}

{\large 1892.}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-R-0009,level=1]{Preface to the first edition}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0009}{Pref1}{III}\WHead{N}{}{}}%
\Folio{R-0009}{Works\enspace / \enspace First preface}{rie-contents}{\PrintNumber{R-0009}{III}}%
\begin{center}
{\Large\textbf{Vorrede zur ersten Auflage.}}\par\WRule[.08\linewidth]
\end{center}

Das Werk, welches hiermit in die Oeffentlichkeit tritt, ist die endliche Ausführung eines seit lange geplanten Unternehmens. Bei der Bedeutung, welche die grossen Schöpfungen \textls{Riemann's} für die Entwicklung der neueren Mathematik haben, gehören die meisten der \textls{Riemann}'schen Abhandlungen zu den unentbehrlichsten Hülfsmitteln des Mathematikers, und eine Sammlung seiner Werke dürfte daher einem allgemein gehegten Wunsche um so mehr entgegen kommen, als die meisten derselben im Buchhandel nicht oder nur schwer zu erhalten sind. Es kommt dazu die dringende Pflicht gegen die Wissenschaft, die im handschriftlichen Nachlass noch verborgenen Untersuchungen und Gedanken der Oeffentlichkeit nicht länger vorzuenthalten.

Schon im Frühjahr 1872 war daher unter mehreren Freunden \textls{Riemann's} der Plan zu einer solchen Sammlung entstanden und \textls{Clebsch} hatte mit seiner ganzen Thatkraft die Leitung des Unternehmens in die Hand genommen und sich mit \textls{Dedekind} vereinigt, in dessen Besitz nach \textls{Riemann's} Wunsch der handschriftliche Nachlass nach des Verfassers Tod gekommen war, und der bereits mehrere Abhandlungen aus demselben herausgegeben hatte.

Durch den beklagenswerthen und unerwarteten Tod von \textls{Clebsch} gerieth leider das Vorhaben ins Stocken und blieb längere Zeit gänzlich liegen. Als mir im November 1874 \textls{Dedekind} im Namen der Frau Professorin \textls{Riemann} den Vorschlag machte, die Leitung der Herausgabe zu übernehmen, bin ich nicht ohne schwere Bedenken darauf eingegangen. Denn obwohl ich von dem Umfang der damit verbundenen Arbeit damals noch keine richtige Vorstellung hatte, war ich mir der zu übernehmenden Verantwortung wohl bewusst. Nur die Erwägung, dass im Falle meiner Weigerung die Ausführung abermals auf lange Zeit hinausgeschoben zu werden, wenn nicht gänzlich zu scheitern drohte, half mir meine Bedenken überwinden, und so entschloss ich mich, was an mir läge, zu thun, um das Unternehmen zu einem befriedigenden Abschluss zu bringen, da \textls{Dedekind} mir die Versicherung gab, mich bei der Arbeit nach Kräften zu unterstützen, ein Versprechen, welches er treulich gehalten hat.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0010}{Pref1}{IV}\WHead{L}{IV}{Vorrede.}}%
\Folio{R-0010}{Works\enspace / \enspace First preface}{rie-contents}{\PrintNumber{R-0010}{IV}}%
Die von \textls{Riemann} selbst oder nach seinem Tode bereits veröffentlichten Arbeiten wurden revidirt, hin und wieder durch einen im Nachlass aufgefundenen Zusatz bereichert, und in kleinen Ungenauigkeiten verbessert, sonst aber in unveränderter Form aufgenommen. Nur die Abhandlung über die Flächen vom kleinsten Inhalt hat in Folge einer von K. \textls{Hattendorff} auf meinen Wunsch ausgeführten Ueberarbeitung einige wesentlichere Aenderungen erfahren.

Von den im Nachlass enthaltenen Entwürfen fanden sich einige in fast druckfertiger Form vor, andere aber in einem so fragmentarischen Zustande, dass die Verknüpfung und Darstellung erhebliche Schwierigkeiten machte. Von der grossen Menge nur Formeln ohne Text enthaltender Papiere war wenig für den Druck zu verwerthen. Besonders hervorzuheben ist unter den ersteren die Arbeit über den Rückstand in der Leidener Flasche, welche \textls{Riemann} schon im Anschluss an die Mittheilung in der Göttinger Naturforscher-Versammlung zur Publication vorbereitet hatte, ferner die in lateinischer Sprache geschriebene Beantwortung einer Preisfrage der Pariser Akademie über isotherme Curven, welche besonders deshalb von hohem Interesse ist, weil darin \textls{Riemann's} Untersuchungen über die allgemeinen Eigenschaften der mehrfach ausgedehnten Mannigfaltigkeiten in den Grundzügen niedergelegt sind und eine merkwürdige Verwendung finden. Die Darstellung in dieser Abhandlung ist eine äusserst knappe, und die Wege, auf denen die endlichen Resultate erhalten wurden, finden sich darin nur im Allgemeinen angedeutet. Von der Ausführung einer beabsichtigten zweiten eingehenderen Darstellung des Gegenstandes wurde \textls{Riemann} durch seinen Gesundheitszustand abgehalten. Dass ich im Stande bin, diese schöne Untersuchung in der letzten von \textls{Riemann} herrührenden Redaction zum Abdruck zu bringen, verdanke ich der Güte des beständigen Secretärs der Pariser Akademie, Herrn \textls{Dumas}, welcher auf ein Namens der Göttinger Gesellschaft der Wissenschaften von Herrn \textls{Wöhler} an ihn gerichtetes Ansuchen mit der dankenswerthesten Bereitwilligkeit mir das Originalmanuscript zur Verfügung stellte.

Von \textls{Riemann's} Untersuchungen über lineare Differentialgleichungen mit algebraischen Coefficienten liegt der erste Theil in ziemlich druckfertiger Form von \textls{Riemann's} Hand vor und war vermuthlich zu der Publication bestimmt, die in der Abhandlung über \textls{Abel}'sche Functionen angekündigt ist, aber nicht zur Ausführung kam. Ein zweiter Theil, der die wahre Verallgemeinerung der Theorie der hypergeometrischen Reihen enthält, fand sich nur im ersten Entwurfe vor, jedoch so, dass der Gedankengang vollständig hergestellt werden konnte.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0011}{Pref1}{V}\WHead{R}{V}{Vorrede.}}%
\Folio{R-0011}{Works\enspace / \enspace First preface}{rie-contents}{\PrintNumber{R-0011}{V}}%
Ferner ist hier noch der in italienischer Sprache geschriebene Anfang zu einer Untersuchung über die Darstellbarkeit des Quotienten zweier hypergeometrischer Reihen durch einen Kettenbruch zu erwähnen, deren Bearbeitung H. A. \textls{Schwarz} in Göttingen übernommen hat, dem ich hierfür sowie für manchen Rath an anderen Stellen hier meinen Dank ausspreche.

Obwohl die Vorlesungen \textls{Riemann's} dem ursprünglichen Plane nach von dieser Sammlung ausgeschlossen sind, so habe ich mich doch zur Aufnahme zweier kleinerer, in sich abgeschlossener Untersuchungen \textls{über die Convergenz der} \(p\)\textls{-fach unendlichen Theta-Reihe und über die Abel'schen Functionen für den Fall} \(p = 3\) entschlossen, bei deren Bearbeitung ein von G. \textls{Roch} geführtes Vorlesungsheft zu Grunde gelegt werden konnte, theils wegen des grossen Interesses, welches die Gegenstände haben, theils weil eine zusammenhängende Veröffentlichung dieser Vorlesungen, wie es scheint, vorläufig nicht in Aussicht steht.

Ich erwähne hier noch die den Anhang bildenden naturphilosophischen Fragmente, welche wenigstens eine ungefähre Vorstellung von dem Inhalt der Speculationen geben können, denen \textls{Riemann} einen grossen Theil seiner Gedankenarbeit widmete und die ihn viele Jahre seines Lebens hindurch begleitet haben. Diese Bruchstücke dürften trotz ihrer Lückenhaftigkeit und Unvollständigkeit geeignet sein, auch in weiteren Kreisen Aufmerksamkeit zu erregen, wenn sie auch nicht viel mehr als die Anfänge und die allgemeinsten Grundzüge einer eigenthümlichen und tiefsinnigen Weltanschauung enthalten.

Eine willkommene Beigabe für die Freunde und Verehrer \textls{Riemann's} wird endlich die biographische Skizze sein, welche \textls{Dedekind} auf meinen Wunsch auf der Grundlage von Briefen und anderen Mittheilungen der \textls{Riemann}'schen Familie, unterstützt durch seine eigenen Erinnerungen verfasst hat.

Was die Anordnung des Stoffes betrifft, so ist in den beiden ersten Abtheilungen die chronologische Reihenfolge streng inne gehalten worden; in der dritten Abtheilung, welche den Nachlass enthält, konnte diese Anordnung nicht ganz consequent durchgeführt werden, theils weil sich die Entstehungszeit hier nicht immer vollständig feststellen liess, theils weil die mehr ausgeführten Untersuchungen dem Fragmentarischen vorangestellt werden sollten.

\textls{Königsberg}, im März 1876.

\begin{flushright}
\textbf{H. Weber.}\hspace*{2em}
\end{flushright}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0012,level=1]{Preface to the second edition}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0012}{Pref2}{VI}\WHead{N}{}{}}%
\Folio{R-0012}{Works\enspace / \enspace Second preface}{rie-contents}{\PrintNumber{R-0012}{VI}}%
\begin{center}
\Large Vorrede zur zweiten Auflage.
\end{center}
\WRule[.07\linewidth]

Sechzehn Jahre sind seit dem Erscheinen der ersten Auflage der Gesammtausgabe von \textls{Riemann}'s Werken verstrichen. Der Entwicklungsgang, den in diesem Zeitraum die mathematische Wissenschaft genommen hat, lässt vielfach und deutlich die Spuren von \textls{Riemann}'s Wirken erkennen; wir brauchen nur an den Ausbau der Theorie der \textls{Abel}'schen Functionen und der linearen Differentialgleichungen, an die Lehre von den mehrfach ausgedehnten Mannigfaltigkeiten und die nicht-euklidische Geometrie zu erinnern, die mit Allem, was damit zusammenhängt, jetzt im Vordergrund des wissenschaftlichen Interesses stehen. Nicht nur \textls{Riemann}'s ausgeführte Arbeiten, sondern auch manche der im Nachlass vorgefundenen, in den gesammten Werken mitgetheilten Andeutungen und Fragmente haben den Anstoss zu weitergehenden Forschungen gegeben.

Die Form und Art der Ausgabe der Gesammtwerke hat die Zustimmung der Mathematiker gefunden. Bedenken und Einwendungen, die hier und da in der Literatur hervorgetreten sind, und sich meist auf die von den Herausgebern zugefügten Noten beziehen, sind in der neuen Auflage nach Möglichkeit berücksichtigt, und erledigen sich wohl durch eine etwas ausführlichere Darstellung.

Der handschriftliche Nachlass wurde im Laufe der Jahre mehrfach und besonders bei der Vorbereitung der neuen Ausgabe einer Durchsicht unterworfen. Die Ausbeute war zwar nicht sehr gross, lieferte aber doch manchen schätzbaren Zusatz, der unter die Anmerkungen aufgenommen werden konnte. Neu hinzugefügt ist das kleine Fragment XXV über die Bewegung der Wärme im Ellipsoid, ferner ein Zusatz zu Nr. XXX (jetzt XXXI) über die quadratischen Relationen, die zwischen den Functionen \(\varphi\) der Theorie der \textls{Abel}'schen Functionen bestehen. Dem XXV. (jetzt XXVI.) Fragment wurde ein Zusatz im Titel gegeben, wodurch deutlicher auf seine grosse allgemeine Bedeutung hingewiesen werden sollte.

Sorgfältig durchgearbeitet und erweitert sind die Anmerkungen, wodurch wir hoffen, ihre Brauchbarkeit zu erhöhen. Die Erläuterungen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0013}{Pref2}{VII}\WHead{R}{VII}{Vorrede.}}%
\Folio{R-0013}{Works\enspace / \enspace Second preface}{rie-contents}{\PrintNumber{R-0013}{VII}}%
von \textls{Dedekind} zu dem Fragment über die Grenzfälle der elliptischen Modulfunctionen sind ganz neu redigirt und erleichtern in dieser Form noch mehr den Zugang zu den Formeln \textls{Riemann}'s.

Auch die Erläuterungen zu Nr. XXII „Commentatio mathematica etc.“ sind etwas ausführlicher gestaltet worden, da die Darstellung in der ersten Auflage das Verständniss noch nicht hinlänglich zu fördern schien. Der Herausgeber hat es dagegen nicht unternommen, die Anwendung auf die Preisaufgabe der Pariser Akademie weiter zu verfolgen; auch ist ihm kein Versuch bekannt geworden, diese Frage weiter zu fördern, so dass das Problem immer noch nicht als vollständig gelöst betrachtet werden kann. Vielleicht ermuthigen diese Zeilen jüngere Fachgenossen, die vor mühseligen Rechnungen nicht zurückschrecken, das Problem aufs Neue in Angriff zu nehmen, das nicht nur durch sich selbst, sondern besonders auch durch die tiefen und eigenartigen Hülfsmittel, die \textls{Riemann} zu seiner Lösung geschaffen hat, von hohem wissenschaftlichem Werthe ist.

\textls{Marburg}, im Juli 1892.

\noindent\hfill\textbf{H. Weber.}\qquad\qquad%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-R-0014,level=1]{Contents of the German volume}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0014}{TOC}{VIII}\WHead{N}{}{}}%
\Folio{R-0014}{Works\enspace / \enspace Contents}{rie-contents}{\PrintNumber{R-0014}{VIII}}%
{\centering\LARGE Inhalt.\par}

\WRule[.06\linewidth]

{\centering\RJump{R-0017}{\textbf{Erste Abtheilung.}}\par}

{\centering\RJump{R-0017}{ Abhandlungen, die von Riemann selbst veröffentlicht sind.}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\multicolumn{2}{@{}r@{}}{\footnotesize Seite}\\
\hangindent=2.7em\hangafter=1\RJump{R-0019}{\makebox[2.2em][r]{I.}\enspace Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse. (Inauguraldissertation, Göttingen 1851.)}\dotfill & \RNum{R-0019}{3}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0062}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0062}{46}\\
\hangindent=2.7em\hangafter=1\RJump{R-0065}{\makebox[2.2em][r]{II.}\enspace Ueber die Gesetze der Vertheilung von Spannungselectricität in ponderablen Körpern, wenn diese nicht als vollkommene Leiter oder Nichtleiter, sondern als dem Enthalten von Spannungselectricität mit endlicher Kraft widerstrebend betrachtet werden}\dotfill & \RNum{R-0065}{49}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0065}{(Amtlicher Bericht über die 31.\ Versammlung deutscher Naturforscher und Aerzte zu Göttingen im September 1854. Vortrag gehalten am 21.\ September 1854.)} & \\
\hangindent=2.7em\hangafter=1\RJump{R-0071}{\makebox[2.2em][r]{III.}\enspace Zur Theorie der Nobili'schen Farbenringe}\dotfill & \RNum{R-0071}{55}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0071}{(Aus Poggendorff's Annalen der Physik und Chemie, Bd.\ 95. 28.\ März 1855.)} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0079}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0079}{63}\\
\hangindent=2.7em\hangafter=1\RJump{R-0083}{\makebox[2.2em][r]{IV.}\enspace Beiträge zur Theorie der durch die Gauss'sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen}\dotfill & \RNum{R-0083}{67}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0083}{(Aus dem siebenten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1857.)} & \\
\hangindent=2.7em\hangafter=1\RJump{R-0100}{\makebox[2.2em][r]{V.}\enspace Selbstanzeige der vorstehenden Abhandlung}\dotfill & \RNum{R-0100}{84}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0100}{(Göttinger Nachrichten 1857. No.\ 1.)} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0102}{Anmerkungen zur Abhandlung IV.}\dotfill & \RNum{R-0102}{86}\\
\hangindent=2.7em\hangafter=1\RJump{R-0104}{\makebox[2.2em][r]{VI.}\enspace Theorie der Abel'schen Functionen.} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0104}{(Aus Borchardt's Journal für reine und angewandte Mathematik, Bd.\ 54. 1857.)} & \\
\hangindent=5.2em\hangafter=1\RJump{hist-2425}{\hspace*{3.8em}\makebox[.9em][l]{1.}\enspace Allgemeine Voraussetzungen und Hülfsmittel für die Untersuchung von Functionen unbeschränkt veränderlicher Grössen}\dotfill & \RNum{hist-2425}{88}\\
\hangindent=5.2em\hangafter=1\RJump{hist-2473}{\hspace*{3.8em}\makebox[.9em][l]{2.}\enspace Lehrsätze aus der analysis situs für die Theorie der Integrale von zweigliedrigen vollständigen Differentialien}\dotfill & \RNum{hist-2473}{91}\\
\hangindent=5.2em\hangafter=1\RJump{hist-2681}{\hspace*{3.8em}\makebox[.9em][l]{3.}\enspace Bestimmung einer Function einer veränderlichen complexen Grösse durch Grenz- und Unstetigkeitsbedingungen}\dotfill & \RNum{hist-2681}{96}\\
\hangindent=5.2em\hangafter=1\RJump{hist-2778}{\hspace*{3.8em}\makebox[.9em][l]{4.}\enspace Theorie der Abel'schen Functionen}\dotfill & \RNum{hist-2778}{100}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0159}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0159}{143}\\
\hangindent=2.7em\hangafter=1\RJump{R-0161}{\makebox[2.2em][r]{VII.}\enspace Ueber die Anzahl der Primzahlen unter einer gegebenen Grösse}\dotfill & \RNum{R-0161}{145}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0161}{(Monatsberichte der Berliner Akademie, November 1859.)} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0170}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0170}{154}
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0015}{TOC}{IX}\WHead{R}{IX}{Inhalt.}}%
\Folio{R-0015}{Works\enspace / \enspace Contents}{rie-contents}{\PrintNumber{R-0015}{IX}}%
\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\multicolumn{2}{@{}r@{}}{\footnotesize Seite}\\
\hangindent=3.4em\hangafter=1\RJump{R-0172}{\makebox[2.9em][r]{VIII.}\enspace Ueber die Fortpflanzung ebener Luftwellen von endlicher Schwingungsweite}\dotfill & \RNum{R-0173}{157}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0172}{(Aus dem achten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1860.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0192}{\makebox[2.9em][r]{IX.}\enspace Selbstanzeige der vorstehenden Abhandlung}\dotfill & \RNum{R-0192}{176}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0192}{(Göttinger Nachrichten, 1859. No.\ 19.)} & \\
\hangindent=4.5em\hangafter=0 \RJump{R-0195}{Anmerkungen zur Abhandlung VIII.}\dotfill & \RNum{R-0195}{179}\\
\hangindent=3.4em\hangafter=1\RJump{R-0198}{\makebox[2.9em][r]{X.}\enspace Ein Beitrag zu den Untersuchungen über die Bewegung eines flüssigen gleichartigen Ellipsoides}\dotfill & \RNum{R-0198}{182}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0198}{(Aus dem neunten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen, 1861.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0228}{\makebox[2.9em][r]{XI.}\enspace Ueber das Verschwinden der Theta-Functionen}\dotfill & \RNum{R-0228}{212}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0228}{(Aus Borchardt's Journal für reine und angewandte Mathematik, Bd.\ 65. 1865.)} &
\end{tabular}

{\centering\RJump{R-0241}{\textbf{Zweite Abtheilung.}}\par}

{\centering\RJump{R-0241}{ Abhandlungen, die nach Riemann's Tode bereits herausgegeben sind.}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\hangindent=3.4em\hangafter=1\RJump{R-0243}{\makebox[2.9em][r]{XII.}\enspace Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe}\dotfill & \RNum{R-0243}{227}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0243}{(Habilitationsschrift, 1854, aus dem dreizehnten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)} & \\
\hangindent=4.5em\hangafter=0 \RJump{R-0282}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0282}{266}\\
\hangindent=3.4em\hangafter=1\RJump{R-0288}{\makebox[2.9em][r]{XIII.}\enspace Ueber die Hypothesen, welche der Geometrie zu Grunde liegen}\dotfill & \RNum{R-0288}{272}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0288}{(Habilitationschrift, 1854, aus dem dreizehnten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0304}{\makebox[2.9em][r]{XIV.}\enspace Ein Beitrag zur Electrodynamik. (1858.)}\dotfill & \RNum{R-0304}{288}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0304}{(Aus Poggendorff's Annalen der Physik und Chemie. Bd.\ CXXXI.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0310}{\makebox[2.9em][r]{XV.}\enspace Beweis des Satzes, dass eine einwerthige mehr als \(2n\)fach periodische Function von \(n\) Veränderlichen unmöglich ist}\dotfill & \RNum{R-0310}{294}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0310}{(Auszug aus einem Schreiben Riemann's an Herrn Weierstrass vom 26.\ October 1859. Aus Borchardt's Journal für reine und angewandte Mathematik, Bd.\ 71.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0314}{\makebox[2.9em][r]{XVI.}\enspace Estratto di una lettera scritta in lingua Italiana il dì 21.\ Gennaio 1864 al Sig.\ Professore Enrico Betti}\dotfill & \RNum{R-0314}{298}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0314}{(Annali di Matematica, Ser.\ 1.\ T.\ VII.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0317}{\makebox[2.9em][r]{XVII.}\enspace Ueber die Fläche vom kleinsten Inhalt bei gegebener Begrenzung}\dotfill & \RNum{R-0317}{301}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0317}{(Aus dem dreizehnten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)} & \\
\hangindent=4.5em\hangafter=0 \RJump{R-0350}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0350}{334}\\
\hangindent=3.4em\hangafter=1\RJump{R-0354}{\makebox[2.9em][r]{XVIII.}\enspace Mechanik des Ohres}\dotfill & \RNum{R-0354}{338}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0354}{(Aus Henle und Pfeuffer's Zeitschrift für rationelle Medicin, dritte Reihe. Bd.\ 29.)} &
\end{tabular}

{\centering\RJump{R-0367}{\textbf{Dritte Abtheilung.}}\par}

{\centering\RJump{R-0367}{\textls{Nachlass.}}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\hangindent=3.4em\hangafter=1\RJump{R-0369}{\makebox[2.9em][r]{XIX.}\enspace Versuch einer allgemeinen Auffassung der Integration und Differentiation. (1847.)}\dotfill & \RNum{R-0369}{353}
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0016}{TOC}{X}\WHead{L}{X}{Inhalt.}}%
\Folio{R-0016}{Works\enspace / \enspace Contents}{rie-contents}{\PrintNumber{R-0016}{X}}%
\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\multicolumn{2}{@{}r@{}}{\footnotesize Seite}\\
\hangindent=4.4em\hangafter=1\RJump{R-0383}{\makebox[3.9em][r]{XX.}\enspace Neue Theorie des Rückstandes in electrischen Bindungsapparaten. (1854.)}\dotfill & \RNum{R-0383}{367}\\
\hangindent=4.4em\hangafter=1\RJump{R-0395}{\makebox[3.9em][r]{XXI.}\enspace Zwei allgemeine Lehrsätze über lineare Differentialgleichungen mit algebraischen Coefficienten. (20.\ Febr.\ 1857.)}\dotfill & \RNum{R-0395}{379}\\
\hangindent=4.4em\hangafter=1\RJump{R-0407}{\makebox[3.9em][r]{XXII.}\enspace Commentatio mathematica, qua respondere tentatur quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae:} & \\
\hangindent=5.5em\hangafter=0 \RJump{R-0407}{„Trouver quel doit être l'état calorifique d'un corps solide homogène indéfini pour qu'un système de courbes isothermes, à un instant donné, restent isothermes après un temps quelconque, de telle sorte que la température d'un point puisse s'exprimer en fonction du temps et de deux autres variables indépendantes.“ (1861.)}\dotfill & \RNum{R-0407}{391}\\
\hangindent=4.4em\hangafter=0 \RJump{R-0421}{Anmerkungen zur vorstehenden Abhandlung}\dotfill & \RNum{R-0421}{405}\\
\hangindent=4.4em\hangafter=1\RJump{R-0440}{\makebox[3.9em][r]{XXIII.}\enspace Sullo svolgimento del quoziente di due serie ipergeometriche in frazione continua infinita. (1863.)}\dotfill & \RNum{R-0440}{424}\\
\hangindent=4.4em\hangafter=1\RJump{R-0447}{\makebox[3.9em][r]{XXIV.}\enspace Ueber das Potential eines Ringes}\dotfill & \RNum{R-0447}{431}\\
\hangindent=4.4em\hangafter=1\RJump{R-0453}{\makebox[3.9em][r]{XXV.}\enspace Verbreitung der Wärme im Ellipsoid}\dotfill & \RNum{R-0453}{437}\\
\hangindent=4.4em\hangafter=1\RJump{R-0456}{\makebox[3.9em][r]{XXVI.}\enspace Gleichgewicht der Electricität auf Cylindern mit kreisförmigem Querschnitt und parallelen Axen. Conforme Abbildung von durch Kreise begrenzten Figuren}\dotfill & \RNum{R-0456}{440}\\
\hangindent=4.4em\hangafter=1\RJump{R-0461}{\makebox[3.9em][r]{XXVII.}\enspace Beispiele von Flächen kleinsten Inhalts bei gegebener Begrenzung}\dotfill & \RNum{R-0461}{445}\\
\hangindent=4.4em\hangafter=1\RJump{R-0471}{\makebox[3.9em][r]{XXVIII.}\enspace Fragmente über die Grenzfälle der elliptischen Modulfunctionen. (1852.)} & \RNum{R-0471}{455}\\
\hangindent=4.4em\hangafter=0 \RJump{R-0482}{Erläuterungen zu den vorstehenden Fragmenten von R. Dedekind}\dotfill & \RNum{R-0482}{466}\\
\hangindent=4.4em\hangafter=1\RJump{R-0495}{\makebox[3.9em][r]{XXIX.}\enspace Fragment aus der Analysis Situs}\dotfill & \RNum{R-0495}{479}\\
\hangindent=4.4em\hangafter=1\RJump{R-0499}{\makebox[3.9em][r]{XXX.}\enspace Convergenz der \(p\)-fach unendlichen Theta-Reihe}\dotfill & \RNum{R-0499}{483}\\
\hangindent=4.4em\hangafter=1\RJump{R-0503}{\makebox[3.9em][r]{XXXI.}\enspace Zur Theorie der Abel'schen Functionen}\dotfill & \RNum{R-0503}{487}
\end{tabular}

{\centering\RJump{R-0521}{\textbf{Anhang.}}\par}

{\centering\RJump{R-0523}{\textls{Fragmente philosophischen Inhalts.}}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\hangindent=4.4em\hangafter=1\RJump{R-0525}{\makebox[3.9em][r]{I.}\enspace Zur Psychologie und Metaphysik}\dotfill & \RNum{R-0525}{509}\\
\hangindent=4.4em\hangafter=1\RJump{R-0537}{\makebox[3.9em][r]{II.}\enspace Erkenntnisstheoretisches}\dotfill & \RNum{R-0537}{521}\\
\hangindent=4.4em\hangafter=1\RJump{R-0542}{\makebox[3.9em][r]{III.}\enspace Naturphilosophie}\dotfill & \RNum{R-0542}{526}\\[3ex]
\RJump{R-0555}{{\large Bernhard Riemann's Lebenslauf}}\dotfill & \RNum{R-0555}{539}
\end{tabular}

\WRule[.14\linewidth]%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-R-0017,level=1]{First division}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0017}{Div1}{1}\WHead{N}{}{}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{1}}%
\PrintInfo{\WPage{R}{0018}{Div1}{2}\WHead{N}{}{}}%
\Folio{R-0017}{Works\enspace / \enspace First division}{rie-contents}{\PrintNumber{R-0017}{1}--\PrintNumber{R-0018}{2}}%
\begin{center}
{\Large Erste Abtheilung.}
\end{center}
\WRule[.1\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0019,level=1]{I. Functions of a complex variable}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0019}{I}{3}\WHead{N}{}{}\WSig{}{1*}}%
\Folio{R-0019}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0019}{3}}%
\begin{center}
{\Large I.}

{\large Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse.}

{\small (Inauguraldissertation, Göttingen, 1851; zweiter unveränderter Abdruck, Göttingen 1867.)}
\end{center}

\begin{center}
\RDest{hist-295}1.
\end{center}

Denkt man sich unter \(z\) eine veränderliche Grösse, welche nach und nach alle möglichen reellen Werthe annehmen kann, so wird, wenn jedem ihrer Werthe ein einziger Werth der unbestimmten Grösse \(w\) entspricht, \(w\) eine Function von \(z\) genannt, und wenn, während \(z\) alle zwischen zwei festen Werthen gelegenen Werthe stetig durchläuft, \(w\) ebenfalls stetig sich ändert, so heisst diese Function innerhalb dieses Intervalls stetig oder continuirlich.\,\WMark{(\textsuperscript{1})}

Diese Definition setzt offenbar zwischen den einzelnen Werthen der Function durchaus kein Gesetz fest, indem, wenn über diese Function für ein bestimmtes Intervall verfügt ist, die Art ihrer Fortsetzung ausserhalb desselben ganz der Willkür überlassen bleibt.

Die Abhängigkeit der Grösse \(w\) von \(z\) kann durch ein mathematisches Gesetz gegeben sein, so dass durch bestimmte Grössenoperationen zu jedem Werthe von \(z\) das ihm entsprechende \(w\) gefunden wird. Die Fähigkeit, für alle innerhalb eines gegebenen Intervalls liegenden Werthe von \(z\) durch dasselbe Abhängigkeitsgesetz bestimmt zu werden, schrieb man früher nur einer gewissen Gattung von Functionen zu (functiones continuae nach Euler's Sprachgebrauch); neuere Untersuchungen haben indess gezeigt, dass es analytische Ausdrücke giebt, durch welche eine jede stetige Function für ein gegebenes Intervall dargestellt werden kann. Es ist daher einerlei, ob man die Abhängigkeit der Grösse \(w\) von der Grösse \(z\) als eine willkürlich gegebene oder als eine durch bestimmte Grössenoperationen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0020}{I}{4}\WHead{L}{4}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0020}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0020}{4}}%
bedingte definirt. Beide Begriffe sind in Folge der erwähnten Theoreme congruent.

Anders verhält es sich aber, wenn die Veränderlichkeit der Grösse \(z\) nicht auf reelle Werthe beschränkt wird, sondern auch complexe von der Form \(x+yi\) (wo \(i=\sqrt{-1}\)) zugelassen werden.

Es seien \(x+yi\) und \(x+yi+dx+dyi\) zwei unendlich wenig verschiedene Werthe der Grösse \(z\), welchen die Werthe \(u+vi\) und \(u+vi+du+dvi\) der Grösse \(w\) entsprechen. Alsdann wird, wenn die Abhängigkeit der Grösse \(w\) von \(z\) eine willkürlich angenommene ist, das Verhältniss \(\frac{du+dvi}{dx+dyi}\) sich mit den Werthen von \(dx\) und \(dy\), allgemein zu reden, ändern, indem, wenn man \(dx+dyi=\varepsilon e^{\varphi i}\) setzt,
\[
\begin{gathered}
\frac{du+dvi}{dx+dyi}\\
\begin{aligned}
&=\tfrac{1}{2}\left(\frac{\partial u}{\partial x}+\frac{\partial v}{\partial y}\right)+\tfrac{1}{2}\left(\frac{\partial v}{\partial x}-\frac{\partial u}{\partial y}\right)i\\
&+\tfrac{1}{2}\left[\frac{\partial u}{\partial x}-\frac{\partial v}{\partial y}+\left(\frac{\partial v}{\partial x}+\frac{\partial u}{\partial y}\right)i\right]\frac{dx-dyi}{dx+dyi}\\
&=\tfrac{1}{2}\left(\frac{\partial u}{\partial x}+\frac{\partial v}{\partial y}\right)+\tfrac{1}{2}\left(\frac{\partial v}{\partial x}-\frac{\partial u}{\partial y}\right)i\\
&+\tfrac{1}{2}\left[\frac{\partial u}{\partial x}-\frac{\partial v}{\partial y}+\left(\frac{\partial v}{\partial x}+\frac{\partial u}{\partial y}\right)i\right]e^{-2\varphi i}
\end{aligned}
\end{gathered}
\]
wird. Auf welche Art aber auch \(w\) als Function von \(z\) durch Verbindung der einfachen Grössenoperationen bestimmt werden möge, immer wird der Werth des Differentialquotienten \(\frac{dw}{dz}\) von dem besondern Werthe des Differentials \(dz\) unabhängig sein\WMark{*)}\PrintNote{R-0020-1}{4}{\WMark{*)}\, Diese Behauptung ist offenbar in allen Fällen gerechtfertigt, wo sich aus dem Ausdrucke von \(w\) durch \(z\) mittelst der Regeln der Differentiation ein Ausdruck von \(\frac{dw}{dz}\) durch \(z\) finden lässt; ihre streng allgemeine Gültigkeit bleibt für jetzt dahin gestellt.}. Offenbar kann also auf diesem Wege nicht jede beliebige Abhängigkeit der complexen Grösse \(w\) von der complexen Grösse \(z\) ausgedrückt werden.

Das eben hervorgehobene Merkmal aller irgendwie durch Grössenoperationen bestimmbaren Functionen werden wir für die folgende Untersuchung, wo eine solche Function unabhängig von ihrem Ausdrucke betrachtet werden soll, zu Grunde legen, indem wir, ohne jetzt dessen Allgemeingültigkeit und Zulänglichkeit für den Begriff einer durch Grössenoperationen ausdrückbaren Abhängigkeit zu beweisen, von folgender Definition ausgehen:%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0021}{I}{5}\WHead{R}{5}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0021}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0021}{5}}%
Eine veränderliche complexe Grösse \(w\) heisst eine Function einer andern veränderlichen complexen Grösse \(z\), wenn sie mit ihr sich so ändert, dass der Werth des Differentialquotienten \(\frac{dw}{dz}\) unabhängig von dem Werthe des Differentials \(dz\) ist.

\begin{center}
\RDest{hist-335}2.
\end{center}

Sowohl die Grösse \(z\), als die Grösse \(w\) werden als veränderliche Grössen betrachtet, die jeden complexen Werth annehmen können. Die Auffassung einer solchen Veränderlichkeit, welche sich auf ein zusammenhängendes Gebiet von zwei Dimensionen erstreckt, wird wesentlich erleichtert durch eine Anknüpfung an räumliche Anschauungen.

Man denke sich jeden Werth \(x+yi\) der Grösse \(z\) repräsentirt durch einen Punkt \(O\) der Ebene \(A\), dessen rechtwinklige Coordinaten \(x\), \(y\), jeden Werth \(u+vi\) der Grösse \(w\) durch einen Punkt \(Q\) der Ebene \(B\), dessen rechtwinklige Coordinaten \(u\), \(v\) sind. Eine jede Abhängigkeit der Grösse \(w\) von \(z\) wird sich dann darstellen als eine Abhängigkeit der Lage des Punktes \(Q\) von der des Punktes \(O\). Entspricht jedem Werthe von \(z\) ein bestimmter mit \(z\) stetig sich ändernder Werth von \(w\), mit andern Worten, sind \(u\) und \(v\) stetige Functionen von \(x\), \(y\), so wird jedem Punkte der Ebene \(A\) ein Punkt der Ebene \(B\), jeder Linie, allgemein zu reden, eine Linie, jedem zusammenhängenden Flächenstücke ein zusammenhängendes Flächenstück entsprechen. Man wird sich also diese Abhängigkeit der Grösse \(w\) von \(z\) vorstellen können als eine Abbildung der Ebene \(A\) auf der Ebene \(B\).

\begin{center}
\RDest{hist-343}3.
\end{center}

Es soll nun untersucht werden, welche Eigenschaft diese Abbildung erhält, wenn \(w\) eine Function der complexen Grösse \(z\), d. h. wenn \(\frac{dw}{dz}\) von \(dz\) unabhängig ist.

Wir bezeichnen durch \(o\) einen unbestimmten Punkt der Ebene \(A\) in der Nähe von \(O\), sein Bild in der Ebene \(B\) durch \(q\), ferner durch \(x+yi+dx+dyi\) und \(u+vi+du+dvi\) die Werthe der Grössen \(z\) und \(w\) in diesen Punkten. Es können dann \(dx\), \(dy\) und \(du\), \(dv\) als rechtwinklige Coordinaten der Punkte \(o\) und \(q\) in Bezug auf die Punkte \(O\) und \(Q\) als Anfangspunkte angesehen werden, und wenn man \(dx+dyi=\varepsilon e^{\varphi i}\) und \(du+dvi=\eta e^{\psi i}\) setzt, so werden die Grössen \(\varepsilon\), \(\varphi\), \(\eta\), \(\psi\) Polarcoordinaten dieser Punkte für dieselben%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0022}{I}{6}\WHead{L}{6}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0022}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0022}{6}}%
Anfangspunkte sein. Sind nun \(o'\) und \(o''\) irgend zwei bestimmte Lagen des Punktes \(o\) in unendlicher Nähe von \(O\), und drückt man die von ihnen abhängigen Bedeutungen der übrigen Zeichen durch entsprechende Indices aus, so giebt die Voraussetzung
\[
\frac{du'+dv'i}{dx'+dy'i}=\frac{du''+dv''i}{dx''+dy''i}
\]
und folglich
\[
\frac{du'+dv'i}{du''+dv''i}=\frac{\eta'}{\eta''}e^{(\psi'-\psi'')i}=\frac{dx'+dy'i}{dx''+dy''i}=\frac{\varepsilon'}{\varepsilon''}e^{(\varphi'-\varphi'')i},
\]
woraus \(\frac{\eta'}{\eta''}=\frac{\varepsilon'}{\varepsilon''}\) und \(\psi'-\psi''=\varphi'-\varphi''\), d. h. in den Dreiecken \(o'Oo''\) und \(q'Qq''\) sind die Winkel \(o'Oo''\) und \(q'Qq''\) gleich und die sie einschliessenden Seiten einander proportional.

Es findet also zwischen zwei einander entsprechenden unendlich kleinen Dreiecken und folglich allgemein zwischen den kleinsten Theilen der Ebene \(A\) und ihres Bildes auf der Ebene \(B\) Aehnlichkeit Statt. Eine Ausnahme von diesem Satze tritt nur in den besonderen Fällen ein, wenn die einander entsprechenden Aenderungen der Grössen \(z\) und \(w\) nicht in einem endlichen Verhältnisse zu einander stehen, was bei Herleitung desselben stillschweigend vorausgesetzt ist\WMark{*)}\PrintNote{R-0022-1}{6}{\WMark{*)}\, Ueber diesen Gegenstand sehe man:\par „Allgemeine Auflösung der Aufgabe: Die Theile einer gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird, von C. F. \textls{Gauss}. (Als Beantwortung der von der königlichen Societät der Wissenschaften in Copenhagen für 1822 aufgegebenen Preisfrage, abgedruckt in: „Astronomische Abhandlungen, herausgegeben von Schumacher. Drittes Heft. Altona. 1825.“) (Gauss Werke Bd. IV, p. 189.)}.

\begin{center}
\RDest{hist-367}4.
\end{center}

Bringt man den Differentialquotienten \(\frac{du+dvi}{dx+dyi}\) in die Form
\[
\frac{\left(\dfrac{\partial u}{\partial x}+\dfrac{\partial v}{\partial x}i\right)dx+\left(\dfrac{\partial v}{\partial y}-\dfrac{\partial u}{\partial y}i\right)dyi}{dx+dyi},
\]
so erhellt, dass er und zwar nur dann für je zwei Werthe von \(dx\) und \(dy\) denselben Werth haben wird, wenn
\[
\frac{\partial u}{\partial x}=\frac{\partial v}{\partial y}\quad\text{und}\quad\frac{\partial v}{\partial x}=-\frac{\partial u}{\partial y}
\]
ist. Diese Bedingungen sind also hinreichend und nothwendig, damit \(w=u+vi\) eine Function von \(z=x+yi\) sei. Für die einzelnen Glieder dieser Function fliessen aus ihnen die folgenden:%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0023}{I}{7}\WHead{R}{7}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0023}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0023}{7}}%
\[
\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} = 0, \quad \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} = 0,
\]
\noindent welche für die Untersuchung der Eigenschaften, die Einem Gliede einer solchen Function einzeln betrachtet zukommen, die Grundlage bilden. Wir werden den Beweis für die wichtigsten dieser Eigenschaften einer eingehenderen Betrachtung der vollständigen Function voraufgehen lassen, zuvor aber noch einige Punkte, welche allgemeineren Gebieten angehören, erörtern und festlegen, um uns den Boden für jene Untersuchungen zu ebenen.

\begin{center}
*\qquad\quad*\\[-.6ex]
*
\end{center}

\begin{center}
\RDest{hist-395}5.
\end{center}

Für die folgenden Betrachtungen beschränken wir die Veränderlichkeit der Grössen \(x\), \(y\) auf ein endliches Gebiet, indem wir als Ort des Punktes \(O\) nicht mehr die Ebene \(A\) selbst, sondern eine über dieselbe ausgebreitete Fläche \(T\) betrachten. Wir wählen diese Einkleidung, bei der es unanstössig sein wird, von auf einander liegenden Flächen zu reden, um die Möglichkeit offen zu lassen, dass der Ort des Punktes \(O\) über denselben Theil der Ebene sich mehrfach erstrecke, setzen jedoch für einen solchen Fall voraus, dass die auf einander liegenden Flächentheile nicht längs einer Linie zusammenhängen, so dass eine Umfaltung der Fläche, oder eine Spaltung in auf einander liegende Theile nicht vorkommt.

Die Anzahl der in jedem Theile der Ebene auf einander liegenden Flächentheile ist alsdann vollkommen bestimmt, wenn die Begrenzung der Lage und dem Sinne nach (d. h. ihre innere und äussere Seite) gegeben ist; ihr Verlauf kann sich jedoch noch verschieden gestalten.

In der That, ziehen wir durch den von der Fläche bedeckten Theil der Ebene eine beliebige Linie \(l\), so ändert sich die Anzahl der über einander liegenden Flächentheile nur beim Ueberschreiten der Begrenzung, und zwar beim Uebertritt von Aussen nach Innen um \(+ 1\), im entgegengesetzten Falle um \(- 1\), und ist also überall bestimmt. Längs des Ufers dieser Linie setzt sich nun jeder angrenzende Flächentheil auf ganz bestimmte Art fort, so lange die Linie die Begrenzung nicht trifft, da eine Unbestimmtheit jedenfalls nur in einem einzelnen Punkte und also entweder in einem Punkte der Linie selbst oder in einer endlichen Entfernung von derselben Statt hat; wir können daher, wenn wir unsere Betrachtung auf einen im Innern der Fläche verlaufenden Theil der Linie \(l\) und zu beiden Seiten auf einen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0024}{I}{8}\WHead{L}{8}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0024}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0024}{8}}%
hinreichend kleinen Flächenstreifen beschränken, von \textls{bestimmten} angrenzenden Flächentheilen reden, deren Anzahl auf jeder Seite gleich ist, und die wir, indem wir der Linie eine bestimmte Richtung beilegen, auf der Linken mit \(a_1, a_2, \Wdots{3} a_n\), auf der Rechten mit \(a_1\Sic{1}, a_2', \Wdots{3} a_n'\) bezeichnen. Jeder Flächentheil \(a\) wird sich dann in einen der Flächentheile \(a'\) fortsetzen; dieser wird zwar im Allgemeinen für den ganzen Lauf der Linie \(l\) derselbe sein, kann sich jedoch für besondere Lagen von \(l\) in einem ihrer Punkte ändern. Nehmen wir an, dass oberhalb eines solchen Punktes \(\sigma\) (d. h. längs des vorhergehenden Theils von \(l\)) mit den Flächentheilen \(a_1', a_2', \Wdots{3} a_n'\) der Reihe nach die Flächentheile \(a_1, a_2, \Wdots{3} a_n\) verbunden seien, unterhalb desselben aber die Flächentheile \(a_{\alpha_1}, a_{\alpha_2}, \Wdots{3} a_{\alpha_n}\), wo \(\alpha_1, \alpha_2, \Wdots{3} \alpha_n\) nur in der Anordnung von \(1, 2, \Wdots{3} n\) verschieden sind, so wird ein oberhalb \(\sigma\) von \(a_1\) in \(a_1'\) eintretender Punkt, wenn er unterhalb \(\sigma\) auf die linke Seite zurücktritt, in den Flächentheil \(a_{\alpha_1}\) gelangen, und wenn er den Punkt \(\sigma\) von der Linken zur Rechten (\textsuperscript{2}) umkreiset, wird der Index des Flächentheils, in welchem er sich befindet, der Reihe nach die Zahlen
\[
1,\ \alpha_1,\ \alpha_{\alpha_1},\ \Wdots{3}\ \mu,\ \alpha_\mu,\ \Wdots{3}
\]
\noindent durchlaufen. In dieser Reihe sind, so lange das Glied 1 nicht wiederkehrt, nothwendig alle Glieder von einander verschieden, weil einem beliebigen mittlern Gliede \(\alpha_\mu\) nothwendig \(\mu\) und nach einander alle früheren Glieder bis 1 in unmittelbarer Folge vorhergehen; wenn aber nach einer Anzahl von Gliedern, die offenbar kleiner als \(n\) sein muss und \(= m\) sei, das Glied 1 wiederkehrt, so müssen die übrigen Glieder in derselben Ordnung folgen. Der um \(\sigma\) sich bewegende Punkt kommt alsdann nach je \(m\) Umläufen in denselben Flächentheil zurück und ist auf \(m\) der auf einander liegenden Flächentheile eingeschränkt, welche sich über \(\sigma\) zu einem einzigen Punkte vereinigen. Wir nennen diesen Punkt einen Windungspunkt \((m - 1)\)ter Ordnung der Fläche \(T\). Durch Anwendung desselben Verfahrens auf die übrigen \(n - m\) Flächentheile werden diese, wenn sie nicht gesondert verlaufen, in Systeme von \(m_1, m_2, \Wdots{3}\) Flächentheilen zerfallen, in welchem Falle auch noch Windungspunkte \((m_1 - 1)\)ter, \((m_2 - 1)\)ter\Wdots{3} Ordnung in dem Punkte \(\sigma\) liegen.

Wenn die Lage und der Sinn der Begrenzung von \(T\) und die Lage ihrer Windungspunkte gegeben ist, so ist \(T\) entweder vollkommen bestimmt oder doch auf eine endliche Anzahl verschiedener Gestalten beschränkt; Letzteres, in so fern sich diese Bestimmungsstücke auf verschiedene der auf einander liegenden Flächentheile beziehen können.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0025}{I}{9}\WHead{R}{9}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0025}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0025}{9}}%
Eine veränderliche Grösse, die für jeden Punkt \(O\) der Fläche \(T\), allgemein zu reden, d. h. ohne eine Ausnahme in einzelnen Linien und Punkten\WMark{*)}\PrintNote{R-0025-1}{9}{\WMark{*)}\, Diese Beschränkung ist zwar nicht durch den Begriff einer Function an sich geboten, aber um Infinitesimalrechnung auf sie anwenden zu können erforderlich: eine Function, die in allen Punkten einer Fläche unstetig ist, wie z. B. eine Function, die für ein commensurables \(x\) und ein commensurables \(y\) den Werth 1, sonst aber den Werth 2 hat, kann weder einer Differentiation, noch einer Integration, also (unmittelbar) der Infinitesimalrechnung überhaupt nicht unterworfen werden. Die für die Fläche \(T\) hier willkürlich gemachte Beschränkung wird sich später (Art. 15) rechtfertigen.} auszuschliessen, Einen bestimmten mit der Lage desselben stetig sich ändernden Werth annimmt, kann offenbar als eine Function von \(x, y\) angesehen werden, und überall, wo in der Folge von Functionen von \(x, y\) die Rede sein wird, werden wir den Begriff derselben auf diese Art festlegen.

Ehe wir uns jedoch zur Betrachtung solcher Functionen wenden, schalten wir noch einige Erörterungen über den Zusammenhang einer Fläche ein. Wir beschränken uns dabei auf solche Flächen, die sich nicht längs einer Linie spalten.

\begin{center}
\RDest{hist-425}6.
\end{center}

Wir betrachten zwei Flächentheile als zusammenhängend oder Einem Stücke angehörig, wenn sich von einem Punkte des einen durch das Innere der Fläche eine Linie nach einem Punkte des andern ziehen lässt, als getrennt, wenn diese Möglichkeit nicht Statt findet.

Die Untersuchung des Zusammenhangs einer Fläche beruht auf ihrer Zerlegung durch Querschnitte, d. h. Linien, welche von einem Begrenzungspunkte das Innere einfach --- keinen Punkt mehrfach --- bis zu einem Begrenzungspunkte durchschneiden. Letzterer kann auch in dem zur Begrenzung hinzugekommenen Theile, also in einem frühern Punkte des Querschnitts, liegen.

Eine zusammenhängende Fläche heisst, wenn sie durch jeden Querschnitt in Stücke zerfällt, eine einfach zusammenhängende, andernfalls eine mehrfach zusammenhängende.

Lehrsatz I. Eine einfach zusammenhängende Fläche \(A\) zerfällt durch jeden Querschnitt \(ab\) in zwei einfach zusammenhängende Stücke.

Gesetzt, eins dieser Stücke würde durch einen Querschnitt \(cd\) nicht zerstückt, so erhielte man offenbar, je nachdem keiner seiner Endpunkte oder der Endpunkt \(c\) oder beide Endpunkte in \(ab\) fielen, durch Herstellung der Verbindung längs der ganzen Linie \(ab\) oder längs des Theils \(cb\) oder des Theils \(cd\) derselben eine%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0026}{I}{10}\WHead{L}{10}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0026}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0026}{10}}%
zusammenhängende Fläche, welche durch einen Querschnitt aus \(A\) entstände, gegen die Voraussetzung.

Lehrsatz II. Wenn eine Fläche \(T\) durch \(n_1\)\WMark{*)}\PrintNote{R-0026-1}{10}{\WMark{*)}\, Unter einer Zerlegung durch mehrere Querschnitte ist stets eine successive zu verstehen, d. h. eine solche, wo die durch einen Querschnitt \textls{entstandene} Fläche durch einen neuen Querschnitt weiter zerlegt wird.} Querschnitte \(q_1\) in ein System \(T_1\) von \(m_1\) einfach zusammenhängenden Flächenstücken und durch \(n_2\) Querschnitte \(q_2\) in ein System \(T_2\) von \(m_2\) Flächenstücken zerfällt, so kann \(n_2 - m_2\) nicht \(> n_1 - m_1\) sein.

Jede Linie \(q_2\) bildet, wenn sie nicht ganz in das Querschnittsystem \(q_1\) fällt, zugleich einen oder mehrere Querschnitte \(q_2'\) der Fläche \(T_1\). Als Endpunkte der Querschnitte \(q_2'\) sind anzusehen:
\begin{itemize}
\item[1)] die \(2n_2\) Endpunkte der Querschnitte \(q_2\), ausgenommen, wenn ihre Enden mit einem Theil des Liniensystems \(q_1\) zusammenfallen,
\item[2)] jeder mittlere Punkt eines Querschnitts \(q_2\), in welchem er in einen mittlern Punkt einer Linie \(q_1\) eintritt, ausgenommen, wenn er sich schon in einer andern Linie \(q_1\) befindet, d. h. wenn ein Ende eines Querschnitts \(q_1\) mit ihm zusammenfällt.
\end{itemize}

Bezeichnet nun \(\mu\), wie oft Linien beider Systeme während ihres Laufes zusammentreffen oder auseinandergehen (wo also ein einzelner gemeinsamer Punkt doppelt zu rechnen ist), \(\nu_1\), wie oft ein Endstück der \(q_1\) mit einem mittlern Stücke der \(q_2\), \(\nu_2\), wie oft ein Endstück der \(q_2\) mit einem mittlern Stücke der \(q_1\), endlich \(\nu_3\), wie oft ein Endstück der \(q_1\) mit einem Endstücke der \(q_2\) zusammenfällt, so liefert Nr. 1 \(2n_2 - \nu_2 - \nu_3\), Nr. 2 \(\mu - \nu_1\) Endpunkte der Querschnitte \(q_2'\); beide Fälle zusammengenommen aber umfassen sämmtliche Endpunkte und jeden nur einmal, und die Anzahl dieser Querschnitte ist daher
\[
\frac{2n_2 - \nu_2 - \nu_3 + \mu - \nu_1}{2} = n_2 + s.
\]
\noindent Durch ganz ähnliche Schlüsse ergiebt sich die Anzahl der Querschnitte \(q_1'\) der Fläche \(T_2\), welche durch die Linien \(q_1\) gebildet werden,
\[
= \frac{2n_1 - \nu_1 - \nu_3 + \mu - \nu_2}{2},
\]
\noindent also \(= n_1 + s\). Die Fläche \(T_1\) wird nun offenbar durch die \(n_2 + s\) Querschnitte \(q_2'\) in dieselbe Fläche verwandelt, in welche \(T_2\) durch die \(n_1 + s\) Querschnitte \(q_1'\) zerfällt wird. Es besteht aber \(T_1\) aus \(m_1\) einfach zusammenhängenden Stücken und zerfällt daher nach Satz I durch \(n_2 + s\) Querschnitte in \(m_1 + n_2 + s\) Flächenstücke; folglich müsste, wäre \(m_2 < m_1 + n_2 - n_1\), die Zahl der Flächenstücke \(T_2\) durch \(n_1 + s\) Querschnitte um mehr als \(n_1 + s\) vermehrt werden, was ungereimt ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0027}{I}{11}\WHead{R}{11}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0027}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0027}{11}}%
Zufolge dieses Lehrsatzes ist, wenn die Anzahl der Querschnitte unbestimmt durch \(n\), die Anzahl der Stücke durch \(m\) bezeichnet wird, \(n - m\) für alle Zerlegungen einer Fläche in einfach zusammenhängende Stücke constant; denn betrachten wir irgend zwei bestimmte Zerlegungen durch \(n_1\) Querschnitte in \(m_1\) Stücke und durch \(n_2\) Querschnitte in \(m_2\) Stücke, so muss, wenn erstere einfach zusammenhängend sind, \(n_2 - m_2 \mathrel{\overline{<}} n_1 - m_1\), und wenn letztere einfach zusammenhängend sind, \(n_1 - m_1 \mathrel{\overline{<}} n_2 - m_2\), also wenn Beides zutrifft, \(n_2 - m_2 = n_1 - m_1\) sein.

Diese Zahl kann füglich mit dem Namen „Ordnung des Zusammenhangs“ einer Fläche belegt werden; sie wird

durch jeden Querschnitt um 1 erniedrigt --- nach der Definition ---,

durch eine von einem innern Punkte das Innere einfach bis zu einem Begrenzungspunkte oder einem frühern Schnittpunkte durchschneidende Linie nicht geändert und

durch einen innern allenthalben einfachen in zwei Punkten endenden Schnitt um 1 erhöht,

weil erstere durch Einen, letztere aber durch zwei Querschnitte in Einen Querschnitt verwandelt werden kann.

Endlich wird die Ordnung des Zusammenhangs einer aus mehreren Stücken bestehenden Fläche erhalten, wenn man die Ordnungen des Zusammenhangs dieser Stücke zu einander addirt.

Wir werden uns indess in der Folge meistens auf eine aus Einem Stücke bestehende Fläche beschränken, und uns für ihren Zusammenhang der kunstloseren Bezeichnung eines einfachen, zweifachen etc. bedienen, indem wir unter einer \(n\)fach zusammenhängenden Fläche eine solche verstehen, die durch \(n - 1\) Querschnitte in eine einfach zusammenhängende zerlegbar ist.

In Bezug auf die Abhängigkeit des Zusammenhangs der Begrenzung von dem Zusammenhang einer Fläche erhellt leicht:

1) Die Begrenzung einer einfach zusammenhängenden Fläche besteht nothwendig aus Einer in sich zurücklaufenden Linie.

Bestände die Begrenzung aus getrennten Stücken, so würde ein Querschnitt \(q\), der einen Punkt eines Stücks \(a\) mit einem Punkte eines andern \(b\) verbände, nur zusammenhängende Flächentheile von einander scheiden, da sich im Innern der Fläche längs \(a\) eine Linie von der einen Seite des Querschnitts \(q\) an die entgegengesetzte führen liesse; und folglich würde \(q\) die Fläche nicht zerstücken, gegen die Voraussetzung.

2) Durch jeden Querschnitt wird die Anzahl der Begrenzungsstücke entweder um 1 vermindert oder um 1 vermehrt.

Ein Querschnitt \(q\) verbindet entweder einen Punkt eines%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0028}{I}{12}\WHead{L}{12}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0028}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0028}{12}}%
Begrenzungsstücks \(a\) mit einem Punkte eines andern \(b\), --- in diesem Falle bilden alle diese Linien zusammengenommen in der Folge \(a\), \(q\), \(b\), \(q\) ein einziges in sich zurücklaufendes Stück der Begrenzung ---

oder er verbindet zwei Punkte eines Stücks der Begrenzung, --- in diesem Falle zerfällt dieses durch seine beiden Endpunkte in zwei Stücke, deren jedes mit dem Querschnitte zusammengenommen ein in sich zurücklaufendes Begrenzungsstück bildet ---

oder endlich, er endet in einem seiner früheren Punkte und kann betrachtet werden als zusammengesetzt aus einer in sich zurücklaufenden Linie \(o\) und einer andern \(l\), welche einen Punkt von \(o\) mit einem Punkte eines Begrenzungsstücks \(a\) verbindet, --- in welchem Falle \(o\) eines Theils, und \(a\), \(l\), \(o\), \(l\) andern Theils je ein in sich zurücklaufendes Begrenzungsstück bilden.

Es treten also entweder --- im erstern Falle --- an die Stelle zweier Ein, oder --- in den beiden letzteren Fällen --- an die Stelle Eines zwei Begrenzungsstücke, woraus unser Satz folgt.

Die Anzahl der Stücke, aus welchen die Begrenzung eines \(n\)fach zusammenhängenden Flächenstücks besteht, ist daher entweder \(= n\) oder um eine gerade Zahl kleiner.

Hieraus ziehen wir noch das Corollar:

Wenn die Anzahl der Begrenzungsstücke einer \(n\)fach zusammenhängenden Fläche \(= n\) ist, so zerfällt diese durch jeden überall einfachen im Innern in sich zurücklaufenden Schnitt in zwei getrennte Stücke.

Denn die Ordnung des Zusammenhangs wird dadurch nicht geändert, die Anzahl der Begrenzungsstücke um 2 vermehrt; die Fläche würde also, wenn sie eine zusammenhängende wäre, einen \(n\)fachen Zusammenhang und \(n + 2\) Begrenzungsstücke haben, was unmöglich ist.

\begin{center}
\RDest{hist-513}7.
\end{center}

Sind \(X\) und \(Y\) zwei in allen Punkten der über \(A\) ausgebreiteten Fläche \(T\) stetige Functionen von \(x\), \(y\), so ist das über alle Elemente \(dT\) dieser Fläche ausgedehnte Integral
\[
\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT = -\int(X\cos\xi + Y\cos\eta)\,ds,
\]
\noindent wenn in jedem Punkte der Begrenzung die Neigung einer auf sie nach Innen gezogenen Normale gegen die \(x\)-Axe durch \(\xi\), gegen die \(y\)-Axe durch \(\eta\) bezeichnet wird, und sich diese Integration auf sämmtliche Elemente \(ds\) der Begrenzungslinie erstreckt.

Um das Integral \(\displaystyle\int\frac{\partial X}{\partial x}\,dT\) zu transformiren, zerlegen wir den%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0029}{I}{13}\WHead{R}{13}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0029}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0029}{13}}%
von der Fläche \(T\) bedeckten Theil der Ebene \(A\) durch ein System der \(x\)-Axe paralleler Linien in Elementarstreifen, und zwar so, dass jeder Windungspunkt der Fläche \(T\) in eine dieser Linien fällt. Unter dieser Voraussetzung besteht der auf jeden derselben fallende Theil von \(T\) aus einem oder mehreren abgesondert verlaufenden trapezförmigen Stücken. Der Beitrag eines unbestimmten dieser Flächenstreifen, welcher aus der \(y\)-Axe das Element \(dy\) ausscheidet, zu dem Werthe von \(\displaystyle\int\frac{\partial X}{\partial x}\,dT\) wird dann offenbar \(\displaystyle = dy\int\frac{\partial X}{\partial x}\,dx\), wenn diese Integration durch diejenige oder diejenigen der Fläche \(T\) angehörigen geraden Linien ausgedehnt wird, welche auf eine durch einen Punkt von \(dy\) gehende Normale fallen. Sind nun die unteren Endpunkte derselben (d. h. welchen die kleinsten Werthe von \(x\) entsprechen) \(O_{,}\), \(O_{,,}\), \(O_{,,,}\), \Wdots{3}, die oberen \(O'\), \(O''\), \(O'''\), \Wdots{3} und bezeichnen wir mit \(X_{,}\), \(X_{,,}\), \Wdots{4} \(X'\), \(X''\), \Wdots{4} die Werthe von \(X\) in diesen Punkten, mit \(ds_{,}\), \(ds_{,,}\), \Wdots{4} \(ds'\), \(ds''\), \Wdots{4} die entsprechenden von dem Flächenstreifen aus der Begrenzung ausgeschiedenen Elemente, mit \(\xi_{,}\), \(\xi_{,,}\), \Wdots{4} \(\xi'\), \(\xi''\), \Wdots{4} die Werthe von \(\xi\) an diesen Elementen, so wird
\[
\begin{aligned}
\int\frac{\partial X}{\partial x}\,dx = {}&-X_{,} - X_{,,} - X_{,,,}\;\Wdots{4}\\
&+X' + X'' + X'''\;\Wdots{4}
\end{aligned}
\]
\noindent Die Winkel \(\xi\) werden offenbar spitz an den unteren, stumpf an den oberen Endpunkten, und es wird daher
\[
\begin{aligned}
dy &= \phantom{-}\cos\xi_{,}\,ds_{,} = \phantom{-}\cos\xi_{,,}\,ds_{,,}\;\Wdots{4}\\
&= -\cos\xi'\,ds' = -\cos\xi''\,ds''\;\Wdots{4}
\end{aligned}
\]
\noindent Durch Substitution dieser Werthe ergiebt sich
\[
dy\int\frac{\partial X}{\partial x}\,dx = -\Wsum X\cos\xi\,ds,
\]
\noindent wo sich die Summation auf alle Begrenzungselemente bezieht, welche in der \(y\)-Axe \(dy\) zur Projection haben.

Durch Integration über sämmtliche in Betracht kommende \(dy\) werden offenbar sämmtliche Elemente der Fläche \(T\) und sämmtliche Elemente der Begrenzung erschöpft, und man erhält daher, in diesem Umfange genommen,
\[
\int\frac{\partial X}{\partial x}\,dT = -\int X\cos\xi\,ds.
\]
\noindent Durch ganz ähnliche Schlüsse findet man
\[
\int\frac{\partial Y}{\partial y}\,dT = -\int Y\cos\eta\,ds
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0030}{I}{14}\WHead{L}{14}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0030}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0030}{14}}%
\noindent und folglich
\[
\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT = -\int(X\cos\xi + Y\cos\eta)\,ds,\ \text{w. z. b. w.}
\]

\begin{center}
\RDest{hist-567}8.
\end{center}

Bezeichnen wir in der Begrenzungslinie, von einem festen Anfangspunkte aus in einer bestimmten später festzusetzenden Richtung gerechnet, die Länge derselben bis zu einem unbestimmten Punkte \(O_{o}\) durch \(s\), und in der in diesem Punkte \(O_{o}\) errichteten Normalen die Entfernung eines unbestimmten Punktes \(O\) von demselben und zwar nach Innen zu als positiv betrachtet durch \(p\), so können offenbar die Werthe von \(x\) und \(y\) im Punkte \(O\) als Functionen von \(s\) und \(p\) angesehen werden, und es werden dann in den Punkten der Begrenzungslinie die partiellen Differentialquotienten
\[
\frac{\partial x}{\partial p} = \cos\xi,\quad \frac{\partial y}{\partial p} = \cos\eta,\quad \frac{\partial x}{\partial s} = \pm\cos\eta,\quad \frac{\partial y}{\partial s} = \mp\cos\xi,
\]
\noindent wo die oberen Zeichen gelten, wenn die Richtung, in welcher die Grösse \(s\) als wachsend betrachtet wird, mit \(p\) einen gleichen Winkel einschliesst, wie die \(x\)-Axe mit der \(y\)-Axe, wenn einen entgegengesetzten, die unteren. Wir werden diese Richtung in allen Theilen der Begrenzung so annehmen, dass
\[
\frac{\partial x}{\partial s} = \frac{\partial y}{\partial p}\quad\text{und folglich}\quad\frac{\partial y}{\partial s} = -\frac{\partial x}{\partial p}
\]
\noindent ist, was die Allgemeinheit unserer Resultate im Wesentlichen nicht beeinträchtigt.

Offenbar können wir diese Bestimmungen auch auf Linien im Innern von \(T\) ausdehnen; nur haben wir hier zur Bestimmung der Vorzeichen von \(dp\) und \(ds\), wenn deren gegenseitige Abhängigkeit wie dort festgesetzt wird, noch eine Angabe hinzuzufügen, welche entweder das Vorzeichen von \(dp\) oder von \(ds\) festsetzt; und zwar werden wir bei einer in sich zurücklaufenden Linie angeben, von welchem der durch sie geschiedenen Flächentheile sie als Begrenzung gelten solle, wodurch das Vorzeichen von \(dp\) bestimmt wird, bei einer nicht in sich zurücklaufenden aber ihren Anfangspunkt, d. h. den Endpunkt, wo \(s\) den kleinsten Werth annimmt.

Die Einführung der für \(\cos\xi\) und \(\cos\eta\) erhaltenen Werthe in die im vorigen Art. bewiesene Gleichung giebt, in demselben Umfange wie dort genommen,
\[
\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT = -\int\Bigl(X\frac{\partial x}{\partial p} + Y\frac{\partial y}{\partial p}\Bigr)\,ds = \int\Bigl(X\frac{\partial y}{\partial s} - Y\frac{\partial x}{\partial s}\Bigr)\,ds.
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0031}{I}{15}\WHead{R}{15}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0031}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0031}{15}}%
\begin{center}\RDest{hist-593}9.\end{center}

Durch Anwendung des Satzes am Schlusse des vorigen Art. auf den Fall, wo in allen Theilen der Fläche
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0
\]
\noindent ist, erhalten wir folgende Sätze:

I. Sind \(X\) und \(Y\) zwei in allen Punkten von \(T\) endliche und stetige und der Gleichung
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0
\]
\noindent genügende Functionen, so ist, durch die ganze Begrenzung von \(T\) ausgedehnt,
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds=0.
\]

Denkt man sich eine beliebige über \(A\) ausgestreckte Fläche \(T_1\) in zwei Stücke \(T_2\) und \(T_3\) auf beliebige Art zerfällt, so kann das Integral
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
\noindent in Bezug auf die Begrenzung von \(T_2\) betrachtet werden als die Differenz der Integrale in Bezug auf die Begrenzung von \(T_1\) und in Bezug auf die Begrenzung von \(T_3\), indem, wo \(T_3\) sich bis zur Begrenzung von \(T_1\) erstreckt, beide Integrale sich aufheben, alle übrigen Elemente aber einem Elemente der Begrenzung von \(T_2\) entsprechen.

Mittelst dieser Umformung ergiebt sich aus I.:

II. Der Werth des Integrals
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds\,,
\]
\noindent durch die ganze Begrenzung einer über \(A\) ausgebreiteten Fläche erstreckt, bleibt bei beliebiger Erweiterung oder Verengerung derselben constant, wenn nur dadurch keine Flächentheile ein- oder austreten, innerhalb welcher die Voraussetzungen des Satzes I. nicht erfüllt sind.

Wenn die Functionen \(X\), \(Y\) zwar in jedem Theile der Fläche \(T\) der vorgeschriebenen Differentialgleichung genügen, aber in einzelnen Linien oder Punkten mit einer Unstetigkeit behaftet sind, so kann man jede solche Linie und jeden solchen Punkt mit einem beliebig kleinen Flächentheil als Hülle umgeben und erhält dann durch Anwendung des Satzes II.:%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0032}{I}{16}\WHead{L}{16}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0032}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0032}{16}}%
III. Das Integral
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
\noindent in Bezug auf die ganze Begrenzung von \(T\) ist gleich der Summe der Integrale
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
\noindent in Bezug auf die Umgrenzungen aller Unstetigkeitsstellen, und zwar behält in Bezug auf jede einzelne dieser Stellen das Integral denselben Werth, in wie enge Grenzen man sie auch einschliessen möge.

Dieser Werth ist für einen blossen Unstetigkeitspunkt nothwendig gleich Null, wenn mit der Entfernung \(\varrho\) des Punktes \(O\) von demselben zugleich \(\varrho X\) und \(\varrho Y\) unendlich klein werden; denn führt man in Bezug auf einen solchen Punkt als Anfangspunkt und eine beliebige Anfangsrichtung Polarcoordinaten \(\varrho\), \(\varphi\) ein und wählt zur Umgrenzung einen um denselben mit dem Radius \(\varrho\) beschriebenen Kreis, so wird das auf ihn bezügliche Integral durch
\[
\int\limits_0^{2\pi}\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,\varrho\,d\varphi
\]
\noindent ausgedrückt und kann folglich nicht einen von Null verschiedenen Werth \(\varkappa\) haben, weil, was auch \(\varkappa\) sei, \(\varrho\) immer so klein angenommen werden kann, dass abgesehen vom Zeichen \(\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,\varrho\) für jeden Werth von \(\varphi\) kleiner als \(\frac{\varkappa}{2\pi}\) und folglich
\[
\int\limits_0^{2\pi}\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,\varrho\,d\varphi<\varkappa
\]
\noindent wird.

IV. Ist in einer einfach zusammenhängenden über \(A\) ausgebreiteten Fläche für jeden Flächentheil das durch dessen ganze Begrenzung erstreckte Integral
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
\noindent oder
\[
\int\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds=0\,,
\]
\noindent so erhält für irgend zwei feste Punkte \(O_0\) und \(O\) dies Integral in Bezug auf alle von \(O_0\) in derselben nach \(O\) gehende Linien denselben Werth.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0033}{I}{17}\WHead{R}{17}{der Functionen einer veränderlichen complexen Grösse.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{2}}%
\Folio{R-0033}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0033}{17}}%
Je zwei die Punkte \(O_0\) und \(O\) verbindende Linien \(s_1\) und \(s_2\) bilden zusammengenommen eine in sich zurücklaufende Linie \(s_3\). Diese Linie besitzt entweder selbst die Eigenschaft, keinen Punkt mehrfach zu durchschneiden, oder man kann sie in mehrere allenthalben einfache in sich zurücklaufende Linien zerlegen, indem man von einem beliebigen Punkte aus dieselbe durchlaufend jedesmal, wenn man zu einem frühern Punkte zurückgelangt, den inzwischen durchlaufenen Theil ausscheidet und den folgenden als unmittelbare Fortsetzung des vorhergehenden betrachtet. Jede solche Linie aber zerlegt die Fläche in eine einfach und eine zweifach zusammenhängende; sie bildet daher nothwendig von Einem dieser Stücke die ganze Begrenzung, und das durch sie erstreckte Integral
\[
\int\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds
\]
\noindent wird also der Voraussetzung nach \(=0\). Dasselbe gilt folglich auch von dem durch die ganze Linie \(s_3\) erstreckten Integrale, wenn die Grösse \(s\) überall in derselben Richtung als wachsend betrachtet wird; es müssen daher die durch die Linien \(s_1\) und \(s_2\) erstreckten Integrale, wenn diese Richtung ungeändert bleibt, d.\ h. in einer derselben von \(O_0\) nach \(O\) und in der andern von \(O\) nach \(O_0\) geht, einander aufheben, also, wenn sie in letzterer geändert wird, gleich werden.

Hat man nun irgend eine beliebige Fläche \(T\), in welcher, allgemein zu reden,
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0
\]
\noindent ist, so schliesse man zunächst, wenn nöthig, die Unstetigkeitsstellen aus, so dass im übrigen Flächenstücke für jeden Flächentheil
\[
\int\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds=0
\]
\noindent ist, und zerlege dieses durch Querschnitte in eine einfach zusammenhängende Fläche \(T^*\). Für jede im Innern von \(T^*\) von einem Punkte \(O_0\) nach einem andern \(O\) gehende Linie hat dann unser Integral denselben Werth; dieser Werth, für den zur Abkürzung die Bezeichnung
\[
\int\limits_{O_0}^{O}\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds
\]
\noindent gestattet sein möge, ist daher, \(O_0\) als fest, \(O\) als beweglich gedacht, für jede Lage von \(O\), abgesehen vom Laufe der Verbindungslinie ein bestimmter, und kann folglich als Function von \(x\), \(y\) betrachtet werden. Die Aenderung dieser Function wird für eine Verrückung von \(O\) längs eines beliebigen Linienelements \(ds\) durch%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0034}{I}{18}\WHead{L}{18}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0034}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0034}{18}}%
\[
\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds
\]
\noindent ausgedrückt, ist in \(T^*\) überall stetig und längs eines Querschnitts von \(T\) zu beiden Seiten gleich;

V. das Integral
\[
Z=\int\limits_{O_0}^{O}\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds
\]
\noindent bildet daher, \(O_0\) als fest gedacht, eine Function von \(x\), \(y\), welche in \(T^*\) überall sich stetig, beim Ueberschreiten der Querschnitte von \(T\) aber um eine längs derselben von einem Zweigpunkte zum andern constante Grösse ändert, und von welcher der partielle Differentialquotient
\[
\frac{\partial Z}{\partial x}=Y,\quad\frac{\partial Z}{\partial y}=-X
\]
\noindent ist.

Die Aenderungen beim Ueberschreiten der Querschnitte sind von einer der Zahl der Querschnitte gleichen Anzahl von einander unabhängiger Grössen abhängig; denn wenn man das Querschnittsystem rückwärts --- die späteren Theile zuerst --- durchläuft, so ist diese Aenderung überall bestimmt, wenn ihr Werth beim Beginn jedes Querschnitts gegeben wird; letztere Werthe aber sind von einander unabhängig. \WMark{(\textsuperscript{3})}

\begin{center}\RDest{hist-705}10.\end{center}

Setzt man für die bisher durch \(X\) bezeichnete Function
\[
u\frac{\partial u'}{\partial x}-u'\frac{\partial u}{\partial x}\quad\text{und}\quad u\frac{\partial u'}{\partial y}-u'\frac{\partial u}{\partial y}
\]
\noindent für \(Y\), so wird
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=u\Bigl(\frac{\partial^2u'}{\partial x^2}+\frac{\partial^2u'}{\partial y^2}\Bigr)-u'\Bigl(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}\Bigr),
\]
\noindent wenn also die Functionen \(u\) und \(u'\) den Gleichungen
\[
\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0,\quad\frac{\partial^2u'}{\partial x^2}+\frac{\partial^2u'}{\partial y^2}=0
\]
\noindent genügen, so wird
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0,
\]
\noindent und es finden auf den Ausdruck
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds,
\]
\noindent welcher%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0035}{I}{19}\WHead{R}{19}{der Functionen einer veränderlichen complexen Grösse.}\WSig{}{2*}}%
\Folio{R-0035}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0035}{19}}%
\[ =\int\left(u\frac{\partial u'}{\partial p} - u'\frac{\partial u}{\partial p}\right) ds \]
\noindent wird, die Sätze des vorigen Art. Anwendung.

Machen wir nun in Bezug auf die Function \(u\) die Voraussetzung, dass sie nebst ihren ersten Differentialquotienten etwaige Unstetigkeiten jedenfalls nicht längs einer Linie erleidet, und für jeden Unstetigkeitspunkt zugleich mit der Entfernung \(\varrho\) des Punktes \(O\) von demselben \(\varrho\,\frac{\partial u}{\partial x}\) und \(\varrho\,\frac{\partial u}{\partial y}\) unendlich klein werden, so können die Unstetigkeiten von \(u\) in Folge der Bemerkung zu III. des vorigen Art. ganz unberücksichtigt bleiben.

Denn alsdann kann man in jeder von einem Unstetigkeitspunkte ausgehenden geraden Linie einen Werth \(R\) von \(\varrho\) so annehmen, dass
\[ \varrho\,\frac{\partial u}{\partial\varrho} = \varrho\,\frac{\partial u}{\partial x}\,\frac{\partial x}{\partial\varrho} + \varrho\,\frac{\partial u}{\partial y}\,\frac{\partial y}{\partial\varrho} \]
\noindent unterhalb desselben immer endlich bleibt, und bezeichnet \(U\) den Werth von \(u\) für \(\varrho = R\), \(M\) abgesehen vom Zeichen den grössten Werth der Function \(\varrho\,\frac{\partial u}{\partial\varrho}\) in jenem Intervall, so wird, in derselben Bedeutung genommen, stets \(u - U < M(\log\varrho - \log R)\) sein, folglich \(\varrho\,(u - U)\) und also auch \(\varrho u\) mit \(\varrho\) zugleich unendlich klein werden; dasselbe gilt aber der Voraussetzung nach von \(\varrho\,\frac{\partial u}{\partial x}\) und \(\varrho\,\frac{\partial u}{\partial y}\) und folglich wenn \(u'\) keiner Unstetigkeit unterliegt, auch von
\[ \varrho\left(u\frac{\partial u'}{\partial x} - u'\frac{\partial u}{\partial x}\right)\ \text{ und }\ \varrho\left(u\frac{\partial u'}{\partial y} - u'\frac{\partial u}{\partial y}\right); \]
\noindent der im vorigen Art. erörterte Fall tritt hier also ein.

Wir nehmen nun ferner an, dass die den Ort des Punktes \(O\) bildende Fläche \(T\) allenthalben einfach über \(A\) ausgebreitet sei, und denken uns in derselben einen beliebigen festen Punkt \(O_{o}\), wo \(u, x, y\) die Werthe \(u_{o}\), \(x_{o}\), \(y_{o}\) erhalten. Die Grösse
\[ \tfrac{1}{2}\log\bigl((x - x_{o})^{2} + (y - y_{o})^{2}\bigr) = \log r, \]
\noindent als Function von \(x\), \(y\) betrachtet, hat alsdann die Eigenschaft, dass
\[ \frac{\partial^{2}\log r}{\partial x^{2}} + \frac{\partial^{2}\log r}{\partial y^{2}} = 0 \]
\noindent wird, und ist nur für \(x = x_{o}\), \(y = y_{o}\), also in unserm Falle nur für Einen Punkt der Fläche \(T\) mit einer Unstetigkeit behaftet.

Es wird daher nach Art. 9, III., wenn wir \(\log r\) für \(u'\) setzen,
\[ \int\left(u\frac{\partial\log r}{\partial p} - \log r\,\frac{\partial u}{\partial p}\right) ds \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0036}{I}{20}\WHead{L}{20}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0036}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0036}{20}}%
\noindent in Bezug auf die ganze Begrenzung von \(T\) gleich diesem Integrale in Bezug auf eine beliebige Umgrenzung des Punktes \(O_{o}\) und also, wenn wir dazu die Peripherie eines Kreises, wo \(r\) einen constanten Werth hat, wählen und von einem ihrer Punkte in einer beliebigen festen Richtung den Bogen bis \(O\) in Theilen des Halbmessers durch \(\varphi\) bezeichnen, gleich
\[ -\int\limits_{0}^{2\pi}u\,\frac{\partial\log r}{\partial r}\,r\,d\varphi - \log r\int\frac{\partial u}{\partial p}\,ds, \]
\noindent oder da (\textsuperscript{4})
\[ \int\frac{\partial u}{\partial p}\,ds = 0\ \text{ist},\quad = -\int\limits_{0}^{2\pi}u\,d\varphi, \]
\noindent welcher Werth, wenn \(u\) im Punkte \(O_{o}\) stetig ist, für ein unendlich kleines \(r\) in \(-u_{o}2\pi\) übergeht.

Unter den in Bezug auf \(u\) und \(T\) gemachten Voraussetzungen haben wir daher für einen beliebigen Punkt \(O_{o}\) im Innern der Fläche, in welchem \(u\) stetig ist,
\[ u_{o} = \frac{1}{2\pi}\int\left(\log r\,\frac{\partial u}{\partial p} - u\,\frac{\partial\log r}{\partial p}\right) ds \]
\noindent in Bezug auf die ganze Begrenzung derselben und
\[ = \frac{1}{2\pi}\int\limits_{0}^{2\pi}u\,d\varphi \]
\noindent in Bezug auf einen um \(O_{o}\) beschriebenen Kreis. Aus dem ersten dieser Ausdrücke ziehen wir folgenden

\textls{Lehrsatz}. Wenn eine Function \(u\) innerhalb einer die Ebene \(A\) allenthalben einfach bedeckenden Fläche \(T\), allgemein zu reden, der Differentialgleichung
\[ \frac{\partial^{2}u}{\partial x^{2}} + \frac{\partial^{2}u}{\partial y^{2}} = 0 \]
\noindent genügt und zwar so, dass

1) die Punkte, in welchen diese Differentialgleichung nicht erfüllt ist, keinen Flächentheil,

2) die Punkte, in welchen \(u\), \(\frac{\partial u}{\partial x}\), \(\frac{\partial u}{\partial y}\) unstetig werden, keine Linie stetig erfüllen,

3) für jeden Unstetigkeitspunkt zugleich mit der Entfernung \(\varrho\) des Punktes \(O\) von demselben die Grössen \(\varrho\,\frac{\partial u}{\partial x}\), \(\varrho\,\frac{\partial u}{\partial y}\) unendlich klein werden und%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0037}{I}{21}\WHead{R}{21}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0037}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0037}{21}}%
4) bei \(u\) eine durch Abänderung ihres Werthes in einzelnen Punkten hebbare Unstetigkeit ausgeschlossen ist,

\noindent so ist sie nothwendig nebst allen ihren Differentialquotienten für alle Punkte im Innern dieser Fläche endlich und stetig.

In der That, betrachten wir den Punkt \(O_{o}\) als beweglich, so ändern sich in dem Ausdrucke
\[ \int\left(\log r\,\frac{\partial u}{\partial p} - u\,\frac{\partial\log r}{\partial p}\right) ds \]
\noindent nur die Werthe \(\log r\), \(\frac{\partial\log r}{\partial x}\), \(\frac{\partial\log r}{\partial y}\cdot\) Diese Grössen aber sind für jedes Element der Begrenzung, so lange \(O_{o}\) im Innern von \(T\) bleibt, nebst allen ihren Differentialquotienten endliche und stetige Functionen von \(x_{o}\), \(y_{o}\), da die Differentialquotienten durch gebrochene rationale Functionen dieser Grössen ausgedrückt werden, die nur Potenzen von \(r\) im Nenner enthalten. Dasselbe gilt daher auch für den Werth unsres Integrals und folglich für die Function \(u_{o}\). Denn diese könnte unter den früheren Voraussetzungen nur in einzelnen Punkten, indem sie unstetig würde, einen davon verschiedenen Werth haben, welche Möglichkeit durch die Voraussetzung 4) unsers Lehrsatzes wegfällt.

\begin{center}\RDest{hist-791}11.\end{center}

Unter denselben Voraussetzungen in Bezug auf \(u\) und \(T\), wie am Schlusse des vorigen Art., haben wir folgende Sätze:

I. Wenn längs einer Linie \(u = 0\) und \(\frac{\partial u}{\partial p} = 0\) ist, so ist \(u\) überall \(= 0\).

Wir beweisen zunächst, dass eine Linie \(\lambda\), wo \(u = 0\) und \(\frac{\partial u}{\partial p} = 0\) ist, nicht die Begrenzung eines Flächentheils \(a\), wo \(u\) positiv ist, bilden könne.

Gesetzt, dies fände statt, so scheide man aus \(a\) ein Stück aus, welches eines Theils durch \(\lambda\), andern Theils durch eine Kreislinie begrenzt wird und den Mittelpunkt \(O_{o}\) dieses Kreises nicht enthält, welche Construction allemal möglich ist. Man hat dann, wenn man die Polarcoordinaten von \(O\) in Bezug auf \(O_{o}\) durch \(r\), \(\varphi\) bezeichnet, durch die ganze Begrenzung dieses Stücks ausgedehnt
\[ \int\log r\,\frac{\partial u}{\partial p}\,ds - \int u\,\frac{\partial\log r}{\partial p}\,ds = 0, \]
\noindent also in Folge der Annahme auch für den ganzen ihr angehörigen Kreisbogen
\[ \int u\,d\varphi + \log r\int\frac{\partial u}{\partial p}\,ds = 0, \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0038}{I}{22}\WHead{L}{22}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0038}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0038}{22}}%
\noindent oder da
\[ \int\frac{\partial u}{\partial p}\,ds = 0 \]
\noindent ist,
\[ \int u\,d\varphi = 0, \]
\noindent was mit der Voraussetzung, dass \(u\) im Innern von \(a\) positiv sei, unverträglich ist.

Auf ähnliche Art wird bewiesen, dass die Gleichungen \(u = 0\) und \(\frac{\partial u}{\partial p} = 0\) nicht in einem Begrenzungstheile eines Flächenstücks \(b\), wo \(u\) negativ ist, stattfinden können.

Wenn nun in der Fläche \(T\) in einer Linie \(u = 0\) und \(\frac{\partial u}{\partial p} = 0\) ist und in irgend einem Theile derselben \(u\) von Null verschieden wäre, so müsste ein solcher Flächentheil offenbar entweder durch diese Linie selbst oder durch einen Flächentheil, wo \(u = 0\) wäre, also jedenfalls durch eine Linie wo \(u\) und \(\frac{\partial u}{\partial p} = 0\) wäre, begrenzt werden, was nothwendig auf eine der vorhin widerlegten Annahmen führt.

II. Wenn der Werth von \(u\) und \(\frac{\partial u}{\partial p}\) längs einer Linie gegeben ist, so ist \(u\) dadurch in allen Theilen von \(T\) bestimmt.

Sind \(u_{1}\) und \(u_{2}\) irgend zwei bestimmte Functionen, welche den der Function \(u\) auferlegten Bedingungen genügen, so gilt dies auch, wie sich durch Substitution in diese Bedingungen sofort ergiebt, für ihre Differenz \(u_{1} - u_{2}\). Stimmten nun \(u_{1}\) und \(u_{2}\) längs einer Linie nebst ihren ersten Differentialquotienten nach \(p\) überein, in einem andern Flächentheile aber nicht, so würden längs dieser Linie \(u_{1} - u_{2} = 0\) und \(\frac{\partial(u_{1} - u_{2})}{\partial p} = 0\) sein, ohne überall \(= 0\) zu sein, dem Satze I. zuwider.

III. Die Punkte im Innern von \(T\), wo \(u\) einen constanten Werth hat, bilden, wenn \(u\) nicht überall constant ist, nothwendig Linien, welche Flächentheile, wo \(u\) grösser ist, von Flächentheilen, wo \(u\) kleiner ist, scheiden.

Dieser Satz ist aus folgenden zusammengesetzt:

\(u\) kann nicht in einem Punkte im Innern von \(T\) ein Minimum oder ein Maximum haben;

\(u\) kann nicht \textls{nur} in einem Theile der Fläche constant sein;

die Linien, in denen \(u = a\) ist, können nicht beiderseits Flächentheile begrenzen, wo \(u - a\) dasselbe Zeichen hat;%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0039}{I}{23}\WHead{R}{23}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0039}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0039}{23}}%
Sätze, deren Gegentheil, wie leicht zu sehen, allemal eine Verletzung der im vorigen Art. bewiesenen Gleichung
\[ u_0 = \frac{1}{2\pi}\int\limits_0^{2\pi} u\,d\varphi \]
\noindent oder
\[ \int\limits_0^{2\pi}(u - u_0)\,d\varphi = 0 \]
\noindent herbeiführen müsste und folglich unmöglich ist.

\begin{center}\RDest{hist-842}12.\end{center}

Wir wenden uns jetzt zurück zur Betrachtung einer veränderlichen complexen Grösse \(w = u + vi\), welche, allgemein zu reden (d. h. ohne eine Ausnahme in einzelnen Linien und Punkten auszuschliessen), für jeden Punkt \(O\) der Fläche \(T\) Einen bestimmten mit der Lage desselben stetig und den Gleichungen
\[ \frac{\partial u}{\partial x} = \frac{\partial v}{\partial y},\ \ \frac{\partial u}{\partial y} = - \frac{\partial v}{\partial x} \]
\noindent gemäss sich ändernden Werth hat, und bezeichnen diese Eigenschaft von \(w\) nach dem früher Festgestellten dadurch, dass wir \(w\) eine Function von \(z = x + yi\) nennen. Zur Vereinfachung des Folgenden setzen wir dabei im Voraus fest, dass bei einer Function von \(z\) eine durch Abänderung ihres Werthes in einem einzelnen Punkte hebbare Unstetigkeit nicht vorkommen solle.

Der Fläche \(T\) wird vorerst ein einfacher Zusammenhang und eine allenthalben einfache Ausbreitung über die Ebene \(A\) beigelegt.

\textls{Lehrsatz}. Wenn eine Function \(w\) von \(z\) eine Unterbrechung der Stetigkeit jedenfalls nicht längs einer Linie erleidet und ferner für jeden beliebigen Punkt \(O'\) der Fläche, wo \(z = z'\) sei, \(w(z - z')\) mit unendlicher Annäherung des Punktes \(O\) unendlich klein wird, so ist sie nothwendig nebst allen ihren Differentialquotienten in allen Punkten im Innern der Fläche endlich und stetig.

Die über die Veränderungen der Grösse \(w\) gemachten Voraussetzungen zerfallen, wenn \(z - z' = \varrho e^{\varphi i}\) gesetzt wird, für \(u\) und \(v\) in die folgenden:
\[ \text{1)}\quad \frac{\partial u}{\partial x} - \frac{\partial v}{\partial y} = 0 \]
\noindent und
\[ \text{2)}\quad \frac{\partial u}{\partial y} + \frac{\partial v}{\partial x} = 0 \]
\noindent für jeden Theil der Fläche \(T\);%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0040}{I}{24}\WHead{L}{24}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0040}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0040}{24}}%
3) die Functionen \(u\) und \(v\) sind nicht längs einer Linie unstetig;

4) für jeden Punkt \(O'\) werden mit der Entfernung \(\varrho\) des Punktes \(O\) von demselben \(\varrho u\) und \(\varrho v\) unendlich klein;

5) für die Functionen \(u\) und \(v\) sind Unstetigkeiten, die durch Abänderung ihres Werthes in einzelnen Punkten gehoben werden könnten, ausgeschlossen.

In Folge der Voraussetzungen 2), 3), 4) ist für jeden Theil der Fläche \(T\) das über dessen ganze Begrenzung ausgedehnte Integral
\[ \int\Bigl(u\,\frac{\partial x}{\partial s} - v\,\frac{\partial y}{\partial s}\Bigr)\,ds \]
\noindent nach Art. 9, III.~\(= 0\) und das Integral
\[ \int\limits_{O_o}^{O}\Bigl(u\,\frac{\partial x}{\partial s} - v\,\frac{\partial y}{\partial s}\Bigr)\,ds \]
\noindent erhält daher (nach Art. 9, IV.) durch jede von \(O_o\) nach \(O\) gehende Linie erstreckt denselben Werth und bildet, \(O_o\) als fest gedacht, eine bis auf einzelne Punkte nothwendig stetige Function \(U\) von \(x\), \(y\), von welcher (und zwar nach 5) in jedem Punkte) der Differentialquotient \(\frac{\partial U}{\partial x} = u\) und \(\frac{\partial U}{\partial y} = - v\) ist. Durch Substitution dieser Werthe für \(u\) und \(v\) aber gehen die Voraussetzungen 1), 3), 4), in die Bedingungen des Lehrsatzes am Schlusse des Art. 10 über. Die Function \(U\) ist daher nebst allen ihren Differentialquotienten in allen Punkten von \(T\) endlich und stetig und dasselbe gilt folglich auch von der complexen Function \(w = \frac{\partial U}{\partial x} - \frac{\partial U}{\partial y}\,i\) und ihren nach \(z\) genommenen Differentialquotienten.

\begin{center}\RDest{hist-874}13.\end{center}

Es soll jetzt untersucht werden, was eintritt, wenn wir unter Beibehaltung der sonstigen Voraussetzungen des Art. 12 annehmen, dass für einen bestimmten Punkt \(O'\) im Innern der Fläche \((z - z')\,w = \varrho e^{\varphi i}\,w\) bei unendlicher Annäherung des Punktes \(O\) nicht mehr unendlich klein wird. In diesem Falle wird also \(w\) bei unendlicher Annäherung des Punktes \(O\) an \(O'\) unendlich gross, und wir nehmen an, dass, wenn die Grösse \(w\) nicht mit \(\frac{1}{\varrho}\) von gleicher Ordnung bleibt, d. h. der Quotient beider sich einer endlichen Grenze nähert, wenigstens die Ordnungen beider Grössen in einem endlichen Verhältnisse zu einander stehen, so dass sich eine Potenz von \(\varrho\) angeben lässt, deren Product in \(w\) für ein unendlich kleines \(\varrho\) entweder unendlich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0041}{I}{25}\WHead{R}{25}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0041}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0041}{25}}%
klein wird oder endlich bleibt. Ist \(\mu\) der Exponent einer solchen Potenz und \(n\) die nächst grössere ganze Zahl, so wird die Grösse \((z - z')^n\,w = \varrho^n\,e^{n\varphi i}\,w\) mit \(\varrho\) unendlich klein, und es ist daher \((z - z')^{n-1}\,w\) eine Function von \(z\) (da \(\frac{d(z - z')^{n-1}\,w}{dz}\) von \(dz\) unabhängig ist), welche in diesem Theile der Fläche den Voraussetzungen des Art. 12 genügt und folglich im Punkte \(O'\) endlich und stetig ist. Bezeichnen wir ihren Werth im Punkte \(O'\) mit \(a_{n-1}\), so ist \((z - z')^{n-1}\,w - a_{n-1}\) eine Function, die in diesem Punkte stetig und \(= 0\) ist und folglich mit \(\varrho\) unendlich klein wird, woraus man nach Artikel 12 schliesst, dass \((z - z')^{n-2}\,w - \frac{a_{n-1}}{z - z'}\) eine im Punkte \(O'\) stetige Function ist. Durch Fortsetzung dieses Verfahrens wird offenbar \(w\) mittelst Subtraction eines Ausdruckes von der Form
\[ \frac{a_1}{z - z'} + \frac{a_2}{(z - z')^2} + \Wcdots{4} + \frac{a_{n-1}}{(z - z')^{n-1}} \]
\noindent in eine Function verwandelt, welche im Punkte \(O'\) endlich und stetig bleibt.

Wenn daher unter den Voraussetzungen des Art. 12 die Aenderung eintritt, dass bei unendlicher Annäherung von \(O\) an einen Punkt \(O'\) im Innern der Fläche \(T\) die Function \(w\) unendlich gross wird, so ist die Ordnung dieses unendlich Grossen (eine im verkehrten Verhältnisse der Entfernung wachsende Grösse als ein unendlich Grosses erster Ordnung betrachtet) wenn sie endlich ist, nothwendig eine ganze Zahl; und ist diese Zahl \(= m\), so kann die Function \(w\) durch Hinzufügung einer Function, welche \(2m\) willkürliche Constanten enthält, in eine in diesem Punkte \(O'\) stetige verwandelt werden.

{\small \textls{Anm.} Wir betrachten eine Function als Eine willkürliche Constante enthaltend, wenn die möglichen Arten, sie zu bestimmen, ein stetiges Gebiet von Einer Dimension umfassen.\par}

\begin{center}\RDest{hist-890}14.\end{center}

Die im Art. 12 und 13 in Bezug auf die Fläche \(T\) gemachten Beschränkungen sind für die Gültigkeit der gewonnenen Resultate nicht wesentlich. Offenbar kann man jeden Punkt im Innern einer beliebigen Fläche mit einem Stücke derselben umgeben, welches die dort vorausgesetzten Eigenschaften besitzt, mit alleiniger Ausnahme des Falles, wo dieser Punkt ein Windungspunkt der Fläche ist.

Um diesen Fall zu untersuchen, denken wir uns die Fläche \(T\) oder ein beliebiges Stück derselben, welches einen Windungspunkt \((n - 1)\)ter Ordnung \(O'\), wo \(z = z' = x' + y'i\) sei, enthält, mittelst der Function%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0042}{I}{26}\WHead{L}{26}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0042}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0042}{26}}%
\(\zeta = (z - z')^{\frac{1}{n}}\) auf einer andern Ebene \(\varLambda\) abgebildet, d. h. wir denken uns den Werth der Function \(\zeta = \xi + \eta i\) im Punkte \(O\) durch einen Punkt \(\varTheta\), dessen rechtwinklige Coordinaten \(\xi\), \(\eta\) sind, in dieser Ebene vertreten, und betrachten \(\varTheta\) als Bild des Punktes \(O\). Auf diesem Wege erhält man als Abbildung dieses Theils der Fläche \(T\) eine zusammenhängende über \(\varLambda\) ausgebreitete Fläche, die im Punkte \(\varTheta'\), dem Bilde des Punktes \(O'\), keinen Windungspunkt hat, wie sogleich gezeigt werden soll.

Zur Fixirung der Vorstellungen denke man sich um den Punkt \(O\)\Sic{2} in der Ebene \(A\) mit dem Halbmesser \(R\) einen Kreis beschrieben und parallel mit der \(x\)-Axe einen Durchmesser gezogen, wo also \(z - z'\) reelle Werthe annehmen wird. Das durch diesen Kreis ausgeschiedene den Windungspunkt umgebende Stück der Fläche \(T\) wird dann zu beiden Seiten des Durchmessers in \(n\), wenn \(R\) hinreichend klein gewählt wird, abgesondert verlaufende halbkreisförmige Flächenstücke zerfallen. Wir bezeichnen auf derjenigen Seite des Durchmessers, wo \(y - y'\) positiv ist, diese Flächenstücke durch \(a_1\), \(a_2 \Wdots{4} a_n\), auf der entgegengesetzten Seite durch \(a_1'\), \(a_2' \Wdots{4} a_n'\), und nehmen an, dass für negative Werthe von \(z - z'\) \(a_1\), \(a_2 \Wdots{4} a_n\) der Reihe nach mit \(a_1'\), \(a_2' \Wdots{4} a_n'\), für positive dagegen mit \(a_n'\), \(a_1' \Wdots{4} a_{n-1}'\) verbunden seien, so dass ein den Punkt \(O'\) (im erforderlichen Sinne) umkreisender Punkt der Reihe nach die Flächen \(a_1\), \(a_1'\), \(a_2\), \(a_2' \Wdots{4} a_n\), \(a_n'\) durchläuft und durch \(a_n'\) wieder in \(a_1\) zurückgelangt, welche Annahme offenbar gestattet ist. Führen wir nun für beide Ebenen Polarcoordinaten ein, indem wir \(z - z' = \varrho e^{\varphi i}\), \(\zeta = \sigma e^{\psi i}\) setzen, und wählen zur Abbildung des Flächenstücks \(a_1\) denjenigen Werth von \((z - z')^{\frac{1}{n}} = \varrho^{\frac{1}{n}}\,e^{\frac{\varphi}{n}i}\), welchen letzterer Ausdruck unter der Annahme \(0 \mathrel{\overline{\overline{<}}} \varphi \mathrel{\overline{\overline{<}}} \pi\) erhält, so wird für alle Punkte von \(a_1\) \(\sigma \mathrel{\overline{\overline{<}}} R^{\frac{1}{n}}\) und \(0 \mathrel{\overline{\overline{<}}} \psi \mathrel{\overline{\overline{<}}} \frac{\pi}{n}\); die Bilder derselben in der Ebene \(\varLambda\) fallen also sämmtlich in einen von \(\psi = 0\) bis \(\psi = \frac{\pi}{n}\) sich erstreckenden Sector eines um \(\varTheta'\) mit dem Radius \(R^{\frac{1}{n}}\) beschriebenen Kreises, und zwar entspricht jedem Punkte von \(a_1\) Ein zugleich mit demselben stetig fortrückender Punkt dieses Sectors und umgekehrt, woraus folgt, dass die Abbildung der Fläche \(a_1\) eine zusammenhängende einfach über diesen Sector ausgebreitete Fläche ist. Auf ähnliche Art erhält man für die Fläche \(a_1'\) als Abbildung einen von \(\psi = \frac{\pi}{n}\) bis \(\psi = \frac{2\pi}{n}\), für \(a_2\) einen von \(\psi = \frac{2\pi}{n}\) bis%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0043}{I}{27}\WHead{R}{27}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0043}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0043}{27}}%
\(\psi=\frac{3\pi}{n}\), endlich für \(a'_n\) einen von \(\psi=\frac{2n-1}{n}\pi\) bis \(\psi=2\pi\) sich erstreckenden Sector, wenn man \(\varphi\) für jeden Punkt dieser Flächen der Reihe nach zwischen \(\pi\) und \(2\pi\), \(2\pi\) und \(3\pi\) \Wdots{4} \((2n-1)\pi\) und \(2n\pi\) wählt, was immer und nur auf eine Weise möglich ist. Diese Sectoren schliessen sich aber in derselben Folge an einander, wie die Flächen \(a\) und \(a'\), und zwar so, dass den hier zusammenstossenden Punkten auch dort zusammenstossende Punkte entsprechen; sie können daher zu einer zusammenhängenden Abbildung eines den Punkt \(O'\) einschliessenden Stückes der Fläche \(T\) zusammengefügt werden, und diese Abbildung ist offenbar eine über die Ebene \(\varLambda\) einfach ausgebreitete Fläche.

Eine veränderliche Grösse, die für jeden Punkt \(O\) einen bestimmten Werth hat, hat dies auch für jeden Punkt \(\varTheta\) und umgekehrt, da jedem \(O\) nur ein \(\varTheta\) und jedem \(\varTheta\) nur ein \(O\) entspricht; ist sie ferner eine Function von \(z\), so ist sie dies auch von \(\zeta\), indem, wenn \(\frac{dw}{dz}\) von \(dz\), auch \(\frac{dw}{d\zeta}\) von \(d\zeta\) unabhängig ist, und umgekehrt. Es ergiebt sich hieraus, dass auf alle Functionen \(w\) von \(z\) auch im Windungspunkte \(O'\) die Sätze der Art.~12 und 13 angewandt werden können, wenn man sie als Functionen von \((z-z')^{\frac{1}{n}}\) betrachtet. Dies liefert folgenden Satz:

Wenn eine Function \(w\) von \(z\) bei unendlicher Annäherung von \(O\) an einen Windungspunkt \((n-1)\)ter Ordnung \(O'\) unendlich wird, so ist dieses unendlich Grosse nothwendig von gleicher Ordnung mit einer Potenz der Entfernung, deren Exponent ein Vielfaches von \(\frac{1}{n}\) ist, und kann, wenn dieser Exponent \(=-\frac{m}{n}\) ist, durch Hinzufügung eines Ausdrucks von der Form
\[\frac{a_1}{(z-z')^{\frac{1}{n}}}+\frac{a_2}{(z-z')^{\frac{2}{n}}}+\Wcdots{3}+\frac{a_m}{(z-z')^{\frac{m}{n}}},\]
wo \(a_1, a_2 \Wdots{4} a_m\) willkürliche complexe Grössen sind, in eine im Punkte \(O'\) stetige verwandelt werden.

Dieser Satz enthält als Corollar, dass die Function \(w\) im Punkte \(O'\) stetig ist, wenn \((z-z')^{\frac{1}{n}}w\) bei unendlicher Annäherung des Punktes \(O\) an \(O'\) unendlich klein wird.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0044}{I}{28}\WHead{L}{28}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0044}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0044}{28}}%
\begin{center}\RDest{hist-923}15.\end{center}

Denken wir uns jetzt eine Function von \(z\), welche für jeden Punkt \(O\) der beliebig über \(A\) ausgebreiteten Fläche \(T\) einen bestimmten Werth hat und nicht überall constant ist, geometrisch dargestellt, so dass ihr Werth \(w=u+vi\) im Punkte \(O\) durch einen Punkt \(Q\) der Ebene \(B\) vertreten wird, dessen rechtwinklige Coordinaten \(u\), \(v\) sind, so ergiebt sich Folgendes:

I. Die Gesammtheit der Punkte \(Q\) kann betrachtet werden als eine Fläche \(S\) bildend, in welcher jedem Punkte Ein bestimmter mit ihm stetig in \(T\) fortrückender Punkt \(O\) entspricht.

Um dieses zu beweisen, ist offenbar nur der Nachweis erforderlich, dass die Lage des Punktes \(Q\) mit der des Punktes \(O\) sich allemal (und zwar, allgemein zu reden, stetig) ändert. Dieser ist in dem Satze enthalten:

Eine Function \(w=u+vi\) von \(z\) kann nicht längs einer Linie constant sein, wenn sie nicht überall constant ist.

Beweis: Hätte \(w\) längs einer Linie einen constanten Werth \(a+bi\) so wären \(u-a\) und \(\frac{\partial(u-a)}{\partial p}\), welches \(=-\frac{\partial v}{\partial s}\), für diese Linie und
\[\frac{\partial^2(u-a)}{\partial x^2}+\frac{\partial^2(u-a)}{\partial y^2}\]
überall \(=0\); es müsste also nach Art.~11, I. \(u-a\) und folglich, da
\[\frac{\partial u}{\partial x}=\frac{\partial v}{\partial y},\quad\frac{\partial u}{\partial y}=-\frac{\partial v}{\partial x},\]
auch \(v-b\) überall \(=0\) sein, gegen die Voraussetzung.

II. In Folge der in I. gemachten Voraussetzung kann zwischen den Theilen von \(S\) nicht ein Zusammenhang Statt finden ohne einen Zusammenhang der entsprechenden Theile von \(T\); umgekehrt kann überall, wo in \(T\) Zusammenhang Statt findet und \(w\) stetig ist, der Fläche \(S\) ein entsprechender Zusammenhang beigelegt werden.

Dieses vorausgesetzt entspricht die Begrenzung von \(S\) einestheils der Begrenzung von \(T\), anderntheils den Unstetigkeitsstellen; ihre inneren Theile aber sind, einzelne Punkte ausgenommen, überall schlicht über \(B\) ausgebreitet, d.~h. es findet nirgends eine Spaltung in auf einander liegende Theile und nirgends eine Umfaltung Statt.

Ersteres könnte, da \(T\) überall einen entsprechenden Zusammenhang besitzt, offenbar nur eintreten, wenn in \(T\) eine Spaltung vorkäme --- der Annahme zuwider ---; Letzteres soll sogleich bewiesen werden.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0045}{I}{29}\WHead{R}{29}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0045}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0045}{29}}%
Wir beweisen zuvörderst, dass ein Punkt \(Q'\), wo \(\frac{dw}{dz}\) endlich ist, nicht in einer Falte der Fläche \(S\) liegen kann.

In der That, umgeben wir den Punkt \(O'\), welcher \(Q'\) entspricht, mit einem Stücke der Fläche \(T\) von beliebiger Gestalt und unbestimmten Dimensionen, so müssen (nach Art.~3) die Dimensionen desselben stets so klein angenommen werden können, dass die Gestalt des entsprechenden Theils von \(S\) beliebig wenig abweicht, und folglich so klein, dass die Begrenzung desselben aus der Ebene \(B\) ein \(Q'\) einschliessendes Stück ausscheidet. Dies aber ist unmöglich, wenn \(Q'\) in einer Falte der Fläche \(S\) liegt.

Nun kann \(\frac{dw}{dz}\), als Function von \(z\), nach I. nur in einzelnen Punkten \(=0\), und, da \(w\) in den in Betracht kommenden Punkten von \(T\) stetig ist, nur in den Windungspunkten dieser Fläche unendlich werden; folglich etc. w.~z.~b.~w.

III. Die Fläche \(S\) ist folglich eine Fläche, für welche die im Art.~5 für \(T\) gemachten Voraussetzungen zutreffen; und in dieser Fläche hat für jeden Punkt \(Q\) die unbestimmte Grösse \(z\) Einen bestimmten Werth, welcher sich mit der Lage von \(Q\) stetig und so ändert, dass \(\frac{dz}{dw}\) von der Richtung der Ortsänderung unabhängig ist. Es bildet daher in dem früher festgelegten Sinne \(z\) eine stetige Function der veränderlichen complexen Grösse \(w\) für das durch \(S\) dargestellte Grössengebiet.

Hieraus folgt ferner:

Sind \(O'\) und \(Q'\) zwei entsprechende innere Punkte der Flächen \(T\) und \(S\) und in denselben \(z=z'\), \(w=w'\), so nähert sich, wenn keiner von ihnen ein Windungspunkt ist, bei unendlicher Annäherung von \(O\) an \(O'\) \(\frac{w-w'}{z-z'}\) einer endlichen Grenze, und die Abbildung ist daselbst eine in den kleinsten Theilen ähnliche; wenn aber \(Q'\) ein Windungspunkt \((n-1)\)ter, \(O'\) ein Windungspunkt \((m-1)\)ter Ordnung ist, so nähert sich \(\frac{(w-w')^{\frac{1}{n}}}{(z-z')^{\frac{1}{m}}}\) bei unendlicher Annäherung von \(O\) an \(O'\) einer endlichen Grenze, und für die anstossenden Flächentheile findet eine Abbildungsart Statt, die sich leicht aus Art.~14 ergiebt.

\begin{center}
*\qquad*\par
*
\end{center}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0046}{I}{30}\WHead{L}{30}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0046}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0046}{30}}%
\begin{center}\RDest{hist-971}16. \WMark{(\textsuperscript{5})}\end{center}

\textls{Lehrsatz}. Sind \(\alpha\) und \(\beta\) zwei beliebige Functionen von \(x\), \(y\), für welche das Integral
\[\int\left[\left(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\right)^2+\left(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\right)^2\right]dT\]
durch alle Theile der beliebig über \(A\) ausgebreiteten Fläche \(T\) ausgedehnt einen endlichen Werth hat, so erhält das Integral bei Aenderung von \(\alpha\) um stetige oder doch nur in einzelnen Punkten unstetige Functionen, die am Rande \(=0\) sind, immer für eine dieser Functionen einen Minimumwerth und, wenn man durch Abänderung in einzelnen Punkten hebbare Unstetigkeiten ausschliesst, nur für Eine.

Wir bezeichnen durch \(\lambda\) eine unbestimmte stetige oder doch nur in einzelnen Punkten unstetige Function, welche am Rande \(=0\) ist und für welche das Integral
\[L=\int\left(\left(\frac{\partial\lambda}{\partial x}\right)^2+\left(\frac{\partial\lambda}{\partial y}\right)^2\right)dT\]
über die ganze Fläche ausgedehnt einen endlichen Werth erhält, durch \(\omega\) eine unbestimmte der Functionen \(\alpha+\lambda\), endlich das über die ganze Fläche erstreckte Integral
\[\int\left[\left(\frac{\partial\omega}{\partial x}-\frac{\partial\beta}{\partial y}\right)^2+\left(\frac{\partial\omega}{\partial y}+\frac{\partial\beta}{\partial x}\right)^2\right]dT\]
durch \(\varOmega\). Die Gesammtheit der Functionen \(\lambda\) bildet ein zusammenhängendes in sich abgeschlossenes Gebiet, indem jede dieser Functionen stetig in jede andere übergehen, sich aber nicht einer längs einer Linie unstetigen unendlich annähern kann, ohne dass \(L\) unendlich wird (Art.~17); für jedes \(\lambda\) erhält nun, \(\omega=\alpha+\lambda\) gesetzt, \(\varOmega\) einen endlichen Werth, der mit \(L\) zugleich unendlich wird, sich mit der Gestalt von \(\lambda\) stetig ändert, aber nie unter Null herabsinken kann; folglich hat \(\varOmega\) wenigstens für Eine Gestalt der Function \(\omega\) ein Minimum.

Um den zweiten Theil unseres Satzes zu beweisen, sei \(u\) eine der Functionen \(\omega\), welche \(\varOmega\) einen Minimumwerth ertheilt, \(h\) eine unbestimmte in der ganzen Fläche constante Grösse, so dass \(u+h\lambda\) den der Function \(\omega\) vorgeschriebenen Bedingungen genügt. Der Werth von \(\varOmega\) für \(\omega=u+h\lambda\), welcher
\[\begin{aligned}
&=\quad\int\left[\left(\frac{\partial u}{\partial x}-\frac{\partial\beta}{\partial y}\right)^2+\left(\frac{\partial u}{\partial y}+\frac{\partial\beta}{\partial x}\right)^2\right]dT\\
&+2h\int\left[\left(\frac{\partial u}{\partial x}-\frac{\partial\beta}{\partial y}\right)\frac{\partial\lambda}{\partial x}+\left(\frac{\partial u}{\partial y}+\frac{\partial\beta}{\partial x}\right)\frac{\partial\lambda}{\partial y}\right]dT\\
&+h^2\int\left(\left(\frac{\partial\lambda}{\partial x}\right)^2+\left(\frac{\partial\lambda}{\partial y}\right)^2\right)dT=M+2Nh+Lh^2\quad\text{wird,}
\end{aligned}\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0047}{I}{31}\WHead{R}{31}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0047}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0047}{31}}%
\noindent muss alsdann für jedes \(\lambda\) (nach dem Begriffe des Minimums) grösser als \(M\) werden, sobald \(h\) nur hinreichend klein genommen ist. Dies erfordert aber, dass für jedes \(\lambda\) \(N = 0\) sei; denn andernfalls würde
\[2Nh + Lh^2 = Lh^2\left(1 + \frac{2N}{Lh}\right)\]
\noindent negativ werden, wenn \(h\) dem \(N\) entgegengesetzt und abgesehen vom Zeichen \(< \frac{2N}{L}\) angenommen würde. Der Werth von \(\varOmega\) für \(\omega = u + \lambda\), in welcher Form offenbar alle möglichen Werthe von \(\omega\) enthalten sind, wird daher \(= M + L\), und folglich kann, da \(L\) wesentlich positiv ist, \(\varOmega\) für keine Gestalt der Function \(\omega\) einen kleinern Werth erhalten, als für \(\omega = u\).

Findet nun für eine andere \(u'\) der Functionen \(\omega\) ein Minimumwerth \(M'\) von \(\varOmega\) Statt, so muss von diesem offenbar dasselbe gelten, man hat also \(M' \mathrel{\overline{\overline{<}}} M\) und \(M \mathrel{\overline{\overline{<}}} M'\), folglich \(M = M'\). Bringt man aber \(u'\) auf die Form \(u + \lambda'\), so erhält man für \(M'\) den Ausdruck \(M + L'\), wenn \(L'\) den Werth von \(L\) für \(\lambda = \lambda'\) bezeichnet, und die Gleichung \(M = M'\) giebt \(L' = 0\). Dies ist nur möglich, wenn in allen Flächentheilen
\[\frac{\partial\lambda'}{\partial x} = 0,\quad \frac{\partial\lambda'}{\partial y} = 0\]
\noindent ist, und es hat daher, so weit \(\lambda'\) stetig ist, diese Function nothwendig einen constanten und folglich, da sie am Rande \(= 0\) und nicht längs einer Linie unstetig ist, höchstens in einzelnen Punkten einen von Null verschiedenen Werth. Zwei der Functionen \(\omega\), welche \(\varOmega\) einen Minimumwerth ertheilen, können also nur in einzelnen Punkten von einander verschieden sein, und wenn in der Function \(u\) alle durch Abänderung in einzelnen Punkten hebbaren Unstetigkeiten beseitigt werden, ist diese vollkommen bestimmt.

\begin{center}\RDest{hist-1002}17.\end{center}

Es soll jetzt der Beweis nachgeliefert werden, dass \(\lambda\) unbeschadet der Endlichkeit von \(L\) sich nicht einer längs einer Linie unstetigen Function \(\gamma\) unendlich annähern könne, d. h. wird die Function \(\lambda\) der Bedingung unterworfen, ausserhalb eines die Unstetigkeitslinie einschliessenden Flächentheils \(T'\) mit \(\gamma\) übereinzustimmen, so kann \(T'\) stets so klein angenommen werden, dass \(L\) grösser als eine beliebig gegebene Grösse \(C\) werden muss.

Wir bezeichnen, \(s\) und \(p\) in Bezug auf die Unstetigkeitslinie in der gewohnten Bedeutung genommen, für ein unbestimmtes \(s\) die Krümmung, eine auf der Seite der positiven \(p\) convexe als positiv%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0048}{I}{32}\WHead{L}{32}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0048}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0048}{32}}%
betrachtet, durch \(\varkappa\), den Werth von \(p\) an der Grenze von \(T'\) auf der positiven Seite durch \(p_1\), auf der negativen Seite durch \(p_2\) und die entsprechenden Werthe von \(\gamma\) durch \(\gamma_1\) und \(\gamma_2\). Betrachten wir nun irgend einen stetig gekrümmten Theil dieser Linie, so liefert der zwischen den Normalen in den Endpunkten enthaltene Theil von \(T'\), wenn er sich nicht bis zu den Krümmungsmittelpunkten erstreckt, zu \(L\) den Beitrag
\[\int ds\int\limits_{p_2}^{p_1} dp\,(1 - \varkappa p)\left[\left(\frac{\partial\lambda}{\partial p}\right)^2 + \left(\frac{\partial\lambda}{\partial s}\right)^2\frac{1}{(1 - \varkappa p)^2}\right];\]
\noindent der kleinste Werth des Ausdrucks
\[\int\limits_{p_2}^{p_1}\left(\frac{\partial\lambda}{\partial p}\right)^2(1 - \varkappa p)\,dp\]
\noindent bei den festen Grenzwerthen \(\gamma_1\) und \(\gamma_2\) von \(\lambda\) findet sich aber nach bekannten Regeln
\[= \frac{(\gamma_1 - \gamma_2)^2\varkappa}{\log(1 - \varkappa p_2) - \log(1 - \varkappa p_1)},\]
\noindent und folglich wird jener Beitrag nothwendig, wie auch \(\lambda\) innerhalb \(T'\) angenommen werden möge,
\[> \int\frac{(\gamma_1 - \gamma_2)^2\varkappa\,ds}{\log(1 - \varkappa p_2) - \log(1 - \varkappa p_1)}.\]
\noindent Die Function \(\gamma\) wäre für \(p = 0\) stetig, wenn der grösste Werth, den \((\gamma_1 - \gamma_2)^2\) für \(\pi_1 > p_1 > 0\) und \(\pi_2 < p_2 < 0\) erhalten kann, mit \(\pi_1 - \pi_2\) unendlich klein würde; wir können folglich für jeden Werth von \(s\) eine endliche Grösse \(m\) so annehmen, dass, wie klein auch \(\pi_1 - \pi_2\) angenommen werden möge, stets innerhalb der durch \(\pi_1 > p_1 \geq 0\) und \(\pi_2 < p_2 \mathrel{\overline{\overline{<}}} 0\) (wo die Gleichheiten sich gegenseitig ausschliessen) ausgedrückten Grenzen Werthe von \(p_1\) und \(p_2\) enthalten sind, für welche \((\gamma_1 - \gamma_2)^2 > m\) wird. Nehmen wir ferner unter den früheren Beschränkungen eine Gestalt von \(T'\) beliebig an, indem wir \(p_1\) und \(p_2\) bestimmte Werthe \(P_1\) und \(P_2\) beilegen, und bezeichnen den Werth des durch den in Betracht gezogenen Theil der Unstetigkeitslinie ausgedehnten Integrals
\[\int\frac{m\varkappa\,ds}{\log(1 - \varkappa P_2) - \log(1 - \varkappa P_1)}\]
\noindent durch \(a\), so können wir offenbar
\[\int\frac{(\gamma_1 - \gamma_2)^2\varkappa\,ds}{\log(1 - \varkappa p_2) - \log(1 - \varkappa p_1)} > C\]
\noindent machen, indem wir \(p_1\) und \(p_2\) für jeden Werth von \(s\) so annehmen, dass den Ungleichheiten%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0049}{I}{33}\WHead{R}{33}{der Functionen einer veränderlichen complexen Grösse.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{3}}%
\Folio{R-0049}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0049}{33}}%
\[p_1 < \frac{1 - (1 - \varkappa P_1)^{\frac{a}{C}}}{\varkappa},\quad p_2 > \frac{1 - (1 - \varkappa P_2)^{\frac{a}{C}}}{\varkappa}\ \text{ und }\ (\gamma_1 - \gamma_2)^2 > m\]
\noindent genügt wird. Dies aber hat zur Folge, dass, wie auch \(\lambda\) innerhalb \(T'\) angenommen werden möge, der aus dem in Betracht gezogenen Stücke von \(T'\) stammende Theil von \(L\) und folglich um so mehr \(L\) selbst \(> C\) wird, w. z. b. w. \WMark{(\textsuperscript{6})}

\begin{center}\RDest{hist-1033}18.\end{center}

Nach Art. 16 haben wir für die dort festgelegte Function \(u\) und für irgend eine der Functionen \(\lambda\)
\[N = \int\left[\left(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\right)\frac{\partial\lambda}{\partial x} + \left(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\right)\frac{\partial\lambda}{\partial y}\right]dT,\]
\noindent durch die ganze Fläche \(T\) ausgedehnt, \(= 0\). Aus dieser Gleichung sollen jetzt weitere Schlüsse gezogen werden.

Scheidet man aus der Fläche \(T\) ein die Unstetigkeitsstellen von \(u\), \(\beta\), \(\lambda\) einschliessendes Stück \(T'\) aus, so findet sich der von dem übrigen Stücke \(T''\) herrührende Theil von \(N\) mit Hülfe der Art. 7, 8, wenn man \(\left(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\right)\lambda\) für \(X\) und \(\left(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\right)\lambda\) für \(Y\) setzt,
\[= -\int\lambda\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\right)dT - \int\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)\lambda\,ds.\]
\noindent In Folge der der Function \(\lambda\) auferlegten Grenzbedingung wird der auf das mit \(T\) gemeinschaftliche Begrenzungsstück von \(T''\) bezügliche Theil von
\[\int\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)\lambda\,ds\]
\noindent gleich 0, so dass \(N\) betrachtet werden kann als zusammengesetzt aus dem Integral
\[-\int\lambda\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\right)dT\]
\noindent in Bezug auf \(T''\) und
\[\int\left[\left(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\right)\frac{\partial\lambda}{\partial x} + \left(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\right)\frac{\partial\lambda}{\partial y}\right]dT + \int\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)\lambda\,ds\]
\noindent in Bezug auf \(T'\).

Offenbar würde nun, wenn \(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\) in irgend einem Theile der Fläche \(T\) von 0 verschieden wäre, \(N\) ebenfalls einen von 0 verschiedenen Werth erhalten, sobald man \(\lambda\), was frei steht, innerhalb \(T'\) gleich 0 und innerhalb \(T''\) so wählte, dass \(\lambda\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\right)\) überall%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0050}{I}{34}\WHead{L}{34}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0050}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0050}{34}}%
dasselbe Zeichen hätte. Ist aber \(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\) in allen Theilen von \(T = 0\), so verschwindet der von \(T''\) herrührende Bestandtheil von \(N\) für jedes \(\lambda\), und die Bedingung \(N = 0\) ergiebt dann, dass die auf die Unstetigkeitsstellen bezüglichen Bestandtheile \(= 0\) werden.

Für die Functionen \(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\), \(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\) haben wir daher, wenn wir erstere \(= X\) und letztere \(= Y\) setzen, nicht bloss allgemein zu reden die Gleichung
\[\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y} = 0,\]
\noindent sondern es wird auch durch die ganze Begrenzung irgend eines Theils von \(T\) erstreckt
\[\int\left(X\frac{\partial x}{\partial p} + Y\frac{\partial y}{\partial p}\right)ds = 0,\]
\noindent in so fern dieser Ausdruck überhaupt einen bestimmten Werth hat.

Zerlegen wir also (nach Art. 9, V) die Fläche \(T\), wenn sie einen mehrfachen Zusammenhang besitzt, durch Querschnitte in eine einfach zusammenhängende \(T^*\), so hat das Integral
\[-\int\limits_{O_o}^{O}\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)ds\]
\noindent für jede im Innern von \(T^*\) von \(O_o\) nach \(O\) gehende Linie denselben Werth und bildet, \(O_o\) als fest gedacht, eine Function von \(x\), \(y\), welche in \(T^*\) überall eine stetige und längs eines Querschnitts beiderseits eine gleiche Aenderung erleidet. Diese Function \(\nu\) zu \(\beta\) hinzugefügt, liefert uns eine Function \(v = \beta + \nu\), von welcher der Differentialquotient \(\frac{\partial v}{\partial x} = -\frac{\partial u}{\partial y}\) und \(\frac{\partial v}{\partial y} = \frac{\partial u}{\partial x}\) ist.

Wir haben daher folgenden

Lehrsatz. Ist in einer zusammenhängenden, durch Querschnitte in eine einfach zusammenhängende \(T^*\) zerlegten Fläche \(T\) eine complexe Function \(\alpha + \beta i\) von \(x\), \(y\) gegeben, für welche
\[\int\left[\left(\frac{\partial\alpha}{\partial x} - \frac{\partial\beta}{\partial y}\right)^2 + \left(\frac{\partial\alpha}{\partial y} + \frac{\partial\beta}{\partial x}\right)^2\right]dT\]
\noindent durch die ganze Fläche ausgedehnt einen endlichen Werth hat, so kann sie immer und nur auf Eine Art in eine Function von \(z\) verwandelt werden durch Hinzufügung einer Function \(\mu + \nu i\) von \(x\), \(y\), welche folgenden Bedingungen genügt:

1) \(\mu\) ist am Rande \(= 0\) oder doch nur in einzelnen Punkten davon verschieden, \(\nu\) in einem Punkte beliebig gegeben,%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0051}{I}{35}\WHead{R}{35}{der Functionen einer veränderlichen complexen Grösse.}\WSig{}{3*}}%
\Folio{R-0051}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0051}{35}}%
2) die Aenderungen von \(\mu\) sind in \(T\), von \(\nu\) in \(T^{*}\) nur in einzelnen Punkten und nur so unstetig, dass
\[\int\left[\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right]dT\;\;\text{und}\int\left[\left(\frac{\partial\nu}{\partial x}\right)^{2}+\left(\frac{\partial\nu}{\partial y}\right)^{2}\right]dT\]
\noindent durch die ganze Fläche erstreckt endlich bleiben, und letztere längs der Querschnitte beiderseits gleich.

Die Zulänglichkeit der Bedingungen zur Bestimmung von \(\mu+\nu i\) folgt daraus, dass \(\mu\), durch welches \(\nu\) bis auf eine additive Constante bestimmt ist, stets zugleich ein Minimum des Integrals \(\varOmega\) liefert, da, \(u=\alpha+\mu\) gesetzt, offenbar für jedes \(\lambda\,N=0\) wird; eine Eigenschaft, die nach Art. 16 nur Einer Function zukommen kann.

\begin{center}
\RDest{hist-1085}19.
\end{center}

Die Principien, welche dem Lehrsatze am Schlusse des vorigen Art. zu Grunde liegen, eröffnen den Weg, \textls{bestimmte} Functionen einer veränderlichen complexen Grösse (unabhängig von einem Ausdrucke für dieselben) zu untersuchen.

Zur Orientirung auf diesem Felde wird ein Ueberschlag über den Umfang der zur Bestimmung einer solchen Function innerhalb eines gegebenen Grössengebiets erforderlichen Bedingungen dienen.

Halten wir uns zunächt\Sic{3} an einen bestimmten Fall, so kann, wenn die über \(A\) ausgebreitete Fläche, durch welche dies Grössengebiet dargestellt wird, eine einfach zusammenhängende ist, die Function \(w=u+vi\) von \(z\) folgenden Bedingungen gemäss bestimmt werden:

1) für \(u\) ist in allen Begrenzungspunkten ein Werth gegeben, der sich für eine unendlich kleine Ortsänderung um eine unendlich kleine Grösse von derselben Ordnung, übrigens aber beliebig ändert\WMark{*)}\PrintNote{R-0051-1}{35}{\WMark{*)}\, An sich sind die Aenderungen dieses Werthes nur der Beschränkung unterworfen, nicht längs eines \textls{Theils} der Begrenzung unstetig zu sein; eine weitere Beschränkung ist nur gemacht, um hier unnöthige Weitläufigkeiten zu vermeiden.};

2) der Werth von \(v\) ist in irgend einem Punkte beliebig gegeben;

3) die Function soll in allen Punkten endlich und stetig sein.

Durch diese Bedingungen aber ist sie vollkommen bestimmt.

In der That folgt dies aus dem Lehrsatze des vorigen Art., wenn man, was immer möglich sein wird, \(\alpha+\beta i\) so bestimmt, dass \(\alpha\) am Rande dem gegebenen Werth gleich und in der ganzen Fläche für jede unendlich kleine Ortsänderung die Aenderung von \(\alpha+\beta i\) unendlich klein von derselben Ordnung ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0052}{I}{36}\WHead{L}{36}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0052}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0052}{36}}%
Es kann also, allgemein zu reden, \(u\) am Rande als eine ganz willkürliche Function von \(s\) gegeben werden, und dadurch ist \(v\) überall mit bestimmt; umgekehrt kann aber auch \(v\) in jedem Begrenzungspunkte beliebig angenommen werden, woraus dann der Werth von \(u\) folgt. Der Spielraum für die Wahl der Werthe von \(w\) am Rande umfasst daher eine Mannigfaltigkeit von Einer Dimension für jeden Begrenzungspunkt, und die vollständige Bestimmung derselben erfordert für jeden Begrenzungspunkt Eine Gleichung, wobei es indess nicht wesentlich sein wird, dass jede dieser Gleichungen sich auf den Werth Eines Gliedes in Einem Begrenzungspunkte allein bezieht. Es wird diese Bestimmung auch so geschehen können, dass für jeden Begrenzungspunkt Eine mit der Lage dieses Punktes ihre Form stetig ändernde, beide Glieder enthaltende Gleichung gegeben ist, oder für mehrere Theile der Begrenzung gleichzeitig so, dass jedem Punkte eines dieser Theile \(n-1\) bestimmte Punkte, aus jedem der übrigen Theile einer, zugesellt und für je \(n\) solcher Punkte gemeinschaftlich \(n\) mit ihrer Lage stetig veränderliche Gleichungen gegeben sind. Diese Bedingungen, deren Gesammtheit eine stetige Mannigfaltigkeit bildet und welche durch Gleichungen zwischen willkürlichen Functionen ausgedrückt werden, werden aber, um für die Bestimmung einer im Innern des Grössengebiets überall stetigen Function zulässig und hinreichend zu sein, allgemein zu reden, noch einer Beschränkung oder Ergänzung durch einzelne Bedingungsgleichungen --- Gleichungen für willkürliche Constanten --- bedürfen, indem bis auf diese sich die Genauigkeit unserer Schätzung offenbar nicht erstreckt.

Für den Fall, wo das Gebiet der Veränderlichkeit der Grösse \(z\) durch eine mehrfach zusammenhängende Fläche dargestellt wird, erleiden diese Betrachtungen keine wesentliche Abänderung, indem die Anwendung des Lehrsatzes in Art. 18 eine bis auf die Aenderungen beim Ueberschreiten der Querschnitte ebenso wie vorhin beschaffene Function liefert --- Aenderungen, welche \(=0\) gemacht werden können, wenn die Grenzbedingungen eine der Anzahl der Querschnitte gleiche Anzahl verfügbarer Constanten enthalten.

Der Fall, wo im Innern längs einer Linie auf Stetigkeit verzichtet wird, ordnet sich dem vorigen unter, wenn man diese Linie als einen Schnitt der Fläche betrachtet.

Wenn endlich in einem einzelnen Punkte eine Verletzung der Stetigkeit, also nach Art. 12 ein Unendlichwerden der Function, zugelassen wird, so kann unter Beibehaltung der sonstigen in unserm Anfangsfalle gemachten Voraussetzungen für diesen Punkt eine Function von \(z\), nach deren Subtraction die zu bestimmende Function stetig%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0053}{I}{37}\WHead{R}{37}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0053}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0053}{37}}%
werden soll, beliebig gegeben werden; dadurch aber ist sie völlig bestimmt. Denn nimmt man die Grösse \(\alpha+\beta i\) in einem beliebig kleinen um den Unstetigkeitspunkt beschriebenen Kreise gleich dieser gegebenen Function, übrigens aber den früheren Vorschriften gemäss an, so wird das Integral
\[\int\left(\left(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\right)^{2}+\left(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\right)^{2}\right)dT\]
\noindent über diesen Kreis erstreckt \(=0\), über den übrigen Theil erstreckt einer endlichen Grösse gleich, und man kann also den Lehrsatz des vorigen Art. anwenden, wodurch man eine Function mit den verlangten Eigenschaften erhält. Hieraus kann man mit Hülfe des Lehrsatzes im Art. 13 folgern, dass im Allgemeinen, wenn in einem einzelnen Unstetigkeitspunkte die Function unendlich gross von der Ordnung \(n\) werden darf, eine Anzahl von \(2n\) Constanten verfügbar wird.

Geometrisch dargestellt liefert (nach Art. 15) eine Function \(w\) einer innerhalb eines gegebenen Grössengebiets von zwei Dimensionen veränderlichen complexen Grösse \(z\) von einer gegebenen \(A\) bedeckenden Fläche \(T\) ein ihr in den kleinsten Theilen, einzelne Punkte ausgenommen, ähnliches, \(B\) bedeckendes Abbild \(S\). Die Bedingungen, welche so eben zur Bestimmung der Function hinreichend und nothwendig befunden worden sind, beziehen sich auf ihren Werth entweder in Begrenzungs- oder in Unstetigkeitspunkten; sie erscheinen also (Art. 15) sämmtlich als Bedingungen für die Lage der Begrenzung von \(S\), und zwar geben sie für jeden Begrenzungspunkt Eine Bedingungsgleichung. Bezieht sich jede derselben nur auf Einen Begrenzungspunkt, so werden sie durch eine Schaar von Curven repräsentirt, von denen für jeden Begrenzungspunkt Eine den geometrischen Ort bildet. Werden zwei mit einander stetig fortrückende Begrenzungspunkte gemeinschaftlich zwei Bedingungsgleichungen unterworfen, so entsteht dadurch zwischen zwei Begrenzungstheilen eine solche Abhängigkeit, dass, wenn die Lage des einen willkürlich angenommen wird, die Lage des andern daraus folgt. Aehnlicher Weise ergiebt sich für andere Formen der Bedingungsgleichungen eine geometrische Bedeutung, was wir indess nicht weiter verfolgen wollen.

\begin{center}
\RDest{hist-1127}20.
\end{center}

Die Einführung der complexen Grössen in die Mathematik hat ihren Ursprung und nächsten Zweck in der Theorie einfacher\WMark{*)}\PrintNote{R-0053-1}{37}{\WMark{*)}\, Wir betrachten hier als Elementaroperationen Addition und Subtraction, Multiplication und Division, Integration und Differentiation, und ein Abhängigkeitsgesetz als desto \textls{einfacher}, durch je weniger Elementaroperationen die Abhängigkeit bedingt wird. In der That lassen sich durch eine endliche Anzahl dieser Operationen alle bis jetzt in der Analysis benutzten Functionen definiren.} durch%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0054}{I}{38}\WHead{L}{38}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0054}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0054}{38}}%
Grössenoperationen ausgedrückter Abhängigkeitsgesetze zwischen veränderlichen Grössen. Wendet man nämlich diese Abhängigkeitsgesetze in einem erweiterten Umfange an, indem man den veränderlichen Grössen, auf welche sie sich beziehen, complexe Werthe giebt, so tritt eine sonst versteckt bleibende Harmonie und Regelmässigkeit hervor. Die Fälle, in denen dies geschehen ist, umfassen zwar bis jetzt erst ein kleines Gebiet --- sie lassen sich fast sämmtlich auf diejenigen Abhängigkeitsgesetze zwischen zwei veränderlichen Grössen zurückführen, wo die eine entweder eine algebraische\WMark{*)}\PrintNote{R-0054-1}{38}{\WMark{*)}\, D. h. wo zwischen beiden eine algebraische Gleichung Statt findet.} Function der andern ist oder eine solche Function, deren Differentialquotient eine algebraische Function ist ---, aber beinahe jeder Schritt, der hier gethan ist, hat nicht bloss den ohne Hülfe der complexen Grössen gewonnenen Resultaten eine einfachere, geschlossenere Gestalt gegeben, sondern auch zu neuen Entdeckungen die Bahn gebrochen, wozu die Geschichte der Untersuchungen über algebraische Functionen, Kreis- oder Exponentialfunctionen, elliptische und Abel'sche Functionen den Beleg liefert.

Es soll kurz angedeutet werden, was durch unsere Untersuchung für die Theorie solcher Functionen gewonnen ist.

Die bisherigen Methoden, diese Functionen zu behandeln, legten stets als Definition einen \textls{Ausdruck} der Function zu Grunde, wodurch ihr Werth für \textls{jeden} Werth ihres Arguments gegeben wurde; durch unsere Untersuchung ist gezeigt, dass, in Folge des allgemeinen Charakters einer Function einer veränderlichen complexen Grösse, in einer Definition dieser Art ein Theil der Bestimmungsstücke eine Folge der übrigen ist, und zwar ist der Umfang der Bestimmungsstücke auf die zur Bestimmung nothwendigen zurückgeführt worden. Dies vereinfacht die Behandlung derselben wesentlich. Um z. B. die Gleichheit zweier Ausdrücke derselben Function zu beweisen, musste man sonst den einen in den andern transformiren, d. h. zeigen, dass beide für jeden Werth der veränderlichen Grösse übereinstimmten; jetzt genügt der Nachweis ihrer Uebereinstimmung in einem weit geringern Umfange.

Eine Theorie dieser Functionen auf den hier gelieferten Grundlagen würde die Gestaltung der Function (d. h. ihren Werth für jeden Werth ihres Arguments) unabhängig von einer Bestimmungsweise derselben durch Grössenoperationen festlegen, indem zu dem allgemeinen Begriffe einer Function einer veränderlichen complexen Grösse nur die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0055}{I}{39}\WHead{R}{39}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0055}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0055}{39}}%
zur Bestimmung der Function nothwendigen Merkmale hinzugefügt würden, und dann erst zu den verschiedenen Ausdrücken deren die Function fähig ist übergehen. Der gemeinsame Charakter einer Gattung von Functionen, welche auf ähnliche Art durch Grössenoperationen ausgedrückt werden, stellt sich dann dar in der Form der ihnen auferlegten Grenz- und Unstetigkeitsbedingungen. Wird z. B. das Gebiet der Veränderlichkeit der Grösse \(z\) über die ganze unendliche Ebene \(A\) einfach oder mehrfach erstreckt, und innerhalb derselben der Function nur in einzelnen Punkten eine Unstetigkeit, und zwar nur ein Unendlichwerden, dessen Ordnung endlich ist, gestattet (wobei für ein unendliches \(z\) diese Grösse selbst, für jeden endlichen Werth \(z'\) derselben aber \(\frac{1}{z-z'}\) als ein unendlich Grosses erster Ordnung gilt), so ist die Function nothwendig algebraisch, und umgekehrt erfüllt diese Bedingung jede algebraische Function.

Die Ausführung dieser Theorie, welche, wie bemerkt, einfache durch Grössenoperationen bedingte Abhängigkeitsgesetze ins Licht zu setzen bestimmt ist, unterlassen wir indess jetzt, da wir die Betrachtung des Ausdruckes einer Function gegenwärtig ausschliessen.

Aus demselben Grunde befassen wir uns hier auch nicht damit, die Brauchbarkeit unserer Sätze als Grundlagen einer \textls{allgemeinen} Theorie dieser Abhängigkeitsgesetze darzuthun, wozu der Beweis erfordert wird, dass der hier zu Grunde gelegte Begriff einer Function einer veränderlichen complexen Grösse mit dem einer durch Grössenoperationen ausdrückbaren Abhängigkeit\WMark{*)}\PrintNote{R-0055-1}{39}{\WMark{*)}\, Es wird darunter jede durch eine endliche oder unendliche Anzahl der vier einfachsten Rechnungsoperationen, Addition und Subtraction, Multiplication und Division, ausdrückbare Abhängigkeit begriffen. Der Ausdruck Grössenoperationen soll (im Gegensatze zu Zahlenoperationen) solche Rechnungsoperationen andeuten, bei denen die Commensurabilität der Grössen nicht in Betracht kommt.} völlig zusammenfällt. (\textsuperscript{7})

\begin{center}
\RDest{hist-1155}21.
\end{center}

Es wird jedoch zur Erläuterung unserer allgemeinen Sätze ein ausgeführtes Beispiel ihrer Anwendung von Nutzen sein.

Die im vorigen Artikel bezeichnete Anwendung derselben ist, obwohl die bei ihrer Aufstellung zunächst beabsichtigte, doch nur eine specielle. Denn wenn die Abhängigkeit durch eine endliche Anzahl der dort als Elementaroperationen betrachteten Grössenoperationen bedingt ist, so enthält die Function nur eine endliche Anzahl von Parametern, was für die Form eines Systems von einander unabhängiger Grenz- und Unstetigkeitsbedingungen, die zu ihrer Bestimmung%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0056}{I}{40}\WHead{L}{40}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0056}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0056}{40}}%
hinreichen, den Erfolg hat, dass unter ihnen längs einer Linie in jedem Punkte willkürlich zu bestimmende Bedingungen gar nicht vorkommen können. Für unsern jetzigen Zweck schien es daher geeigneter, nicht ein dorther entnommenes Beispiel zu wählen, sondern vielmehr ein solches, wo die Function der complexen Veränderlichen von einer willkürlichen Function abhängt.

Zur Veranschaulichung und bequemeren Fassung geben wir demselben die am Schlusse des Art. 19 gebrauchte geometrische Einkleidung. Es erscheint dann als eine Untersuchung über die Möglichkeit, von einer gegebenen Fläche ein zusammenhängendes in den kleinsten Theilen ähnliches Abbild zu liefern, dessen Gestalt gegeben ist, wo also in obiger Form ausgedrückt, für jeden Begrenzungspunkt des Abbildes eine Ortscurve, und zwar für alle dieselbe, ausserdem aber (Art. 5) der Sinn der Begrenzung und die Windungspunkte desselben gegeben sind. Wir beschränken uns auf die Lösung dieser Aufgabe in dem Falle, wo jedem Punkte der einen Fläche nur Ein Punkt der andern entsprechen soll und die Flächen einfach zusammenhängend sind, für welchen Fall sie in folgendem Lehrsatz enthalten ist.

Zwei gegebene einfach zusammenhängende ebene Flächen können stets so auf einander bezogen werden, dass jedem Punkte der einen Ein mit ihm stetig fortrückender Punkt der andern entspricht und ihre entsprechenden kleinsten Theile ähnlich sind; und zwar kann zu Einem innern Punkte und zu Einem Begrenzungspunkte der entsprechende beliebig gegeben werden; dadurch aber ist für alle Punkte die Beziehung bestimmt.

Wenn zwei Flächen \(T\) und \(R\) auf eine dritte \(S\) so bezogen sind, dass zwischen den entsprechenden kleinsten Theilen Aehnlichkeit Statt findet, so ergiebt sich daraus eine Beziehung zwischen den Flächen \(T\) und \(R\), von welcher offenbar dasselbe gilt. Die Aufgabe, zwei beliebige Flächen auf einander so zu beziehen, dass Aehnlichkeit in den kleinsten Theilen Statt findet, ist dadurch auf die zurückgeführt, jede beliebige Fläche durch Eine bestimmte in den kleinsten Theilen ähnlich abzubilden. Wir haben hiernach, wenn wir in der Ebene \(B\) um den Punkt, wo \(w=0\) ist, mit dem Radius 1 einen Kreis \(K\) beschreiben, um unsern Lehrsatz darzuthun, nur nöthig zu beweisen: Eine beliebige einfach zusammenhängende \(A\) bedeckende Fläche \(T\) kann durch den Kreis \(K\) stets zusammenhängend und in den kleinsten Theilen ähnlich abgebildet werden und zwar nur auf Eine Art so, dass dem Mittelpunkte ein beliebig gegebener innerer Punkt \(O_0\) und einem beliebig gegebenen Punkte der Peripherie ein beliebig gegebener Begrenzungspunkt \(O'\) der Fläche \(T\) entspricht.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0057}{I}{41}\WHead{R}{41}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0057}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0057}{41}}%
Wir bezeichnen die bestimmten Bedeutungen von \(z\), \(Q\) für die Punkte \(O_0\), \(O'\) durch entsprechende Indices und beschreiben in \(T\) um \(O_0\) als Mittelpunkt einen beliebigen Kreis \(\varTheta\), welcher sich nicht bis zur Begrenzung von \(T\) erstreckt und keinen Windungspunkt enthält. Führen wir Polarcoordinaten ein, indem wir \(z-z_0=re^{\varphi i}\) setzen, so wird die Function \(\log(z-z_0)=\log r+\varphi i\). Der reelle Werth ändert sich daher im ganzen Kreise mit Ausnahme des Punktes \(O_0\), wo er unendlich wird, stetig. Der imaginäre aber erhält, wenn überall unter den möglichen Werthen von \(\varphi\) der kleinste positive gewählt wird, längs des Radius, wo \(z-z_0\) reelle positive Werthe annimmt, auf der einen Seite den Werth 0, auf der andern den Werth \(2\pi\), ändert sich aber dann in allen übrigen Punkten stetig. Offenbar kann dieser Radius durch eine ganz beliebige vom Mittelpunkte nach der Peripherie gezogene Linie \(l\) ersetzt werden, so dass die Function \(\log(z-z_0)\) beim Uebertritt des Punktes \(O\) von der negativen (d. h. wo nach Art. 8 \(p\) negativ wird) auf die positive Seite dieser Linie eine plötzliche Verminderung um \(2\pi i\) erleidet, übrigens aber sich mit dessen Lage im ganzen Kreise \(\varTheta\) stetig ändert. Nehmen wir nun die complexe Function \(\alpha+\beta i\) von \(x\), \(y\) im Kreise \(\varTheta=\log(z-z_0)\), ausserhalb desselben aber, indem wir \(l\) beliebig bis an den Rand verlängern, so an, dass sie
\begin{itemize}
\item[1)] an der Peripherie von \(\varTheta=\log(z-z_0)\), am Rande von \(T\) bloss imaginär wird,
\item[2)] beim Uebertritt von der negativen auf die positive Seite der Linie \(l\) sich um \(-2\pi i\), sonst aber bei jeder unendlich kleinen Ortsänderung um eine unendlich kleine Grösse von derselben Ordnung ändert,
\end{itemize}
\noindent was immer möglich sein wird, so erhält das Integral
\[
\int\Bigl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^2+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^2\Bigr)\,dT,
\]
\noindent über \(\varTheta\) ausgedehnt den Werth Null, über den ganzen übrigen Theil erstreckt einen endlichen Werth, und es kann daher \(\alpha+\beta i\) durch Hinzufügung einer bis auf einen bloss imaginären constanten Rest bestimmten stetigen Function von \(x\), \(y\), welche am Rande bloss imaginär ist, in eine Function \(t=m+ni\) von \(z\) verwandelt werden. Der reelle Theil \(m\) dieser Function wird am Rande \(=0\), im Punkte \(O_0=-\infty\) und ändert sich im ganzen übrigen \(T\) stetig. Für jeden zwischen 0 und \(-\infty\) liegenden Werth \(a\) von \(m\) zerfällt daher \(T\) durch eine Linie, wo \(m=a\) ist, in Theile, wo \(m<a\) ist und die \(O_0\) im Innern enthalten, einerseits und andererseits in Theile, wo \(m>a\) ist und deren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0058}{I}{42}\WHead{L}{42}{I. Grundlagen für eine allgemeine Theorie}}%
\Folio{R-0058}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0058}{42}}%
Begrenzung theils durch den Rand von \(T\), theils durch Linien, wo \(m=a\) ist, gebildet wird. Die Ordnung des Zusammenhangs der Fläche \(T\) wird durch diese Zerfällung entweder nicht geändert oder erniedrigt, die Fläche zerfällt daher, da diese Ordnung \(=-1\) ist, entweder in zwei Stücke von der Ordnung des Zusammenhangs 0 und \(-1\), oder in mehr als zwei Stücke. Letzteres aber ist unmöglich, weil dann wenigstens in Einem dieser Stücke \(m\) überall endlich und stetig und in allen Theilen der Begrenzung constant sein müsste, folglich entweder in einem Flächentheil einen constanten Werth, oder irgendwo --- in einem Punkte oder längs einer Linie --- einen Maximum- oder Minimumwerth haben müsste, gegen Art. 11, III. Die Punkte, wo \(m\) constant ist, bilden also in sich zurücklaufende allenthalben einfache Linien, welche ein den Punkt \(O_0\) einschliessendes Stück begrenzen, und zwar nimmt \(m\) nach Innen zu nothwendig ab, woraus folgt, dass bei einem positiven Umlaufe (wo nach Art. 8 \(s\) wächst) \(n\) soweit es stetig ist, stets zunimmt, und also, da es nur beim Uebertritt von der negativen auf die positive Seite der Linie \(l\) eine plötzliche Aenderung um \(-2\pi\)\WMark{*)}\PrintNote{R-0058-1}{42}{\WMark{*)}\, Da die Linie \(l\) von einem im Innern des Stücks gelegenen Punkte bis zu einem äussern führt, so muss sie, wenn sie dessen Begrenzung mehrmals schneidet, Einmal mehr von Innen nach Aussen, als von Aussen nach Innen gehen, und die Summe der plötzlichen Aenderungen von \(n\) während eines positiven Umlaufs ist daher stets \(=-2\pi\).} erleidet, jedem Werth zwischen 0 und \(2\pi\) Einmal von einem Vielfachen von \(2\pi\) abgesehen gleich wird. Setzen wir nun \(e^t=w\), so werden \(e^m\) und \(n\) Polarcoordinaten des Punktes \(Q\) in Bezug auf den Mittelpunkt des Kreises \(K\). Die Gesammtheit der Punkte \(Q\) bildet dann offenbar eine über \(K\) allenthalben einfach ausgebreitete Fläche \(S\); der Punkt \(Q_0\) derselben fällt auf den Mittelpunkt des Kreises; der Punkt \(Q'\) aber kann vermittelst der in \(n\) noch verfügbaren Constante auf einen beliebig gegebenen Punkt der Peripherie gerückt werden, w. z. b. w.

In dem Falle, wo der Punkt \(O_0\) ein Windungspunkt \((n-1)\)ter Ordnung ist, gelangt man, wenn nur \(\log(z-z_0)\) durch \(\frac{1}{n}\log(z-z_0)\) ersetzt wird, durch ganz ähnliche Schlüsse zum Ziele, deren weitere Ausführung man indess aus Art. 14 leicht ergänzen wird.

\begin{center}
\RDest{hist-1198}22.
\end{center}

Die vollständige Durchführung der Untersuchung des vorigen Artikels für den allgemeinern Fall, wo Einem Punkte der einen Fläche%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0059}{I}{43}\WHead{R}{43}{der Functionen einer veränderlichen complexen Grösse.}}%
\Folio{R-0059}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0059}{43}}%
mehrere Punkte der andern entsprechen sollen, und ein einfacher Zusammenhang für dieselben nicht vorausgesetzt wird, unterlassen wir hier, zumal da, aus geometrischem Gesichtspunkte aufgefasst, unsere ganze Untersuchung sich in einer allgemeinern Gestalt hätte führen lassen. Die Beschränkung auf ebene, einzelne Punkte ausgenommen, schlichte Flächen, ist nämlich für dieselbe nicht wesentlich; vielmehr gestattet die Aufgabe, eine beliebig gegebene Fläche auf einer andern beliebig gegebenen in den kleinsten Theilen ähnlich abzubilden, eine ganz ähnliche Behandlung. Wir begnügen uns, hierüber auf zwei \textls{Gauss}'sche Abhandlungen, die zu Art.~3 citirte und die disquis.\ gen.\ circa superf.\ art.~13, zu verweisen.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0060}{I}{44}\WHead{N}{}{}}%
\Folio{R-0060}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0060}{44}}%
\begin{center}\Large\textls{Inhalt.}\WMark{*)}\PrintNote{R-0060-1}{44}{\WMark{*)}\, Diese Inhaltsübersicht rührt fast vollständig von Riemann her.}\end{center}

\noindent\hfill{\scriptsize Seite}

\noindent\hangindent=2em\hangafter=1\RJump{hist-295}{\makebox[2em][r]{1.\ }Eine veränderliche complexe Grösse \(w = u + vi\) heisst eine Function einer andern veränderlichen Grösse \(z = x + yi\), wenn sie mit ihr sich so ändert, dass \(\dfrac{dw}{dz}\) von \(dz\) unabhängig ist. Diese Definition wird begründet durch die Bemerkung, dass dies immer stattfindet, wenn die Abhängigkeit der Grösse \(w\) von \(z\) durch einen analytischen Ausdruck gegeben ist}\RDots\makebox[2em][r]{\RNum{hist-295}{3}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-335}{\makebox[2em][r]{2.\ }Die Werthe der veränderlichen complexen Grössen \(z\) und \(w\) werden dargestellt durch die Punkte \(O\) und \(Q\) zweier Ebenen \(A\) und \(B\), ihre Abhängigkeit von einander als eine Abbildung der einen Ebene auf die andere.}\RSpace\makebox[2em][r]{\RNum{hist-335}{5}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-343}{\makebox[2em][r]{3.\ }Ist die Abhängigkeit eine solche (Art.~1), dass \(\dfrac{dw}{dz}\) von \(dz\) unabhängig ist, so findet zwischen dem Original und seinem Bilde Aehnlichkeit in den kleinsten Theilen statt}\RDots\makebox[2em][r]{\RNum{hist-343}{5}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-367}{\makebox[2em][r]{4.\ }Die Bedingung, dass \(\dfrac{dw}{dz}\) von \(dz\) unabhängig ist, ist identisch mit folgenden: \(\dfrac{\partial u}{\partial x} = \dfrac{\partial v}{\partial y}\), \(\dfrac{\partial u}{\partial y} = -\dfrac{\partial v}{\partial x}\cdot\) Aus ihnen folgen \(\dfrac{\partial^2 u}{\partial x^2} + \dfrac{\partial^2 u}{\partial y^2} = 0\), \(\dfrac{\partial^2 v}{\partial x^2} + \dfrac{\partial^2 v}{\partial y^2} = 0\)}\RDots\makebox[2em][r]{\RNum{hist-367}{6}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-395}{\makebox[2em][r]{5.\ }Als Ort des Punktes \(O\) wird für die Ebene \(A\) eine begrenzte über dieselbe ausgebreitete Fläche \(T\) substituirt. Windungspunkte dieser Fläche.}\RSpace\makebox[2em][r]{\RNum{hist-395}{7}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-425}{\makebox[2em][r]{6.\ }Ueber den Zusammenhang einer Fläche}\RDots\makebox[2em][r]{\RNum{hist-425}{9}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-513}{\makebox[2em][r]{7.\ }Das Integral \(\displaystyle\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT\), durch die ganze Fläche \(T\) erstreckt, ist gleich \(-\int(X\cos\xi + Y\cos\eta)\,ds\) durch ihre ganze Begrenzung, wenn \(X\) und \(Y\) beliebige in allen Punkten von \(T\) stetige Functionen von \(x\) und \(y\) sind}\RDots\makebox[2em][r]{\RNum{hist-513}{12}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-567}{\makebox[2em][r]{8.\ }Einführung der Coordinaten \(s\) und \(p\) des Punktes \(O\) in Bezug auf eine beliebige Linie. Die gegenseitige Abhängigkeit des Vorzeichens von \(ds\) und \(dp\) wird so festgesetzt, dass \(\dfrac{\partial x}{\partial s} = \dfrac{\partial y}{\partial p}\) ist}\RDots\makebox[2em][r]{\RNum{hist-567}{14}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-593}{\makebox[2em][r]{9.\ }Anwendung des Satzes im Art.~7, wenn in allen Flächentheilen}
\[\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y} = 0\]
\RJump{hist-593}{ist}\RDots\makebox[2em][r]{\RNum{hist-593}{15}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-705}{\makebox[2em][r]{10.\ }Bedingungen, unter welchen im Innern einer \(A\) einfach bedeckenden Fläche \(T\) eine Function \(u\), welche, allgemein zu reden, der Gleichung \(\dfrac{\partial^2 u}{\partial x^2} + \dfrac{\partial^2 u}{\partial y^2} = 0\) genügt, nebst allen ihren Differentialquotienten überall endlich und stetig ist}\RDots\makebox[2em][r]{\RNum{hist-705}{18}}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0061}{I}{45}\WHead{R}{45}{Inhalt.}}%
\Folio{R-0061}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0061}{45}}%
\noindent\hfill{\scriptsize Seite}

\noindent\hangindent=2em\hangafter=1\RJump{hist-791}{\makebox[2em][r]{11.\ }Eigenschaften einer solchen Function}\RDots\makebox[2em][r]{\RNum{hist-791}{21}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-842}{\makebox[2em][r]{12.\ }Bedingungen, unter welchen im Innern einer \(A\) einfach bedeckenden einfach zusammenhängenden Fläche \(T\) eine Function \(w\) von \(z\) überall nebst allen ihren Differentialquotienten endlich und stetig ist}\RDots\makebox[2em][r]{\RNum{hist-842}{23}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-874}{\makebox[2em][r]{13.\ }Unstetigkeiten einer solchen Function in einem inneren Punkte}\RDots\makebox[2em][r]{\RNum{hist-874}{24}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-890}{\makebox[2em][r]{14.\ }Ausdehnung der Sätze der Art.~12 und 13 auf Punkte im Innern einer beliebigen ebenen Fläche}\RDots\makebox[2em][r]{\RNum{hist-890}{25}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-923}{\makebox[2em][r]{15.\ }Allgemeine Eigenschaften der Abbildung einer in der Ebene \(A\) ausgebreiteten Fläche \(T\) auf eine in der Ebene \(B\) ausgebreitete Fläche \(S\), durch welche die Werthe einer Function \(w\) von \(z\) geometrisch dargestellt werden.}\RSpace\makebox[2em][r]{\RNum{hist-923}{28}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-971}{\makebox[2em][r]{16.\ }Das Integral \(\displaystyle\int\biggl[\Bigl(\frac{\partial\alpha}{\partial x} - \frac{\partial\beta}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial\alpha}{\partial y} + \frac{\partial\beta}{\partial x}\Bigr)^2\biggr]\,dT\), durch die ganze Fläche \(T\) erstreckt, erhält bei Aenderung von \(\alpha\) um stetige oder doch nur in einzelnen Punkten unstetige Functionen, die am Rande \(= 0\) sind, immer für Eine einen Minimumswerth und wenn man durch Abänderung in einzelnen Punkten hebbare Unstetigkeiten ausschliesst, nur für Eine}\RDots\makebox[2em][r]{\RNum{hist-971}{30}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1002}{\makebox[2em][r]{17.\ }Begründung eines im vorigen Art.\ vorausgesetzten Satzes mittelst der Grenzmethode}\RDots\makebox[2em][r]{\RNum{hist-1002}{31}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1033}{\makebox[2em][r]{18.\ }Ist in einer beliebigen zusammenhängenden, durch Querschnitte in eine einfach zusammenhängende \(T^*\) zerlegten ebenen Fläche \(T\) eine Function \(\alpha + \beta i\) von \(x\), \(y\) gegeben, für welche}
\[\int\biggl[\Bigl(\frac{\partial\alpha}{\partial x} - \frac{\partial\beta}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial\alpha}{\partial y} + \frac{\partial\beta}{\partial x}\Bigr)^2\biggr]\,dT,\]
\RJump{hist-1033}{durch die ganze Fläche erstreckt, endlich ist, so kann sie immer und nur auf eine Art in eine Function von \(z\) verwandelt werden durch Hinzufügung einer Function \(\mu + \nu i\) von \(x\), \(y\), welche so bedingt ist: 1) \(\mu\) ist am Rande \(= 0\), \(\nu\) in Einem Punkte gegeben. 2) Die Aenderungen von \(\mu\) sind in \(T\), die von \(\nu\) in \(T^*\) nur in einzelnen Punkten und nur so unstetig, dass \(\displaystyle\int\biggl[\Bigl(\frac{\partial\mu}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial\mu}{\partial y}\Bigr)^2\biggr]\,dT\) und \(\displaystyle\int\biggl[\Bigl(\frac{\partial\nu}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial\nu}{\partial y}\Bigr)^2\biggr]\,dT\) durch die ganze Fläche endlich bleiben und letztere an den Querschnitten beiderseits gleich}\RDots\makebox[2em][r]{\RNum{hist-1033}{33}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1085}{\makebox[2em][r]{19.\ }Ueberschlag über die hinreichenden und nothwendigen Bedingungen zur Bestimmung einer Function complexen Arguments innerhalb eines gegebenen Grössengebiets}\RDots\makebox[2em][r]{\RNum{hist-1085}{35}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1127}{\makebox[2em][r]{20.\ }Die frühere Bestimmungsweise einer Function durch Grössenoperationen enthält überflüssige Bestandtheile. Durch die hier durchgeführten Betrachtungen ist der Umfang der Bestimmungsstücke einer Function auf das nothwendige Mass zurückgeführt}\RDots\makebox[2em][r]{\RNum{hist-1127}{37}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1155}{\makebox[2em][r]{21.\ }Zwei gegebene einfach zusammenhängende Flächen können stets so auf einander bezogen werden, dass jedem Punkte der einen Ein mit ihm stetig fortrückender Punkt der andern entspricht und ihre entsprechenden kleinsten Theile ähnlich sind; und zwar kann zu Einem inneren Punkt und zu Einem Begrenzungspunkt der entsprechende beliebig gegeben werden. Dadurch ist für alle Punkte die Beziehung bestimmt}\RDots\makebox[2em][r]{\RNum{hist-1155}{39}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1198}{\makebox[2em][r]{22.\ }Schlussbemerkungen}\RDots\makebox[2em][r]{\RNum{hist-1198}{42}}

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0062,level=1]{Notes to I}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0062}{I-Notes}{46}\WHead{N}{}{}}%
\Folio{R-0062}{Works\enspace / \enspace I, notes}{rie-contents}{\PrintNumber{R-0062}{46}}%
\begin{center}
{\Large\textls{Anmerkungen.}}
\end{center}

(1) (zu Seite 3.) In Riemann's Papieren findet sich der folgende an diese Stelle gehörige Zusatz:

„Unter dem Ausdruck: die Grösse \(w\) ändert sich stetig mit \(z\) zwischen den Grenzen \(z = a\) und \(z = b\) verstehen wir: in diesem Intervall entspricht jeder unendlich kleinen Aenderung von \(z\) eine unendlich kleine Aenderung von \(w\) oder, greiflicher ausgedrückt: für eine beliebig gegebene Grösse \(\varepsilon\) lässt sich stets die Grösse \(\alpha\) so annehmen, dass innerhalb eines Intervalls für \(z\), welches kleiner als \(\alpha\) ist, der Unterschied zweier Werthe von \(w\) nie grösser als \(\varepsilon\) ist. Die Stetigkeit einer Function führt hiernach, auch wenn dies nicht besonders hervorgehoben ist, ihre beständige Endlichkeit mit sich.“

(2) (zu Seite 8.) Wenn hier nicht ein Versehen vorliegt, so ist der Ausdruck „von der Linken zur Rechten“ in einer der gewöhnlichen entgegengesetzten Bedeutung gebraucht, wonach der Sinn des Umkreisens vom Standpunkt eines im Mittelpunkt aufgestellten den kreisenden Punkt mit den Augen verfolgenden Beobachters beurtheilt wird.

(3) (zu Seite 18.) Zur Erläuterung dieser im Ausdruck etwas dunkeln Stelle kann folgendes Beispiel dienen:

\begin{center}
\setlength{\unitlength}{1.1pt}
\begin{picture}(158,112)
\moveto(0,0)\lineto(0,112)\lineto(158,112)\lineto(158,0)\closepath
\moveto(123.7,70)\curveto(119.1,89.9)(94,101.2)(67.7,95.1)\curveto(41.4,89)(23.7,67.9)(28.3,48)\curveto(32.9,28.1)(58,16.8)(84.3,22.9)\curveto(110.6,29)(128.3,50.1)(123.7,70)\closepath
\fillpath
\moveto(70,62)\curveto(70,70)(56,71)(50,63)\curveto(45,56)(52,42)(62,43)\curveto(70,45)(71,55)(70,62)\closepath
\fillpath
\moveto(96,64)\curveto(96,71)(101,77)(105,76)\curveto(109,75)(107,66)(102,60)\curveto(98,55)(95,56)(96,64)\closepath
\fillpath
\Line(70,62)(96,64)
\Line(79.5,62.7)(76.5,21.6)
\put(80,77){$T$}
\put(71,63.5){$a$}
\put(81.5,65.5){$c$}
\put(89.5,65.5){$b$}
\put(78.5,24){$d$}
\end{picture}
\end{center}

In der beistehenden Figur ist \(T\) eine dreifach zusammenhängende Fläche. \((ab)\) sei der erste Querschnitt \(q_1\), \((cd)\) der zweite \(q_2\). Man hat hier drei verschiedene constante Werthdifferenzen der Function
\[
Z = \int\limits_{O_0}^{O} \left(Y \frac{\partial x}{\partial s} - X \frac{\partial y}{\partial s}\right) ds
\]
zu unterscheiden. Diese seien: an der Strecke \((ac)\): \(A\), an der Strecke \((cb)\): \(B\), an der Strecke \((cd)\): \(C\). Durchläuft man also zuerst \((cd)\), so kann hier \(C\) irgend einen Werth haben. Durchläuft man hierauf \((bc)\), so kann hier \(B\) einen andern beliebigen Werth haben. An \((ac)\) ist aber hiernach die constante Werthdifferenz \(A\) der Function \(Z\) völlig bestimmt, nämlich (wenn die Vorzeichen passend bestimmt werden) \(A = B + C\). Auf ähnliche Weise schliesst man allgemein, dass, so oft beim Rückwärtsdurchlaufen des Querschnittsystems ein schon durchlaufener Querschnitt einmündet, die Aenderung, welche die constante Werthdifferenz der Function dadurch erfährt, vollkommen bestimmt ist.

(4) (zu Seite 20.) Die Formel
\[
\int \frac{\partial u}{\partial p}\, ds = 0
\]
wird erhalten, wenn man in dem Integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0063}{I-Notes}{47}\WHead{R}{47}{Anmerkungen.}}%
\Folio{R-0063}{Works\enspace / \enspace I, notes}{rie-contents}{\PrintNumber{R-0063}{47}}%
\[
\int \left(u \frac{\partial u'}{\partial p} - u' \frac{\partial u}{\partial p}\right) ds
\]
\(u' = 1\) annimmt, wodurch es, über die Begrenzung eines Flächenstücks ausgedehnt, in dem \(u\) die Voraussetzungen des Art. 10 erfüllt, verschwindet.

(5) (zu Seite 30.) Das Beweisverfahren des Art. 16 wird von Riemann später (Theorie der Abel'schen Functionen, Abh. VI dieser Ausgabe Nr. 3 und Nr. 4, Art. 1) als \textls{Dirichlet'sches Princip} bezeichnet (auf Grund Dirichlet'scher Vorlesungen). Auch Gauss wendet ähnliche Schlüsse an (Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte, Werke Bd. V). In späterer Zeit ist die Bündigkeit dieser Schlussweise angefochten worden; besonders wird, und mit Recht, die Evidenz der Existenz eines Minimums für das Integral \(\varOmega\) bestritten. Die Richtigkeit des Satzes selbst, der durch diesen Schluss bewiesen werden soll, der den functionentheoretischen Arbeiten von Riemann ihren eigenthümlich einfachen und allgemeinen Charakter verleiht, ist durch neuere Forschungen auf anderer Grundlage bewiesen. (Vgl. besonders die einschlagenden Arbeiten von H. A. Schwarz, Monatsberichte der Berliner Akademie, October 1870, Journal f. Mathematik Bd. 74, auch gesammelte Abhandlungen, und C. Neumann, Untersuchungen über das logarithmische und Newton'sche Potential, Leipzig 1877; Vorlesungen über Riemann's Theorie der Abel'schen Integrale, 2. Auflage, Leipzig 1884.)

(6) (zu Seite 33.) Die folgenden Bemerkungen sind fast wörtlich den in Riemann's handschriftlichem Nachlass gefundenen Entwürfen zu Art. 17 entnommen und dienen theils zur Erläuterung, theils zur Ergänzung der Untersuchung.

Von den Werthen \(P_1\) und \(P_2\) kann auch einer überall \(= 0\) genommen werden, wenn nur \(T'\) eine endliche Breite behält, wodurch unser Beweis auf den Fall anwendbar wird, wo die Unstetigkeit längs eines Theils der Begrenzung einträte, oder durch Abänderung von \(\gamma\) längs einer Linie im Innern entstanden wäre. Für \(m\) ist deshalb nicht geradezu der kleinste Werth von \((\gamma_1 - \gamma_2)^2\) in dem angegebenen Intervall von \(p_1\) und \(p_2\) gesetzt, damit der Beweis auch auf den Fall anwendbar ist, wo \(\gamma\) unendlich viele Maxima und Minima, also z. B. in der Nähe der Unstetigkeitslinie den Werth \(\sin \dfrac{1}{p}\), hätte.

In ähnlicher Weise lässt sich zeigen, dass \(L\) über alle Grenzen wächst, wenn \(\lambda\) sich einer Function \(\gamma\) unbegrenzt nähert, die in einem Punkt \(O'\) so unstetig wird, dass in einem Theil einer mit dem Radius \(\varrho\) um \(O'\) beschriebenen Kreislinie \(\varrho \dfrac{\partial \gamma}{\partial x}\), \(\varrho \dfrac{\partial \gamma}{\partial y}\) für ein unendlich kleines \(\varrho\) sich einer endlichen Grenze nähern oder unendlich werden.

Es lässt sich in diesem Fall ein Werth \(R\) von \(\varrho\) so annehmen, dass unterhalb desselben
\[
\varrho^2 \int\limits_{0}^{2\pi} \left[\left(\frac{\partial\gamma}{\partial x}\right)^2 + \left(\frac{\partial\gamma}{\partial y}\right)^2\right] d\varphi
\]
nicht 0 wird. Bezeichnen wir den kleinsten Werth dieser Grösse in diesem Intervall durch \(a\), so wird der Beitrag eines zwischen \(\varrho=R\) und \(\varrho=r\) (wo \(r<R\)) enthaltenen Kreisringes zu \(L\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0064}{I-Notes}{48}\WHead{L}{48}{Anmerkungen.}}%
\Folio{R-0064}{Works\enspace / \enspace I, notes}{rie-contents}{\PrintNumber{R-0064}{48}}%
\[
\int\limits_r^R d\varrho \int\limits_0^{2\pi} \left[\left(\frac{\partial\gamma}{\partial x}\right)^2 + \left(\frac{\partial\gamma}{\partial y}\right)^2\right] \varrho\, d\varphi > \int\limits_r^R \frac{a}{\varrho}\, d\varrho >\Sic{4} a\,(\log R - \log r)
\]
und folglich, wenn man \(r = Re^{-\frac{C}{a}}\) annimmt, \(> C\). Wählt man also zur Begrenzung von \(T'\) einen Kreis, wo \(\varrho < Re^{-\frac{C}{a}}\), so wird der aus dem übrigen \(T\) stammende Theil von \(L\) und folglich \(L\) selbst, wie auch \(\lambda\) im Innern des Kreises angenommen werden möge, \(> C\).

(Diese Untersuchung bezieht sich zwar zunächst auf einen Punkt, der kein Windungspunkt und kein Begrenzungspunkt ist, erleidet aber eine wesentliche Aenderung nur für einen Begrenzungspunkt, wo die Fläche eine Spitze, d. h. ihre Begrenzung einen Rückkehrpunkt hat. Die Bestimmung eines Grades der Unstetigkeit, welchen \(\lambda\) nicht erreichen kann, beruht indess auch hier auf denselben Principien und wir begnügen uns daher mit der Andeutung dieses Falles.)

Es liefert also, wenn der Flächentheil, wo \(\lambda\) und \(\gamma\) verschieden sind, unendlich klein wird, im Fall einer Unstetigkeitslinie \(T'\) selbst, im Fall eines Unstetigkeitspunktes der übrige Theil von \(T\) einen unendlichen Beitrag zu \(L\), und unsere Behauptung ist daher, wenn die Unstetigkeit den hier vorausgesetzten Grad erreicht, gerechtfertigt. Ihre Gültigkeit in diesem Umfang genügt für uns und in der That wird sie für leichtere Unstetigkeiten unrichtig, wie z. B. wenn \(\gamma\) in der Entfernung \(\varrho\) des Punktes \(O\) vom Unstetigkeitspunkt \(= \left(\log \dfrac{1}{\varrho}\right)^{\mu}\) und \(\mu < \frac{1}{2}\) ist. Wir geben daher dem ersten Theil des Satzes im Art. 16 folgende Beschränkung: Das Integral \(\varOmega\) hat, \(\omega = \alpha + \lambda\) gesetzt, entweder für eine der Functionen \(\lambda\) ein Minimum, oder \(\lambda\) nimmt, während \(\varOmega\) sich einem kleinsten Grenzwerth nähert, doch nur in einzelnen Punkten eine Unstetigkeit an, bei welcher die Ordnung von \(\dfrac{\partial\lambda}{\partial x}\), \(\dfrac{\partial\lambda}{\partial y}\), wenn sie unendlich werden, die Einheit nicht erreicht.

Eine Unstetigkeit der Function \(\omega\), die durch Abänderung eines Werthes in einem Punkt hebbar ist, muss z. B. eintreten, wenn in der Fläche irgendwo ein Stich, also ein einzelner Begrenzungspunkt, wo \(\lambda = 0\) sein müsste, angenommen würde.

(7) (zu Seite 39.) Spätere Untersuchungen haben dargethan, dass die Kraft analytischer Ausdrücke weiter reicht, als es nach diesem Ausspruch von Riemann den Anschein hat. Merkwürdige Beispiele hiervon hat zuerst Seidel gegeben; (Crelles Journal Bd. 73, S. 279), der unter anderem analytische Ausdrücke, die von \(z\) abhängen, aufgestellt hat, die in einem Kreis gleich einer beliebigen Function von \(z\), \textls{ausserhalb} \(= 0\) sind, oder die überall mit Ausnahme einer Kreisperipherie \(= 0\), auf der Kreisperipherie \(= 1\) sind. Lässt man bestimmte Integrale zu, so kann man sogar noch weiter gehen und z. B. \(x\) oder \(y\) oder \(\sqrt{x^2 + y^2}\) als Function von \(z = x + yi\) darstellen.

Weierstrass hat gezeigt (zur Functionentheorie, Monatsberichte der Berliner Akademie, August 1880, auch in der Sammlung von Abhandlungen aus der Functionenlehre, Berlin 1886), wie man unendliche Reihen finden kann, deren Glieder rationale Functionen von \(z\) sind, die in einer beliebigen Anzahl verschiedener Gebiete der Variablen \(z\) verschiedene beliebig gegebene Functionen von \(z\) darstellen.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0065,level=1]{II. The distribution of electrostatic charge}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0065}{II}{49}\WHead{N}{}{}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{4}}%
\Folio{R-0065}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0065}{49}}%
\begin{center}
{\Large II.}

{\large Ueber die Gesetze der Vertheilung von Spannungselectricität in ponderabeln Körpern, wenn diese nicht als vollkommene Leiter oder Nichtleiter, sondern als dem Enthalten von Spannungselectricität mit endlicher Kraft widerstrebend betrachtet werden.}

{\small\textbf{(Amtlicher Bericht über die 31. Versammlung deutscher Naturforscher und Aerzte zu Göttingen im September 1854.\WMark{*)}\PrintNote{R-0065-1}{49}{\WMark{*)}\, \textbf{Vortrag gehalten am 21. Sept. 1854.}}}}
\end{center}

Mittelst der sinnreichen Werkzeuge für Spannungselectricität, welche Herr Prof.\ \textls{Kohlrausch} in der gestrigen Sitzung dieser Section erwähnte, hat derselbe auch die Bildung des Rückstandes in der Leydener Flasche und in andern Apparaten zur Bindung von Electricität untersucht. Diese Erscheinung ist im Wesentlichen folgende: Wenn man eine Leydener Flasche, nachdem sie längere Zeit geladen gestanden hat, entladet und sie dann eine Zeit lang isolirt stehen lässt, so tritt nach einiger Zeit eine merkliche Ladung wieder auf. Sie führt zu der Annahme, dass bei der ersten Entladung nur ein Theil der geschiedenen Electricitätsmenge sich wieder vereinigte, ein Theil aber in der Flasche zurückblieb. Den ersten Theil nennt man die disponible Ladung, den zweiten den Rückstand. Die Genauigkeit der Messungen, welche Herr Prof.\ \textls{Kohlrausch} über das Sinken der disponibeln Ladung und über das Wiederauftreten des Rückstandes angestellt hat, reizte mich, an derselben ein aus andern Gründen wahrscheinliches Gesetz zu prüfen, welches eine in der bisherigen Theorie der Spannungselectricität vorhandene Lücke ausfüllt.

Bekanntlich beziehen sich die mathematischen Untersuchungen über Spannungselectricität auf ihre Vertheilung in vollkommenen und völlig isolirten Leitern; man betrachtet also die ponderabeln Körper entweder als absolute Leiter oder als absolute Nichtleiter. Eine Folge davon ist, dass nach dieser Theorie sich beim Gleichgewicht die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0066}{II}{50}\WHead{L}{50}{II. Ueber die Gesetze der Vertheilung von Spannungselectricität etc.}}%
\Folio{R-0066}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0066}{50}}%
gesammte Spannungselectricität nur an den Grenzflächen der Leiter und Isolatoren ansammelt. Zugestandenermassen aber ist dies eine blosse Fiction. In der Natur wird es weder einen Körper geben, in welchen durchaus keine Spannungselectricität eindringen kann, noch einen Körper, in welchem sich die gesammte Spannungselectricität auf eine mathematische Fläche zusammenziehen kann. Man muss vielmehr annehmen, dass die ponderabeln Körper dem Aufnehmen oder dem Enthalten von Spannungselectricität mit endlicher Kraft widerstreben, und zwar ist die Annahme, deren Consequenzen sich der Erfahrung gemäss zeigen, die, dass sie nicht dem electrisch Werden oder dem Aufnehmen von Spannungselectricität, sondern dem electrisch Sein oder dem Enthalten von Spannungselectricität widerstreben. Das Gesetz dieses Widerstrebens ist, je nach der dualistischen oder unitarischen Vorstellungsart, folgendes. Nach der dualistischen Vorstellungsart, nach welcher die Spannungselectricität der Ueberschuss der positiven Electricität über die negative ist, muss man in jedem Punkte des ponderabeln Körpers eine Ursache annehmen, welche mit einer der Dichtigkeit dieses Ueberschusses proportionalen Intensität die Dichtigkeit der Electricität gleichen Zeichens --- derjenigen, welche im Ueberschuss vorhanden ist --- zu vermindern und die der entgegengesetzten zu vermehren strebt. Nach der unitarischen Auffassungsweise, nach welcher die Spannungselectricität der Ueberschuss der in dem Körper enthaltenen Electricität über die ihm natürliche ist, muss man in jedem Punkte desselben eine Ursache annehmen, welche mit einer der Dichtigkeit dieses Ueberschusses proportionalen Intensität die Dichtigkeit der Electricität zu vermindern oder bei negativem Ueberschuss zu vermehren strebt. Ausser dieser Bewegungsursache hat man nun, wenn keine merklichen thermischen oder magnetischen oder voltainductorischen Wirkungen und Einflüsse stattfinden, und die ponderabeln Körper gegen einander ruhen, nur noch die dem Coulomb'schen Gesetz gemässe electromotorische Kraft in Rechnung zu ziehen. Unter denselben Umständen kann man für die Abhängigkeit der erfolgten Bewegung von den Bewegungsursachen Proportionalität zwischen electromotorischer Kraft und Stromintensität annehmen.

Um diese Bewegungsgesetze in Formeln auszudrücken, seien \(x, y, z\) rechtwinklige Coordinaten und im Punkte \((x, y, z)\) zur Zeit \(t\) die Dichtigkeit der Spannungselectricität \(\varrho\), und \(u\) der \(4\pi^{\mathrm{te}}\) Theil des Potentials der gesammten Spannungselectricität nach Gauss'scher Definition, nach welcher das Potential in einem bestimmten Punkte gleich ist dem Integral über sämmtliche Massen Spannungselectricität, jede dividirt durch die Entfernung von diesem Punkte. Die dem Coulomb'schen Gesetz%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0067}{II}{51}\WHead{R}{51}{II. Ueber die Gesetze der Vertheilung von Spannungselectricität etc.}\WSig{}{4*}}%
\Folio{R-0067}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0067}{51}}%
gemässe electromotorische Kraft ist dann, nach den Richtungen der drei Axen zerlegt, proportional
\[ -\frac{\partial u}{\partial x},\quad -\frac{\partial u}{\partial y},\quad -\frac{\partial u}{\partial z}, \]
die von der Reaction des ponderabeln Körpers herrührende proportional
\[ -\frac{\partial\varrho}{\partial x},\quad -\frac{\partial\varrho}{\partial y},\quad -\frac{\partial\varrho}{\partial z}. \]
\noindent Die Componenten der electromotorischen Kraft können also gleich gesetzt werden
\[ -\frac{\partial u}{\partial x}-\beta^2\frac{\partial\varrho}{\partial x},\quad -\frac{\partial u}{\partial y}-\beta^2\frac{\partial\varrho}{\partial y},\quad -\frac{\partial u}{\partial z}-\beta^2\frac{\partial\varrho}{\partial z}, \]
\noindent wo \(\beta^2\) nur von der Natur des ponderabeln Körpers abhängt. Diesen sind nun die Componenten der Stromintensität proportional, sie sind also \(=\alpha\xi\), \(\alpha\eta\), \(\alpha\zeta\), wenn man durch \(\xi\), \(\eta\), \(\zeta\) die Componenten der Stromintensität und durch \(\alpha\) eine von der Natur des ponderabeln Körpers abhängige Constante bezeichnet.

Verbindet man hiermit die phoronomische Gleichung
\[ \frac{\partial\varrho}{\partial t}+\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}+\frac{\partial\zeta}{\partial z}=0, \]
\noindent welche man erhält, indem man die in das Raumelement \(dx\,dy\,dz\) im Zeitelement \(dt\) einströmende Electricitätsmenge auf doppelte Weise ausdrückt, und die Gleichung
\[ \frac{\partial^2 u}{\partial x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial z^2}=-\varrho, \]
\noindent welche aus dem Begriffe des Potentials folgt, so erhält man, indem man erstere mit \(\alpha\) multiplicirt und für \(\xi\), \(\eta\), \(\zeta\) ihre Werthe setzt, die Gleichung
\[ \alpha\frac{\partial\varrho}{\partial t}+\varrho-\beta^2\left\{\frac{\partial^2\varrho}{\partial x^2}+\frac{\partial^2\varrho}{\partial y^2}+\frac{\partial^2\varrho}{\partial z^2}\right\}=0. \]

Diese giebt für \(u\) eine partielle Differentialgleichung, welche in Bezug auf \(t\) vom ersten, in Bezug auf die Raumcoordinaten vom vierten Grade ist, und um von einem bestimmten Zeitpunkte an \(u\) innerhalb des ponderabeln Körpers allenthalben vollständig zu bestimmen, werden ausser dieser Gleichung in jedem Punkte desselben Eine Bedingung für die Anfangszeit und für die Folge in jedem Oberflächenpunkte zwei Bedingungen erforderlich sein.

Ich werde nun die Consequenzen dieser Gesetze in einigen besonderen Fällen mit der Erfahrung vergleichen.

Für das Gleichgewicht (in einem System isolirter Leiter) ist%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0068}{II}{52}\WHead{L}{52}{II. Ueber die Gesetze der Vertheilung von Spannungselectricität etc.}}%
\Folio{R-0068}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0068}{52}}%
\[ \frac{\partial u}{\partial x} + \beta^2\,\frac{\partial \varrho}{\partial x} = 0, \quad \frac{\partial u}{\partial y} + \beta^2\,\frac{\partial \varrho}{\partial y} = 0, \quad \frac{\partial u}{\partial z} + \beta^2\,\frac{\partial \varrho}{\partial z} = 0 \]

\noindent oder
\[ u + \beta^2\varrho = \text{Const.}, \]

\noindent oder, da
\[ -\varrho = \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}, \]
\[ u - \beta^2\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\right) = \text{Const.} \]

\noindent Für die Stromausgleichung oder den Beharrungszustand der Vertheilung (im Schliessungsbogen constanter Ketten) ist
\[ \frac{\partial \varrho}{\partial t} = 0 \]

\noindent oder
\[ \varrho - \beta^2\left(\frac{\partial^2 \varrho}{\partial x^2} + \frac{\partial^2 \varrho}{\partial y^2} + \frac{\partial^2 \varrho}{\partial z^2}\right) = 0. \]

Wenn nun die Länge \(\beta\) gegen die Dimensionen des ponderabeln Körpers sehr klein ist, so nimmt \(u - \text{Const.}\) im erstern Falle und \(\varrho\) im zweiten von der Oberfläche ab sehr schnell ab und ist im Innern überall sehr klein, und zwar ändern sich diese Grössen mit dem Abstande \(p\) von der Oberfläche nahe wie \(e^{-\frac{p}{\beta}}\). Dieser Fall wird bei den metallischcn\Sic{5} Leitern angenommen werden müssen; wird \(\beta = 0\) gesetzt, so erhält man die bekannten Formeln für vollkommene Leiter.

Bei der Anwendung dieser Gesetze auf die Rückstandsbildung in der Leydener Flasche musste ich, da Angaben über die Dimensionen der Apparate fehlten, annehmen, dass die Dimensionen derselben gegen den Abstand der Belegungen als unendlich gross betrachtet werden dürften. Mit der Ausführung der Rechnung wage ich die verehrten Anwesenden nicht zu ermüden und begnüge mich das Resultat derselben anzugeben.

Aus den Messungen des Herrn Prof. \textls{Kohlrausch} hatte sich ergeben, dass die disponible Ladung, als Function der Zeit betrachtet, nahe durch eine Parabel dargestellt wird, dass jedoch der Parameter der Parabel, welche sich der Ladungscurve am nächsten anschliesst, langsam abnimmt, so dass wenn man die anfängliche Ladung durch \(L_0\), die zur Zeit \(t\) durch \(L_t\) bezeichnet, \(\dfrac{L_0 - L_t}{\sqrt{t}}\) eine Grösse ist, welche mit wachsendem \(t\) allmählich abnimmt.

Dasselbe ergab sich auch aus der Rechnung, wenn angenommen wurde, dass sowohl \(\alpha\) als \(\beta^2\) beim Glase, wie dies von vorn herein zu erwarten war, sehr gross sei und als unendlich gross betrachtet%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0069}{II}{53}\WHead{R}{53}{II. Ueber die Gesetze der Vertheilung von Spannungselectricität etc.}}%
\Folio{R-0069}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0069}{53}}%
werden dürfe, während ihr Quotient endlich bleibt. Eine schärfere Vergleichung der Rechnung mit den Beobachtungen habe ich nicht angestellt, namentlich aus dem Grunde, weil mir Angaben über die Dimensionen der Apparate und überhaupt alle Mittel fehlten, die wegen der Abweichungen von den Voraussetzungen der Rechnung nöthigen Correctionen zu bestimmen. Es wäre eine solche namentlich zur Bestimmung der electrischen Constanten des Glases zu wünschen. Doch halte ich das hier aufgestellte Gesetz für die Vertheilung der Spannungselectricität für vollkommen durch die Messungen des Herrn Prof. \textls{Kohlrausch} bestätigt.

Ich darf wohl noch in der Kürze die Anwendung dieses Gesetzes auf einen andern Gegenstand besprechen.

Bekanntlich wird die Fortpflanzung der galvanischen Ströme in metallischen Leitern und die in Folge derselben stattfindende Stromausgleichung bei constanten oder langsam sich ändernden electromotorischen Kräften durch die dabei auftretende Spannungselectricität bewirkt. Dieser Vorgang ist wegen seiner ungemein kurzen Dauer und der hinzukommenden thermischen und magnetischen Wirkungen nur in seinen Resultaten der experimentalen Forschung zugänglich, und die einzigen experimentellen Bestimmungen, welche wir darüber haben, sind die Messungen der Fortpflanzungsgeschwindigkeit in Telegraphendrähten und die \textls{Ohm}'schen Gesetze der Stromausgleichung. Eine genauere Analyse der \textls{Ohm}'schen Gesetze führt indess ebenfalls zu der hier gemachten Annahme, und ich wurde in der That dadurch zuerst auf sie geführt.

\textls{Ohm} bestimmt die Stromvertheilung bei der Stromausgleichung durch folgende zwei Bedingungen:

1) Um die den wirklich erfolgten Stromintensitäten proportionalen electromotorischen Kräfte zu erhalten, muss man zu den äussern electromotorischen Kräften Kräfte hinzufügen, welche die Differentialquotienten Einer Function des Orts, der Spannung, sind.

2) Bei der Stromausgleichung strömt in jeden Theil des ponderabeln Leiters eben so viel Electricität ein als aus.

\textls{Ohm} glaubte nun, dass die Spannung, diese Function des Orts, von welcher die inneren electromotorischen Kräfte die Differentialquotienten sind, von der Spannungselectricität so abhinge, dass sie ihrer Dichtigkeit proportional sei, welche Annahme in der That das Zustandekommen beider Bedingungen erklärt. Aber es haben schon, fast gleichzeitig, Herr Prof. \textls{Weber}\WMark{*)}\PrintNote{R-0069-1}{53}{\WMark{*)}\, Abhandlungen d. k. sächs. Ges. d. W. 1852, I. S. 293.} und \textls{Kirchhoff}\WMark{**)}\PrintNote{R-0069-2}{53}{\WMark{**)}\, Poggendorff's Annalen. Bd. 79, S. 506.} darauf aufmerksam%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0070}{II}{54}\WHead{L}{54}{II. Ueber die Gesetze der Vertheilung von Spannungselectricität etc.}}%
\Folio{R-0070}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0070}{54}}%
gemacht, dass dann die Electricität im Gleichgewicht sein müsste, wenn sie den ponderabeln Körper mit gleichmässiger Dichtigkeit erfüllte, während sie doch der Erfahrung nach beim Gleichgewicht auf der Oberfläche vertheilt ist. Die Spannung muss eine Function sein, welche beim Gleichgewicht im ganzen Leiter constant ist, und also vielmehr dem Potential der Spannungselectricität proportional sein, und diese innern electromotorischen Kräfte sind mit den dem Coulombschen Gesetz gemässen identisch.

Diese Ansicht über die Spannung wurde auch von den meisten Forschern angenommen. Dabei aber blieb es ununtersucht, durch welche Ursachen bei der Stromausgleichung die zweite Bedingung hergestellt wurde, dass in jedem ponderabeln Körpertheil die Electricitätsmenge constant bleibe.

Nach der dualistischen Auffassung muss sowohl die positive als die negative Electricitätsmenge constant bleiben; dass kein merklicher Ueberschuss Einer Electricität sich bilde, scheint man, wenigstens so lange man auf die Grössenverhältnisse nicht näher eingeht, aus der Anziehung der entgegengesetzten Electricitäten nach dem Coulomb'schen Gesetz erklären zu können, und man muss dann noch eine Ursache, dass die neutrale Electricität in jedem Körpertheil constant bleibe, also einen Druck des Ponderabile auf sie, annehmen. Diese Annahme habe ich auf Anregung des Herrn Prof. \textls{Weber} schon vor mehreren Jahren der Rechnung zu unterwerfen gesucht, ohne zu einem befriedigenden Resultat zu gelangen.

Nach unitarischer Auffassung bedarf es nur einer Ursache, welche die in einem ponderabeln Körpertheil enthaltene Electricitätsmenge constant zu erhalten strebt. Man wird so geradeswegs zu der obigen Annahme geführt, dass jeder ponderabele Körper Electricität von bestimmter Dichtigkeit zu besitzen strebt und sowohl einem grösseren als einem geringeren erfüllt Sein widerstrebt. Das Gesetz dieses Widerstrebens kann man so annehmen, wie es sich für das Glas durch die Erfahrung bestätigt hat.

Diese Betrachtungen führen also dazu, die ursprüngliche \textls{Franklin}'sche Auffassung der electrischen Erscheinungen als diejenige anzunehmen, welche man für das tiefere Eindringen in den Zusammenhang dieser Erscheinungen unter sich und mit andern Erscheinungen zu Grunde zu legen und der weitern Aus- und Umbildung nach den Geboten und Winken der Erfahrung zu unterwerfen hat.

Möchten sie in dem Kreise bewährter Forscher, vor denen ich sie zu entwickeln die Ehre hatte, einer nähern Prüfung werth gefunden werden.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0071,level=1]{III. Nobili's coloured rings}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0071}{III}{55}\WHead{N}{}{}}%
\Folio{R-0071}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0071}{55}}%
\begin{center}
{\Large III.}

{\large Zur Theorie der \textls{Nobili}'schen Farbenringe.}

{\small (Aus Poggendorff's Annalen der Physik und Chemie.\ \ Bd. 95, 28. März 1855.)}
\end{center}

Die \textls{Nobili}'schen Farbenringe bilden ein schätzbares Mittel, die Gesetze der Stromverzweigung in einem durch Zersetzung leitenden Körper experimentell zu studiren. Die Erzeugungsweise dieser Ringe ist folgende. Man übergiesst eine Platte von Platin, vergoldetem Silber oder Neusilber mit einer Auflösung von Bleioxyd in concentrirter Kalilauge und lässt den Strom einer starken galvanischen Batterie durch die Spitze eines feinen in eine Glasröhre eingeschmolzenen Platindrahts in die Flüssigkeitsschicht ein- und durch die Platte austreten. Das Anion, Bleisuperoxyd nach \textls{Beetz}, lagert sich dann auf der Metallplatte in einer zarten durchsichtigen Schicht ab, welche je nach der Entfernung vom Eintrittspunkte des Stroms verschiedene Dicke besitzt, so dass die Platte nach Entfernung der Flüssigkeit \textls{Newton}'sche Farbenringe zeigt. Aus diesen Farbenringen lässt sich dann die relative Dicke der Schicht in verschiedenen Entfernungen bestimmen und hieraus mittelst des \textls{Faraday}'schen Gesetzes, nach welchem die Menge der abgeschiedenen Substanz der durchgegangenen Electricitätsmenge allenthalben proportional sein muss, die Stromvertheilung beim Austritt aus der Flüssigkeit ableiten.

Der erste Versuch, die Stromvertheilung durch Rechnung zu bestimmen und das gefundene Resultat mit der Erfahrung zu vergleichen, ist von E.~\textls{Becquerel} gemacht worden. Derselbe hat vorausgesetzt, dass die Ausdehnung der Flüssigkeitsschicht gegen ihre Dicke als unendlich gross betrachtet werden dürfe, der Strom durch einen Punkt ihrer Oberfläche eintrete und sich nach den \textls{Ohm}'schen Gesetzen in derselben ausbreite. Er glaubt nun bei diesen Voraussetzungen ohne merklichen Fehler die Strömungscurven als gerade Linien betrachten%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0072}{III}{56}\WHead{L}{56}{III. Zur Theorie der Nobili'schen Farbenringe.}}%
\Folio{R-0072}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0072}{56}}%
zu können und leitet aus dieser Annahme das Gesetz ab, dass die Dicke der niedergeschlagenen Schicht dem Abstande vom Eintrittspunkte umgekehrt proportional sein müsste, welches Gesetz er experimentell bestätigt habe.

Herr \textls{Du-Bois-Reymond} hat dagegen in einem vor der physikalischen Gesellschaft zu Berlin gehaltenen Vortrage gezeigt, dass bei Voraussetzung gerader Strömungslinien die Dicke der in ihrem Endpunkte abgeschiedenen Substanz vielmehr dem Cubus ihrer Länge umgekehrt proportional sich ergiebt und dadurch Herrn \textls{Beetz} zu einer Reihe von dem Anschein nach bestätigenden Versuchen veranlasst, welche in Poggendorff's Annalen Bd. 71, S. 71 beschrieben sind und viel Vertrauen erwecken.

Die genaue Rechnung indessen lehrt, dass die Voraussetzung gerader Strömungslinien unzulässig ist und ein ganz falsches Resultat liefert. Allerdings sind die Strömungslinien, wenigstens bei grösserer Entfernung ihres Austrittspunktes (da sie zwischen zwei sehr nahen Parallel-Linien liegen und höchstens einen Wendepunkt besitzen), in dem mittleren Theile ihres Laufes in beträchtlicher Ausdehnung sehr wenig gekrümmt; hieraus aber darf man keineswegs schliessen, dass sie ohne merklichen Fehler durch gerade von ihrem Eintrittspunkte nach ihrem Austrittspunkte gehende Linien ersetzt werden können. Ich werde zunächst die bei genauer Rechnung aus den Voraussetzungen der Herren E.~\textls{Becquerel} und \textls{Du-Bois-Reymond} fliessenden Folgerungen entwickeln und schliesslich auf die Versuche des Herrn \textls{Beetz} zurückzukommen mir erlauben.

Ich nehme an, dass der Eintritt des Stromes in die durch zwei horizontale Ebenen begrenzte Flüssigkeitsschicht in einem Punkte stattfinde, und bezeichne für einen Punkt derselben den Horizontalabstand vom Einströmungspunkt durch \(r\), die Höhe über der unteren Grenzfläche durch \(z\), die Erhebung seiner Spannung über die Spannung an der oberen Seite dieser Grenzfläche durch \(u\).\WMark{(\textsuperscript{1})} Ferner sei die Stärke des ganzen Stromes \(S\), der specifische Leitungswiderstand der Flüssigkeit \(w\), im Einströmungspunkt \(z=\alpha\), an der Oberfläche \(z=\beta\). Es muss nun \(u\) als Function von \(r\) und \(z\) bestimmt werden; die Stromintensität im Punkte \((r,0)\), welcher nach dem \textls{Faraday}'schen Gesetz die gesuchte Dicke der dort niedergeschlagenen Schicht proportional sein muss, ist dann gleich dem Werthe von \(\frac{1}{w}\frac{\partial u}{\partial z}\) in diesem Punkte.

Wird zunächst vorausgesetzt, dass die Ausdehnung der Flüssigkeitsschicht gegen ihre Dicke als unendlich gross betrachtet werden dürfe, so sind die Bedingungen zur Bestimmung von \(u\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0073}{III}{57}\WHead{R}{57}{III. Zur Theorie der Nobili'schen Farbenringe.}}%
\Folio{R-0073}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0073}{57}}%
\begin{alignat*}{2}
&\text{für } -\infty<r<\infty,\ 0<z<\beta, \tag*{(1)}\\
&&\frac{\partial^2u}{\partial r^2}+\frac{1}{r}\frac{\partial u}{\partial r}+\frac{\partial^2u}{\partial z^2}&=0;\\
&\text{für } -\infty<r<\infty,\ z=0,\qquad\qquad &u&=0; \tag*{(2)}\\
&\text{für } -\infty<r<\infty,\ z=\beta,\qquad\qquad &\frac{\partial u}{\partial z}&=0; \tag*{(3)}\\
&\text{für } r=\pm\infty,\ 0<z<\beta,\qquad\qquad &u&\ \text{endlich}; \tag*{(4)}\\
&\text{für } r=0,\ z=\alpha, \tag*{(5)}
\end{alignat*}
\[
\left.\begin{aligned}
u&=\frac{wS}{4\pi}\,\frac{1}{\sqrt{rr+(z-\alpha)^2}}\\
\text{oder}\quad&=\frac{wS}{2\pi}\,\frac{1}{\sqrt{rr+(z-\alpha)^2}}
\end{aligned}\right\}+\text{einer}
\]
\noindent stetigen Function von \(r\), \(z\), je nachdem der Einströmungspunkt im Innern oder in der Oberfläche liegt.

Diesen Bedingungen genügt
\[
u=\frac{Sw}{4\pi}\sum_{-\infty,\ \infty}(-1)^m\left(\frac{1}{\sqrt{rr+(z+2m\beta-\alpha)^2}}-\frac{1}{\sqrt{rr+(z+2m\beta+\alpha)^2}}\right)
\]
\noindent oder wenn man zur Vereinfachung \(S=\frac{4\pi}{w}\) annimmt:
\[
u=\sum_{-\infty,\ \infty}(-1)^m\left(\frac{1}{\sqrt{rr+(z+2m\beta-\alpha)^2}}-\frac{1}{\sqrt{rr+(z+2m\beta+\alpha)^2}}\right).
\]

Setzt man \(u=a_1\sin\frac{\pi z}{2\beta}+a_2\sin 2\frac{\pi z}{2\beta}+a_3\sin 3\frac{\pi z}{2\beta}+\Wcdots{2}\), so wird für ein gerades \(n\) der Coefficient \(a_n=0\) und für ein ungerades
\begin{align*}
\beta a_n&=\int\limits_0^{2\beta}\sin n\frac{\pi t}{2\beta}\sum_{-\infty,\ \infty}(-1)^m\biggl(\frac{dt}{\sqrt{rr+(t+2m\beta-\alpha)^2}}\\
&\qquad\qquad\qquad\qquad\qquad-\frac{dt}{\sqrt{rr+(t+2m\beta+\alpha)^2}}\biggr)\\
&=\int\limits_{-\infty}^{\infty}\biggl(\sin n\frac{\pi}{2\beta}(t+\alpha)-\sin n\frac{\pi}{2\beta}(t-\alpha)\biggr)\frac{dt}{\sqrt{rr+tt}}\\
&=2\sin n\frac{\pi\alpha}{2\beta}\int\limits_{-\infty}^{\infty}\cos n\frac{\pi t}{2\beta}\,\frac{dt}{\sqrt{rr+tt}}=2\sin n\frac{\pi\alpha}{2\beta}\int\limits_{-\infty}^{\infty}\frac{e^{n\frac{\pi}{2\beta}ti}\,dt}{\sqrt{rr+tt}}.
\end{align*}

In letzterem Integral kann statt \(\displaystyle\int\limits_{-\infty}^{\infty}\) auch \(\displaystyle 2\int\limits_{ri}^{\infty i}\) geschrieben werden. Führt man für \(t\) als Veränderliche \(tri\) ein, so erhält man%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0074}{III}{58}\WHead{L}{58}{III. Zur Theorie der Nobili'schen Farbenringe.}}%
\Folio{R-0074}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0074}{58}}%
\[
a_n=\frac{4\sin n\frac{\pi}{2\beta}\,\alpha}{\beta}\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}},\qquad\qquad\WMark{(\textsuperscript{2})}
\]
\noindent also
\[
u=\Wsum\sin n\frac{\pi}{2\beta}\,z\,\frac{4\sin n\frac{\pi}{2\beta}\,\alpha}{\beta}\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}},
\]
\noindent über alle positiven ungeraden Werthe von \(n\) ausgedehnt.

Nimmt man an, dass die Flüssigkeit bei \(r=c\) begrenzt sei und zwar beispielshalber durch einen Nichtleiter, so muss für \(r=c\ \frac{\partial u}{\partial r}=0\) werden und also zu dem oben erhaltenen Werth von \(u\), der durch \(u'\) bezeichnet werden möge, noch eine Function \(u''\) hinzugefügt werden, welche folgenden Bedingungen genügt
\begin{alignat*}{2}
&\text{für } -c<r<c,\ 0<z<\beta, \tag*{(1)}\\
&&\frac{\partial^2u''}{\partial r^2}+\frac{1}{r}\frac{\partial u''}{\partial r}+\frac{\partial^2u''}{\partial z^2}&=0;\\
&\text{für } -c<r<c,\ z=0,\qquad\qquad &u''&=0; \tag*{(2)}\\
&\text{für } -c<r<c,\ z=\beta,\qquad\qquad &\frac{\partial u''}{\partial z}&=0; \tag*{(3)}\\
&\text{für } r=\pm c;\ 0<z<\beta,\qquad\qquad &\frac{\partial u''}{\partial r}&=-\frac{\partial u'}{\partial r}; \tag*{(4)}
\end{alignat*}
\noindent und überall stetig ist.

Den Bedingungen (1) bis (3) zufolge muss \(u''\) ebenfalls in der Form
\[
b_1\sin\frac{\pi}{2\beta}z+b_3\sin 3\frac{\pi}{2\beta}z+b_5\sin 5\frac{\pi}{2\beta}z+\Wcdots{3}
\]
\noindent darstellbar sein, und zwar fliesst aus (1) für \(b_n\) die Bedingung
\[
\frac{d^2b_n}{dr^2}+\frac{1}{r}\frac{db_n}{dr}-\frac{nn\pi\pi}{4\beta\beta}b_n=0.
\]

Eine particuläre Lösung dieser Gleichung ist, wie schon bekannt, \(\displaystyle\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}}\); eine andere erhält man, wenn man dasselbe Integral zwischen \(-1\) und \(1\) nimmt; die allgemeinste ist also, wenn \(c_n\) und \(\gamma_n\) Constanten bedeuten,
\[
b_n=c_n\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}}+\gamma_n\int\limits_{-1}^{1}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{1-tt}}
\]
\noindent oder wenn man%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0075}{III}{59}\WHead{R}{59}{III. Zur Theorie der Nobili’schen Farbenringe.}}%
\Folio{R-0075}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0075}{59}}%
\[
\int\limits_{1}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{tt-1}}\text{ durch }f(q),\ \int\limits_{-1}^{1}\frac{e^{-2qt}\,dt}{\sqrt{1-tt}}\text{ durch }\varphi(q)
\]
\noindent bezeichnet:
\[
b_n=c_nf\left(n\frac{\pi}{4\beta}\,r\right)+\gamma_n\varphi\left(n\frac{\pi}{4\beta}\,r\right).
\]

Die Entwicklung nach steigenden Potenzen von \(q\) giebt
\[
\begin{aligned}
f(q)&=\sum_{0,\;\infty}\frac{q^{2m}}{m!\,m!}\,(\varPsi(m)-\log q)\\
\varphi(q)&=\pi\sum_{0,\;\infty}\frac{q^{2m}}{m!\,m!};\qquad\qquad\qquad\WRight{(\textsuperscript{3})}
\end{aligned}
\]
\noindent es wird also \(f(q)\) für \(q=0\) unendlich und damit \(u''\) für \(r=0\) stetig bleibe, muss \(c_n=0\) sein; \(\gamma_n\) ergiebt sich dann aus (4) gleich
\[
-\frac{\displaystyle 4\sin n\,\frac{\pi}{2\beta}\,\alpha\quad f'\left(n\frac{\pi}{4\beta}\,c\right)}{\displaystyle\beta\qquad\qquad\varphi'\left(n\frac{\pi}{4\beta}\,c\right)},
\]
\noindent mithin
\[
u=\Wsum\nolimits^{n}\sin n\frac{\pi}{2\beta}\,z\,\frac{4\sin n\frac{\pi}{2\beta}\,\alpha}{\beta}\left\{f\left(n\frac{\pi}{4\beta}\,r\right)-\varphi\left(n\frac{\pi}{4\beta}\,r\right)\frac{f'\left(n\frac{\pi}{4\beta}\,c\right)}{\varphi'\left(n\frac{\pi}{4\beta}\,c\right)}\right\},
\]
\noindent über alle positiven ungeraden Werthe von \(n\) ausgedehnt.

Zur Berechnung von \(f(q)\) und \(\varphi(q)\) können für grosse Werthe von \(q\) die halbconvergenten Reihen
\[
\begin{aligned}
f(q)&=e^{-2q}\sqrt{\frac{\pi}{4q}}\sum_{m<4q+1}(-1)^m\,\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!\,(16q)^m},\\
\varphi(q)&=e^{2q}\;\;\sqrt{\frac{\pi}{4q}}\sum_{m<4q+1}\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!\,(16q)^m}\qquad\qquad\WRight{(\textsuperscript{4})}
\end{aligned}
\]
\noindent benutzt werden, welche indess ihren Werth nur bis auf Bruchtheile von der Ordnung der Grösse \(e^{-4q}\) geben; genügt diese Genauigkeit nicht, so ist es wohl am zweckmässigsten die Entwicklungen nach steigenden Potenzen von \(q\) anzuwenden.

Für hinreichend grosse Werthe von \(\frac{r}{\beta}\) erhält man also mit Vernachlässigung von Grössen von der Ordnung der Grösse \(e^{-3\frac{\pi}{2\beta}r}\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0076}{III}{60}\WHead{L}{60}{III. Zur Theorie der Nobili’schen Farbenringe.}}%
\Folio{R-0076}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0076}{60}}%
\[
\begin{gathered}
u=\sin\frac{\pi z}{2\beta}\,\frac{4\sin\frac{\pi\alpha}{2\beta}}{\beta}\sqrt{\frac{\beta}{r}}\left\{e^{-\frac{\pi r}{2\beta}}\sum\frac{(1\pdot 3\Wdots{3}2m-1)^2}{m!}\left(-\frac{\beta}{4\pi r}\right)^m\right.\\
-\Sic{6}\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\left(\frac{\beta}{4\pi r}\right)^m e^{\frac{\pi}{2\beta}(r-2c)}\times\\
\left.\frac{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(-\frac{\beta}{4\pi c}\right)^m}{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(\frac{\beta}{4\pi c}\right)^m}\right\}
\end{gathered}
\]
\noindent und die Dicke der Schicht proportional \(\left(\frac{\partial u}{\partial z}\right)_0\) oder proportional
\[
\begin{gathered}
\frac{e^{-\frac{\pi r}{2\beta}}}{\sqrt{r}}\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\left(-\frac{\beta}{4\pi r}\right)^m\\
-\Sic{7}\frac{e^{\frac{\pi}{2\beta}(r-2c)}}{\sqrt{r}}\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\left(\frac{\beta}{4\pi r}\right)^m\times\\
\frac{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(-\frac{\beta}{4\pi c}\right)^m}{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(\frac{\beta}{4\pi c}\right)^m}.
\end{gathered}
\]

Dieses Resultat bleibt im Allgemeinen auch richtig, wenn statt des Einströmungspunktes eine beliebige Umdrehungsfläche als Kathode angenommen wird; denn für Werthe von \(r\) zwischen \(c\) und demjenigen Werthe, bis zu welchem die Bedingungen (1) bis (3) gültig bleiben, muss \(u\) auch dann durch eine Reihe von der Form
\[
u=\Wsum K_n\sin n\frac{\pi z}{2\beta}\left\{f\left(n\frac{\pi r}{4\beta}\right)-\varphi\left(n\frac{\pi r}{4\beta}\right)\frac{f'\left(n\frac{\pi c}{4\beta}\right)}{\varphi'\left(n\frac{\pi c}{4\beta}\right)}\right\}
\]
\noindent dargestellt werden. Eine Ausnahme würde nur eintreten, wenn \(K_1=0\) würde.

Die von Herrn E. \textls{Becquerel} gemachte und von Herrn \textls{Du-Bois-Reymond} im Wesentlichen beibehaltene specielle Voraussetzung ist die, dass die Kathode ein Punkt der Oberfläche, also \(\alpha=\beta\) sei; in diesem Falle ist, wie die geführte Rechnung zeigt, die Dicke der Schicht für grosse Werthe von \(\frac{r}{\alpha}\) weder der Entfernung vom Einströmungspunkte, wie Herr \textls{Becquerel}, noch ihrem Cubus, wie Herr%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0077}{III}{61}\WHead{R}{61}{III. Zur Theorie der Nobili’schen Farbenringe.}}%
\Folio{R-0077}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0077}{61}}%
\textls{Du-Bois-Reymond} gefunden hat, umgekehrt proportional, sondern sie nimmt mit wachsenden \(\frac{r}{\alpha}\) vielmehr ab, wie eine Potenz mit dem Exponenten \(\frac{r}{\alpha}\), so dass \(\frac{\alpha\log\left(\frac{\partial u}{\partial z}\right)_0}{r}\) sich einem festen Grenzwerthe \(-\frac{\pi}{2}\) schliesslich bis zu jedem Grade nähert. Dagegen ist das Gesetz des Herrn \textls{Du-Bois-Reymond} nicht bloss näherungsweise für grosse Werthe von \(\frac{r}{\alpha}\), sondern strenge richtig, wenn \(\beta=\infty\) ist, da sich alsdann
\[
u=\sum_{-\infty,\,\infty}(-1)^m\left(\frac{1}{\sqrt{rr+(z+2m\beta-\alpha)^2}}-\frac{1}{\sqrt{rr+(z+2m\beta+\alpha)^2}}\right)
\]
\noindent auf
\[
\frac{1}{\sqrt{rr+(z-\alpha)^{2}}}-\frac{1}{\sqrt{rr+(z+\alpha)^2}}
\]
\noindent und folglich
\[
\left(\frac{\partial u}{\partial z}\right)_0\ \text{auf}\ \frac{2\alpha}{\sqrt{rr+\alpha\alpha}^{\,3}}
\]
\noindent reducirt. Die Vermuthung aber, aus welcher derselbe dieses Resultat abgeleitet hat, dass nämlich die Strömungslinien als gerade betrachtet werden dürften, bestätigt sich keineswegs. Die Gleichung der Strömungslinien ist
\[
\int\left(r\,\frac{\partial u}{\partial z}\,dr-r\,\frac{\partial u}{\partial z}\Sic{8}\,dz\right)=v=\text{const.},
\]
\noindent und zwar ist die Constante, multiplicirt mit \(\frac{2\pi}{w}\), wenn man das Integral so nimmt, dass es für \(r=0\) verschwindet, gleich dem innerhalb der Umdrehungsfläche (\(v=\text{const.}\)) fliessenden Theile des Stromes. In unserem Falle also sind die Strömungslinien die in der Gleichung
\[
v=2-\frac{z+\alpha}{\sqrt{rr+(z+\alpha)^2}}\pm\frac{z-\alpha}{\sqrt{rr+(z-\alpha)^2}}=\text{const.}
\]
\noindent enthaltenen Linien, welche Linien für alle grösseren Werthe der const. beträchtlich von einer geraden abweichen. Da Herr \textls{Du-Bois-Reymond} zwar die Annahme macht, dass der Einströmungspunkt in der Oberfläche liege, seine ferneren Schlüsse aber nicht wesentlich auf diese Annahme stützt, so liegt wohl die Vermuthung nahe, dass bei den Versuchen des Herrn \textls{Beetz}, welche eine nicht zu verkennende Annäherung an das Gesetz der Cuben ergeben, die Forderung des Herrn \textls{Du-Bois-Reymond}, dass die Oberfläche der Flüssigkeit durch den Einströmungspunkt gehe, nicht berücksichtigt worden ist, sondern dass Herr \textls{Beetz}, was zweckmässiger sein dürfte, grössere Flüssigkeitsmengen anwandte, so dass in der Reihe für \(\left(\frac{\partial u}{\partial z}\right)_0\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0078}{III}{62}\WHead{L}{62}{III. Zur Theorie der Nobili’schen Farbenringe.}}%
\Folio{R-0078}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0078}{62}}%
\[
\sum_{0,\,\infty}(-1)^m\left(\frac{2m\beta+\alpha}{\sqrt{rr+(2m\beta+\alpha)^2}^{\,3}}-\frac{2m\beta-\alpha}{\sqrt{rr+(2m\beta-\alpha)^2}^{\,3}}\right)
\]
\noindent die späteren Glieder oder doch ihre Summe gegen das erste vernachlässigt werden konnten. In diesem Falle würden die hübschen Versuche des Herrn \textls{Beetz} wirklich als ein Beweis anzusehen sein, dass die Stromvertheilung nahezu nach den vorausgesetzten Gesetzen erfolgt. Sollte aber diese Vermuthung irrig sein, so wäre aus Herrn \textls{Beetz’s} Versuchen zu schliessen, dass noch andere Umstände bei der Berechnung der Stromvertheilung in Betracht zu ziehen sind, deren Ermittlung einer neuen experimentellen Untersuchung obliegen würde.\WMark{*)}\PrintNote{R-0078-1}{62}{\WMark{*)}\, In einer späteren Abhandlung (Poggendorff’s Annalen Bd. 95, p. 22) ist Beetz auf diesen Gegenstand zurückgekommen. Es ergiebt sich daraus zunächst, dass bei den Versuchen von Beetz die Einströmungsstelle immer unmittelbar an der Oberfläche der Flüssigkeit lag und mithin die Vermuthung von Riemann irrig ist. Es ist aber gleichwohl nicht nothwendig, nach anderen Umständen zu suchen, welche die Gesetze der Stromvertheilung beeinflussen könnten, da das theoretische Resultat von Riemann mit den Versuchen in noch vollständigerer Uebereinstimmung steht als das von Du-Bois-Reymond, wie aus den in der erwähnten Abhandlung enthaltenen Zusammenstellungen zu ersehen ist.\par Am Anfang der achtziger Jahre sind solche Versuche in ausgedehntem Maasse und unter mannigfach veränderten Umständen von Guébhard angestellt worden. Die theoretische Deutung, die Guébhard seinen Versuchen giebt, stimmt mit der von Riemann nicht überein. Es scheint, dass bei diesen Vorgängen ausser der Leitung der Electricität noch andere Einflüsse, besonders die electromotorische Kraft der Polarisation zu berücksichtigen sind. (Compt. rend. 90, 93, 94. Journal de Physique (2) I. u. II. und in der Zeitschrift L’Electricien.)\hfill W.}
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0079,level=1]{Notes to III}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0079}{III-Notes}{63}\WHead{N}{}{}}%
\Folio{R-0079}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0079}{63}}%
\begin{center}\large\textls{Anmerkungen.}\end{center}

(1) (Zu Seite 56.) Es ist hier die Voraussetzung gemacht, dass die Spannung (das Potential) in der begrenzenden Platte constant sei, oder, was damit gleichbedeutend ist, dass die Strömung überall senkrecht gegen die Grenzfläche erfolgt. Da die begrenzende Platte in den Versuchen von Metall ist, dessen Leitungsfähigkeit gegen die der Flüssigkeit ausserordentlich gross ist, so ist diese Annahme statthaft. Ein Bedenken dagegen würde nur dann zu erheben sein, wenn die Metallplatte sehr dünn wäre. (Vgl. eine Mittheilung des Herausgebers „Ueber stationäre Strömung der Electricität in Platten“ in den Nachrichten der Göttinger Gesellschaft der Wissenschaften 1889 Nr. 6.)

(2) (Zu Seite 58.) Die Umformung
\[
\int\limits_{-\infty}^{+\infty}\frac{e^{n\frac{\pi}{2\beta}ti}\,dt}{\sqrt{rr+tt}}=2\int\limits_{ri}^{\infty i}\frac{e^{n\frac{\pi}{2\beta}ti}\,dt}{\sqrt{rr+tt}}=2\int\limits_{1}^{\infty}\frac{e^{-\frac{n\pi rt}{2\beta}}\,dt}{\sqrt{tt-1}}
\]
\noindent beruht auf dem Satze, dass bei der Integration einer Function complexen Arguments der Integrationsweg geändert werden darf, wenn dabei kein singulärer Punkt überschritten wird.

(3) (Zu Seite 59.) Die Reihenentwicklungen für die Functionen \(f(q)\) und \(\varphi(q)\) lassen sich auf elementarem Wege folgendermaassen ableiten.

Die beiden Functionen
\[
f(q)=\int\limits_{1}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{tt-1}},\qquad \varphi(q)=\int\limits_{-1}^{+1}\frac{e^{-2qt}\,dt}{\sqrt{1-tt}}
\]
\noindent sind particuläre Lösungen der Differentialgleichung (auf Seite 58)
\[
\frac{d^2y}{dq^2}+\frac{1}{q}\,\frac{dy}{dq}-4y=0.
\]

Integrirt man diese Differentialgleichung durch eine nach steigenden Potenzen von \(q\) fortschreitende Reihe, so erhält man, wenn man einen constanten Factor durch \(\varphi(0)=\pi\) bestimmt,
\[
\varphi(q)=\pi\sum\limits_{0,\,\infty}^{m}\frac{q^{2m}}{\varPi(m)\,\varPi(m)},
\]
\noindent wenn man sich des Gauss'schen Zeichens \(\varPi(m)\) bedient, das für ein ganzzahliges \(m\) die Bedeutung \(1\pdot 2\pdot 3\Wdots{3}m\) oder \(m!\) hat.

Eine zweite particuläre Lösung findet sich nun, wenn man
\[
y=u-\frac{1}{\pi}\,\varphi(q)\log q
\]
\noindent setzt und für \(u\) eine Potenzreihe von der Form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0080}{III-Notes}{64}\WHead{L}{64}{Anmerkungen.}}%
\Folio{R-0080}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0080}{64}}%
\[
\sum\frac{a_m\,q^{2m}}{\varPi(m)\,\varPi(m)}
\]
\noindent aus der Differentialgleichung ableitet.

Für die Coefficienten \(a_m\) erhält man die Recursionsformel
\[
a_m-a_{m-1}=\frac{1}{m}
\]
\noindent und folglich, wenn man den ersten unbestimmt bleibenden Coefficienten \(a_0=\varPsi(0)\) setzt,
\[
a_m=\varPsi(0)+1+\frac{1}{2}+\Wcdots{3}+\frac{1}{m}=\varPsi(m),
\]
\noindent worin \(\varPsi(m)\) die von Gauss eingeführte Function \(\dfrac{d\log\varPi(m)}{dm}\) ist. (Gauss, Disq. circa ser. inf. Werke Bd. III, Seite 153.)

Setzt man also
\[
F(q)=\sum\limits_{0,\,\infty}^{m}\frac{q^{2m}}{\varPi(m)\,\varPi(m)}\,(\varPsi(m)-\log q),
\]
\noindent so muss, wenn \(A\), \(B\) noch zu bestimmende Constanten sind,
\[
F(q)=Af(q)+B\varphi(q)
\]
\noindent sein. Die Werthe dieser Constanten erhält man aus \(q=0\). Es ist nämlich
\[
\mathop{\mathrm{Lim}}\limits_{q=0}(F(q)+\log q)=\varPsi(0),
\]
\noindent und durch partielle Integration:
\begin{align*}
f(q)&=\int\limits_{q}^{\infty}\frac{e^{-2t}\,dt}{\sqrt{tt-qq}}=\int\limits_{q}^{\infty}e^{-2t}\,d\log\bigl(\sqrt{tt-qq}+t\bigr)\\
&=-e^{-2q}\log q+2\int\limits_{q}^{\infty}e^{-2t}\log\bigl(\sqrt{tt-qq}+t\bigr)\,dt,
\end{align*}
\noindent also
\[
\mathop{\mathrm{Lim}}\limits_{q=0}(f(q)+\log q)=2\int\limits_{0}^{\infty}e^{-2t}\log 2t\,dt=\int\limits_{0}^{\infty}e^{-t}\log t\,dt=\varPsi(0).
\]

Also erhält man \(A=1\), \(B=0\) und in Uebereinstimmung mit der Formel des Textes \(f(q)=F(q)\).

(4) (Zu Seite 59.) Von den beiden nach fallenden Potenzen von \(q\) fortschreitenden (halbconvergenten) Reihen erhält man die erste, einschliesslich der Genauigkeitsgrenze, aus dem Integralausdruck
\begin{align*}
f(q)&=\int\limits_{1}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{tt-1}}=e^{-2q}\int\limits_{0}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{t\,(t+2)}}\\
&=\frac{e^{-2q}}{\sqrt{2q}}\int\limits_{0}^{\infty}\frac{e^{-t}\,dt}{\sqrt{t}\,\sqrt{\frac{t}{2q}+2}},
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0081}{III-Notes}{65}\WHead{R}{65}{Anmerkungen.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{5}}%
\Folio{R-0081}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0081}{65}}%
\noindent durch Entwicklung von \(\left(\frac{t}{2q}+2\right)^{-\frac{1}{2}}\) nach steigenden Potenzen von \(t\) nach dem Taylor'schen Lehrsatz mit Rücksicht auf das Restglied. Die zweite dieser Formeln aber bot Schwierigkeiten, die bereits H. Hankel in einer Arbeit über die Cylinderfunctionen (Bd. I der Mathem. Annalen) hervorhob. Zur Aufklärung sollen mit Bezugnahme auf eine Abhandlung des Herausgebers (Zur Theorie der Bessel'schen Functionen, Mathem. Annalen Bd. XXXVII, S. 404) die folgenden Bemerkungen hier Platz finden.

Definirt man mit Benutzung einer jetzt üblichen Bezeichnung zwei Functionen des complexen Argumentes \(x\)
\begin{align*}
J(x)&=\sum\limits_{0,\,\infty}^{m}\frac{(-1)^m\left(\frac{x}{2}\right)^{2m}}{\varPi(m)\,\varPi(m)},\\
Y(x)&=2\sum\limits_{0,\,\infty}^{m}\frac{(-1)^m\left(\frac{x}{2}\right)^{-2m}\Sic{9}\left(\log\frac{x}{2}-\varPsi(m)\right)}{\varPi(m)\,\varPi(m)},
\end{align*}
\noindent wobei, um \(Y(x)\) eindeutig zu bestimmen, \(\log\frac{x}{2}\) für reelle positive Werthe von \(x\) reell und die \(x\)-Ebene durch einen längs des negativen Theils der reellen Axe verlaufenden Schnitt begrenzt angenommen sei, so wird, indem wir \(q\) als reell und positiv voraussetzen,
\begin{align*}
\varphi(q)&=\pi J(2iq),\\
f(q)&=-\frac{1}{2}\,Y(2iq)+\frac{\pi i}{2}\,J(2iq).
\end{align*}

In der oben erwähnten Arbeit sind zwei Functionen
\[
S_1(x)=\frac{1}{\sqrt{\pi}}\int\limits_{0}^{\infty}\frac{e^{-s}\,ds}{\sqrt{s\left(1-\frac{s}{2ix}\right)}}
\]
\[
S_2(x)=\frac{1}{\sqrt{\pi}}\int\limits_{0}^{\infty}\frac{e^{-s}\,ds}{\sqrt{s\left(1+\frac{s}{2ix}\right)}}
\]
\noindent definirt, durch die sich \(J(x)\), \(Y(x)\) und folglich auch \(\varphi(q)\), \(f(q)\) ausdrücken lassen:
\begin{align*}
&\sqrt{\frac{4q}{\pi}}\,{e}^{2q}f(q)=S_1(2iq),\\
&\sqrt{\frac{4q}{\pi}}\,e^{-2q}\,\varphi(q)=S_2(2iq)-ie^{-4q}S_1(2iq).
\end{align*}

Nun folgt aus Art. X der genannten Abhandlung, dass, wenn \(S_1(2iq)\), \(S_2(2iq)\) durch die endlichen Reihen
\begin{align*}
&\sum\limits_{0,\,n-1}^{m}(-1)^m\,\frac{\bigl(1\cdot 3\Wcdots{3}\overline{2m-1}\bigr)^2}{\varPi(m)\,(16q)^m},\\
&\sum\limits_{0,\,n-1}^{m}\frac{\bigl(1\cdot 3\Wcdots{3}\overline{2m-1}\bigr)^2}{\varPi(m)\,(16q)^m}
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0082}{III-Notes}{66}\WHead{L}{66}{Anmerkungen.}}%
\Folio{R-0082}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0082}{66}}%
\noindent ersetzt werden, der Fehler für ein reelles positives \(q\), sofern \(n<4q\) und nicht zu klein ist, etwa von der Grösse
\[
\sqrt{2n}\,e^{-n}
\]
\noindent oder, wenn man mit der willkürlichen Zahl \(n\) möglichst nahe an \(4q\) herangeht,
\[
\sqrt{8q}\,e^{-4q}
\]
\noindent ist. Mit gleicher Genauigkeit kann man also auch
\[
\sqrt{\frac{4q}{\pi}}\,e^{2q}f(q),\qquad \sqrt{\frac{4q}{\pi}}\,e^{-2q}\varphi(q)
\]
\noindent durch dieselben Ausdrücke darstellen, in Uebereinstimmuug\Sic{10} mit den Formeln des Textes.

Es darf hier natürlich der Begriff der halbconvergenten Reihe nicht in dem beschränkten Sinne gebraucht werden, wonach die Summe der \(n\) ersten Glieder einem bestimmten Werthe so sich nähert, dass der Unterschied immer kleiner ist als das zuletzt hinzugefügte Glied. Eine divergente Reihe mit nur positiven Gliedern kann selbstverständlich jeden beliebigen positiven Werth in dem Sinne genähert darstellen, dass der Werth der Summe den darzustellenden Werth durch Hinzufügung \textls{eines} weiteren Gliedes überschreitet, und dass also, wenn man unmittelbar vor oder nach diesem Gliede abbricht, der Fehler kleiner ist als dies Glied, und dann wieder fortwährend wächst. Es kommt also nur darauf an, die am zweckmässigsten anzuwendende Gliederzahl und die ungefähre Grösse des letzten dieser Glieder zu ermitteln. In dem vorliegenden Fall ist dieser Zweck erreicht, wenn man die Gliederzahl \(n\) möglichst nahe an \(4q\) heranrückt.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0083,level=1]{IV. The Gaussian hypergeometric series}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0083}{IV}{67}\WHead{N}{}{}\WSig{}{5*}}%
\Folio{R-0083}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0083}{67}}%
\begin{center}
{\Large IV.\par}

\bigskip
{\large Beiträge zur Theorie der durch die Gauss'sche Reihe\\
\(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.\par}

\medskip
{\small (Aus dem siebenten Bande der Abhandlungen der Königlichen Gesellschaft der\\
Wissenschaften zu Göttingen. 1857.)\par}
\end{center}

Die \textls{Gauss}'sche Reihe \(F(\alpha, \beta, \gamma, x)\), als Function ihres vierten Elements \(x\) betrachtet, stellt diese Function nur dar, so lange der Modul von \(x\) die Einheit nicht überschreitet. Um diese Function in ihrem ganzen Umfange, bei unbeschränkter Veränderlichkeit dieses ihres Arguments, zu untersuchen, bieten die bisherigen Arbeiten über dieselbe zwei Wege dar. Man kann nämlich entweder von einer lineären Differentialgleichung, welcher sie genügt, ausgehen, oder von ihrem Ausdrucke durch bestimmte Integrale. Jeder dieser Wege gewährt eigenthümliche Vortheile; jedoch ist bis jetzt, in der reichhaltigen Abhandlung von \textls{Kummer} im 15. Bande des mathematischen Journals von \textls{Crelle} und auch in den noch unveröffentlichten Untersuchungen von \textls{Gauss}\WMark{*)}\PrintNote{R-0083-1}{67}{\WMark{*)}\, Gauss Werke. Bd. III 1886. S. 207. \hfill W.}, nur der erste betreten, wohl hauptsächlich deshalb, weil die Rechnung mit bestimmten Integralen zwischen complexen Grenzen noch zu wenig ausgebildet war, oder doch nicht als einem grossen Leserkreise geläufig vorausgesetzt werden konnte.

In der folgenden Abhandlung habe ich diese Transcendente nach einer neuen Methode behandelt, welche im Wesentlichen auf jede Function, die einer lineären Differentialgleichung mit algebraischen Coefficienten genügt, anwendbar bleibt. Nach derselben lassen sich die früher zum Theil durch ziemlich mühsame Rechnungen gefundenen Resultate fast unmittelbar aus der Definition ableiten, und dies ist in dem hier vorliegenden Theile dieser Abhandlung geschehen, hauptsächlich in der Absicht für die vielfachen Anwendungen dieser Function in physikalischen und astronomischen Untersuchungen eine bequeme Uebersicht über ihre möglichen Darstellungen zu geben. Es ist nöthig, einige allgemeine Vorbemerkungen über die Betrachtung einer Function bei unbeschränkter Veränderlichkeit ihres Arguments voraufzuschicken.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0084}{IV}{68}\WHead{L}{68}{IV. Beiträge zur Theorie}}%
\Folio{R-0084}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0084}{68}}%
Betrachtet man den Werth der unabhängig veränderlichen Grösse \(x = y + zi\) zur leichteren Auffassung ihrer Veränderlichkeit als vertreten durch einen Punkt einer unendlichen Ebene, dessen rechtwinklige Coordination\Sic{11} \(y\), \(z\) sind, und denkt sich die Function \(w\) in einem Theile dieser Ebene gegeben, so kann sie von dort aus nach einem leicht zu beweisenden Satze nur auf eine Weise der Gleichung \(\frac{\partial w}{\partial z} = i\frac{\partial w}{\partial y}\) gemäss stetig fortgesetzt werden. Diese Fortsetzung muss selbstredend nicht in blossen Linien geschehen, worauf eine partielle Differentialgleichung nicht angewandt werden könnte, sondern in Flächenstreifen von endlicher Breite. Bei Functionen, welche, wie die hier zu untersuchende, „mehrwerthig“ sind oder für denselben Werth von \(x\) je nach dem Wege, auf welchem die Fortsetzung geschehen ist, mehrere Werthe annehmen können, giebt es gewisse Punkte der \(x\)-Ebene, um welche herum sich die Function in eine andere fortsetzt, wie z.\,B. bei \(\sqrt{(x-a)}\), \(\log(x-a)\), \((x-a)^{\mu}\), wenn \(\mu\) keine ganze Zahl ist, der Punkt \(a\). Wenn man von diesem Punkte \(a\) aus sich eine beliebige Linie gezogen denkt, so kann der Werth der Function in der Umgebung von \(a\) so gewählt werden, dass er sich ausserhalb dieser Linie überall stetig ändert; sie nimmt aber dann zu beiden Seiten dieser Linie verschiedene Werthe an, so dass die Fortsetzung der Function über diese Linie hinüber eine von der jenseits schon vorhandenen verschiedene Function giebt.

Zur Erleichterung des Ausdrucks sollen die verschiedenen Fortsetzungen Einer Function für denselben Theil der \(x\)-Ebene „Zweige“ dieser Function genannt werden und ein Werth von \(x\), um welchen herum sich ein Zweig einer Function in einen andern fortsetzt, ein „Verzweigungswerth“; für einen Werth, in welchem keine Verzweigung stattfindet, heisst die Function „einändrig oder monodrom“.

\begin{center}
1.
\end{center}

Ich bezeichne durch
\[
P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\}
\]
\noindent eine Function von \(x\), welche folgende Bedingungen erfüllt:

1) Sie ist für alle Werthe von \(x\) ausser \(a, b, c\) einändrig und endlich.

2) Zwischen je drei Zweigen dieser Function \(P'\), \(P''\), \(P'''\) findet eine lineäre homogene Gleichung mit constanten Coefficienten Statt,
\[
c'\,P' + c''\,P'' + c'''\,P''' = 0.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0085}{IV}{69}\WHead{R}{69}{der durch die Gauss'sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}}%
\Folio{R-0085}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0085}{69}}%
3) Die Function lässt sich in die Formen
\[
c_{\alpha}\,P^{(\alpha)} + c_{\alpha'}\,P^{(\alpha')},\ c_{\beta}\,P^{(\beta)} + c_{\beta'}\,P^{(\beta')},\ c_{\gamma}\,P^{(\gamma)} + c_{\gamma'}\,P^{(\gamma')}
\]
mit constanten \(c_{\alpha}, c_{\alpha'}, \Wcdots{3}, c_{\gamma'}\) setzen, so dass
\[
P^{(\alpha)}\,(x-a)^{-\alpha},\ P^{(\alpha')}\,(x-a)^{-\alpha'}
\]
für \(x = a\) einändrig bleiben und weder Null noch unendlich werden, und ebenso \(P^{(\beta)}\,(x-b)^{-\beta}\), \(P^{(\beta')}\,(x-b)^{-\beta'}\) für \(x = b\) und \(P^{(\gamma)}\,(x-c)^{-\gamma}\), \(P^{(\gamma')}\,(x-c)^{-\gamma'}\) für \(x = c\). In Betreff der sechs Grössen \(\alpha, \alpha', \Wdots{3}, \gamma'\) wird vorausgesetzt, dass keine der Differenzen \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) eine ganze Zahl und die Summe aller, \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' = 1\) sei.

Wie mannigfaltig die Functionen seien, welche diesen Bedingungen genügen, bleibt vorläufig unentschieden und wird sich im Laufe der Untersuchung (Art. 4) ergeben. Zu grösserer Bequemlichkeit des Ausdrucks werde ich \(x\) die Veränderliche, \(a\), \(b\), \(c\) den ersten, zweiten, dritten Verzweigungswerth und \(\alpha, \alpha'\); \(\beta, \beta'\); \(\gamma, \gamma'\) das erste, zweite, dritte Exponentenpaar der P-function nennen.

\begin{center}
2.
\end{center}

Zunächst einige unmittelbare Folgerungen aus der Definition.

In der Function \(P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\}\) können die drei ersten Verticalreihen beliebig unter einander vertauscht werden, sowie auch \(\alpha\) mit \(\alpha'\), \(\beta\) mit \(\beta'\), \(\gamma\) mit \(\gamma'\). Es ist ferner
\[
P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\} = P\left\{\begin{matrix} a' & b' & c' & \\ \alpha & \beta & \gamma & x' \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\},
\]
wenn man für \(x'\) einen rationalen Ausdruck ersten Grades von \(x\) setzt, der für \(x = a, b, c\) die Werthe \(a', b', c'\) annimmt.

Für \(P\left\{\begin{matrix} 0 & \infty & 1 & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\}\), auf welche Function sich demzufolge alle P-functionen mit denselben \(\alpha, \alpha', \Wdots{3}, \gamma'\) zurückführen lassen, werde ich zur Abkürzung auch blos \(P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\) setzen.

In einer solchen Function können also von den Grössen \(\alpha, \alpha'\); \(\beta, \beta'\); \(\gamma, \gamma'\) die Grössen jedes Paars unter sich, sowie auch die drei Grössenpaare beliebig mit einander vertauscht werden, wenn man nur in der sich ergebenden P-function als Veränderliche einen rationalen Ausdruck ersten Grades von \(x\) substituirt, welcher für die zum ersten,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0086}{IV}{70}\WHead{L}{70}{IV. Beiträge zur Theorie}}%
\Folio{R-0086}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0086}{70}}%
zweiten, dritten Exponentenpaar dieser Function gehörigen Werthe von \(x\) die Werthe \(0, \infty, 1\) annimmt. Auf diese Weise erhält man die Function \(P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\) ausgedrückt durch P-functionen mit den Veränderlichen \(x\), \(1-x\), \(\frac{1}{x}\), \(1-\frac{1}{x}\), \(\frac{x}{x-1}\), \(\frac{1}{1-x}\) und denselben Exponenten in anderer Ordnung.

Aus der Definition folgt ferner:
\[
P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\} \Bigl(\tfrac{x-a}{x-b}\Bigr)^{\delta} = P\left\{\begin{matrix} a & b & c & \\ \alpha+\delta & \beta-\delta & \gamma & x \\ \alpha'+\delta & \beta'-\delta & \gamma' & \end{matrix}\right\};
\]
also auch
\[
x^{\delta}\,(1-x)^{\varepsilon}\;P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right) = P\left(\begin{matrix} \alpha+\delta & \beta-\delta-\varepsilon & \gamma+\varepsilon \\ \alpha'+\delta & \beta'-\delta-\varepsilon & \gamma'+\varepsilon \end{matrix}\ x\right).
\]
Durch diese Umformung können zwei Exponenten verschiedener Paare beliebig gegebene Werthe erhalten und als Werthe der Exponenten, da zwischen ihnen die Bedingung \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' = 1\) stattfindet, jedwede andere eingeführt werden, für welche die drei Differenzen \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) dieselben sind. Aus diesem Grunde werde ich später zur Erleichterung der Uebersicht durch
\[
P(\alpha-\alpha', \beta-\beta', \gamma-\gamma', x)
\]
sämmtliche in der Form \(x^{\delta}\,(1-x)^{\varepsilon}\,P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\) enthaltenen Functionen bezeichnen.

\begin{center}
3.
\end{center}

Es ist jetzt vor allen Dingen nöthig, den Verlauf der Function etwas genauer zu untersuchen. Zu diesem Ende denke man sich durch sämmtliche Verzweigungspunkte der Function eine in sich zurücklaufende Linie \(l\) gezogen, welche die Gesammtheit der complexen Werthe in zwei Grössengebiete scheidet. Innerhalb jedes von ihnen wird alsdann jeder Zweig der Function stetig und von den übrigen gesondert verlaufen; längs der gemeinschaftlichen Grenzlinie aber werden zwischen den Zweigen des einen und des andern Gebiets in verschiedenen Begrenzungstheilen verschiedene Relationen stattfinden. Zu ihrer bequemeren Darstellung werde ich die mittels des Coefficientensystems \(S = \begin{pmatrix} p, q \\ r, s \end{pmatrix}\) aus den Grössen \(t\), \(u\) gebildeten lineären Ausdrücke \(pt + qu\), \(rt + su\) durch \((S)\,(t, u)\) bezeichnen. Es möge ferner nach Analogie der von \textls{Gauss} vorgeschlagenen Benennung „positiv laterale Einheit“ für \(+\,i\) als „positive“ Seitenrichtung zu einer gegebenen Richtung diejenige bezeichnet werden, welche zu ihr ebenso%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0087}{IV}{71}\WHead{R}{71}{der durch die Gauss'sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}}%
\Folio{R-0087}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0087}{71}}%
liegt, wie \(+\,i\) zu 1 (also bei der üblichen Darstellungsweise der complexen Grössen die linke). Demgemäss macht \(x\) einen „positiven Umlauf um einen Verzweigungswerth \(a\)“, wenn es sich durch die ganze Begrenzung eines nur diesen und keinen andern Verzweigungswerth enthaltenden Grössengebiets in einer gegen die Richtung von Innen nach Aussen positiv liegenden Richtung bewegt. Es gehe nun die Linie \(l\) der Reihe nach durch die Punkte \(x = c\), \(x = b\), \(x = a\), und in dem auf ihrer positiven Seite liegenden Gebiete seien \(P'\), \(P''\) zwei in keinem constanten Verhältnisse stehende Zweige der Function \(P\). Jeder andere Zweig \(P'''\) lässt sich dann, da in der vorausgesetztermassen stattfindenden Gleichung \(c'\,P' + c''\,P'' + c'''\,P''' = 0\) \(c'''\) nicht verschwinden kann, lineär und mit constanten Coefficienten in \(P'\) und \(P''\) ausdrücken. Nimmt man nun an, dass \(P'\), \(P''\) durch einen positiven Umlauf der Grösse \(x\) um \(a\) in \((A)\,(P', P'')\), um \(b\) in \((B)\,(P', P'')\), um \(c\) in \((C)\,(P', P'')\) übergehe, so wird durch die Coefficienten der Systeme \((A)\), \((B)\), \((C)\) die Periodicität der Function völlig bestimmt sein. Zwischen diesen finden aber noch Relationen Statt. Wenn nämlich \(x\) das negative Ufer der Linie \(l\) durchläuft, so müssen die Functionen \(P'\), \(P''\) die vorigen Werthe wieder annehmen, da der durchlaufene Weg negativerseits die ganze Begrenzung eines Grössengebiets bildet, innerhalb dessen diese Functionen allenthalben einändrig sind. Es ist dies aber dasselbe, als ob der Werth \(x\) sich von einem der Werthe \(c\), \(b\), \(a\) bis zum folgenden auf der positiven Seite fortbewegt, dann aber jedesmal um diesen Werth positiv herum, wobei \((P', P'')\) der Reihe nach in \((C)\,(P', P'')\), \((C)\,(B)\,(P', P'')\), schliesslich in \((C)\,(B)\,(A)\,(P', P'')\) übergeht. Es ist daher
\[
(C)\,(B)\,(A) = \begin{pmatrix} 1, 0 \\ 0, 1 \end{pmatrix}, \tag*{(1)}
\]
welche Gleichung vier Bedingungsgleichungen zwischen den zwölf Coefficienten von \(A\), \(B\), \(C\) liefert.

Bei der Discussion dieser Bedingungsgleichungen beschränke ich mich, zur Fixirung der Vorstellungen, auf die Function \(P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\), also auf den Fall, wenn \(a = 0\), \(b = \infty\), \(c = 1\), was die Allgemeinheit der Resultate nicht wesentlich beeinträchtigt, und wähle für die durch \(1, \infty, 0\) zu ziehende Linie \(l\) die Linie der reellen Werthe, welche, um der Reihe nach durch \(c\), \(b\), \(a\) zu gehen, von \(-\infty\) nach \(+\infty\) gerichtet sein muss. Innerhalb des auf der positiven Seite dieser Linie liegenden Gebiets, welches die complexen Werthe mit positiv imaginärem Gliede enthält, sind dann die oben charakterisirten Bestandtheile der Function \(P\), die Grössen \(P^{\alpha}\), \(P^{\alpha'}\), \(P^{\beta}\), \(P^{\beta'}\), \(P^{\gamma}\), \(P^{\gamma'}\), einändrige%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0088}{IV}{72}\WHead{L}{72}{IV. Beiträge zur Theorie}}%
\Folio{R-0088}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0088}{72}}%
Functionen von \(x\) und sind bis auf constante Factoren, welche von der Wahl der Grössen \(c_\alpha, c_{\alpha'}, \Wdots{3}, c_{\gamma'}\) abhängen, völlig bestimmt, wenn die Function \(P\) gegeben ist. Die Functionen \(P^\alpha\), \(P^{\alpha'}\) gehen durch einen positiven Umlauf der Grösse \(x\) um 0 in \(P^\alpha e^{\alpha 2\pi i}\), \(P^{\alpha'} e^{\alpha' 2\pi i}\) über und ebenso durch einen positiven Umlauf dieser Grösse um \(\infty\) die Functionen \(P^\beta\), \(P^{\beta'}\) in \(P^\beta e^{\beta 2\pi i}\), \(P^{\beta'} e^{\beta' 2\pi i}\) und durch einen positiven Umlauf um 1 die Functionen \(P^\gamma\), \(P^{\gamma'}\) in \(P^\gamma e^{\gamma 2\pi i}\), \(P^{\gamma'} e^{\gamma' 2\pi i}\). Bezeichnet man den Werth, in welchen \(P\) durch einen positiven Umlauf von \(x\) um 0 übergeht, durch \(P'\), so ist, wenn
\[ P = c_\alpha\, P^\alpha + c_{\alpha'}\, P^{\alpha'},\ P' = c_\alpha\, e^{\alpha 2\pi i}\, P^\alpha + c_{\alpha'}\, e^{\alpha' 2\pi i}\, P^{\alpha'}. \]
\noindent Diese Ausdrücke haben eine von Null verschiedene Determinante, da n. V. \(\alpha-\alpha'\) keine ganze Zahl ist, und folglich können \(P^\alpha\), \(P^{\alpha'}\) auch umgekehrt in \(P, P'\) also auch in \(P^\beta, P^{\beta'}\); \(P^\gamma\, P^{\gamma'}\) lineär mit constanten Coefficienten ausgedrückt werden. Setzt man nun
\[ \begin{aligned} P^\alpha &= \alpha_\beta\, P^\beta + \alpha_{\beta'}\, P^{\beta'} = \alpha_\gamma\, P^\gamma + \alpha_{\gamma'}\, P^{\gamma'},\\ P^{\alpha'} &= \alpha'_\beta\, P^\beta + \alpha'_{\beta'}\, P^{\beta'} = \alpha'_\gamma\, P^\gamma + \alpha'_{\gamma'}\, P^{\gamma'}, \end{aligned} \]

\noindent und zur Abkürzung \(\left\{\begin{matrix}\alpha_\beta, & \alpha_{\beta'}\\ \alpha'_\beta, & \alpha'_{\beta'}\end{matrix}\right\} = (b)\), \(\left\{\begin{matrix}\alpha_\gamma, & \alpha_{\gamma'}\\ \alpha'_\gamma, & \alpha'_{\gamma'}\end{matrix}\right\} = (c)\)

\noindent und die inversen Substitutionen von \((b)\) und \((c)\) bezw. \(= (b)^{-1}\) und \((c)^{-1}\), so ergeben sich für die Functionen \((P^\alpha, P^{\alpha'})\) die Substitutionen
\[ (A) = \left\{\begin{array}{@{}l@{\,}l@{}} e^{\alpha 2\pi i}, & 0\\ 0 & , e^{\alpha' 2\pi i}\end{array}\right\}, (B) = (b)\left\{\begin{array}{@{}l@{\,}l@{}} e^{\beta 2\pi i}, & 0\\ 0 & , e^{\beta' 2\pi i}\end{array}\right\}(b)^{-1}, (C) = (c)\left\{\begin{array}{@{}l@{\,}l@{}} e^{\gamma 2\pi i}, & 0\\ 0 & , e^{\gamma' 2\pi i}\end{array}\right\}(c)^{-1}. \]
\noindent Aus der Gleichung \((C)\ (B)\ (A) = \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}\) folgt nun zunächst, da die Determinante einer zusammengesetzten Substitution dem Producte aus den Determinanten ihrer Componenten gleich ist,
\[ \begin{aligned} 1 &= \mathrm{Det}\,(A)\ \mathrm{Det}\,(B)\ \mathrm{Det}\,(C)\\ &= e^{(\alpha+\alpha'+\beta+\beta'+\gamma+\gamma')2\pi i}\ \mathrm{Det}\,(b)\ \mathrm{Det}\,(b)^{-1}\ \mathrm{Det}\,(c)\ \mathrm{Det}\,(c)^{-1} \end{aligned} \]

\noindent oder, da \(\mathrm{Det}\,(b)\ \mathrm{Det}\,(b)^{-1} = 1\), \(\mathrm{Det}\,(c)\ \mathrm{Det}\,(c)^{-1} = 1\),

\noindent (2)\enspace \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' =\) einer ganzen Zahl, womit die obige Annahme, dass diese Exponentensumme \(= 1\) sei, vereinbar ist.

Die übrigen drei in \((C)\,(B)\,(A) = \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}\) enthaltenen Relationen geben drei Bedingungen für \((b)\) und \((c)\), welche indess leichter auf folgendem Wege gefunden werden.

Wenn \(x\) erst um 0 und dann um \(\infty\) negativ herumgeht, so bildet der durchlaufene Weg zugleich einen positiven Umlauf um 1. Der Werth, in welchen \(P^\alpha\) dadurch übergeht, ist daher
\[ {}= \alpha_\gamma\, e^{\gamma 2\pi i}\, P^\gamma + \alpha_{\gamma'}\, e^{\gamma' 2\pi i}\, P^{\gamma'} = (\alpha_\beta\, e^{-\beta 2\pi i}\, P^\beta + \alpha_{\beta'}\, e^{-\beta' 2\pi i}\, P^{\beta'})\, e^{-\alpha 2\pi i}. \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0089}{IV}{73}\WHead{R}{73}{der durch die Gauss’sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}}%
\Folio{R-0089}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0089}{73}}%
Multiplicirt man diese Gleichung mit einem willkürlichen Factor \(e^{-\sigma\pi i}\) und die Gleichung
\[ \alpha_\gamma\, P^\gamma + \alpha_{\gamma'}\, P^{\gamma'} = \alpha_\beta\, P^\beta + \alpha^{\beta'}\Sic{12}\, P^{\beta'} \text{ mit } e^{\sigma\pi i} \]
\noindent und subtrahirt, so ergiebt sich nach Abwerfung eines allgemeinen Factors
\[ \begin{gathered} \alpha_\gamma \sin(\sigma-\gamma)\pi\, e^{\gamma\pi i}\, P^\gamma + \alpha_{\gamma'} \sin(\sigma-\gamma')\pi\, e^{\gamma'\pi i}\, P^{\gamma'} =\\ \alpha_\beta \sin(\sigma+\alpha+\beta)\pi\, e^{-(\alpha+\beta)\pi i}\, P^\beta + \alpha_{\beta'} \sin(\sigma+\alpha+\beta')\pi\, e^{-(\alpha+\beta')\pi i}\, P^{\beta'}. \end{gathered} \]
\noindent Aus ganz ähnlichen Gründen hat man auch, wenn man überall \(\alpha'\) für \(\alpha\) setzt, die Gleichung
\[ \begin{gathered} \alpha'_\gamma \sin(\sigma-\gamma)\pi\, e^{\gamma\pi i}\, P^\gamma + \alpha'_{\gamma'} \sin(\sigma-\gamma')\pi\, e^{\gamma'\pi i}\, P^{\gamma'} =\\ \alpha'_\beta \sin(\sigma+\alpha'+\beta)\pi\, e^{-(\alpha'+\beta)\pi i}\, P^\beta + \alpha'_{\beta'} \sin(\sigma+\alpha'+\beta')\pi\, e^{-(\alpha'+\beta')\pi i}\, P^{\beta'} \end{gathered} \]
\noindent mit der willkürlichen Grösse \(\sigma\). Befreit man beide Gleichungen von einer der Functionen, z. B. \(P^{\gamma'}\), indem man \(\sigma\) demgemäss bestimmt, so können sich die resultirenden Gleichungen nur durch einen allgemeinen constanten Factor unterscheiden, da \(\frac{P^\beta}{P^{\beta'}}\) nicht constant ist. Diese Elimination von \(P^{\gamma'}\) giebt daher:
\[ \frac{\alpha_\gamma}{\alpha'_\gamma} = \frac{\alpha_\beta \sin(\alpha+\beta+\gamma')\pi\, e^{-\alpha\pi i}}{\alpha'_\beta \sin(\alpha'+\beta+\gamma')\pi\, e^{-\alpha'\pi i}} = \frac{\alpha_{\beta'} \sin(\alpha+\beta'+\gamma')\pi\, e^{-\alpha\pi i}}{\alpha'_{\beta'} \sin(\alpha'+\beta'+\gamma')\pi\, e^{-\alpha'\pi i}} \tag*{(3)} \]
\noindent und die ähnliche Elimination von \(P^\gamma\)
\[ \frac{\alpha_{\gamma'}}{\alpha'_{\gamma'}} = \frac{\alpha_\beta \sin(\alpha+\beta+\gamma)\pi\, e^{-\alpha\pi i}}{\alpha'_\beta \sin(\alpha'+\beta+\gamma)\pi\, e^{-\alpha'\pi i}} = \frac{\alpha_{\beta'} \sin(\alpha+\beta'+\gamma)\pi\, e^{-\alpha\pi i}}{\alpha'_{\beta'} \sin(\alpha'+\beta'+\gamma)\pi\, e^{-\alpha'\pi i}}, \tag*{(3)} \]
\noindent welches die vier gesuchten Relationen sind. Aus ihnen ergeben sich die Verhältnisse der Quotienten \(\frac{\alpha_\beta}{\alpha'_\beta}\), \(\frac{\alpha_{\beta'}}{\alpha'_{\beta'}}\), \(\frac{\alpha_\gamma}{\alpha'_\gamma}\), \(\frac{\alpha_{\gamma'}}{\alpha'_{\gamma'}}\). Die Gleichheit der beiden aus der zweiten und vierten fliessenden Werthe von \(\frac{\alpha_\beta}{\alpha'_\beta} : \frac{\alpha_{\beta'}}{\alpha'_{\beta'}}\) erhellt leicht als eine Folge aus \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' = 1\) mittelst der Identität \(\sin s\pi = \sin(1-s)\pi\).

Demnach sind von den Grössen \(\frac{\alpha_\beta}{\alpha'_\beta}\), \(\frac{\alpha_{\beta'}}{\alpha'_{\beta'}}\), \(\frac{\alpha_\gamma}{\alpha'_\gamma}\), \(\frac{\alpha_{\gamma'}}{\alpha'_{\gamma'}}\) durch eine von ihnen, z. B. \(\frac{\alpha_\beta}{\alpha'_\beta}\), die übrigen bestimmt und die drei Grössen \(\alpha'_{\beta'}\), \(\alpha'_\gamma\), \(\alpha'_{\gamma'}\) durch die fünf Grössen \(\alpha_\beta\), \(\alpha'_\beta\), \(\alpha_{\beta'}\), \(\alpha_\gamma\), \(\alpha_{\gamma'}\). Diese fünf Grössen aber hängen von den in \(P^\alpha\), \(P^{\alpha'}\), \(P^\beta\), \(P^{\beta'}\), \(P^\gamma\), \(P^{\gamma'}\), wenn die Function \(P\) gegeben ist, noch willkürlichen Factoren oder vielmehr von deren Verhältnissen ab, und können durch geeignete Bestimmung derselben jedwede endliche Werthe erhalten. \WMark{(\textsuperscript{1})}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0090}{IV}{74}\WHead{L}{74}{IV. Beiträge zur Theorie}}%
\Folio{R-0090}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0090}{74}}%
\begin{center}
4.
\end{center}

Die soeben gemachte Bemerkung bahnt den Weg zu dem Satze, dass in zwei P-functionen mit gleichen Exponenten die denselben Exponenten entsprechenden Bestandtheile sich nur durch einen constanten Factor unterscheiden.

In der That, ist \(P_1\) eine Function mit denselben Exponenten wie \(P\), so kann man die fünf Grössen \(\alpha_\beta\), \(\alpha_{\beta'}\), \(\alpha_\gamma\), \(\alpha_{\gamma'}\) und \(\alpha'_\beta\) bei beiden gleich annehmen und dann müssen auch die Grössen \(\alpha'_{\beta'}\), \(\alpha'_\gamma\), \(\alpha'_{\gamma'}\) bei beiden übereinstimmen. Man hat also gleichzeitig:
\[ (P^\alpha, P^{\alpha'}) = (b)\,(P^\beta, P^{\beta'}) = (c)\,(P^\gamma, P^{\gamma'}) \]
\noindent und
\[ (P_1{}^\alpha, P_1{}^{\alpha'}) = (b)\,(P_1{}^\beta, P_1{}^{\beta'}) = (c)\,(P_1{}^\gamma, P_1{}^{\gamma'}), \]
\noindent folglich
\[ (P^\alpha P_1{}^{\alpha'} - P^{\alpha'} P_1{}^\alpha) = \mathrm{Det}(b)(P^\beta P_1{}^{\beta'} - P^{\beta'} P_1{}^\beta) = \mathrm{Det}(c)(P^\gamma P_1{}^{\gamma'} - P^{\gamma'} P_1{}^\gamma). \]
\noindent Von diesen drei Ausdrücken bleibt der erste, mit \(x^{-\alpha-\alpha'}\) multiplicirt, offenbar für \(x = 0\) einändrig und endlich; ebenso der zweite, mit \(x^{\beta+\beta'} = x^{-\alpha-\alpha'-\gamma-\gamma'+1}\) multiplicirt, für \(x = \infty\), der dritte, mit \((1-x)^{-\gamma-\gamma'}\) multiplicirt, für \(x = 1\), und dasselbe gilt von allen drei Ausdrücken für alle von 0, \(\infty\), 1 verschiedenen Werthe von \(x\); es ist daher
\[ (P^\alpha\, P_1{}^{\alpha'} - P^{\alpha'}\, P_1{}^\alpha)\ x^{-\alpha-\alpha'}\ (1-x)^{-\gamma-\gamma'} \]
\noindent eine allenthalben stetige und einändrige Function, also eine Constante. Sie ist ferner \(= 0\) für \(x = \infty\) und muss folglich allenthalben \(= 0\) sein.

Hieraus folgt
\[ \begin{aligned} &\frac{P_1{}^{\alpha'}}{P^{\alpha'}} = \frac{P_1{}^\alpha}{P^\alpha}\\ &\frac{P_1{}^\beta}{P^\beta} = \frac{P_1{}^{\beta'}}{P^{\beta'}} = \frac{\alpha_\beta\, P_1{}^\beta + \alpha_{\beta'}\, P_1{}^{\beta'}}{\alpha_\beta\, P^\beta + \alpha_{\beta'}\, P^{\beta'}} = \frac{P_1{}^\alpha}{P^\alpha}\\ &\frac{P_1{}^\gamma}{P^\gamma} = \frac{P_1{}^{\gamma'}}{P^{\gamma'}} = \frac{\alpha_\gamma\, P_1{}^\gamma + \alpha_{\gamma'}\, P_1{}^{\gamma'}}{\alpha_\gamma\, P^\gamma + \alpha_{\gamma'}\, P^{\gamma'}} = \frac{P_1{}^\alpha}{P^\alpha}\,. \end{aligned} \]

Die Function \(\frac{P_1{}^\alpha}{P^\alpha}\) ist demnach einwerthig und muss überdies allenthalben endlich, also, w. z. b. ist, constant sein, wenn noch bewiesen wird, dass \(P^\alpha\) und \(P^{\alpha'}\) nicht zugleich für einen von 0, 1, \(\infty\) verschiedenen Werth von \(x\) verschwinden können.

Zu diesem Ende bemerke man, dass
\[ \begin{gathered} P^\alpha \frac{dP^{\alpha'}}{dx} - P^{\alpha'} \frac{dP^\alpha}{dx} = \mathrm{Det}\,(b) \left(P^\beta \frac{dP^{\beta'}}{dx} - P^{\beta'}\ \frac{dP^\beta}{dx}\right)\\ = \mathrm{Det}\,(c) \left(P^\gamma \frac{dP^{\gamma'}}{dx} - P^{\gamma'} \frac{dP^\gamma}{dx}\right), \end{gathered} \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0091}{IV}{75}\WHead{R}{75}{der durch die Gauss’sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}}%
\Folio{R-0091}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0091}{75}}%
\noindent und folglich für \(x = 0, \infty, 1\) unendlich klein von den Ordnungen \(\alpha + \alpha' - 1, \beta + \beta' + 1 = 2 - \alpha - \alpha' - \gamma \mathbin{-} \gamma', \gamma + \gamma' - 1\) wird, übrigens aber stetig und einändrig bleibt, so dass
\[ \left(P^\alpha \frac{dP^{\alpha'}}{dx} - P^{\alpha'} \frac{dP^\alpha}{dx}\right) x^{-\alpha-\alpha'+1}\, (1-x)^{-\gamma-\gamma'+1} \]
\noindent eine allenthalben stetige und einändrige Function bildet, folglich einen constanten Werth hat. Dieser constante Werth dieser Function ist nothwendig von Null verschieden, weil sonst \(\log P^\alpha - \log P^{\alpha'} =\) const., folglich \(\alpha = \alpha'\) sein würde gegen die Voraussetzung; offenbar müsste sie gleich Null werden, wenn für einen von 0, 1, \(\infty\) verschiedenen Werth von \(x\) \(P^\alpha\) und \(P^{\alpha'}\) gleichzeitig verschwänden, da \(\frac{dP^\alpha}{dx}\), \(\frac{dP^{\alpha'}}{dx}\) als Derivirte einändrig und stetig bleibender Functionen nicht unendlich werden können.

Es werden daher \(P^\alpha\) und \(P^{\alpha'}\) für keinen von 0, 1, \(\infty\) verschiedenen Werth von \(x\) gleichzeitig \(= 0\), und es bleibt die einwerthige Function
\[ \frac{P_1{}^\alpha}{P^\alpha} = \frac{P_1{}^{\alpha'}}{P^{\alpha'}} = \frac{P_1{}^\beta}{P^\beta} = \frac{P_1{}^{\beta'}}{P^{\beta'}} = \frac{P_1{}^\gamma}{P^\gamma} = \frac{P_1{}^{\gamma'}}{P^{\gamma'}} \]
\noindent allenthalben endlich, mithin constant, w. z. b. w.

Aus dem eben bewiesenen Satze folgt, dass in zwei Zweige Einer P-function, deren Quotient nicht constant ist, jede andere P-function mit gleichen Exponenten sich lineär mit constanten Coefficienten ausdrücken lässt und dass durch die im Art. 1 geforderten Eigenschaften die zu definirende Function bis auf zwei lineär in ihr enthaltene Constanten völlig bestimmt ist. Diese werden in jedem Falle leicht aus den Werthen der Function für specielle Werthe der Veränderlichen gefunden, am bequemsten, indem man die Veränderliche einem der Verzweigungswerthe gleich setzt.

Ob es immer eine jenen Bedingungen genügende Function gebe, bleibt freilich noch unentschieden, wird sich aber später durch die wirkliche Darstellung der Function mittelst bestimmter Integrale und hypergeometrischer Reihen erledigen und bedarf daher keiner besondern Untersuchung.

\begin{center}
5.
\end{center}

Ausser den für jedwede Werthe der Exponenten möglichen Transformationen des Art. 2 ergeben sich aus der Definition noch leicht die beiden Transformationen:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0092}{IV}{76}\WHead{L}{76}{IV. Beiträge zur Theorie}}%
\Folio{R-0092}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0092}{76}}%
\[ \tag*{(A)} P\left\{\begin{matrix} 0 & \infty & 1 & \\ 0 & \beta & \gamma & x \\ \frac12 & \beta' & \gamma' & \end{matrix}\right\} = P\left\{\begin{matrix} -1 & \infty & 1 & \\ \gamma & 2\beta & \gamma & \surd x \\ \gamma' & 2\beta' & \gamma' & \end{matrix}\right\}, \]
wo nach dem Früheren \(\beta+\beta'+\gamma+\gamma'=\frac12\) sein muss, und
\[ \tag*{(B)} P\left\{\begin{matrix} 0 & \infty & 1 & \\ 0 & 0 & \gamma & x \\ \frac13 & \frac13 & \gamma' & \end{matrix}\right\} = P\left\{\begin{matrix} 1 & \varrho & \varrho^2 & \\ \gamma & \gamma & \gamma & \sqrt[3]{x} \\ \gamma' & \gamma' & \gamma' & \end{matrix}\right\}, \]
wo \(\gamma+\gamma'=\frac13\) und \(\varrho\) eine imaginäre dritte Wurzel der Einheit bezeichnet. Um sämmtliche Functionen, welche sich mit Hülfe dieser Transformationen auf einander zurückführen lassen, bequem zu übersehen, ist es zweckmässig, statt der Exponenten ihre Differenzen einzuführen und, wie oben vorgeschlagen, durch \(P(\alpha-\alpha', \beta-\beta', \gamma-\gamma', x)\) sämmtliche in der Form \(x^\delta(1-x)^\varepsilon P\left(\begin{matrix}\alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma'\end{matrix}, x\right)\) enthaltenen Functionen zu bezeichnen, wobei \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) die erste, zweite, dritte Exponentendifferenz genannt werden mag.

Aus den Formeln im Art. 2 folgt dann, dass in der Function
\[ P(\lambda, \mu, \nu, x) \]
die Grössen \(\lambda\), \(\mu\), \(\nu\) beliebig in's Entgegengesetzte verwandelt und beliebig unter einander vertauscht werden können. Die Veränderliche nimmt dabei einen der 6 Werthe \(x\), \(1-x\), \(\frac{1}{x}\), \(1-\frac{1}{x}\), \(\frac{1}{1-x}\), \(\frac{x}{x-1}\) an, und zwar haben von den 48 auf diese Weise sich ergebenden P-functionen je \textls{acht}, welche durch blosse Zeichenänderung der Grössen \(\lambda\), \(\mu\), \(\nu\) aus einander hervorgehen, dieselbe Veränderliche.

Von den in diesem Art. angegebenen Transformationen A und B ist die erste anwendbar, wenn von den Exponentendifferenzen entweder eine gleich \(\frac12\) oder zwei einander gleich sind, die zweite, wenn von ihnen entweder zwei \(=\frac13\) oder alle drei einander gleich sind. Durch successive Anwendung dieser Transformationen erhält man daher durch einander ausgedrückt:
\[ \tag*{I.} P(\mu, \nu, \tfrac12, x_2),\ P(\mu, 2\nu, \mu, x_1) \text{ und } P(\nu, 2\mu, \nu, x_3), \]
\[ \text{wobei } \surd(1-x_2) = 1-2x_1,\ \surd\left(1-\frac{1}{x_2}\right) = 1-2x_3, \text{ also} \]
\[ x_2 = 4x_1(1-x_1) = \frac{1}{4x_3(1-x_3)} \text{ sich ergiebt.} \]
\[ \tag*{II.} P(\nu, \nu, \nu, x_3),\ P\left(\nu, \frac{\nu}{2}, \tfrac12, x_2\right),\ P\left(\frac{\nu}{2}, 2\nu, \frac{\nu}{2}, x_1\right), \]
\[ P(\tfrac13, \nu, \tfrac13, x_4),\ P\left(\tfrac13, \frac{\nu}{2}, \tfrac12, x_5\right),\ P\left(\frac{\nu}{2}, \tfrac23, \frac{\nu}{2}, x_6\right), \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0093}{IV}{77}\WHead{R}{77}{der durch die Gauss'sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}}%
\Folio{R-0093}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0093}{77}}%
\noindent
\begin{flalign*}
&\text{wenn } 1-\frac{1}{x_4} = \left(\frac{x_3+\varrho}{x_3+\varrho^2}\right)^3 \text{ und folglich } \frac{1}{x_4} = \frac{3(\varrho-\varrho^2)x_3(1-x_3)}{(\varrho^2+x_3)^3}, &&\\
&x_4(1-x_4) = \frac{(\varrho+x_3)^3(\varrho^2+x_3)^3}{27x_3{}^2(1-x_3)^2} = \frac{(1-x_3(1-x_3))^3}{27x_3{}^2(1-x_3)^2}\text{; ferner nach I.} &&\\
&4x_4(1-x_4) = x_5 = \frac{1}{4x_6(1-x_6)},\ 4x_3(1-x_3) = x_2 = \frac{1}{4x_1(1-x_1)}. &&
\end{flalign*}
\begin{align*}
\tag*{III.} &P(\nu, \nu, \tfrac12, x_2),\ P(\nu, 2\nu, \nu, x_1),\\
&P(\tfrac14, \nu, \tfrac12, x_3),\ P(\tfrac14, 2\nu, \tfrac14, x_4),
\end{align*}
\[ \text{wenn } x_3 = \tfrac14\left(2-x_2-\frac{1}{x_2}\right) = 4x_4(1-x_4),\ x_2 = 4x_1(1-x_1). \]
Alle diese Functionen können noch mittelst der allgemeinen Transformationen umgeformt und dadurch ihre Exponentendifferenzen beliebig vertauscht und mit beliebigen Vorzeichen versehen werden. Ausser den beiden Transcendenten II. und III. lässt, wenn eine Exponentendifferenz willkürlich bleiben soll, nur noch die Function \(P(\nu, \frac12, \frac12) = P(\nu, 1, \nu)\) eine häufigere Wiederholung der Transformationen A und B zu, welche indess, da
\[ P\left(\begin{matrix} 0 & 0 & 0 \\ \nu & -\nu & 1 \end{matrix}\; x\right) = \text{const. } x^\nu + \text{const.}', \]
auf ganz elementare Formeln führt.

In der That ist die Transformation B nur anwendbar auf \(P(\nu, \nu, \nu)\) oder \(P(\frac13, \nu, \frac13)\), also nur auf die Transcendente II.; die Transformation A aber lässt sich häufiger als in I. nur wiederholen, wenn entweder von den Grössen \(\mu\), \(\nu\), \(2\mu\), \(2\nu\) eine gleich \(\frac12\) gesetzt oder eine der Gleichungen \(\mu=\nu\), \(\mu=2\nu\), \(\nu=2\mu\) angenommen wird. Von diesen Annahmen führt \(\mu=2\nu\) oder \(\nu=2\mu\) auf die Transcendente II., \(\mu=\nu\), sowie \(2\mu\) oder \(2\nu=\frac12\) auf die Transcendente III., endlich \(\mu\) oder \(\nu=\frac12\) auf die Function \(P(\nu, \frac12, \frac12)\).

Die Anzahl der verschiedenen Ausdrücke, welche man durch diese Transformationen für jede der Transcendenten I---III. erhält, ergiebt sich, wenn man berücksichtigt, dass in den obigen P-functionen als Veränderliche alle Wurzeln der Gleichungen, durch welche sie bestimmt werden, zulässig sind und jede Wurzel zu einem Systeme von 6 Werthen gehört, welche mittelst der allgemeinen Transformation für einander als Veränderliche eingeführt werden können.

Es führen aber im Falle I. die beiden Werthe von \(x_1\) und \(x_3\), welche zu einem gegebenen \(x_2\) gehören, auf dasselbe System von 6 Werthen, so dass jede der Functionen I. durch P-functionen mit \(6\pdot3=18\) verschiedenen Veränderlichen ausgedrückt werden kann.

Im Falle II. führen von den zu einem gegebenen Werthe von \(x_5\) gehörigen Werthen die beiden Werthe von \(x_6\) und \(x_4\), die 6 Werthe von \(x_3\) und von den 6 Werthen von \(x_1\) je zwei zu demselben Systeme%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0094}{IV}{78}\WHead{L}{78}{IV. Beiträge zur Theorie}}%
\Folio{R-0094}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0094}{78}}%
von 6 Werthen, während die drei Werthe von \(x_2\) zu drei verschiedenen Systemen von je 6 Werthen führen. Es liefern also \(x_1\) und \(x_2\) je drei und \(x_3\), \(x_4\), \(x_5\), \(x_6\) je ein System von 6 Werthen, also alle zusammen \(6\pdot10=60\) Werthe, durch deren P-functionen sich jede der Functionen II. ausdrücken lässt.

Im Falle III. endlich liefern \(x_3\), die beiden Werthe von \(x_2\), die beiden Werthe von \(x_4\), und von den vier Werthen von \(x_1\) je zwei ein System von 6 Werthen, so dass jede der Functionen III. durch P-functionen von \(6\pdot5=30\) verschiedenen Veränderlichen darstellbar ist.

In jeder P-function können nun ohne Aenderung der Veränderlichen mittelst der allgemeinen Transformationen die Exponentendifferenzen beliebige Vorzeichen erhalten, und also kann, da keine dieser Exponentendifferenzen \(=0\) ist, eine und dieselbe Function auf 8 verschiedene Arten als P-function derselben Veränderlichen dargestellt werden. Die Anzahl sämmtlicher Ausdrücke beträgt also im Falle I. \(8\pdot6\pdot3=144\), im Falle II. \(8\pdot6\pdot10=480\), im Falle III. \(8\pdot6\pdot5=240\).

\begin{center}6.\end{center}

Wenn man sämmtliche Exponenten einer P-function um ganze Zahlen ändert, so bleiben in den Gleichungen (3) Art. 3 die Grössen
\begin{gather*}
\frac{\sin(\alpha+\beta+\gamma')\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta+\gamma')\pi\, e^{-\alpha'\pi i}},\quad \frac{\sin(\alpha+\beta'+\gamma')\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta'+\gamma')\pi\, e^{-\alpha'\pi i}}\\
\frac{\sin(\alpha+\beta+\gamma)\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta+\gamma)\pi\, e^{-\alpha'\pi i}},\quad \frac{\sin(\alpha+\beta'+\gamma)\,\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta'+\gamma)\,\pi\, e^{-\alpha'\pi i}}
\end{gather*}
ungeändert.

Sind daher in den Functionen \(P\left(\begin{matrix}\alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right)\), \(P_1\left(\begin{matrix}\alpha_1 & \beta_1 & \gamma_1 \\ \alpha_1' & \beta_1' & \gamma_1'\end{matrix}\; x\right)\) die entsprechenden Exponenten \(\alpha_1\) und \(\alpha\), etc., um ganze Zahlen verschieden, so kann man die acht Grössen \((\alpha_\beta)_1\), \((\alpha'_\beta)_1\), \((\alpha_{\beta'})_1\), \Wdots{3} den acht Grössen \(\alpha_\beta\), \(\alpha'_\beta\), \(\alpha_{\beta'}\), \Wdots{3} gleich annehmen, da aus der Gleichheit der fünf willkürlichen die Gleichheit der drei übrigen folgt.

Nach der im Art. 4 angewandten Schlussweise folgt hieraus:
\[ P^\alpha P_1{}^{\alpha'_1} - P^{\alpha'} P_1{}^{\alpha_1} = \mathrm{Det}(b)(P^\beta P_1{}^{\beta'_1} - P^{\beta'} P_1{}^{\beta_1}) = \mathrm{Det}(c)(P^\gamma P_1{}^{\gamma'_1} - P^{\gamma'} P_1{}^{\gamma_1}); \]
und wenn man von den Grössen \(\alpha+\alpha_1'\) und \(\alpha_1+\alpha'\), \(\beta+\beta_1'\) und \(\beta_1+\beta'\), \(\gamma+\gamma_1'\) und \(\gamma_1+\gamma'\) diejenigen Grössen jedes Paars, welche um eine \textit{positive} ganze Zahl kleiner sind, als die andern, durch \(\overline{\alpha}\), \(\overline{\beta}\), \(\overline{\gamma}\) bezeichnet, so ist
\[ (P^\alpha P_1{}^{\alpha'_1} - P^{\alpha'} P_1{}^{\alpha_1})\, x^{-\overline{\alpha}}(1-x)^{-\overline{\gamma}} \]
eine Function von \(x\), welche einändrig und endlich bleibt für \(x=0\), \(x=1\) und alle übrigen endlichen Werthe von \(x\), für \(x=\infty\) aber%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0095}{IV}{79}\WHead{R}{79}{der durch die Gauss'sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}}%
\Folio{R-0095}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0095}{79}}%
unendlich wird von der Ordnung \(-\overline{\alpha}-\overline{\gamma}-\overline{\beta}\), folglich eine ganze Function \(F\) vom Grade \(-\overline{\alpha}-\overline{\beta}-\overline{\gamma}\).

Man bezeichne nun, wie früher, die Exponentendifferenzen \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) durch \(\lambda\), \(\mu\), \(\nu\). In Betreff dieser ergiebt sich zunächst: ihre Summe ändert sich um eine gerade Zahl, wenn sich sämmtliche Exponenten um ganze Zahlen ändern; denn sie übertrifft die Summe sämmtlicher Exponenten, welche unverändert \(=1\) bleibt, um
\[ -2(\alpha'+\beta'+\gamma'), \]
welche Grösse sich dabei um eine gerade Zahl ändert. Sie können sich aber dabei um jedwede ganze Zahlen ändern, deren Summe gerade ist. Bezeichnet man ferner \(\alpha_1-\alpha_1'\), \(\beta_1-\beta_1'\), \(\gamma_1-\gamma_1'\) durch \(\lambda_1\), \(\mu_1\), \(\nu_1\) und durch \(\varDelta\lambda\), \(\varDelta\mu\), \(\varDelta\nu\) die absoluten Werthe der Differenzen \(\lambda-\lambda_1\), \(\mu-\mu_1\), \(\nu-\nu_1\), so ist von den Grössen \(\alpha+\alpha_1'\) und \(\alpha'+\alpha_1\) diejenige, welche um die positive Zahl \(\varDelta\lambda\) kleiner ist als die andere
\begin{align*}
&= \frac{\alpha+\alpha_1'+\alpha'+\alpha_1}{2} - \frac{\varDelta\lambda}{2}, \text{ also}\\
&-\overline{\alpha} = \frac{\varDelta\lambda}{2} - \frac{\alpha+\alpha_1'+\alpha'+\alpha_1}{2} \text{ und ebenso}\\
&-\overline{\beta} = \frac{\varDelta\mu}{2} - \frac{\beta+\beta_1'+\beta'+\beta_1}{2}\\
&-\overline{\gamma} = \frac{\varDelta\nu}{2} - \frac{\gamma+\gamma_1'+\gamma'+\gamma_1}{2}.
\end{align*}
Der Grad der ganzen Function \(F\), welcher gleich der Summe dieser Grössen ist, ergiebt sich daher
\[ = \frac{\varDelta\lambda+\varDelta\mu+\varDelta\nu}{2} - 1. \]

\begin{center}7.\end{center}

Sind jetzt \(P\left(\begin{matrix}\alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right)\), \(P_1\left(\begin{matrix}\alpha_1 & \beta_1 & \gamma_1 \\ \alpha_1' & \beta_1' & \gamma_1'\end{matrix}\; x\right)\), \(P_2\left(\begin{matrix}\alpha_2 & \beta_2 & \gamma_2 \\ \alpha_2' & \beta_2' & \gamma_2'\end{matrix}\; x\right)\) drei Functionen, in welchen sich die entsprechenden Exponenten um ganze Zahlen unterscheiden, so fliesst aus diesem Satze mittelst der identischen Gleichung
\begin{gather*}
P^\alpha(P_1{}^{\alpha_1}P_2{}^{\alpha'_2} - P_1{}^{\alpha'_1}P_2{}^{\alpha_2}) + P_1{}^{\alpha_1}(P_2{}^{\alpha_2}P^{\alpha'} - P_2{}^{\alpha'_2}P^\alpha)\\
+ P_2{}^{\alpha_2}(P^\alpha P_1{}^{\alpha'_1} - P^{\alpha'}P_1{}^{\alpha_1}) = 0
\end{gather*}
der wichtige Satz, dass zwischen ihren entsprechenden Gliedern eine lineäre homogene Gleichung stattfindet, deren Coefficienten ganze Functionen von \(x\) sind, und dass also
\begin{quote}
„sämmtliche P-functionen, deren entsprechende Exponenten sich um ganze Zahlen unterscheiden, sich in zwei beliebige von ihnen
\end{quote}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0096}{IV}{80}\WHead{L}{80}{IV. Beiträge zur Theorie}}%
\Folio{R-0096}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0096}{80}}%
lineär mit rationalen Functionen von \(x\) als Coefficienten ausdrücken lassen“.

Eine specielle Folge aus den Beweisgründen dieses Satzes ist, dass sich der zweite Differentialquotient einer P-function lineär mit rationalen Functionen als Coefficienten in den ersten und die Function selbst ausdrücken lässt, und also die Function einer lineären homogenen Differentialgleichung zweiter Ordnung genügt.

Beschränkt man sich, um ihre Ableitung möglichst zu vereinfachen, auf den Fall \(\gamma = 0\), auf welchen der allgemeine nach Art. 2 leicht zurückgeführt wird, und setzt \(P = y\), \(P^{\alpha} = y'\), \(P^{\alpha'} = y''\), so ergiebt sich, dass die Functionen
\begin{gather*}
y'\,\frac{d y''}{d\log x} - y''\,\frac{d y'}{d\log x},\\
\frac{d^{2} y'}{d\log x^{2}}\,y'' - \frac{d^{2} y''}{d\log x^{2}}\,y',\\
\frac{d y'}{d\log x}\,\frac{d^{2} y''}{d\log x^{2}} - \frac{d y''}{d\log x}\,\frac{d^{2} y'}{d\log x^{2}}
\end{gather*}
\noindent mit \(x^{-\alpha-\alpha'}\,(1-x)^{-\gamma'+2}\) multiplicirt, endlich und einändrig bleiben für endliche Werthe von \(x\) und unendlich von der ersten Ordnung werden für \(x = \infty\), und dass überdies das erste dieser Producte für \(x = 1\) unendlich klein von der ersten Ordnung wird. Für
\[y = \text{const.}'\,y' + \text{const.}''\,y''\]
\noindent findet daher eine Gleichung von der Form statt
\[(1-x)\,\frac{d^{2} y}{d\log x^{2}} - (A+Bx)\,\frac{d y}{d\log x} + (A'-B'x)\,y = 0,\]
\noindent in welcher \(A\), \(B\), \(A'\), \(B'\), noch zu bestimmende Constanten bezeichnen.

Nach der Methode der unbestimmten Coefficienten lässt sich eine Lösung dieser Differentialgleichung nach um 1 steigenden oder fallenden Potenzen in eine Reihe
\[\Wsum a_{n}\,x^{n}\]
\noindent entwickeln, und zwar wird der Exponent \(\mu\) des Anfangsgliedes im ersten Falle, wo er der niedrigste ist, durch die Gleichung
\[\mu\mu - A\mu + A' = 0,\]
\noindent und im zweiten, wo er der höchste ist, durch die Gleichung
\[\mu\mu + B\mu + B' = 0\]
\noindent bestimmt. Die Wurzeln der ersteren Gleichung müssen \(\alpha\) und \(\alpha'\), die der letztern \(-\beta\) und \(-\beta'\) sein und folglich ist
\begin{align*}
A &= \alpha + \alpha',\ A' = \alpha\alpha',\\
B &= \beta + \beta',\ B' = \beta\beta',
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0097}{IV}{81}\WHead{R}{81}{der durch die Gauss’sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}\WSig{\textsc{Riemann}’s gesammelte mathematische Werke.}{6}}%
\Folio{R-0097}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0097}{81}}%
\noindent und es genügt die Function \(P\left(\begin{matrix}\alpha & \beta & 0\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = y\) der Differentialgleichung
\[(1-x)\,\frac{d^{2} y}{d\log x^{2}} - \bigl(\alpha + \alpha' + (\beta + \beta')\,x\bigr)\,\frac{d y}{d\log x} + (\alpha\alpha' - \beta\beta'\,x)\,y = 0.\]

Es bestimmen sich ferner die Coefficienten aus einem von ihnen mittelst der Recursionsformel
\[\frac{a_{n+1}}{a_{n}} = \frac{(n+\beta)\,(n+\beta')}{(n+1-\alpha)\,(n+1-\alpha')},\]
\noindent welcher \(a_{n} = \dfrac{\text{Const.}}{\varPi(n-\alpha)\;\varPi(n-\alpha')\;\varPi(-n-\beta)\;\varPi(-n-\beta')}\) genügt.

Demnach bildet die Reihe
\[y = \text{Const.}\ \Wsum \frac{x^{n}}{\varPi(n-\alpha)\;\varPi(n-\alpha')\;\varPi(-n-\beta)\;\varPi(-n-\beta')},\]
\noindent sowohl wenn die Exponenten von \(\alpha\) oder \(\alpha'\) an um die Einheit steigen, als auch wenn sie von \(-\beta\) oder \(-\beta'\) an um die Einheit fallen, eine Lösung der Differentialgleichung und zwar bezw. diejenigen particularen Lösungen, welche oben durch \(P^{\alpha}\), \(P^{\alpha'}\), \(P^{\beta}\), \(P^{\beta'}\) bezeichnet worden sind.

Nach \textls{Gauss}, welcher durch \(F(a, b, c, x)\) eine Reihe bezeichnet, in welcher der Quotient des \((n+1)\)ten Gliedes in das folgende \(= \dfrac{(n+a)\,(n+b)}{(n+1)\,(n+c)}\,x\) und das erste Glied \(= 1\) ist, lässt sich dieses Resultat für den einfachsten Fall, für \(\alpha = 0\), so ausdrücken
\[P^{\alpha}\left(\begin{matrix}0 & \beta & 0\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = \text{Const.}\ F(\beta, \beta', 1-\alpha', x)\]
\noindent oder
\[F(a, b, c, x) = P^{\alpha}\left(\begin{array}{@{}lll@{}}0 & a & 0\\ 1-c & b & c-a-b\end{array}\; x\right).\]

Aus demselben erhält man auch leicht einen Ausdruck der P-function durch ein bestimmtes Integral, indem man in dem allgemeinen Gliede der Reihe für die \(\varPi\)-functionen ein \textls{Euler}’sches Integral zweiter Gattung einführt und dann die Ordnung der Summation und Integration vertauscht. Auf diese Weise findet man, dass das Integral
\[x^{\alpha}\,(1-x)^{\gamma}\int s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-a-\beta'-\gamma}\Sic{13}\,ds\]
\noindent von einem der vier Werthe \(0, 1, \frac{1}{x}, \infty\) bis zu einem dieser vier Werthe auf beliebigem Wege erstreckt eine Function \(P\left(\begin{matrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right)\) bildet und bei passender Wahl dieser Grenzwerthe und des Weges von einem zum andern jede der sechs Functionen \(P^{\alpha}, P^{\beta}, \Wdots{3}, P^{\gamma'}\) darstellt. \WMark{(\textsuperscript{2})} Es%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0098}{IV}{82}\WHead{L}{82}{IV. Beiträge zur Theorie}}%
\Folio{R-0098}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0098}{82}}%
lässt sich aber auch direct zeigen, dass das Integral die charakteristischen Eigenschaften einer solchen Function besitzt. Es wird dies in der Folge geschehen, wo dieser Ausdruck der P-function durch ein bestimmtes Integral zur Bestimmung der in \(P^{\alpha}\), \(P^{\alpha'}\), \Wdots{2} noch willkürlich gebliebenen Factoren benutzt werden soll; und ich bemerke hier nur noch, dass es, um diesen Ausdruck allgemein anwendbar zu machen, einer Modification des Weges der Integration bedarf, wenn die Function unter dem Integralzeichen für einen der Werthe \(0, 1, \frac{1}{x}, \infty\) so unendlich wird, dass sie die Integration bis an denselben nicht zulässt. \WMark{(\textsuperscript{3})}

\begin{center}
8.
\end{center}

Zufolge der im Art. 2 und dem vorigen erhaltenen Gleichungen
\begin{gather*}
P^{\alpha}\left(\begin{matrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = x^{\alpha}\,(1-x)^{\gamma}\,P^{\alpha}\left(\begin{array}{@{}lll@{}}0 & \beta+\alpha+\gamma & 0\\ \alpha'-\alpha & \beta'+\alpha+\gamma & \gamma'-\gamma\end{array}\; x\right) =\\
\text{Const.}\ x^{\alpha}\,(1-x)^{\gamma}\,F(\beta+\alpha+\gamma, \beta'+\alpha+\gamma, \alpha-\alpha'+1, x)
\end{gather*}
\noindent fliesst aus jedem Ausdrucke einer Function durch eine P-function eine Entwicklung derselben in eine hypergeometrische Reihe, welche nach steigenden Potenzen der Veränderlichen in dieser P-function fortschreitet. Nach Art. 5 giebt es 8 Darstellungen einer Function durch P-functionen mit derselben Veränderlichen, welche durch Vertauschung zusammengehöriger Exponenten aus einander erhalten werden, also z. B. 8 Darstellungen mit der Veränderlichen \(x\). Von diesen liefern aber je zwei, welche durch Vertauschung ihres zweiten Paares, \(\beta\) und \(\beta'\), aus einander entstehen, dieselbe Entwicklung; man erhält also vier Entwicklungen nach steigenden Potenzen von \(x\), von denen zwei, welche durch Vertauschung von \(\gamma\) und \(\gamma'\) aus einander erhalten werden, die Function \(P^{\alpha}\), die beiden andern die Function \(P^{\alpha'}\) darstellen. Diese vier Entwicklungen convergiren, so lange der Modul von \(x < 1\), und divergiren, wenn er grösser als 1 ist, während die vier Reihen nach fallenden Potenzen von \(x\), welche \(P^{\beta}\) und \(P^{\beta'}\) darstellen, sich umgekehrt verhalten. Für den Fall, wenn der Modul von \(x\) gleich 1 ist, folgt aus der \textls{Fourier}’schen Reihe, dass die Reihen zu convergiren aufhören, wenn die Function für \(x = 1\) unendlich von einer höhern Ordnung als der ersten wird, aber convergent bleiben, wenn sie nur unendlich von einer niedrigern Ordnung als 1 wird oder endlich bleibt. \WMark{(\textsuperscript{4})} Es convergirt also auch in diesem Falle nur die Hälfte der 8 Entwicklungen nach Potenzen von \(x\), so lange der reelle Theil von \(\gamma' - \gamma\) nicht zwischen \(-1\) und \(+1\) liegt, und sie convergiren sämmtlich, sobald dieses stattfindet.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0099}{IV}{83}\WHead{R}{83}{der durch die Gauss’sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen.}\WSig{}{6*}}%
\Folio{R-0099}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0099}{83}}%
Demnach hat man zur Darstellung einer P-function im Allgemeinen 24 verschiedene hypergeometrische Reihen, welche nach steigenden oder fallenden Potenzen von drei verschiedenen Grössen fortschreiten, und von denen für einen gegebenen Werth von \(x\) jedenfalls die Hälfte, also zwölf convergiren. Im Falle I. Art. 5 sind alle diese Anzahlen mit 3, im Falle II. mit 10, im Falle III. mit 5 zu multipliciren. Am geeignetsten zur numerischen Rechnung werden von diesen Reihen meistens diejenigen sein, deren viertes Element den kleinsten Modul hat.

Was die Ausdrücke einer P-function durch bestimmte Integrale betrifft, die sich durch die am Schlusse des vorigen Art. aus den Transformationen des Art. 5 ableiten lassen, so sind diese Ausdrücke sämmtlich von einander verschieden. Man erhält also im Allgemeinen 48, im Falle I. 144, im Falle II. 480, im Falle III. 240 bestimmte Integrale, welche dasselbe Glied einer P-function darstellen und also zu einander ein von \(x\) unabhängiges Verhältniss haben. Von diesen lassen sich je 24, welche durch eine gerade Anzahl von Vertauschungen der Exponenten aus einander hervorgehen, auch in einander transformiren durch eine solche Substitution ersten Grades, dass für irgend drei von den Werthen \(0, 1, \infty, \frac{1}{x}\) der Integrationsveränderlichen \(s\) die neue Veränderliche die Werthe \(0, 1, \infty\) annimmt. Die übrigen Gleichungen erfordern, soweit ich sie untersucht habe, zu ihrer Bestätigung durch Methoden der Integralrechnung die Transformation von vielfachen Integralen.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0100,level=1]{V. Riemann's notice of paper IV}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0100}{V}{84}\WHead{N}{}{}}%
\Folio{R-0100}{Works\enspace / \enspace V}{rie-contents}{\PrintNumber{R-0100}{84}}%
\begin{center}
{\Large V.}

\medskip
{\large Selbstanzeige der vorstehenden Abhandlung.}

\smallskip
{\small\textbf{(Göttinger Nachrichten, 1857, Nr. 1.)}}
\end{center}

Am 6. November 1856 wurde der königlichen Societät eine von ihrem Assessor, Herrn Doctor \textls{Riemann}, eingereichte mathematische Abhandlung vorgelegt, welche „\textls{Beiträge zur Theorie der durch die Gauss'sche Reihe} \(F(\alpha,\ \beta,\ \gamma,\ x)\) \textls{darstellbaren Functionen}“ enthält.

Diese Abhandlung ist einer Classe von Functionen gewidmet, welche bei der Lösung mancher Aufgaben der mathematischen Physik gebraucht werden. Aus ihnen gebildete Reihen leisten bei schwierigeren Problemen dieselben Dienste, wie in den einfacheren Fällen die jetzt so vielfach angewandten Reihen, welche nach Cosinus und Sinus der Vielfachen einer veränderlichen Grösse fortschreiten. Diese Anwendungen, namentlich astronomische, scheinen, nachdem schon Euler sich aus theoretischem Interesse mehrfach mit diesen Functionen beschäftigt hatte, Gauss zu seinen Untersuchungen über dieselben veranlasst zu haben, von denen er einen Theil in seiner der Kön. Soc. im J. 1812 übergebenen Abhandlung über die Reihe, welche er durch \(F(\alpha, \beta, \gamma, x)\) bezeichnet, veröffentlicht hat.

Diese Reihe ist eine Reihe, in welcher der Quotient des \((n+1)\) ten Gliedes in das folgende
\[
=\frac{(n+\alpha)\,(n+\beta)}{(n+1)\,(n+\gamma)}\;x
\]
und das erste Glied \(=1\) ist. Die für sie jetzt gewöhnliche Benennung hypergeometrische Reihe ist schon früher von Johann Friedrich Pfaff für die allgemeineren Reihen vorgeschlagen worden, in denen der Quotient eines Gliedes in das folgende eine rationale Function des Stellenzeigers ist; während Euler nach Wallis darunter eine Reihe verstand, in welcher dieser Quotient eine ganze Function ersten Grades des Stellenzeigers ist.

Der unveröffentlichte Theil der Gauss'schen Untersuchungen über diese Reihe, welcher sich in seinem Nachlasse vorgefunden hat, ist%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0101}{V}{85}\WHead{R}{85}{V. Selbstanzeige der vorstehenden Abhandlung.}}%
\Folio{R-0101}{Works\enspace / \enspace V}{rie-contents}{\PrintNumber{R-0101}{85}}%
unterdessen schon im J. 1835 durch die im 15. Bande des Journals von Crelle enthaltenen Arbeiten Kummer's ergänzt worden. Sie betreffen die Ausdrücke der Reihe durch ähnliche Reihen, in denen statt des Elements \(x\) eine algebraische Function dieser Grösse vorkommt. Einen speciellen Fall dieser Umformungen hatte schon Euler aufgefunden und in seiner Integralrechnung, so wie in mehren Abhandlungen behandelt (in der einfachsten Gestalt in den N. Acta Acad. Petr. T. XII. p. 58); und diese Relation ward später von Pfaff (Disquis. anal. Helmstadii 1797), Gudermann (Crelle J. Bd. 7. S. 306) und Jacobi auf verschiedenen Wegen bewiesen. Kummer gelang es, die Methode Euler's zu einem Verfahren auszubilden, durch welches sämmtliche Transformationen gefunden werden konnten; die wirkliche Ausführung desselben erforderte aber so weitläufige Discussionen, dass er für die Transformationen dritten Grades von der Durchführung derselben abstand und sich begnügte, die Transformationen ersten und zweiten Grades und die aus ihnen zusammengesetzten vollständig abzuleiten.

In der anzuzeigenden Abhandlung wird auf diese Transcendenten eine Methode angewandt, deren Princip in der Inaug. Diss. des Verfassers (Art. 20) ausgesprochen worden ist und durch die sich sämmtliche früher gefundenen Resultate fast ohne Rechnung ergeben. Einige weitere mittelst derselben Methode gewonnenen Ergebnisse hofft der Verf. demnächst der Königlichen Societät vorlegen zu können.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0102,level=1]{Notes to IV}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0102}{IV-Notes}{86}\WHead{N}{}{}}%
\Folio{R-0102}{Works\enspace / \enspace IV, notes}{rie-contents}{\PrintNumber{R-0102}{86}}%
{\centering\Large Anmerkungen zur Abhandlung IV.\par}

(1) (Zu Seite 73.) In einer handschriftlichen Notiz von Riemann (vom Juli 1856) finden sich die folgenden Formeln, die man aus (3) erhält, wenn man über die 5 willkürlichen Coefficienten angemessen verfügt:
\[
\begin{array}{ll}
\alpha_{\beta}=\dfrac{\sin(\alpha+\beta'+\gamma')\pi}{\sin(\beta'-\beta)\pi}, & \alpha_{\beta'}=-\,\dfrac{\sin(\alpha+\beta+\gamma)\pi}{\sin(\beta'-\beta)\pi},\\[2.5ex]
\alpha'_{\beta}=\dfrac{\sin(\alpha'+\beta'+\gamma)\pi}{\sin(\beta'-\beta)\pi}, & \alpha'_{\beta'}=-\,\dfrac{\sin(\alpha'+\beta+\gamma')\pi}{\sin(\beta'-\beta)\pi},\\[4ex]
\alpha_{\gamma}=\dfrac{\sin(\alpha+\beta'+\gamma')\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha'+\gamma)\pi i}, & \alpha_{\gamma'}=-\,\dfrac{\sin(\alpha+\beta+\gamma)\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha'+\gamma')\pi i},\\[2.5ex]
\alpha'_{\gamma}=\dfrac{\sin(\alpha'+\beta+\gamma')\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha+\gamma)\pi i}, & \alpha'_{\gamma'}=-\,\dfrac{\sin(\alpha'+\beta'+\gamma)\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha+\gamma')\pi i}.
\end{array}
\]

(2) (Zu Seite 81.) Man erhält, wenn man zur Abkürzung
\[
S=s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}
\]
\noindent setzt, von constanten Factoren abgesehen,
\[
P^{\alpha}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{0}^{1}S\,ds,\ \ P^{\beta}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{0}^{\frac{1}{x}}S\,ds,\ \ P^{\gamma}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{-\infty}^{0}S\,ds
\]
\[
P^{\alpha'}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{\frac{1}{x}}^{\infty}S\,ds,\ \ P^{\beta'}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{1}^{\infty}S\,ds,\ \ P^{\gamma'}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{1}^{\frac{1}{x}}S\,ds.
\]

In jedem dieser Integrale kann die Bedeutung der mehrwerthigen Function \(S\) in beliebiger Weise festgelegt werden. Verfügt man in bestimmter Weise darüber, so erhält man zur Bestimmung constanter Factoren
\[
\begin{array}{l@{\quad}l@{\;\;}l}
\bigl(P^{\alpha}\,x^{-\alpha}\bigr)_{0} & = & \dfrac{\varPi(-\alpha'-\beta'-\gamma')\;\varPi(-\alpha'-\beta-\gamma)}{\varPi(\alpha-\alpha')}\\[2.5ex]
\bigl(P^{\alpha'}x^{-\alpha'}\bigr)_{0} & =- & \dfrac{\varPi(-\alpha-\beta-\gamma')\;\varPi(-\alpha-\beta'-\gamma)}{\varPi(\alpha'-\alpha)}\,e^{\pi i(\gamma-\gamma')}\\[2.5ex]
\bigl(P^{\beta}\,x^{\beta}\bigr)_{\infty} & = & \dfrac{\varPi(-\alpha'-\beta'-\gamma')\;\varPi(-\alpha-\beta'-\gamma)}{\varPi(\beta-\beta')}\,e^{\pi i\gamma}\\[2.5ex]
\bigl(P^{\beta'}\,x^{\beta'}\bigr)_{\infty} & = & \dfrac{\varPi(-\alpha-\beta-\gamma')\;\varPi(-\alpha'-\beta-\gamma)}{\varPi(\beta'-\beta)}\,e^{-\pi i\gamma'}\\[2.5ex]
\bigl(P^{\gamma}\,(1-x)^{-\gamma}\bigr)_{1} & = & \dfrac{\varPi(-\alpha'-\beta'-\gamma')\;\varPi(-\alpha-\beta-\gamma')}{\varPi(\gamma-\gamma')}\,e^{-\pi i(\alpha'+\beta'+\gamma')}\\[2.5ex]
\bigl(P^{\gamma'}(1-x)^{-\gamma'}\bigr)_{1} & = & \dfrac{\varPi(-\alpha-\beta'-\gamma)\;\varPi(-\alpha'-\beta-\gamma)}{\varPi(\gamma'-\gamma)}\,e^{\pi i(\alpha'+\beta+\gamma)}.
\end{array}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0103}{IV-Notes}{87}\WHead{R}{87}{Anmerkungen zur Abhandlung IV.}}%
\Folio{R-0103}{Works\enspace / \enspace IV, notes}{rie-contents}{\PrintNumber{R-0103}{87}}%
Auch diese Formeln finden sich in Riemann's Papieren an verschiedenen Stellen.

Man kann die Constanten \(\alpha_{\beta}\) \Wdots{3} auch auf folgendem Wege bestimmen. Nimmt man die Function \(S\) in dem Viereck \(0\), \(\infty\) \(1\), \(\frac{1}{x}\) der nebenstehenden Figur an, so können die Zweige \(P^{\alpha}\), \(P^{\alpha'}\), \(P^{\beta}\), \(P^{\beta'}\), \(P^{\gamma}\), \(P^{\gamma'}\) durch die in der Figur durch die Pfeile angedeuteten Integrationen definirt werden. Man liest dann unmittelbar aus der Figur die Relationen ab
\[
\begin{array}{r@{\;=\;}l@{\;=\;}l}
P^{\alpha} & P^{\beta}-P^{\gamma'} & -\,P^{\beta'}-P^{\gamma}\\
P^{\alpha'} & -\,P^{\beta}-P^{\gamma} & P^{\beta'}-P^{\gamma'},
\end{array}
\]
\noindent die zusammen mit den Formeln (3) auf S. 73 zur Bestimmung der Coefficienten \(\alpha_{\beta}\), \(\alpha_{\beta'}\), \(\alpha'_{\beta}\), \(\alpha'_{\beta'}\), \(a_{\gamma}\Sic{14}\), \(\alpha_{\gamma'}\), \(\alpha'_{\gamma}\), \(\alpha'_{\gamma'}\) ausreichen.

\begin{center}
{\setlength{\unitlength}{.2mm}%
\begin{picture}(240,172)(-20,-16)
\put(0,78){\line(100,64){100}}
\put(100,142){\line(100,-64){100}}
\put(0,78){\line(100,-78){100}}
\put(100,0){\line(100,78){100}}
\put(100,0){\line(0,1){142}}
\put(0,78){\line(1,0){200}}
\put(76,121){\vector(-100,-64){26}}
\put(123,119){\vector(100,-64){28}}
\put(153,83){\vector(-1,0){33}}
\put(104,23){\vector(0,1){30}}
\put(35,56){\vector(100,-78){26}}
\put(133,33){\vector(100,78){28}}
\put(40,116){\makebox(0,0){$\beta'$}}
\put(161,115){\makebox(0,0){$\gamma'$}}
\put(140,69){\makebox(0,0){$\alpha'$}}
\put(90,39){\makebox(0,0){$\alpha$}}
\put(38,35){\makebox(0,0){$\gamma$}}
\put(161,37){\makebox(0,0){$\beta$}}
\put(97,146){\makebox(0,0)[b]{\textit{1}}}
\put(-11,78){\makebox(0,0){$\infty$}}
\put(204,77){\makebox(0,0)[l]{$\frac{\mathit{1}}{x}$}}
\put(97,-9){\makebox(0,0){\textit{0}}}
\end{picture}}
\end{center}

(3) (Zu Seite 82.) Einen Integrationsweg, der in allen Fällen statthaft ist, erhält man nach Pochhammer (Math. Annalen Bd. 35) durch einen Doppelumlauf um zwei Verzweigungspunkte, wie ihn die Figur zeigt. Ist die Integration bis \(a\) und \(b\) gestattet, so kann dieser Integrationsweg so zusammengezogen werden, dass er aus vier zwischen \(a\) und \(b\) verlaufenden Linien besteht. Bezeichnet man mit \(P\) das Integral über eine dieser Linien, so ist das über den Doppelumlauf erstreckte Integral
\[
\bigl(1-e^{2\alpha\pi i}\bigr)\,\bigl(1-e^{-2\beta\pi i}\bigr)\,P\,.
\]

\begin{center}
{\setlength{\unitlength}{.24mm}%
\begin{picture}(180,108)(-6,-6)
\qbezier(86,44)(64,14)(42,12)
\qbezier(42,12)(20,10)(8,25)
\qbezier(8,25)(-4,40)(3,66)
\qbezier(3,66)(10,92)(46,96)
\qbezier(46,96)(83,100)(120,96)
\qbezier(120,96)(156,92)(164,66)
\qbezier(164,66)(172,40)(161,19)
\qbezier(161,19)(150,-2)(130,4)
\qbezier(130,4)(110,10)(86,44)
\qbezier(86,44)(64,70)(44,69)
\qbezier(44,69)(24,68)(19,54)
\qbezier(19,54)(14,40)(21,32)
\qbezier(21,32)(28,24)(42,26)
\qbezier(42,26)(56,28)(86,44)
\qbezier(86,44)(108,70)(128,69)
\qbezier(128,69)(148,68)(153,54)
\qbezier(153,54)(158,40)(151,32)
\qbezier(151,32)(144,24)(130,26)
\qbezier(130,26)(116,28)(86,44)
\multiput(33,42)(6,0){18}{\line(1,0){3}}
\put(30,42){\makebox(0,0){$\scriptstyle\times$}}
\put(139,42){\makebox(0,0){$\scriptstyle\times$}}
\put(31,51){\makebox(0,0){$a$}}
\put(137,51){\makebox(0,0){$b$}}
\put(70,91){\vector(1,0){20}}
\put(64,14){\vector(1,0){20}}
\put(98,42){\vector(-1,1){9}}
\put(98,48){\vector(-1,-1){9}}
\end{picture}}
\end{center}

F. Klein hat diesen Darstellungen der P-functionen durch Einführung homogener Variablen eine noch elegantere Fassung gegeben. (Math. Annalen Bd. 38.)

(4) (Zu Seite 82.) Nach der Ergänzung, die Dirichlet seinem Convergenzbeweis der Fourier'schen Reihe in dem Zusatz zu der Abhandlung über Kugelfunctionen gegeben hat (Crelle's Journal Bd. 4, Dove's Repertorium Bd. I, Crelle's Journal Bd. 17, Dirichlet's Werke S. 117, 133, 305) kann eine periodische Function eines reellen Argumentes, die in einem Punkt von niedrigerer als der ersten Ordnung unendlich wird, in eine Fourier'sche Reihe entwickelt werden. Wendet man diesen Satz an auf die Werthe, die eine in eine hypergeometrische Reihe entwickelbare P-Function auf dem Einheitskreis hat, so ergiebt sich eine Reihe, die von der nicht verschieden sein kann, die man erhält, wenn man in der hypergeometrischen Reihe den Modul (absoluten Werth) von \(x=1\) setzt.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0104,level=1]{VI. Theory of Abelian functions}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0104}{VI}{88}\WHead{N}{}{}}%
\Folio{R-0104}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0104}{88}}%
\begin{center}
{\Large VI.}

\medskip
{\large Theorie der \textls{Abel}'schen Functionen.}

\smallskip
{\small (Aus Borchardt's Journal für reine und angewandte Mathematik, Bd.~54. 1857.)}
\end{center}

\begin{center}
\RDest{hist-2425}\textbf{I. Allgemeine Voraussetzungen und Hülfsmittel für die Untersuchung\\ von Functionen unbeschränkt veränderlicher Grössen.}
\end{center}

Die Absicht, den Lesern des Journals für Mathematik Untersuchungen über verschiedene Transcendenten, insbesondere auch über \textls{Abel}'sche Functionen vorzulegen, macht es mir wünschenswerth, um Wiederholungen zu vermeiden, eine Zusammenstellung der allgemeinen Voraussetzungen, von denen ich bei ihrer Behandlung ausgehen werde, in einem besonderen Aufsatze voraufzuschicken.

Für die unabhängig veränderliche Grösse setze ich stets die jetzt allgemein bekannte \textls{Gauss}'sche geometrische Repräsentation voraus, nach welcher eine complexe Grösse \(z = x + yi\) vertreten wird durch einen Punkt einer unendlichen Ebene, dessen rechtwinklige Coordinaten \(x\), \(y\) sind; ich werde dabei die complexen Grössen und die sie repräsentirenden Punkte durch dieselben Buchstaben bezeichnen. Als Function von \(x + yi\) betrachte ich jede Grösse \(w\), die sich mit ihr der Gleichung
\[
i\,\frac{\partial w}{\partial x} = \frac{\partial w}{\partial y}
\]
gemäss ändert, ohne einen Ausdruck von \(w\) durch \(x\) und \(y\) vorauszusetzen. Aus dieser Differentialgleichung folgt nach einem bekannten Satze, dass die Grösse \(w\) durch eine nach ganzen Potenzen von \(z - a\) fortschreitende Reihe von der Form \(\Wsum\limits_{n=0}^{n=\infty} a_n\,(z - a)^n\) darstellbar ist, sobald sie in der Umgebung von \(a\) allenthalben \textit{einen} bestimmten mit \(z\) stetig sich ändernden Werth hat, und dass diese Darstellbarkeit stattfindet bis zu einem Abstande von \(a\) oder Modul von \(z - a\), für welchen eine Unstetigkeit eintritt. Es ergiebt sich aber aus den Betrachtungen, welche der Methode der unbestimmten Coefficienten zu Grunde liegen, dass%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0105}{VI}{89}\WHead{R}{89}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0105}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0105}{89}}%
die Coefficienten \(a_n\) völlig bestimmt sind, wenn \(w\) in einer endlichen übrigens beliebig kleinen von \(a\) ausgehenden Linie gegeben ist.

Beide Ueberlegungen verbindend, wird man sich leicht von der Richtigkeit des Satzes überzeugen:

\textit{Eine Function von \(x + yi\), die in einem Theile der \((x, y)\)-Ebene gegeben ist, kann darüber hinaus nur auf Eine Weise stetig fortgesetzt werden.}

Man denke sich nun die zu untersuchende Function nicht durch irgend welche \(z\) enthaltende analytische Ausdrücke oder Gleichungen bestimmt, sondern dadurch, dass der Werth der Function in einem beliebig begrenzten Theile der \(z\)-Ebene gegeben ist und sie von dort aus stetig (der partiellen Differentialgleichung
\[
i\,\frac{\partial w}{\partial x} = \frac{\partial w}{\partial y}
\]
gemäss) fortgesetzt wird. Diese Fortsetzung ist nach den obigen Sätzen eine völlig bestimmte, vorausgesetzt, dass sie nicht in blossen Linien geschieht, wobei eine partielle Differentialgleichung nicht zur Anwendung kommen könnte, sondern durch Flächenstreifen von endlicher Breite. Je nach der Beschaffenheit der fortzusetzenden Function wird nun entweder die Function für denselben Werth von \(z\) immer wieder denselben Werth annehmen, auf welchem Wege auch die Fortsetzung geschehen sein möge, oder nicht. Im ersteren Falle nenne ich sie \textit{einwerthig}, sie bildet dann eine für jeden Werth von \(z\) völlig bestimmte und nicht längs einer Linie unstetige Function. Im letzteren Falle, wo sie \textit{mehrwerthig} heissen soll, hat man, um ihren Verlauf aufzufassen, vor Allem seine Aufmerksamkeit auf gewisse Punkte der \(z\)-Ebene zu richten, um welche herum sich die Function in eine andere fortsetzt. Ein solcher Punkt ist z.~B. bei der Function \(\log (z - a)\) der Punkt \(a\). Denkt man sich von diesem Punkte \(a\) aus eine beliebige Linie gezogen, so wird man in der Umgebung von \(a\) den Werth der Function so wählen können, dass sie sich ausser dieser Linie überall stetig ändert; zu beiden Seiten dieser Linie nimmt sie aber dann verschiedene Werthe an, auf der negativen\WMark{*)}\PrintNote{R-0105-1}{89}{\WMark{*)}\, Im Anschlusse an die von \textls{Gauss} vorgeschlagene Benennung positiv laterale Einheit für \(+\, i\) werde ich als positive Seitenrichtung zu einer gegebenen Richtung diejenige bezeichnen, welche zu ihr ebenso liegt, wie \(+\, i\) zu 1.} einen um \(2\pi i\) grösseren, als auf der positiven. Die Fortsetzung der Function von einer Seite dieser Linie aus, z.~B. von der negativen, über sie hinüber in das jenseitige Gebiet giebt dann offenbar eine von der dort schon vorhandenen verschiedene Function und zwar im hier betrachteten Falle eine allenthalben um \(2\pi i\) grössere.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0106}{VI}{90}\WHead{L}{90}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0106}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0106}{90}}%
Zur bequemeren Bezeichnung dieser Verhältnisse sollen die verschiedenen Fortsetzungen \textit{einer} Function für denselben Theil der \(z\)-Ebene \textit{Zweige} dieser Function genannt werden und ein Punkt, um welchen sich ein Zweig einer Function in einen andern fortsetzt, eine \textit{Verzweigungsstelle} dieser Function; wo keine Verzweigung stattfindet, heisst die Function \textit{einändrig} oder \textit{monodrom}.

Ein Zweig einer Function von mehreren unabhängig veränderlichen Grössen, \(z\), \(s\), \(t\), \Wdots{3} ist \textit{einändrig} in der Umgebung eines bestimmten Werthensystems \(z = a\), \(s = b\), \(t = c\), \Wdots{3}, wenn allen Werthencombinationen bis zu einem endlichen Abstande von demselben (oder bis zu einer bestimmten endlichen Grösse der Moduln von \(z - a\), \(s - b\), \(t - c\), \Wdots{3}) ein bestimmter mit den veränderlichen Grössen stetig sich ändernder Werth dieses Zweiges der Function entspricht. Eine Verzweigungsstelle oder eine Stelle, um welche sich ein Zweig in einen andern fortsetzt, wird bei einer Function von mehreren Veränderlichen durch sämmtliche einer Gleichung zwischen ihnen genügende Werthe der unabhängig veränderlichen Grössen gebildet.

Nach einem oben angeführten bekannten Satze ist die Einändrigkeit einer Function identisch mit ihrer Entwickelbarkeit, ihre Verzweigung mit ihrer Nichtentwickelbarkeit nach ganzen positiven oder negativen Potenzen der Aenderungen der veränderlichen Grössen. Es scheint aber nicht zweckmässig, jene von ihrer Darstellungsweise unabhängigen Eigenschaften durch diese an eine bestimmte Form ihres Ausdrucks geknüpften Merkmale auszudrücken.

Für manche Untersuchungen, namentlich für die Untersuchung algebraischer und \textls{Abel}'scher Functionen ist es vortheilhaft, die Verzweigungsart einer mehrwerthigen Function in folgender Weise geometrisch darzustellen. Man denke sich in der \((x, y)\)-Ebene eine andere mit ihr zusammenfallende Fläche (oder auf der Ebene einen unendlich dünnen Körper) ausgebreitet, welche sich so weit und nur so weit erstreckt, als die Function gegeben ist. Bei Fortsetzung dieser Function wird also diese Fläche ebenfalls weiter ausgedehnt werden. In einem Theile der Ebene, für welchen zwei oder mehrere Fortsetzungen der Function vorhanden sind, wird die Fläche doppelt oder mehrfach sein; sie wird dort aus zwei oder mehreren Blättern bestehen, deren jedes einen Zweig der Function vertritt. Um einen Verzweigungspunkt der Function herum wird sich ein Blatt der Fläche in ein anderes fortsetzen, so dass in der Umgebung eines solchen Punktes die Fläche als eine Schraubenfläche mit einer in diesem Punkte auf der \((x, y)\)-Ebene senkrechten Axe und unendlich kleiner Höhe des Schraubenganges betrachtet werden kann. Wenn die Function nach mehreren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0107}{VI}{91}\WHead{R}{91}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0107}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0107}{91}}%
Umläufen des \(z\) um den Verzweigungswerth ihren vorigen Werth wieder erhält (wie z.~B. \((z - a)^{\frac{m}{n}}\), wenn \(m\), \(n\) relative Primzahlen sind, nach \(n\) Umläufen von \(z\) um \(a\)), muss man dann freilich annehmen, dass sich das oberste Blatt der Fläche durch die übrigen hindurch in das unterste fortsetzt.

Die mehrwerthige Function hat für jeden Punkt einer solchen ihre Verzweigungsart darstellenden Fläche nur \textit{einen} bestimmten Werth und kann daher als eine völlig bestimmte Function des Orts in dieser Fläche angesehen werden.

\begin{center}
\RDest{hist-2473}\textbf{2. Lehrsätze aus der analysis situs für die Theorie der Integrale\\ von zweigliedrigen vollständigen Differentialien.}
\end{center}

Bei der Untersuchung der Functionen, welche aus der Integration vollständiger Differentialien entstehen, sind einige der analysis situs angehörige Sätze fast unentbehrlich. Mit diesem von \textls{Leibnitz}, wenn auch vielleicht nicht ganz in derselben Bedeutung, gebrauchten Namen darf wohl ein Theil der Lehre von den stetigen Grössen bezeichnet werden, welcher die Grössen nicht als unabhängig von der Lage existirend und durch einander messbar betrachtet, sondern von den Massverhältnissen ganz absehend, nur ihre Orts- und Gebietsverhältnisse der Untersuchung unterwirft. Indem ich eine von Massverhältnissen ganz abstrahirende Behandlung dieses Gegenstandes mir vorbehalte, werde ich hier nur die bei der Integration zweigliedriger vollständiger Differentialien nöthigen Sätze in einem geometrischen Gewande darstellen.

Es sei eine in der \((x, y)\)-Ebene einfach oder mehrfach ausgebreitete Fläche \(T\) gegeben\WMark{*)}\PrintNote{R-0107-1}{91}{\WMark{*)}\, Man sehe die vorhergehende Abhandlung S.~90.} und \(X\), \(Y\) seien solche stetige Functionen des Orts in dieser Fläche, dass in ihr allenthalben \(Xdx + Ydy\) ein vollständiges Differential, also
\[
\frac{\partial X}{\partial y} - \frac{\partial Y}{\partial x} = 0
\]
ist. Bekanntlich ist dann
\[
\int (Xdx + Ydy),
\]
um einen Theil der Fläche \(T\) positiv oder negativ herum --- d.~h. durch die ganze Begrenzung entweder allenthalben nach der positiven%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0108}{VI}{92}\WHead{L}{92}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0108}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0108}{92}}%
oder allenthalben nach der negativen Seite gegen die Richtung von Innen nach Aussen (siehe die Anmerkung Seite 89 der vorhergehenden Abhandlung) --- erstreckt, \(= 0\), da dies Integral dem über diesen Theil ausgedehnten Flächenintegrale
\[\int\left(\frac{\partial Y}{\partial x} - \frac{\partial X}{\partial y}\right) dT\]
identisch im ersteren Falle gleich, im zweiten entgegengesetzt ist. Das Integral
\[\int (Xdx + Ydy)\]
hat daher, zwischen zwei festen Punkten auf zwei verschiedenen Wegen erstreckt, denselben Werth, wenn diese beiden Wege zusammengenommen die ganze Begrenzung eines Theils der Fläche \(T\) bilden. Wenn also jede im Innern von \(T\) in sich zurücklaufende Curve die ganze Begrenzung eines Theils von \(T\) bildet, so hat das Integral von einem festen Anfangspunkte bis zu einem und demselben Endpunkte erstreckt immer denselben Werth und ist eine von dem Wege der Integration unabhängige allenthalben in \(T\) stetige Function von der Lage des Endpunkts. Dies veranlasst zu einer Unterscheidung der Flächen in einfach zusammenhängende, in welchen jede geschlossene Curve einen Theil der Fläche vollständig begrenzt --- wie z.~B. ein Kreis ---, und mehrfach zusammenhängende, für welche dies nicht stattfindet, --- wie z.~B. eine durch zwei concentrische Kreise begrenzte Ringfläche. Eine mehrfach zusammenhängende Fläche lässt sich durch Zerschneidung in eine einfach zusammenhängende verwandeln (s. die durch Zeichnungen erläuterten Beispiele am Schluss dieser Abhandlung). Da diese Operation wichtige Dienste bei der Untersuchung der Integrale algebraischer Functionen leistet, so sollen die darauf bezüglichen Sätze kurz zusammengestellt werden; sie gelten für beliebig im Raume liegende Flächen.

Wenn in einer Fläche \(F\) zwei Curvensysteme \(a\) und \(b\) zusammengenommen einen Theil dieser Fläche vollständig begrenzen, so bildet jedes andere Curvensystem, das mit \(a\) zusammen einen Theil von \(F\) vollständig begrenzt, auch mit \(b\) die ganze Begrenzung eines Flächentheils, der aus den beiden ersteren Flächentheilen längs \(a\) (durch Addition oder Subtraction, jenachdem sie auf entgegengesetzter oder auf gleicher Seite von \(a\) liegen) zusammengesetzt ist. Beide Curvensysteme leisten daher für völlige Begrenzung eines Theils von \(F\) dasselbe und können für die Erfüllung dieser Forderung einander ersetzen. \WMark{(\textsuperscript{1})}

\textit{Wenn in einer Fläche \(F\) sich \(n\) geschlossene Curven \(a_{1}, a_{2}, \Wdots{3}, a_{n}\) ziehen lassen, welche weder für sich noch mit einander einen Theil dieser}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0109}{VI}{93}\WHead{R}{93}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0109}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0109}{93}}%
\textit{Fläche \(F\) vollständig begrenzen, mit deren Zuziehung aber jede andere geschlossene Curve die vollständige Begrenzung eines Theils der Fläche \(F\) bilden kann, so heisst die Fläche eine \((n + 1)\)\,fach zusammenhängende.}

Dieser Charakter der Fläche ist unabhängig von der Wahl des Curvensystems \(a_{1}, a_{2}, \Wdots{3}, a_{n}\), da je \(n\) andere geschlossene Curven \(b_{1}, b_{2}, \Wdots{3}\; b_{n}\), welche zu völliger Begrenzung eines Theils dieser Fläche nicht ausreichen, ebenfalls mit jeder andern geschlossenen Curve zusammengenommen einen Theil von \(F\) völlig begrenzen.

In der That, da \(b_{1}\) mit Linien \(a\) zusammengenommen einen Theil von \(F\) vollständig begrenzt, so kann eine dieser Curven \(a\) durch \(b_{1}\) und die übrigen Curven \(a\) ersetzt werden. Es ist daher mit \(b_{1}\) und diesen \(n - 1\) Curven \(a\) jede andere Curve, und folglich auch \(b_{2}\), zu völliger Begrenzung eines Theils von \(F\) ausreichend, und es kann eine dieser \(n - 1\) Curven \(a\) durch \(b_{1}\), \(b_{2}\) und die übrigen \(n - 2\) Curven \(a\) ersetzt werden. Dieses Verfahren kann offenbar, wenn, wie vorausgesetzt, die Curven \(b\) zu vollständiger Begrenzung eines Theils von \(F\) nicht ausreichen, so lange fortgesetzt werden, bis sämmtliche \(a\) durch die \(b\) ersetzt worden sind.

\textit{Eine \((n + 1)\)\,fach zusammenhängende Fläche \(F\) kann durch einen Querschnitt --- d.~h. eine von einem Begrenzungspunkte durch das Innere bis zu einem Begrenzungspunkte geführte Schnittlinie --- in eine \(n\)\,fach zusammenhängende \(F'\) verwandelt werden. Es gelten dabei die durch die Zerschneidung entstehenden Begrenzungstheile schon während der weiteren Zerschneidung als Begrenzung, so dass ein Querschnitt keinen Punkt mehrfach durchschneiden, aber in einem seiner früheren Punkte enden kann.}

Da die Linien \(a_{1}, a_{2}, \Wdots{3}, a_{n}\) zu völliger Begrenzung eines Theils von \(F\) nicht ausreichen, so muss, wenn man sich \(F\) durch diese Linien zerschnitten denkt, sowohl das auf der rechten, als das auf der linken Seite von \(a_{n}\) anliegende Flächenstück noch andere von den Linien \(a\) verschiedene und also zur Begrenzung von \(F\) gehörige Begrenzungstheile enthalten. Man kann daher von einem Punkte von \(a_{n}\) sowohl in dem einen, als in dem andern dieser Flächenstücke eine die Curven \(a\) nicht schneidende Linie bis zur Begrenzung von \(F\) ziehen. Diese beiden Linien \(q'\) und \(q''\) zusammengenommen bilden alsdann einen Querschnitt \(q\) der Fläche \(F\), welcher das Verlangte leistet.

In der That sind in der durch diesen Querschnitt aus \(F\) entstehenden Fläche \(F'\) die Linien \(a_{1}, a_{2}, \Wdots{3}, a_{n-1}\) im Innern von \(F'\) verlaufende geschlossene Curven, welche zur Begrenzung eines Theils von \(F\), also auch von \(F'\) nicht hinreichen. Jede andere im Innern von \(F'\) verlaufende geschlossene Curve \(l\) aber bildet mit ihnen die ganze Begrenzung eines Theils von \(F'\). Denn die Linie \(l\) bildet mit einem%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0110}{VI}{94}\WHead{L}{94}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0110}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0110}{94}}%
Complex aus den Linien \(a_{1}, a_{2}, \Wdots{3}, a_{n}\) die ganze Begrenzung eines Theils \(f\) von \(F\). Es lässt sich aber zeigen, dass in der Begrenzung desselben \(a_{n}\) nicht vorkommen kann; denn dann würde, je nachdem \(f\) auf der linken oder rechten Seite von \(a_{n}\) läge, \(q'\) oder \(q''\) aus dem Innern von \(f\) nach einem Begrenzungspunkte von \(F\), also nach einem ausserhalb \(f\) gelegenen Punkte, führen und also die Begrenzung von \(f\) schneiden müssen gegen die Voraussetzung, dass \(l\) sowohl als die Linien \(a\), den Durchschnittspunkt von \(a_{n}\) und \(q\) ausgenommen, stets im Innern von \(F'\) bleiben.

Die Fläche \(F'\), in welche \(F\) durch den Querschnitt \(q\) zerfällt, ist demnach, wie verlangt, eine \(n\)\,fach zusammenhängende.

Es soll jetzt bewiesen werden, dass die Fläche \(F\) durch jeden Querschnitt \(p\), welcher sie nicht in getrennte Stücke zerfällt, in eine \(n\)\,fach zusammenhängende \(F'\) verwandelt wird. Wenn die zu beiden Seiten des Querschnitts \(p\) angrenzenden Flächentheile zusammenhängen, so lässt sich eine Linie \(b\) von der einen Seite desselben durch das Innere von \(F'\) auf die andere Seite zum Anfangspunkte zurück ziehen. Diese Linie \(b\) bildet eine im Innern von \(F\) in sich zurücklaufende Linie, welche, da der Querschnitt von ihr aus nach beiden Seiten zu einem Begrenzungspunkte führt, von keinem der beiden Flächenstücke, in welche sie \(F\) zerschneidet, die ganze Begrenzung bildet. Man kann daher eine der Curven \(a\) durch die Curve \(b\) und jede der übrigen \(n - 1\) Curven \(a\) durch eine im Innern von \(F'\) verlaufende Curve und wenn nöthig die Curve \(b\) ersetzen, worauf der Beweis, dass \(F'\) \(n\)\,fach zusammenhängend ist, durch dieselben Schlüsse, wie vorhin, geführt werden kann.

\textit{Eine \((n + 1)\)\,fach zusammenhängende Fläche wird daher durch jeden sie nicht in Stücke zerschneidenden Querschnitt in eine \(n\)\,fach zusammenhängende verwandelt.}

Die durch einen Querschnitt entstandene Fläche kann durch einen neuen Querschnitt weiter zerlegt werden, und bei \(n\)\,maliger Wiederholung dieser Operation wird eine \((n + 1)\)\,fach zusammenhängende Fläche durch \(n\) nach einander gemachte sie nicht zerstückelnde Querschnitte in eine einfach zusammenhängende verwandelt.

Um diese Betrachtungen auf eine Fläche ohne Begrenzung, eine geschlossene Fläche, anwendbar zu machen, muss diese durch Ausscheidung eines beliebigen Punktes in eine begrenzte verwandelt werden, so dass die erste Zerlegung durch diesen Punkt und einen in ihm anfangenden und endenden Querschnitt, also durch eine geschlossene Curve, geschieht. Die Oberfläche eines Ringes z.~B., welche eine%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0111}{VI}{95}\WHead{R}{95}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0111}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0111}{95}}%
dreifach zusammenhängende ist, wird durch eine geschlossene Curve und einen Querschnitt in eine einfach zusammenhängende verwandelt.

Auf das im Eingange betrachtete Integral des vollständigen Differentials \(Xdx + Ydy\) wird nun die eben behandelte Zerschneidung der mehrfach zusammenhängenden Flächen in einfach zusammenhängende, wie folgt, angewandt. Ist die die \((x, y)\)-Ebene bedeckende Fläche \(T\), in welcher \(X, Y\) allenthalben stetige der Gleichung
\[\frac{\partial X}{\partial y} - \frac{\partial Y}{\partial x} = 0\]
genügende Functionen des Orts sind, \(n\Sic{15}\)fach zusammenhängend, so wird sie durch \(n\) Querschnitte in eine einfach zusammenhängende \(T'\) zerschnitten. Die Integration von \(Xdx + Ydy\) von einem festen Anfangspunkte aus durch Curven im Innern von \(T'\) liefert dann einen nur von der Lage des Endpunkts abhängigen Werth, welcher als Function von dessen Coordinaten betrachtet werden kann. Substituirt man für die Coordinaten die Grössen \(x, y\), so erhält man eine Function
\[z = \int (Xdx + Ydy)\]
von \(x, y\), welche für jeden Punkt von \(T'\) völlig bestimmt ist und sich innerhalb \(T'\) allenthalben stetig, beim Ueberschreiten eines Querschnitts aber, allgemein zu reden, um eine endliche von einem Knotenpunkte des Schnittnetzes zum andern constante Grösse ändert. Die Aenderungen beim Ueberschreiten der Querschnitte sind von einer der Zahl der Querschnitte gleichen Anzahl von einander unabhängiger Grössen abhängig; denn wenn man das Schnittsystem rückwärts, --- die späteren Theile zuerst ---, durchläuft, so ist diese Aenderung überall bestimmt, wenn ihr Werth beim Beginn jedes Querschnitts gegeben wird; letztere Werthe aber sind von einander unabhängig.

Um das, was oben (S.~92, 93) unter einer \(n\)fach zusammenhängenden Fläche verstanden wird, anschaulicher zu machen, folgen in den nachstehenden Zeichnungen Beispiele von einfach, zweifach und dreifach zusammenhängenden Flächen.

\begin{center}\small\textbf{\textls{Einfach zusammenhängende Fläche.}}\end{center}

\noindent\begin{minipage}[c]{.44\linewidth}
\hspace*{1.5em}Sie wird durch jeden Querschnitt in getrennte Stücke zerfällt, und es bildet in ihr jede geschlossene Curve die ganze Begrenzung eines Theils der Fläche.
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\setlength{\unitlength}{.65mm}
\begin{picture}(96,60)
\multiput(0,1)(0,2){4}{\line(1,0){96}}
\put(0,9){\line(1,0){36.97}}\put(59.03,9){\line(1,0){36.97}}
\put(0,11){\line(1,0){29.35}}\put(66.65,11){\line(1,0){29.35}}
\put(0,13){\line(1,0){24.51}}\put(71.49,13){\line(1,0){24.51}}
\put(0,15){\line(1,0){20.93}}\put(75.07,15){\line(1,0){20.93}}
\put(0,17){\line(1,0){18.15}}\put(77.85,17){\line(1,0){18.15}}
\put(0,19){\line(1,0){15.96}}\put(80.04,19){\line(1,0){15.96}}
\put(0,21){\line(1,0){14.24}}\put(81.76,21){\line(1,0){14.24}}
\put(0,23){\line(1,0){12.92}}\put(83.08,23){\line(1,0){12.92}}
\put(0,25){\line(1,0){11.97}}\put(84.03,25){\line(1,0){11.97}}
\put(0,27){\line(1,0){11.35}}\put(84.65,27){\line(1,0){11.35}}
\put(0,29){\line(1,0){11.04}}\put(84.96,29){\line(1,0){11.04}}
\put(0,31){\line(1,0){11.04}}\put(84.96,31){\line(1,0){11.04}}
\put(0,33){\line(1,0){11.35}}\put(84.65,33){\line(1,0){11.35}}
\put(0,35){\line(1,0){11.97}}\put(84.03,35){\line(1,0){11.97}}
\put(0,37){\line(1,0){12.92}}\put(83.08,37){\line(1,0){12.92}}
\put(0,39){\line(1,0){14.24}}\put(81.76,39){\line(1,0){14.24}}
\put(0,41){\line(1,0){15.96}}\put(80.04,41){\line(1,0){15.96}}
\put(0,43){\line(1,0){18.15}}\put(77.85,43){\line(1,0){18.15}}
\put(0,45){\line(1,0){20.93}}\put(75.07,45){\line(1,0){20.93}}
\put(0,47){\line(1,0){24.51}}\put(71.49,47){\line(1,0){24.51}}
\put(0,49){\line(1,0){29.35}}\put(66.65,49){\line(1,0){29.35}}
\put(0,51){\line(1,0){36.97}}\put(59.03,51){\line(1,0){36.97}}
\multiput(0,53)(0,2){4}{\line(1,0){96}}
\moveto(85,30)
\curveto(85,42.15)(68.44,52)(48,52)
\curveto(27.56,52)(11,42.15)(11,30)
\curveto(11,17.85)(27.56,8)(48,8)
\curveto(68.44,8)(85,17.85)(85,30)
\strokepath
\end{picture}
\end{minipage}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0112}{VI}{96}\WHead{L}{96}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0112}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0112}{96}}%
{\centering\small\textbf{\textls{Zweifach zusammenhängende Fläche.}}\par}

\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}
\setlength{\unitlength}{.01\linewidth}
\begin{picture}(100,57)
\moveto(0,0)\lineto(100,0)\lineto(100,57)\lineto(0,57)\closepath
\moveto(7,26)\curveto(7,40)(38,54)(60,54)\curveto(80,54)(97,47)(97,40)\curveto(97,28)(70,2)(40,2)\curveto(18,2)(7,12)(7,26)\closepath
\fillpath
\moveto(36.2,28.9)\curveto(36.2,34.9)(43,39.7)(51.4,39.7)\curveto(59.8,39.7)(66.6,34.9)(66.6,28.9)\curveto(66.6,22.9)(59.8,18.1)(51.4,18.1)\curveto(43,18.1)(36.2,22.9)(36.2,28.9)\closepath
\fillpath
\moveto(22,27)\curveto(22,40)(35,49)(48,49)\curveto(65,49)(84,44)(84,34)\curveto(84,22)(68,11)(52,11)\curveto(36,11)(22,16)(22,27)\closepath
\strokepath
\Line(64.5,34)(95.9,43.1)
\put(18,26){\makebox(0,0){\footnotesize$a$}}
\put(74,32.5){\makebox(0,0){\footnotesize$q$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[t]{.45\linewidth}\vspace{0pt}
\setlength{\parindent}{1.5em}Sie wird durch jeden sie nicht zerstückelnden Querschnitt \(q\) in eine einfach zusammenhängende zerschnitten. Mit Zuziehung der Curve \(a\) kann in ihr jede geschlossene Curve die ganze Begrenzung eines Theils der Fläche bilden.
\end{minipage}

\medskip
{\centering\small\textbf{\textls{Dreifach zusammenhängende Fläche.}}\par}

\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}
\setlength{\unitlength}{.01\linewidth}
\begin{picture}(100,57)
\moveto(0,0)\lineto(100,0)\lineto(100,57)\lineto(0,57)\closepath
\moveto(7,26)\curveto(7,42)(30,55)(55,55)\curveto(78,55)(95,50)(95,42)\curveto(95,28)(70,3.5)(42,3.5)\curveto(20,3.5)(7,12)(7,26)\closepath
\fillpath
\moveto(27.2,34.4)\curveto(30.24,33.96)(31.72,30.29)(30.5,26.2)\curveto(29.29,22.12)(25.84,19.16)(22.8,19.6)\curveto(19.76,20.04)(18.29,23.72)(19.5,27.8)\curveto(20.72,31.89)(24.16,34.84)(27.2,34.4)\closepath
\fillpath
\moveto(75.5,34)\curveto(74.95,37.97)(70.24,40.3)(65,39.2)\curveto(59.76,38.1)(55.95,33.97)(56.5,30)\curveto(57.05,26.03)(61.76,23.7)(67,24.8)\curveto(72.24,25.9)(76.05,30.03)(75.5,34)\closepath
\fillpath
\moveto(14,27)\curveto(14,38)(26,46.5)(36,46.5)\curveto(42,46.5)(44,38)(44,30)\curveto(44,20)(37,11)(30,11)\curveto(21,11)(14,18)(14,27)\closepath
\strokepath
\moveto(53.5,30.3)\curveto(53.5,39)(63,46.4)(73.9,46.4)\curveto(82,46.4)(88.4,42)(88.4,36.7)\curveto(88.4,28)(78,19.5)(68.5,19.5)\curveto(60,19.5)(53.5,24)(53.5,30.3)\closepath
\strokepath
\Line(26.5,33.8)(19,44.8)
\Line(74.5,36.5)(90.7,48.3)
\put(28.5,38.5){\makebox(0,0){\footnotesize$q_1$}}
\put(80,35.5){\makebox(0,0){\footnotesize$q_2$}}
\put(60,16.8){\makebox(0,0){\footnotesize$a_2$}}
\put(40,10.5){\makebox(0,0){\footnotesize$a_1$}}
\end{picture}

\vspace{4ex}
\begin{picture}(100,58)
\moveto(0,0)\lineto(100,0)\lineto(100,58)\lineto(0,58)\closepath
\moveto(2.4,32)\curveto(2.4,46)(14,57)(26,57)\curveto(38,57)(49,49)(56.1,43.3)\curveto(63,48.5)(70,52)(78,52)\curveto(89,52)(97,45)(97,34)\curveto(97,18)(76,1.5)(52,1.5)\curveto(24,1.5)(2.4,16)(2.4,32)\closepath
\fillpath
\moveto(44.9,33.2)\curveto(40,36.5)(34,39.3)(29.7,39.3)\curveto(25,39.3)(22.5,36)(22.5,32)\curveto(22.5,27.5)(26,25.4)(30.6,25.4)\curveto(35,25.4)(40,30)(44.9,33.2)\closepath
\fillpath
\moveto(64.2,36.1)\curveto(69,39)(74,41.2)(79.4,41.2)\curveto(85,41.2)(87.4,38.5)(87.4,34.5)\curveto(87.4,30.5)(85.5,27.8)(81.6,27.8)\curveto(76,27.8)(69,32)(64.2,36.1)\closepath
\fillpath
\moveto(53.5,27)\curveto(55.5,24.5)(59.4,23.5)(59.4,20.1)\curveto(59.4,16.5)(57.5,13.6)(54.8,13.6)\curveto(52,13.6)(50,16)(50,19)\curveto(50,22)(51.8,24.5)(53.5,27)\closepath
\fillpath
\Line(44.9,33.2)(56.1,43.3)
\Line(53.5,27)(64.2,36.1)
\multiput(44.9,33.2)(1.72,-1.24){5}{\Line(0,0)(0.86,-0.62)}
\multiput(56.1,43.3)(1.62,-1.44){5}{\Line(0,0)(0.81,-0.72)}
\moveto(12,36.1)\curveto(12,44)(19,50.8)(27.5,50.8)\curveto(37,50.8)(45.5,42.3)(50.5,38.3)
\strokepath
\multiput(50.5,38.3)(1.68,-1.34){5}{\Line(0,0)(0.84,-0.67)}
\moveto(58.9,31.6)\curveto(62,29)(66.6,25)(66.6,20.1)\curveto(66.6,13)(61,9.1)(54.3,9.1)\curveto(47,9.1)(41,10)(35.6,12)\curveto(29,14)(21,18.5)(16.3,23.8)\curveto(13,28)(12,32)(12,36.1)
\strokepath
\moveto(49.2,30.1)\lineto(60.2,39.7)\curveto(64.2,43.2)(71,46.8)(77.8,46.8)\curveto(86,46.8)(92.2,41)(92.2,34)\curveto(92.2,26)(86,18.5)(78.3,14.7)\curveto(70,9.5)(60,5.9)(51.6,5.9)\curveto(46,5.9)(44.1,10)(44.1,14.7)\curveto(44.1,21)(46.45,27.7)(49.2,30.1)\closepath
\strokepath
\Line(30.4,39)(33,56.1)
\Line(81.6,41)(84.2,51.2)
\put(35,43){\makebox(0,0){\footnotesize$q_1$}}
\put(86,42.5){\makebox(0,0){\footnotesize$q_2$}}
\put(47.9,33.4){\makebox(0,0){\scriptsize$\alpha$}}
\put(55.3,40.4){\makebox(0,0){\scriptsize$\beta$}}
\put(60.4,36.1){\makebox(0,0){\scriptsize$\gamma$}}
\put(54,30.4){\makebox(0,0){\scriptsize$\delta$}}
\put(18.5,17.5){\makebox(0,0){\footnotesize$a_1$}}
\put(74.5,8.6){\makebox(0,0){\footnotesize$a_2$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[t]{.45\linewidth}\vspace{0pt}
\setlength{\parindent}{1.5em}In dieser Fläche kann jede geschlossene Curve mit Zuziehung der Curven \(a_1\) und \(a_2\) die ganze Begrenzung eines Theils der Fläche bilden. Sie zerfällt durch jeden sie nicht zerstückelnden Querschnitt in eine zweifach zusammenhängende und durch zwei solche Querschnitte, \(q_1\) und \(q_2\), in eine einfach zusammenhängende.

In dem Theile \(\alpha\,\beta\,\gamma\,\delta\) der Ebene ist die Fläche doppelt. Der \(a_1\) enthaltende Arm der Fläche ist als unter dem andern fortgehend betrachtet und daher durch punktirte Linien angedeutet.
\end{minipage}

\bigskip
{\centering\RDest{hist-2681}\textbf{3. Bestimmung einer Function einer veränderlichen complexen Grösse durch Grenz- und Unstetigkeitsbedingungen.}\par}

Wenn in einer Ebene, in welcher die rechtwinkligen Coordinaten eines Punkts \(x\), \(y\) sind, der Werth einer Function von \(x+yi\) in einer endlichen Linie gegeben ist, so kann diese von dort aus nur auf eine Weise stetig fortgesetzt werden und ist also dadurch völlig bestimmt (siehe oben S.~89). Sie kann aber auch in dieser Linie nicht willkürlich angenommen werden, wenn sie von ihr aus einer stetigen Fortsetzung in die anstossenden Flächentheile nach beiden Seiten hin fähig%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0113}{VI}{97}\WHead{R}{97}{VI. Theorie der Abel’schen Functionen.}\WSig{\textsc{Riemann}’s gesammelte mathematische Werke.}{7}}%
\Folio{R-0113}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0113}{97}}%
sein soll, da sie durch ihren Verlauf in einem noch so kleinen endlichen Theile dieser Linie schon für den übrigen Theil bestimmt ist. Bei dieser Bestimmungsweise einer Function sind also die zu ihrer Bestimmung dienenden Bedingungen nicht von einander unabhängig.

Als Grundlage für die Untersuchung einer Transcendenten ist es vor allen Dingen nöthig, ein System zu ihrer Bestimmung hinreichender von einander unabhängiger Bedingungen aufzustellen. Hierzu kann in vielen Fällen, namentlich bei den Integralen algebraischer Functionen und ihren inversen Functionen, ein Princip dienen, welches \textls{Dirichlet} zur Lösung dieser Aufgabe für eine der \textls{Laplace}’schen partiellen Differentialgleichung genügende Function von drei Veränderlichen, --- wohl durch einen ähnlichen Gedanken von \textls{Gauss} veranlasst --- in seinen Vorlesungen über die dem umgekehrten Quadrat der Entfernung proportional wirkenden Kräfte seit einer Reihe von Jahren zu geben pflegt. Für diese Anwendung auf die Theorie von Transcendenten ist jedoch gerade ein Fall besonders wichtig, auf welchen dies Princip in seiner dortigen einfachsten Form nicht anwendbar ist, und welcher dort als von ganz untergeordneter Bedeutung unberücksichtigt bleiben kann. Dieser Fall ist der, wenn die Function an gewissen Stellen des Gebiets, wo sie zu bestimmen ist, vorgeschriebene Unstetigkeiten annehmen soll; was so zu verstehen ist, dass sie an jeder solchen Stelle der Bedingung unterworfen ist, unstetig zu werden, wie eine dort gegebene unstetige Function, oder sich nur um eine dort stetige Function von ihr zu unterscheiden. Ich werde hier das Princip in der für die beabsichtigte Anwendung erforderlichen Form darstellen und erlaube mir dabei in Betreff einiger Nebenuntersuchungen auf die in meiner Doctordissertation (Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse. Göttingen 1851) gegebene Darstellung desselben zu verweisen.

Man nehme an, dass eine die \((x, y)\)-Ebene einfach oder mehrfach bedeckende beliebig begrenzte Fläche \(T\) und in derselben zwei für jeden ihrer Punkte eindeutig bestimmte reelle Functionen von \(x\), \(y\), die Functionen \(\alpha\) und \(\beta\) gegeben seien, und bezeichne das durch die Fläche \(T\) ausgedehnte Integral
\[
\int\biggl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\biggr)\,dT
\]
\noindent durch \(\varOmega\,(\alpha)\); wobei die Functionen \(\alpha\) und \(\beta\) beliebige Unstetigkeiten besitzen können, wenn nur das Integral dadurch nicht unendlich wird. Es bleibt dann auch \(\varOmega\,(\alpha-\lambda)\) endlich, wenn \(\lambda\) allenthalben stetig ist und endliche Differentialquotienten hat. Wird diese stetige Function \(\lambda\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0114}{VI}{98}\WHead{L}{98}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0114}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0114}{98}}%
der Bedingung unterworfen, nur in einem unendlich kleinen Theile der Fläche \(T\) von einer unstetigen Function \(\gamma\) verschieden zu sein, so wird \(\varOmega\,(\alpha-\lambda)\) unendlich gross, wenn \(\gamma\) längs einer Linie unstetig ist oder in einem Punkte so unstetig ist, dass
\[
\int\biggl(\Bigl(\frac{\partial\gamma}{\partial x}\Bigr)^{2}+\Bigl(\frac{\partial\gamma}{\partial y}\Bigr)^{2}\biggr)\,dT
\]
\noindent unendlich wird (Meine Inaug. Diss. Art. 17); es bleibt aber \(\varOmega\,(\alpha-\lambda)\) endlich, wenn \(\gamma\) nur in einzelnen Punkten und nur so unstetig ist, dass
\[
\int\biggl(\Bigl(\frac{\partial\gamma}{\partial x}\Bigr)^{2}+\Bigl(\frac{\partial\gamma}{\partial y}\Bigr)^{2}\biggr)\,dT
\]
\noindent durch die Fläche \(T\) erstreckt endlich bleibt, wie z.\,B. wenn \(\gamma\) in der Umgebung eines Punktes im Abstande \(r\) von demselben \(=(-\log r)^{\varepsilon}\) und \(0<\varepsilon<\frac{1}{2}\) ist. Zur Abkürzung mögen hier die Functionen, in welche \(\lambda\) unbeschadet der Endlichkeit von \(\varOmega\,(\alpha-\lambda)\) übergehen kann, unstetig von der ersten Art, die Functionen, für welche dies nicht möglich ist, unstetig von der zweiten Art genannt werden. Denkt man sich nun in \(\varOmega\,(\alpha-\mu)\) für \(\mu\) alle stetigen oder von der ersten Art unstetigen Functionen gesetzt, welche an der Grenze verschwinden, so erhält dies Integral immer einen endlichen, aber seiner Natur nach nie einen negativen Werth, und es muss daher wenigstens einmal, für \(\alpha-\mu=u\), ein Minimumwerth eintreten, so dass \(\varOmega\) für jede Function \(\alpha-\mu\), die unendlich wenig von \(u\) verschieden ist, grösser als \(\varOmega\,(u)\) wird.

Bezeichnet daher \(\sigma\) eine beliebige stetige oder von erster Art unstetige Function des Orts in der Fläche \(T\), die an der Grenze allenthalben gleich 0 ist, und \(h\) eine von \(x\), \(y\) unabhängige Grösse, so muss \(\varOmega\,(u+h\sigma)\) sowohl für ein positives, als für ein negatives hinreichend kleines \(h\) grösser als \(\varOmega\,(u)\) werden, und daher in der Entwicklung dieses Ausdrucks nach Potenzen von \(h\) der Coefficient von \(h\) verschwinden. Ist dieser 0, so ist
\[
\varOmega\,(u+h\sigma)=\varOmega\,(u)+h^{2}\int\biggl(\Bigl(\frac{\partial\sigma}{\partial x}\Bigr)^{2}+\Bigl(\frac{\partial\sigma}{\partial y}\Bigr)^{2}\biggr)\,dT
\]
\noindent und folglich \(\varOmega\) immer ein Minimum. Das Minimum tritt nur für eine einzige Function \(u\) ein; denn fände auch ein Minimum für \(u+\sigma\) statt, so könnte \(\varOmega\,(u+\sigma)\) nicht \(>\varOmega\,(u)\) sein, weil sonst
\[
\varOmega\,(u+h\sigma)<\varOmega\,(u+\sigma)
\]
\noindent für \(h<1\) würde; also könnte \(\varOmega\,(u+\sigma)\) nicht kleiner als die anliegenden Werthe sein. Ist aber \(\varOmega\,(u+\sigma)=\varOmega\,(u)\), so muss \(\sigma\) constant, also da es in der Begrenzung 0 ist, überall 0 sein. Es wird daher%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0115}{VI}{99}\WHead{R}{99}{VI. Theorie der Abel’schen Functionen.}\WSig{}{7*}}%
\Folio{R-0115}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0115}{99}}%
nur für eine einzige Function \(u\) das Integral \(\varOmega\) ein Minimum und die Variation erster Ordnung oder das \(h\) proportionale Glied in \(\varOmega\,(u+h\sigma)\)
\[
2h\int dT\,\biggl(\Bigl(\frac{\partial u}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)\frac{\partial\sigma}{\partial x}+\Bigl(\frac{\partial u}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)\frac{\partial\sigma}{\partial y}\biggr)=0.
\]

Aus dieser Gleichung folgt, dass das Integral
\[
\int\biggl(\Bigl(\frac{\partial\beta}{\partial x}+\frac{\partial u}{\partial y}\Bigr)\,dx+\Bigl(\frac{\partial\beta}{\partial y}-\frac{\partial u}{\partial x}\Bigr)\,dy\biggr)
\]
\noindent durch die ganze Begrenzung eines Theils der Fläche \(T\) erstreckt stets \(=0\) ist. Zerlegt man nun (nach der vorhergehenden Abhandlung) die Fläche \(T\), wenn sie eine mehrfach zusammenhängende ist, in eine einfach zusammenhängende \(T'\), so liefert die Integration durch das Innere von \(T'\) von einem festen Anfangspunkte bis zum Punkte \((x, y)\) eine Function von \(x\), \(y\),
\[
\nu=\int\biggl(\Bigl(\frac{\partial\beta}{\partial x}+\frac{\partial u}{\partial y}\Bigr)\,dx+\Bigl(\frac{\partial\beta}{\partial y}-\frac{\partial u}{\partial x}\Bigr)\,dy\biggr)+\text{const.},
\]
\noindent welche in \(T'\) überall stetig oder unstetig von der ersten Art ist und sich beim Ueberschreiten der Querschnitte um endliche von einem Knotenpunkte des Schnittnetzes zum andern constante Grössen ändert. Es genügt dann \(v=\beta-\nu\) den Gleichungen
\[
\frac{\partial v}{\partial x}=-\frac{\partial u}{\partial y},\quad\frac{\partial v}{\partial y}=\frac{\partial u}{\partial x},
\]
\noindent und folglich ist \(u+vi\) eine Lösung der Differentialgleichung
\[
\frac{\partial\,(u+vi)}{\partial y}-i\,\frac{\partial\,(u+vi)}{\partial x}=0
\]
\noindent oder eine Function von \(x+yi\).

Man erhält auf diesem Wege den in der erwähnten Abhandlung Art. 18 ausgesprochenen Satz:

\textit{Ist in einer zusammenhängenden durch Querschnitte in eine einfach zusammenhängende \(T'\) zerlegten Fläche \(T\) eine complexe Function \(\alpha+\beta\,i\) von \(x\), \(y\) gegeben, für welche}
\[
\int\biggl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\biggr)\,dT
\]
\noindent\textit{durch die ganze Fläche ausgedehnt einen endlichen Werth hat, so kann sie immer und nur auf Eine Art in eine Function von \(x+yi\) verwandelt werden durch Subtraction einer Function \(\mu+\nu\,i\) von \(x\), \(y\), welche folgenden Bedingungen genügt:}

1) \textit{\(\mu\) ist am Rande \(=0\) oder doch nur in einzelnen Punkten davon verschieden, \(\nu\) in Einem Punkte beliebig gegeben.}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0116}{VI}{100}\WHead{L}{100}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0116}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0116}{100}}%
2) \textit{Die Aenderungen von \(\mu\) sind in \(T\), von \(\nu\) in \(T'\) nur in einzelnen Punkten und nur so unstetig, dass}
\[
\int\left(\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right)dT
\]
\textit{und}
\[
\int\left(\left(\frac{\partial\nu}{\partial x}\right)^{2}+\left(\frac{\partial\nu}{\partial y}\right)^{2}\right)dT,
\]
\textit{durch die ganze Fläche erstreckt, endlich bleiben, und letztere längs der Querschnitte beiderseits gleich.}

Wenn die Function \(\alpha+\beta i\), wo ihre Differentialquotienten unendlich werden, unstetig wird, wie eine gegebene dort unstetige Function von \(x+yi\), und keine durch eine Abänderung ihres Werthes in einem einzelnen Punkte hebbare Unstetigkeit besitzt, so bleibt \(\varOmega(\alpha)\) endlich, und es wird \(\mu+\nu i\) in \(T'\) allenthalben stetig. Denn da eine Function von \(x+yi\) gewisse Unstetigkeiten, wie z. B. Unstetigkeiten erster Art, gar nicht annehmen kann (Meine Diss. Art. 12), so muss die Differenz zweier solcher Functionen stetig sein, sobald sie nicht von der zweiten Art unstetig ist.

Nach dem eben bewiesenen Satze lässt sich daher eine Function von \(x+yi\) so bestimmen, dass sie im Innern von \(T\), von der Unstetigkeit des imaginären Theils in den Querschnitten abgesehen, gegebene Unstetigkeiten annimmt, und ihr reeller Theil an der Grenze einen dort allenthalben beliebig gegebenen Werth erhält; wenn nur für jeden Punkt, wo ihre Differentialquotienten unendlich werden sollen, die vorgeschriebene Unstetigkeit die einer gegebenen dort unstetigen Function von \(x+yi\) ist. Die Bedingung an der Grenze kann man, wie leicht zu sehen, ohne eine wesentliche Aenderung der gemachten Schlüsse durch manche andere ersetzen.

\begin{center}
\RDest{hist-2778}\textbf{4. Theorie der \textls{Abel}'schen Functionen.}
\end{center}

In der folgenden Abhandlung habe ich die \textls{Abel}'schen Functionen nach einer Methode behandelt, deren Principien in meiner Inauguraldissertation\WMark{*)}\PrintNote{R-0116-1}{100}{\WMark{*)}\, Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse. Göttingen 1851.} aufgestellt und in einer etwas veränderten Form in den drei vorhergehenden Aufsätzen dargestellt worden sind. Zur Erleichterung der Uebersicht schicke ich eine kurze Inhaltsangabe vorauf.

Die erste Abtheilung enthält die Theorie eines Systems von gleichverzweigten algebraischen Functionen und ihren Integralen, soweit für dieselbe nicht die Betrachtung von \(\vartheta\)-Reihen massgebend ist, und handelt%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0117}{VI}{101}\WHead{R}{101}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0117}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0117}{101}}%
im §. 1---5 von der Bestimmung dieser Functionen durch ihre Verzweigungsart und ihre Unstetigkeiten, im §. 6---10 von den rationalen Ausdrücken derselben in zwei durch eine algebraische Gleichung verknüpfte veränderliche Grössen, und im §. 11---13 von der Transformation dieser Ausdrücke durch rationale Substitutionen. Der bei dieser Untersuchung sich darbietende Begriff einer \textls{Klasse} von algebraischen Gleichungen, welche sich durch rationale Substitutionen in einander transformiren lassen, dürfte auch für andere Untersuchungen wichtig und die Transformation einer solchen Gleichung in Gleichungen niedrigsten Grades ihrer Klasse (§. 13) auch bei anderen Gelegenheiten von Nutzen sein. Diese Abtheilung behandelt endlich im §. 14---16 zur Vorbereitung der folgenden die Anwendung des \textls{Abel}'schen Additionstheorems für ein beliebiges System allenthalben endlicher Integrale von gleichverzweigten algebraischen Functionen zur Integration eines Systems von Differentialgleichungen.

In der zweiten Abtheilung werden für ein beliebiges System von immer endlichen Integralen gleichverzweigter, algebraischer, \(\overline{2p+1}\)fach zusammenhängender Functionen die \textls{Jacobi}'schen Umkehrungsfunctionen von \(p\) veränderlichen Grössen durch \(p\)fach unendliche \(\vartheta\)-Reihen ausgedrückt, d. h. durch Reihen von der Form
\[
\vartheta\,(v_{1},\,v_{2},\,\Wdots{3},\,v_{p})=\left(\sum_{-\infty}^{\infty}\right)^{p}e^{\left(\mathop{\Sigma}\limits_{1}^{p}\right)^{2}a_{\mu,\,\mu'}\,m_{\mu}\,m_{\mu'}+2\mathop{\Sigma}\limits_{1}^{p}v_{\mu}\,m_{\mu}},
\]
worin die Summationen im Exponenten sich auf \(\mu\) und \(\mu'\), die äusseren Summationen auf \(m_{1},\,m_{2},\,\Wdots{3},\,m_{p}\) beziehen. Es ergiebt sich, dass zur allgemeinen Lösung dieser Aufgabe eine --- wenn \(p>3\) specielle --- Gattung von \(\vartheta\)-Reihen ausreicht, in denen zwischen den \(\frac{p\,(p+1)}{2}\) Grössen \(a\) \(\frac{(p-2)\,(p-3)}{1\pdot 2}\) Relationen stattfinden, so dass nur \(3p-3\) willkürlich bleiben. Dieser Theil der Abhandlung bildet zugleich eine Theorie dieser speciellen Gattung von \(\vartheta\)-Functionen; die allgemeinen \(\vartheta\)-Functionen bleiben hier ausgeschlossen, lassen sich jedoch nach einer ganz ähnlichen Methode behandeln.

Das hier erledigte \textls{Jacobi}'sche Umkehrungsproblem ist für die hyperelliptischen Integrale schon auf mehreren Wegen durch die beharrlichen mit so schönem Erfolge gekrönten Arbeiten von \textls{Weierstrass} gelöst worden, von denen eine Uebersicht im 47. Bande des Journ. für Mathem. (S. 289) mitgetheilt worden ist. Es ist jedoch bis jetzt nur von dem Theile dieser Arbeiten, welcher in den §§. 1 und 2 und der ersten die elliptischen Functionen betreffenden Hälfte des § 3 der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0118}{VI}{102}\WHead{L}{102}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0118}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0118}{102}}%
angeführten Abhandlung skizzirt wird, die wirkliche Ausführung veröffentlicht (Bd. 52, S. 285 d. Journ. f. Math.); in wie weit zwischen den späteren Theilen dieser Arbeiten und meinen hier dargestellten eine Uebereinstimmung nicht bloss in Resultaten, sondern auch in den zu ihnen führenden Methoden stattfindet, wird grossentheils erst die versprochene ausführliche Darstellung derselben ergeben können.

Die gegenwärtige Abhandlung bildet mit Ausnahme der beiden letzten §§. 26 und 27, deren Gegenstand damals nur kurz angedeutet werden konnte, einen Auszug aus einem Theile meiner von Michaelis 1855 bis Michaelis 1856 zu Göttingen gehaltenen Vorlesungen. Was die Auffindung der einzelnen Resultate betrifft, so wurde ich auf das im §. 1---5, 9 und 12 Mitgetheilte und die dazu nöthigen vorbereitenden Sätze, welche später Behufs der Vorlesungen so, wie es in dieser Abhandlung geschehen ist, weiter ausgeführt wurden, im Herbste 1851 und zu Anfang 1852 durch Untersuchungen über die conforme Abbildung mehrfach zusammenhängender Flächen geführt, ward aber dann durch einen andern Gegenstand von dieser Untersuchung abgezogen. Erst um Ostern 1855 wurde sie wieder aufgenommen und in den Oster- und Michaelisferien jenes Jahres bis zu §. 21 incl. fortgeführt; das Uebrige wurde bis Michaelis 1856 hinzugefügt. Einzelne ergänzende Zusätze sind an manchen Stellen während der Ausarbeitung hinzugekommen.

\begin{center}
\textbf{Erste Abtheilung.}
\end{center}

\begin{center}
1.
\end{center}

Ist \(s\) die Wurzel einer irreductibeln Gleichung \(n\)ten Grades, deren Coefficienten ganze Functionen \(m\)ten Grades von \(z\) sind, so entsprechen jedem Werthe von \(z\) \(n\) Werthe von \(s\), die sich mit \(z\) überall, wo sie nicht unendlich werden, stetig ändern. Stellt man daher (nach S. 90) die Verzweigungsart dieser Function durch eine in der \(z\)-Ebene ausgebreitete unbegrenzte Fläche \(T\) dar, so ist diese in jedem Theile der Ebene \(n\)fach, und \(s\) ist dann eine einwerthige Function des Orts in dieser Fläche. Eine unbegrenzte Fläche kann entweder als eine Fläche mit unendlich weit entfernter Begrenzung oder als eine geschlossene angesehen werden, und Letzteres soll bei der Fläche \(T\) geschehen, so dass dem Werthe \(z=\infty\) in jedem der \(n\) Blätter der Fläche Ein Punkt entspricht, wenn nicht etwa für \(z=\infty\) eine Verzweigung stattfindet.

Jede rationale Function von \(s\) und \(z\) ist offenbar ebenfalls eine einwerthige Function des Orts in der Fläche \(T\) und besitzt also%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0119}{VI}{103}\WHead{R}{103}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0119}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0119}{103}}%
dieselbe Verzweigungsart wie die Function \(s\), und es wird sich unten ergeben, dass auch das Umgekehrte gilt.

Durch Integration einer solchen Function erhält man eine Function, deren verschiedene Fortsetzungen für denselben Theil der Fläche \(T\) sich nur um Constanten unterscheiden, da ihre Derivirte für denselben Punkt dieser Fläche immer denselben Werth wieder annimmt.

Ein solches System von gleichverzweigten algebraischen Functionen und Integralen dieser Functionen bildet zunächst den Gegenstand unserer Betrachtung; statt aber von diesen Ausdrücken dieser Functionen auszugehen, werden wir sie mit Anwendung des \textls{Dirichlet}'schen Princips (S. 99) durch ihre Unstetigkeiten definiren.

\begin{center}
2.
\end{center}

Zur Vereinfachung des Folgenden heisse eine Function \textit{für einen Punkt der Fläche \(T\) unendlich klein von der ersten Ordnung,} wenn ihr Logarithmus bei einem positiven Umlaufe um ein diesen Punkt umgebendes Flächenstück, in welchem sie endlich und von Null verschieden bleibt, um \(2\pi i\) wächst. Es ist demnach für einen Punkt, um den die Fläche \(T\) sich \(\mu\) mal windet, wenn dort \(z\) einen endlichen Werth \(a\) hat, \((z-a)^{\frac{1}{\mu}}\), also \((dz)^{\frac{1}{\mu}}\), wenn aber \(z=\infty\), \(\left(\frac{1}{z}\right)^{\frac{1}{\mu}}\) unendlich klein von der ersten Ordnung. Der Fall, wo eine Function in einem Punkte der Fläche \(T\) unendlich klein oder unendlich gross von der \(\nu\)ten Ordnung wird, kann so betrachtet werden, als wenn die Function in \(\nu\) dort zusammenfallenden (oder unendlich nahen) Punkten unendlich klein oder unendlich gross von der ersten Ordnung wird, wie in der Folge bisweilen geschehen soll.

Die Art und Weise, wie jene hier zu betrachtenden Functionen unstetig werden, kann dann so ausgedrückt werden. Wird eine von ihnen in einem Punkte der Fläche \(T\) unendlich, so kann sie, wenn \(r\) eine beliebige Function bezeichnet, die in diesem Punkte unendlich klein von der ersten Ordnung wird, stets durch Subtraction eines endlichen Ausdrucks von der Form
\[
A\log r+Br^{-1}+Cr^{-2}+\Wcdots{3}
\]
in eine dort stetige verwandelt werden, wie sich aus den bekannten --- nach \textls{Cauchy} oder durch die \textls{Fourier}'sche Reihe zu beweisenden --- Sätzen über die Entwicklung einer Function in Potenzreihen ergiebt.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0120}{VI}{104}\WHead{L}{104}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0120}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0120}{104}}%
\begin{center}3.\end{center}

Man denke sich jetzt eine in der \(z\)-Ebene allenthalben \(n\)fach ausgebreitete unbegrenzte und nach dem Obigen als geschlossen zu betrachtende zusammenhängende Fläche \(T\) gegeben und diese in eine einfach zusammenhängende \(T'\) zerschnitten. Da die Begrenzung einer einfach zusammenhängenden Fläche aus Einem Stücke besteht, eine geschlossene Fläche aber durch eine ungerade Anzahl von Schnitten eine gerade Zahl von Begrenzungsstücken, durch eine gerade eine ungerade erhält, so ist zu dieser Zerschneidung eine gerade Anzahl von Schnitten erforderlich. Die Anzahl dieser Querschnitte sei \(=2p\). Die Zerschneidung werde zur Vereinfachung des Folgenden so ausgeführt, dass jeder spätere Schnitt von einem Punkte eines früheren bis zu dem anstossenden Punkte auf der anderen Seite desselben geht: wenn sich dann eine Grösse längs der ganzen Begrenzung von \(T'\) stetig ändert und im ganzen Schnittsysteme zu beiden Seiten gleiche Aenderungen erleidet, so ist die Differenz der beiden Werthe, die sie in demselben Punkte des Schnittnetzes annimmt, in allen Theilen Eines Querschnitts derselben Constanten gleich.

Man setze nun \(z=x+yi\) und nehme in \(T\) eine Function \(\alpha+\beta i\) von \(x\), \(y\) folgendermassen an:

In der Umgebung der Punkte \(\varepsilon_1\), \(\varepsilon_2\), \Wdots{3} bestimme man sie gleich gegebenen in diesen Punkten unendlich werdenden Functionen von \(x+yi\), und zwar um \(\varepsilon_\nu\), indem man eine beliebige Function von \(z\), die in \(\varepsilon_\nu\) unendlich klein von der ersten Ordnung wird, durch \(r_\nu\) bezeichnet, gleich einem endlichen Ausdrucke von der Form
\[
A_\nu\log r_\nu+B_\nu r_\nu^{-1}+C_\nu r_\nu^{-2}+\Wcdots{3}=\varphi_\nu(r_\nu),
\]
worin \(A_\nu\), \(B_\nu\), \(C_\nu\), \Wdots{3} willkürliche Constanten sind. Man ziehe ferner nach einem beliebigen Punkte von allen Punkten \(\varepsilon\), für welche die Grösse \(A\) von Null verschieden ist, einander nicht schneidende Linien durch das Innere von \(T'\), von \(\varepsilon_\nu\) die Linie \(l_\nu\). Man nehme endlich die Function in der ganzen noch übrigen Fläche \(T\) so an, dass sie ausser den Linien \(l\) und den Querschnitten überall stetig, auf der positiven (linken) Seite der Linie \(l_\nu\) um \(-2\pi iA_\nu\) und auf der positiven Seite des \(\nu\)ten Querschnitts um die gegebene Constante \(h^{(\nu)}\) grösser ist, als auf der andern, und dass das Integral
\[
\int\Bigl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}\Bigr)\Sic{16}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\Bigr)\,dT
\]
durch die Fläche \(T\) ausgedehnt einen endlichen Werth erhält. Dies ist wie leicht zu sehen immer möglich, wenn die Summe sämmtlicher%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0121}{VI}{105}\WHead{R}{105}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0121}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0121}{105}}%
Grössen \(A\) gleich Null ist, aber auch nur unter dieser Bedingung, weil nur dann die Function nach einem Umlaufe um das System der Linien \(l\) den vorigen Werth wieder annehmen kann.

Die Constanten \(h^{(1)}, h^{(2)}, \Wdots{3}, h^{(2p)}\), um welche eine solche Function auf der positiven Seite der Querschnitte grösser ist, als auf der andern, sollen die \textit{Periodicitätsmoduln} dieser Function genannt werden.

Nach dem \textls{Dirichlet}’schen Princip kann nun die Function \(\alpha+\beta i\) in eine Function \(\omega\) von \(x+yi\) verwandelt werden durch Subtraction einer ähnlichen in \(T'\) allenthalben stetigen Function von \(x\), \(y\) mit rein imaginären Periodicitätsmoduln, und diese ist bis auf eine additive Constante völlig bestimmt. Die Function \(\omega\) stimmt dann mit \(\alpha+\beta i\) in den Unstetigkeiten im Innern von \(T'\) und in den reellen Theilen der Periodicitätsmoduln überein. Für \(\omega\) können daher die Functionen \(\varphi_\nu\) und die reellen Theile ihrer Periodicitätsmoduln willkürlich gegeben werden. Durch diese Bedingungen ist sie bis auf eine additive Constante völlig bestimmt, folglich auch der imaginäre Theil ihrer Periodicitätsmoduln.

Es wird sich zeigen, dass diese Function \(\omega\) sämmtliche im §.~1 bezeichneten Functionen als specielle Fälle unter sich enthält.

\begin{center}4.\end{center}

\begin{center}\textls{\textit{Allenthalben endliche Functionen \(\omega\).}} \textit{(Integrale erster Gattung.)}\end{center}

Wir wollen jetzt die einfachsten von ihnen betrachten und zwar zuerst diejenigen, die immer endlich bleiben und also im Innern von \(T'\) allenthalben stetig sind. Sind \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) solche Functionen, so ist auch
\[
w=\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.},
\]
worin \(\alpha_1\), \(\alpha_2\), \Wdots{3}, \(\alpha_p\) beliebige Constanten sind, eine solche Function. Es seien die Periodicitätsmoduln der Functionen \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) für den \(\nu\)ten Querschnitt \(k_1^{(\nu)}\), \(k_2^{(\nu)}\), \Wdots{3}, \(k_p^{(\nu)}\). Der Periodicitätsmodul von \(w\) für diesen Querschnitt ist dann \(\alpha_1\,k_1^{(\nu)}+\alpha_2\,k_2^{(\nu)}+\Wcdots{3}+\alpha_p\,k_p^{(\nu)}=k^{(\nu)}\); und setzt man die Grössen \(\alpha\) in die Form \(\gamma+\delta i\), so sind die reellen Theile der \(2p\) Grössen \(k^{(1)}\), \(k^{(2)}\), \Wdots{3}, \(k^{(2p)}\) lineare Functionen der Grössen \(\gamma_1\), \(\gamma_2\), \Wdots{3}, \(\gamma_p\), \(\delta_1\), \(\delta_2\), \Wdots{3}, \(\delta_p\). Wenn nun zwischen den Grössen \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) keine lineare Gleichung mit constanten Coefficienten stattfindet, so kann die Determinante dieser linearen Ausdrücke nicht verschwinden; denn es liessen sich sonst die Verhältnisse der Grössen \(\alpha\) so bestimmen, dass die Periodicitätsmoduln des reellen Theils von \(w\) sämmtlich 0 würden, folglich der reelle Theil von \(w\) und also auch \(w\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0122}{VI}{106}\WHead{L}{106}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0122}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0122}{106}}%
selbst nach dem \textls{Dirichlet}’schen Princip eine Constante sein müsste. Es können daher dann die \(2p\) Grössen \(\gamma\) und \(\delta\) so bestimmt werden, dass die reellen Theile der Periodicitätsmoduln gegebene Werthe erhalten; und folglich kann \(w\) jede immer endlich bleibende Function \(\omega\) darstellen, wenn \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) keiner linearen Gleichung mit constanten Coefficienten genügen. Diese Functionen lassen sich aber immer dieser Bedingung gemäss wählen; denn so lange \(\mu<p\), finden zwischen den Periodicitätsmoduln des reellen Theils von
\[
\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_\mu\,w_\mu+\text{const.}
\]
lineare Bedingungsgleichungen statt; es ist daher \(w_{\mu+1}\) nicht in dieser Form enthalten, wenn man, was nach dem Obigen immer möglich ist, die Periodicitätsmoduln des reellen Theils dieser Function so bestimmt, dass sie diesen Bedingungsgleichungen nicht genügen.

\begin{center}\textls{\textit{Functionen \(\omega\), die für einen Punkt der Fläche \(T\) unendlich}}\\ \textls{\textit{von der ersten Ordnung werden.}} \textit{(Integrale zweiter Gattung.)}\end{center}

Es sei \(\omega\) nur für einen Punkt \(\varepsilon\) der Fläche \(T\) unendlich, und für diesen seien alle Coefficienten in \(\varphi\) ausser \(B\) gleich 0. Eine solche Function ist dann bis auf eine additive Constante bestimmt durch die Grösse \(B\) und die reellen Theile ihrer Periodicitätsmoduln. Bezeichnet \(t^0(\varepsilon)\) irgend eine solche Function, so können in dem Ausdrucke
\[
t(\varepsilon)=\beta t^0(\varepsilon)+\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.}
\]
die Constanten \(\beta\), \(\alpha_1\), \(\alpha_2\), \Wdots{3}, \(\alpha_p\) immer so bestimmt werden, dass für ihn die Grösse \(B\) und die reellen Theile der Periodicitätsmoduln beliebig gegebene Werthe erhalten. Dieser Ausdruck stellt also jede solche Function dar.

\begin{center}\textls{\textit{Functionen \(\omega\), welche für zwei Punkte der Fläche \(T\)}}\\ \textls{\textit{logarithmisch unendlich werden.}} \textit{(Integrale dritter Gattung.)}\end{center}

Betrachten wir drittens den Fall, wo die Function \(\omega\) nur logarithmisch unendlich wird, so muss dies, da die Summe der Grössen \(A\) gleich 0 sein muss, wenigstens für zwei Punkte der Fläche \(T\), \(\varepsilon_1\) und \(\varepsilon_2\), geschehen und \(A_2=-A_1\) sein. Ist von den Functionen, bei denen dies statt hat und die beiden letztern Grössen \(=1\) sind, irgend eine \(\varpi^0(\varepsilon_1, \varepsilon_2)\), so sind nach ähnlichen Schlüssen, wie oben, alle übrigen in der Form
\[
\varpi(\varepsilon_1, \varepsilon_2)=\varpi^0(\varepsilon_1, \varepsilon_2)+\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.}
\]
enthalten.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0123}{VI}{107}\WHead{R}{107}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0123}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0123}{107}}%
Für die folgenden Bemerkungen nehmen wir zur Vereinfachung an, dass die Punkte \(\varepsilon\) keine Verzweigungspunkte sind und nicht im Unendlichen liegen. Man kann dann \(r_\nu=z-z_\nu\) setzen, indem man durch \(z_\nu\) den Werth von \(z\) in \(\varepsilon_\nu\) bezeichnet. Wenn man dann \(\varpi(\varepsilon_1, \varepsilon_2)\) so nach \(z_1\) differentiirt, dass die reellen Theile der Periodicitätsmoduln (oder auch \(p\) von den Periodicitätsmoduln) und der Werth von \(\varpi(\varepsilon_1, \varepsilon_2)\) für einen beliebigen Punkt der Fläche \(T\) constant bleiben, so erhält man eine Function \(t(\varepsilon_1)\), die in \(\varepsilon_1\) unstetig wie \(\frac{1}{z-z_1}\) wird. Umgekehrt ist, wenn \(t(\varepsilon_1)\) eine solche Function ist, \(\displaystyle\int\limits_{z_2}^{z_3}t(\varepsilon_1)\,dz_1\), durch eine beliebige in \(T\) von \(\varepsilon_2\) nach \(\varepsilon_3\) führende Linie genommen, gleich einer Function \(\varpi(\varepsilon_2, \varepsilon_3)\). Auf ähnliche Art erhält man durch \(n\) successive Differentiationen eines solchen \(t(\varepsilon_1)\) nach \(z_1\) Functionen \(\omega\), welche im Punkte \(\varepsilon_1\) wie \(n!\,(z-z_1)^{-n-1}\) unstetig werden und übrigens endlich bleiben.

Für die ausgeschlossenen Lagen der Punkte \(\varepsilon\) bedürfen diese Sätze einer leichten Modification.

Offenbar kann nun ein mit constanten Coefficienten aus Functionen \(w\), aus Functionen \(\varpi\) und ihren Derivirten nach den Unstetigkeitswerthen gebildeter linearer Ausdruck so bestimmt werden, dass er im Innern von \(T'\) beliebig gegebene Unstetigkeiten von der Form, wie \(\omega\), erhält, und die reellen Theile seiner Periodicitätsmoduln beliebig gegebene Werthe annehmen. Durch einen solchen Ausdruck kann also jede gegebene Function \(\omega\) dargestellt werden.

\begin{center}5.\end{center}

Der allgemeine Ausdruck einer Function \(\omega\), die für \(m\) Punkte der Fläche \(T\), \(\varepsilon_1\), \(\varepsilon_2\), \Wdots{3}, \(\varepsilon_m\) unendlich gross von der ersten Ordnung wird, ist nach dem Obigen
\[
s=\beta_1\,t_1+\beta_2\,t_2+\Wcdots{3}+\beta_m\,t_m+\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.},
\]
worin \(t_\nu\) eine beliebige Function \(t(\varepsilon_\nu)\) und die Grössen \(\alpha\) und \(\beta\) Constanten sind. Wenn von den \(m\) Punkten \(\varepsilon\) eine Anzahl \(\varrho\) in denselben Punkt \(\eta\) der Fläche \(T\) zusammenfallen, so sind die \(\varrho\) diesen Punkten zugehörigen Functionen \(t\) zu ersetzen durch eine Function \(t(\eta)\) und deren \(\varrho-1\) erste Derivirte nach ihrem Unstetigkeitswerthe (§.~2).

Die \(2p\) Periodicitätsmoduln dieser Function \(s\) sind lineare homogene Functionen der \(p+m\) Grössen \(\alpha\) und \(\beta\). Wenn \(m\geqq p+1\), lassen sich also \(2p\) von den Grössen \(\alpha\) und \(\beta\) als lineare homogene Functionen der übrigen so bestimmen, dass die Periodicitätsmoduln sämmtlich 0%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0124}{VI}{108}\WHead{L}{108}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0124}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0124}{108}}%
werden. Die Function enthält dann noch \(m-p+1\) willkürliche Constanten, von denen sie eine lineare homogene Function ist, und kann als ein linearer Ausdruck von \(m-p\) Functionen betrachtet werden, deren jede nur für \(p+1\) Werthe unendlich von der ersten Ordnung wird.

Wenn \(m=p+1\) ist, so sind die Verhältnisse der \(2p+1\) Grössen \(\alpha\) und \(\beta\) bei jeder Lage der \(p+1\) Punkte \(\varepsilon\) völlig bestimmt. Es können jedoch für besondere Lagen dieser Punkte einige der Grössen \(\beta\) gleich 0 werden. Die Anzahl dieser Grössen sei \(=m-\mu\), so dass die Function nur für \(\mu\) Punkte unendlich von der ersten Ordnung wird. Diese \(\mu\) Punkte müssen dann eine solche Lage haben, dass von den \(2p\) Bedingungsgleichungen zwischen den \(p+\mu\) übrigen Grössen \(\beta\) und \(\alpha\) \(p+1-\mu\) eine identische Folge der übrigen sind, und es können daher nur \(2\mu-p-1\) von ihnen beliebig gewählt werden. Ausserdem enthält die Function noch 2 willkürliche Constanten.

Es sei nun \(s\) so zu bestimmen, dass \(\mu\) möglichst klein wird. Wenn \(s\) \(\mu\)\,mal unendlich von der ersten Ordnung wird, so ist dies auch mit jeder rationalen Function ersten Grades von \(s\) der Fall; man kann daher für die Lösung dieser Aufgabe einen der \(\mu\) Punkte beliebig wählen. Die Lage der übrigen muss dann so bestimmt werden, dass \(p+1-\mu\) von den Bedingungsgleichungen zwischen den Grössen \(\alpha\) und \(\beta\) eine identische Folge der übrigen sind; es muss also, wenn die Verzweigungswerthe der Fläche \(T\) nicht besondern Bedingungsgleichungen genügen, \(p+1-\mu\leqq\mu-1\) oder \(\mu\geqq\frac{1}{2}p+1\) sein.

Die Anzahl der in einer Function \(s\), die nur für \(m\) Punkte der Fläche \(T\) unendlich von der ersten Ordnung wird und übrigens stetig bleibt, enthaltenen willkürlichen Constanten ist in allen Fällen \(=2m-p+1\).

\textit{Eine solche Function ist die Wurzel einer Gleichung \(n^{\mathit{ten}}\) Grades, deren Coefficienten ganze Functionen \(m^{\mathit{ten}}\) Grades von \(z\) sind.}

Sind \(s_1, s_2, \Wdots{3}, s_n\) die \(n\) Werthe der Function \(s\) für dasselbe \(z\), und bezeichnet \(\sigma\) eine beliebige Grösse, so ist \((\sigma-s_1)(\sigma-s_2)\Wdots{3}(\sigma-s_n)\) eine einwerthige Function von \(z\), die nur für einen Punkt der \(z\)-Ebene, der mit einem Punkte \(\varepsilon\) zusammenfällt, unendlich wird und unendlich von einer so hohen Ordnung, als Punkte \(\varepsilon\) auf ihn fallen. In der That wird für jeden auf ihn fallenden Punkt \(\varepsilon\), der kein Verzweigungspunkt ist, nur \textit{ein} Factor dieses Products von einer um 1 höheren Ordnung unendlich, für einen Punkt \(\varepsilon\), um den die Fläche \(T\) sich \(\mu\)\,mal windet, aber \(\mu\) Factoren von einer um \(\frac{1}{\mu}\) höheren Ordnung. Bezeichnet man nun die Werthe von \(z\) in \textit{den} Punkten \(\varepsilon\), wo \(z\) nicht%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0125}{VI}{109}\WHead{R}{109}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0125}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0125}{109}}%
unendlich ist, durch \(\zeta_1, \zeta_2, \Wdots{3}, \zeta_\nu\) und \((z-\zeta_1)(z-\zeta_2)\Wdots{3}(z-\zeta_\nu)\) durch \(a_0\), so ist \(a_0(\sigma-s_1)\Wdots{3}(\sigma-s_n)\) eine einwerthige Function von \(z\), die für alle endlichen Werthe von \(z\) endlich ist und für \(z=\infty\) unendlich von der \(m^{\mathit{ten}}\) Ordnung wird, also eine ganze Function \(m^{\mathit{ten}}\) Grades von \(z\). Sie ist zugleich eine ganze Function \(n^{\mathit{ten}}\) Grades von \(\sigma\), die für \(\sigma=s\) verschwindet. Bezeichnet man sie durch \(F\) und, wie wir in der Folge thun wollen, \textit{eine ganze Function \(F\) \(n^{\mathit{ten}}\) Grades von \(\sigma\) und \(m^{\mathit{ten}}\) Grades von \(z\)} durch \(F(\overset{n}{\sigma}, \overset{m}{z})\), so ist \(s\) die Wurzel der Gleichung \(F(\overset{n}{s}, \overset{m}{z})=0\).

Die Function \(F\) ist eine Potenz einer unzerfällbaren --- d.\,h. nicht als ein Product aus ganzen Functionen von \(\sigma\) und \(z\) darstellbaren --- Function. Denn jeder ganze rationale Factor von \(F(\sigma, z)\) bildet, da er für einige der Wurzeln \(s_1, s_2, \Wdots{3}\, s_n\) verschwinden muss, für \(\sigma=s\) eine Function von \(z\), die in einem Theile der Fläche \(T\) verschwindet und folglich, da diese Fläche zusammenhängend ist, in der ganzen Fläche 0 sein muss. Zwei unzerfällbare Factoren von \(F(\sigma, z)\) könnten aber nur für eine endliche Anzahl von Werthenpaaren zugleich verschwinden, wenn die eine nicht durch Multiplication mit einer Constanten aus der andern erhalten werden könnte. Folglich muss \(F\) eine Potenz einer unzerfällbaren Function sein.

Wenn der Exponent \(\nu\) dieser Potenz \(>1\) ist, so wird die Verzweigungsart der Function \(s\) nicht dargestellt durch die Fläche \(T\), sondern durch eine in der \(z\)-Ebene allenthalben \(\frac{n}{\nu}\)fach ausgebreitete Fläche \(\tau\), in welcher die Fläche \(T\) allenthalben \(\nu\)\,fach ausgebreitet ist. Es kann dann zwar \(s\) als eine wie \(T\) verzweigte Function betrachtet werden, nicht aber umgekehrt \(T\) als verzweigt, wie \(s\).

Eine solche nur in einzelnen Punkten von \(T\) unstetige Function, wie \(s\), ist auch \(\frac{d\omega}{dz}\). Denn diese Function nimmt zu beiden Seiten der Querschnitte und der Linien \(l\) denselben Werth an, da die Differenz der beiden Werthe von \(\omega\) in diesen Linien längs denselben constant ist; sie kann nur unendlich werden, wo \(\omega\) unendlich wird, und in den Verzweigungspunkten der Fläche und ist sonst allenthalben stetig, da die Derivirte einer einändrig und endlich bleibenden Function ebenfalls einändrig und endlich bleibt.

Es sind daher sämmtliche Functionen \(\omega\) algebraische wie \(T\) verzweigte Functionen von \(z\) oder Integrale solcher Functionen. Dieses System von Functionen ist bestimmt, wenn die Fläche \(T\) gegeben ist und hängt nur von der Lage ihrer Verzweigungspunkte ab.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0126}{VI}{110}\WHead{L}{110}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0126}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0126}{110}}%
\begin{center}6.\end{center}

Es sei jetzt die irreductible Gleichung \(F(\overset{n}{s}, \overset{m}{z})=0\) gegeben und die Art der Verzweigung der Function \(s\) oder der sie darstellenden Fläche \(T\) zu bestimmen. Wenn für einen Werth \(\beta\) von \(z\) \(\mu\) Zweige der Function zusammenhängen, so dass einer dieser Zweige sich erst nach \(\mu\) Umläufen des \(z\) um \(\beta\) wieder in sich selbst fortsetzt, so können diese \(\mu\) Zweige der Function (wie nach \textls{Cauchy} oder durch die \textls{Fourier}'sche Reihe leicht bewiesen werden kann) dargestellt werden durch eine Reihe nach steigenden rationalen Potenzen von \(z-\beta\) mit Exponenten vom kleinsten gemeinschaftlichen Nenner \(\mu\), und umgekehrt.

Ein Punkt der Fläche \(T\), in welchem nur zwei Zweige einer Function zusammenhängen, so dass sich um diesen Punkt der erste in den zweiten und dieser in jenen fortsetzt, heisse ein \textit{einfacher Verzweigungspunkt}.

Ein Punkt der Fläche, um welchen sie sich \((\mu+1)\)mal windet, kann dann angesehen werden als \(\mu\) zusammengefallene (oder unendlich nahe) einfache Verzweigungspunkte.

Um dies zu zeigen, seien in einem diesen Punkt umgebenden Stücke der \(z\)-Ebene \(s_1, s_2, \Wdots{3}\, s_{\mu+1}\) einändrige Zweige der Function \(s\) und in der Begrenzung desselben, bei positiver Umschreibung auf einander folgend, \(a_1, a_2, \Wdots{3}, a_\mu\) einfache Verzweigungspunkte. Durch einen positiven Umlauf um \(a_1\) werde \(s_1\) mit \(s_2\), um \(a_2\) \(s_1\) mit \(s_3\), \Wdots{3}, um \(a_\mu\) \(s_1\) mit \(s_{\mu+1}\) vertauscht. Es gehen dann nach einem positiven Umlaufe um ein alle diese Punkte (und keinen andern Verzweigungspunkt) enthaltendes Gebiet
\[
\begin{array}{r@{\ }l}
 & s_1,\ s_2,\ \Wdots{3},\ s_\mu,\ s_{\mu+1}\\
\text{in} & s_2,\ s_3,\ \Wdots{3},\ s_{\mu+1},\ s_1,\ \text{über,}
\end{array}
\]
\noindent und es entsteht daher, wenn sie zusammenfallen, ein \(\mu\)facher Windungspunkt.

Die Eigenschaften der Functionen \(\omega\) hängen wesentlich davon ab, wie vielfach zusammenhängend die Fläche \(T\) ist. Um dies zu entscheiden, wollen wir zunächst die Anzahl der einfachen Verzweigungspunkte der Function \(s\) bestimmen.

In einem Verzweigungspunkte nehmen die dort zusammenhängenden Zweige der Function denselben Werth an, und es werden daher zwei oder mehrere Wurzeln der Gleichung
\[
F(s)=a_0\,s^n+a_1\,s^{n-1}+\cdots+a_n=0
\]
\noindent einander gleich. Dies kann nur geschehen, wenn%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0127}{VI}{111}\WHead{R}{111}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0127}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0127}{111}}%
\[
F'(s)=a_0\,ns^{n-1}+a_1\,\overline{n-1}\,s^{n-2}+\cdots+a_{n-1}
\]
\noindent oder die einwerthige Function von \(z\), \(F'(s_1)F'(s_2)\Wdots{3}F'(s_n)\), verschwindet. Diese Function wird für endliche Werthe von \(z\) nur unendlich, wenn \(s=\infty\), also \(a_0=0\) ist und muss, um endlich zu bleiben, mit \({a_0}^{n-2}\) multiplicirt werden. Sie wird dann eine einwerthige, für ein endliches \(z\) endliche Function von \(z\), welche für \(z=\infty\) unendlich von der \(2m(n-1)\)ten Ordnung wird, also eine ganze Function \(2m(n-1)\)ten Grades. Die Werthe von \(z\), für welche \(F'(s)\) und \(F(s)\) gleichzeitig verschwinden, sind also die Wurzeln der Gleichung \(2m(n-1)\)ten Grades
\[
\begin{array}{l}
Q(z)={a_0}^{n-2}\Wprod\limits_{i}F'(s_i)=0\ \text{oder auch, da}\ F'(s_i)=a_0\Wprod\limits_{i'}(s_i-s_{i'}),\ (i\gtrless i'),\\
\qquad={a_0}^{2(n-1)}\Wprod\limits_{i,\,i'}(s_i-s_{i'})=0,\ (i\gtrless i'),
\end{array}
\]
\noindent welche durch Elimination von \(s\) aus \(F'(s)=0\) und \(F(s)=0\) gebildet werden kann.

Wird \(F(s, z)=0\) für \(s=\alpha\), \(z=\beta\), so ist
\[
\begin{aligned}
F(s, z)&=\frac{\partial F}{\partial s}(s-\alpha)+\frac{\partial F}{\partial z}(z-\beta)\\
&\qquad+\tfrac{1}{2}\left\{\frac{\partial^2F}{\partial s^2}(s-\alpha)^2+2\,\frac{\partial^2F}{\partial s\partial z}(s-\alpha)(z-\beta)+\frac{\partial^2F}{\partial z^2}(z-\beta)^2\right\}\\
&\qquad+\ \Wcdots{17},\\
F'(s)&=\frac{\partial F}{\partial s}+\frac{\partial^2F}{\partial s^2}(s-\alpha)+\frac{\partial^2F}{\partial s\partial z}(z-\beta)+\cdots
\end{aligned}
\]
\noindent Ist also für \((s=\alpha, z=\beta)\) \(\frac{\partial F}{\partial s}=0\) und verschwinden \(\frac{\partial F}{\partial z}, \frac{\partial^2F}{\partial s^2}\) dann nicht, so wird \(s-\alpha\) unendlich klein, wie \((z-\beta)^{\frac{1}{2}}\), und findet also ein einfacher Verzweigungspunkt statt. Es werden zugleich in dem Producte \(\Wprod\limits_{i}F'(s_i)\) zwei Factoren unendlich klein wie \((z-\beta)^{\frac{1}{2}}\), und \(Q(z)\) erhält dadurch den Factor \((z-\beta)\). In dem Falle, dass \(\frac{\partial F}{\partial z}\) und \(\frac{\partial^2F}{\partial s^2}\) nie verschwinden, wenn gleichzeitig \(F=0\) und \(\frac{\partial F}{\partial s}=0\) werden, entspricht demnach jedem linearen Factor von \(Q(z)\) \textit{ein} einfacher Verzweigungspunkt, und die Anzahl dieser Punkte ist also \(=2m(n-1)\).

Die Lage der Verzweigungspunkte hängt von den Coefficienten der Potenzen von \(z\) in den Functionen \(a\) ab und ändert sich stetig mit denselben.

Wenn diese Coefficienten solche Werthe annehmen, dass zwei demselben Zweigepaar angehörige einfache Verzweigungspunkte%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0128}{VI}{112}\WHead{L}{112}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0128}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0128}{112}}%
zusammenfallen, so heben diese sich auf, und es werden zwei Wurzeln von \(F(s)\) einander gleich, ohne dass eine Verzweigung stattfindet. Setzt sich um jeden von ihnen \(s_1\) in \(s_2\) und \(s_2\) in \(s_1\) fort, so geht durch einen Umlauf um ein beide enthaltendes Stück der \(z\)-Ebene \(s_1\) in \(s_1\) und \(s_2\) in \(s_2\) über, und beide Zweige werden einändrig, wenn sie zusammenfallen. Es bleibt dann also auch ihre Derivirte \(\frac{ds}{dz}\) einändrig und endlich, und folglich wird \(\frac{\partial F}{\partial z} = -\frac{ds}{dz}\,\frac{\partial F}{\partial s} = 0\).

Wird \(F = \frac{\partial F}{\partial s} = \frac{\partial F}{\partial z} = 0\) für \(s = \alpha\), \(z = \beta\), so ergeben sich aus den drei folgenden Gliedern der Entwicklung von \(F(s, z)\) zwei Werthe für \(\frac{s-\alpha}{z-\beta} = \frac{ds}{dz}\), \((s = \alpha,\ z = \beta)\). Sind diese Werthe ungleich und endlich, so können die beiden Zweige der Function \(s\), denen sie angehören, dort nicht zusammenhängen und sich nicht verzweigen. Es wird dann \(\frac{\partial F}{\partial s}\) für beide unendlich klein wie \(z - \beta\), und \(Q(z)\) erhält dadurch den Factor \((z - \beta)^2\); es fallen also nur zwei einfache Verzweigungspunkte zusammen.

Um in jedem Falle, wenn für \(z = \beta\) mehrere Wurzeln der Gleichung \(F(s) = 0\) gleich \(\alpha\) werden, zu entscheiden, wie viele einfache Verzweigungspunkte für \((s = \alpha,\ z = \beta)\) zusammenfallen, und wie viele von diesen sich aufheben, muss man diese Wurzeln (nach dem Verfahren von \textls{Lagrange}\WMark{*)}\PrintNote{R-0128-1}{112}{\WMark{*)}\, Lagrange, Nouvelle méthode pour résoudre les équations littérales par le moyen des séries. Mém. de l’Académie de Berlin XXIV 1780, Oeuvres de Lagrange Tome III p.~5. \hfill W.} soweit nach steigenden Potenzen von \(z - \beta\) entwickeln, bis diese Entwicklungen sämmtlich von einander verschieden werden, wodurch sich die wirklich noch stattfindenden Verzweigungen ergeben. Und man muss dann untersuchen, von welcher Ordnung \(F'(s)\) für jede dieser Wurzeln unendlich klein wird, um die Anzahl der ihnen zugehörigen linearen Factoren von \(Q(z)\) oder der für \((s = \alpha,\ z = \beta)\) zusammengefallenen einfachen Verzweigungspunkte zu bestimmen.

Bezeichnet die Zahl \(\varrho\), wie oft sich die Fläche \(T\) um den Punkt \((s, z)\) windet, so wird im Punkte \((z)\) \(F'(s)\) so oft unendlich klein von der ersten Ordnung, als dort einfache Verzweigungspunkte zusammenfallen, \(dz^{1-\frac{1}{\varrho}}\) so oft, als deren wirklich stattfinden, folglich \(F'(s)\,dz^{\frac{1}{\varrho}-1}\) so oft, als von ihnen sich aufheben.

Ist die Anzahl der wirklich stattfindenden einfachen Verzweigungen \(\mathrm{w}\), die Anzahl der sich aufhebenden \(2r\), so ist
\[ \mathrm{w} + 2r = 2\,(n-1)\,m. \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0129}{VI}{113}\WHead{R}{113}{VI. Theorie der Abel’schen Functionen.}\WSig{\textsc{Riemann}’s gesammelte mathematische Werke.}{8}}%
\Folio{R-0129}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0129}{113}}%
\noindent Nimmt man an, dass die Verzweigungspunkte nur paarweise und sich aufhebend zusammenfallen, so ist für \(r\) Werthenpaare \((s = \gamma_\varrho,\ z = \delta_\varrho)\)
\[ F = \frac{\partial F}{\partial s} = \frac{\partial F}{\partial z} = 0 \quad\text{und}\quad \frac{\partial^2 F}{\partial z^2}\,\frac{\partial^2 F}{\partial s^2} - \left(\frac{\partial^2 F}{\partial s\,\partial z}\right)^2 \]
nicht Null und für \(\mathrm{w}\) Werthenpaare von \(s\) und \(z\) \(F = 0\), \(\frac{\partial F}{\partial s} = 0\), \(\frac{\partial F}{\partial z}\) nicht Null und \(\frac{\partial^2 F}{\partial s^2}\) nicht Null.

Wir beschränken uns meistens auf die Behandlung dieses Falles, da sich die Resultate auf die übrigen als Grenzfälle desselben leicht ausdehnen lassen, und wir können dies hier um so mehr thun, da wir die Theorie dieser Functionen auf eine von der Ausdrucksform unabhängige, keinen Ausnahmefällen unterworfene Grundlage gestützt haben.

\begin{center}7.\end{center}

Es findet nun bei einer einfach zusammenhängenden, über einen endlichen Theil der \(z\)-Ebene ausgebreiteten Fläche zwischen der Anzahl ihrer einfachen Verzweigungspunkte und der Anzahl der Umdrehungen, welche die Richtung ihrer Begrenzungslinie macht, die Relation statt, dass die letztere um eine Einheit grösser ist, als die erstere; und aus dieser ergiebt sich für eine mehrfach zusammenhängende Fläche eine Relation zwischen diesen Anzahlen und der Anzahl der Querschnitte, welche sie in eine einfach zusammenhängende verwandeln. Wir könneu\Sic{17} diese Relation, welche im Grunde von Massverhältnissen unabhängig ist und der \textit{analysis situs} angehört, hier für die Fläche \(T\) so ableiten.

Nach dem \textls{Dirichlet}’schen Princip lässt sich in der einfach zusammenhängenden Fläche \(T'\) die Function \(\log\zeta\) von \(z\) so bestimmen, dass \(\zeta\) für einen beliebigen Punkt im Innern derselben unendlich klein von der ersten Ordnung wird, und \(\log\zeta\) längs einer beliebigen sich nicht schneidenden, von dort nach der Begrenzung führenden Linie auf der positiven Seite um \(-2\pi i\) grösser, als auf der negativen, übrigens aber allenthalben stetig und längs der Begrenzung von \(T'\) rein imaginär ist. Es nimmt dann die Function \(\zeta\) jeden Werth, dessen Modul \(< 1\), einmal an; die Gesammtheit ihrer Werthe wird folglich durch eine über einen Kreis in der \(\zeta\)-Ebene einfach ausgebreitete Fläche vertreten. Jedem Punkte von \(T'\) entspricht ein Punkt des Kreises, und umgekehrt. Es wird daher für einen beliebigen Punkt der Fläche, wo \(z = z'\), \(\zeta = \zeta'\), die Function \(\zeta - \zeta'\) unendlich klein von der ersten Ordnung, und folglich bleibt dort, wenn die Fläche \(T'\) sich \((\mu + 1)\)mal um ihn windet, bei endlichem \(z'\)%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0130}{VI}{114}\WHead{L}{114}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0130}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0130}{114}}%
\[ (\mu + 1)\,\frac{z - z'}{(\zeta - \zeta')^{\mu+1}} = \frac{dz}{d\zeta\,(\zeta - \zeta')^{\mu}}, \]
\noindent bei unendlichem \(z'\) aber
\[ (\mu + 1)\,\frac{z^{-1}}{(\zeta - \zeta')^{\mu+1}} = -\,\frac{dz}{zz\,d\zeta\,(\zeta - \zeta')^{\mu}} \]
\noindent endlich. Das Integral \(\int d\log\frac{dz}{d\zeta}\), um den ganzen Kreis positiv herumgenommen, ist gleich der Summe der Integrale um die Punkte, wo \(\frac{dz}{d\zeta}\) unendlich oder Null wird, und also \(= 2\pi i(\mathrm{w} - 2n)\). Bezeichnet \(s\) ein Stück der Begrenzung von \(T'\) von einem und demselben bestimmten Punkte bis zu einem veränderlichen Punkte der Begrenzung, und \(\sigma\) das entsprechende Stück auf dem Kreisumfange, so ist
\[ \log\frac{dz}{d\zeta} = \log\frac{dz}{ds} + \log\frac{ds}{d\sigma} - \log\frac{d\zeta}{d\sigma}, \]
\noindent und, durch die ganze Begrenzung ausgedehnt,
\[ \int d\log\frac{dz}{ds} = (2p - 1)\,2\pi i,\ \int d\log\frac{ds}{d\sigma} = 0,\ -\int d\log\frac{d\zeta}{d\sigma} = -\,2\pi i, \]
\noindent also
\[ \int d\log\frac{dz}{d\zeta} = (2p - 2)\,2\pi i. \]
\noindent Es ergiebt sich demnach \(\mathrm{w} - 2n = 2\,(p - 1)\). Da nun
\[ \mathrm{w} = 2\,((n - 1)\,m - r), \]
\noindent so ist
\[ p = (n - 1)\,(m - 1) - r.\ \WMark{(\textsuperscript{2})} \]

\begin{center}8.\end{center}

Der allgemeine Ausdruck der wie \(T\) verzweigten Functionen \(s'\) von \(z\), die für \(m'\) beliebig gegebene Punkte von \(T\) unendlich von der ersten Ordnung werden und übrigens stetig bleiben, enthält nach dem Obigen \(m' - p + 1\) willkürliche Constanten und ist eine lineare Function derselben (§.~5). Lassen sich also, wie jetzt gezeigt werden soll, rationale Ausdrücke von \(s\) und \(z\) bilden, die für \(m'\) beliebig gegebene, der Gleichung \(F = 0\) genügende Werthenpaare von \(s\) und \(z\) unendlich von der ersten Ordnung werden und lineare Functionen von \(m' - p + 1\) willkürlichen Constanten sind, so kann durch diese Ausdrücke jede Function \(s'\) dargestellt werden.

Damit der Quotient zweier ganzen Functionen \(\chi(s, z)\) und \(\psi(s, z)\) für \(s = \infty\) und \(z = \infty\) beliebige endliche Werthe annehmen kann, müssen beide von gleichem Grade sein; der Ausdruck, durch welchen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0131}{VI}{115}\WHead{R}{115}{VI. Theorie der Abel’schen Functionen.}\WSig{}{8*}}%
\Folio{R-0131}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0131}{115}}%
\(s'\) dargestellt werden soll, sei daher von der Form \(\frac{\psi(\overset{\nu}{s},\,\overset{\mu}{z})}{\chi(\overset{\nu}{s},\,\overset{\mu}{z})}\), und überdies sei \(\nu \geqq n - 1\), \(\mu \geqq m - 1\). Wenn zwei Zweige der Function \(s\) ohne zusammenzuhängen einander gleich werden, also für zwei verschiedene Punkte der Fläche \(T\) \(z = \gamma\) und \(s = \delta\)\Sic{18} wird, so wird \(s'\), allgemein zu reden, in diesen beiden Punkten verschiedene Werthe annehmen; soll also \(\psi - s'\chi\) allenthalben \(= 0\) sein, so muss für zwei verschiedene Werthe von \(s'\) \(\psi(\gamma, \delta) - s'\,\chi(\gamma, \delta) = 0\) sein, folglich \(\chi(\gamma, \delta) = 0\) und \(\psi(\gamma, \delta) = 0\). Es müssen also die Functionen \(\chi\) und \(\psi\) für die \(r\) Werthenpaare \(s = \gamma_\varrho\), \(z = \delta_\varrho\) (S.~112) verschwinden\WMark{*)}\PrintNote{R-0131-1}{115}{\WMark{*)}\, Es ist hier, wie gesagt, nur der Fall berücksichtigt, wo die Verzweigungspunkte der Function \(s\) nur paarweise und sich aufhebend zusammenfallen. Im Allgemeinen müssen in einem Punkte von \(T\), wo nach der Auffassung im §.~6 sich aufhebende Verzweigungspunkte zusammenfallen, \(\chi\) und \(\psi\), wenn \(T\) sich um diesen Punkt \(\varrho\) mal windet, unendlich klein werden, wie \(F'(s)\,dz^{\frac{1}{\varrho}-1}\), damit die ersten Glieder in der Entwicklung der darzustellenden Function nach ganzen Potenzen von \((\varDelta z)^{\frac{1}{\varrho}}\) beliebige Werthe annehmen können.}.

Die Function \(\chi\) verschwindet für einen Werth von \(z\), für welchen die einwerthige und für ein endliches \(z\) endliche Function von \(z\)
\[ K(z) = a_0^{\,\nu}\,\chi(s_1)\,\chi(s_2)\Wdots{3}\chi(s_n) = 0 \]
\noindent ist; diese Function wird für ein unendliches \(z\) unendlich von der Ordnung \(m\nu + n\mu\) und ist also eine ganze Function \((m\nu + n\mu)\)ten Grades. Da für die Werthenpaare \((\gamma, \delta)\) zwei Factoren des Products \(\Wprod\limits_{i}\chi(s_i)\) unendlich klein von der ersten Ordnung werden, also \(K(z)\) unendlich klein von der zweiten Ordnung, so wird \(\chi\) ausserdem noch unendlich klein von der ersten Ordnung für
\[ i = m\nu + n\mu - 2r \]
\noindent Werthenpaare von \(s\) und \(z\) oder Punkte von \(T\).

Ist \(\nu > n - 1\), \(\mu > m - 1\), so bleibt der Werth der Function \(\chi\) ungeändert, wenn man
\[ \chi(\overset{\nu}{s},\,\overset{\mu}{z}) + \varrho(\overset{\nu-n}{s},\,\overset{\mu-m}{z})\,F(\overset{n}{s},\,\overset{m}{z}), \]
\noindent worin \(\varrho\) beliebig ist, für \(\chi(\overset{\nu}{s},\,\overset{\mu}{z})\) setzt; es können also
\[ (\nu - n + 1)\,(\mu - m + 1) \]
\noindent von den Coefficienten dieses Ausdrucks willkürlich angenommen werden. Werden nun von den%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0132}{VI}{116}\WHead{L}{116}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0132}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0132}{116}}%
\[
(\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1)
\]
noch übrigen \(r\) als lineare Functionen der übrigen so bestimmt, dass \(\chi\) für die \(r\) Werthenpaare \((\gamma, \delta)\) verschwindet, so enthält die Function \(\chi\) noch
\[
\begin{aligned}
\varepsilon &= (\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1) - r\\
&= n\mu + m\nu - (n - 1)(m - 1) - r + 1
\end{aligned}
\]
willkürliche Constanten. Es ist also
\[
i - \varepsilon = (n - 1)(m - 1) - r - 1 = p - 1.
\]

Nimmt man \(\mu\) und \(\nu\) so an, dass \(\varepsilon > m'\) ist, so kann man \(\chi\) so bestimmen, dass es für \(m'\) beliebig gegebene Werthenpaare unendlich klein von der ersten Ordnung wird, und dann, wenn \(m' > p\), \(\psi\) so einrichten, dass \(\frac{\psi}{\chi}\) für alle übrigen Werthe endlich bleibt. In der That ist \(\psi\) ebenfalls eine lineare homogene Function von \(\varepsilon\) willkürlichen Constanten, und es lassen sich also, wenn \(\varepsilon - i + m' > 1\) ist, \(i - m'\) von ihnen als lineare Functionen der übrigen so bestimmen, dass \(\psi\) für die \(i - m'\) Werthenpaare von \(s\) und \(z\), für welche \(\chi\) noch unendlich klein von der ersten Ordnung wird, ebenfalls verschwindet. Die Function \(\psi\) enthält demnach \(\varepsilon - i + m' = m' - p + 1\) willkürliche Constanten, und \(\frac{\psi}{\chi}\) kann also jede Function \(s'\) darstellen.

\begin{center}
9.
\end{center}

Da die Functionen \(\frac{d\omega}{dz}\) algebraische wie \(s\) verzweigte Functionen von \(z\) sind (§. 5), so lassen sie sich zufolge des eben bewiesenen Satzes rational in \(s\) und \(z\) ausdrücken, und sämmtliche Functionen \(\omega\) als Integrale rationaler Functionen von \(s\) und \(z\).

Ist \(w\) eine allenthalben endliche Function \(\omega\), so wird \(\frac{dw}{dz}\) unendlich von der ersten Ordnung für jeden einfachen Verzweigungspunkt der Fläche \(T\), da \(dw\) und \((dz)^{\frac{1}{2}}\) dort unendlich klein von der ersten Ordnung sind, bleibt aber sonst allenthalben stetig und wird für \(z = \infty\) unendlich klein von der zweiten Ordnung. Umgekehrt bleibt das Integral einer Function, die sich so verhält, allenthalben endlich.

Um diese Function \(\frac{dw}{dz}\) als Quotient zweier ganzen Functionen von \(s\) und \(z\) auszudrücken, muss man (nach §. 8) zum Nenner eine Function nehmen, die verschwindet in den Verzweigungspunkten und für die \(r\) Werthenpaare \((\gamma, \delta)\). Dieser Bedingung genügt man am einfachsten%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0133}{VI}{117}\WHead{R}{117}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0133}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0133}{117}}%
durch eine Function, die nur für diese Werthe 0 wird. Eine solche ist
\[
\frac{\partial F}{\partial s} = a_0 n s^{n-1} + a_1 (n - 1) s^{n-2} + \cdots + a_{n-1}.
\]
Diese wird für ein unendliches \(s\) unendlich von der \((n - 2)\)ten Ordnung (da \(a_0\) dann unendlich klein von der ersten Ordnung wird) und für ein unendliches \(z\) unendlich von der \(m\)ten Ordnung. Damit \(\frac{dw}{dz}\) ausser den Verzweigungspunkten endlich und für ein unendliches \(z\) unendlich klein von der zweiten Ordnung ist, muss also der Zähler eine ganze Function \(\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\) sein, die für die \(r\) Werthenpaare \((\gamma, \delta)\) (S. 112) verschwindet. Demnach ist
\[
w = \int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,dz}{\dfrac{\partial F}{\partial s}} = -\int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,ds}{\dfrac{\partial F}{\partial z}},
\]
worin \(\varphi = 0\) für \(s = \gamma_\varrho\), \(z = \delta_\varrho\), \(\varrho = 1, 2, \Wdots{3}, r\).

Die Function \(\varphi\) enthält \((n - 1)(m - 1)\) constante Coefficienten, und wenn \(r\) von ihnen als lineare Fuuctionen\Sic{19} der übrigen so bestimmt werden, dass \(\varphi = 0\) für die \(r\) Werthenpaare \(s = \gamma\), \(z = \delta\), so bleiben noch \((m - 1)(n - 1) - r\) oder \(p\) willkürlich, und es erhält \(\varphi\) die Form
\[
\alpha_1\varphi_1 + \alpha_2\varphi_2 + \cdots + \alpha_p\varphi_p,
\]
worin \(\varphi_1, \varphi_2, \Wdots{3}, \varphi_p\) besondere Functionen \(\varphi\), von denen keine eine lineare Function der übrigen ist, und \(\alpha_1, \alpha_2, \Wdots{4}\ \alpha_p\) beliebige Constanten sind. Als allgemeiner Ausdruck von \(w\) ergiebt sich, wie oben auf anderem Wege
\[
\alpha_1 w_1 + \alpha_2 w_2\Sic{20} + \alpha_p w_p + \text{const.}
\]

Die nicht allenthalben endlich bleibenden Functionen \(\omega\) und also die Integrale zweiter und dritter Gattung lassen sich nach denselben Principien rational in \(s\) und \(z\) ausdrücken, wobei wir indess hier nicht verweilen, da die allgemeinen Regeln des vorigen Paragraphen keiner weitern Erläuterung bedürfen und zur Betrachtung bestimmter Formen dieser Integrale erst die Theorie der \(\vartheta\)-Functionen Anlass giebt.

\begin{center}
10.
\end{center}

Die Function \(\varphi\) wird ausser für die \(r\) Werthenpaare \((\gamma, \delta)\) noch für \(m(n - 2) + n(m - 2) - 2r\) oder \(2(p - 1)\) der Gleichung \(F = 0\) genügende Werthenpaare von \(s\) und \(z\) unendlich klein von der ersten Ordnung. Sind nun
\[
\varphi^{(1)} = \alpha_1{}^{(1)}\varphi_1 + \alpha_2{}^{(1)}\varphi_2 + \cdots + \alpha_p{}^{(1)}\varphi_p
\]
und
\[
\varphi^{(2)} = \alpha_1{}^{(2)}\varphi_1 + \alpha_2{}^{(2)}\varphi_2 + \cdots + \alpha_p{}^{(2)}\varphi_p
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0134}{VI}{118}\WHead{L}{118}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0134}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0134}{118}}%
\noindent zwei beliebige Functionen \(\varphi\), so kann man in dem Ausdrucke \(\frac{\varphi^{(2)}}{\varphi^{(1)}}\) den Nenner so bestimmen, dass er für \(p - 1\) beliebig gegebene der Gleichung \(F = 0\) genügende Werthenpaare von \(s\) und \(z\) gleich Null wird, und dann den Zähler so, dass er für \(p - 2\) von den übrigen Werthenpaaren, für welche \(\varphi^{(1)}\) noch gleich 0 wird, gleichfalls verschwindet. Er ist dann noch eine lineare Function von zwei willkürlichen Constanten und folglich ein allgemeiner Ausdruck einer Function, die nur für \(p\) Punkte der Fläche \(T\) unendlich von der ersten Ordnung wird. Eine Function, die für weniger als \(p\) Punkte unendlich wird, bildet einen speciellen Fall dieser Function; es lassen sich daher alle Functionen, die für weniger als \(p + 1\) Punkte der Fläche \(T\) unendlich von der ersten Ordnung werden, in der Form \(\frac{\varphi^{(2)}}{\varphi^{(1)}}\) oder in der Form \(\frac{dw^{(2)}}{dw^{(1)}}\), wenn \(w^{(1)}\) und \(w^{(2)}\) zwei allenthalben endliche Integrale rationaler Functionen von \(s\) und \(z\) sind, darstellen.

\begin{center}
11.
\end{center}

Eine wie \(T\) verzweigte Function \(z_1\) von \(z\), die für \(n_1\) Punkte dieser Fläche unendlich von der ersten Ordnung wird, ist nach dem Früheren (S. 108) die Wurzel einer Gleichung von der Form
\[
G(\overset{n}{z_1},\ \overset{n_1}{z}) = 0
\]
und nimmt daher jeden Werth für \(n_1\) Punkte der Fläche \(T\) an. Wenn man sich also jeden Punkt von \(T\) durch einen den Werth von \(z_1\) in diesem Punkte geometrisch repräsentirenden Punkt einer Ebene abgebildet denkt, so bildet die Gesammtheit dieser Punkte eine in der \(z_1\)-Ebene allenthalben \(n_1\)fach ausgebreitete und die Fläche \(T\) --- bekanntlich in den kleinsten Theilen ähnlich --- abbildende Fläche \(T_1\). Jedem Punkt in der einen Fläche entspricht dann \textit{ein} Punkt in der andern. Die Functionen \(\omega\) oder die Integrale wie \(T\) verzweigter Functionen von \(z\) gehen daher, wenn man für \(z\) als unabhängig veränderliche Grösse \(z_1\) einführt, in Functionen über, welche in der Fläche \(T_1\) allenthalben \textit{einen} bestimmten Werth und dieselben Unstetigkeiten haben, wie die Functionen \(\omega\) in den entsprechenden Punkten von \(T\), und welche folglich Integrale wie \(T_1\) verzweigter Functionen von \(z_1\) sind.

Bezeichnet \(s_1\) irgend eine andere wie \(T\) verzweigte Function von \(z\), die für \(m_1\) Punkte von \(T\) und also auch von \(T_1\) unendlich von der ersten Ordnung wird, so findet (§. 5) zwischen \(s_1\) und \(z_1\) eine Gleichung von der Form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0135}{VI}{119}\WHead{R}{119}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0135}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0135}{119}}%
\[
F_1(\overset{n_1}{s_1},\ \overset{m_1}{z_1}) = 0
\]
statt, worin \(F_1\) eine Potenz einer unzerfällbaren ganzen Function von \(s_1\) und \(z_1\) ist, und es lassen sich, wenn diese Potenz die erste ist, alle wie \(T_1\) verzweigten Functionen von \(z_1\), folglich alle rationalen Functionen von \(s\) und \(z\) rational in \(s_1\) und \(z_1\) ausdrücken (§. 8).

Die Gleichung \(F(\overset{n}{s},\ \overset{m}{z}) = 0\) kann also durch eine rationale Substitution in \(F\Sic{21}(\overset{n_1}{s_1},\ \overset{m_1}{z_1}) = 0\) und diese in jene transformirt werden.

Die Grössengebiete \((s, z)\) und \((s_1, z_1)\) sind gleichvielfach zusammenhängend, da jedem Punkte des einen \textit{ein} Punkt des andern entspricht. Bezeichnet daher \(r_1\) die Anzahl der Fälle, in welchen \(s_1\) und \(z_1\) für zwei verschiedene Punkte des Grössengebiets \((s_1, z_1)\) beide denselben Werth annehmen und folglich gleichzeitig \(F_1\), \(\frac{\partial F_1}{\partial s_1}\) und \(\frac{\partial F_1}{\partial z_1}\) gleich 0 und
\[
\frac{\partial^2 F_1}{\partial s_1{}^2}\,\frac{\partial^2 F_1}{\partial z_1{}^2} - \left(\frac{\partial^2 F_1}{\partial s_1\,\partial z_1}\right)^2
\]
nicht Null ist, so muss
\[
(n_1 - 1)(m_1 - 1) - r_1 = p = (n - 1)(m - 1) - r
\]
sein.

\begin{center}
12.
\end{center}

Man betrachte nun als zu Einer \textit{Klasse} gehörend \textit{alle irreductiblen algebraischen Gleichungen zwischen zwei veränderlichen Grössen, welche sich durch rationale Substitutionen in einander transformiren lassen}, so dass \(F(s, z) = 0\) und \(F_1(s_1, z_1) = 0\) zu derselben Klasse gehören, wenn sich für \(s\) und \(z\) solche rationale Functionen von \(s_1\) und \(z_1\) setzen lassen, dass \(F(s, z) = 0\) in \(F_1(s_1, z_1) = 0\) übergeht und zugleich \(s_1\) und \(z_1\) rationale Functionen von \(s\) und \(z\) sind.

Die rationalen Functionen von \(s\) und \(z\) bilden, als Functionen von irgend einer von ihnen \(\zeta\) betrachtet, ein System gleichverzweigter algebraischer Functionen. Auf diese Weise führt jede Gleichung offenbar zu einer Klasse von Systemen gleichverzweigter algebraischer Functionen, welche sich durch Einführung einer Function des Systems als unabhängig veränderlicher Grösse in einander transformiren lassen und zwar alle Gleichungen Einer Klasse zu derselben Klasse von Systemen algebraischer Functionen, und umgekehrt führt (§. 11) jede Klasse von solchen Systemen zu Einer Klasse von Gleichungen.

Ist das Grössengebiet \((s, z)\) \((2p + 1)\)fach zusammenhängend und%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0136}{VI}{120}\WHead{L}{120}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0136}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0136}{120}}%
die Function \(\zeta\) in \(\mu\) Punkten desselben unendlich von der ersten Ordnung, so ist die Anzahl der Verzweigungswerthe der gleichverzweigten Functionen von \(\zeta\), welche durch die übrigen rationalen Functionen von \(s\) und \(z\) gebildet werden, \(2(\mu+p-1)\), und die Anzahl der willkürlichen Constanten in der Function \(\zeta\) \(2\mu-p+1\) (§. 5). Diese lassen sich so bestimmen, dass \(2\mu-p+1\) Verzweigungswerthe gegebene Werthe annehmen, wenn diese Verzweigungswerthe von einander unabhängige Functionen von ihnen sind, und zwar nur auf eine endliche Anzahl Arten, da die Bedingungsgleichungen algebraisch sind. In jeder Klasse von Systemen gleichverzweigter \((2p+1)\)fach zusammenhängender Functionen giebt es daher eine endliche Anzahl von Systemen \(\mu\)werthiger Functionen, in welchen \(2\mu-p+1\) Verzweigungswerthe gegebene Werthe annehmen. Wenn andererseits die \(2(\mu+p-1)\) Verzweigungspunkte einer die \(\zeta\)-Ebene allenthalben \(\mu\)fach bedeckenden \((2p+1)\)fach zusammenhängenden Fläche beliebig gegeben sind, so giebt es (§§. 3---5) immer ein System wie diese Fläche verzweigter algebraischer Functionen von \(\zeta\). Die \(3p-3\) übrigen Verzweigungswerthe in jenen Systemen gleichverzweigter \(\mu\)werthiger Functionen können daher beliebige Werthe annehmen; und es hängt also eine Klasse von Systemen gleichverzweigter \((2p+1)\)fach zusammenhängender Functionen und die zu ihr gehörende Klasse algebraischer Gleichungen von \(3p-3\) stetig veränderlichen Grössen ab, welche die Moduln dieser Klasse genannt werden sollen.

Diese Bestimmung der Anzahl der Moduln einer Klasse \((2p+1)\)fach zusammenhängender algebraischer Functionen gilt jedoch nur unter der Voraussetzung, dass es \(2\mu-p+1\) Verzweigungswerthe giebt, welche von einander unabhängige Functionen der willkürlichen Constanten in der Function \(\zeta\) sind. Diese Voraussetzung trifft nur zu, wenn \(p>1\), und die Anzahl der Moduln ist nur dann \(=3p-3\), für \(p=1\) aber \(=1\). Die directe Untersuchung derselben wird indess schwierig durch die Art und Weise, wie die willkürlichen Constanten in \(\zeta\) enthalten sind. Man führe deshalb in einem Systeme gleichverzweigter \((2p+1)\)fach zusammenhängender Functionen, um die Anzahl der Moduln zu bestimmen, als unabhängig veränderliche Grösse nicht eine dieser Functionen, sondern ein allenthalben endliches Integral einer solchen Function ein.

Die Werthe, welche die Function \(w\) von \(z\) innerhalb der Fläche \(T'\) annimmt, werden geometrisch repräsentirt durch eine einen endlichen Theil der \(w\)-Ebene einfach oder mehrfach bedeckende und die Fläche \(T'\) (in den kleinsten Theilen ähnlich) abbildende Fläche, welche durch \(S\) bezeichnet werden soll. Da \(w\) auf der positiven Seite des%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0137}{VI}{121}\WHead{R}{121}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0137}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0137}{121}}%
\(\nu\)ten Querschnitts um die Constante \(k^{(\nu)}\) grösser ist, als auf der negativen, so besteht die Begrenzung von \(S\) aus Paaren von parallelen Curven, welche denselben Theil des \(T'\) begrenzenden Schnittsystems abbilden, und es wird die Ortsverschiedenheit der entsprechenden Punkte in den parallelen, den \(\nu\)ten Querschnitt abbildenden Begrenzungstheilen von \(S\) durch die complexe Grösse \(k^{(\nu)}\) ausgedrückt. Die Anzahl der einfachen Verzweigungspunkte der Fläche \(S\) ist \(2p-2\), da \(dw\) in \(2p-2\) Punkten der Fläche \(T\) unendlich klein von der zweiten Ordnung wird. Die rationalen Functionen von \(s\) und \(z\) sind dann Functionen von \(w\), welche für jeden Punkt von \(S\) Einen bestimmten, wo sie nicht unendlich werden, stetig sich ändernden Werth haben und in den entsprechenden Punkten paralleler Begrenzungstheile denselben Werth annehmen. Sie bilden daher ein System gleichverzweigter und \(2p\)fach periodischer Functionen von \(w\). Es lässt sich nun (auf ähnlichem Wege, wie in den §§. 3---5) zeigen, dass, die \(2p-2\) Verzweigungspunkte und die \(2p\) Ortsverschiedenheiten paralleler Begrenzungstheile der Fläche \(S\) als willkürlich gegeben vorausgesetzt, immer ein System wie diese Fläche verzweigter Functionen existirt, welche in den entsprechenden Punkten paralleler Begrenzungstheile denselben Werth annehmen und also \(2p\)fach periodisch sind, und die, als Functionen von einer von ihnen betrachtet, ein System gleichverzweigter \((2p+1)\)fach zusammenhängender algebraischer Functionen bilden, folglich zu einer Klasse von \((2p+1)\)fach zusammenhängenden algebraischen Functionen führen. In der That ergiebt sich nach dem \textls{Dirichlet}’schen Princip, dass in der Fläche \(S\) eine Function von \(w\) bis auf eine additive Constante bestimmt ist durch die Bedingungen, im Innern von \(S\) beliebig gegebene Unstetigkeiten von der Form wie \(\omega\) in \(T'\) anzunehmen und in den entsprechenden Punkten paralleler Begrenzungstheile um Constanten, deren reeller Theil gegeben ist, verschiedene Werthe zu erhalten. Hieraus schliesst man ähnlich, wie im §. 5, die Möglichkeit von Functionen, welche nur in einzelnen Punkten von \(S\) unstetig werden und in den entsprechenden Punkten paralleler Begrenzungstheile denselben Werth annehmen. Wird eine solche Function \(z\) in \(n\) Punkten von \(S\) unendlich von der ersten Ordnung und sonst nicht unstetig, so nimmt sie jeden complexen Werth in \(n\) Punkten von \(S\) an; denn wenn \(a\) eine beliebige Constante ist, so ist \(\int d\log(z-a)\), um \(S\) erstreckt, \(=0\), da die Integration durch parallele Begrenzungstheile sich aufhebt, und es wird daher \(z-a\) in \(S\) ebenso oft unendlich klein, als unendlich von der ersten Ordnung. Die Werthe, welche \(z\) annimmt, werden folglich durch eine über die \(z\)-Ebene allenthalben \(n\)fach ausgebreitete Fläche repräsentirt, und die übrigen ebenso%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0138}{VI}{122}\WHead{L}{122}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0138}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0138}{122}}%
verzweigten und periodischen Functionen von \(w\) bilden daher ein System wie diese Fläche verzweigter \((2p+1)\)fach zusammenhängender algebraischer Functionen von \(z\), w. z. b. w.

Für eine beliebig gegebene Klasse \((2p+1)\)fach zusammenhängender algebraischer Functionen kann man nun in dem als unabhängig veränderliche Grösse einzuführenden
\[
w=\alpha_1w_1+\alpha_2w_2+\Wcdots{3}+\alpha_pw_p+c
\]
die Grössen \(\alpha\) so bestimmen, dass \(p\) von den \(2p\) Periodicitätsmoduln gegebene Werthe annehmen, und \(c\) wenn \(p>1\) so, dass einer von den \(2p-2\) Verzweigungswerthen der periodischen Functionen von \(w\) einen gegebenen Werth erhält. Dadurch ist \(w\) völlig bestimmt, und also sind es auch die \(3p-3\) übrigen Grössen, von denen die Verzweigungsart und Periodicität jener Functionen von \(w\) abhängt; und da jedweden Werthen dieser \(3p-3\) Grössen eine Klasse von \((2p+1)\)fach zusammenhängenden algebraischen Functionen entspricht, so hängt eine solche von \(3p-3\) unabhängig veränderlichen Grössen ab.

Wenn \(p=1\) ist, so ist kein Verzweigungspunkt vorhanden, und es lässt sich in
\[
w=\alpha_1w_1+c
\]
die Grösse \(\alpha_1\) so bestimmen, dass \textit{ein} Periodicitätsmodul einen gegebenen Werth erhält, und dadurch ist der andere Periodicitätsmodul bestimmt. Die Anzahl der Moduln einer Klasse ist also dann \(=1\).

\begin{center}
13.
\end{center}

Nach den obigen (im §. 11 entwickelten) Principien der Transformation muss man, um eine beliebig gegebene Gleichung \(F(s,z)=0\) durch eine rationale Substitution in eine Gleichung derselben Klasse
\[
F_1(\overset{n_1}{s_1},\overset{m_1}{z_1})=0
\]
von möglichst niedrigem Grade zu transformiren, zuerst für \(z_1\) einen rationalen Ausdruck in \(s\) und \(z\), \(r(s,z)\), so bestimmen, dass \(n_1\) möglichst klein wird, und dann \(s_1\) gleich einem andern rationalen Ausdrucke \(r'(s,z)\) so, dass \(m_1\) möglichst klein wird und zugleich die zu einem beliebigen Werthe von \(z_1\) gehörigen Werthe von \(s_1\) nicht in Gruppen unter einander gleicher zerfallen, so dass \(F_1(\overset{n_1}{s_1},\overset{m_1}{z_1})\) nicht eine höhere Potenz einer unzerfällbaren Function sein kann.

Wenn das Grössengebiet \((s,z)\) \((2p+1)\)fach zusammenhängend ist, so ist der kleinste Werth, den \(n_1\) annehmen kann, allgemein zu reden,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0139}{VI}{123}\WHead{R}{123}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0139}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0139}{123}}%
\(\geqq\frac{p}{2}+1\) (§. 5) und die Anzahl der Fälle, in denen \(s_1\) und \(z_1\) für zwei verschiedene Punkte des Grössengebiets beide denselben Werth annehmen,
\[
=(n_1-1)(m_1-1)-p.
\]

In einer Klasse von algebraischen Gleichungen zwischen zwei veränderlichen Grössen haben demnach, wenn ihre Moduln nicht besonderen Bedingungsgleichungen genügen, die Gleichungen niedrigsten Grades folgende Form:
\[
\begin{array}{@{}l@{\qquad}l@{\ \ }l@{\quad}l@{\quad}l@{}}
 & \text{für} & p=1, & F(\overset{2}{s},\overset{2}{z})=0, & r=0\\[1ex]
 & & p=2, & F(\overset{2}{s},\overset{3}{z})=0, & r=0\\[1ex]
 & & p=2\mu-3, & F(\overset{\mu}{s},\overset{\mu}{z})=0, & r=(\mu-2)^2\\[-.6ex]
p>2 & & & & \\[-.6ex]
 & & p=2\mu-2, & F(\overset{\mu}{s},\overset{\mu}{z})=0, & r=(\mu-1)(\mu-3).
\end{array}
\]

Von den Coefficienten der Potenzen von \(s\) und \(z\) in den ganzen Functionen \(F\) müssen \(r\) als lineare homogene Functionen der übrigen so bestimmt werden, dass \(\dfrac{\partial F}{\partial s}\) und \(\dfrac{\partial F}{\partial z}\) für \(r\) der Gleichung \(F=0\) genügende Werthenpaare gleichzeitig verschwinden. Die rationalen Functionen von \(s\) und \(z\), als Functionen von einer von ihnen betrachtet, stellen dann alle Systeme \((2p+1)\)fach zusammenhängender algebraischer Functionen dar.

\begin{center}
14.
\end{center}

Ich benutze nun nach \textls{Jacobi} (Journ. f. Math. Bd. 9 Nr. 32 §. 8\WMark{*)}\PrintNote{R-0139-1}{123}{\WMark{*)}\, Jacobi’s gesammelte Werke Bd. II, S. 15.\hfill W.}) das \textls{Abel}’sche Additionstheorem zur Integration eines Systems von Differentialgleichungen; ich werde mich dabei auf das beschränken, was in dieser Abhandlung später nöthig ist.

Führt man in einem allenthalben endlichen Integrale \(w\) einer rationalen Function von \(s\) und \(z\) als unabhängig veränderliche Grösse eine rationale Function von \(s\) und \(z\), \(\zeta\), ein, die für \(m\) Werthenpaare von \(s\) und \(z\) unendlich von der ersten Ordnung wird, so ist \(\dfrac{dw}{dz}\Sic{22}\) eine \(m\)werthige Function von \(\zeta\). Bezeichnet man die \(m\) Werthe von \(w\) für dasselbe \(\zeta\) durch \(w^{(1)}\), \(w^{(2)}\), \Wdots{3}, \(w^{(m)}\), so ist
\[
\frac{dw^{(1)}}{d\zeta}+\frac{dw^{(2)}}{d\zeta}+\Wcdots{3}+\frac{dw^{(m)}}{d\zeta}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0140}{VI}{124}\WHead{L}{124}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0140}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0140}{124}}%
\noindent eine einwerthige Function von \(\zeta\), deren Integral allenthalben endlich bleibt, und folglich ist auch \(\int d\,(w^{(1)} + w^{(2)} + \Wcdots{3} + w^{(m)})\) allenthalben einwerthig und endlich, mithin constant. Auf ähnliche Weise findet sich, wenn \(\omega^{(1)}, \omega^{(2)}, \Wdots{3}\ \omega^{(m)}\) die demselben \(\zeta\) entsprechenden Werthe eines beliebigen Integrals \(\omega\) einer rationalen Function von \(s\) und \(z\) bezeichnen, \(\int d(\omega^{(1)} + \omega^{(2)} + \Wcdots{3} + \omega^{(m)})\) bis auf eine additive Constante aus den Unstetigkeiten von \(\omega\) und zwar als Summe von einer rationalen Function und mit constanten Coefficienten versehenen Logarithmen rationaler Functionen von \(\zeta\).

Mittelst dieses Satzes lassen sich, wie jetzt gezeigt werden soll, folgende \(p\) gleichzeitige Differentialgleichungen zwischen den \(p + 1\) der Gleichung \(F(s, z) = 0\) genügenden Werthenpaaren von \(s\) und \(z\), \((s_1, z_1), (s_2, z_2), \Wdots{3}, (s_{p+1}, z_{p+1})\)
\[
\frac{\varphi_\pi(s_1, z_1)\,dz_1}{\dfrac{\partial F(s_1, z_1)}{\partial s_1}} + \frac{\varphi_\pi(s_2, z_2)\,dz_2}{\dfrac{\partial F(s_2, z_2)}{\partial s_2}} + \Wcdots{3} + \frac{\varphi_\pi(s_{p+1}, z_{p+1})\,dz_{p+1}}{\dfrac{\partial F(s_{p+1}, z_{p+1})}{\partial s_{p+1}}} = 0
\]
\noindent für \(\pi = 1, 2, \Wdots{3}, p\), allgemein oder vollständig (complete) integriren.

Durch diese Differentialgleichungen sind \(p\) von den Grössenpaaren \((s_\mu, z_\mu)\) als Functionen des einen noch übrigen völlig bestimmt, wenn für einen beliebigen Werth des letzteren die Werthe der übrigen gegeben werden. Wenn man also diese \(p + 1\) Grössenpaare als Functionen \textit{einer} veränderlichen Grösse \(\zeta\) so bestimmt, dass sie für denselben Werth 0 dieser Grösse \textit{beliebig} gegebene Anfangswerthe \((s_1^0, z_1^0), (s_2^0, z_2^0), \Wdots{3}, (s_{p+1}^0, z_{p+1}^0)\) annehmen und den Differentialgleichungen genügen, so hat man dadurch die Differentialgleichungen allgemein integrirt. Nun lässt sich die Grösse \(\frac{1}{\zeta}\) als einwerthige und folglich rationale Function von \((s, z)\) immer so bestimmen, dass sie nur für alle oder einige von den \(p + 1\) Werthenpaaren \((s_\mu^0, z_\mu^0)\) unendlich und für diese nur unendlich von der ersten Ordnung wird, da sich in dem Ausdrucke
\[
\sum_{\mu=1}^{\mu=p+1} \beta_\mu t(s_\mu^0, z_\mu^0) + \sum_{\mu=1}^{\mu=p} \alpha_\mu w_\mu + \text{const.}
\]
\noindent die Verhältnisse der Grössen \(\alpha\) und \(\beta\) immer so bestimmen lassen, dass die Periodicitätsmoduln sämmtlich 0 werden. Es genügen dann, wenn kein \(\beta = 0\) ist, den zu lösenden Differentialgleichungen die \(p + 1\) Zweige der \((p + 1)\)werthigen gleichverzweigten Functionen \(s\) und \(z\) von \(\zeta\), \((s_1, z_1), (s_2, z_2), \Wdots{3}, (s_{p+1}, z_{p+1})\), welche für \(\zeta = 0\) die Werthe \((s_1^0, z_1^0), (s_2^0, z_2^0), \Wdots{3}, (s_{p+1}^0, z_{p+1}^0)\) annehmen. Wenn aber%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0141}{VI}{125}\WHead{R}{125}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0141}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0141}{125}}%
von den Grössen \(\beta\) einige, etwa die \(p + 1 - m\) letzten gleich 0 werden, so werden die zu lösenden Differentialgleichungen befriedigt durch die \(m\) Zweige der \(m\)werthigen Functionen \(s\) und \(z\) von \(\zeta\), \((s_1, z_1), (s_2, z_2), \Wdots{3}, (s_m, z_m)\), welche für \(\zeta = 0\) gleich \((s_1^0, z_1^0), (s_2^0, z_2^0), \Wdots{3}, (s_m^0, z_m^0)\) werden, und durch constante, also ihren Anfangswerthen \(s_{m+1}^0, \Wdots{3}, z_{p+1}^0\) gleiche Werthe der Grössen \(s_{m+1}, z_{m+1}; \Wdots{3}; s_{p+1}, z_{p+1}\). Im letzteren Falle sind von den \(p\) linearen homogenen Gleichungen
\[
\sum_{\mu=1}^{\mu=m} \frac{\varphi_\pi(s_\mu, z_\mu)\,dz_\mu}{\dfrac{\partial F(s_\mu, z_\mu)}{\partial s_\mu}} = 0
\]
\noindent für \(\pi = 1, 2, \Wdots{3}, p\) zwischen den Grössen \(\dfrac{dz_\mu}{\dfrac{\partial F(s_\mu, z_\mu)}{\partial s_\mu}}\) \(p + 1 - m\) eine Folge der übrigen; es ergeben sich hieraus \(p + 1 - m\) Bedingungsgleichungen, welche, damit dieser Fall eintritt, zwischen den Functionen \((s_1, z_1), \Wdots{3}, (s_m, z_m)\) und also auch zwischen ihren Anfangswerthen \((s_1^0, z_1^0), \Wdots{3}, (s_m^0, z_m^0)\) erfüllt sein müssen, und es können daher von diesen, wie oben (§. 5) gefunden, nur \(2m - p - 1\) beliebig gegeben werden.

\begin{center}
15.
\end{center}

Es sei nun
\[
\int \frac{\varphi_\pi(s, z)\,dz}{\dfrac{\partial F(s, z)}{\partial s}} + \text{const.},
\]
\noindent durch das Innere von \(T'\) integrirt, gleich \(w_\pi\) und der Periodicitätsmodul von \(w_\pi\) für den \(\nu\)ten Querschnitt gleich \(k_\pi^{(\nu)}\), so dass sich die Functionen \(w_1, w_2, \Wdots{3}, w_p\) des Grössenpaars \((s, z)\) beim Uebertritt des Punkts \((s, z)\) von der negativen auf die positive Seite des \(\nu\)ten Querschnitts gleichzeitig um \(k_1^{(\nu)}, k_2^{(\nu)}, \Wdots{3}, k_p^{(\nu)}\) ändern. Zur Abkürzung mag ein System von \(p\) Grössen \((b_1, b_2, \Wdots{3}, b_p)\) einem andern \((a_1, a_2, \Wdots{3}, a_p)\) \textit{congruent nach 2\(p\) Systemen zusammengehöriger Moduln} genannt werden, wenn es aus ihm durch gleichzeitige Aenderungen sämmtlicher Grössen um zusammengehörige Moduln erhalten werden kann. Ist der Modul der \(\pi\)ten Grösse im \(\nu\)ten Systeme \(= k_\pi^{(\nu)}\), so heisst demnach
\[
(b_1, b_2, \Wdots{3}, b_p) \equiv (a_1, a_2, \Wdots{3}, a_p),
\]
\noindent wenn
\[
b_\pi = a_\pi + \sum_{\nu=1}^{\nu=2p} m_\nu k_\pi^{(\nu)}
\]
\noindent für \(\pi = 1, 2, \Wdots{3}, p\) und \(m_1, m_2, \Wdots{3}, m_{2p}\) ganze Zahlen sind.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0142}{VI}{126}\WHead{L}{126}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0142}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0142}{126}}%
Da sich \(p\) beliebige Grössen \(a_1, a_2, \Wdots{3}, a_p\) immer und nur auf eine Weise in die Form \(a_\pi = \Wsum\limits_{\nu=1}^{\nu=2p} \xi_\nu k_\pi^{(\nu)}\) setzen lassen, so dass die \(2p\) Grössen \(\xi\) reell sind, und durch Aenderung dieser Grössen \(\xi\) um ganze Zahlen alle congruenten Systeme und nur diese sich ergeben, so erhält man aus jeder Reihe congruenter Systeme eins und nur eins, wenn man in diesen Ausdrücken jede Grösse \(\xi\) alle Werthe von einem beliebigen Werthe bis zu einem um 1 grösseren, einen der beiden Grenzwerthe eingeschlossen, stetig durchlaufen lässt.

Dieses festgesetzt, folgt aus den obigen Differentialgleichungen oder aus den \(p\) Gleichungen
\[
\sum_{\mu=1}^{\mu=p+1} dw_\pi^{(\mu)} = 0\ \text{ für }\ \pi = 1, 2, \Wdots{3}, p
\]
\noindent durch Integration
\[
(\Wsum w_1^{(\mu)}, \Wsum w_2^{(\mu)}, \Wdots{3}, \Wsum w_p^{(\mu)}) \equiv (c_1, c_2, \Wdots{3}, c_p),
\]
\noindent worin \(c_1, c_2, \Wdots{3}, c_p\) constante von den Werthen \((s^0, z^0)\) abhängige Grössen sind.

\begin{center}
16.
\end{center}

Drückt man \(\zeta\) als Quotienten zweier ganzen Functionen von \(s\) und \(z\), \(\frac{\chi}{\psi}\), aus, so sind die Grössenpaare \((s_1, z_1), \Wdots{3}, (s_m, z_m)\) die gemeinschaftlichen Wurzeln der Gleichungen \(F = 0\) und \(\frac{\chi}{\psi} = \zeta\). Da die ganze Function
\[
\chi - \zeta\psi = f(s, z)
\]
\noindent für alle Werthenpaare, für welche \(\chi\) und \(\psi\) gleichzeitig verschwinden ebenfalls, was auch \(\zeta\) sei, verschwindet, so können die Grössenpaare \((s_1, z_1), \Wdots{3}, (s_m, z_m)\) auch definirt werden als gemeinschaftliche Wurzeln der Gleichung \(F = 0\) und einer Gleichung \(f(s, z) = 0\), deren Coefficienten so sich ändern, dass alle übrigen gemeinschaftlichen Wurzeln constant bleiben. Wenn \(m < p + 1\), kann \(\zeta\) in der Form \(\frac{\varphi^{(1)}}{\varphi^{(2)}}\) dargestellt werden (§. 10) und \(f\) in der Form
\[
\varphi^{(1)} - \zeta\varphi^{(2)} = \varphi^{(3)}.
\]
\noindent Die allgemeinsten Werthe der den \(p\) Gleichungen
\[
\sum_{\mu=1}^{\mu=p} dw_\pi^{(\mu)} = 0\ \text{ für }\ \pi = 1, 2, \Wdots{3}, p
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0143}{VI}{127}\WHead{R}{127}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0143}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0143}{127}}%
\noindent genügenden Functionenpaare \((s_1, z_1), \Wdots{3}, (s_p, z_p)\) werden daher gebildet durch \(p\) gemeinschaftliche Wurzeln der Gleichungen \(F = 0\) und \(\varphi = 0\), welche so sich ändern, dass die übrigen gemeinschaftlichen Wurzeln constant bleiben. Hieraus folgt leicht der später nöthige Satz, dass die Aufgabe, \(p - 1\) von den \(2p - 2\) Grössenpaaren \((s_1, z_1), \Wdots{3}, (s_{2p-2}, z_{2p-2})\) als Functionen der \(p - 1\) übrigen so zu bestimmen, dass die \(p\) Gleichungen
\[
\sum_{\mu=1}^{\mu=2p-2} dw_\pi^{(\mu)} = 0\ \text{ für }\ \pi = 1, 2, \Wdots{3}, p
\]
\noindent erfüllt werden, völlig allgemein gelöst wird, wenn man für diese \(2p - 2\) Grössenpaare die von den \(r\) Wurzeln \(s = \gamma_\varrho\), \(z = \delta_\varrho\) (§. 6) verschiedenen gemeinschaftlichen Wurzeln der Gleichungen \(F = 0\) und \(\varphi = 0\) oder die \(2p - 2\) Werthenpaare nimmt, für welche \(dw\) unendlich klein von der zweiten Ordnung wird, und dass diese Aufgabe daher nur \textit{eine} Lösung zulässt. Solche Grössenpaare sollen \textit{durch die Gleichung \(\varphi = 0\) verknüpft} heissen. Infolge der Gleichungen
\[
\sum_1^{2p-2} dw_\pi^{(\mu)} = 0\ \text{ wird }\ \Bigl(\sum_1^{2p-2} w_1^{(\mu)}, \ \sum_1^{2p-2} w_2^{(\mu)}, \Wdots{3}, \ \sum_1^{2p-2} w_p^{(\mu)}\Bigr),
\]
\noindent die Summe über solche Grössenpaare ausgedehnt, congruent einem constanten Grössensysteme \((c_1, c_2, \Wdots{3}, c_p)\), worin \(c_\pi\) nur von der additiven Constante in der Function \(w_\pi\) oder dem Anfangswerthe des sie ausdrückenden Integrals abhängt.

\begin{center}
\textbf{Zweite Abtheilung.}
\end{center}

\begin{center}
17.
\end{center}

Für die ferneren Untersuchungen über Integrale von algebraischen, \((2p + 1)\)fach zusammenhängenden Functionen ist die Betrachtung einer \(p\)fach unendlichen \(\vartheta\)-Reihe von grossem Nutzen, d. h. einer \(p\)fach unendlichen Reihe, in welcher der Logarithmus des allgemeinen Gliedes eine ganze Function zweiten Grades der Stellenzeiger ist. Es sei in dieser Function für ein Glied, dessen Stellenzeiger \(m_1, m_2, \Wdots{3}, m_p\) sind, der Coefficient des Quadrats \(m_\mu^2\) gleich \(a_{\mu, \mu}\), des doppelten Products \(m_\mu m_{\mu'}\) gleich \(a_{\mu, \mu'} = a_{\mu', \mu}\), der doppelten Grösse \(m_\mu\) gleich \(v_\mu\), und das constante Glied \(= 0\). Die Summe der Reihe, über alle ganzen positiven oder negativen Werthe der Grössen \(m\) ausgedehnt, werde als Function der \(p\) Grössen \(v\) betrachtet und durch \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) bezeichnet, so dass%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0144}{VI}{128}\WHead{L}{128}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0144}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0144}{128}}%
\[
\vartheta(v_1, v_2, \Wdots{3}, v_p) = \left(\sum_{-\infty}^{\infty}\right)^{p} e^{\left(\Wsum\limits_{1}^{p}\right)^{2} a_{\mu,\mu'} m_\mu m_{\mu'} + 2 \Wsum\limits_{1}^{p} v_\mu m_\mu} ,
\tag*{(1.)}
\]

\noindent worin die Summationen im Exponenten sich auf \(\mu\) und \(\mu'\), die äusseren Summationen auf \(m_1, m_2, \Wdots{3}, m_p\) beziehen. Damit diese Reihe convergirt, muss der reelle Theil von \(\left(\Wsum\limits_{1}^{p}\right)^{2} a_{\mu,\mu'} m_\mu m_{\mu'}\) wesentlich negativ sein oder, als eine Summe von positiven oder negativen Quadraten reeller linearer von einander unabhängiger Functionen der Grössen \(m\) dargestellt, aus \(p\) negativen Quadraten zusammengesetzt sein.

Die Function \(\vartheta\) hat die Eigenschaft, dass es Systeme von gleichzeitigen Aenderungen der \(p\) Grössen \(v\) giebt, durch welche \(\log\vartheta\) nur um eine lineare Function der Grössen \(v\) geändert wird, und zwar \(2p\) von einander unabhängige Systeme (d. h. von denen keins eine Folge der übrigen ist). Denn man hat, die ungeändert bleibenden Grössen \(v\) unter dem Functionszeichen \(\vartheta\) weglassend, für \(\mu = 1, 2, \Wdots{3}, p\)
\[
\vartheta = \vartheta(v_\mu + \pi i) \quad\text{und}
\tag*{(2.)}
\]
\[
\vartheta = e^{2 v_\mu + a_{\mu,\mu}} \vartheta(v_1 + a_{1,\mu}, v_2 + a_{2,\mu}, \Wdots{3}, v_p + a_{p,\mu}),
\tag*{(3.)}
\]

\noindent wie sich sofort ergiebt, wenn man in der Reihe für \(\vartheta\) den Stellenzeiger \(m_\mu\) in \(m_\mu + 1\) verwandelt, wodurch sie, während ihr Werth ungeändert bleibt, in den Ausdruck zur Rechten übergeht.

Die Function \(\vartheta\) ist durch diese Relationen und durch die Eigenschaft, allenthalben endlich zu bleiben, bis auf einen constanten Factor bestimmt. Denn in Folge der letzteren Eigenschaft und der Relationen (2.) ist sie eine einwerthige, für endliche \(v\) endliche Function von \(e^{2 v_1}, e^{2 v_2}, \Wdots{3}, v^{2 v_p}\Sic{23}\) und folglich in eine \(p\)fach unendliche Reihe von der Form
\[
\left(\sum_{-\infty}^{\infty}\right)^{p} A_{m_1, m_2, \Wdots{3}, m_p}\, e^{2 \Wsum\limits_{1}^{p} v_\mu m_\mu}
\]

\noindent mit den constanten Coefficienten \(A\) entwickelbar. Aus den Relationen (3.) ergiebt sich aber
\[
A_{m_1, \Wdots{3}, m_\nu + 1, \Wdots{3}, m_p} = A_{m_1, \Wdots{3}, m_\nu, \Wdots{3}, m_p}\, e^{2 \Wsum\limits_{1}^{p} a_{\mu,\nu} m_\mu + a_{\nu,\nu}}
\]

\noindent folglich
\[
A_{m_1, \Wdots{3}, m_p} = \text{const.}\, e^{\left(\Wsum\limits_{1}^{p}\right)^{2} a_{\mu,\mu'} m_\mu m_{\mu'}} , \quad\text{w. z. b. w.}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0145}{VI}{129}\WHead{R}{129}{VI. Theorie der Abel’schen Functionen.}\WSig{\textsc{Riemann}’s gesammelte mathematische Werke.}{9}}%
\Folio{R-0145}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0145}{129}}%
Man kann daher diese Eigenschaften der Function zu ihrer Definition verwenden. Die Systeme gleichzeitiger Aenderungen der Grössen \(v\), durch welche sich \(\log\vartheta\) nur um eine lineare Function von ihnen ändert, sollen \textit{Systeme zusammengehöriger Periodicitätsmoduln der unabhängig veränderlichen Grössen} in dieser \(\vartheta\)-Function genannt werden.

\begin{center}
18.
\end{center}

Ich substituire nun für die \(p\) Grössen \(v_1, v_2, \Wdots{3}, v_p\) \(p\) immer endlich bleibende Integrale \(u_1, u_2, \Wdots{3}, u_p\) rationaler Functionen einer veränderlichen Grösse \(z\) und einer \((2p + 1)\)fach zusammenhängenden algebraischen Function \(s\) dieser Grösse, und für die zusammengehörigen Periodicitätsmoduln der Grössen \(v\) zusammengehörige (d. h. an demselben Querschnitte stattfindende) Periodicitätsmoduln dieser Integrale, so dass \(\log\vartheta\) in eine Function \textit{einer} Veränderlichen \(z\) übergeht, welche sich, wenn \(s\) und \(z\) nach beliebiger stetiger Aenderung von \(z\) den vorigen Werth wieder annehmen, um lineare Functionen der Grössen \(u\) ändert.

Es soll zunächst gezeigt werden, dass eine solche Substitution für jede \((2p + 1)\)fach zusammenhängende Function \(s\) möglich ist. Die Zerschneidung der Fläche \(T\) muss zu diesem Zwecke so durch \(2p\) in sich zurücklaufende Schnitte \(a_1, a_2, \Wdots{3}, a_p, b_1, b_2, \Wdots{3}, b_p\) geschehen, dass folgende Bedingungen erfüllt werden. Wenn man \(u_1, u_2, \Wdots{3}, u_p\) so wählt, dass der Periodicitätsmodul von \(u_\mu\) an dem Schnitte \(a_\mu\) gleich \(\pi i\), an den übrigen Schnitten \(a\) gleich 0 ist, und man den Periodicitätsmodul von \(u_\mu\) an dem Schnitte \(b_\nu\) durch \(a_{\mu,\nu}\) bezeichnet, so muss \(a_{\mu,\nu} = a_{\nu,\mu}\) und der reelle Theil von \(\Wsum\limits_{\mu,\mu'} a_{\mu,\mu'} m_\mu m_{\mu'}\) für alle reellen (ganzen) Werthe der \(p\) Grössen \(m\) negativ sein.

\begin{center}
19.
\end{center}

Die Zerlegung der Fläche \(T\) werde nicht wie bisher nur durch in sich zurücklaufende Querschnitte, sondern folgendermassen ausgeführt. Man mache zuerst einen in sich zurücklaufenden die Fläche nicht zerstückelnden Schnitt \(a_1\) und führe dann einen Querschnitt \(b_1\) von der positiven Seite von \(a_1\) auf die negative zum Anfangspunkte zurück, worauf die Begrenzung aus \textit{einem} Stücke bestehen wird. Einen dritten die Fläche nicht zerstückelnden Querschnitt kann man demzufolge (wenn die Fläche noch nicht einfach zusammenhängend ist) von einem beliebigen Punkte dieser Begrenzung bis zu einem beliebigen Begrenzungspunkte, also auch zu einem früheren Punkte dieses Querschnitts%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0146}{VI}{130}\WHead{L}{130}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0146}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0146}{130}}%
führen. Man thue das Letztere, so dass dieser Querschnitt aus einer in sich zurücklaufenden Linie \(a_2\) und einem dieser Linie voraufgehenden Theile \(c_1\) besteht, welcher das frühere Schnittsystem mit ihr verbindet. Den folgenden Querschnitt \(b_2\) ziehe man von der positiven Seite von \(a_2\) auf die negative zum Anfangspunkte zurück, worauf die Begrenzung wieder aus \textit{einem} Stücke besteht. Die weitere Zerschneidung kann daher, wenn nöthig, wieder durch zwei in demselben Punkte anfangende und endende Schnitte \(a_3\) und \(b_3\) und eine das System der Linien \(a_2\) und \(b_2\) mit ihnen verbindende Linie \(c_2\) geschehen. Wird dieses Verfahren fortgesetzt, bis die Fläche einfach zusammenhängend ist, so erhält man ein Schnittnetz, welches aus \(p\) Paaren von zwei in einem und demselben Punkte anfangenden und endenden Linien \(a_1\) und \(b_1\), \(a_2\) und \(b_2\), \(\Wdots{3}\), \(a_p\) und \(b_p\) besteht und aus \(p - 1\) Linien \(c_1, c_2, \Wdots{3}, c_{p-1}\), welche jedes Paar mit dem folgenden verbinden. Es möge \(c_\nu\) von einem Punkte von \(b_\nu\) nach einem Punkte von \(a_{\nu+1}\) gehen. Das Schnittnetz wird als so entstanden betrachtet, dass der \((2\nu - 1)\)te Querschnitt aus \(c_{\nu-1}\) und der von dem Endpunkte von \(c_{\nu-1}\) zu diesem zurückgezogenen Linie \(a_\nu\) besteht, und der \(2\nu\)te durch die von der \textit{positiven} auf die \textit{negative} Seite von \(a_\nu\) gezogene Linie \(b_\nu\) gebildet wird. Die Begrenzung der Fläche besteht bei dieser Zerschneidung nach einer geraden Anzahl von Schnitten aus \textit{einem}, nach einer ungeraden aus zwei Stücken.

Ein allenthalben endliches Integral \(w\) einer rationalen Function von \(s\) und \(z\) nimmt dann zu beiden Seiten einer Linie \(c\) denselben Werth an. Denn die ganze früher entstandene Begrenzung besteht aus \textit{einem} Stücke und bei der Integration längs derselben von der einen Seite der Linie \(c\) bis auf die andere wird \(\int dw\) durch jedes früher entstandene Schnittelement zweimal, in entgegengesetzter Richtung, erstreckt. Eine solche Function ist daher in \(T\) allenthalben ausser den Linien \(a\) und \(b\) stetig. Die durch diese Linien zerschnittene Fläche \(T\) möge durch \(T''\) bezeichnet werden.

\begin{center}
20.
\end{center}

Es seien nun \(w_1, w_2, \Wdots{3}, w_p\) von einander unabhängige solche Functionen, und der Periodicitätsmodul von \(w_\mu\) an dem Querschnitte \(a_\nu\) gleich \(A_\mu^{(\nu)}\) und an dem Querschnitte \(b_\nu\) gleich \(B_\mu^{(\nu)}\). Es ist dann das Integral \(\int w_\mu dw_{\mu'}\), um die Fläche \(T''\) positiv herum ausgedehnt, \(= 0\), da die Function unter dem Integralzeichen allenthalben endlich ist. Bei dieser Integration wird jede der Linien \(a\) und \(b\) zweimal, einmal in positiver und einmal in negativer Richtung durchlaufen, und%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0147}{VI}{131}\WHead{R}{131}{VI. Theorie der Abel’schen Functionen.}\WSig{}{9*}}%
\Folio{R-0147}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0147}{131}}%
es muss während jener Integration, wo sie als Begrenzung des positiverseits gelegenen Gebiets dient, für \(w_\mu\) der Werth auf der positiven Seite oder \(w_\mu{}^{+}\), während dieser der Werth auf der negativen oder \(w_\mu{}^{-}\) genommen werden. Es ist also dies Integral gleich der Summe aller Integrale \(\int(w_\mu{}^{+} - w_\mu{}^{-}) dw_{\mu'}\) durch die Linien \(a\) und \(b\). Die Linien \(b\) führen von der positiven zur negativen Seite der Linien \(a\), und folglich die Linien \(a\) von der negativen zur positiven Seite der Linien \(b\). Das Integral durch die Linie \(a_\nu\) ist daher
\[
\int A_\mu^{(\nu)} dw_{\mu'} = A_\mu^{(\nu)} \int dw_{\mu'} = A_\mu^{(\nu)} B_{\mu'}^{(\nu)},
\]

\noindent und das Integral durch die Linie \(b_\nu\)
\[
= \int B_\mu^{(\nu)} dw_{\mu'} = - B_\mu^{(\nu)} A_{\mu'}^{(\nu)}.
\]

\noindent Das Integral \(\int w_\mu dw_{\mu'}\), um die Fläche \(T''\) positiv herum erstreckt, ist also
\[
= \sum_{\nu} (A_\mu^{(\nu)} B_{\mu'}^{(\nu)} - B_\mu^{(\nu)} A_{\mu'}^{(\nu)}),
\]

\noindent und diese Summe folglich \(= 0\). Diese Gleichung gilt für je zwei von den Functionen \(w_1, w_2, \Wdots{3}, w_p\) und liefert also \(\frac{p(p - 1)}{1 \pdot 2}\) Relationen zwischen deren Periodicitätsmoduln.

Nimmt man für die Functionen \(w\) die Functionen \(u\) oder wählt man sie so, dass \(A_\mu^{(\nu)}\) für ein von \(\mu\) verschiedenes \(\nu\) gleich 0 und \(A_\nu^{(\nu)} = \pi i\) ist, so gehen diese Relationen über in \(B_{\mu'}^{(\mu)} \pi i - B_\mu^{(\mu')} \pi i = 0\) oder in \(a_{\mu,\mu'} = a_{\mu',\mu}\).

\begin{center}
21.
\end{center}

Es bleibt noch zu zeigen, dass die Grössen \(a\) die zweite oben nöthig gefundene Eigenschaft besitzen.

Man setze \(w = \mu + \nu i\) und den Periodicitätsmodul dieser Function an dem Schnitte \(a_\nu\) gleich \(A^{(\nu)} = \alpha_\nu + \gamma_\nu i\) und an dem Schnitte \(b_\nu\) gleich \(B^{(\nu)} = \beta_\nu + \delta_\nu i\). Es ist dann das Integral
\[
\int \left( \left(\frac{\partial \mu}{\partial x}\right)^{2} + \left(\frac{\partial \mu}{\partial y}\right)^{2} \right) dT
\]

\noindent oder
\[
\int \left( \frac{\partial \mu}{\partial x} \frac{\partial \nu}{\partial y} - \frac{\partial \mu}{\partial y} \frac{\partial \nu}{\partial x} \right) dT \WMark{*)}
\]\PrintNote{R-0147-1}{131}{\WMark{*)}\, Dies Integral drückt den Inhalt der Fläche aus, welche die Gesammtheit der Werthe, die \(w\) innerhalb \(T''\) annimmt, auf der \(w\)-Ebene repräsentirt.}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0148}{VI}{132}\WHead{L}{132}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0148}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0148}{132}}%
durch die Fläche \(T''\) gleich dem Begrenzungsintegral \(\int\mu\,d\nu\) um \(T''\) positiv herum erstreckt, also gleich der Summe der Integrale \(\int(\mu^{+}-\mu^{-})\,d\nu\) durch die Linien \(a\) und \(b\). Das Integral durch die Linie \(a_\nu\) ist \(=\alpha_\nu\int d\nu=\alpha_\nu\delta_\nu\), das Integral durch die Linie \(b_\nu\) gleich \(\beta_\nu\int d\nu=-\beta_\nu\gamma_\nu\) und folglich
\[\int\left(\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right)dT=\sum_{\nu=1}^{\nu=p}(\alpha_\nu\delta_\nu-\beta_\nu\gamma_\nu).\]
\noindent Diese Summe ist daher stets positiv.

Hieraus ergiebt sich die zu beweisende Eigenschaft der Grössen \(a\), wenn man für \(w\) setzt \(u_1m_1+u_2m_2+\cdots+u_pm_p\). Denn es ist dann \(A^{(\nu)}=m_\nu\pi i\), \(B^{(\nu)}=\Wsum\limits_{\mu}a_{\mu,\nu}m_\mu\), folglich \(\alpha_\nu\) stets \(=0\) und
\[\int\left(\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right)dT=-\Wsum\beta_\nu\gamma_\nu=-\pi\Wsum m_\nu\beta_\nu\]
\noindent oder gleich dem reellen Theile von \(-\pi\Wsum\limits_{\mu,\nu}a_{\mu,\nu}m_\mu m_\nu\), welcher also für alle reellen Werthe der Grössen \(m\) positiv ist.

\begin{center}
22.
\end{center}

Setzt man nun in der \(\vartheta\)-Reihe (1) §. 17 für \(a_{\mu,\mu'}\) den Periodicitätsmodul der Function \(u_\mu\) an dem Schnitt \(b_{\mu'}\) und, durch \(e_1\), \(e_2, \ldots, e_p\) beliebige Constanten bezeichnend, \(u_\mu-e_\mu\) für \(v_\mu\), so erhält man eine in jedem Punkte von \(T\) eindeutig bestimmte Function von \(z\),
\[\vartheta(u_1-e_1,\ u_2-e_2,\ \ldots,\ u_p-e_p),\]
\noindent welche ausser den Linien \(b\) stetig und endlich und auf der positiven Seite der Linie \(b_\nu\) \(\bigl(e^{-2(u_\nu-e_\nu)}\bigr)\) mal so gross als auf der negativen ist, wenn man den Functionen \(u\) in den Linien \(b\) selbst den Mittelwerth von den Werthen zu beiden Seiten beilegt. Für wie viele Punkte von \(T'\) oder Werthenpaare von \(s\) und \(z\) diese Function unendlich klein von der ersten Ordnung wird, kann durch Betrachtung des Begrenzungsintegrals \(\int d\log\vartheta\), um \(T'\) positiv herum erstreckt, gefunden werden; denn dieses Integral ist gleich der Anzahl dieser Punkte multiplicirt mit \(2\pi i\). Andererseits ist dies Integral gleich der Summe der Integrale \(\int(d\log\vartheta^{+}-d\log\vartheta^{-})\) durch sämmtliche Schnittlinien \(a\), \(b\) und \(c\). Die Integrale durch die Linien \(a\) und \(c\) sind \(=0\), das Integral durch \(b_\nu\) aber gleich \(-2\int du_\nu=2\pi i\), die Summe aller also \(=p2\pi i\). Die Function \(\vartheta\) wird daher unendlich klein von der ersten Ordnung in \(p\) Punkten der Fläche \(T'\), welche durch \(\eta_1, \eta_2, \ldots, \eta_p\) bezeichnet werden mögen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0149}{VI}{133}\WHead{R}{133}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0149}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0149}{133}}%
Durch einen positiven Umlauf des Punktes \((s, z)\) um einen dieser Punkte wächst \(\log\vartheta\) um \(2\pi i\), durch einen positiven Umlauf um das Schnittepaar \(a_\nu\) und \(b_\nu\) um \(-2\pi i\). Um daher die Function \(\log\vartheta\) allenthalben eindeutig zu bestimmen, führe man von jedem Punkte \(\eta\) einen Schnitt durch das Innere nach je einem Linienpaar, von \(\eta_\nu\) den Schnitt \(l_\nu\) nach \(a_\nu\) und \(b_\nu\), und zwar nach ihrem gemeinschaftlichen Anfangs- und Endpunkte, und nehme in der dadurch entstandenen Fläche \(T^{*}\) die Function allenthalben stetig an. Sie ist dann auf der positiven Seite der Linien \(l\) um \(-2\pi i\), auf der positiven Seite der Linie \(a_\nu\) um \(g_\nu 2\pi i\) und auf der positiven Seite der Linie \(b_\nu\) um \(-2(u_\nu-e_\nu)-h_\nu 2\pi i\) grösser, als auf der negativen, wenn \(g_\nu\) und \(h_\nu\) ganze Zahlen bezeichnen.

Die Lage der Punkte \(\eta\) und die Werthe der Zahlen \(g\) und \(h\) hängen von den Grössen \(e\) ab, und diese Abhängigkeit lässt sich auf folgendem Wege näher bestimmen. Das Integral \(\int\log\vartheta\,du_\mu\), um \(T^{*}\) positiv herum erstreckt, ist \(=0\), da die Function \(\log\vartheta\) in \(T^{*}\) stetig bleibt. Dieses Integral ist aber auch gleich der Summe der Integrale \(\int(\log\vartheta^{+}-\log\vartheta^{-})\,du_\mu\) durch sämmtliche Schnittlinien \(l\), \(a\), \(b\) und \(c\) und findet sich, wenn man den Werth von \(u_\mu\) im Punkte \(\eta_\nu\) durch \(\alpha_\mu^{(\nu)}\) bezeichnet,
\[=2\pi i\left(\sum_{\nu}\alpha_\mu^{(\nu)}+h_\mu\pi i+\sum_{\nu}g_\nu a_{\nu,\mu}-e_\mu+k_\mu\right),\]
\noindent worin \(k_\mu\) von den Grössen \(e\), \(g\), \(h\) und der Lage der Punkte \(\eta\) unabhängig ist. Dieser Ausdruck ist also \(=0\).

Die Grösse \(k_\mu\) hängt von der Wahl der Function \(u_\mu\) ab, welche durch die Bedingung, an dem Schnitte \(a_\mu\) den Periodicitätsmodul \(\pi i\), an den übrigen Schnitten \(a\) den Periodicitätsmodul \(0\) anzunehmen, nur bis auf eine additive Constante bestimmt ist. Nimmt man für \(u_\mu\) eine um die Constante \(c_\mu\) grössere Function und zugleich \(e_\mu\) um \(c_\mu\) grösser, so bleiben die Function \(\vartheta\) und folglich die Punkte \(\eta\) und die Grössen \(g\), \(h\) ungeändert, der Werth von \(u_\mu\) im Punkte \(\eta_\nu\) aber wird \(\alpha_\mu^{(\nu)}+c_\mu\). Es geht daher \(k_\mu\) in \(k_\mu-(p-1)c_\mu\) über und verschwindet, wenn \(c_\mu=\dfrac{k_\mu}{p-1}\) genommen wird.

Man kann folglich, wie für die Folge geschehen soll, die additiven Constanten in den Functionen \(u\) oder die Anfangswerthe in den sie ausdrückenden Integralen so bestimmen, dass man durch die Substitution von \(u_\mu-\Wsum\alpha_\mu^{(\nu)}\) für \(v_\mu\) in \(\log\vartheta(v_1, \ldots, v_p)\) eine Function erhält, welche in den Punkten \(\eta\) logarithmisch unendlich wird und, durch \(T^{*}\) stetig fortgesetzt, auf der positiven Seite der Linien \(l\) um \(-2\pi i\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0150}{VI}{134}\WHead{L}{134}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0150}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0150}{134}}%
der Linien \(a\) um \(0\) und der Linie \(b_\nu\) um \(-2(u_\nu-\Wsum\limits_{1}^{p}\alpha_\nu^{(\mu)})\) grösser wird, als auf der negativen. Zur Bestimmung dieser Anfangswerthe werden sich später leichtere Mittel darbieten, als der obige Integralausdruck für \(k_\mu\).

\begin{center}
23.
\end{center}

Setzt man \((u_1, u_2, \ldots, u_p)\equiv(\alpha_1^{(p)}, \alpha_2^{(p)}, \ldots, \alpha_p^{(p)})\) nach den \(2p\) Modulsystemen der Functionen \(u\) (§. 15), also
\[(v_1, v_2, \ldots, v_p)\equiv\left(-\sum_{1}^{p-1}\alpha_1^{(\nu)}, -\sum_{1}^{p-1}\alpha_2^{(\nu)}, \ldots, -\sum_{1}^{p-1}\alpha_p^{(\nu)}\right),\]
\noindent so wird \(\vartheta=0\). Wird umgekehrt \(\vartheta=0\) für \(v_\mu=r_\mu\), so ist \((r_1, r_2, \ldots, r_p)\) einem Grössensysteme von der Form
\[\left(-\sum_{1}^{p-1}\alpha_1^{(\nu)}, -\sum_{1}^{p-1}\alpha_2^{(\nu)}, \ldots, -\sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\]
\noindent congruent. Denn setzt man \(v_\mu=u_\mu-\alpha_\mu^{(p)}+r_\mu\), indem man \(\eta_p\) beliebig wählt, so wird die Function \(\vartheta\) ausser in \(\eta_p\) noch in \(p-1\) andern Punkten unendlich klein von der ersten Ordnung, und bezeichnet man diese durch \(\eta_1, \eta_2, \ldots, \eta_{p-1}\), so ist
\[\left(-\sum_{1}^{p-1}\alpha_1^{(\nu)}, -\sum_{1}^{p-1}\alpha_2^{(\nu)}, \ldots, -\sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\equiv(r_1, r_2, \ldots, r_p).\ \WMark{*)}\]\PrintNote{R-0150-1}{134}{\WMark{*)}\, Vgl. hierzu Abhandlung XI.\hfill W.}

Die Function \(\vartheta\) bleibt ungeändert, wenn man sämmtliche Grössen \(v\) in’s Entgegengesetzte verwandelt; denn verwandelt man in der Reihe für \(\vartheta(v_1, v_2, \ldots, v_p)\) sämmtliche Indices \(m\) in’s Entgegengesetzte, wodurch der Werth der Reihe ungeändert bleibt, da \(-m_\nu\) dieselben Werthe wie \(m_\nu\) durchläuft, so geht \(\vartheta(v_1, v_2, \ldots, v_p)\) über in \(\vartheta(-v_1, -v_2, \ldots, -v_p)\).

Nimmt man nun die Punkte \(\eta_1, \eta_2, \ldots, \eta_{p-1}\) beliebig an, so wird \(\vartheta(-\Wsum\limits_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, -\Wsum\limits_{1}^{p-1}\alpha_p^{(\nu)})=0\) und folglich, da die Function \(\vartheta\) wie eben bemerkt gerade ist, auch \(\vartheta(\Wsum\limits_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, \Wsum\limits_{1}^{p-1}\alpha_p^{(\nu)})=0\). Es lassen sich also die \(p-1\) Punkte \(\eta_p, \eta_{p-1}\Sic{24}, \ldots, \eta_{2p-2}\) so bestimmen, dass
\[\left(\sum_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, \sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\equiv\left(-\sum_{p}^{2p-2}\alpha_1^{(\nu)}, \ldots, -\sum_{p}^{2p-2}\alpha_p^{(\nu)}\right)\]
\noindent und folglich%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\rightskip=0pt plus .36em\relax%
\PrintInfo{\WPage{R}{0151}{VI}{135}\WHead{R}{135}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0151}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0151}{135}}%
\[\left(\sum_{1}^{2p-2}\alpha_1^{(\nu)}, \ldots, \sum_{1}^{2p-2}\alpha_p^{(\nu)}\right)\equiv(0, \Wdots{6}, 0)\]
\noindent ist. Die Lage der \(p-1\) letzten Punkte hängt dann von der Lage der \(p-1\) ersten so ab, dass bei beliebiger stetiger Aenderung derselben \(\Wsum\limits_{1}^{2p-2}d\alpha_\pi^{(\nu)}=0\) für \(\pi=1, 2, \ldots, p\), und folglich sind (§. 16) die Punkte \(\eta\) solche \(2p-2\) Punkte, für welche ein \(dw\) unendlich klein von der zweiten Ordnung wird, oder wenn man den Werth des Grössenpaars \((s, z)\) im Punkte \(\eta_\nu\) durch \((\sigma_\nu, \zeta_\nu)\) bezeichnet, so sind \((\sigma_1, \zeta_1), \ldots, (\sigma_{2p-2}, \zeta_{2p-2})\) durch die Gleichung \(\varphi=0\) verknüpfte Werthenpaare (§. 16).

\textit{Bei den hier gewählten Anfangswerthen der Integrale \(u\) wird also}
\[\left(\sum_{1}^{2p-2}u_1^{(\nu)}, \ldots, \sum_{1}^{2p-2}u_p^{(\nu)}\right)\equiv(0, \ldots, 0),\]
\noindent\textit{wenn die Summationen über sämmtliche von den Grössenpaaren} \((\gamma_\varrho, \delta_\varrho)\) (§. 6) \textit{verschiedene gemeinschaftliche Wurzeln der Gleichung \(F=0\) und der Gleichung \(c_1\varphi_1+c_2\varphi_2+\cdots+c_p\varphi_p=0\) erstreckt werden, wobei die constanten Grössen \(c\) beliebig sind.}

Sind \(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_m\) \(m\) Punkte, für welche eine rationale Function \(\xi\) von \(s\) und \(z\), die \(m\) mal unendlich von der ersten Ordnung wird, denselben Werth annimmt, und \(u_\pi^{(\mu)}\), \(s_\mu\), \(z_\mu\) die Werthe von \(u_\pi\), \(s\), \(z\) im Punkte \(\varepsilon_\mu\), so ist (§. 15) \((\Wsum\limits_{1}^{m}u_1^{(\mu)}, \Wsum\limits_{1}^{m}u_2^{(\mu)}, \ldots, \Wsum\limits_{1}^{m}u_p^{(\mu)})\) congruent einem constanten, d. h. vom Werthe der Grösse \(\xi\) unabhängigen Grössensysteme \((b_1, b_2, \ldots, b_p)\), und es kann dann für jede beliebige Lage eines Punktes \(\varepsilon\) die Lage der übrigen so bestimmt werden, dass
\[\left(\sum_{1}^{m}u_1^{(\mu)}, \ldots, \sum_{1}^{m}u_p^{(\mu)}\right)\equiv(b_1, \ldots, b_p).\]
\noindent Man kann daher, wenn \(m=p\), \((u_1-b_1, \ldots, u_p-b_p)\) und, wenn \(m<p\),
\[(u_1-\sum_{1}^{p-m}\alpha_1^{(\nu)}-b_1, \ldots, u_p-\sum_{1}^{p-m}\alpha_p^{(\nu)}-b_p)\]
\noindent für jede beliebige Lage des Punktes \((s, z)\) und der \(p-m\) Punkte \(\eta\) auf die Form \((-\Wsum\limits_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, -\Wsum\limits_{1}^{p-1}\alpha_p^{(\nu)})\) bringen, indem man einen der Punkte \(\varepsilon\) mit \((s, z)\) zusammenfallen lässt, und folglich ist
\[\vartheta(u_1-\sum_{1}^{p-m}\alpha_1^{(\nu)}-b_1, \ldots, u_p-\sum_{1}^{p-m}\alpha_p^{(\nu)}-b_p)\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0152}{VI}{136}\WHead{L}{136}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0152}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0152}{136}}%
\noindent für jedwede Werthe des Grössenpaars \((s, z)\) und der \(p-m\) Grössenpaare \((\sigma_\nu, \zeta_\nu)\) gleich 0.

\begin{center}24.\end{center}

Aus der Untersuchung des §. 22 folgt als Corollar, dass ein beliebig gegebenes Grössensystem \((e_1, \Wdots{3}, e_p)\) immer einem und nur einem Grössensysteme von der Form \((\Wsum\limits_1^p\alpha_1^{(\nu)}, \Wdots{3}, \Wsum\limits_1^p\alpha_p^{(\nu)})\) congruent ist, wenn die Function \(\vartheta(u_1-e_1, \Wdots{3}, u_p-e_p)\) nicht identisch verschwindet; denn es müssen dann die Punkte \(\eta\) die \(p\) Punkte sein, für welche diese Function 0 wird. Wenn aber \(\vartheta(u_1^{(p)}-e_1, \Wdots{3}, u_p^{(p)}-e_p)\) für jeden Werth von \((s_p, z_p)\) verschwindet, so lässt sich
\[(u_1^{(p)}-e_1, \Wdots{3}, u_p^{(p)}-e_p)\equiv\left(-\sum_1^{p-1}u_1^{(\nu)}, \Wdots{3}, -\sum_1^{p-1}u_p^{(\nu)}\right)\]
\noindent setzen (§. 23), und es lassen sich also für jeden Werth des Grössenpaars \((s_p, z_p)\) die Grössenpaare \((s_1, z_1), \Wdots{3}, (s_{p-1}, z_{p-1})\) so bestimmen, dass
\[\left(\sum_1^p u_1^{(\nu)}, \Wdots{3}, \sum_1^p u_p^{(\nu)}\right)\equiv(e_1, \Wdots{3}, e_p),\]
\noindent und folglich, bei stetiger Aenderung von \((s_p, z_p)\), \(\Wsum\limits_1^p du_\pi^{(\nu)}=0\) ist für \(\pi=1, 2, \Wdots{3}, p\). Die \(p\) Grössenpaare \((s_\nu, z_\nu)\) sind daher \(p\) von den Grössenpaaren \((\gamma_\varrho, \delta_\varrho)\) verschiedene Wurzeln einer Gleichung \(\varphi=0\), deren Coefficienten so sich ändern, dass die übrigen \(p-2\) Wurzeln constant bleiben. Bezeichnet man die Werthe von \(u_\pi\) für diese \(p-2\) Werthenpaare von \(s\) und \(z\) durch \(u_\pi^{(p+1)}, u_\pi^{(p+2)}, \Wdots{3}, u_\pi^{(2p-2)}\), so ist
\[\left(\sum_1^{2p-2}u_1^{(\nu)}, \Wdots{3}, \sum_1^{2p-2}u_p^{(\nu)}\right)\equiv(0, \Wdots{5}, 0)\]
\noindent und folglich
\[(e_1, \Wdots{3}, e_p)\equiv\left(-\sum_{p+1}^{2p-2}u_1^{(\nu)}, \Wdots{3}, -\sum_{p+1}^{2p-2}u_p^{(\nu)}\right).\]
\noindent Umgekehrt ist, wenn diese Congruenz stattfindet,
\[\vartheta(u_1^{(p)}-e_1, \Wdots{3}, u_p^{(p)}-e_p)=\vartheta\left(\sum_p^{2p-2}u_1^{(\nu)}, \Wdots{3}, \sum_p^{2p-2}u_p^{(\nu)}\right)=0.\]

\textit{Ein beliebig gegebenes Grössensystem} \((e_1, \Wdots{3}, e_p)\) \textit{ist also nur Einem Grössensystem von der Form} \((\Wsum\limits_1^p\alpha_1^{(\nu)}, \Wdots{3}, \Wsum\limits_1^p\alpha_p^{(\nu)})\) \textit{congruent, wenn es}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0153}{VI}{137}\WHead{R}{137}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0153}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0153}{137}}%
\textit{\textls{nicht} einem Grössensysteme von der Form} \((-\Wsum\limits_1^{p-2}\alpha_1^{(\nu)}, \Wdots{3}, -\Wsum\limits_1^{p-2}\alpha_p^{(\nu)})\) \textit{congruent ist, und unendlich vielen, wenn dieses stattfindet.}

Da \(\vartheta(u_1-\Wsum\limits_1^p\alpha_1^{(\mu)}, \Wdots{3}, u_p-\Wsum\limits_1^p\alpha_p^{(\mu)})=\vartheta(\Wsum\limits_1^p\alpha_1^{(\mu)}-u_1, \Wdots{3}, \Wsum\limits_1^p\alpha_p^{(\mu)}-u_p)\), so ist \(\vartheta\) eine ganz ähnliche Function wie von \((s, z)\) auch von jedem der \(p\) Grössenpaare \((\sigma_\mu, \zeta_\mu)\). Diese Function von \((\sigma_\mu, \zeta_\mu)\) wird \(=0\) für das Werthenpaar \((s, z)\) und für die den übrigen \(p-1\) Grössenpaaren \((\sigma, \zeta)\) durch die Gleichung \(\varphi=0\) verknüpften \(p-1\) Punkte. Denn bezeichnet man den Werth von \(u_\pi\) in diesen Punkten mit \(\beta_\pi^{(1)}, \beta_\pi^{(2)}, \Wdots{3}, \beta_\pi^{(p-1)}\), so ist
\[\left(\sum_1^p\alpha_1^{(\mu)}, \Wdots{3}, \sum_1^p\alpha_p^{(\mu)}\right)\equiv\left(\alpha_1^{(\mu)}-\sum_1^{p-1}\beta_1^{(\nu)}, \Wdots{3}, \alpha_p^{(\mu)}-\sum_1^{p-1}\beta_p^{(\nu)}\right)\]
\noindent und folglich \(\vartheta=0\), wenn \(\eta_\mu\) mit einem dieser Punkte oder mit dem Punkte \((s, z)\) zusammenfällt.

\begin{center}25.\end{center}

Aus den bisher entwickelten Eigenschaften der Function \(\vartheta\) ergiebt sich der Ausdruck von \(\log\vartheta\) durch Integrale algebraischer Functionen von \((s, z), (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\).

Die Grösse \(\log\vartheta(u_1^{(2)}-\Wsum\limits_1^p\alpha_1^{(\mu)}, \Wdots{3})-\log\vartheta(u_1^{(1)}-\Wsum\limits_1^p\alpha_1^{(\mu)}, \Wdots{3})\) ist, als Function von \((\sigma_\mu, \zeta_\mu)\) betrachtet, eine Function von der Lage des Punkts \(\eta_\mu\), welche im Punkte \(\varepsilon_1\), wie \(-\log(\zeta_\mu-z_1)\), im Punkte \(\varepsilon_2\), wie \(\log(\zeta_\mu-z_2)\) unstetig wird und auf der positiven Seite einer von \(\varepsilon_1\) nach \(\varepsilon_2\) zu ziehenden Linie um \(2\pi i\), auf der positiven Seite der Linie \(b_\nu\) um \(2(u_\nu^{(1)}-u_\nu^{(2)})\) grösser ist, als auf der negativen, ausser den Linien \(b\) und der Verbindungslinie von \(\varepsilon_1\) und \(\varepsilon_2\) aber allenthalben stetig bleibt. Bezeichnet nun \(\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) irgend eine Function von \((\sigma_\mu, \zeta_\mu)\), welche ausser den Linien \(b\) ebenso unstetig ist und auf der einen Seite einer solchen Linie ebenfalls um eine Constante grösser ist, als auf der andern, so unterscheidet sie sich (§. 3) von dieser nur um eine von \((\sigma_\mu, \zeta_\mu)\) unabhängige Grösse, und folglich ist sie von \(\Wsum\limits_1^p\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) nur um eine von sämmtlichen Grössen \((\sigma, \zeta)\) unabhängige und also bloss von \((s_1, z_1)\) und \((s_2, z_2)\) abhängende Grösse verschieden. \(\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) drückt den Werth einer Function \(\varpi(\varepsilon_1, \varepsilon_2)\) des §. 4 für \((s, z)=(\sigma_\mu, \zeta_\mu)\) aus, deren Periodicitätsmoduln an den Schnitten \(a\) gleich 0 sind. Aendert man diese Function um die Constante \(c\), so ändert sich \(\Wsum\limits_1^p\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) um \(pc\); man kann daher, wie für die Folge%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0154}{VI}{138}\WHead{L}{138}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0154}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0154}{138}}%
geschehen soll, die additive Constante in der Function \(\varpi(\varepsilon_1, \varepsilon_2)\) oder den Anfangswerth in dem sie darstellenden Integrale dritter Gattung so bestimmen, dass \(\log\vartheta^{(2)}-\log\vartheta^{(1)}=\Wsum\limits_1^p\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\). Da \(\vartheta\) von jedem der Grössenpaare \((\sigma, \zeta)\) auf ähnliche Art, wie von \((s, z)\) abhängt, so kann die Aenderung von \(\log\vartheta\), wenn irgend eins der Grössenpaare \((s, z), (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) eine endliche Aenderung erleidet, während die übrigen constant bleiben, durch eine Summe von Functionen \(\varpi\) ausgedrückt werden. Offenbar kann man also, indem man nach und nach die einzelnen Grössenpaare \((s, z), (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) ändert, \(\log\vartheta\) ausdrücken durch eine Summe von Functionen \(\varpi\) und
\[\log\vartheta(0, 0, \Wdots{3}, 0)\]
\noindent oder den Werth von \(\log\vartheta\) für ein beliebiges anderes Werthensystem. Die Bestimmung von \(\log\vartheta(0, 0, \Wdots{3}, 0)\) als Function der \(3p-3\) Moduln des Systems rationaler Functionen von \(s\) und \(z\) (§. 12) erfordert ähnliche Betrachtungen, wie sie von \textls{Jacobi} in seinen Arbeiten über elliptische Functionen zur Bestimmung von \(\varTheta(0)\) angewandt worden sind. Man kann dazu gelangen, indem man mit Hülfe der Gleichungen
\[4\,\frac{\partial\vartheta}{\partial a_{\mu,\mu}}=\frac{\partial^2\vartheta}{\partial v_\mu^2}\ \text{ und }\ 2\,\frac{\partial\vartheta}{\partial a_{\mu,\mu'}}=\frac{\partial^2\vartheta}{\partial v_\mu\,\partial v_{\mu'}},\]
\noindent wenn \(\mu\) von \(\mu'\) verschieden ist, die Differentialquotienten von \(\log\vartheta\) nach den Grössen \(a\) in
\[d\log\vartheta=\sum\frac{\partial\log\vartheta}{\partial a_{\mu,\mu'}}\,da_{\mu,\mu'}\]
\noindent durch Integrale algebraischer Functionen ausdrückt. Für die Ausführung dieser Rechnung scheint jedoch eine ausführlichere Theorie der Functionen, welche einer linearen Differentialgleichung mit algebraischen Coefficienten genügen, nöthig, die ich nach den hier angewandten Principien nächstens zu liefern beabsichtige.

Ist \((s_2, z_2)\) unendlich wenig von \((s_1, z_1)\) verschieden, so geht \(\varpi(\varepsilon_1, \varepsilon_2)\) über in \(dz_1\,t(\varepsilon_1)\), worin \(t(\varepsilon_1)\) ein Integral zweiter Gattung einer rationalen Function von \(s\) und \(z\) ist, welches in \(\varepsilon_1\) wie \(\dfrac{1}{z-z_1}\) unstetig wird und an den Schnitten \(a\) den Periodicitätsmodul 0 hat; und es ergiebt sich, dass der Periodicitätsmodul eines solchen Integrals an dem Schnitte \(b_\nu\) gleich \(2\,\dfrac{du_\nu^{(1)}}{dz_1}\) ist und die Integrationsconstante sich so bestimmen lässt, dass die Summe der Werthe von \(t(\varepsilon_1)\) für die \(p\) Werthenpaare \((\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) gleich \(\dfrac{\partial\log\vartheta^{(1)}}{\partial z_1}\) wird. Es ist dann%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0155}{VI}{139}\WHead{R}{139}{VI. Theorie der Abel’schen Functionen.}}%
\Folio{R-0155}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0155}{139}}%
\(\dfrac{\partial\log\vartheta^{(1)}}{\partial\zeta_\mu}\) gleich der Summe der Werthe von \(t(\eta_\mu)\) für die den \(p-1\) von \((\sigma_\mu, \zeta_\mu)\) verschiedenen Grössenpaaren \((\sigma, \zeta)\) durch die Gleichung \(\varphi=0\) verknüpften \(p-1\) Werthenpaare und für das Werthenpaar \((s, z)\), und man erhält für
\[\frac{\partial\log\vartheta^{(1)}}{\partial z_1}\,dz_1+\sum_1^p\frac{\partial\log\vartheta^{(1)}}{\partial\zeta_\mu}\,d\zeta_\mu=d\log\vartheta^{(1)},\]
\noindent einen Ausdruck, welchen \textls{Weierstrass} für den Fall, wenn \(s\) nur eine zweiwerthige Function von \(z\) ist, gegeben hat (Journ. für Mathem. Bd. 47 S. 300 Form. 35).

Die Eigenschaften von \(\varpi(\varepsilon_1, \varepsilon_2)\) und \(t(\varepsilon_1)\) als Functionen von \((s_1, z_1)\) und \((s_2, z_2)\) ergeben sich aus den Gleichungen
\[\varpi(\varepsilon_1, \varepsilon_2)=\frac{1}{p}\Bigl(\log\vartheta(u_1^{(2)}-pu_1, \Wdots{3})-\log\vartheta(u_1^{(1)}-pu_1, \Wdots{3})\Bigr)\]
\noindent und
\[t(\varepsilon_1)=\frac{1}{p}\,\frac{\partial\log\vartheta(u_1^{(1)}-pu_1, \Wdots{3})}{\partial z_1},\]
\noindent welche in den obigen Ausdrücken für \(\log\vartheta^{(2)}-\log\vartheta^{(1)}\) und \(\dfrac{\partial\log\vartheta^{(1)}}{\partial z_1}\) als specielle Fälle enthalten sind. \WMark{(\textsuperscript{3})}

\begin{center}26.\end{center}

Es soll jetzt die Aufgabe behandelt werden, algebraische Functionen von \(z\) als Quotienten zweier Producte von gleichvielen Functionen \(\vartheta(u_1-e_1, \Wdots{3})\) und Potenzen der Grössen \(e^u\) darzustellen.

Ein solcher Ausdruck erlangt bei den Uebergängen von \((s, z)\) über die Querschnitte constante Factoren, und diese müssen Wurzeln der Einheit sein, wenn er algebraisch von \(z\) abhängen und also bei stetiger Fortsetzung für dasselbe \(z\) nur eine endliche Anzahl von Werthen annehmen soll. Sind alle diese Factoren \(\mu\)te Wurzeln der Einheit, so ist die \(\mu\)te Potenz des Ausdrucks eine einwerthige und folglich rationale Function von \(s\) und \(z\).

Umgekehrt lässt sich leicht zeigen, dass jede algebraische Function \(r\) von \(z\), die innerhalb der ganzen Fläche \(T'\) stetig fortgesetzt, allenthalben nur \textit{einen} bestimmten Werth annimmt und beim Ueberschreiten eines Querschnitts einen constanten Factor erlangt, sich auf mannigfaltige Art als Quotient zweier Producte von \(\vartheta\)-Functionen und Potenzen der Grössen \(e^u\) ausdrücken lässt. Man bezeichne einen Werth von \(u_\mu\) für \(r=\infty\) durch \(\beta_\mu\) und für \(r=0\) durch \(\gamma_\mu\) und nehme \(\log r\), indem man von jedem Punkte, wo \(r\) unendlich von der ersten Ordnung wird, nach je einem Punkte, wo \(r\) unendlich klein%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0156}{VI}{140}\WHead{L}{140}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0156}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0156}{140}}%
von der ersten Ordnung wird, eine Linie durch das Innere von \(T'\) zieht, ausser diesen Linien in \(T'\) allenthalben stetig an. Ist dann \(\log r\) auf der positiven Seite der Linie \(b_\nu\) um \(g_\nu 2\pi i\) und auf der positiven Seite der Linie \(a_\nu\) um \(-h_\nu 2\pi i\) grösser, als auf der negativen, so ergiebt sich durch die Betrachtung des Begrenzungsintegrals \(\int\log r\,du_\mu\)
\[
\Wsum\gamma_\mu-\Wsum\beta_\mu=g_\mu\pi i+\Wsum\limits_\nu h_\nu a_{\mu,\nu}
\]
für \(\mu=1, 2, \Wdots{3}, p\), worin \(g_\nu\) und \(h_\nu\) nach dem oben Bemerkten rationale Zahlen sein müssen und die Summen auf der linken Seite der Gleichung über sämmtliche Punkte, wo \(r\) unendlich klein oder unendlich gross von der ersten Ordnung wird, auszudehnen sind, indem man einen Punkt, wo \(r\) unendlich klein oder unendlich gross von einer höheren Ordnung wird, als aus mehreren solchen Punkten bestehend betrachtet (§. 2). Wenn diese Punkte bis auf \(p\) gegeben sind, so lassen sich diese \(p\) immer und, allgemein zu reden, nur auf eine Weise so bestimmen, dass die \(2p\) Factoren \(e^{g_\nu 2\pi i}\), \(e^{-h_\nu 2\pi i}\) gegebene Werthe annehmen (§§. 15, 24).

Wenn man nun in dem Ausdrucke
\[
\frac{P}{Q}\,e^{-2\Wsum h_\nu u_\nu},
\]
worin \(P\) und \(Q\) Producte von gleichvielen Functionen \(\vartheta\,(u_1-\Wsum\alpha_1^{(\pi)}, \Wdots{3})\) mit demselben \((s, z)\) und verschiedenen \((\sigma, \zeta)\) sind, die Werthenpaare von \(s\) und \(z\), für welche \(r\) unendlich wird, für Grössenpaare \((\sigma, \zeta)\) in den \(\vartheta\)-Functionen des Nenners und die Werthenpaare, für welche \(r\) verschwindet, für Grössenpaare \((\sigma, \zeta)\) in den \(\vartheta\)-Functionen des Zählers substituirt und die übrigen Grössenpaare \((\sigma, \zeta)\) im Nenner und im Zähler gleich annimmt, so stimmt der Logarithme dieses Ausdrucks in Bezug auf die Unstetigkeiten im Innern von \(T'\) mit \(\log r\) überein, und ändert sich beim Ueberschreiten der Linien \(a\) und \(b\), wie \(\log r\), nur um rein imaginäre längs diesen Linien constante Grössen; er unterscheidet sich also von \(\log r\) nach dem \textls{Dirichlet}'schen Princip nur um eine Constante und der Ausdruck selbst von \(r\) nur durch einen constanten Factor. Bei dieser Substitution darf selbstredend keine der \(\vartheta\)-Functionen identisch, für jeden Werth von \(z\), verschwinden. Dieses würde geschehen (§. 23), wenn sämmtliche Werthenpaare, für welche eine einwerthige Function von \((s, z)\) verschwindet, für Grössenpaare \((\sigma, \zeta)\) in einer und derselben \(\vartheta\)-Function substituirt würden.

\begin{center}
27.
\end{center}

Als Quotient \textit{zweier} \(\vartheta\)-Functionen, multiplicirt mit Potenzen der Grössen \(e^u\), lässt sich demnach eine einwerthige oder rationale Function%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0157}{VI}{141}\WHead{R}{141}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0157}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0157}{141}}%
von \((s, z)\) nicht darstellen. Alle Functionen \(r\) aber, die für dasselbe Werthenpaar von \(s\) und \(z\) mehrere Werthe annehmen und nur für \(p\) oder weniger Werthenpaare unendlich von der ersten Ordnung werden, sind in dieser Form darstellbar und umfassen alle in dieser Form darstellbaren algebraischen Functionen von \(z\). Man erhält, abgesehen von einem constanten Factor, jede und jede nur einmal, wenn man in
\[
\frac{\vartheta\,(v_1-g_1\pi i-\Wsum\limits_\nu h_\nu a_{1,\nu}, \Wdots{3})}{\vartheta\,(v_1, \Wdots{3}, v_p)}\,e^{-2\Wsum\limits_\nu v_\nu h_\nu}
\]
für \(h_\nu\) und \(g_\nu\) rationale ächte Brüche und \(u_\nu-\Wsum\limits_1^p\alpha_\nu^{(\mu)}\) für \(v_\nu\) setzt.

Diese Grösse ist zugleich eine algebraische Function von jeder der Grössen \(\zeta\) und die (im vor. §.) entwickelten Principien reichen völlig hin, um sie durch die Grössen \(z, \zeta_1, \Wdots{3}, \zeta_p\) algebraisch auszudrücken.

In der That: Als Function von \((s, z)\) nimmt sie, durch die ganze Fläche \(T'\) stetig fortgesetzt, allenthalben \textit{einen} bestimmten Werth an, wird unendlich von der ersten Ordnung für die Werthenpaare \((\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) und erlangt an dem Schnitte \(a_\nu\) beim Uebergange von der positiven zur negativen Seite den Factor \(e^{h_\nu 2\pi i}\), an dem Schnitte \(b_\nu\) den Factor \(e^{-g_\nu 2\pi i}\); und jede andere dieselben Bedingungen erfüllende Function von \((s, z)\) unterscheidet sich von ihr nur durch einen von \((s, z)\) unabhängigen Factor. Als Function von \((\sigma_\mu, \zeta_\mu)\) nimmt sie, durch die ganze Fläche \(T'\) stetig fortgesetzt, allenthalben \textit{einen} bestimmten Werth an, wird unendlich von der ersten Ordnung für das Werthenpaar \((s, z)\) und für die den übrigen \(p-1\) Grössenpaaren \((\sigma, \zeta)\) durch die Gleichung \(\varphi=0\) verknüpften \(p-1\) Werthenpaare \((\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\) und erlangt an dem Schnitte \(a_\nu\) den Factor \(e^{-h_\nu 2\pi i}\), an dem Schnitte \(b_\nu\) den Factor \(e^{g_\nu 2\pi i}\); und jede andere dieselben Bedingungen erfüllende Function von \((\sigma_\mu, \zeta_\mu)\) unterscheidet sich von ihr nur durch einen von \((\sigma_\mu, \zeta_\mu)\) unabhängigen Factor. Bestimmt man also eine algebraische Function von \(z, \zeta_1, \Wdots{3}, \zeta_p\)
\[
f\bigl((s, z); (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\bigr)
\]
so, dass sie als Function von jeder dieser Grössen dieselben Eigenschaften besitzt, so unterscheidet sie sich von dieser nur durch einen von sämmtlichen Grössen \(z, \zeta_1, \Wdots{3}, \zeta_p\) unabhängigen Factor und wird also \(=Af\), wenn \(A\) diesen Factor bezeichnet. Um diesen Factor zu bestimmen, drücke man in \(f\) die von \((\sigma_\mu, \zeta_\mu)\) verschiedenen Grössenpaare \((\sigma, \zeta)\) durch \((\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\) aus, wodurch er in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0158}{VI}{142}\WHead{L}{142}{VI. Theorie der Abel'schen Functionen.}}%
\Folio{R-0158}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0158}{142}}%
\[
g\bigl((\sigma_\mu, \zeta_\mu); (s, z), (\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\bigr)
\]
übergehe; offenbar erhält man dann den inversen Werth der darzustellenden Function und also einen Ausdruck, welcher \(=\frac{1}{Af}\) sein muss, wenn man in \(Ag\) für \((\sigma_\mu, \zeta_\mu)\) das Grössenpaar \((s, z)\) und für die Grössenpaare \((s, z), (\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\) die Werthenpaare von \((s, z)\) substituirt, für welche die darzustellende Function und also \(f=0\) wird. Hieraus ergiebt sich \(A^2\) und also \(A\) bis auf das Vorzeichen, welches durch directe Betrachtung der \(\vartheta\)-Reihen in dem darzustellenden Ausdrucke gefunden werden kann. \WMark{(\textsuperscript{4})}

\WRule%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0159,level=1]{Notes to VI}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0159}{VI-Notes}{143}\WHead{N}{}{}}%
\Folio{R-0159}{Works\enspace / \enspace VI, notes}{rie-contents}{\PrintNumber{R-0159}{143}}%
\begin{center}\large\textls{Anmerkungen.}\end{center}

(1) (Zu Seite 92.) Der hier ausgesprochene Satz bedarf einer gewissen Einschränkung und näheren Präcisirung, wie von Tonelli bemerkt ist (Atti della R. accademia dei Lincei Ser. II vol. 2 1875. Im Auszug in den Nachrichten der Gesellschaft der Wissenschaften zu Göttingen 1875).

Wenn das Curvensystem \(a\) sowohl mit dem Curvensystem \(b\) als mit einem zweiten Curvensystem \(c\) einen Theil der Fläche \(F\) vollständig begrenzt, so ist, damit die Curvensysteme \(b\) und \(c\) zusammen genommen gleichfalls einen Theil der Fläche begrenzen, im Allgemeinen erforderlich, dass nicht schon \textls{ein Theil} der Curven \(a\) mit \(b\) oder mit \(c\) zusammen einen Flächentheil begrenzen.

Der von den Curvensystemen \(b\), \(c\) begrenzte Flächentheil, der, auch wenn die Flächentheile \(a\), \(b\) und \(a\), \(c\) einfach sind, aus mehreren getrennten Stücken bestehen kann, wird von Tonelli in folgender Weise beschrieben: Er besteht aus der Gesammtheit der Flächentheile \(a\), \(b\) und \(a\), \(c\), wenn von den \textls{gemeinsamen} Stücken dieser beiden Flächentheile diejenigen weggenommen werden, die durch Curven \(a\) begrenzt sind.

Das von Tonelli gewählte Beispiel einer geschlossenen und durch einen Punkt begrenzten fünffach zusammenhängenden Doppel-Ringfläche erläutert und veranschaulicht diese Verhältnisse.

Auf die von Riemann gemachte Anwendung dieses Satzes auf die Definition des \((n+1)\)fachen Zusammenhanges, in der das zuvor mit \(a\) bezeichnete System immer nur aus \textls{einer} Curve, nämlich der durch \(b\) ersetzten Curve \(a\) besteht, sind diese Bemerkungen ohne Einfluss.

(2) (Zu Seite 114.) Setzt man \(dz=ds\,e^{i\varphi}\), so ist \(\varphi\) der Winkel, den die Richtung des Elementes \(ds\) der Begrenzungslinie mit der \(x\)-Axe bildet, und also das Integral
\[
\frac{1}{2\pi i}\int d\log\frac{dz}{ds}=\frac{1}{2\pi}\int d\varphi
\]
\noindent gleich der Anzahl der Umdrehungen, welche die Richtung der Begrenzungslinie beim Durchlaufen in positivem Sinne macht. Dabei wird jeder Querschnitt zweimal in entgegengesetztem Sinne durchlaufen, so dass diese Theile der Drehung sich aufheben, und nur die von den \(2p-1\) Knotenpunkten des Querschnittnetzes (§. 3) herrührenden Drehungen, deren jede \(2\pi\) beträgt, übrig bleiben. So ergiebt sich die Relation \(\mathrm{w}-2n=2\,(p-1)\), die der Ausdruck für den am Anfang des §. 7 ausgesprochenen Lehrsatz ist.

Einen Beweis dieses Theorems, der vom Dirichlet'schen Princip keinen Gebrauch macht und überhaupt von Massverhältnissen ganz absieht, hat C. Neumann gegeben (Vorlesungen über Riemann's Theorie der Abel'schen Integrale Cap. 7, §. 8, zweite Auflage, Leipzig 1884).%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0160}{VI-Notes}{144}\WHead{L}{144}{Anmerkungen.}}%
\Folio{R-0160}{Works\enspace / \enspace VI, notes}{rie-contents}{\PrintNumber{R-0160}{144}}%
(3) (Zu Seite 139.) Den in §. 25 angeregten Gedankengang haben J. Thomae (Journal für Mathematik Bd. 66, 71, 75), Fuchs (ebenda Bd. 73) und F. Klein (Mathematische Annalen Bd. 36) weiter verfolgt.

(4) (Zu Seite 142.) Ueber die Form der algebraischen Function \(f\) mögen noch einige Bemerkungen folgen. Ist \(n\) der kleinste gemeinschaftliche Nenner der Grössen \(h_\nu\) und \(g_\nu\), so ist die \(n\)te Potenz von \(f\) eine einwerthige Function sowohl von \((s, z)\) als von sämmtlichen Grössenpaaren \((\sigma, \zeta)\) und folglich \(f\) die \(n\)te Wurzel aus einer rationalen Function. Diese rationale Function muss als Function von \((s, z)\) so bestimmt werden, dass sie für die \(p\) Grössenpaare \((\sigma, \zeta)\) unendlich von der \(n\)ten Ordnung wird, und dass von den \(np\) Punkten, für welche sie unendlich klein wird, ebenfalls je \(n\) zusammenfallen.

Ist \(l\) irgend eine Function von \((s, z)\), welche an den Querschnitten dieselben Factoren erlangt, wie \(f\), und bezeichnet \(\lambda_\mu\) den Werth dieser Function für das Werthenpaar \((\sigma_\mu, \zeta_\mu)\), so ist \(f\cdot l^{-1}\,\lambda_1\,\lambda_2\,\Wdots{3}\,\lambda_p\) eine rationale Function \(\varrho\) von \((s, z)\) und sämmtlichen Grössen \((\sigma, \zeta)\); also:
\[
f=\frac{\varrho l}{\lambda_1\,\lambda_2\,\Wdots{3}\,\lambda_p}\pdot
\]

[Bemerkung aus den in Riemann's Nachlass befindlichen Entwürfen zur vorstehenden Abhandlung.]
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0161,level=1]{VII. On the number of primes less than a given magnitude}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0161}{VII}{145}\WHead{N}{}{}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{10}}%
\Folio{R-0161}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0161}{145}}%
\begin{center}
{\Large\textbf{VII.}\par}

\medskip
{\Large Ueber die Anzahl der Primzahlen unter einer\\ gegebenen Grösse.\par}

\medskip
{\small (Monatsberichte der Berliner Akademie, November 1859)\par}
\end{center}

Meinen Dank für die Auszeichnung, welche mir die Akademie durch die Aufnahme unter ihre Correspondenten hat zu Theil werden lassen, glaube ich am besten dadurch zu erkennen zu geben, dass ich von der hierdurch erhaltenen Erlaubniss baldigst Gebrauch mache durch Mittheilung einer Untersuchung über die Häufigkeit der Primzahlen; ein Gegenstand, welcher durch das Interesse, welches \textls{Gauss} und \textls{Dirichlet} demselben längere Zeit geschenkt haben, einer solchen Mittheilung vielleicht nicht ganz unwerth erscheint.

Bei dieser Untersuchung diente mir als Ausgangspunkt die von \textls{Euler} gemachte Bemerkung, dass das Product
\[
\WRprod \frac{1}{1-\frac{1}{p^s}} = \Wsum \frac{1}{n^s},
\]
wenn für \(p\) alle Primzahlen, für \(n\) alle ganzen Zahlen gesetzt werden. Die Function der complexen Veränderlichen \(s\), welche durch diese beiden Ausdrücke, so lange sie convergiren, dargestellt wird, bezeichne ich durch \(\zeta(s)\). Beide convergiren nur, so lange der reelle Theil von \(s\) grösser als 1 ist; es lässt sich indess leicht ein immer gültig bleibender Ausdruck der Function finden. Durch Anwendung der Gleichung
\[
\int\limits_0^\infty e^{-nx}\,x^{s-1}\,dx = \frac{\varPi(s-1)}{n^s}
\]
erhält man zunächst
\[
\varPi(s-1)\,\zeta(s) = \int\limits_0^\infty \frac{x^{s-1}\,dx}{e^x-1}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0162}{VII}{146}\WHead{L}{146}{VII. Ueber die Anzahl der Primzahlen}}%
\Folio{R-0162}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0162}{146}}%
\noindent Betrachtet man nun das Integral
\[
\int \frac{(-x)^{s-1}\,dx}{e^x-1}
\]
von \(+\infty\) bis \(+\infty\) positiv um ein Grössengebiet erstreckt, welches den Werth 0, aber keinen andern Unstetigkeitswerth der Function unter dem Integralzeichen im Innern enthält, so ergiebt sich dieses leicht gleich
\[
(e^{-\pi si}-e^{\pi si})\int\limits_0^\infty \frac{x^{s-1}\,dx}{e^x-1},
\]
vorausgesetzt, dass in der vieldeutigen Function \((-x)^{s-1}=e^{(s-1)\log(-x)}\) der Logarithmus von \(-x\) so bestimmt worden ist, dass er für ein negatives \(x\) reell wird. Man hat daher
\[
2\sin\pi s\,\varPi(s-1)\,\zeta(s) = i\int\limits_\infty^\infty \frac{(-x)^{s-1}\,dx}{e^x-1},
\]
das Integral in der eben angegebenen Bedeutung verstanden.

Diese Gleichung giebt nun den Werth der Function \(\zeta(s)\) für jedes beliebige complexe \(s\) und zeigt, dass sie einwerthig und für alle endlichen Werthe von \(s\), ausser 1, endlich ist, so wie auch, dass sie verschwindet, wenn \(s\) gleich einer negativen geraden Zahl ist. \WMark{(\textsuperscript{1})}

Wenn der reelle Theil von \(s\) negativ ist, kann das Integral, statt positiv um das angegebene Grössengebiet auch negativ um das Grössengebiet, welches sämmtliche übrigen complexen Grössen enthält, erstreckt werden, da das Integral durch Werthe mit unendlich grossem Modul dann unendlich klein ist. Im Innern dieses Grössengebiets aber wird die Function unter dem Integralzeichen nur unstetig, wenn \(x\) gleich einem ganzen Vielfachen von \(\pm 2\pi i\) wird und das Integral ist daher gleich der Summe der Integrale negativ um diese Werthe genommen. Das Integral um den Werth \(n\,2\pi i\) aber ist \(=(-n\,2\pi i)^{s-1}(-2\pi i)\), man erhält daher
\[
2\sin\pi s\,\varPi(s-1)\,\zeta(s) = (2\pi)^s\,\Wsum n^{s-1}\bigl((-i)^{s-1}+i^{s-1}\bigr),
\]
also eine Relation zwischen \(\zeta(s)\) und \(\zeta(1-s)\), welche sich mit Benutzung bekannter Eigenschaften der Function \(\varPi\) auch so ausdrücken lässt:
\[
\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}}\,\zeta(s)
\]
bleibt ungeändert, wenn \(s\) in \(1-s\) verwandelt wird.

Diese Eigenschaft der Function veranlasste mich statt \(\varPi(s-1)\) das Integral \(\varPi\Bigl(\frac{s}{2}-1\Bigr)\) in dem allgemeinen Gliede der Reihe \(\displaystyle\sum\frac{1}{n^s}\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0163}{VII}{147}\WHead{R}{147}{unter einer gegebenen Grösse.}\WSig{}{10*}}%
\Folio{R-0163}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0163}{147}}%
einzuführen, wodurch man einen sehr bequemen Ausdruck der Function \(\zeta(s)\) erhält. In der That hat man
\[
\frac{1}{n^s}\,\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}} = \int\limits_0^\infty e^{-nn\pi x}x^{\frac{s}{2}-1}\,dx,
\]
also, wenn man
\[
\sum_1^\infty e^{-nn\pi x} = \psi(x)
\]
setzt,
\[
\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}}\,\zeta(s) = \int\limits_0^\infty \psi(x)\,x^{\frac{s}{2}-1}\,dx,
\]
oder da
\[
2\psi(x)+1 = x^{-\frac{1}{2}}\Bigl(2\psi\Bigl(\frac{1}{x}\Bigr)+1\Bigr),\ \text{(Jacobi, Fund. S. 184)}\ \WMark{*)}
\]\PrintNote{R-0163-1}{147}{\WMark{*)}\, Jacobi's gesammelte Werke Bd. I. S. 235. \hfill W.}
\[
\begin{gathered}
\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}}\,\zeta(s) = \int\limits_1^\infty \psi(x)\,x^{\frac{s}{2}-1}\,dx + \int\limits_0^1 \psi\Bigl(\frac{1}{x}\Bigr)x^{\frac{s-3}{2}}\,dx\\
+\tfrac{1}{2}\int\limits_0^1\Bigl(x^{\frac{s-3}{2}}-x^{\frac{s}{2}-1}\Bigr)dx\\
= \frac{1}{s(s-1)} + \int\limits_1^\infty \psi(x)\Bigl(x^{\frac{s}{2}-1}+x^{-\frac{1+s}{2}}\Bigr)dx.
\end{gathered}
\]

Ich setze nun \(s=\tfrac{1}{2}+ti\) und
\[
\varPi\Bigl(\frac{s}{2}\Bigr)(s-1)\,\pi^{-\frac{s}{2}}\,\zeta(s) = \xi(t),
\]
so dass
\[
\xi(t) = \tfrac{1}{2}-(tt+\tfrac{1}{4})\int\limits_1^\infty \psi(x)\,x^{-\frac{3}{4}}\cos(\tfrac{1}{2}t\log x)\,dx
\]
oder auch
\[
\xi(t) = 4\int\limits_1^\infty \frac{d(x^{\frac{3}{2}}\psi'(x))}{dx}\,x^{-\frac{1}{4}}\cos(\tfrac{1}{2}t\log x)\,dx.
\]

Diese Function ist für alle endlichen Werthe von \(t\) endlich, und lässt sich nach Potenzen von \(tt\) in eine sehr schnell convergirende Reihe entwickeln. Da für einen Werth von \(s\), dessen reeller Bestandtheil grösser als 1 ist, \(\log\zeta(s)=-\Wsum\log(1-p^{-s})\) endlich bleibt, und von den Logarithmen der übrigen Factoren von \(\xi(t)\) dasselbe gilt, so kann die Function \(\xi(t)\) nur verschwinden, wenn der imaginäre Theil von \(t\) zwischen \(\tfrac{1}{2}i\) und \(-\tfrac{1}{2}i\) liegt. Die Anzahl der Wurzeln von \(\xi(t)=0\), deren reeller Theil zwischen 0 und \(T\) liegt, ist etwa%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0164}{VII}{148}\WHead{L}{148}{VII. Ueber die Anzahl der Primzahlen}}%
\Folio{R-0164}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0164}{148}}%
\[
= \frac{T}{2\pi}\log\frac{T}{2\pi}-\frac{T}{2\pi};
\]
denn das Integral \(\int d\log\xi(t)\) positiv um den Inbegriff der Werthe von \(t\) erstreckt, deren imaginärer Theil zwischen \(\tfrac{1}{2}i\) und \(-\tfrac{1}{2}i\) und deren reeller Theil zwischen 0 und \(T\) liegt, ist (bis auf einen Bruchtheil von der Ordnung der Grösse \(\frac{1}{T}\)) gleich \(\Bigl(T\log\frac{T}{2\pi}-T\Bigr)i\); dieses Integral aber ist gleich der Anzahl der in diesem Gebiet liegenden Wurzeln von \(\xi(t)=0\), multiplicirt mit \(2\pi i\). Man findet nun in der That etwa so viel reelle Wurzeln innerhalb dieser Grenzen, und es ist sehr wahrscheinlich, dass alle Wurzeln reell sind. Hiervon wäre allerdings ein strenger Beweis zu wünschen; ich habe indess die Aufsuchung desselben nach einigen flüchtigen vergeblichen Versuchen vorläufig bei Seite gelassen, da er für den nächsten Zweck meiner Untersuchung entbehrlich schien.

Bezeichnet man durch \(\alpha\) jede Wurzel der Gleichung \(\xi(\alpha)=0\), so kann man \(\log\xi(t)\) durch
\[
\Wsum\log\Bigl(1-\frac{tt}{\alpha\alpha}\Bigr)+\log\xi(0)
\]
ausdrücken; denn da die Dichtigkeit der Wurzeln von der Grösse \(t\) mit \(t\) nur wie \(\log\frac{t}{2\pi}\) wächst, so convergirt dieser Ausdruck und wird für ein unendliches \(t\) nur unendlich wie \(t\log t\); er unterscheidet sich also von \(\log\xi(t)\) um eine Function von \(tt\), die für ein endliches \(t\) stetig und endlich bleibt und mit \(tt\) dividirt für ein unendliches \(t\) unendlich klein wird. Dieser Unterschied ist folglich eine Constante, deren Werth durch Einsetzung von \(t=0\) bestimmt werden kann.

Mit diesen Hülfsmitteln lässt sich nun die Anzahl der Primzahlen, die kleiner als \(x\) sind, bestimmen.

Es sei \(F(x)\), wenn \(x\) nicht gerade einer Primzahl gleich ist, gleich dieser Anzahl, wenn aber \(x\) eine Primzahl ist, um \(\tfrac{1}{2}\) grösser, so dass für ein \(x\), bei welchem \(F(x)\) sich sprungweise ändert,
\[
F(x) = \frac{F(x+0)+F(x-0)}{2}.
\]

Ersetzt man nun in
\[
\log\zeta(s) = -\Wsum\log(1-p^{-s}) = \Wsum p^{-s}+\tfrac{1}{2}\Wsum p^{-2s}+\tfrac{1}{3}\Wsum p^{-3s}+\Wcdots{3}
\]
\[
p^{-s}\ \text{durch}\ s\int\limits_p^\infty x^{-s-1}\,dx,\ p^{-2s}\ \text{durch}\ s\int\limits_{p^2}^\infty x^{-s-1}\,dx,\ \Wdots{3},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0165}{VII}{149}\WHead{R}{149}{unter einer gegebenen Grösse.}}%
\Folio{R-0165}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0165}{149}}%
\noindent so erhält man
\[
\frac{\log\zeta(s)}{s} = \int\limits_1^\infty f(x)\,x^{-s-1}\,dx,
\]
wenn man
\[
F(x)+\tfrac{1}{2}F(x^{\frac{1}{2}})+\tfrac{1}{3}F(x^{\frac{1}{3}})+\Wcdots{3}
\]
durch \(f(x)\) bezeichnet.

Diese Gleichung ist gültig für jeden complexen Werth \(a+bi\) von \(s\), wenn \(a>1\). Wenn aber in diesem Umfange die Gleichung
\[
g(s) = \int\limits_0^\infty h(x)\,x^{-s}\,d\log x
\]
gilt, so kann man mit Hülfe des \textls{Fourier}'schen Satzes die Function \(h\) durch die Function \(g\) ausdrücken. Die Gleichung zerfällt, wenn \(h(x)\) reell ist und
\[
g(a+bi) = g_1(b)+ig_2(b),
\]
in die beiden folgenden:
\[
g_1(b) = \int\limits_0^\infty h(x)\,x^{-a}\cos(b\log x)\,d\log x,
\]
\[
ig_2(b) = -i\int\limits_0^\infty h(x)\,x^{-a}\sin(b\log x)\,d\log x.
\]

Wenn man beide Gleichungen mit
\[
\bigl(\cos(b\log y)+i\sin(b\log y)\bigr)\,db
\]
multiplicirt und von \(-\infty\) bis \(+\infty\) integrirt, so erhält man in beiden auf der rechten Seite nach dem \textls{Fourier}'schen Satze \(\pi h(y)y^{-a}\), also, wenn man beide Gleichungen addirt und mit \(iy^a\) multiplicirt,
\[
2\pi ih(y) = \int\limits_{a-\infty i}^{a+\infty i} g(s)\,y^s\,ds,
\]
worin die Integration so auszuführen ist, dass der reelle Theil von \(s\) constant bleibt. \WMark{(\textsuperscript{2})}

Das Integral stellt für einen Werth von \(y\), bei welchem eine sprungweise Aenderung der Function \(h(y)\) stattfindet, den Mittelwerth aus den Werthen der Function \(h\) zu beiden Seiten des Sprunges dar. Bei der hier vorausgesetzten Bestimmungsweise der Function \(f(x)\) besitzt diese dieselbe Eigenschaft, und man hat daher völlig allgemein%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0166}{VII}{150}\WHead{L}{150}{VII. Ueber die Anzahl der Primzahlen}}%
\Folio{R-0166}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0166}{150}}%
\[
f(y)=\frac{1}{2\pi i}\int\limits_{a-\infty i}^{a+\infty i}\frac{\log\zeta(s)}{s}\,y^{s}\,ds\,.
\]

Für \(\log\zeta\) kann man nun den früher gefundenen Ausdruck
\[
\frac{s}{2}\log\pi-\log(s-1)-\log\varPi\Bigl(\frac{s}{2}\Bigr)+\Wsum\nolimits^{\alpha}\log\Bigl(1+\frac{(s-\tfrac{1}{2})^{2}}{\alpha\alpha}\Bigr)+\log\xi(0)
\]
\noindent substituiren; die Integrale der einzelnen Glieder dieses Ausdrucks würden aber dann ins Unendliche ausgedehnt nicht convergiren, weshalb es zweckmässig ist, die Gleichung vorher durch partielle Integration in
\[
f(x)=-\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{d\,\frac{\log\zeta(s)}{s}}{ds}\,x^{s}\,ds
\]
\noindent umzuformen.

Da
\[
-\log\varPi\Bigl(\frac{s}{2}\Bigr)=\lim\biggl(\sum\limits_{n=1}^{n=m}\log\Bigl(1+\frac{s}{2n}\Bigr)-\frac{s}{2}\log m\biggr),
\]
\noindent für \(m=\infty\), also
\[
-\frac{d\,\frac{1}{s}\log\varPi\left(\frac{s}{2}\right)}{ds}=\sum\limits_{1}^{\infty}\frac{d\,\frac{1}{s}\log\left(1+\frac{s}{2n}\right)}{ds}\,,
\]
\noindent so erhalten dann sämmtliche Glieder des Ausdruckes für \(f(x)\) mit Ausnahme von
\[
\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{1}{ss}\log\xi(0)\,x^{s}\,ds=\log\xi(0)
\]
\noindent die Form
\[
\pm\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{d\left(\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)\right)}{ds}\,x^{s}\,ds\,.
\]

Nun ist aber
\[
\frac{d\left(\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)\right)}{d\beta}=\frac{1}{(\beta-s)\,\beta}\,,
\]
\noindent und, wenn der reelle Theil von \(s\) grösser als der reelle Theil von \(\beta\) ist,
\[
-\frac{1}{2\pi i}\int\limits_{a-\infty i}^{a+\infty i}\frac{x^{s}\,ds}{(\beta-s)\,\beta}=\frac{x^{\beta}}{\beta}=\int\limits_{\infty}^{x}x^{\beta-1}\,dx\,,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0167}{VII}{151}\WHead{R}{151}{unter einer gegebenen Grösse.}}%
\Folio{R-0167}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0167}{151}}%
\noindent oder
\[
=\int\limits_{0}^{x}x^{\beta-1}\,dx\,,
\]
\noindent je nachdem der reelle Theil von \(\beta\) negativ oder positiv ist. Man hat daher
\[
\begin{aligned}
&\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{d\left(\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)\right)}{ds}\,x^{s}\,ds\\
&\qquad=-\frac{1}{2\pi i}\int\limits_{a-\infty i}^{a+\infty i}\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)x^{s}\,ds\\
&\qquad=\int\limits_{\infty}^{x}\frac{x^{\beta-1}}{\log x}\,dx+\text{const. im ersten}
\end{aligned}
\]
\noindent und
\[
=\int\limits_{0}^{x}\frac{x^{\beta-1}}{\log x}\,dx+\text{const. im zweiten Falle.}
\]

Im ersten Falle bestimmt sich die Integrationsconstante, wenn man den reellen Theil von \(\beta\) negativ unendlich werden lässt; im zweiten Falle erhält das Integral von 0 bis \(x\) um \(2\pi i\) verschiedene Werthe, je nachdem die Integration durch complexe Werthe mit positivem oder negativem Arcus geschieht, und wird, auf jenem Wege genommen, unendlich klein, wenn der Coefficient von \(i\) in dem Werthe von \(\beta\) positiv unendlich wird, auf letzterem aber, wenn dieser Coefficient negativ unendlich wird. Hieraus ergiebt sich, wie auf der linken Seite \(\log\left(1-\frac{s}{\beta}\right)\) zu bestimmen ist, damit die Integrationsconstante wegfällt.

Durch Einsetzung dieser Werthe in den Ausdruck von \(f(x)\) erhält man
\[
\begin{aligned}
f(x)=\mathit{Li}(x)-\Wsum\nolimits^{\alpha}\Bigl(\mathit{Li}\bigl(x^{\frac{1}{2}+\alpha i}\bigr)+\mathit{Li}\bigl(x^{\frac{1}{2}-\alpha i}\bigr)\Bigr)&\\
+\int\limits_{x}^{\infty}\frac{1}{x^{2}-1}\,\frac{dx}{x\log x}+\log\xi(0),\ \WMark{(\textsuperscript{3})}&
\end{aligned}
\]
\noindent wenn in \(\Wsum^{\alpha}\) für \(\alpha\) sämmtliche positiven (oder einen positiven reellen Theil enthaltenden) Wurzeln der Gleichung \(\xi(\alpha)=0\), ihrer Grösse nach geordnet, gesetzt werden. Es lässt sich, mit Hülfe einer genaueren Discussion der Function \(\xi\), leicht zeigen, dass bei dieser Anordnung der Werth der Reihe%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0168}{VII}{152}\WHead{L}{152}{VII. Ueber die Anzahl der Primzahlen}}%
\Folio{R-0168}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0168}{152}}%
\[
\Wsum\Bigl(\mathit{Li}\bigl(x^{\frac{1}{2}+\alpha i}\bigr)+\mathit{Li}\bigl(x^{\frac{1}{2}-\alpha i}\bigr)\Bigr)\log x
\]
\noindent mit dem Grenzwerth, gegen welchen
\[
\frac{1}{2\pi i}\int\limits_{a-bi}^{a+bi}\frac{d\,\frac{1}{s}\Wsum\log\left(1+\frac{(s-\frac{1}{2})^{2}}{\alpha\alpha}\right)}{ds}\,x^{s}\,ds
\]
\noindent bei unaufhörlichem Wachsen der Grösse \(b\) convergirt, übereinstimmt; durch veränderte Anordnung aber würde sie jeden beliebigen reellen Werth erhalten können.

Aus \(f(x)\) findet sich \(F(x)\) mittelst der durch Umkehrung der Relation
\[
f(x)=\Wsum\frac{1}{n}\,F\Bigl(x^{\frac{1}{n}}\Bigr)
\]
\noindent sich ergebenden Gleichung
\[
F(x)=\Wsum(-1)^{\mu}\,\frac{1}{m}\,f\Bigl(x^{\frac{1}{m}}\Bigr),
\]
\noindent worin für \(m\) der Reihe nach die durch kein Quadrat ausser 1 theilbaren Zahlen zu setzen sind und \(\mu\) die Anzahl der Primfactoren von \(m\) bezeichnet.

Beschränkt man \(\Wsum^{\alpha}\) auf eine endliche Zahl von Gliedern, so giebt die Derivirte des Ausdrucks für \(f(x)\) oder, bis auf einen mit wachsendem \(x\) sehr schnell abnehmenden Theil,
\[
\frac{1}{\log x}-2\Wsum\nolimits^{\alpha}\frac{\cos(\alpha\log x)\,x^{-\frac{1}{2}}}{\log x}
\]
\noindent einen angenäherten Ausdruck für die Dichtigkeit der Primzahlen \(+\) der halben Dichtigkeit der Primzahlquadrate \(+\ \frac{1}{3}\) von der Dichtigkeit der Primzahlcuben u. s. w. von der Grösse \(x\).

Die bekannte Näherungsformel \(F(x)=\mathit{Li}(x)\) ist also nur bis auf Grössen von der Ordnung \(x^{\frac{1}{2}}\) richtig und giebt einen etwas zu grossen Werth; denn die nicht periodischen Glieder in dem Ausdrucke von \(F(x)\) sind, von Grössen, die mit \(x\) nicht in's Unendliche wachsen, abgesehen:
\[
\begin{gathered}
\mathit{Li}(x)-\tfrac{1}{2}\,\mathit{Li}(x^{\frac{1}{2}})-\tfrac{1}{3}\,\mathit{Li}(x^{\frac{1}{3}})-\tfrac{1}{5}\,\mathit{Li}(x^{\frac{1}{5}})+\tfrac{1}{6}\,\mathit{Li}(x^{\frac{1}{6}})\\
-\tfrac{1}{7}\,\mathit{Li}(x^{\frac{1}{7}})+\Wcdots{3}
\end{gathered}
\]

In der That hat sich bei der von \textls{Gauss} und \textls{Goldschmidt} vorgenommenen und bis zu \(x=\) drei Millionen fortgesetzten Vergleichung von \(\mathit{Li}(x)\) mit der Anzahl der Primzahlen unter \(x\) diese Anzahl schon vom ersten Hunderttausend an stets kleiner als \(\mathit{Li}(x)\) ergeben, und%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0169}{VII}{153}\WHead{R}{153}{unter einer gegebenen Grösse.}}%
\Folio{R-0169}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0169}{153}}%
zwar wächst die Differenz unter manchen Schwankungen allmählich mit \(x\). Aber auch die von den periodischen Gliedern abhängige stellenweise Verdichtung und Verdünnung der Primzahlen hat schon bei den Zählungen die Aufmerksamkeit erregt, ohne dass jedoch hierin eine Gesetzmässigkeit bemerkt worden wäre. Bei einer etwaigen neuen Zählung würde es interessant sein, den Einfluss der einzelnen in dem Ausdrucke für die Dichtigkeit der Primzahlen enthaltenen periodischen Glieder zu verfolgen. Einen regelmässigeren Gang als \(F(x)\) würde die Function \(f(x)\) zeigen, welche sich schon im ersten Hundert sehr deutlich als mit \(\mathit{Li}(x)+\log\xi(0)\) im Mittel übereinstimmend erkennen lässt.

\WRule%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0170,level=1]{Notes to VII}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0170}{VII-Notes}{154}\WHead{N}{}{}}%
\Folio{R-0170}{Works\enspace / \enspace VII, notes}{rie-contents}{\PrintNumber{R-0170}{154}}%
\begin{center}\large\textls{Anmerkungen.}\end{center}

In einem Briefe, dessen Entwurf im Nachlass vorliegt, findet sich, nachdem das Resultat der Arbeit mitgetheilt ist, folgende Bemerkung:

„Den Beweis habe ich noch nicht völlig ausgeführt, und ich möchte in Betreff desselben \Wdots{2} noch die Bemerkung beifügen, dass die beiden Sätze, welche ich dort nur angeführt habe,

dass zwischen 0 und \(T\) etwa \(\displaystyle\frac{T}{2\pi}\log\frac{T}{2\pi}-\frac{T}{2\pi}\) reelle Wurzeln der Gleichung \(\xi(\alpha)=0\) liegen, und

dass die Reihe \(\Wsum^{\alpha}\Bigl(Li\bigl(x^{\frac{1}{2}+\alpha i}\bigr)+Li\bigl(x^{\frac{1}{2}-\alpha i}\bigr)\Bigr)\), wenn die Glieder nach wachsenden \(\alpha\) geordnet werden, gegen denselben Grenzwerth convergirt, wie
\[
\frac{1}{2\pi i\log x}\int\limits_{a-bi}^{a+bi}\frac{d\,\frac{1}{s}\log\frac{\xi((s-\frac{1}{2})i)}{\xi(0)}}{ds}\,x^{s}\,ds\text{ bei unaufhörlichem Wachsen der Grösse }b
\]
\noindent aus einer neuen Entwicklung der Function \(\xi\) folgen, welche ich aber noch nicht genug vereinfacht hatte, um sie mittheilen zu können.“

Trotz mancher späterer Untersuchungen (Scheibner, Pilz, Stieltjes) sind die Dunkelheiten dieser Arbeit noch nicht völlig aufgehellt.

(1) (Zu Seite 146.) Dies Verhalten der Function \(\zeta(s)\) ergiebt sich mit Benutzung der zweiten Form dieser Function
\[
2\,\zeta(s)=\pi i\Sic{25}\,\varPi(-s)\int\limits_{\infty}^{\infty}\frac{(-x)^{s-1}\,dx}{e^{x}-1}
\]
\noindent und mit Rücksicht darauf, dass \(\displaystyle\frac{1}{e^{x}-1}+\frac{1}{2}\) in der Entwicklung nach steigenden Potenzen von \(x\) nur ungerade Potenzen enthält.

(2) (Zu Seite 149.) Der Ausdruck dieses Satzes ist nicht ganz genau. Die beiden Gleichungen, einzeln in der angegebenen Weise behandelt, ergeben, wenn die Integrationsgrenzen 0, \(\infty\) auf \(\log x\) bezogen werden, \(\displaystyle\pi y^{-\alpha}\left(h(y)\pm h\left(\frac{1}{y}\right)\right)\), und also erst in ihrer Summe die Formel des Textes.

(3) (Zu Seite 151.) Die Function \(Li(x)\) ist für reelle Werthe von \(x\), die grösser als 1 sind, zu definiren durch das Integral \(\displaystyle\int\limits_{0}^{x}\frac{dx}{\log x}\pm\pi i\), wo das obere oder das untere Zeichen zu nehmen ist, je nachdem die Integration durch complexe%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0171}{VII-Notes}{155}\WHead{R}{155}{Anmerkungen.}}%
\Folio{R-0171}{Works\enspace / \enspace VII, notes}{rie-contents}{\PrintNumber{R-0171}{155}}%
Werthe mit positivem oder negativem Arcus geschieht. Daraus leitet man leicht die von Scheibner (Schlömilch's Zeitschrift Bd. V) gegebene Entwicklung her
\[
Li(x)=\log\log x-\varGamma'(1)+\sum\limits_{1,\,\infty}^{x}\Sic{26}\frac{(\log x)^{n}}{n\pdot n!}\,,
\]
\noindent die für alle Werthe von \(x\) gilt, und für negative reelle Werthe eine Unstetigkeit ergiebt. (Vgl. Gauss-Bessel Briefwechsel.)

Befolgt man die von Riemann angedeutete Rechnung, so findet man in der Formel \(\log\dfrac{1}{2}\) anstatt \(\log\xi(0)\). Möglicherweise liegt nur ein Schreib- oder Druckfehler vor, \(\log\xi(0)\) an Stelle von \(\log\zeta(0)\), da \(\zeta(0)=\dfrac{1}{2}\) ist.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0172,level=1]{VIII. The propagation of plane air waves of finite amplitude}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0172}{VIII}{156}\WHead{N}{}{}}%
\Folio{R-0172}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0172}{156}}%
\begin{center}
{\Large VIII.}

\medskip
{\large Ueber die Fortpflanzung ebener Luftwellen von endlicher Schwingungsweite.}

\medskip
{\small\textbf{(Aus dem achten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1860.)}}
\end{center}

Obwohl die Differentialgleichungen, nach welchen sich die Bewegung der Gase bestimmt, längst aufgestellt worden sind, so ist doch ihre Integration fast nur für den Fall ausgeführt worden, wenn die Druckverschiedenheiten als unendlich kleine Bruchtheile des ganzen Drucks betrachtet werden können, und man hat sich bis auf die neueste Zeit begnügt, nur die ersten Potenzen dieser Bruchtheile zu berücksichtigen. Erst ganz vor Kurzem hat \textls{Helmholtz} auch die Glieder zweiter Ordnung mit in die Rechnung gezogen und daraus die objective Entstehung von Combinationstönen erklärt. Es lassen sich indess für den Fall, dass die anfängliche Bewegung allenthalben in gleicher Richtung stattfindet und in jeder auf dieser Richtung senkrechten Ebene Geschwindigkeit und Druck constant sind, die exacten Differentialgleichungen vollständig integriren; und wenn auch zur Erklärung der bis jetzt experimentell festgestellten Erscheinungen die bisherige Behandlung vollkommen ausreicht, so könnten doch, bei den grossen Fortschritten, welche in neuester Zeit durch \textls{Helmholtz} auch in der experimentellen Behandlung akustischer Fragen gemacht worden sind, die Resultate dieser genaueren Rechnung in nicht allzu ferner Zeit vielleicht der experimentellen Forschung einige Anhaltspunkte gewähren; und dies mag, abgesehen von dem theoretischen Interesse, welches die Behandlung nicht linearer partieller Differentialgleichungen hat, die Mittheilung derselben rechtfertigen.

Für die Abhängigkeit des Drucks von der Dichtigkeit würde das \textls{Boyle}’sche Gesetz vorauszusetzen sein, wenn die durch die Druckveränderungen bewirkten Temperaturverschiedenheiten sich so schnell ausglichen, dass die Temperatur des Gases als constant betrachtet werden dürfte. Es ist aber wahrscheinlich der Wärmeaustausch ganz%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0173}{VIII}{157}\WHead{R}{157}{VIII. Ueber die Fortpflanzung ebener Luftwellen etc.}}%
\Folio{R-0173}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0173}{157}}%
zu vernachlässigen, und man muss daher für diese Abhängigkeit das Gesetz zu Grunde legen, nach welchem sich der Druck des Gases mit der Dichtigkeit ändert, wenn es keine Wärme aufnimmt oder abgiebt.

Nach dem \textls{Boyle}’schen und \textls{Gay-Lussac}’schen Gesetze ist, wenn \(v\) das Volumen der Gewichtseinheit, \(p\) den Druck und \(T\) die Temperatur von \(-\,273^{0}\)C an gerechnet bezeichnet,
\[
\log p + \log v = \log T + \text{const.}
\]

Betrachten wir hier \(T\) als Function von \(p\) und \(v\) und nennen die specifische Wärme bei constantem Drucke \(c\), bei constantem Volumen \(c'\), beide auf die Gewichtseinheit bezogen, so wird von dieser Gewichtseinheit, wenn \(p\) und \(v\) sich um \(dp\) und \(dv\) ändern, die Wärmemenge
\[
c\,\frac{\partial T}{\partial v}\,dv + c'\,\frac{\partial T}{\partial p}\,dp
\]
\noindent oder, da \(\frac{\partial\log T}{\partial\log v} = \frac{\partial\log T}{\partial\log p} = 1\),
\[
T(c\,d\log v + c'\,d\log p)
\]
\noindent aufgenommen. Wenn daher keine Wärmeaufnahme stattfindet, so ist \(d\log p = -\,\frac{c}{c'}\,d\log v\), und also, wenn man mit \textls{Poisson} annimmt, dass das Verhältniss der beiden specifischen Wärmen \(\frac{c}{c'} = k\) von Temperatur und Druck unabhängig ist,
\[
\log p = -\,k\log v + \text{const.}
\]

Nach neueren Versuchen von \textls{Regnault}, \textls{Joule} und \textls{W. Thomson} sind diese Sätze für Sauerstoff, Stickstoff und Wasserstoff und deren Gemenge unter allen darstellbaren Drucken und Temperaturen wahrscheinlich sehr nahe gültig.

Durch \textls{Regnault} ist für diese Gase eine sehr nahe Anschmiegung an das \textls{Boyle}’sche und \textls{Gay-Lussac}’sche Gesetz und die Unabhängigkeit der specifischen Wärme \(c\) von Temperatur und Druck festgestellt worden:

Für atmosphärische Luft fand \textls{Regnault}
\begin{center}
\begin{tabular}{@{}c@{\ \ }c@{\,}r@{\ \ }c@{\ \ }c@{\,}r@{\ \ }l@{}}
zwischen & \(-\) & \(30^{0}\)C & und & \(+\) & \(10^{0}\)C & \(c = 0{,}2377\)\\
„ & \(+\) & \(10^{0}\)C & „ & \(+\) & \(100^{0}\)C & \(c = 0{,}2379\)\\
„ & \(+\) & \(100^{0}\)C & „ & \(+\) & \(215^{0}\)C & \(c = 0{,}2376.\)
\end{tabular}
\end{center}
\noindent Ebenso ergab sich für Drucke von 1 bis 10 Atmosphären kein merklicher Unterschied der specifischen Wärme.

Nach Versuchen von \textls{Regnault} und \textls{Joule} scheint ferner für diese Gase die von \textls{Clausius} adoptirte Annahme \textls{Mayer}’s sehr nahe richtig zu sein, dass ein bei constanter Temperatur sich ausdehnendes Gas nur so viel Wärme aufnimmt, als zur Erzeugung der äusseren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0174}{VIII}{158}\WHead{L}{158}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0174}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0174}{158}}%
Arbeit erforderlich ist. Wenn das Volumen des Gases sich um \(dv\) ändert, während die Temperatur constant bleibt, so ist \(d\log p = -\,d\log v\), die aufgenommene Wärmemenge \(T(c - c')\,d\log v\), die geleistete Arbeit \(pdv\). Diese Hypothese giebt daher, wenn \(A\) das mechanische Aequivalent der Wärme bezeichnet,
\[
AT(c - c')\,d\log v = pdv
\]
\noindent oder
\[
c - c' = \frac{pv}{AT},
\]
\noindent also von Druck und Temperatur unabhängig.

Hiernach ist auch \(k = \frac{c}{c'}\) von Druck und Temperatur unabhängig und ergiebt sich, wenn \(c = 0{,}237733\), \(A\) nach \textls{Joule} \(= 424{,}55\) Kilogr. met. und, für die Temperatur \(0^{0}\)C oder \(T = \frac{100^{0}\mathrm{C}}{0{,}3665}\), \(pv\) nach \textls{Regnault} \(= 7990^{\mathrm{m}}{,}267\) angenommen wird, gleich 1,4101. Die Schallgeschwindigkeit in trockner Luft von \(0^{0}\)C beträgt in der Secunde
\[
\sqrt{7990^{\mathrm{m}}{,}267 \pdot 9^{\mathrm{m}}{,}8088\,k}\,,
\]
\noindent und würde also mit diesem Werthe von \(k\) gleich \(332^{\mathrm{m}}{,}440\) gefunden werden, während die beiden vollständigsten Versuchsreihen von \textls{Moll} und \textls{van Beek} dafür, einzeln berechnet, \(332^{\mathrm{m}}{,}528\) und \(331^{\mathrm{m}}{,}867\), vereinigt \(332^{\mathrm{m}}{,}271\) geben und die Versuche von \textls{Martins} und \textls{A. Bravais} nach ihrer eignen Berechnung \(332^{\mathrm{m}}{,}37\).

\begin{center}
1.
\end{center}

Für’s erste ist es nicht nöthig, über die Abhängigkeit des Drucks von der Dichtigkeit eine bestimmte Voraussetzung zu machen; wir nehmen daher an, dass bei der Dichtigkeit \(\varrho\) der Druck \(\varphi(\varrho)\) sei, und lassen die Function \(\varphi\) vorläufig noch unbestimmt.

Man denke sich nun rechtwinklige Coordinaten \(x\), \(y\), \(z\) eingeführt, die \(x\)-Axe in der Richtung der Bewegung, und bezeichne durch \(\varrho\) die Dichtigkeit, durch \(p\) den Druck, durch \(u\) die Geschwindigkeit für die Coordinate \(x\) zur Zeit \(t\) und durch \(\omega\) ein Element der Ebene, deren Coordinate \(x\) ist.

Der Inhalt des auf dem Element \(\omega\) stehenden geraden Cylinders von der Höhe \(dx\) ist dann \(\omega dx\), die in ihm enthaltene Masse \(\omega\varrho dx\). Die Aenderung dieser Masse während des Zeitelements \(dt\) oder die Grösse \(\omega\,\frac{\partial\varrho}{\partial t}\,dt\,dx\) bestimmt sich durch die in ihn einströmende Masse, welche \(= -\,\omega\,\frac{\partial\varrho u}{\partial x}\,dx\,dt\) gefunden wird. Ihre Beschleunigung ist%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0175}{VIII}{159}\WHead{R}{159}{von endlicher Schwingungsweite.}}%
\Folio{R-0175}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0175}{159}}%
\(\frac{\partial u}{\partial t} + u\,\frac{\partial u}{\partial x}\) und die Kraft, welche sie in der Richtung der positiven \(x\)-Axe forttreibt, \(= -\,\frac{\partial p}{\partial x}\,\omega\,dx = -\,\varphi'(\varrho)\,\frac{\partial\varrho}{\partial x}\,\omega\,dx\), wenn \(\varphi'(\varrho)\) die Derivirte von \(\varphi(\varrho)\) bezeichnet. Man hat daher für \(\varrho\) und \(u\) die beiden Differentialgleichungen
\[
\frac{\partial\varrho}{\partial t} = -\,\frac{\partial\varrho u}{\partial x}\ \text{ und }\ \varrho\left(\frac{\partial u}{\partial t} + u\,\frac{\partial u}{\partial x}\right) = -\,\varphi'(\varrho)\,\frac{\partial\varrho}{\partial x}\ \text{ oder}
\]
\[
\frac{\partial u}{\partial t} + u\,\frac{\partial u}{\partial x} = -\,\varphi'(\varrho)\,\frac{\partial\log\varrho}{\partial x}
\]
\[
\text{und }\ \frac{\partial\log\varrho}{\partial t} + u\,\frac{\partial\log\varrho}{\partial x} = -\,\frac{\partial u}{\partial x}.
\]

Wenn man die zweite Gleichung, mit \(\pm\sqrt{\varphi'(\varrho)}\) multiplicirt, zur ersteren addirt und zur Abkürzung
\[
\int\sqrt{\varphi'(\varrho)}\,d\log\varrho = f(\varrho)\ \text{ und}
\tag*{(1)}
\]
\[
f(\varrho) + u = 2r,\ f(\varrho) - u = 2s
\tag*{(2)}
\]
\noindent setzt, so erhalten diese Gleichungen die einfachere Gestalt
\[
\frac{\partial r}{\partial t} = -\,(u + \surd\varphi'(\varrho))\,\frac{\partial r}{\partial x},\quad
\frac{\partial s}{\partial t} = -\,(u - \surd\varphi'(\varrho))\,\frac{\partial s}{\partial x},
\tag*{(3)}
\]
\noindent worin \(u\) und \(\varrho\) durch die Gleichungen (2) bestimmte Functionen von \(r\) und \(s\) sind. Aus ihnen folgt
\[
dr = \frac{\partial r}{\partial x}\,(dx - (u + \surd\varphi'(\varrho))\,dt)
\tag*{(4)}
\]
\[
ds = \frac{\partial s}{\partial x}\,(dx - (u - \surd\varphi'(\varrho))\,dt).
\tag*{(5)}
\]

Unter der in der Wirklichkeit immer zutreffenden Voraussetzung, dass \(\varphi'(\varrho)\) positiv ist, besagen diese Gleichungen, dass \(r\) constant bleibt, wenn \(x\) sich mit \(t\) so ändert, dass \(dx = (u + \surd\varphi'(\varrho))\,dt\), und \(s\) constant bleibt, wenn \(x\) sich mit \(t\) so ändert, dass \(dx = (u - \surd\varphi'(\varrho))\,dt\) ist.

Ein bestimmter Werth von \(r\) oder von \(f(\varrho) + u\) rückt daher zu grösseren Werthen von \(x\) mit der Geschwindigkeit \(\surd\varphi'(\varrho) + u\) fort, ein bestimmter Werth von \(s\) oder von \(f(\varrho) - u\) zu kleineren Werthen von \(x\) mit der Geschwindigkeit \(\sqrt{\varphi'(\varrho)} - u\).

Ein bestimmter Werth von \(r\) wird also nach und nach mit jedem vor ihm stattfindenden Werthe von \(s\) zusammentreffen, und die Geschwindigkeit seines Fortrückens wird in jedem Augenblicke von dem Werthe von \(s\) abhängen, mit welchem er zusammentrifft.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0176}{VIII}{160}\WHead{L}{160}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0176}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0176}{160}}%
\begin{center}2.\end{center}

Die Analysis bietet nun zunächst die Mittel, die Frage zu beantworten, wo und wann ein Werth \(r'\) von \(r\) einem vor ihm befindlichen Werthe \(s'\) von \(s\) begegnet, d.~h. \(x\) und \(t\) als Functionen von \(r\) und \(s\) zu bestimmen. In der That, wenn man in den Gleichungen (3) des vor. Art.\ \(r\) und \(s\) als unabhängige Variable einführt, so gehen diese Gleichungen in lineare Differentialgleichungen für \(x\) und \(t\) über und lassen sich also nach bekannten Methoden integriren. Um die Zurückführung der Differentialgleichungen auf eine lineare zu bewirken, ist es am zweckmässigsten, die Gleichungen (4) und (5) des vorigen Art.\ in die Form zu setzen:
\begin{multline*}
\tag*{(1)}dr=\frac{\partial r}{\partial x}\Bigl\{d\,(x-(u+\surd\varphi'(\varrho))\,t)+\Bigl[dr\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}+1\Bigr)\\
+ds\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\Bigr]\,t\Bigr\}
\end{multline*}
\begin{multline*}
\tag*{(2)}ds=\frac{\partial s}{\partial x}\Bigl\{d\,(x-(u-\surd\varphi'(\varrho))\,t)-\Bigl[ds\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}+1\Bigr)\\
+dr\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\Bigr]\,t\Bigr\}.
\end{multline*}

Man erhält dann, wenn man \(s\) und \(r\) als unabhängige Variable betrachtet, für \(x\) und \(t\) die beiden linearen Differentialgleichungen:
\begin{align*}
\frac{\partial\,(x-(u+\surd\varphi'(\varrho))\,t)}{\partial s}&=-t\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\\
\frac{\partial\,(x-(u-\surd\varphi'(\varrho))\,t)}{\partial r}&=\phantom{-}\;t\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr).
\end{align*}
In Folge derselben ist
\[
(x-(u+\surd\varphi'(\varrho))\,t)\,dr-(x-(u-\surd\varphi'(\varrho))\,t)\,ds\tag*{(3)}
\]
ein vollständiges Differential, dessen Integral, \(w\), der Gleichung
\[
\frac{\partial^2 w}{\partial r\,\partial s}=-t\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)=m\Bigl(\frac{\partial w}{\partial r}+\frac{\partial w}{\partial s}\Bigr)
\]
genügt, worin \(m=\frac{1}{2\surd\varphi'(\varrho)}\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\), also eine Function von \(r+s\) ist. Setzt man \(f(\varrho)=r+s=\sigma\), so wird \(\surd\varphi'(\varrho)=\frac{d\sigma}{d\log\varrho}\), folglich \(m=-\tfrac{1}{2}\,\dfrac{d\log\frac{d\varrho}{d\sigma}}{d\sigma}\).

Bei der \textls{Poisson}'schen Annahme \(\varphi(\varrho)=aa\varrho^k\) wird
\[
f(\varrho)=\frac{2a\surd k}{k-1}\,\varrho^{\frac{k-1}{2}}+\text{const.}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0177}{VIII}{161}\WHead{R}{161}{von endlicher Schwingungsweite.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{11}}%
\Folio{R-0177}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0177}{161}}%
\noindent und, wenn man für die willkürliche Constante den Werth Null wählt,
\begin{gather*}
\sqrt{\varphi'(\varrho)}+u=\frac{k+1}{2}\,r+\frac{k-3}{2}\,s,\ \sqrt{\varphi'(\varrho)}-u=\frac{k-3}{2}\,r+\frac{k+1}{2}\,s\\
m=\Bigl(\tfrac{1}{2}-\frac{1}{k-1}\Bigr)\frac{1}{\sigma}=\frac{k-3}{2\,(k-1)\,(r+s)}.
\end{gather*}
Unter Voraussetzung des \textls{Boyle}'schen Gesetzes \(\varphi(\varrho)=aa\varrho\) erhält man
\begin{gather*}
f(\varrho)=a\log\varrho\\
\sqrt{\varphi'(\varrho)}+u=r-s+a,\ \sqrt{\varphi'(\varrho)}-u=s-r+a\\
m=-\frac{1}{2a},
\end{gather*}
Werthe, die aus den obigen fliessen, wenn man \(f(\varrho)\) um die Constante \(\frac{2a\surd k}{k-1}\), also \(r\) und \(s\) um \(\frac{a\surd k}{k-1}\) vermindert und dann \(k=1\) setzt.

Die Einführung von \(r\) und \(s\) als unabhängig veränderlichen Grössen ist indess nur möglich, wenn die Determinante dieser Functionen von \(x\) und \(t\), welche \(=2\sqrt{\varphi'(\varrho)}\,\frac{\partial r}{\partial x}\,\frac{\partial s}{\partial x}\), nicht verschwindet, also nur wenn \(\frac{\partial r}{\partial x}\) und \(\frac{\partial s}{\partial x}\) beide von Null verschieden sind.

Wenn \(\frac{\partial r}{\partial x}=0\) ist, ergiebt sich aus (1) \(dr=0\) und aus (2) \(x-(u-\surd\varphi'(\varrho))\,t\) \(=\) einer Function von \(s\). Es ist folglich auch dann der Ausdruck (3) ein vollständiges Differential, und es wird \(w\) eine blosse Function von \(s\).

Aus ähnlichen Gründen werden, wenn \(\frac{\partial s}{\partial x}=0\) ist, \(s\) auch in Bezug auf \(t\) constant, \(x-(u+\surd\varphi'(\varrho))\,t\) und \(w\) Functionen von \(r\).

Wenn endlich \(\frac{\partial r}{\partial x}\) und \(\frac{\partial s}{\partial x}\) beide \(=0\) sind, so werden in Folge der Differentialgleichungen \(r\), \(s\) und \(w\) Constanten.

\begin{center}3.\end{center}

Um die Aufgabe zu lösen, muss nun zunächst \(w\) als Function von \(r\) und \(s\) so bestimmt werden, dass sie der Differentialgleichung
\[
\frac{\partial^2 w}{\partial r\,\partial s}-m\Bigl(\frac{\partial w}{\partial r}+\frac{\partial w}{\partial s}\Bigr)=0\tag*{(1)}
\]
und den Anfangsbedingungen genügt, wodurch sie bis auf eine Constante, die ihr offenbar willkürlich hinzugefügt werden kann, bestimmt ist.

Wo und wann ein bestimmter Werth von \(r\) mit einem bestimmten Werthe von \(s\) zusammentrifft, ergiebt sich dann aus der Gleichung%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0178}{VIII}{162}\WHead{L}{162}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0178}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0178}{162}}%
\[
(x-(u+\sqrt{\varphi'(\varrho)})\,t)\,dr-(x-(u-\sqrt{\varphi'(\varrho)})\,t)\,ds=dw,\tag*{(2)}
\]
und hierauf findet man schliesslich \(u\) und \(\varrho\) als Functionen von \(x\) und \(t\) durch Hinzuziehung der Gleichungen
\[
f(\varrho)+u=2r,\quad f(\varrho)-u=2s.\tag*{(3)}
\]

In der That folgen, wenn nicht etwa in einer endlichen Strecke \(dr\) oder \(ds\) Null und folglich \(r\) oder \(s\) constant ist, aus (2) die Gleichungen
\begin{align*}
x-(u+\sqrt{\varphi'(\varrho)})\,t&=\frac{\partial w}{\partial r},\tag*{(4)}\\
x-(u-\sqrt{\varphi'(\varrho)})\,t&=-\frac{\partial w}{\partial s},\tag*{(5)}
\end{align*}
durch deren Verbindung mit (3) man \(u\) und \(\varrho\) in \(x\) und \(t\) ausgedrückt erhält.

Wenn aber \(r\) anfangs in einer endlichen Strecke denselben Werth \(r'\) hat, so rückt diese Strecke allmählich zu grösseren Werthen von \(x\) fort. Innerhalb dieses Gebietes, wo \(r=r'\), kann man dann aus der Gleichung (2) den Werth von \(x-(u+\sqrt{\varphi'(\varrho)})\,t\) nicht ableiten, da \(dr=0\); und in der That lässt die Frage, wo und wann dieser Werth \(r'\) einem bestimmten Werthe von \(s\) begegnet, dann keine bestimmte Antwort zu. Die Gleichung (4) gilt dann nur an den Grenzen dieses Gebietes und giebt an, zwischen welchen Werthen von \(x\) zu einer bestimmten Zeit der constante Werth \(r'\) von \(r\) stattfindet, oder auch, während welches Zeitraums \(r\) an einer bestimmten Stelle diesen Werth behält. Zwischen diesen Grenzen bestimmen sich \(u\) und \(\varrho\) als Functionen von \(x\) und \(t\) aus den Gleichungen (3) und (5). Auf ähnlichem Wege findet man diese Functionen, wenn \(s\) den Werth \(s'\) in einem endlichen Gebiete besitzt, während \(r\) veränderlich ist, sowie auch wenn \(r\) und \(s\) beide constant sind. In letzterem Falle nehmen sie zwischen gewissen durch (4) und (5) bestimmten Grenzen constante aus (3) fliessende Werthe an.

\begin{center}4.\end{center}

Bevor wir die Integration der Gleichung (1) des vor. Art.\ in Angriff nehmen, scheint es zweckmässig, einige Erörterungen voraufzuschicken, welche die Ausführung dieser Integration nicht voraussetzen. Ueber die Function \(\varphi(\varrho)\) ist dabei nur die Annahme nöthig, dass ihre Derivirte bei wachsendem \(\varrho\) nicht abnimmt, was in der Wirklichkeit gewiss immer der Fall ist; und wir bemerken gleich hier, was im folgenden Art.\ mehrfach angewandt werden wird, dass dann%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0179}{VIII}{163}\WHead{R}{163}{von endlicher Schwingungsweite.}\WSig{}{11*}}%
\Folio{R-0179}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0179}{163}}%
\[
\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}=\int\limits_0^1\varphi'(\alpha\varrho_1+(1-\alpha)\varrho_2)\,d\alpha,
\]
wenn nur eine der Grössen \(\varrho_1\) und \(\varrho_2\) sich ändert, entweder constant bleibt oder mit dieser Grösse zugleich wächst und abnimmt, woraus zugleich folgt, dass der Werth dieses Ausdrucks stets zwischen \(\varphi'(\varrho_1)\) und \(\varphi'(\varrho_2)\) liegt.

Wir betrachten zunächst den Fall, wo die anfängliche Gleichgewichtsstörung auf ein endliches durch die Ungleichheiten \(a<x<b\) begrenztes Gebiet beschränkt ist, so dass ausserhalb desselben \(u\) und \(\varrho\) und folglich auch \(r\) und \(s\) constant sind; die Werthe dieser Grössen für \(x<a\) mögen durch Anhängung des Index 1, für \(x>b\) durch den Index 2 bezeichnet werden. Das Gebiet, in welchem \(r\) veränderlich ist, bewegt sich nach Art.~1 allmählich vorwärts und zwar seine hintere Grenze mit der Geschwindigkeit \(\sqrt{\varphi'(\varrho_1)}+u_1\), während die vordere Grenze des Gebiets, in welchem \(s\) veränderlich ist, mit der Geschwindigkeit \(\sqrt{\varphi'(\varrho_2)}-u_2\) rückwärts geht. Nach Verlauf der Zeit
\[
\frac{b-a}{\sqrt{\varphi'(\varrho_1)}+\sqrt{\varphi'(\varrho_2)}+u_1-u_2}
\]
fallen daher beide Gebiete auseinander, und zwischen ihnen bildet sich ein Raum, in welchem \(s=s_2\) und \(r=r_1\) ist und folglich die Gastheilchen wieder im Gleichgewicht sind. Von der anfangs erschütterten Stelle gehen also zwei nach entgegengesetzten Richtungen fortschreitende Wellen aus. In der vorwärtsgehenden ist \(s=s_2\); es ist daher mit einem bestimmten Werthe \(\varrho\) der Dichtigkeit stets die Geschwindigkeit \(u=f(\varrho)-2s_2\) verbunden, und beide Werthe rücken mit der constanten Geschwindigkeit
\[
\sqrt{\varphi'(\varrho)}+u=\sqrt{\varphi'(\varrho)}+f(\varrho)-2s_2
\]
vorwärts. In der rückwärtslaufenden ist dagegen mit der Dichtigkeit \(\varrho\) die Geschwindigkeit \(-f(\varrho)+2r_1\) verbunden, und diese beiden Werthe bewegen sich mit der Geschwindigkeit \(\sqrt{\varphi'(\varrho)}+f(\varrho)-2r_1\) rückwärts. Die Fortpflanzungsgeschwindigkeit ist für grössere Dichtigkeiten eine grössere, da sowohl \(\surd\varphi'(\varrho)\), als \(f(\varrho)\) mit \(\varrho\) zugleich wächst.

Denkt man sich \(\varrho\) als Ordinate einer Curve für die Abscisse \(x\), so bewegt sich jeder Punkt dieser Curve parallel der Abscissenaxe mit constanter Geschwindigkeit fort und zwar mit desto grösserer, je grösser seine Ordinate ist. Man bemerkt leicht, dass bei diesem Gesetze Punkte mit grösseren Ordinaten schliesslich voraufgehende Punkte mit kleineren Ordinaten überholen würden, so dass zu einem Werthe von \(x\) mehr als ein Werth von \(\varrho\) gehören würde. Da nun dieses in Wirklichkeit%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0180}{VIII}{164}\WHead{L}{164}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0180}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0180}{164}}%
nicht stattfinden kann, so muss ein Umstand eintreten, wodurch dieses Gesetz ungültig wird. In der That liegt nun der Herleitung der Differentialgleichungen die Voraussetzung zu Grunde, dass \(u\) und \(\varrho\) stetige Functionen von \(x\) sind und endliche Derivirten haben; diese Voraussetzung hört aber auf erfüllt zu sein, sobald in irgend einem Punkte die Dichtigkeitscurve senkrecht zur Abscissenaxe wird, und von diesem Augenblicke an tritt in dieser Curve eine Discontinuität ein, so dass ein grösserer Werth von \(\varrho\) einem kleineren unmittelbar nachfolgt; ein Fall, der im nächsten Art. erörtert werden wird.

Die Verdichtungswellen, d. h. die Theile der Welle, in welchen die Dichtigkeit in der Fortpflanzungsrichtung abnimmt, werden demnach bei ihrem Fortschreiten immer schmäler und gehen schliesslich in Verdichtungsstösse über; die Breite der Verdünnungswellen aber wächst beständig der Zeit proportional.

Es lässt sich, wenigstens unter Voraussetzung des \textls{Poisson}'schen (oder \textls{Boyle}'schen) Gesetzes, leicht zeigen, dass auch dann, wenn die anfängliche Gleichgewichtsstörung nicht auf ein endliches Gebiet beschränkt ist, sich stets, von ganz besonderen Fällen abgesehen, im Laufe der Bewegung Verdichtungsstösse bilden müssen. Die Geschwindigkeit, mit welcher ein Werth von \(r\) vorwärts rückt, ist bei dieser Annahme
\[
\frac{k+1}{2}\,r+\frac{k-3}{2}\,s;
\]
grössere Werthe werden sich also durchschnittlich mit grösserer Geschwindigkeit bewegen, und ein grösserer Werth \(r'\) wird einen voraufgehenden kleineren Werth \(r''\) schliesslich einholen müssen, wenn nicht der mit \(r''\) zusammentreffende Werth von \(s\) durchschnittlich um
\[
(r'-r'')\,\frac{1+k}{3-k}
\]
kleiner ist, als der gleichzeitig mit \(r'\) zusammentreffende. In diesem Falle würde \(s\) für ein positiv unendliches \(x\) negativ unendlich werden, und also für \(x=+\infty\) die Geschwindigkeit \(u=+\infty\) (oder auch statt dessen beim \textls{Boyle}'schen Gesetz die Dichtigkeit unendlich klein) werden. Von speciellen Fällen abgesehen, wird also immer der Fall eintreten müssen, dass ein um eine endliche Grösse grösserer Werth von \(r\) einem kleineren unmittelbar nachfolgt; es werden folglich, durch ein Unendlichwerden von \(\frac{\partial r}{\partial x}\), die Differentialgleichungen ihre Gültigkeit verlieren und vorwärtslaufende Verdichtungsstösse entstehen müssen. Ebenso werden fast immer, indem \(\frac{\partial s}{\partial x}\) unendlich wird, rückwärtslaufende Verdichtungsstösse sich bilden.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0181}{VIII}{165}\WHead{R}{165}{von endlicher Schwingungsweite.}}%
\Folio{R-0181}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0181}{165}}%
Zur Bestimmung der Zeiten und Orte, für welche \(\frac{\partial r}{\partial x}\) oder \(\frac{\partial s}{\partial x}\) unendlich wird und plötzliche Verdichtungen ihren Anfang nehmen, erhält man aus den Gleichungen (1) und (2) des Art. 2, wenn man darin die Function \(w\) einführt,
\[
\begin{aligned}
&\frac{\partial r}{\partial x}\biggl(\frac{\partial^2 w}{\partial r^2}+\biggl(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho}+1\biggr)\,t\biggr)=1,\\
&\frac{\partial s}{\partial x}\biggl(-\frac{\partial^2 w}{\partial s^2}-\biggl(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho}+1\biggr)\,t\biggr)=1.
\end{aligned}
\]

\begin{center}
5.
\end{center}

Wir müssen nun, da sich plötzliche Verdichtungen fast immer einstellen, auch wenn sich Dichtigkeit und Geschwindigkeit anfangs allenthalben stetig ändern, die Gesetze für das Fortschreiten von Verdichtungsstössen aufsuchen.

Wir nehmen an, dass zur Zeit \(t\) für \(x=\xi\) eine sprungweise Aenderung von \(u\) und \(\varrho\) stattfinde, und bezeichnen die Werthe dieser und der von ihnen abhängigen Grössen für \(x=\xi-0\) durch Anhängung des Index 1 und für \(x=\xi+0\) durch den Index 2; die relativen Geschwindigkeiten, mit welchen das Gas sich gegen die Unstetigkeitsstelle bewegt, \(u_1-\frac{d\xi}{dt}\), \(u_2-\frac{d\xi}{dt}\), mögen durch \(v_1\) und \(v_2\) bezeichnet werden. Die Masse, welche durch ein Element \(\omega\) der Ebene, wo \(x=\xi\), im Zeitelement \(dt\) in positiver Richtung hindurchgeht, ist dann \(=v_1\varrho_1\omega\,dt=v_2\varrho_2\omega\,dt\); die ihr eingedrückte Kraft \((\varphi(\varrho_1)-\varphi(\varrho_2))\,\omega\,dt\) und der dadurch bewirkte Zuwachs an Geschwindigkeit \(v_2-v_1\); man hat daher
\[
(\varphi(\varrho_1)-\varphi(\varrho_2))\,\omega\,dt=(v_2-v_1)\,v_1\,\varrho_1\,\omega\,dt\quad\text{und}\quad v_1\varrho_1=v_2\varrho_2,
\]
woraus folgt \(v_1=\mp\sqrt{\frac{\varrho_2}{\varrho_1}\,\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}}\), also
\[
\frac{d\xi}{dt}=u_1\pm\sqrt{\frac{\varrho_2}{\varrho_1}\,\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}}=u_2\pm\sqrt{\frac{\varrho_1}{\varrho_2}\,\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}}.\tag*{(1)}
\]

Für einen Verdichtungsstoss muss \(\varrho_2-\varrho_1\) dasselbe Zeichen, wie \(v_1\) und \(v_2\), haben, und zwar für einen vorwärtslaufenden das negative, für einen rückwärtslaufenden das positive. Im erstern Falle gelten die oberen Zeichen und \(\varrho_1\) ist grösser als \(\varrho_2\); es ist daher, bei der zu Anfang des vorigen Artikels gemachten Annahme über die Function \(\varphi(\varrho)\)
\[
u_1+\sqrt{\varphi'(\varrho_1)}>\frac{d\xi}{dt}>u_2+\sqrt{\varphi'(\varrho_2)},\tag*{(2)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0182}{VIII}{166}\WHead{L}{166}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0182}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0182}{166}}%
\noindent und folglich rückt die Unstetigkeitsstelle langsamer fort als die nachfolgenden und schneller als die voraufgehenden Werthe von \(r\); \(r_1\) und \(r_2\) sind also in jedem Augenblicke durch die zu beiden Seiten der Unstetigkeitsstelle geltenden Differentialgleichungen bestimmt. Dasselbe gilt, da die Werthe von \(s\) sich mit der Geschwindigkeit \(\sqrt{\varphi'(\varrho)}-u\) rückwärts bewegen, auch für \(s_2\) und folglich für \(\varrho_2\) und \(u_2\), aber nicht für \(s_1\). Die Werthe von \(s_1\) und \(\frac{d\xi}{dt}\) bestimmen sich aus \(r_1\), \(\varrho_2\) und \(u_2\) eindeutig durch die Gleichungen (1). In der That genügt der Gleichung
\[
2\,(r_1-r_2)=f(\varrho_1)-f(\varrho_2)+\sqrt{\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2}}\tag*{(3)}
\]
nur ein Werth von \(\varrho_1\); denn die rechte Seite nimmt, wenn \(\varrho_1\) von \(\varrho_2\) an in's Unendliche wächst, jeden positiven Werth nur einmal an, da sowohl \(f(\varrho_1)\) als auch die beiden Factoren
\[
\sqrt{\frac{\varrho_1}{\varrho_2}}-\sqrt{\frac{\varrho_2}{\varrho_1}}\quad\text{und}\quad\sqrt{\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}},
\]
in welche sich das letzte Glied zerlegen lässt, beständig wachsen oder doch nur der letztere Factor constant bleibt. Wenn aber \(\varrho_1\) bestimmt ist, erhält man durch die Gleichungen (1) offenbar völlig bestimmte Werthe für \(u_1\) und \(\frac{d\xi}{dt}\).

Ganz Aehnliches gilt für einen rückwärtslaufenden Verdichtungsstoss.

\begin{center}
6.
\end{center}

Wir haben eben gefunden, dass in einem fortschreitenden Verdichtungsstosse zwischen den Werthen von \(u\) und \(\varrho\) zu beiden Seiten desselben stets die Gleichung
\[
(u_1-u_2)^2=\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\varrho_2}
\]
stattfindet. Es fragt sich nun, was eintritt, wenn zu einer gegebenen Zeit an einer gegebenen Stelle beliebig gegebene Unstetigkeiten vorhanden sind. Es können dann von dieser Stelle, je nach den Werthen von \(u_1\), \(\varrho_1\), \(u_2\), \(\varrho_2\), entweder zwei nach entgegengesetzten Seiten laufende Verdichtungsstösse ausgehen, oder ein vorwärtslaufender, oder ein rückwärtslaufender, oder endlich kein Verdichtungsstoss, so dass die Bewegung nach den Differentialgleichungen erfolgt.

Bezeichnet man die Werthe, welche \(u\) und \(\varrho\) hinter oder zwischen den Verdichtungsstössen im ersten Augenblicke ihres Fortschreitens annehmen, durch Hinzufügung eines Accents, so ist im ersten Falle \(\varrho'>\varrho_1\) und \(>\varrho_2\), und man hat%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0183}{VIII}{167}\WHead{R}{167}{von endlicher Schwingungsweite.}}%
\Folio{R-0183}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0183}{167}}%
\[
\begin{aligned}
u_1-u'&=\sqrt{\frac{(\varrho'-\varrho_1)\,(\varphi(\varrho')-\varphi(\varrho_1))}{\varrho'\varrho_1}},\\
u'-u_2&=\sqrt{\frac{(\varrho'-\varrho_2)\,(\varphi(\varrho')-\varphi(\varrho_2))}{\varrho'\varrho_2}};
\end{aligned}\tag*{(1)}
\]
\[
\begin{aligned}
u_1-u_2&=\sqrt{\frac{(\varrho'-\varrho_1)\,(\varphi(\varrho')-\varphi(\varrho_1))}{\varrho'\varrho_1}}\\
&{}+\sqrt{\frac{(\varrho'-\varrho_2)\,(\varphi(\varrho')-\varphi(\varrho_2))}{\varrho'\varrho_2}}.
\end{aligned}\tag*{(2)}
\]
Es muss also, da beide Glieder der rechten Seite von (2) mit \(\varrho'\) zugleich wachsen, \(u_1-u_2\) positiv sein und
\[
(u_1-u_2)^2>\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2};
\]
und umgekehrt giebt es, wenn diese Bedingungen erfüllt sind, stets ein und nur ein den Gleichungen (1) genügendes Werthenpaar von \(u'\) und \(\varrho'\).

Damit der letzte Fall eintritt und also die Bewegung sich den Differentialgleichungen gemäss bestimmen lässt, ist es nothwendig und hinreichend, dass \(r_1\leqq r_2\) und \(s_1\geqq s_2\) sei, also \(u_1-u_2\) negativ und \((u_1-u_2)^2\geqq(f(\varrho_1)-f(\varrho_2))^2\). Die Werthe \(r_1\) und \(r_2\), \(s_1\) und \(s_2\) treten dann, da der voraufgehende Werth mit grösserer Geschwindigkeit fortrückt, im Fortschreiten auseinander, so dass die Unstetigkeit verschwindet.

Wenn weder die ersteren, noch die letzteren Bedingungen erfüllt sind, so genügt den Anfangswerthen \textls{Ein} Verdichtungsstoss, und zwar ein vorwärts oder rückwärts laufender, je nachdem \(\varrho_1\) grösser oder kleiner als \(\varrho_2\) ist.

In der That ist dann, wenn \(\varrho_1>\varrho_2\),
\[
2\,(r_1-r_2)\quad\text{oder}\quad f(\varrho_1)-f(\varrho_2)+u_1-u_2
\]
positiv, --- weil \((u_1-u_2)^2<(f(\varrho_1)-f(\varrho_2))^2\) ---, und zugleich
\[
\leqq f(\varrho_1)-f(\varrho_2)+\sqrt{\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2}}
\]
weil
\[
(u_1-u_2)^2\leqq\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2};
\]
es lässt sich also für die Dichtigkeit \(\varrho'\) hinter dem Verdichtungsstoss ein der Bedingung (3) des vor. Art. genügender Werth finden und dieser ist \(\leqq\varrho_1\). Folglich wird, da \(s'=f(\varrho')-r_1\), \(s_1=f(\varrho_1)-r_1\), auch \(s'\leqq s_1\), so dass die Bewegung hinter dem Verdichtungsstosse nach den Differentialgleichungen erfolgen kann.

Der andere Fall, wenn \(\varrho_1<\varrho_2\), ist offenbar von diesem nicht wesentlich verschieden.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0184}{VIII}{168}\WHead{L}{168}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0184}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0184}{168}}%
\begin{center}7.\end{center}

Um das Bisherige durch ein einfaches Beispiel zu erläutern, wo sich die Bewegung mit den bis jetzt gewonnenen Mitteln bestimmen lässt, wollen wir annehmen, dass Druck und Dichtigkeit von einander nach dem \textls{Boyle}'schen Gesetz abhängen und anfangs Dichtigkeit und Geschwindigkeit sich bei \(x = 0\) sprungweise ändern, aber zu beiden Seiten dieser Stelle constant sind.

Es sind dann nach dem Obigen vier Fälle zu unterscheiden.

I. Wenn \(u_1 - u_2 > 0\), also die beiden Gasmassen sich einander entgegen bewegen und \(\left(\frac{u_1 - u_2}{a}\right)^2 > \frac{(\varrho_1 - \varrho_2)^2}{\varrho_1\,\varrho_2}\), so bilden sich zwei entgegengesetzt laufende Verdichtungsstösse. Nach Art. 6 (1) ist, wenn \(\sqrt[4]{\frac{\varrho_1}{\varrho_2}}\) durch \(\alpha\) und durch \(\theta\) die positive Wurzel der Gleichung
\[ \frac{u_1 - u_2}{a\left(\alpha + \frac{1}{\alpha}\right)} = \theta - \frac{1}{\theta} \]
bezeichnet wird, die Dichtigkeit zwischen den Verdichtungsstössen \(\varrho' = \theta\theta\sqrt{\varrho_1\varrho_2}\), und nach Art. 5 (1) hat man für den vorwärtslaufenden Verdichtungsstoss
\[ \frac{d\xi}{dt} = u_2 + a\alpha\theta = u' + \frac{a}{\alpha\theta}; \]
für den rückwärtslaufenden
\[ \frac{d\xi}{dt} = u_1 - a\,\frac{\theta}{\alpha} = u' - a\,\frac{\alpha}{\theta}; \]
die Werthe der Geschwindigkeit und Dichtigkeit sind also nach Verlauf der Zeit \(t\), wenn
\[ \left(u_1 - a\,\frac{\theta}{\alpha}\right) t < x < (u_2 + a\alpha\theta)\, t, \]
\(u'\) und \(\varrho'\), für ein kleineres \(x\) \(u_1\) und \(\varrho_1\) und für ein grösseres \(u_2\) und \(\varrho_2\).

II. Wenn \(u_1 - u_2 < 0\), folglich die Gasmassen sich aus einander bewegen, und zugleich
\[ \left(\frac{u_1 - u_2}{a}\right)^2 \geqq \left(\log\frac{\varrho_1}{\varrho_2}\right)^2, \]
so gehen von der Grenze nach entgegengesetzten Richtungen zwei allmählich breiter werdende Verdünnungswellen aus. Nach Art. 4 ist zwischen ihnen \(r = r_1\), \(s = s_2\), \(u = r_1 - s_2\). In der vorwärtslaufenden ist \(s = s_2\) und \(x - (u + a)\, t\) eine Function von \(r\), deren Werth, aus den Anfangswerthen \(t = 0\), \(x = 0\), sich \(= 0\) findet; für die rückwärtslaufende dagegen hat man \(r = r_1\) und \(x - (u - a)\, t = 0\). Die eine Gleichung zur Bestimmung von \(u\) und \(\varrho\) ist also, wenn%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0185}{VIII}{169}\WHead{R}{169}{von endlicher Schwingungsweite.}}%
\Folio{R-0185}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0185}{169}}%
\[ (r_1 - s_2 + a)\, t < x < (u_2 + a)\, t,\quad u = -a + \frac{x}{t}, \]
für kleinere Werthe von \(x\) \(r = r_1\) und für grössere \(r = r_2\); die andere Gleichung ist, wenn
\[ (u_1 - a)\, t < x < (r_1 - s_2 - a)\, t,\quad u = a + \frac{x}{t}, \]
für ein kleineres \(x\) \(s = s_1\) und für ein grösseres \(s = s_2\).

III. Wenn keiner dieser beiden Fälle stattfindet und \(\varrho_1 > \varrho_2\), so entsteht eine rückwärtslaufende Verdünnungswelle und ein vorwärtsschreitender Verdichtungsstoss. Für letzteren findet sich aus Art. 5 (3), wenn \(\theta\) die Wurzel der Gleichung
\[ \frac{2\,(r_1 - r_2)}{a} = 2\log\theta + \theta - \frac{1}{\theta} \]
bezeichnet, \(\varrho' = \theta\theta\varrho_2\) und aus Art. 5 (1)
\[ \frac{d\xi}{dt} = u_2 + a\theta = u' + \frac{a}{\theta}. \]
Nach Verlauf der Zeit \(t\) ist demnach vor dem Verdichtungsstosse, also wenn \(x > (u_2 + a\theta)\, t\), \(u = u_2\), \(\varrho = \varrho_2\), hinter dem Verdichtungsstosse aber hat man \(r = r_1\) und ausserdem, wenn
\[ (u_1 - a)\, t < x < (u' - a)\, t,\quad u = a + \frac{x}{t}, \]
für ein kleineres \(x\) \(u = u_1\) und für ein grösseres \(u = u'\).

IV. Wenn endlich die beiden ersten Fälle nicht stattfinden und \(\varrho_1 < \varrho_2\), so ist der Verlauf ganz wie in III., nur der Richtung nach entgegengesetzt.

\begin{center}8.\end{center}

Um unsere Aufgabe allgemein zu lösen, muss nach Art. 3 die Function \(w\) so bestimmt werden, dass sie der Differentialgleichung
\[ \tag*{(1)} \frac{\partial^2 w}{\partial r\,\partial s} - m\left(\frac{\partial w}{\partial r} + \frac{\partial w}{\partial s}\right) = 0 \]
und den Anfangsbedingungen genügt.

Schliessen wir den Fall aus, dass Unstetigkeiten eintreten, so sind offenbar nach Art. 1 Ort und Zeit oder die Werthe von \(x\) und \(t\), für welche ein bestimmter Werth \(r'\) von \(r\) mit einem bestimmten Werthe \(s'\) von \(s\) zusammentrifft, völlig bestimmt, wenn die Anfangswerthe von \(r\) und \(s\) für die Strecke zwischen den beiden Werthen \(r'\) von \(r\) und \(s'\) von \(s\) gegeben sind und überall in dem Grössengebiet \((S)\), welches für jeden Werth von \(t\) die zwischen den beiden Werthen, wo \(r = r'\) und \(s = s'\), liegenden Werthe von \(x\) umfasst, die Differentialgleichungen (3) des Art. 1 erfüllt sind. Es ist also auch der Werth%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0186}{VIII}{170}\WHead{L}{170}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0186}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0186}{170}}%
von \(w\) für \(r = r'\), \(s = s'\) völlig bestimmt, wenn \(w\) überall in dem Grössengebiet \((S)\) der Differentialgleichung (1) genügt und für die Anfangswerthe von \(r\) und \(s\) die Werthe von \(\frac{\partial w}{\partial r}\) und \(\frac{\partial w}{\partial s}\), also, bis auf eine additive Constante, auch von \(w\) gegeben sind und diese Constante beliebig gewählt worden ist. Denn diese Bedingungen sind mit den obigen gleichbedeutend. Auch folgt aus Art. 3 noch, dass \(\frac{\partial w}{\partial r}\) zwar zu beiden Seiten eines Werthes \(r''\) von \(r\), wenn dieser Werth in einer endlichen Strecke stattfindet, verschiedene Werthe annimmt, sich aber allenthalben stetig mit \(s\) ändert; ebenso ändert sich \(\frac{\partial w}{\partial s}\) mit \(r\), die Function \(w\) selbst aber sowohl mit \(r\), als mit \(s\) allenthalben stetig.

Nach diesen Vorbereitungen können wir nun an die Lösung unserer Aufgabe gehen, an die Bestimmung des Werthes von \(w\) für zwei beliebige Werthe, \(r'\) und \(s'\), von \(r\) und \(s\).

Zur Veranschaulichung denke man sich \(x\) und \(t\) als Abscisse und Ordinate eines Punkts in einer Ebene und in dieser Ebene die Curven gezogen, wo \(r\) und wo \(s\) constante Werthe hat. Von diesen Curven mögen die ersteren durch \((r)\), die letzteren durch \((s)\) bezeichnet und in ihnen die Richtung, in welcher \(t\) wächst, als die positive betrachtet werden. Das Grössengebiet \((S)\) wird dann repräsentirt durch ein Stück der Ebene, welches begrenzt ist durch die Curve \((r')\), die Curve \((s')\) und das zwischen beiden liegende Stück der Abscissenaxe, und es handelt sich darum, den Werth von \(w\) in dem Durchschnittspunkte der beiden ersteren aus den in letzterer Linie gegebenen Werthen zu bestimmen. Wir wollen die Aufgabe noch etwas verallgemeinern und annehmen, dass das Grössengebiet \((S)\), statt durch diese letztere Linie, durch eine beliebige Curve \(c\) begrenzt werde, welche keine der Curven \((r)\) und \((s)\) mehr als einmal schneidet, und dass für die dieser Curve angehörigen Werthenpaare von \(r\) und \(s\) die Werthe von \(\frac{\partial w}{\partial r}\) und \(\frac{\partial w}{\partial s}\) gegeben seien. Wie sich aus der Auflösung der Aufgabe ergeben wird, unterliegen auch dann diese Werthe von \(\frac{\partial w}{\partial r}\) und \(\frac{\partial w}{\partial s}\) nur der Bedingung, sich stetig mit dem Ort in der Curve zu ändern, können aber übrigens willkürlich angenommen werden, während diese Werthe nicht von einander unabhängig sein würden, wenn die Curve \(c\) eine der Curven \((r)\) oder \((s)\) mehr als einmal schnitte.

Um Functionen zu bestimmen, welche linearen partiellen Differentialgleichungen und linearen Grenzbedingungen genügen sollen, kann man ein ganz ähnliches Verfahren anwenden, wie wenn man zur Auflösung%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0187}{VIII}{171}\WHead{R}{171}{von endlicher Schwingungsweite.}}%
\Folio{R-0187}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0187}{171}}%
eines Systems von linearen Gleichungen sämmtliche Gleichungen, mit unbestimmten Factoren multiplicirt, addirt und diese Factoren dann so bestimmt, dass aus der Summe alle unbekannten Grössen bis auf eine herausfallen.

Man denke sich das Stück \((S)\) der Ebene durch die Curven \((r)\) und \((s)\) in unendlich kleine Parallelogramme zerschnitten und bezeichne durch \(\delta r\) und \(\delta s\) die Aenderungen, welche die Grössen \(r\) und \(s\) erleiden, wenn die Curvenelemente, welche die Seiten dieser Parallelogramme bilden, in positiver Richtung durchlaufen werden; man bezeichne ferner durch \(v\) eine beliebige Function von \(r\) und \(s\), welche allenthalben stetig ist und stetige Derivirten hat. In Folge der Gleichung (1) hat man dann
\[ \tag*{(2)} 0 = \int v\left(\frac{\partial^2 w}{\partial r\,\partial s} - m\left(\frac{\partial w}{\partial r} + \frac{\partial w}{\partial s}\right)\right)\delta r\,\delta s \]
über das ganze Grössengebiet \((S)\) ausgedehnt. Es muss nun die rechte Seite dieser Gleichung nach den Unbekannten geordnet, d. h. hier, das Integral durch partielle Integration so umgeformt werden, dass es ausser bekannten Grössen nur die gesuchte Function, nicht ihre Derivirten enthält. Bei Ausführung dieser Operation geht das Integral zunächst über in das über \((S)\) ausgedehnte Integral
\[ \int w\left(\frac{\partial^2 v}{\partial r\,\partial s} + \frac{\partial mv}{\partial r} + \frac{\partial mv}{\partial s}\right)\delta r\,\delta s \]
und ein einfaches Integral, welches sich, weil sich \(\frac{\partial w}{\partial r}\) mit \(s\), \(\frac{\partial w}{\partial s}\) mit \(r\) und \(w\) mit beiden Grössen stetig ändert, nur über die Begrenzung von \((S)\) erstrecken wird. Bedeuten \(dr\) und \(ds\) die Aenderungen von \(r\) und \(s\) in einem Begrenzungselemente, wenn die Begrenzung in der Richtung durchlaufen wird, welche gegen die Richtung nach Innen ebenso liegt, wie die positive Richtung in den Curven \((r)\) gegen die positive Richtung in den Curven \((s)\), so ist dies Begrenzungsintegral
\[ = -\int\left(v\left(\frac{\partial w}{\partial s} - mw\right) ds + w\left(\frac{\partial v}{\partial r} + mv\right) dr\right). \]

Das Integral durch die ganze Begrenzung von \(S\) ist gleich der Summe der Integrale durch die Curven \(c\), \((s')\), \((r')\), welche diese Begrenzung bilden, also, wenn ihre Durchschnittspunkte durch \((c,\, r')\), \((c,\, s')\), \((r',\, s')\) bezeichnet werden,
\[ = \int\limits_{c,\,r'}^{c,\,s'} + \int\limits_{c,\,s'}^{r',\,s'} + \int\limits_{s',\,r'}^{c,\,r'}. \]
Von diesen drei Bestandtheilen enthält der erste ausser der Function \(v\) nur bekannte Grössen, der zweite enthält, da in ihm \(ds = 0\) ist, nur%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0188}{VIII}{172}\WHead{L}{172}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0188}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0188}{172}}%
die unbekannte Function \(w\) selbst, nicht ihre Derivirten; der dritte Bestandtheil aber kann durch partielle Integration in
\[
(vw)_{r',s'} - (vw)_{c,r'} + \int\limits_{s',r'}^{c,r'} w\left(\frac{\partial v}{\partial s} + mv\right) ds
\]
verwandelt werden, so dass in ihm ebenfalls nur die gesuchte Function \(w\) selbst vorkommt.

Nach diesen Umformungen liefert die Gleichung (2) offenbar den Werth der Function \(w\) im Punkte \((r', s')\), durch bekannte Grössen ausgedrückt, wenn man die Function \(v\) den folgenden Bedingungen gemäss bestimmt:
\[
\tag*{(3)}
\begin{array}{@{}l@{\ }l@{}}
\text{1) allenthalben in }S\text{:} & \dfrac{\partial^2 v}{\partial r\,\partial s} + \dfrac{\partial mv}{\partial r} + \dfrac{\partial mv}{\partial s} = 0\\[2.5ex]
\text{2) für }r = r'\text{:} & \dfrac{\partial v}{\partial s} + mv = 0\\[2.5ex]
\text{3) für }s = s'\text{:} & \dfrac{\partial v}{\partial r} + mv = 0\\[2.5ex]
\multicolumn{2}{@{}l@{}}{\text{4) für }r = r',\ s = s'\text{: }v = 1.}
\end{array}
\]
Man hat dann
\[
\tag*{(4)}
w_{r',s'} = (vw)_{c,r'} + \int\limits_{c,r'}^{c,s'}\left(v\left(\frac{\partial w}{\partial s} - mw\right) ds + w\left(\frac{\partial v}{\partial r} + mv\right) dr\right).
\]

\begin{center}
9.
\end{center}

Durch das eben angewandte Verfahren wird die Aufgabe, eine Function \(w\) einer linearen Differentialgleichung und linearen Grenzbedingungen gemäss zu bestimmen, auf die Lösung einer ähnlichen, aber viel einfacheren Aufgabe für eine andere Function \(v\) zurückgeführt; die Bestimmung dieser Function erreicht man meistens am Leichtesten durch Behandlung eines speciellen Falls jener Aufgabe nach der \textls{Fourier}'schen Methode. Wir müssen uns hier begnügen, diese Rechnung nur anzudeuten und das Resultat auf anderem Wege zu beweisen. \WMark{(\textsuperscript{1})}

Führt man in der Gleichung (1) des vor. Art. für \(r\) und \(s\) als unabhängig veränderliche Grössen \(\sigma = r + s\) und \(u = r - s\) ein und wählt man für die Curve \(c\) eine Curve, in welcher \(\sigma\) constant ist, so lässt sich die Aufgabe nach den Regeln \textls{Fourier}'s behandeln, und man erhält durch Vergleichung des Resultats mit der Gleichung (4) des vor. Art., wenn \(r' + s' = \sigma'\), \(r' - s' = u'\) gesetzt wird,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0189}{VIII}{173}\WHead{R}{173}{von endlicher Schwingungsweite.}}%
\Folio{R-0189}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0189}{173}}%
\[
v = \frac{2}{\pi}\int\limits_0^\infty \cos\mu\,(u - u')\,\frac{d\varrho}{d\sigma}\,\bigl(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma)\bigr)\,d\mu,
\]
worin \(\psi_1(\sigma)\) und \(\psi_2(\sigma)\) zwei solche particulare Lösungen der Differentialgleichung \(\psi'' - 2m\psi' + \mu\mu\psi = 0\) bezeichnen, dass
\[
\psi_1\psi_2' - \psi_2\psi_1' = \frac{d\sigma}{d\varrho}.
\]

Bei Voraussetzung des \textls{Poisson}'schen Gesetzes, nach welchem \(m = \left(\frac{1}{2} - \frac{1}{k-1}\right)\frac{1}{\sigma}\), kann man \(\psi_1\) und \(\psi_2\) durch bestimmte Integrale ausdrücken, so dass man für \(v\) ein dreifaches Integral erhält, durch dessen Reduction sich ergiebt
\[
v = \left(\frac{r' + s'}{r + s}\right)^{\frac{1}{2} - \frac{1}{k-1}} F\left(\frac{3}{2} - \frac{1}{k-1},\ \frac{1}{k-1} - \frac{1}{2},\ 1,\ -\frac{(r - r')\,(s - s')}{(r + s)\,(r' + s')}\right).
\]

Man kann nun die Richtigkeit dieses Ausdrucks leicht beweisen, indem man zeigt, dass er wirklich den Bedingungen (3) des vor. Art. genügt.

Setzt man \(v = e^{-\int\limits_{\sigma'}^{\sigma} m\,d\sigma}\,y\), so gehen diese für \(y\) über in
\[
\frac{\partial^2 y}{\partial r\,\partial s} + \left(\frac{dm}{d\sigma} - mm\right) y = 0
\]
und \(y = 1\) sowohl für \(r = r'\), als für \(s = s'\). Bei der \textls{Poisson}'schen Annahme kann man aber diesen Bedingungen genügen, wenn man annimmt, dass \(y\) eine Function von \(z = -\frac{(r - r')\,(s - s')}{(r + s)\,(r' + s')}\) sei. Denn es wird dann, wenn man \(\frac{1}{2} - \frac{1}{k-1}\) durch \(\lambda\) bezeichnet, \(m = \frac{\lambda}{\sigma}\), also \(\frac{dm}{d\sigma} - mm = -\frac{\lambda + \lambda^2}{\sigma^2}\) und
\[
\frac{\partial^2 y}{\partial s\,\partial r} = \frac{1}{\sigma^2}\left(\frac{d^2 y}{d\log z^2}\left(1 - \frac{1}{z}\right) + \frac{dy}{d\log z}\right).
\]
Es ist folglich \(v = \left(\frac{\sigma'}{\sigma}\right)^{\lambda} y\) und \(y\) eine Lösung der Differentialgleichung
\[
(1 - z)\,\frac{d^2 y}{d\log z^2} - z\,\frac{dy}{d\log z} + (\lambda + \lambda^2)\,zy = 0
\]
oder nach der in meiner Abhandlung über die \textls{Gauss}'sche Reihe eingeführten Bezeichnung eine Function
\[
P\left(\begin{matrix} 0 & -\lambda & 0\\ 0 & 1 + \lambda & 0 \end{matrix}\;\; z\right)
\]
und zwar diejenige particulare Lösung, welche für \(z = 0\) gleich 1 wird.

Nach den in jener Abhandlung entwickelten Transformationsprincipien lässt sich \(y\) nicht bloss durch die Functionen \(P(0, 2\lambda + 1, 0)\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0190}{VIII}{174}\WHead{L}{174}{VIII. Ueber die Fortpflanzung ebener Luftwellen}}%
\Folio{R-0190}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0190}{174}}%
sondern auch durch die Functionen \(P(\frac{1}{2}, 0, \lambda + \frac{1}{2})\), \(P(0, \lambda + \frac{1}{2}, \lambda + \frac{1}{2})\) ausdrücken; man erhält daher für \(y\) eine grosse Menge von Darstellungen durch hypergeometrische Reihen und bestimmte Integrale, von denen wir hier nur die folgenden
\[
\begin{aligned}
&y = F(1 + \lambda, -\lambda, 1, z) = (1 - z)^{\lambda}\,F\left(-\lambda, -\lambda, 1, \frac{z}{z - 1}\right)\\
&\qquad\qquad\quad = (1 - z)^{-1-\lambda}\,F\left(1 + \lambda, 1 + \lambda, 1, \frac{z}{z - 1}\right)
\end{aligned}
\]
bemerken, mit denen man in allen Fällen ausreicht.

Um aus diesen für das \textls{Poisson}'sche Gesetz gefundenen Resultaten die für das \textls{Boyle}'sche geltenden abzuleiten, muss man nach Art. 2 die Grössen \(r\), \(s\), \(r'\), \(s'\) um \(\frac{a\sqrt{k}}{k-1}\) vermindern und dann \(k = 1\) werden lassen, wodurch man erhält \(m = -\frac{1}{2a}\) und
\[
v = e^{\frac{1}{2a}(r - r' + s - s')}\sum_0^\infty \frac{(r - r')^n\,(s - s')^n}{n!\;n!\;(2a)^{2n}}.
\]

\begin{center}
10.
\end{center}

Wenn man den im vor. Art. gefundenen Ausdruck für \(v\) in die Gleichung (4) des Art. 8 einsetzt, erhält man den Werth von \(w\) für \(r = r'\), \(s = s'\) durch die Werthe von \(w\), \(\frac{\partial w}{\partial r}\) und \(\frac{\partial w}{\partial s}\) in der Curve \(c\) ausgedrückt; da aber bei unserm Problem in dieser Curve immer nur \(\frac{\partial w}{\partial r}\) und \(\frac{\partial w}{\partial s}\) unmittelbar gegeben sind und \(w\) erst durch eine Quadratur aus ihnen gefunden werden müsste, so ist es zweckmässig, den Ausdruck für \(w_{r',s'}\) so umzuformen, dass unter dem Integralzeichen nur die Derivirten von \(w\) vorkommen.

Man bezeichne die Integrale der Ausdrücke \(-mvds + \left(\frac{\partial v}{\partial r} + mv\right) dr\) und \(\left(\frac{\partial v}{\partial s} + mv\right) ds - mvdr\), welche in Folge der Gleichung
\[
\frac{\partial^2 v}{\partial r\,\partial s} + \frac{\partial mv}{\partial r} + \frac{\partial mv}{\partial s} = 0
\]
vollständige Differentiale sind, durch \(P\) und \(\varSigma\) und das Integral von \(Pdr + \varSigma ds\), welcher Ausdruck wegen \(\frac{\partial P}{\partial s} = -mv = \frac{\partial \varSigma}{\partial r}\) ebenfalls ein vollständiges Differential ist, durch \(\omega\).

Bestimmt man nun die Integrationsconstanten in diesen Integralen so, dass \(\omega\), \(\frac{\partial\omega}{\partial r}\) und \(\frac{\partial\omega}{\partial s}\) für \(r = r'\), \(s = s'\) verschwinden, so genügt \(\omega\) den Gleichungen \(\frac{\partial\omega}{\partial r} + \frac{\partial\omega}{\partial s} + 1 = v\), \(\frac{\partial^2\omega}{\partial r\,\partial s} = -mv\) und sowohl für%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0191}{VIII}{175}\WHead{R}{175}{von endlicher Schwingungsweite.}}%
\Folio{R-0191}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0191}{175}}%
\(r = r'\), als für \(s = s'\) der Gleichung \(\omega = 0\) und ist, beiläufig bemerkt, durch diese Grenzbedingung und die Differentialgleichung
\[
\frac{\partial^2\omega}{\partial r\,\partial s} + m\left(\frac{\partial\omega}{\partial r} + \frac{\partial\omega}{\partial s} + 1\right) = 0
\]
völlig bestimmt.

Führt man nun in dem Ausdrucke von \(w_{r',s'}\) für \(v\) die Function \(\omega\) ein, so kann man ihn durch partielle Integration in
\[
\tag*{(1)}
w_{r',s'} = w_{c,r'} + \int\limits_{c,r'}^{c,s'}\left(\left(\frac{\partial\omega}{\partial s} + 1\right)\frac{\partial w}{\partial s}\,ds - \frac{\partial\omega}{\partial r}\,\frac{\partial w}{\partial r}\,dr\right)
\]
umwandeln.

Um die Bewegung des Gases aus dem Anfangszustande zu bestimmen, muss man für \(c\) die Curve, in welcher \(t = 0\) ist, nehmen; in dieser Curve hat man dann \(\frac{\partial w}{\partial r} = x\), \(\frac{\partial w}{\partial s} = -x\), und man erhält durch abermalige partielle Integration
\[
w_{r',s'} = w_{c,r'} + \int\limits_{c,r'}^{c,s'}(\omega\,dx - x\,ds),
\]
folglich nach Art. 3, (4) und (5)
\[
\tag*{(2)}
\begin{aligned}
\left(x - \left(\sqrt{\varphi'(\varrho)} + u\right) t\right)_{r',s'} &= x_{r'} + \int\limits_{x_{r'}}^{x}\Sic{27}\frac{\partial\omega}{\partial r'}\,dx\\[1ex]
\left(x + \left(\sqrt{\varphi'(\varrho)} - u\right) t\right)_{r',s'} &= x_{s'} - \int\limits_{x_{r'}}^{x_{s'}}\frac{\partial\omega}{\partial s'}\,dx.
\end{aligned}
\]
Diese Gleichungen (2) drücken aber die Bewegung nur aus, so lange \(\frac{\partial^2 w}{\partial r^2} + \left(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho} + 1\right) t\) und \(\frac{\partial^2 w}{\partial s^2} + \left(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho} + 1\right) t\) von Null verschieden bleiben. Sobald eine dieser Grössen verschwindet, entsteht ein Verdichtungsstoss, und die Gleichung (1) gilt dann nur innerhalb solcher Grössengebiete, welche ganz auf einer und derselben Seite dieses Verdichtungsstosses liegen. Die hier entwickelten Principien reichen dann, wenigstens im Allgemeinen, nicht aus, um aus dem Anfangszustande die Bewegung zu bestimmen; wohl aber kann man mit Hülfe der Gleichung (1) und der Gleichungen, welche nach Art. 5 für den Verdichtungsstoss gelten, die Bewegung bestimmen, wenn der Ort des Verdichtungsstosses zur Zeit \(t\), also \(\xi\) als Function von \(t\), gegeben ist. Wir wollen indess dies nicht weiter verfolgen und verzichten auch auf die Behandlung des Falles, wenn die Luft durch eine feste Wand begrenzt ist, da die Rechnung keine Schwierigkeiten hat und eine Vergleichung der Resultate mit der Erfahrung gegenwärtig noch nicht möglich ist.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0192,level=1]{IX. Riemann's notice of paper VIII}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0192}{IX}{176}\WHead{N}{}{}}%
\Folio{R-0192}{Works\enspace / \enspace IX}{rie-contents}{\PrintNumber{R-0192}{176}}%
\begin{center}
{\Large IX.}

\bigskip
{\large Selbstanzeige der vorstehenden Abhandlung.}

\medskip
{\small (Göttinger Nachrichten, 1859, Nr. 19.)}
\end{center}

Diese Untersuchung macht nicht darauf Anspruch, der experimentellen Forschung nützliche Ergebnisse zu liefern; der Verfasser wünscht sie nur als einen Beitrag zur Theorie der nicht linearen partiellen Differentialgleichungen betrachtet zu sehen. Wie für die Integration der linearen partiellen Differentialgleichungen die fruchtbarsten Methoden nicht durch Entwicklung des allgemeinen Begriffs dieser Aufgabe gefunden worden, sondern vielmehr aus der Behandlung specieller physikalischer Probleme hervorgegangen sind, so scheint auch die Theorie der nichtlinearen partiellen Differentialgleichungen durch eine eingehende, alle Nebenbedingungen berücksichtigende, Behandlung specieller physikalischer Probleme am meisten gefördert zu werden, und in der That hat die Lösung der ganz speciellen Aufgabe, welche den Gegenstand dieser Abhandlung bildet, neue Methoden und Auffassungen erfordert, und zu Ergebnissen geführt, welche wahrscheinlich auch bei allgemeineren Aufgaben eine Rolle spielen werden.

Durch die vollständige Lösung dieser Aufgabe dürften die vor einiger Zeit zwischen den englischen Mathematikern \textls{Challis}, \textls{Airy} und \textls{Stokes} lebhaft verhandelten Fragen\WMark{*)}\PrintNote{R-0192-1}{176}{\WMark{*)}\, Phil. mag. voll. 33. 34. und 35.}, soweit dies nicht schon durch \textls{Stokes}\WMark{**)}\PrintNote{R-0192-2}{176}{\WMark{**)}\, Phil. mag. vol. 33. p. 349.} geschehen ist, zu klarer Entscheidung gebracht worden sein, so wie auch der Streit, welcher über eine andere denselben Gegenstand betreffende Frage in der K. K. Ges. d. W. zu Wien zwischen den Herrn \textls{Petzval}, \textls{Doppler} und \textls{A. von Ettinghausen}\Sic{28}\WMark{***)}\PrintNote{R-0192-3}{176}{\WMark{***)}\, Sitzungsberichte der K. K. Ges. d. W. vom 15. Jan., 21. Mai und 1. Juni 1852.} geführt wurde.

Das einzige empirische Gesetz, welches ausser den allgemeinen Bewegungsgesetzen bei dieser Untersuchung vorausgesetzt werden%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0193}{IX}{177}\WHead{R}{177}{IX. Selbstanzeige der vorstehenden Abhandlung.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{12}}%
\Folio{R-0193}{Works\enspace / \enspace IX}{rie-contents}{\PrintNumber{R-0193}{177}}%
musste, ist das Gesetz, nach welchem der Druck eines Gases sich mit der Dichtigkeit ändert, wenn es keine Wärme aufnimmt oder abgiebt. Die schon von \textls{Poisson} gemachte, aber damals auf sehr unsicherer Grundlage ruhende Annahme, dass der Druck bei der Dichtigkeit \(\varrho\) proportional \(\varrho^{k}\) sich ändere, wenn \(k\) das Verhältniss der specifischen Wärme bei constantem Druck zu der bei constantem Volumen bedeutet, kann jetzt durch die Versuche von \textls{Regnault} über die specifischen Wärmen der Gase und ein Princip der mechanischen Wärmetheorie begründet werden, und es schien nöthig diese Begründung des \textls{Poisson}'schen Gesetzes, da sie noch wenig bekannt zu sein scheint, in der Einleitung voranzuschicken. Der Werth von \(k\) findet sich dabei \(=1{,}4101\), während die Schallgeschwindigkeit bei \(0^{0}\)\,C. und trockner Luft nach den Versuchen von Martins und A. Bravais\WMark{*)}\PrintNote{R-0193-1}{177}{\WMark{*)}\, Ann. de chim. et de phys. Ser. III, T. XIII, p. 5.} \(=\frac{332^{\mathrm{m}}{,}37}{1''}\) sich ergeben und für \(k\) den Werth \(1{,}4095\) liefern würde.

Obwohl die Vergleichung der Resultate unserer Untersuchung mit der Erfahrung durch Versuche und Beobachtungen grosse Schwierigkeiten hat und gegenwärtig kaum ausführbar sein wird, so mögen diese doch, soweit es ohne Weitläufigkeit möglich ist, hier mitgetheilt werden.

Die Abhandlung behandelt die Bewegung der Luft oder eines Gases nur für den Fall, wenn anfangs und also auch in der Folge die Bewegung allenthalben gleich gerichtet ist, und in jeder auf ihrer Richtung senkrechten Ebene Geschwindigkeit und Dichtigkeit constant sind. Für den Fall, wo die anfängliche Gleichgewichtsstörung auf eine endliche Strecke beschränkt ist, ergiebt sich bekanntlich bei der gewöhnlichen Voraussetzung, dass die Druckverschiedenheiten unendlich kleine Bruchtheile des ganzen Drucks sind, das Resultat, dass von der erschütterten Stelle zwei Wellen, in deren jeder die Geschwindigkeit eine bestimmte Function der Dichtigkeit ist, ausgehen und in entgegengesetzten Richtungen mit der bei dieser Voraussetzung constanten Geschwindigkeit \(\sqrt{\varphi'(\varrho)}\) fortschreiten, wenn \(\varphi(\varrho)\) den Druck bei der Dichtigkeit \(\varrho\) und \(\varphi'(\varrho)\) die Derivirte dieser Function bezeichnet. Etwas ganz ähnliches gilt nun für diesen Fall auch, wenn die Druckverschiedenheiten endlich sind. Die Stelle, wo das Gleichgewicht gestört ist, zerlegt sich ebenfalls nach Verlauf einer endlichen Zeit in zwei nach entgegengesetzten Richtungen fortschreitende Wellen. In diesen ist die Geschwindigkeit, in der Fortpflanzungsrichtung gemessen, eine bestimmte Function \(\int\sqrt{\varphi'(\varrho)}\,d\log\varrho\) der Dichtigkeit, wobei die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0194}{IX}{178}\WHead{L}{178}{IX. Selbstanzeige der vorstehenden Abhandlung.}}%
\Folio{R-0194}{Works\enspace / \enspace IX}{rie-contents}{\PrintNumber{R-0194}{178}}%
Integrationsconstante in beiden verschieden sein kann; in jeder ist also mit einem und demselben Werthe der Dichtigkeit stets derselbe Werth der Geschwindigkeit verbunden, und zwar mit einem grösseren Werthe ein algebraisch grösserer Werth der Geschwindigkeit. Beide Werthe rücken mit constanter Geschwindigkeit fort. Ihre Fortpflanzungsgeschwindigkeit im Gase ist \(\sqrt{\varphi'(\varrho)}\), im Raume aber um die in der Fortpflanzungsrichtung gemessene Geschwindigkeit des Gases grösser. Unter der in der Wirklichkeit zutreffenden Voraussetzung, dass \(\varphi'(\varrho)\) bei wachsendem \(\varrho\) nicht abnimmt, rücken daher grössere Dichtigkeiten mit grösserer Geschwindigkeit fort, und hieraus folgt, dass die Verdünnungswellen, d. h. die Theile der Welle, in denen die Dichtigkeit in der Fortpflanzungsrichtung wächst, der Zeit proportional an Breite zunehmen, die Verdichtungswellen aber ebenso an Breite abnehmen, und schliesslich in Verdichtungsstösse übergehen müssen. Die Gesetze, welche vor der Scheidung beider Wellen oder bei einer über den ganzen Raum sich erstreckenden Gleichgewichtsstörung gelten, so wie die Gesetze für das Fortschreiten von Verdichtungsstössen, können hier, weil dazu grössere Formeln erforderlich wären, nicht angegeben werden.

In akustischer Beziehung liefert demnach diese Untersuchung das Resultat, dass in den Fällen, wo die Druckverschiedenheiten nicht als unendlich klein betrachtet werden können, eine Aenderung der Form der Schallwellen, also des Klanges, während der Fortpflanzung eintritt. Eine Prüfung dieses Resultats durch Versuche scheint aber trotz der Fortschritte, welche in der Analyse des Klanges in neuester Zeit durch \textls{Helmholtz} u. A. gemacht worden sind, sehr schwer zu sein; denn in geringeren Entfernungen ist eine Aenderung des Klanges nicht merklich, und bei grösseren Entfernungen wird es schwer sein, die mannigfachen Ursachen, welche den Klang modificiren können, zu sondern. An eine Anwendung auf die Meteorologie ist wohl nicht zu denken, da die hier untersuchten Bewegungen der Luft solche Bewegungen sind, die sich mit der Schallgeschwindigkeit fortpflanzen, die Strömungen in der Atmosphäre aber allem Anschein nach mit viel geringerer Geschwindigkeit fortschreiten.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0195,level=1]{Notes to VIII}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0195}{VIII-Notes}{179}\WHead{N}{}{}\WSig{}{12*}}%
\Folio{R-0195}{Works\enspace / \enspace VIII, notes}{rie-contents}{\PrintNumber{R-0195}{179}}%
\begin{center}
\textls{Anmerkungen.}
\end{center}

(1) (Zu Seite 172.) Zum leichteren Verständniss dieser sehr kurzen Andeutungen sollen folgende Bemerkungen dienen.

Die durch die Bedingungen (3) des Art. 8 definirte Function \(v\) enthält nichts mehr, was von den besonderen für die Function \(w\) geltenden Grenzbedingungen abhängt. Kann man aber unter einer speciellen Voraussetzung \(w\) bestimmen, so ergiebt umgekehrt die Formel (4) eine auch für alle anderen Fälle gültige Bestimmung von \(v\). Es kommt dabei nicht darauf an, dass die gewählten Grenzbedingungen von \(w\) auf das mechanische Problem passen; man kann \(w\) und seine beiden Differentialquotienten auf der Curve \(c\) beliebig wählen.

Wir nehmen also für \(c\) eine Curve, in der \(\sigma\) einen constanten Werth hat, und nehmen auf dieser Linie \(w = 0\), \(\dfrac{dw}{d\sigma}\) aber gleich einer beliebigen Function von \(u\).

Die Differentialgleichung (1) des Art. 8 wird nun durch Einführung von \(u\) und \(\sigma\) in folgende transformirt:
\[
\frac{\partial^2 w}{\partial\sigma^2} - \frac{\partial^2 w}{\partial u^2} - 2m\,\frac{\partial w}{\partial\sigma} = 0
\tag*{(1)}
\]
\noindent und ergiebt als particulare Lösungen
\[
\psi\cos\mu u\,,\qquad \psi\sin\mu u\,,
\]
\noindent wenn \(\mu\) ein willkürlicher Parameter ist, und \(\psi\) als Function von \(\sigma\) durch die Differentialgleichung
\[
\frac{d^2\psi}{d\sigma^2} - 2m\,\frac{d\psi}{d\sigma} + \mu^2\psi = 0
\tag*{(2)}
\]
\noindent bestimmt wird. Sind \(\psi_1\) und \(\psi_2\) zwei particulare Lösungen dieser Gleichung, so ist nach einem bekannten Satz
\[
\psi_1\,\frac{d\psi_2}{d\sigma} - \psi_2\,\frac{d\psi_1}{d\sigma} = \text{Const.}\; e^{\int 2m\,d\sigma}
\]
\noindent und da (nach Art. 2) \(2m = -\dfrac{d\log\frac{d\varrho}{d\sigma}}{d\sigma}\) ist, so kann man die particularen Lösungen \(\psi_1\), \(\psi_2\) so bestimmen, dass
\[
\psi_1\,\frac{d\psi_2}{d\sigma} - \psi_2\,\frac{d\psi_1}{d\sigma} = \frac{d\sigma}{d\varrho}\,,
\tag*{(3)}
\]
\noindent wie im Text verlangt wird.

Bezeichnen wir den constanten Werth, den \(\sigma\) auf der Linie \(c\) hat, ohne Index, mit \(\sigma'\) einen beliebigen Werth von \(\sigma\), so erhalten wir ein für \(\sigma' = \sigma\) der Grenzbedingung \(w = 0\) genügendes \(w\) in dem Ausdruck
\[
w_{\sigma',\,u} = \frac{1}{\pi}\int\limits_0^\infty (A\cos\mu u + B\sin\mu u)\,(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma))\,d\mu\,,
\tag*{(4)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0196}{VIII-Notes}{180}\WHead{L}{180}{Anmerkungen.}}%
\Folio{R-0196}{Works\enspace / \enspace VIII, notes}{rie-contents}{\PrintNumber{R-0196}{180}}%
\noindent wenn \(A\), \(B\) willkürliche Functionen von \(\mu\) sind. Differentiirt man nach \(\sigma'\) und setzt dann \(\sigma' = \sigma\), so folgt
\[
\left(\frac{\partial w}{\partial\sigma'}\right)_{\sigma,\,u} = \frac{-1}{\pi}\int\limits_0^\infty (A\cos\mu u + B\sin\mu u)\,\frac{d\sigma}{d\varrho}\,d\mu\,.
\]

Nun ist nach dem Fourier'schen Lehrsatz, wenn \(\varphi(u)\) eine willkürliche Function von \(u\) ist,
\[
\varphi(u') = \frac{1}{\pi}\int\limits_0^\infty d\mu\int\limits_{-\infty}^{+\infty} du\;\varphi(u)\cos\mu\,(u-u')\,,
\]
\noindent und man erhält also
\[
A\cos\mu u' + B\sin\mu u' = -\frac{d\varrho}{d\sigma}\int\limits_{-\infty}^{+\infty} du\,\frac{dw}{d\sigma}\cos\mu\,(u-u')\,.
\]

Setzt man dies in (4) ein, so erhält man
\[
w_{\sigma',\,u'} = -\frac{1}{\pi}\int\limits_{-\infty}^{+\infty} du\,\frac{\partial w}{\partial\sigma}\int\limits_0^\infty d\mu\cos\mu\,(u-u')\,\frac{d\varrho}{d\sigma}\,(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma))\,.
\tag*{(5)}
\]

Nun giebt die Formel (4) des Art. 8 unter den gegenwärtigen Voraussetzungen
\[
w_{\sigma',\,u'} = -\frac{1}{2}\int\limits_{u'-\sigma+\sigma'}^{u'+\sigma-\sigma'}\frac{\partial w}{\partial\sigma}\,v\,du\,.
\tag*{(6)}
\]

Nimmt man, was freisteht, \(\dfrac{dw}{d\sigma}\) nur in einer innerhalb des Intervalles \(u' - \sigma + \sigma'\) und \(u' + \sigma - \sigma'\) gelegenen Strecke von 0 verschieden, ausserhalb dieser Strecke \(= 0\) an, so ergiebt die Vergleichung von (5) und (6) unmittelbar die Formel des Textes
\[
v = \frac{2}{\pi}\int\limits_0^\infty \cos\mu\,(u-u')\,\frac{d\varrho}{d\sigma}\,(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma))\,d\mu\,.
\]

Die Differentialgleichung (2) wird unter Voraussetzung des Poisson'schen Gesetzes
\[
\frac{d^2\psi}{d\sigma^2} - \frac{2}{\sigma}\left(\frac{1}{2} - \frac{1}{k-1}\right)\frac{d\psi}{d\sigma} + \mu^2\psi = 0\,.
\]

Integrirt man sie durch Potenzreihen, so erhält man zwei particulare Integrale in der Form
\[
\sum^{n}\frac{\left(-\left(\frac{\sigma\mu^{-2}}{2}\right)\right)^{n}\Sic{29}}{\varPi(n)\,\varPi\left(n+\frac{1}{k}-1\right)\Sic{30}}\,,
\]
\noindent wenn man \(n\) das eine Mal von Null, das andere Mal von \(1 - \dfrac{1}{k-1}\) in Stufen von einer Einheit ins Unendliche wachsen lässt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0197}{VIII-Notes}{181}\WHead{R}{181}{Anmerkungen.}}%
\Folio{R-0197}{Works\enspace / \enspace VIII, notes}{rie-contents}{\PrintNumber{R-0197}{181}}%
Durch Anwendung der Formel
\[
\frac{1}{2i\pi}\int e^{x}\,x^{\alpha-1}\,dx = \frac{1}{\varPi(-\alpha)}
\]
\noindent kann man diese Reihen summiren und erhält unter Weglassung des Factors \(\dfrac{1}{2\pi i}\) für die beiden particularen Integrale
\[
\left(\frac{\sigma\mu}{2}\right)^{\frac{1}{k-1}}\int e^{\frac{\sigma\mu}{2}\left(x-\frac{1}{x}\right)}\,x^{\frac{1}{k-1}-1}\,dx\,,
\]
\[
\left(\frac{\sigma\mu}{2}\right)^{1-\frac{3}{k-1}}\int e^{\frac{\sigma\mu}{2}\left(x-\frac{1}{x}\right)}\,x^{1-\frac{1}{k-1}}\,dx\,,
\]
\noindent worin die Integrationen auf complexem Wege von \(-\infty\) nach \(-\infty\) um den Nullpunkt herum zu nehmen sind. Diese Formeln finden sich wenigstens angedeutet in Riemann's Papieren.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0198,level=1]{X. The motion of a homogeneous fluid ellipsoid}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0198}{X}{182}\WHead{N}{}{}}%
\Folio{R-0198}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0198}{182}}%
\begin{center}
{\Large X.}
\end{center}

\begin{center}
{\large Ein Beitrag zu den Untersuchungen über die Bewegung eines flüssigen gleichartigen Ellipsoides.}
\end{center}

\begin{center}
{\small (Aus dem neunten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1861.)}
\end{center}

Für die Untersuchungen über die Bewegung eines gleichartigen flüssigen Ellipsoides, dessen Elemente sich nach dem Gesetze der Schwere anziehen, hat \textls{Dirichlet} durch seine letzte von \textls{Dedekind} herausgegebene Arbeit auf überraschende Weise eine neue Bahn gebrochen. Die Verfolgung dieser schönen Entdeckung hat für den Mathematiker ihren besondern Reiz, ganz abgesehen von der Frage nach den Gründen der Gestalt der Himmelskörper, durch welche diese Untersuchungen veranlasst worden sind. \textls{Dirichlet} selbst hat die Lösung der von ihm behandelten Aufgabe nur in den einfachsten Fällen vollständig durchgeführt. Für die weitere Ausführung der Untersuchung ist es zweckmässig, den Differentialgleichungen für die Bewegung der flüssigen Masse eine von dem gewählten Anfangszeitpunkte unabhängige Form zu geben, was z. B. dadurch geschehen kann, dass man die Gesetze aufsucht, nach welchen die Grösse der Hauptaxen des Ellipsoides und die relative Bewegung der flüssigen Masse gegen dieselben sich ändert. Indem wir hier die Aufgabe in dieser Weise behandeln, werden wir zwar die \textls{Dirichlet}'sche Abhandlung voraussetzen, müssen aber dabei zur Vermeidung von Irrungen gleich bevorworten, dass es nicht möglich gewesen ist, die dort gebrauchten Zeichen unverändert beizubehalten.

\begin{center}
1.
\end{center}

Wir bezeichnen durch \(a\), \(b\), \(c\) die Hauptaxen des Ellipsoides zur Zeit \(t\), ferner durch \(x\), \(y\), \(z\) die Coordinaten eines Elements der flüssigen Masse zur Zeit \(t\) und die Anfangswerthe dieser Grössen durch Anhängung des Index 0 und nehmen an, dass für die Anfangszeit die Hauptaxen des Ellipsoides mit den Coordinatenaxen zusammenfallen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0199}{X}{183}\WHead{R}{183}{X. Ein Beitrag zu den Untersuchungen über die Bewegung etc.}}%
\Folio{R-0199}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0199}{183}}%
Den Ausgangspunkt für die Untersuchung \textls{Dirichlet}'s bildet bekanntlich die Bemerkung, dass man den Differentialgleichungen für die Bewegung der Flüssigkeitstheile genügen kann, wenn man die Coordinaten \(x\), \(y\), \(z\) linearen Ausdrücken von ihren Anfangswerthen gleichsetzt, in denen die Coefficienten blosse Functionen der Zeit sind. Diese Ausdrücke setzen wir in die Form
\begin{align*}
x &= l\;\frac{x_0}{a_0} + m\;\frac{y_0}{b_0} + n\;\frac{z_0}{c_0}\\
y &= l'\,\frac{x_0}{a_0} + m'\,\frac{y_0}{b_0} + n'\,\frac{z_0}{c_0} \tag*{(1)}\\
z &= l''\frac{x_0}{a_0} + m''\frac{y_0}{b_0} + n''\frac{z_0}{c_0}.
\end{align*}

\noindent Bezeichnet man nun durch \(\xi\), \(\eta\), \(\zeta\) die Coordinaten des Punktes \((x, y, z)\) in Bezug auf ein bewegliches Coordinatensystem, dessen Axen in jedem Augenblicke mit den Hauptaxen des Ellipsoides zusammenfallen, so sind bekanntlich \(\xi\), \(\eta\), \(\zeta\) gleich linearen Ausdrücken von \(x\), \(y\), \(z\)
\begin{align*}
\xi &= \alpha x\; + \beta y\; + \gamma z\\
\eta &= \alpha' x + \beta' y + \gamma' z \tag*{(2)}\\
\zeta &= \alpha'' x + \beta'' y + \gamma'' z,
\end{align*}

\noindent worin die Coefficienten die Cosinus der Winkel sind, welche die Axen des einen Systems mit den Axen des andern bilden, \(\alpha = \cos\xi x\), \(\beta = \cos\xi y\) etc., und zwischen diesen Coefficienten finden sechs Bedingungsgleichungen statt, welche sich daraus herleiten lassen, dass durch die Substitution dieser Ausdrücke
\[
\xi^2 + \eta^2 + \zeta^2 = x^2 + y^2 + z^2
\]

\noindent werden muss.

Da die Oberfläche stets von denselben Flüssigkeitstheilchen gebildet wird, so muss
\[
\frac{\xi^2}{a^2} + \frac{\eta^2}{b^2} + \frac{\zeta^2}{c^2} = \frac{{x_0}^2}{{a_0}^2} + \frac{{y_0}^2}{{b_0}^2} + \frac{{z_0}^2}{{c_0}^2}
\]

\noindent sein; setzt man also
\begin{align*}
\frac{\xi}{a} &= \alpha_{,}\,\frac{x_0}{a_0} + \beta_{,}\,\frac{y_0}{b_0} + \gamma_{,}\,\frac{z_0}{c_0}\\
\frac{\eta}{b} &= \alpha_{,}'\,\frac{x_0}{a_0} + \beta_{,}'\,\frac{y_0}{b_0} + \gamma_{,}'\,\frac{z_0}{c_0} \tag*{(3)}\\
\frac{\zeta}{c} &= \alpha_{,}''\frac{x_0}{a_0} + \beta_{,}''\frac{y_0}{b_0} + \gamma_{,}''\frac{z_0}{c_0},
\end{align*}

\noindent d. h. bezeichnet man in den Ausdrücken von \(\frac{\xi}{a}\), \(\frac{\eta}{b}\), \(\frac{\zeta}{c}\) durch \(\frac{x_0}{a_0}\), \(\frac{y_0}{b_0}\), \(\frac{z_0}{c_0}\), welche man durch Einsetzung der Werthe (1) in die Gleichungen (2)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0200}{X}{184}\WHead{L}{184}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0200}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0200}{184}}%
erhält, die Coefficienten durch \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\), so bilden diese Grössen \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\) ebenfalls die Coefficienten einer orthogonalen Coordinatentransformation: sie können betrachtet werden als die Cosinus der Winkel, welche die Axen eines beweglichen Coordinatensystems der \(\xi_{,}\), \(\eta_{,}\), \(\zeta_{,}\) mit den Axen des festen Coordinatensystems der \(x\), \(y\), \(z\) bilden. Drückt man die Grössen \(x\), \(y\), \(z\) mit Hülfe der Gleichungen (2) und (3) in \(\frac{x_0}{a_0}\), \(\frac{y_0}{b_0}\), \(\frac{z_0}{c_0}\) aus, so ergiebt sich
\begin{align*}
l &= a\alpha\alpha_{,} + b\alpha'\alpha_{,}' + c\alpha''\alpha_{,}''\\
m &= a\alpha\beta_{,} + b\alpha'\beta_{,}' + c\alpha''\beta_{,}''\\
n &= a\alpha\gamma_{,} + b\alpha'\gamma_{,}' + c\alpha''\gamma_{,}''\\[1ex]
l' &= a\beta\alpha_{,} + b\beta'\alpha_{,}' + c\beta''\alpha_{,}''\\
m' &= a\beta\beta_{,} + b\beta'\beta_{,}' + c\beta''\beta_{,}'' \tag*{(4)}\\
n' &= a\beta\gamma_{,} + b\beta'\gamma_{,}' + c\beta''\gamma_{,}''\\[1ex]
l'' &= a\gamma\alpha_{,} + b\gamma'\alpha_{,}' + c\gamma''\alpha_{,}''\\
m'' &= a\gamma\beta_{,} + b\gamma'\beta_{,}' + c\gamma''\beta_{,}''\\
n'' &= a\gamma\gamma_{,} + b\gamma'\gamma_{,}' + c\gamma''\gamma_{,}''.
\end{align*}

\noindent Wir können daher die Lage der Flüssigkeitstheilchen oder die Werthe der Grössen \(l\), \(m\), \Wdots{2},, \(n''\) zur Zeit \(t\) als abhängig betrachten von den Grössen \(a\), \(b\), \(c\) und der Lage zweier beweglichen Coordinatensysteme und können zugleich bemerken, dass durch Vertauschung dieser beiden Coordinatensysteme in dem Systeme der Grössen \(l\), \(m\), \(n\) die Horizontalreihen mit den Verticalreihen vertauscht werden, also \(l\), \(m'\), \(n''\) ungeändert bleiben, während von den Grössen \(m\) und \(l'\), \(n\) und \(l''\), \(n'\) und \(m''\) jede in die andere übergeht. Es wird nun unser nächstes Geschäft sein, die Differentialgleichungen für die Veränderungen der Hauptaxen und die Bewegung dieser beiden Coordinatensysteme aus den in der \textls{Dirichlet}'schen Abhandlung (§. 1, 1) angegebenen Grundgleichungen für die Bewegung der Flüssigkeitstheilchen abzuleiten.

\begin{center}
2.
\end{center}

Offenbar ist es erlaubt, in jenen Gleichungen statt der Derivirten nach den Anfangswerthen der Grössen \(x\), \(y\), \(z\), welche dort durch \(a\), \(b\), \(c\) bezeichnet sind, die Derivirten nach den Grössen \(\xi\), \(\eta\), \(\zeta\) zu setzen; denn die hierdurch gebildeten Gleichungen lassen sich als Aggregate von jenen darstellen und umgekehrt. Wir erhalten dadurch, wenn wir für \(\frac{\partial x}{\partial\xi}\), \(\frac{\partial y}{\partial\eta}\), \Wdots{3}, \(\frac{\partial z}{\partial\zeta}\) ihre Werthe einsetzen,%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0201}{X}{185}\WHead{R}{185}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0201}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0201}{185}}%
\begin{align*}
\frac{\partial^2 x}{\partial t^2}\,\alpha\; + \frac{\partial^2 y}{\partial t^2}\,\beta\; + \frac{\partial^2 z}{\partial t^2}\,\gamma\; &= \varepsilon\,\frac{\partial V}{\partial\xi} - \frac{\partial P}{\partial\xi}\\
\frac{\partial^2 x}{\partial t^2}\,\alpha' + \frac{\partial^2 y}{\partial t^2}\,\beta' + \frac{\partial^2 z}{\partial t^2}\,\gamma' &= \varepsilon\,\frac{\partial V}{\partial\eta} - \frac{\partial P}{\partial\eta} \tag*{(1)}\\
\frac{\partial^2 x}{\partial t^2}\,\alpha'' + \frac{\partial^2 y}{\partial t^2}\,\beta'' + \frac{\partial^2 z}{\partial t^2}\,\gamma'' &= \varepsilon\,\frac{\partial V}{\partial\zeta} - \frac{\partial P}{\partial\zeta},
\end{align*}

\noindent worin \(V\) das Potential, \(P\) den Druck im Punkte \(x\), \(y\), \(z\) zur Zeit \(t\) und \(\varepsilon\) die Constante bezeichnet, welche die Anziehung zwischen zwei Masseneinheiten in der Entfernungseinheit ausdrückt.

Es handelt sich nun zunächst darum, die Grössen links vom Gleichheitszeichen in die Form linearer Functionen von den Grössen \(\xi\), \(\eta\), \(\zeta\) zu setzen, wozu einige Vorbereitungen nöthig sind.

Durch Differentiation der Gleichungen (2) erhält man, wenn man zur Abkürzung
\begin{align*}
\frac{\partial x}{\partial t}\,\alpha\; + \frac{\partial y}{\partial t}\,\beta\; + \frac{\partial z}{\partial t}\,\gamma\; &= \xi'\\
\frac{\partial x}{\partial t}\,\alpha' + \frac{\partial y}{\partial t}\,\beta' + \frac{\partial z}{\partial t}\,\gamma' &= \eta' \tag*{(2)}\\
\frac{\partial x}{\partial t}\,\alpha'' + \frac{\partial y}{\partial t}\,\beta'' + \frac{\partial z}{\partial t}\,\gamma'' &= \zeta'
\end{align*}

\noindent setzt,
\begin{align*}
\frac{\partial\xi}{\partial t} &= \frac{d\alpha}{dt}\,x + \frac{d\beta}{dt}\,y + \frac{d\gamma}{dt}\,z + \xi'\\
\frac{\partial\eta}{\partial t} &= \frac{d\alpha'}{dt}\,x + \frac{d\beta'}{dt}\,y + \frac{d\gamma'}{dt}\,z + \eta'\\
\frac{\partial\zeta}{\partial t} &= \frac{d\alpha''}{dt}\,x + \frac{d\beta''}{dt}\,y + \frac{d\gamma''}{dt}\,z + \zeta'
\end{align*}

\noindent und wenn man hierin \(x\), \(y\), \(z\) wieder durch \(\xi\), \(\eta\), \(\zeta\) ausdrückt
\begin{align*}
\frac{\partial\xi}{\partial t} &= \Bigl(\frac{d\alpha}{dt}\,\alpha + \frac{d\beta}{dt}\,\beta + \frac{d\gamma}{dt}\,\gamma\Bigr)\,\xi + \Bigl(\frac{d\alpha}{dt}\,\alpha' + \frac{d\beta}{dt}\,\beta' + \frac{d\gamma}{dt}\,\gamma'\Bigr)\,\eta\\
&\qquad + \Bigl(\frac{d\alpha}{dt}\,\alpha'' + \frac{d\beta}{dt}\,\beta'' + \frac{d\gamma}{dt}\,\gamma''\Bigr)\,\zeta + \xi'\\
\frac{\partial\eta}{\partial t} &= \Bigl(\frac{d\alpha'}{dt}\,\alpha + \frac{d\beta'}{dt}\,\beta + \frac{d\gamma'}{dt}\,\gamma\Bigr)\,\xi + \Bigl(\frac{d\alpha'}{dt}\,\alpha' + \frac{d\beta'}{dt}\,\beta' + \frac{d\gamma'}{dt}\,\gamma'\Bigr)\,\eta\\
&\qquad + \Bigl(\frac{d\alpha'}{dt}\,\alpha'' + \frac{d\beta'}{dt}\,\beta'' + \frac{d\gamma'}{dt}\,\gamma''\Bigr)\,\zeta + \eta'\\
\frac{\partial\zeta}{\partial t} &= \Bigl(\frac{d\alpha''}{dt}\,\alpha + \frac{d\beta''}{dt}\,\beta + \frac{d\gamma''}{dt}\,\gamma\Bigr)\,\xi + \Bigl(\frac{d\alpha''}{dt}\,\alpha' + \frac{d\beta''}{dt}\,\beta' + \frac{d\gamma''}{dt}\,\gamma'\Bigr)\,\eta\\
&\qquad + \Bigl(\frac{d\alpha''}{dt}\,\alpha'' + \frac{d\beta''}{dt}\,\beta'' + \frac{d\gamma''}{dt}\,\gamma''\Bigr)\,\zeta + \zeta'.
\end{align*}

Nun giebt aber die Differentiation der bekannten Gleichungen \(\alpha^2 + \beta^2 + \gamma^2 = 1\), \(\alpha\alpha' + \beta\beta' + \gamma\gamma' = 0\), etc.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0202}{X}{186}\WHead{L}{186}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0202}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0202}{186}}%
\[
\begin{gathered}
\alpha\frac{d\alpha}{dt}+\beta\frac{d\beta}{dt}+\gamma\frac{d\gamma}{dt}=0\qquad
\alpha'\frac{d\alpha'}{dt}+\beta'\frac{d\beta'}{dt}+\gamma'\frac{d\gamma'}{dt}=0\\
\alpha''\frac{d\alpha''}{dt}+\beta''\frac{d\beta''}{dt}+\gamma''\frac{d\gamma''}{dt}=0
\end{gathered}
\]
\[
\begin{aligned}
\frac{d\alpha'}{dt}\alpha''+\frac{d\beta'}{dt}\beta''+\frac{d\gamma'}{dt}\gamma''&=-\left(\frac{d\alpha''}{dt}\alpha'+\frac{d\beta''}{dt}\beta'+\frac{d\gamma''}{dt}\gamma'\right)\\
\frac{d\alpha''}{dt}\alpha+\frac{d\beta''}{dt}\beta+\frac{d\gamma''}{dt}\gamma&=-\left(\frac{d\alpha}{dt}\alpha''+\frac{d\beta}{dt}\beta''+\frac{d\gamma}{dt}\gamma''\right)\\
\frac{d\alpha}{dt}\alpha'+\frac{d\beta}{dt}\beta'+\frac{d\gamma}{dt}\gamma'&=-\left(\frac{d\alpha'}{dt}\alpha+\frac{d\beta'}{dt}\beta+\frac{d\gamma'}{dt}\gamma\right)
\end{aligned}
\tag*{(3)}
\]
und es wird folglich, wenn man diese letzteren drei Grössen durch \(p\), \(q\), \(r\) bezeichnet,
\[
\begin{aligned}
\xi'&=\frac{\partial\xi}{\partial t}-r\eta+q\zeta\\[1ex]
\eta'&=r\xi+\frac{\partial\eta}{\partial t}-p\zeta\\[1ex]
\zeta'&=-q\xi+p\eta+\frac{\partial\zeta}{\partial t}.
\end{aligned}
\tag*{(4)}
\]
Durch ein ganz ähnliches Verfahren ergiebt sich aus den Gleichungen (2)
\[
\begin{aligned}
\frac{\partial^2x}{\partial t^2}\alpha+\frac{\partial^2y}{\partial t^2}\beta+\frac{\partial^2z}{\partial t^2}\gamma&=\frac{\partial\xi'}{\partial t}-r\eta'+q\zeta'\\
\frac{\partial^2x}{\partial t^2}\alpha'+\frac{\partial^2y}{\partial t^2}\beta'+\frac{\partial^2z}{\partial t^2}\gamma'&=r\xi'+\frac{\partial\eta'}{dt}\Sic{31}-p\zeta'\\
\frac{\partial^2x}{\partial t^2}\alpha''+\frac{\partial^2y}{\partial t^2}\beta''+\frac{\partial^2z}{\partial t^2}\gamma''&=-q\xi'+p\eta'+\frac{\partial\zeta'}{\partial t},
\end{aligned}
\tag*{(5)}
\]
und aus den Gleichungen Art. 1, (3), wenn \(p_{,}\), \(q_{,}\), \(r_{,}\) die Grössen bezeichnen, welche von den Functionen \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\) ebenso abhängen, wie die Grössen \(p\), \(q\), \(r\) von den Functionen \(\alpha\), \(\beta\), \Wdots{3}, \(\gamma''\)
\[
\begin{aligned}
\frac{\partial\frac{\xi}{a}}{\partial t}&=r_{,}\frac{\eta}{b}-q_{,}\frac{\zeta}{c}\\[1.5ex]
\frac{\partial\frac{\eta}{b}}{\partial t}&=p_{,}\frac{\zeta}{c}-r_{,}\frac{\xi}{a}\\[1.5ex]
\frac{\partial\frac{\zeta}{c}}{\partial t}&=q_{,}\frac{\xi}{a}-p_{,}\frac{\eta}{b}.
\end{aligned}
\tag*{(6)}
\]
Setzt man die Werthe \(\frac{\partial\xi}{\partial t}\), \(\frac{\partial\eta}{\partial t}\), \(\frac{\partial\zeta}{\partial t}\) aus (6) in (4) ein, so erhält man%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0203}{X}{187}\WHead{R}{187}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0203}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0203}{187}}%
\[
\begin{aligned}
\xi'&=\frac{da}{dt}\frac{\xi}{a}+(ar_{,}-br)\frac{\eta}{b}+(cq-aq_{,})\frac{\zeta}{c}\\
\eta'&=(ar-br_{,})\frac{\xi}{a}+\frac{db}{dt}\frac{\eta}{b}+(bp_{,}-cp)\frac{\zeta}{c}\\
\zeta'&=(cq_{,}-aq)\frac{\xi}{a}+(bp-cp_{,})\frac{\eta}{b}+\frac{dc}{dt}\frac{\zeta}{c}.
\end{aligned}
\tag*{(7)}
\]
Was die geometrische Bedeutung dieser Grössen betrifft, so sind, wie leicht ersichtlich ist, \(\xi'\), \(\eta'\), \(\zeta'\) die Geschwindigkeitscomponenten des Punktes \(x, y, z\) der flüssigen Masse parallel den Axen \(\xi, \eta, \zeta\); \(\frac{\partial\xi}{\partial t}, \frac{\partial\eta}{\partial t}, \frac{\partial\zeta}{\partial t}\) die ebenso zerlegten relativen Geschwindigkeiten gegen das Coordinatensystem der \(\xi\), \(\eta\), \(\zeta\); ferner in den Gleichungen (1) die Grössen auf der linken Seite die Beschleunigungen und die auf der rechten die beschleunigenden Kräfte parallel diesen Axen; endlich sind \(p, q, r\) die augenblicklichen Rotationen des Coordinatensystems der \(\xi, \eta, \zeta\) um seine Axen und \(p_{,}\), \(q_{,}\), \(r_{,}\) haben dieselbe Bedeutung für das Coordinatensystem der \(\xi_{,}\), \(\eta_{,}\), \(\zeta_{,}\).

\begin{center}
3.
\end{center}

Wenn man nun die Werthe der Grössen \(\xi'\), \(\eta'\), \(\zeta'\) aus (7) in die Gleichungen (5) substituirt und mit Hülfe der Gleichungen (6) die Derivirten von \(\frac{\xi}{a}\), \(\frac{\eta}{b}\), \(\frac{\zeta}{c}\) wieder durch die Grössen \(\xi\), \(\eta\), \(\zeta\) ausdrückt, so nehmen die Grössen auf der linken Seite der Gleichungen (1) die Form linearer Ausdrücke von den Grössen \(\xi\), \(\eta\), \(\zeta\) an. Auf der rechten Seite hat \(V\) die Form
\[
H-A\xi^2-B\eta^2-C\zeta^2,
\]
worin \(H\), \(A\), \(B\), \(C\) auf bekannte Weise von den Grössen \(a\), \(b\), \(c\) abhängen; und man genügt ihnen daher, wenn an der Oberfläche der Druck den constanten Werth \(Q\) hat, indem man
\[
P=Q+\sigma\left(1-\frac{\xi^2}{a^2}-\frac{\eta^2}{b^2}-\frac{\zeta^2}{c^2}\right)
\]
setzt und die zehn Functionen der Zeit \(a\), \(b\), \(c\); \(p\), \(q\), \(r\); \(p_{,}\), \(q_{,}\), \(r_{,}\) und \(\sigma\) so bestimmt, dass die neun Coefficienten der Grössen \(\xi\), \(\eta\), \(\zeta\) auf beiden Seiten einander gleich werden und zugleich die aus der Incompressibilität folgende Bedingungsgleichung \(abc=a_0b_0c_0\) befriedigt wird. Durch Gleichsetzung der Coefficienten von \(\frac{\xi}{a}\), \(\frac{\eta}{b}\) in der ersten und von \(\frac{\xi}{a}\) in der zweiten Gleichung ergiebt sich%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0204}{X}{188}\WHead{L}{188}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0204}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0204}{188}}%
\[
\begin{aligned}
&\frac{d^2a}{dt^2}+2brr_{,}+2cqq_{,}-a(r^2+r_{,}^2+q^2+q_{,}^2)=2\frac{\sigma}{a}-2\varepsilon aA\\
&a\frac{dr}{dt}-b\frac{dr_{,}}{dt}+2\frac{da}{dt}r-2\frac{db}{dt}r_{,}+apq+bp_{,}q_{,}-2cpq_{,}=0\\
&a\frac{dr_{,}}{dt}-b\frac{dr}{dt}+2\frac{da}{dt}r_{,}-2\frac{db}{dt}r+ap_{,}q_{,}+bpq-2cp_{,}q=0.
\end{aligned}
\]
Aus diesen Gleichungen erhält man die sechs übrigen durch cyclische Versetzung der Axen, oder auch durch beliebige Vertauschungen, wenn man nur dabei beachtet, dass durch Vertauschung zweier Axen nicht bloss die ihnen entsprechenden Grössen vertauscht werden, sondern zugleich die sechs Grössen \(p\), \(q\), \Wdots{3}, \(r_{,}\) ihr Zeichen ändern.

Man kann diesen Gleichungen eine für die weitere Untersuchung bequemere Form geben, wenn man statt der Grössen \(p, p_{,}\); \(q, q_{,}\); \(r, r_{,}\) ihre halben Summen und Differenzen
\[
\begin{gathered}
u=\frac{p+p_{,}}{2}\qquad v=\frac{q+q_{,}}{2}\qquad w=\frac{r+r_{,}}{2}\\[1ex]
u'=\frac{p-p_{,}}{2}\qquad v'=\frac{q-q_{,}}{2}\qquad w'=\frac{r-r_{,}}{2}
\end{gathered}
\]
als unbekannte Functionen einführt.

Dadurch wird das System von Gleichungen, welchen die zehn unbekannten Functionen der Zeit genügen müssen
\[
\left\{
\begin{array}{@{}l@{}}
\displaystyle(a-c)v^2+(a+c)v'^2+(a-b)w^2+(a+b)w'^2-\tfrac{1}{2}\frac{d^2a}{dt^2}=\varepsilon aA-\frac{\sigma}{a}\\[1ex]
\displaystyle(b-a)w^2+(b+a)w'^2+(b-c)u^2+(b+c)u'^2-\tfrac{1}{2}\frac{d^2b}{dt^2}=\varepsilon bB-\frac{\sigma}{b}\\[1ex]
\displaystyle(c-b)u^2+(c+b)u'^2+(c-a)v^2+(c+a)v'^2-\tfrac{1}{2}\frac{d^2c}{dt^2}=\varepsilon cC-\frac{\sigma}{c}\\[1ex]
\displaystyle(b-c)\frac{du}{dt}+2\frac{d(b-c)}{dt}u+(b+c-2a)vw+(b+c+2a)v'w'=0\\[1ex]
\displaystyle(b+c)\frac{du'}{dt}+2\frac{d(b+c)}{dt}u'+(b-c+2a)vw'+(b-c-2a)v'w=0\\[1ex]
\displaystyle(c-a)\frac{dv}{dt}+2\frac{d(c-a)}{dt}v+(c+a-2b)wu+(c+a+2b)w'u'=0\\[1ex]
\displaystyle(c+a)\frac{dv'}{dt}+2\frac{d(c+a)}{dt}v'+(c-a+2b)wu'+(c-a-2b)w'u=0\\[1ex]
\displaystyle(a-b)\frac{dw}{dt}+2\frac{d(a-b)}{dt}w+(a+b-2c)uv+(a+b+2c)u'v'=0\\[1ex]
\displaystyle(a+b)\frac{dw'}{dt}+2\frac{d(a+b)}{dt}w'+(a-b+2c)uv'+(a-b-2c)u'v=0\\[1ex]
\multicolumn{1}{c}{abc=a_0b_0c_0.}
\end{array}
\right.
\tag*{(\(\alpha\))}
\]
Die Werthe von \(A\), \(B\), \(C\) ergeben sich aus dem bekannten Ausdrucke für \(V\)%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0205}{X}{189}\WHead{R}{189}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0205}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0205}{189}}%
\[
V=H-A\xi^2-B\eta^2-C\zeta^2=\pi\int\limits_0^\infty\frac{ds}{\Delta}\left(1-\frac{\xi^2}{a^2+s}-\frac{\eta^2}{b^2+s}-\frac{\zeta^2}{c^2+s}\right),
\]
worin
\[
\Delta=\sqrt{\left(1+\frac{s}{a^2}\right)\left(1+\frac{s}{b^2}\right)\left(1+\frac{s}{c^2}\right)}.
\]

Nach ausgeführter Integration dieser Differentialgleichungen hat man noch, um die Functionen \(\alpha\), \(\beta\), \Wdots{3}, \(\gamma''\) zu bestimmen, die allgemeine Lösung \(\theta\), \(\theta'\), \(\theta''\) der Differentialgleichungen
\[
\frac{d\theta}{dt}=r\theta'-q\theta'',\qquad\frac{d\theta'}{dt}=-r\theta+p\theta'',\qquad\frac{d\theta''}{dt}=q\theta-p\theta'
\tag*{(\(\beta\))}
\]
zu suchen, --- von welchen, wie aus Art. 2, (3) hervorgeht, \(\alpha\), \(\alpha'\), \(\alpha''\); \(\beta\), \(\beta'\), \(\beta''\); \(\gamma\), \(\gamma'\), \(\gamma''\) die drei particularen Auflösungen sind, die für \(t=0\) die Werthe 1, 0, 0; 0, 1, 0; 0, 0, 1 annehmen, --- und zur Bestimmung der Functionen \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\) die allgemeine Lösung der simultanen Differentialgleichungen
\[
\frac{d\theta_{,}}{dt}=r_{,}\theta_{,}'-q_{,}\theta_{,}'',\qquad\frac{d\theta_{,}'}{dt}=-r_{,}\theta_{,}+p_{,}\theta_{,}'',\qquad\frac{d\theta_{,}''}{dt}=q_{,}\theta_{,}-p_{,}\theta_{,}'.
\tag*{(\(\gamma\))}
\]

\begin{center}
4.
\end{center}

Es fragt sich nun, welche Hülfsmittel für die Integration dieser Differentialgleichungen (\(\alpha\)), (\(\beta\)), (\(\gamma\)) die allgemeinen hydrodynamischen Principien darbieten, aus denen \textls{Dirichlet} sieben Intergrale\Sic{32} erster Ordnung der durch die Functionen \(l, m, \Wdots{3}, n''\) zu erfüllenden Differentialgleichungen (§. 1. (a)) schöpfte. Die aus ihnen fliessenden Gleichungen lassen sich mit Hülfe der oben für \(\xi'\), \(\eta'\), \(\zeta'\) gegebenen Ausdrücke leicht herleiten.

Der Satz von der Erhaltung der Flächen giebt
\[
\begin{aligned}
(b-c)^2u+(b+c)^2u'&=g=\alpha g^0+\beta h^0+\gamma k^0\\
(c-a)^2v+(c+a)^2v'&=h=\alpha'g^0+\beta'h^0+\gamma'k^0\\
(a-b)^2w+(a+b)^2w'&=k=\alpha''g^0+\beta''h^0+\gamma''k^0,
\end{aligned}
\tag*{(1)}
\]
worin die Constanten \(g^0\), \(h^0\), \(k^0\), die Anfangswerthe von \(g\), \(h\), \(k\), mit den Constanten \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}''\) in der Abhandlung von \textls{Dirichlet} übereinkommen; er liefert also das aus den sechs letzten Differentialgleichungen (\(\alpha\)) leicht zu bestätigende Resultat, dass \(\theta=g\), \(\theta'=h\), \(\theta''=k\) eine Lösung der Differentialgleichungen (\(\beta\)) ist.

Aus dem \textls{Helmholtz}'schen Princip der Erhaltung der Rotation folgen die Gleichungen%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0206}{X}{190}\WHead{L}{190}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0206}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0206}{190}}%
\[
\begin{aligned}
(b-c)^2u-(b+c)^2u' &= g_{,}=\alpha_{,}\,g_{,}^{0}+\beta_{,}\,h_{,}^{0}+\gamma_{,}\,k_{,}^{0}\\
(c-a)^2v-(c+a)^2v' &= h_{,}=\alpha_{,}'\,g_{,}^{0}+\beta_{,}'\,h_{,}^{0}+\gamma_{,}'\,k_{,}^{0}\\
(a-b)^2w-(a+b)^2w' &= k_{,}=\alpha_{,}''g_{,}^{0}+\beta_{,}''h_{,}^{0}+\gamma_{,}''k_{,}^{0},
\end{aligned}
\tag*{(2)}
\]
in welchen die Constanten \(g_{,}^{0}\), \(h_{,}^{0}\), \(k_{,}^{0}\) den Grössen \(BC\mathfrak{A}\), \(CA\mathfrak{B}\), \(AB\mathfrak{C}\) der genannten Abhandlung gleich sind.

Der Satz von der Erhaltung der lebendigen Kraft endlich giebt ein Integral erster Ordnung der Differentialgleichungen (\(\alpha\))
\[
\left\{
\begin{array}{l}
\tfrac{1}{2}\left(\left(\frac{da}{dt}\right)^2+\left(\frac{db}{dt}\right)^2+\left(\frac{dc}{dt}\right)^2\right)\\
+(b-c)^2u^2+(c-a)^2v^2+(a-b)^2w^2\\
+(b+c)^2u'^2+(c+a)^2v'^2+(a+b)^2w'^2
\end{array}
\right\}=2\,\varepsilon H+\text{const.}
\tag*{(I)}
\]

Aus den Gleichungen (1) und (2) folgen zunächst noch zwei Integrale der Gleichungen (\(\alpha\))
\begin{align*}
g^2+h^2+k^2 &= \text{const.}=\omega^2 \tag*{(II)}\\
g_{,}^2+h_{,}^2+k_{,}^2 &= \text{const.}=\omega_{,}^2. \tag*{(III)}
\end{align*}

Ferner lassen sich von den Gleichungen (\(\beta\)) zwei Integrale
\begin{align*}
\theta^2+\theta'^2+\theta''^2 &= \text{const.} \tag*{(IV)}\\
\theta g+\theta'h+\theta''k &= \text{const.} \tag*{(V)}
\end{align*}
angeben, wodurch ihre Integration \textit{allgemein} auf eine Quadratur zurückgeführt wird. Zur Aufstellung ihrer allgemeinen Lösung ist es jedoch, da sie linear und homogen sind, nur nöthig, noch zwei von der Lösung \(g\), \(h\), \(k\) verschiedene \textit{particulare} Lösungen zu suchen, für welchen Zweck man die willkürlichen Constanten in diesen beiden Integralgleichungen so wählen kann, dass sich die Rechnung vereinfacht. Giebt man beiden den Werth Null, so hat man
\[
\theta'h+\theta''k=-\,g\theta,
\tag*{(3)}
\]
und ferner erhält man, wenn man diese Gleichung quadrirt und dazu die Gleichung
\[
-\,\theta'^2-\theta''^2=\theta^2
\]
multiplicirt mit \(h^2+k^2\), addirt
\[
-\,(\theta'k-\theta''h)^2=\omega^2\theta^2,
\]
folglich
\[
\theta'k-\theta''h=\omega i\theta.
\tag*{(4)}
\]

Durch Auflösung dieser beiden linearen Gleichungen (3) und (4) findet sich%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0207}{X}{191}\WHead{R}{191}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0207}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0207}{191}}%
\begin{align*}
\theta' &= \frac{-\,gh+k\omega i}{h^2+k^2}\,\theta \tag*{(5)}\\
\theta'' &= \frac{-\,gk-h\omega i}{h^2+k^2}\,\theta \tag*{(6)}
\end{align*}
und durch Einsetzung dieser Werthe in die erste der Gleichungen (\(\beta\))
\[
\frac{1}{\theta}\,\frac{d\theta}{dt}=\frac{-\,g\,\frac{dg}{dt}}{h^2+k^2}+\frac{rk+qh}{h^2+k^2}\,\omega i
\]
\[
\log\theta=\tfrac{1}{2}\log(h^2+k^2)+\omega i\int\frac{qh+rk}{h^2+k^2}\,dt+\text{const.}
\tag*{(7)}
\]

Aus dieser in (5), (6) und (7) enthaltenen Lösung der Differentialgleichungen (\(\beta\)) erhält man eine dritte, indem man für \(\sqrt{-1}\) überall \(-\sqrt{-1}\) setzt, und es ist dann leicht aus den gefundenen drei particularen Lösungen die Ausdrücke für die Functionen \(\alpha, \beta, \Wdots{3}, \gamma''\) zu bilden.

Die geometrische Bedeutung jeder reellen Lösung der Differentialgleichungen (\(\beta\)) besteht darin, dass sie, mit einem geeigneten constanten Factor multiplicirt, die Cosinus der Winkel ausdrückt, welche die Axen der \(\xi\), \(\eta\), \(\zeta\) zur Zeit \(t\) mit einer festen Linie machen. Diese feste Linie wird für die erste der drei eben gefundenen Lösungen durch die Normale auf der unveränderlichen Ebene der ganzen bewegten Masse gebildet, für den reellen und den imaginären Bestandtheil der beiden andern durch zwei in dieser Ebene enthaltene und auf einander senkrechte Linien. Die Cosinus der Winkel zwischen den Axen und jener Normalen sind demnach \(\frac{g}{\omega}\), \(\frac{h}{\omega}\), \(\frac{k}{\omega}\); die Lage der Axen gegen diese Normale ergiebt sich also nach Auflösung der Gleichungen (\(\alpha\)) ohne weitere Integration und zur vollständigen Bestimmung ihrer Lage genügt eine einzige Quadratur, z. B. die Integration \(\displaystyle\omega\int\limits_{0}^{t}\frac{qh+rk}{h^2+k^2}\,dt\), welche die Drehung der durch die Normale und die Axe der \(\xi\) gehenden Ebene um die Normale giebt.

Ganz Aehnliches gilt von den Differentialgleichungen (\(\gamma\)). Man kann auf demselben Wege aus den beiden Integralen
\begin{align*}
\theta_{,}^2+\theta_{,}'^2+\theta_{,}''^2 &= \text{const.} \tag*{(VI)}\\
\theta_{,}g_{,}+\theta_{,}'h_{,}+\theta_{,}''k_{,} &= \text{const.} \tag*{(VII)}
\end{align*}
ihre allgemeine Lösung und folglich auch die Werthe der Grössen \(\alpha_{,}, \beta_{,}, \Wdots{3}, \gamma_{,}''\) zur Zeit \(t\) ableiten, und es wird dabei nur eine Quadratur erforderlich sein. Es ergiebt sich dann schliesslich der Ort eines%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0208}{X}{192}\WHead{L}{192}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0208}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0208}{192}}%
beliebigen Flüssigkeitstheilchens zur Zeit \(t\) aus den oben (Art. 1, (1) und (4)) für die Grössen \(x\), \(y\), \(z\) und die Functionen \(l, m, \Wdots{3}, n''\) gegebenen Ausdrücken.

\begin{center}
5.
\end{center}

Wir wollen uns jetzt Rechenschaft darüber geben, was durch die Zurückführung der Differentialgleichungen zwischen den Functionen \(l, m, \Wdots{3}, n''\) (der Differentialgleichungen (a) §. 1 bei \textls{Dirichlet}) auf unsere Differentialgleichungen für das Geschäft der Integration gewonnen ist. Das System der Differentialgleichungen (a) ist von der sechszehnten Ordnung, und man kennt von denselben sieben Integrale erster Ordnung, wodurch es auf ein System der neunten Ordnung zurückgeführt wird. Das System (\(\alpha\)) ist nur von der zehnten Ordnung, und man kennt von demselben noch drei Integrale erster Ordnung. Durch die hier bewirkte Umformung jener Differentialgleichungen ist also die Ordnung des noch zu integrirenden Systems von Differentialgleichungen um zwei Einheiten erniedrigt, und man hat statt dessen nur schliesslich noch zwei Quadraturen auszuführen. Diese Umformung leistet also dasselbe, wie die Auffindung von zwei Integralen erster Ordnung.

Wir bemerken indess ausdrücklich, dass hierdurch unsere Form der Differentialgleichungen nur für die Integration und die wirkliche Bestimmung der Bewegung einen Vorzug erhält. Für die allgemeinsten Untersuchungen über diese Bewegung ist dagegen diese Form der Differentialgleichungen weniger geeignet, nicht bloss, weil ihre Herleitung weniger einfach ist, sondern auch deshalb, weil der Fall der Gleichheit zweier Axen eine besondere Betrachtung erfordert. Bei Gleichheit zweier Axen tritt nämlich der besondere Umstand ein, dass die ihnen zu gebende Lage durch die Gestalt der flüssigen Masse nicht völlig bestimmt ist; sie hängt dann im Allgemeinen auch von der augenblicklichen Bewegung ab und bleibt nur dann willkürlich, wenn diese Bewegung so beschaffen ist, dass die Axen fortwährend einander gleich bleiben. Die Untersuchung dieses Falles ist zwar immer leicht und bedarf daher keiner weiteren Ausführung, kann aber in speciellen Fällen noch wieder besondere Formen annehmen, und die allgemeinen Untersuchungen, wie z. B. der allgemeine Nachweis der Möglichkeit der Bewegung (§. 2 bei \textls{Dirichlet}), würden daher wegen der Menge von besonders zu behandelnden Fällen ziemlich weitläufig werden.

Ehe wir zur Behandlung von speciellen Fällen schreiten, in welchen sich die Differentialgleichungen (\(\alpha\)) integriren lassen, ist es zweckmässig, zu bemerken, dass in einer Lösung dieser Differentialgleichungen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0209}{X}{193}\WHead{R}{193}{über die Beweguug eines flüssigen gleichartigen Ellipsoides.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{13}}%
\Folio{R-0209}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0209}{193}}%
wie unmittelbar aus der Form dieser Gleichungen hervorgeht, jede Zeichenänderung der Functionen \(u, v, \Wdots{3}, w'\) zulässig ist, bei welcher \(uvw\), \(uv'w'\), \(u'vw'\), \(u'v'w\) ungeändert bleiben. Es können also erstens die Zeichen der Functionen \(u'\), \(v'\), \(w'\) gleichzeitig geändert werden, und dadurch werden die Grössen \(\alpha, \beta, \Wdots{3}, \gamma''\) mit den Grössen \(\alpha_{,}, \beta_{,}, \Wdots{3}, \gamma_{,}''\), also in dem System der Grössen \(l, m, \Wdots{3}, n''\) die Horizontalreihen mit den Verticalreihen vertauscht. Zweitens können gleichzeitig zwei der Grössenpaare \(u, u'\); \(v, v'\); \(w, w'\) mit den entgegengesetzten Zeichen versehen werden, und diese Aenderung lässt sich auf eine Aenderung in dem Zeichen einer Coordinatenaxe zurückführen, wobei die Bewegung in eine ihr symmetrisch gleiche übergeht. In dieser Bemerkung ist der von \textls{Dedekind} gefundene Reciprocitätssatz enthalten.

\begin{center}
6.
\end{center}

Wir wollen nun den Fall untersuchen, in welchem eins der Grössenpaare \(u, u'\); \(v, v'\); \(w, w'\) fortwährend gleich Null ist, also z. B. \(u=u'=0\); die geometrische Bedeutung dieser Voraussetzung ist diese, dass die Hauptaxe stets in der unveränderlichen Ebene der ganzen bewegten Masse liegt und die augenblickliche Rotationsaxe auf dieser Hauptaxe senkrecht steht.

Aus den sechs letzten Differentialgleichungen (\(\alpha\)) folgt sogleich, dass in diesem Falle die Grössen
\[
(c-a)^2v,\ (c+a)^2v',\ (a-b)^2w,\ (a+b)^2w'
\tag*{(\(\mu\))}
\]
constant sind und die Gleichungen
\[
\begin{aligned}
(b+c-2a)\,vw+(b+c+2a)\,v'w' &= 0\\
(b-c+2a)\,vw'+(b-c-2a)\,v'w &= 0
\end{aligned}
\tag*{(\(\nu\))}
\]
stattfinden müssen.

Bei der weiteren Untersuchung ist zu unterscheiden, ob noch ein zweites der drei Grössenpaare Null ist oder nicht, und wir können im Allgemeinen nur noch bemerken, dass in Folge der Gleichungen (\(\mu\)) die Grössen \(h\), \(k\), \(h_{,}\), \(k_{,}\) constant sind und folglich auch die Winkel zwischen den Hauptaxen und der unveränderlichen Ebene der ganzen bewegten Masse, und dass dann ferner aus den Differentialgleichungen (\(\beta\)) und (\(\gamma\)) die Verhältnissgleichungen
\[
\begin{aligned}
g:h:k &= p:q:r\\
g_{,}:h_{,}:k_{,} &= p_{,}:q_{,}:r_{,}
\end{aligned}
\]
folgen, wodurch die Lösungen dieser Gleichungen sich vereinfachen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0210}{X}{194}\WHead{L}{194}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0210}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0210}{194}}%
\textit{\textls{Erster Fall.} Nur eins der drei Grössenpaare \(u, u'\); \(v, v'\); \(w, w'\) ist gleich Null.}

Wenn weder zugleich \(v\) und \(v'\), noch zugleich \(w\) und \(w'\) Null sind, folgt aus den Gleichungen \((\mu)\) und \((\nu)\)
\[
\begin{aligned}
&\frac{v'^{2}}{v^{2}}=\frac{(2a-b-c)\,(2a+b-c)}{(2a+b+c)\,(2a-b+c)}=\left(\frac{a-c}{a+c}\right)^{4}\text{const.}\\
&\frac{w'^{2}}{w^{2}}=\frac{(2a-b-c)\,(2a-b+c)}{(2a+b+c)\,(2a+b-c)}=\left(\frac{a-b}{a+b}\right)^{4}\text{const.},
\end{aligned}
\tag*{(1)}
\]
woraus sich mit Hinzuziehung von
\[
abc=\text{const.}
\]
ergiebt, dass \(a\), \(b\), \(c\) und folglich auch \(v\), \(v'\), \(w\), \(w'\) constant sind.

Setzen wir nun
\[
\begin{aligned}
&\frac{v^{2}}{(2a+b+c)\,(2a-b+c)}=\frac{v'^{2}}{(2a-b-c)\,(2a+b-c)}=S\\
&\frac{w^{2}}{(2a+b+c)\,(2a+b-c)}=\frac{w'^{2}}{(2a-b-c)\,(2a-b+c)}=T,
\end{aligned}
\tag*{(2)}
\]
so erhalten wir aus den drei ersten Differentialgleichungen \((\alpha)\) die drei Gleichungen
\[
(4a^{2}-b^{2}-3c^{2})\,S+(4a^{2}-3b^{2}-c^{2})\,T=\frac{\varepsilon A}{2}-\frac{\sigma}{2a^{2}}
\tag*{(3)}
\]
\[
\left\{
\begin{aligned}
(b^{2}-c^{2})\,T&=\frac{\varepsilon B}{2}-\frac{\sigma}{2b^{2}}\\
(c^{2}-b^{2})\,S&=\frac{\varepsilon C}{2}-\frac{\sigma}{2c^{2}}.
\end{aligned}
\right.
\tag*{(4)}
\]
Um hieraus die Werthe von \(S\), \(T\) und \(\sigma\) abzuleiten, bilde man aus den Gleichungen (4) die Gleichungen
\[
b^{2}T+c^{2}S=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(b^{2}+s)\,(c^{2}+s)}
\]
\[
T+S=\frac{\sigma}{2b^{2}c^{2}}-\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{ds}{\Delta\,(b^{2}+s)\,(c^{2}+s)},
\]
und substituire diese Werthe in der Gleichung (3)
\[
(4a^{2}-b^{2}-c^{2})\,(T+S)-2\,(b^{2}T+c^{2}S)=\frac{\varepsilon A}{2}-\frac{\sigma}{2a^{2}},
\]
wodurch man
\[
\frac{D\sigma}{2a^{2}b^{2}c^{2}}=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{ds}{\Delta}\left(\frac{2s+4a^{2}-b^{2}-c^{2}}{(b^{2}+s)\,(c^{2}+s)}+\frac{1}{a^{2}+s}\right)
\tag*{(5)}
\]
erhält, wenn zur Abkürzung
\[
4a^{4}-a^{2}\,(b^{2}+c^{2})+b^{2}c^{2}=D
\tag*{(6)}
\]
gesetzt wird.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0211}{X}{195}\WHead{R}{195}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}\WSig{}{13*}}%
\Folio{R-0211}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0211}{195}}%
Durch Einsetzung des Werthes von \(\sigma\) in die Gleichungen (4) findet sich dann
\[
\frac{b^{2}-c^{2}}{b^{2}-a^{2}}\,DS=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(b^{2}+s)}\left(\frac{4a^{2}-c^{2}+b^{2}}{c^{2}+s}-\frac{b^{2}}{a^{2}+s}\right)
\tag*{(7)}
\]
\[
\frac{c^{2}-b^{2}}{c^{2}-a^{2}}\,DT=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(c^{2}+s)}\left(\frac{4a^{2}-b^{2}+c^{2}}{b^{2}+s}-\frac{c^{2}}{a^{2}+s}\right).
\tag*{(8)}
\]

Es bleibt nun noch zu untersuchen, welchen Bedingungen \(a\), \(b\), \(c\) genügen müssen, damit sich aus den Gleichungen (7) und (8) und den Gleichungen (2) für \(v\), \(v'\), \(w\), \(w'\) reelle Werthe ergeben.

Damit \(\left(\frac{v'}{v}\right)^{2}\) und \(\left(\frac{w'}{w}\right)^{2}\) nicht negativ werden, ist es nothwendig und hinreichend, dass die Grösse
\[
(4a^{2}-(b+c)^{2})\,(4a^{2}-(b-c)^{2})\geqq 0
\]
sei. Es muss also \(a^{2}\) entweder \(\geqq\left(\frac{b+c}{2}\right)^{2}\) oder \(\leqq\left(\frac{b-c}{2}\right)^{2}\) sein.

Wenn \(a\geqq\frac{b+c}{2}\), müssen die Grössen \(S\) und \(T\) beide \(\geqq 0\) sein, damit die Gleichungen (2) für \(v\), \(v'\), \(w\), \(w'\) reelle Werthe liefern. Man kann nun aber leicht zeigen, dass, wenn \(a\geqq\frac{b+c}{2}\), \(D\) und die beiden Integrale auf der rechten Seite der Gleichungen (7) und (8) immer positiv sind. Man hat dazu nur nöthig, \(D\) in die Form zu setzen
\[
a^{2}\,(4a^{2}-(b+c)^{2})+bc\,(2a^{2}+bc)
\]
und das in (7) enthaltene Integral in die Form
\[
\frac{\varepsilon\pi}{2a^{2}b^{2}c^{2}}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta^{3}}\,((4a^{2}-c^{2})\,s+a^{2}\,(4a^{2}+b^{2}-c^{2})-b^{2}c^{2}),
\]
und dann zu bemerken, dass aus \(a\geqq\frac{b+c}{2}\) die folgenden Ungleichheiten fliessen: \(4a^{2}-(b+c)^{2}\geqq 0\), \(4a^{2}-c^{2}>0\), ferner
\[
4a^{2}+b^{2}-c^{2}\geqq(b+c)^{2}+b^{2}-c^{2}=2b\,(b+c),
\]
und folglich
\[
a^{2}\,(4a^{2}+b^{2}-c^{2})\geqq 2b\,(b+c)\,a^{2}\geqq\tfrac{1}{2}\,b\,(b+c)^{3}>b^{2}c^{2}.
\]
Aus diesen Ungleichheiten folgt, dass sowohl \(D\), als das betrachtete Integral nur positive Bestandtheile hat, und dasselbe gilt auch von dem Integral auf der rechten Seite der Gleichung (8), welches aus diesem durch Vertauschung von \(b\) und \(c\) erhalten wird. Lassen wir%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0212}{X}{196}\WHead{L}{196}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0212}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0212}{196}}%
nun \(a\) die Werthe von \(\frac{b+c}{2}\) bis \(\infty\) durchlaufen, so wird, wenn \(b>c\), \(T\) immer positiv bleiben, \(S\) aber nur so lange \(a<b\). Die Bedingungen für diesen Fall sind also, wenn \(b\) die grössere der beiden Axen \(b\) und \(c\) bezeichnet,
\[
\frac{b+c}{2}\leqq a\leqq b.
\tag*{(I)}
\]

Für die Untersuchung des zweiten Falles, wenn \(a^{2}\leqq\left(\frac{b-c}{2}\right)^{2}\), wollen wir annehmen, dass \(b\) die grössere der beiden Axen \(b\) und \(c\) sei, so dass \(a\leqq\frac{b-c}{2}\). Es muss dann, damit \(v\), \(v'\), \(w\), \(w'\) reell werden, \(S\leqq 0\) und \(T\geqq 0\) sein. Da aus den Ungleichheiten
\[
b^{2}\geqq(2a+c)^{2}>4a^{2}+c^{2}
\]
hervorgeht, dass das Integral auf der rechten Seite der Gleichung (8) in unserm Falle stets negativ ist, so wird die letztere Bedingung \(T\geqq 0\) nur erfüllt werden, wenn \(D\,(c^{2}-a^{2})\geqq 0\), also \(c^{2}\) entweder \(<\frac{a^{2}\,(b^{2}-4a^{2})}{b^{2}-a^{2}}\), oder \(\geqq a^{2}\) ist. Dieser Fall spaltet sich also wieder in zwei Fälle, und diese sind, da \(\frac{a^{2}\,(b^{2}-4a^{2})}{b^{2}-a^{2}}<a^{2}\), durch einen endlichen Zwischenraum getrennt, so dass von einem zum andern kein stetiger Uebergang stattfindet. Da das Integral in der Gleichung (7), so lange \(c^{2}\leqq a^{2}\) ist, wegen der beiden Ungleichheiten \(c^{2}+s\leqq a^{2}+s\), \(4a^{2}-c^{2}+b^{2}>b^{2}\) nur positiv sein kann, so reduciren sich die zu erfüllenden Bedingungen im ersten dieser Fälle auf \(a\leqq\frac{b-c}{2}\) oder
\[
c\leqq b-2a\quad\text{und}\quad c^{2}<\frac{a^{2}\,(b^{2}-4a^{2})}{b^{2}-a^{2}}
\tag*{(II)}
\]
und im zweiten auf
\[
a\leqq\frac{b-c}{2}\quad\text{und}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(b^{2}+s)}\left(\frac{4a^{2}-c^{2}+b^{2}}{c^{2}+s}-\frac{b^{2}}{a^{2}+s}\right)\leqq 0.
\tag*{(III)}
\]
Es ist leicht zu sehen, dass das Integral auf der linken Seite der letzten Ungleichheit, wenn \(a\) die Werthe von 0 bis \(c\) durchläuft, negativ bleibt, so lange \(a\leqq\frac{c}{2}\) ist, während es für \(a=c\) einen positiven Werth annimmt; die genaue Bestimmung der Grenzen aber, innerhalb deren diese Ungleichheit erfüllt ist, hängt, wie man sieht, von der Auflösung einer transcendenten Gleichung ab.

In Bezug auf das Zeichen von \(\sigma\), welches bekanntlich entscheidet, ob die Bewegung ohne äussern Druck möglich ist, können wir bemerken, dass sich der oben gefundene Werth dieser Grösse in die Form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0213}{X}{197}\WHead{R}{197}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0213}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0213}{197}}%
\[
\frac{\varepsilon\pi}{D}\int\limits_{0}^{\infty}\frac{3s^{2}+6a^{2}s+D}{\Delta^{3}}\,ds
\]
setzen lässt, und also in den Fällen I und III, wo \(D>0\), jedenfalls positiv ist, für einen negativen Werth von \(D\) aber, wenigstens so lange dieser Werth absolut genommen unter einer gewissen Grenze liegt, negativ wird.

\begin{center}
7.
\end{center}

\textit{\textls{Zweiter Fall.} Zwei der Grössenpaare \(u, u'\); \(v, v'\); \(w, w'\) sind gleich Null.}

Wir haben nun noch den Fall zu behandeln, wenn zwei der Grössenpaare \(u\), \(u'\); \(v\), \(v'\); \(w\), \(w'\) fortwährend Null sind, und also nur um eine Hauptaxe eine Rotation stattfindet.

Wenn ausser \(u\) und \(u'\) auch \(v\) und \(v'\) fortwährend Null sind, so reduciren sich die Gleichungen \((\mu)\) und \((\nu)\) auf
\[
(a-b)^{2}w=\text{const.}=\tau\qquad\qquad(a+b)^{2}w'=\text{const.}=\tau'
\]
und die ersten drei Differentialgleichungen \((\alpha)\) liefern daher die Gleichungen
\[
\begin{aligned}
\frac{\tau^{2}}{(a-b)^{3}}+\frac{\tau'^{2}}{(a+b)^{3}}-\tfrac{1}{2}\,\frac{d^{2}a}{dt^{2}}&=\varepsilon aA-\frac{\sigma}{a}\\
\frac{\tau^{2}}{(b-a)^{3}}+\frac{\tau'^{2}}{(b+a)^{3}}-\tfrac{1}{2}\,\frac{d^{2}b}{dt^{2}}&=\varepsilon bB-\frac{\sigma}{b}\\
-\tfrac{1}{2}\,\frac{d^{2}c}{dt^{2}}&=\varepsilon cC-\frac{\sigma}{c},
\end{aligned}
\tag*{(1)}
\]
welche verbunden mit
\[
abc=a_{0}b_{0}c_{0}
\]
die Grössen \(a\), \(b\), \(c\) und \(\sigma\) als Functionen der Zeit bestimmen. Das Princip der Erhaltung der lebendigen Kraft giebt für diese Differentialgleichungen das Integral erster Ordnung
\[
\tfrac{1}{2}\left(\left(\frac{da}{dt}\right)^{2}+\left(\frac{db}{dt}\right)^{2}+\left(\frac{dc}{dt}\right)^{2}\right)+\frac{\tau^{2}}{(a-b)^{2}}+\frac{\tau'^{2}}{(a+b)^{2}}=2\varepsilon H+\text{const.},
\tag*{(2)}
\]
woraus unmittelbar hervorgeht, dass wenn \(\tau\) nicht Null ist, die Hauptaxen \(a\) und \(b\) nie einander gleich werden können.

Ausser den schon von \textls{Mac Laurin} und \textls{Dirichlet} untersuchten Fällen, wenn \(a=b\), lässt noch der Fall, wenn die Grössen \(a\), \(b\), \(c\) constant sind, eine Bestimmung der Bewegung in geschlossenen Ausdrücken zu. In diesem Falle erhält man aus (1) durch Elimination von \(\sigma\) die beiden Gleichungen%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0214}{X}{198}\WHead{L}{198}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0214}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0214}{198}}%
\[
\begin{gathered}
\frac{\tau'^2}{(b+a)^3}+\frac{\tau^2}{(b-a)^3}=\frac{\varepsilon\pi}{b}\int\limits_0^\infty\frac{ds}{\Delta}\,\frac{(b^2-c^2)s}{(b^2+s)(c^2+s)}=K\\[1ex]
\frac{\tau'^2}{(b+a)^3}-\frac{\tau^2}{(b-a)^3}=\frac{\varepsilon\pi}{a}\int\limits_0^\infty\frac{ds}{\Delta}\,\frac{(a^2-c^2)s}{(a^2+s)(c^2+s)}=L,
\end{gathered}
\tag*{(3)}
\]

\noindent worin die Integrale auf der rechten Seite durch \(K\) und \(L\) bezeichnet werden mögen; sie lassen sich auch in die Form setzen
\[
w'^2=\frac{\tau'^2}{(b+a)^4}=\frac{\varepsilon\pi}{2}\int\limits_0^\infty\frac{ds}{\Delta}\left(\frac{s+ab}{(a^2+s)(b^2+s)}-\frac{c^2}{ab(c^2+s)}\right)
\tag*{(4)}
\]
\[
w^2=\frac{\tau^2}{(b-a)^4}=\frac{\varepsilon\pi}{2}\int\limits_0^\infty\frac{ds}{\Delta}\left(\frac{s-ab}{(a^2+s)(b^2+s)}+\frac{c^2}{ab(c^2+s)}\right).
\tag*{(5)}
\]

Nehmen wir an, dass \(b\), wie in den früher betrachteten Fällen, die grössere der beiden Axen \(a\) und \(b\) bezeichne, so liefern diese beiden Gleichungen dann und auch nur dann für \(\tau^2\) und \(\tau'^2\) positive Werthe, wenn \(K\) positiv und abgesehen vom Zeichen grösser als \(L\) ist; und es ist klar, dass die erste Bedingung erfüllt ist, so lange \(c<b\). Der zweiten Bedingung wird genügt, wenn \(c=a\), also \(L=0\) ist, und folglich auch, da \(K\) und \(L\) sich mit \(c\) stetig ändern, innerhalb eines endlichen Gebiets zu beiden Seiten dieses Werthes. Dieses erstreckt sich aber nicht bis zu den Werthen \(b\) und 0; denn für \(c=b\) würde \(\tau'^2\) negativ werden, für ein unendlich kleines \(c\) aber \(\tau^2\), da dann
\[
\frac{K}{c}=\varepsilon\pi\int\limits_0^\infty\frac{ds}{s^{\frac{1}{2}}(1+s)^{\frac{3}{2}}(1+\frac{b^2}{a^2}s)^{\frac{1}{2}}},\qquad
\frac{L}{c}=\varepsilon\pi\int\limits_0^\infty\frac{ds}{s^{\frac{1}{2}}(1+s)^{\frac{3}{2}}(1+\frac{a^2}{b^2}s)^{\frac{1}{2}}}
\]

\noindent und folglich \(L>K\) wird. Wächst \(b\), während \(a\) und \(c\) endlich bleiben, in's Unendliche, so kann \(L\) nur dann kleiner als \(K\) bleiben, wenn zugleich \(a^2-c^2\) in's Unendliche abnimmt; beide Grenzen für \(c\) sind also dann nur unendlich wenig von \(a\) verschieden. Wenn dagegen \(b\) seiner unteren Grenze \(a\) unendlich nahe kommt, so convergirt die obere Grenze für \(c\), wo \(\tau'^2=0\) wird, gegen \(a\), die untere Grenze aber gegen einen Werth, für welchen das Integral auf der rechten Seite von (5) verschwindet. Zur Bestimmung dieses Werthes erhält man, wenn man \(\frac{c}{a}=\sin\psi\) setzt, die Gleichung
\[
(-5+2\cos 2\psi+\cos 4\psi)(\pi-2\psi)+10\sin 2\psi+2\sin 4\psi=0,
\]

\noindent und diese hat zwischen \(\psi=0\) und \(\psi=\frac{\pi}{2}\) nur eine Wurzel, welche%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0215}{X}{199}\WHead{R}{199}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0215}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0215}{199}}%
\[
\frac{c}{a}=0{,}303327\Wdots{2}
\]

\noindent giebt. Für \(b=a\) kann freilich \(c\) jeden Werth zwischen 0 und \(b\) annehmen, da dann \(\tau^2\) wegen des Factors \(b-a\) immer Null wird. Man erhält dann den von \textls{Mac Laurin} untersuchten Fall, während sich für \(w^2=w'^2\) die beiden von \textls{Jacobi} und \textls{Dedekind} gefundenen Fälle ergeben.

Der eben behandelte Fall fällt für \(b=a\) mit dem Falle (I) des vorigen Artikels zusammen und, wenn
\[
\frac{w^2}{(b+c+2a)(b-c+2a)}=\frac{w'^2}{(b+c-2a)(b-c-2a)},
\]

\noindent mit dem Falle (III). Von den bisher gefundenen vier Fällen, in denen das flüssige Ellipsoid während der Bewegung seine Form nicht ändert, hängen also diese drei Fälle stetig unter einander zusammen, während der Fall (II) isolirt bleibt.

\begin{center}8.\end{center}

Die Untersuchung, ob ausser diesen vier Fällen noch andere vorhanden sind, in denen die Hauptaxen während der Bewegung constant bleiben, führt auf eine ziemlich weitläufige Rechnung, welche wir nur kurz andeuten wollen, da sie nur ein negatives Resultat liefert.

Aus der Voraussetzung, dass \(a\), \(b\), \(c\) constant sind, kann man zunächst leicht folgern, dass \(\sigma\) constant ist, indem man die drei ersten Differentialgleichungen \((\alpha)\), multiplicirt mit \(a\), \(b\), \(c\), zu einander addirt und dann die Integralgleichung I, Art. 4, also den Satz von der Erhaltung der lebendigen Kraft, benutzt.

Durch Differentiation dieser drei Gleichungen erhält man dann ferner, wenn man die Werthe von \(\frac{du}{dt}\), \(\frac{du'}{dt}\), \Wdots{3}, \(\frac{dw'}{dt}\) aus den sechs letzten Differentialgleichungen \((\alpha)\) einsetzt, die drei Gleichungen
\[
\begin{aligned}
&(b-c)u(vw-v'w')+(b+c)u'(v'w-vw')=0\\
&(c-a)v(wu-w'u')+(c+a)v'(w'u-wu')=0\\
&(a-b)w(uv-u'v')+(a+b)w'(u'v-uv')=0,
\end{aligned}
\tag*{(1)}
\]

\noindent von denen eine eine Folge der übrigen ist.

I. Wenn nun keine von den sechs Grössen \(u\), \(u'\), \Wdots{3}, \(w'\) Null ist, folgt aus diesen Gleichungen die Gleichheit der folgenden drei Grössenpaare, deren Werthe wir durch \(2a'\), \(2b'\), \(2c'\) bezeichnen wollen:
\[
\begin{aligned}
&(a-c)\frac{v}{v'}+(a+c)\frac{v'}{v}=(a-b)\frac{w}{w'}+(a+b)\frac{w'}{w}=2a'\\
&(b-a)\frac{w}{w'}+(b+a)\frac{w'}{w}=(b-c)\frac{u}{u'}+(b+c)\frac{u'}{u}=2b'\\
&(c-b)\frac{u}{u'}+(c+b)\frac{u'}{u}=(c-a)\frac{v}{v'}+(c+a)\frac{v'}{v}=2c'.
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0216}{X}{200}\WHead{L}{200}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0216}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0216}{200}}%
\noindent Es ergiebt sich dann \(a'^2-b'^2=a^2-b^2\), \(b'^2-c'^2=b^2-c^2\), so dass wir
\[
aa-a'a'=bb-b'b'=cc-c'c'=\theta
\]

\noindent setzen können, und aus den drei ersten Differentialgleichungen \((\alpha)\)
\[
2\pi a'=\text{const.},\qquad 2\chi b'=\text{const.},\qquad 2\varrho c'=\text{const.},
\]

\noindent wenn wir \(vv'+ww'\), \(ww'+uu'\), \(uu'+vv'\) zur Abkürzung durch \(\pi\), \(\chi\), \(\varrho\) bezeichnen. Aus diesen Gleichungen und der aus den Integralgleichungen II und III leicht herzuleitenden Gleichung
\[
\begin{gathered}
(a^2-b^2)(a^2-c^2)\pi+(b^2-a^2)(b^2-c^2)\chi+(c^2-a^2)(c^2-b^2)\varrho\\
=\tfrac{1}{4}(\omega^2-\omega_{,}^2)
\end{gathered}
\]

\noindent folgt, wenn nicht \(a=b=c\), dass \(\theta\) und folglich \(u\), \(u'\), \Wdots{3}, \(w'\) constant sein müssen. Es ergiebt sich aber leicht, dass dann die sechs letzten Differentialgleichungen \((\alpha)\) nicht erfüllt werden können; und hierdurch ist, wenn nicht alle drei Axen einander gleich sind, die Unzulässigkeit der Annahme, dass \(u\), \(u'\), \Wdots{3}, \(w'\) sämmtlich von Null verschieden sind, erwiesen.

Die Annahme \(a=b=c\) würde auf den Fall einer ruhenden Kugel führen; \(u'\), \(v'\), \(w'\) ergeben sich \(=0\), \(u\), \(v\), \(w\) aber bleiben ganz willkürlich, was davon herrührt, dass die Lage der Axen in jedem Augenblicke willkürlich geändert werden kann.

II. Es bleibt also nur die Annahme übrig, dass eine der Grössen \(u\), \(u'\), \Wdots{3}, \(w'\) Null ist, und diese zieht, wie wir gleich sehen werden, immer die früher untersuchte Voraussetzung nach sich, dass eins der drei Grössenpaare \(u\), \(u'\); \(v\), \(v'\); \(w\), \(w'\) verschwinde.

1. Wenn eine der Grössen \(u'\), \(v'\), \(w'\), z. B. \(u'=0\) ist, folgen aus (1) die Gleichungen
\[
(b-c)uvw=0,\qquad (b-c)uv'w'=0
\]

\noindent und diese lassen nur eine von den folgenden Annahmen zu: erstens die früher untersuchte Voraussetzung, zweitens \(b=c\), drittens \(v=0\) und \(w'=0\) oder \(v'=0\) und \(w=0\), was nicht wesentlich verschieden ist.

Wenn \(b=c\), bleibt \(u\) ganz willkürlich und kann also auch \(=0\) gesetzt werden, wodurch der früher untersuchte Fall eintritt.

Wenn \(v=0\) und \(w'=0\), erhält man aus den Differentialgleichungen \((\alpha)\)
\[
(b-c-2a)uv'w=0,\ (c+a-2b)uv'w=0,\ (a-b+2c)uv'w=0,
\]

\noindent und, wenn man die erste dieser Gleichungen zur zweiten addirt,
\[
-(a+b)uv'w=0;
\]

\noindent es muss also ausser den Grössen \(u'\), \(v\), \(w'\) noch eine der Grössen \(u\), \(v'\), \(w\) Null sein, wodurch wieder der früher untersuchte Fall eintritt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0217}{X}{201}\WHead{R}{201}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0217}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0217}{201}}%
2. Wenn endlich eine der Grössen \(u\), \(v\), \(w\), z. B. \(u=0\) ist, folgt aus den Gleichungen (1)
\[
u'v'w=0,\qquad u'vw'=0
\]

\noindent und diese Gleichungen führen entweder zu unserer früheren Voraussetzung, oder zu der Annahme, \(u=v'=w'=0\), welche von der eben untersuchten \(u'=v=w'=0\) nicht wesentlich verschieden ist, oder endlich zu der Annahme \(u=v=w=0\). Unter dieser Voraussetzung aber geben die Differentialgleichungen \((\alpha)\) \(v'w'=w'u'=u'v'=0\), und es müssen also noch zwei von den Grössen \(u'\), \(v'\), \(w'\) Null sein, was wieder den früher behandelten Fall liefert.

Es hat sich also ergeben, dass mit der Beständigkeit der Gestalt nothwendig eine Beständigkeit des Bewegungszustandes verbunden ist d. h., dass allemal, wenn die flüssige Masse fortwährend denselben Körper bildet, auch die relative Bewegung aller Theile dieses Körpers immerfort dieselbe bleibt. Die absolute Bewegung im Raume kann man sich in diesem Falle aus zwei einfacheren zusammengesetzt denken, indem man sich zuerst der flüssigen Masse eine innere Bewegung ertheilt denkt, bei welcher sich die Flüssigkeitstheilchen in ähnlichen, parallelen und auf einem Hauptschnitte senkrechten Ellipsen bewegen, und dann dem ganzen System eine gleichförmige Rotation um eine in diesem Hauptschnitte liegende Axe. Wenn dieser Hauptschnitt, wie oben angenommen, senkrecht zur Hauptaxe \(a\) ist, so sind die Cosinus der Winkel zwischen der Umdrehungsaxe und den Hauptaxen 0, \(\frac{h}{\omega}\), \(\frac{k}{\omega}\) und die Umdrehungszeit \(\frac{2\pi}{\sqrt{q^2+r^2}}\). Ferner sind 0, \(b\,\frac{h_{,}}{\omega_{,}}\), \(c\,\frac{k_{,}}{\omega_{,}}\) die auf die Hauptaxen bezogenen Coordinaten des Endpunkts der augenblicklichen Rotationsaxe, und bei der innern Bewegung sind die elliptischen Bahnen der Flüssigkeitstheilchen der in diesem Punkte an das Ellipsoid gelegten Tangentialebene parallel, so dass ihre Mittelpunkte in dieser Rotationsaxe liegen. Die Theilchen bewegen sich in diesen Bahnen so, dass die nach den Mittelpunkten gezogenen Radienvectoren in gleichen Zeiten gleiche Flächen durchstreichen, und durchlaufen sie in der Zeit \(\frac{2\pi}{\sqrt{q_{,}^2+r_{,}^2}}\).

\begin{center}9.\end{center}

Wir kehren jetzt zurück zur Betrachtung der Bewegung der flüssigen Masse in dem Falle, wenn \(u\), \(u'\); \(v\), \(v'\) fortwährend Null sind und also nur um eine Hauptaxe eine Rotation stattfindet, und bemerken zunächst, dass sich den Gleichungen (1) Art. 7, nach welchen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0218}{X}{202}\WHead{L}{202}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0218}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0218}{202}}%
sich die Hauptaxen in diesem Falle ändern, noch eine andere anschaulichere mechanische Bedeutung geben lässt. Man kann sie nämlich betrachten als die Gleichungen für die Bewegung eines materiellen Punktes \((a, b, c)\) von der Masse 1, der gezwungen ist auf einer durch die Gleichung \(abc = \text{const.}\) bestimmten Fläche zu bleiben und von Kräften getrieben wird, deren Potentialfunction der Grösse
\[\frac{\tau^2}{(a-b)^2} + \frac{\tau'^2}{(a+b)^2} - 2\varepsilon H\]
dem Werthe nach gleich und dem Zeichen nach entgegengesetzt ist.

Bezeichnen wir diese Grösse mit \(G\), so lassen sich die Gleichungen für beide Bewegungen in die Form setzen:
\[\frac{d^2 a}{dt^2}\,\delta a + \frac{d^2 b}{dt^2}\,\delta b + \frac{d^2 c}{dt^2}\,\delta c + \delta G = 0 \tag*{(1)}\]
für alle unendlich kleinen Werthe von \(\delta a\), \(\delta b\), \(\delta c\), welche der Bedingung \(abc = \text{const.}\) genügen; und der Satz von der Erhaltung der mechanischen Kraft giebt
\[\tfrac12\left(\left(\frac{da}{dt}\right)^2 + \left(\frac{db}{dt}\right)^2 + \left(\frac{dc}{dt}\right)^2\right) + G = \text{const.},\]
wonach der von der Formänderung der flüssigen Masse unabhängige Theil der mechanischen Kraft \(= G\) ist.

Damit \(a\), \(b\), \(c\) und folglich Form und Bewegungszustand des flüssigen Ellipsoids constant bleiben, wenn \(\frac{da}{dt}\), \(\frac{db}{dt}\), \(\frac{dc}{dt}\) Null sind, ist es offenbar nothwendig und hinreichend, dass die Variation erster Ordnung der Function \(G\) von den veränderlichen Grössen \(a\), \(b\), \(c\), zwischen welchen die Bedingung \(abc = \text{const.}\) stattfindet, verschwinde, was auf die Gleichungen (3) oder (4) und (5) des Art. 7 führt. Diese Beständigkeit des Bewegungszustandes wird aber nur eine labile sein, wenn der Werth der Function kein Minimumwerth ist; es lassen sich dann immer beliebig kleine Aenderungen des Zustandes der flüssigen Masse angeben, welche eine völlige Aenderung desselben zur Folge haben.

Die directe Untersuchung der Variation zweiter Ordnung für den Fall, wenn die Variation erster Ordnung der Function \(G\) verschwindet, würde sehr verwickelt werden; es lässt sich jedoch die Frage, ob die Function für diesen Fall einen Minimumwerth habe, auf folgendem Wege entscheiden.

Zunächst lässt sich leicht zeigen, dass die Function immer, welche Werthe auch \(\tau^2\), \(\tau'^2\) und \(a\), \(b\), \(c\) haben mögen, für ein System von Werthen der unabhängig veränderlichen Grössen ein Minimum haben müsse; es folgt dies offenbar aus den drei Umständen, dass erstens die Function \(G\) für den Grenzfall, wenn die Axen unendlich klein oder%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0219}{X}{203}\WHead{R}{203}{über die Bewegung eines gleichartigen flüssigen Ellipsoides.}}%
\Folio{R-0219}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0219}{203}}%
unendlich gross werden, sich einem Grenzwerth nähert, der nicht negativ ist, dass zweitens sich immer Werthe von \(a\), \(b\), \(c\) angeben lassen, für welche \(G\) negativ wird und dass drittens \(G\) nie negativ unendlich werden kann. Diese drei Eigenschaften der Function \(G\) ergeben sich aber aus bekannten Eigenschaften der Function \(H\). Die Function \(H\) erhält ihren grössten Werth in dem Fall, wenn die flüssige Masse die Gestalt einer Kugel annimmt, nämlich den Werth \(2\pi\varrho^2\), wenn \(\varrho\) den Radius dieser Kugel, also \(\sqrt[3]{abc}\) bezeichnet; ferner wird \(H\) unendlich klein, wenn eine der Axen unendlich gross und folglich wenigstens Eine andere unendlich klein wird, jedoch so, dass, wenn \(b\) in's Unendliche wächst, \(Hb\) nicht unendlich klein wird, und folglich in der Function \(G\), wenn nicht zugleich \(a\) in's Unendliche wächst, der negative Bestandtheil schliesslich immer den positiven überwiegt.

Wenn \(\tau^2\) nicht Null ist, muss schon unter den Werthen von \(a\), \(b\), \(c\), welche der Bedingung \(b > a\) genügen, ein Werthensystem enthalten sein, für welches die Function ein Minimum wird; denn dann sind die obigen drei Bedingungen, aus welchen die Existenz eines Minimums folgt, schon für dieses Grössengebiet erfüllt, da \(G\) auch für den Grenzfall \(a = b\) nicht negativ wird.

Man kann nun ferner untersuchen, wie viele Lösungen die Gleichungen (3) Art. 7 zulassen, welche das Verschwinden der Variation erster Ordnung bedingen. Diese Untersuchung lässt sich leicht führen, wenn man die Werthe der aus ihnen sich ergebenden Ausdrücke für \(\tau^2\) und \(\tau'^2\) auch für complexe Werthe der Grössen \(a\), \(b\), \(c\) in Betracht zieht. Wir können jedoch diese Untersuchung in die gegenwärtige Abhandlung nicht aufnehmen und müssen uns begnügen, das Resultat derselben anzugeben, dessen wir in der Folge bedürfen.

Wenn \(\tau^2\) nicht Null ist, lassen die Gleichungen (3) auf jeder Seite von \(b = a\) nur Eine Lösung zu; die Variation erster Ordnung verschwindet also auf jeder Seite dieser Gleichung nur für ein Werthensystem, und die Function \(G\) muss für dieses ihr Minimum haben, welches wir durch \(G^*\) bezeichnen wollen.

Wenn \(\tau^2\) Null ist, verschwindet die Variation erster Ordnung immer für \(b = a\) und einen Werth von \(c\), der für \(\tau'^2 = 0\) gleich \(a\) ist und mit wachsendem \(\tau'^2\) beständig abnimmt. Die Variation zweiter Ordnung lässt sich für dieses Werthensystem leicht in die Form eines Aggregats von \((\delta a + \delta b)^2\) und \((\delta a - \delta b)^2\) setzen, und hierin ist der Coefficient von \((\delta a + \delta b)^2\) immer positiv, da die Function, wie aus den früheren Untersuchungen bekannt ist, unter allen Werthen, die sie für \(b = a\) annehmen kann, hier ihren kleinsten Werth hat.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0220}{X}{204}\WHead{L}{204}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0220}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0220}{204}}%
Der Coefficient von \((\delta a - \delta b)^2\) aber ist
\[\frac{\varepsilon\pi}{2}\int\limits_0^\infty \frac{ds}{\Delta}\left(\frac{s - ab}{(a^2+s)\,(b^2+s)} + \frac{c^2}{ab\,(c^2+s)}\right),\]
also nur positiv, wenn \(\frac{c}{a} > 0{,}303327\Wdots{3}\) und folglich \(\tau'^2 < \varepsilon\pi\varrho^4 \pdot 8{,}64004\Wdots{3}\), aber negativ, wenn \(\frac{c}{a}\Sic{33}\) diesen Werth überschreitet.

Die Function \(G\) hat also für dieses Werthensystem nur im ersten Falle ein Minimum \((G^*)\), und die Untersuchung der Gleichungen (3) zeigt, dass die Variation erster Ordnung dann nur für dieses Werthensystem verschwindet; im letztern Falle aber hat sie einen Sattelwerth; sie muss dann nothwendig noch für zwei Werthensysteme ein Minimum \((G^*)\) haben, und aus der Untersuchung der Gleichungen (3) folgt, dass die Variation erster Ordnung nur noch für zwei Werthensysteme verschwindet, welche durch Vertauschung von \(b\) und \(a\) aus einander erhalten werden.

Aus dieser Untersuchung ergiebt sich also, dass in dem schon seit \textls{Mac Laurin} bekannten Falle der Rotation eines abgeplatteten Umdrehungsellipsoids um seine kleinere Axe die Beständigkeit des Bewegungszustandes nur labil ist, sobald das Verhältniss der kleinern Axe zu den andern kleiner ist als \(0{,}303327\) \Wdots{3}; bei der geringsten Verschiedenheit der beiden andern würde in diesem Falle die flüssige Masse Form und Bewegungszustand völlig ändern und ein fortwährendes Schwanken um den Zustand eintreten, welcher dem Minimum der Function \(G\) entspricht. Dieser besteht in einer gleichförmigen Umdrehung eines ungleichaxigen Ellipsoids um seine kleinste Axe verbunden mit einer gleichgerichteten innern Bewegung, bei welcher die Theilchen sich in einander ähnlichen zur Umdrehungsaxe senkrechten Ellipsen bewegen. Die Umlaufszeit ist dabei der Umdrehungszeit gleich, so dass jedes Theilchen schon nach einer halben Umdrehung des Ellipsoids in seine Anfangslage zurückkehrt.

\begin{center}
10.
\end{center}

Wenn die mechanische Kraft des Systems,
\[\tfrac12\left(\left(\frac{da}{dt}\right)_0^2 + \left(\frac{db}{dt}\right)_0^2 + \left(\frac{dc}{dt}\right)_0^2\right) + G_0 = \varOmega,\]
welche offenbar nicht kleiner als \(G^*\) sein kann, negativ ist, so kann die Form des Ellipsoids nur innerhalb eines endlichen durch die Ungleichheit \(G \leqq \varOmega\) begrenzten Gebiets fortwährend schwanken.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0221}{X}{205}\WHead{R}{205}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0221}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0221}{205}}%
Für den Fall, dass \(\varOmega - G^*\) als unendlich klein betrachtet werden kann, können wir diese Schwankungen leicht untersuchen.

Denken wir uns in der Function \(G\) für \(c\) seinen Werth aus der Gleichung \(abc = a_0 b_0 c_0\) substituirt, so giebt die Gleichung (1) des vorigen Artikels
\[\frac{d^2 a}{dt^2} - \frac{c}{a}\,\frac{d^2 c}{dt^2} + \frac{\partial G}{\partial a} = 0, \quad \frac{d^2 b}{dt^2} - \frac{c}{b}\,\frac{d^2 c}{dt^2} + \frac{\partial G}{\partial b} = 0.\]
Die Werthe von \(a\), \(b\), \(c\) können nun stets nur unendlich wenig von den Werthen, die dem Minimum von \(G\) entsprechen, abweichen, und wenn wir die Abweichungen zur Zeit \(t\) mit \(\delta a\), \(\delta b\), \(\delta c\) bezeichnen und die Glieder höherer Ordnung vernachlässigen, so erhalten wir zwischen diesen die Gleichungen
\begin{gather*}
\frac{\delta a}{a} + \frac{\delta b}{b} + \frac{\delta c}{c} = 0\\
\frac{d^2\delta a}{dt^2} - \frac{c}{a}\,\frac{d^2\delta c}{dt^2} + \frac{\partial^2 G}{\partial a^2}\,\delta a + \frac{\partial^2 G}{\partial a\partial b}\,\delta b = 0 \tag*{(1)}\\
\frac{d^2\delta b}{dt^2} - \frac{c}{b}\,\frac{d^2\delta c}{dt^2} + \frac{\partial^2 G}{\partial b^2}\,\delta b + \frac{\partial^2 G}{\partial a\partial b}\,\delta a = 0,
\end{gather*}
welchen man bekanntlich genügen kann, wenn man \(\frac{d^2\delta a}{dt^2} = -\mu\mu\delta a\), \(\frac{d^2\delta b}{dt^2} = -\mu\mu\delta b\), also auch \(\frac{d^2\delta c}{dt^2} = -\mu\mu\delta c\) setzt und dann die Constante \(\mu\mu\) so bestimmt, dass Eine eine Folge der übrigen wird. Die letztere Bedingung für \(\mu\mu\) kommt mit der Bedingung überein, den Ausdruck zweiten Grades von den Grössen \(\delta a\), \(\delta b\)
\[2\delta^2 G - \mu\mu\,(\delta a^2 + \delta b^2 + \delta c^2)\]
zu einem Quadrat eines linearen Ausdrucks von diesen Grössen zu machen; und dieser genügen, da \(\delta^2 G\) und \(\delta a^2 + \delta b^2 + \delta c^2\) wesentlich positiv sind, immer zwei positive Werthe von \(\mu\mu\), welche einander gleich werden, wenn \(\delta^2 G\) und \(\delta a^2 + \delta b^2 + \delta c^2\) sich nur durch einen constanten Factor unterscheiden. Diese beiden Werthe von \(\mu\mu\) geben zwei Lösungen der Differentialgleichungen (1), bei denen sich \(\delta a\), \(\delta b\), \(\delta c\) einer periodischen Function der Zeit von der Form \(\sin(\mu t + \text{const.})\) proportional ändern, und aus denen sich ihre allgemeine Lösung zusammensetzen lässt.

Jede einzeln genommen liefert periodische unendlich kleine Oscillationen der Gestalt und des Bewegungszustandes. Hieraus würde freilich nur folgen, dass es zwei Arten von Oscillationen giebt, welche sich desto mehr periodischen nähern, je kleiner sie sind; es ergiebt sich jedoch die Existenz von endlichen periodischen Schwingungen aus folgender Betrachtung.

Wenn \(\varOmega\) negativ ist, muss offenbar \(a\) einen und denselben Werth%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0222}{X}{206}\WHead{L}{206}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0222}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0222}{206}}%
mehr als einmal annehmen, und betrachten wir die Bewegung von dem Augenblicke an, wo \(a\) einen solchen Werth zum erstenmal annimmt, so wird die Bewegung durch die Anfangswerthe \(\frac{da}{dt}\), \(\frac{db}{dt}\) und \(b\) völlig bestimmt sein; es sind also auch die Werthe, welche diese Grössen erhalten, wenn \(a\) später wieder diesen Werth annimmt, Functionen von ihren Anfangswerthen. Diese Functionen wollen wir zusammengenommen durch \(\chi\) bezeichnen. Die Bewegung wird periodisch sein, wenn ihre Werthe den Anfangswerthen gleich sind. In Folge der Gleichung \(abc = {}\)const. und des Satzes von der lebendigen Kraft müssen aber, wenn \(b\) und \(\frac{da}{dt}\) ihre Anfangswerthe wieder annehmen, auch \(c\), \(\frac{db}{dt}\) und \(\frac{dc}{dt}\) wieder ihren Anfangswerthen gleich werden. Es sind also hierzu nur zwei Bedingungen zu erfüllen; und man kann, indem man die Derivirten der Functionen \(\chi\) für den Fall unendlich kleiner Schwingungen bildet, zeigen, dass diese Bedingungsgleichungen sich nicht widersprechen und innerhalb eines endlichen Gebiets reelle Wurzeln haben.

Die Grössen \(a\), \(b\), \(c\) lassen sich für diesen Fall periodischer Schwingungen als Function der Zeit durch \textls{Fourier}'sche Reihen ausdrücken, in welchen freilich sämmtliche Constanten, den von \textls{Dirichlet} behandelten Fall ausgenommen, nur näherungsweise bestimmt werden können. Dieses kann z. B. dadurch geschehen, dass man die oben für den Fall unendlich kleiner Schwingungen gemachte Entwicklung auf Glieder höherer Ordnung ausdehnt.

Es schien uns der Mühe werth, diese Bewegungen, welche den Bewegungen, bei denen Gestalt und Bewegungszustand constant sind, an Einfachheit zunächst stehen, wenigstens einer oberflächlichen Betrachtung zu unterwerfen. Wir wollen nun die Untersuchung, welche wir im vorigen Artikel für den Fall, wenn nur um eine Hauptaxe eine Rotation stattfindet, ausgeführt haben, auf alle der \textls{Dirichlet}'schen Voraussetzung genügenden Bewegungen ausdehnen.

\begin{center}
11.
\end{center}

Um für diesen Zweck die Differentialgleichungen (\(\alpha\)) in eine übersichtlichere Form zu bringen, wollen wir statt der Grössen \(u\), \(v\), \(\Wdots{3}\), \(w'\) die Grössen \(g\), \(h\), \(\Wdots{3}\), \(k_{,}\) einführen und die Bedeutung von \(G\) dahin verallgemeinern, dass wir dadurch den Ausdruck
\[
\tfrac{1}{4}\left\{\begin{array}{l}
\left(\dfrac{g+g_{,}}{b-c}\right)^{2}+\left(\dfrac{h+h_{,}}{c-a}\right)^{2}+\left(\dfrac{k+k_{,}}{a-b}\right)^{2}+\\[1ex]
\left(\dfrac{g-g_{,}}{b+c}\right)^{2}+\left(\dfrac{h-h_{,}}{c+a}\right)^{2}+\left(\dfrac{k-k_{,}}{a+b}\right)^{2}
\end{array}\right\}-2\varepsilon\pi\int\limits_{0}^{\infty}\frac{a_{0}\,b_{0}\,c_{0}\,ds}{\sqrt{(a^{2}+s)\,(b^{2}+s)\,(c^{2}+s)}},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0223}{X}{207}\WHead{R}{207}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}}%
\Folio{R-0223}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0223}{207}}%
\noindent also auch jetzt den von der Formänderung unabhängigen Theil der mechanischen Kraft bezeichnen.

Es wird dann
\[
\begin{aligned}
p &= \frac{\partial G}{\partial g},\ q = \frac{\partial G}{\partial h},\ r = \frac{\partial G}{\partial k}\\
p_{,} &= \frac{\partial G}{\partial g_{,}},\ q_{,} = \frac{\partial G}{\partial h_{,}},\ r_{,} = \frac{\partial G}{\partial k_{,}}
\end{aligned}
\]
\noindent und die letzten sechs Differentialgleichungen (\(\alpha\)) lassen sich daher in die Form setzen
\[
\begin{aligned}
\frac{dg}{dt} &= h\,\frac{\partial G}{\partial k} - k\,\frac{\partial G}{\partial h}, & \frac{dg_{,}}{dt} &= h_{,}\,\frac{\partial G}{\partial k_{,}} - k_{,}\,\frac{\partial G}{\partial h_{,}}\\
\frac{dh}{dt} &= k\,\frac{\partial G}{\partial g} - g\,\frac{\partial G}{\partial k}, & \frac{dh_{,}}{dt} &= k_{,}\,\frac{\partial G}{\partial g_{,}} - g_{,}\,\frac{\partial G}{\partial k_{,}}\\
\frac{dk}{dt} &= g\,\frac{\partial G}{\partial h} - h\,\frac{\partial G}{\partial g}, & \frac{dk_{,}}{dt} &= g_{,}\,\frac{\partial G}{\partial h_{,}} - h_{,}\,\frac{\partial G}{\partial g_{,}},
\end{aligned}
\tag*{(1)}
\]
\noindent während die drei ersten in
\[
\frac{d^{2}a}{dt^{2}}+\frac{\partial G}{\partial a}-2\,\frac{\sigma}{a}=0,\ \frac{d^{2}b}{dt^{2}}+\frac{\partial G}{\partial b}-2\,\frac{\sigma}{b}=0,\ \frac{d^{2}c}{dt^{2}}+\frac{\partial G}{\partial c}-2\,\frac{\sigma}{c}=0
\tag*{(2)}
\]
\noindent übergehen. Wir bemerken zugleich, dass aus der Integralgleichung II, wenn \(\omega = 0\), drei Integralgleichungen, \(g = 0\), \(h = 0\), \(k = 0\), folgen, d. h., dass diese Grössen immer Null bleiben, wenn sie anfangs Null sind. Dasselbe gilt natürlich auch von den Grössen \(g_{,}\), \(h_{,}\), \(k_{,}\).

Aus den Differentialgleichungen (1) und (2) ist nun leicht ersichtlich, dass das Verschwinden der Variation erster Ordnung der Function \(G\) von den neun veränderlichen Grössen \(a\), \(b\), \(\Wdots{3}\), \(k_{,}\), zwischen welchen die drei Bedingungen
\[
abc = \text{const.},\quad g^{2}+h^{2}+k^{2}=\omega^{2},\quad g_{,}^{2}+h_{,}^{2}+k_{,}^{2}=\omega_{,}^{2}
\]
\noindent stattfinden, nothwendig und hinreichend ist, damit
\[
\frac{d^{2}a}{dt^{2}},\ \frac{d^{2}b}{dt^{2}},\ \frac{d^{2}c}{dt^{2}},\ \frac{dg}{dt},\ \Wdots{3},\ \frac{dk_{,}}{dt}
\]
\noindent Null werden und also Gestalt und Bewegungszustand des Ellipsoids constant bleiben, wenn \(\frac{da}{dt}\), \(\frac{db}{dt}\), \(\frac{dc}{dt}\) Null sind. Die Fälle, in denen dieses stattfindet, haben wir früher vollständig erörtert. Es ergiebt sich nun aber auch hier wieder leicht, dass die Function \(G\) wenigstens für Ein System von Werthen der unabhängig veränderlichen Grössen ein Minimum haben müsse, da sie für den alleinigen Grenzfall, wenn die Axen unendlich gross oder unendlich klein werden, gegen einen Grenzwerth convergirt, der nicht negativ ist, und, wie wir schon gesehen haben, immer für gewisse Werthe der unabhängig veränderlichen Grössen negativ wird, ohne je negativ unendlich zu werden. Für den einem solchen Minimum entsprechenden constanten Bewegungszustand%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0224}{X}{208}\WHead{L}{208}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0224}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0224}{208}}%
folgt aus dem Satz von der Erhaltung der lebendigen Kraft, dass jede der \textls{Dirichlet}'schen Voraussetzung genügende unendlich kleine Abweichung von demselben nur unendlich kleine Schwankungen zur Folge hat, während in jedem andern Falle die Beständigkeit der Gestalt und des Bewegungszustandes nur labil ist. Die Aufsuchung der einem Minimum von \(G\) entsprechenden Bewegungszustände ist nicht bloss für die Bestimmung der möglichen stabilen Formen einer bewegten flüssigen und schweren Masse wichtig, sondern würde auch für die Integration unserer Differentialgleichungen durch unendliche Reihen die Grundlage bilden müssen; wir wollen daher jetzt untersuchen, in welchen von den Fällen, wo ihre Variation erster Ordnung verschwindet, die Function \(G\) ein Minimum hat. Aus jedem von den früher gefundenen Fällen, in denen das Ellipsoid seine Form behält, erhält man zwar durch Vertauschung der Axen und Aenderungen in den Zeichen der Grössen \(g\), \(h\), \(\Wdots{3}\), \(k_{,}\) mehrere Systeme von Werthen der Grössen \(a\), \(b\), \(\Wdots{3}\), \(k_{,}\), welche das Verschwinden der Variation erster Ordnung der Function \(G\) bewirken; wir können aber diese hier zusammenfassen, da die Function \(G\) für alle denselben Werth hat und in Bezug auf unsere Frage von allen dasselbe gilt.

Ehe wir die einzelnen Fälle betrachten, müssen wir ferner noch bemerken, dass die Untersuchung, wenn \(\omega\) oder \(\omega_{,}\) Null ist, eine besondere einfachere Gestalt annimmt, indem dann \(g\), \(h\), \(k\) oder \(g_{,}\), \(h_{,}\), \(k_{,}\) aus der Function \(G\) ganz herausfallen. Die frühere Untersuchung der constanten Bewegungszustände giebt nur zwei wesentlich verschiedene Fälle, in denen eine dieser beiden Grössen Null wird. In dem im Art. 6 behandelten Falle kann dies nur eintreten, wenn
\[
\frac{w'^{2}}{w^{2}}=\frac{(2a-b-c)\,(2a-b+c)}{(2a+b+c)\,(2a+b-c)}=\left(\frac{a-b}{a+b}\right)^{4},
\]
\noindent also der Ausdruck
\[
b^{2}c^{2}+a^{2}b^{2}+a^{2}c^{2}-3a^{4},
\tag*{(3)}
\]
\noindent den wir durch \(E\) bezeichnen wollen, Null ist; und dann ergiebt sich in der That \(\omega\) oder \(\omega_{,}\) gleich Null. Die Gleichung \(E = 0\) liefert aber nach \(a\) aufgelöst nur eine positive Wurzel, die zwischen \(\frac{b+c}{2}\) und \(b\) liegt, und kann also nur im Falle (I) erfüllt werden. Ausser diesem Falle giebt noch der im Art. 7 untersuchte Fall \(\omega\) oder \(\omega_{,}\) gleich Null, wenn \(\tau^{2}=\tau'^{2}\).

Es lässt sich nun zunächst zeigen, dass in den Fällen (I), (II) und (III) die Function \(G\) keinen Minimumwerth haben kann, weil sich immer, während \(a\), \(b\), \(c\) constant bleiben, die Grössen \(g\), \(h\), \(\Wdots{3}\), \(k_{,}\) so ändern lassen, dass der Werth der Function noch abnimmt. Da%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0225}{X}{209}\WHead{R}{209}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{14}}%
\Folio{R-0225}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0225}{209}}%
\(g\) und \(g_{,}\) Null und \(h, h_{,}, k, k_{,}\), den Fall \(E=0\) ausgenommen, nicht Null sind, so finden zwischen den Variationen dieser Grössen die Bedingungen statt
\[
\delta g^2+2h\delta h+2k\delta k=0,\qquad \delta g_{,}^2+2h_{,}\delta h_{,}+2k_{,}\delta k_{,}=0
\]
und die Variation von \(G\) wird
\[
\tfrac{1}{4}\left(\left(\frac{\delta g+\delta g_{,}}{b-c}\right)^2+\left(\frac{\delta g-\delta g_{,}}{b+c}\right)^2\right)+\frac{\partial G}{\partial h}\,\delta h+\frac{\partial G}{\partial k}\,\delta k+\frac{\partial G}{\partial h_{,}}\,\delta h_{,}+\frac{\partial G}{\partial k_{,}}\,\delta k_{,}
\]
oder da
\[
\frac{\partial G}{\partial h}:\frac{\partial G}{\partial k}=h:k,\quad \frac{\partial G}{\partial h_{,}}:\frac{\partial G}{\partial k_{,}}=h_{,}:k_{,}
\]
\[
\delta G=\tfrac{1}{4}\left(\left(\frac{\delta g+\delta g_{,}}{b-c}\right)^2+\left(\frac{\delta g-\delta g_{,}}{b+c}\right)^2\right)-\frac{1}{2h}\,\frac{\partial G}{\partial h}\,\delta g^2-\frac{1}{2h_{,}}\,\frac{\partial G}{\partial h_{,}}\,\delta g_{,}^2. \tag*{(4)}
\]

Bildet man die Determinante dieses Ausdrucks zweiten Grades von \(\delta g\) und \(\delta g_{,}\) und substituirt darin die aus Art. 6 (1) sich ergebenden Werthe
\[
\begin{aligned}
\frac{2h}{q}&=b^2+c^2-2a^2\pm\surd\bigl(4a^2-(b+c)^2\bigr)\,\bigl(4a^2-(b-c)^2\bigr)\\
\frac{2h_{,}}{q_{,}}&=b^2+c^2-2a^2\mp\surd\bigl(4a^2-(b+c)^2\bigr)\,\bigl(4a^2-(b-c)^2\bigr)
\end{aligned} \tag*{(5)}
\]
und folglich \(\frac{hh_{,}}{qq_{,}}=E\), so findet sich diese
\[
=\frac{3\,(a^2-b^2)\,(a^2-c^2)}{4\,E\,(b^2-c^2)^2}\,.
\]
Sie ist also positiv im Falle (I), wenn \(E<0\), und im Falle (III), aber negativ im Falle (I), wenn \(E=0\Sic{34}\), und im Falle (II). In den beiden ersteren Fällen kann daher der Ausdruck (4) sowohl positive, als negative Werthe annehmen, in den beiden andern aber entweder nur positive, oder nur negative. Er erhält aber für \(\delta g_{,}=-\delta g\) den Werth
\[
\delta g^2\left(\frac{1}{(b+c)^2}-\frac{b^2+c^2-2a^2}{2E}\right),
\]
welcher unter den in diesen Fällen geltenden Voraussetzungen immer negativ ist, wie man leicht sieht, wenn man ihn in die Form setzt
\[
-\frac{(b^2+c^2-2a^2)\,(b^2+4bc+c^2+2a^2)+(4a^2-(b+c)^2)\,(4a^2-(b-c)^2)}{4\,(b+c)^2E}\,\delta g^2
\]
und bemerkt, dass \(b^2+c^2-2a^2\) stets positiv ist, wenn \(E\geq 0\).

Wenn eine der beiden Grössen \(\omega\) oder \(\omega_{,}\), z. B. \(\omega_{,}=0\) ist, wird die Bedingungsgleichung zwischen \(\delta g_{,}\), \(\delta h_{,}\), \(\delta k_{,}\)
\[
\delta y_{,}^2\Sic{35}+\delta h_{,}^2+\delta k_{,}^2=0;
\]
der Ausdruck der Variation von \(G\) reducirt sich folglich auf%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0226}{X}{210}\WHead{L}{210}{X. Ein Beitrag zu den Untersuchungen}}%
\Folio{R-0226}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0226}{210}}%
\[
\delta G=\tfrac{1}{2}\left(\frac{b^2+c^2}{(b^2-c^2)^2}-\frac{q}{h}\right)\delta g^2
\]
und aus (5) erhält man, da \(\frac{2h_{,}}{q_{,}}=0\),
\[
\frac{h}{q}=b^2+c^2-2a^2.
\]
Durch Einsetzung dieses Werthes ergiebt sich
\[
\delta G=-\frac{(b^2+c^2)\,(4a^2-(b+c)^2)+(b-c)^2\,(b^2+4bc+c^2)]}{4\,(b^2-c^2)^2\,(b^2+c^2-2a^2)}\Sic{36}\,\delta g^2
\]
also negativ, da \(b^2+c^2-2a^2\) und \(4a^2-(b+c)^2\) in diesem Falle positiv sind.

In allen diesen Fällen hat also die Function \(G\) keinen Minimumwerth, und wir haben nun nur noch den Fall des Art. 7 zu betrachten, wobei wir den singulären Fall, wo \(b=a\) und \(\tau'^2>\varepsilon\pi\varrho^4\cdot 8{,}64004\,\Wdots{3}\), ganz ausschliessen können. Wenn eine der beiden Grössen \(\omega^2\) oder \(\omega_{,}^2\) Null ist, liefert dieser Fall für jeden gegebenen Werth der andern Grösse nur Einen constanten Bewegungszustand, für welchen \(\tau^2=\tau'^2\), und die Function \(G\) muss dann für diesen ihr Minimum haben. Für je zwei gegebene von Null verschiedene Werthe von \(\omega^2\) und \(\omega_{,}^2\) aber liefert dieser Fall zwei constante Bewegungszustände der flüssigen Masse, die durch Vertauschung von \(\tau^2\) und \(\tau'^2\) in einander übergehen; denn man kann, um \(\tau^2\) und \(\tau'^2\) aus \(\omega^2\) und \(\omega_{,}^2\) zu bestimmen,
\[
\tau=\frac{\omega+\omega_{,}}{2},\quad \tau'=\frac{\omega-\omega_{,}}{2}
\]
setzen und dabei die Zeichen von \(\omega\) und \(\omega_{,}\) beliebig wählen.

Man kann aber leicht zeigen, dass in dem einen Falle, wenn \(\omega\) und \(\omega_{,}\) gleiche Zeichen haben und also \(\tau^2\) den grösseren Werth hat, kein Minimum von \(G\) stattfindet. Die Bedingungen aus den Variationen der Grössen \(g, h, \Wdots{3}, k_{,}\) sind jetzt
\[
\delta g^2+\delta h^2+2k\delta k=0,\qquad \delta g_{,}^2+\delta h_{,}^2+2k_{,}\delta k_{,}=0,
\]
und die Variation von \(G\) wird daher
\[
\tfrac{1}{4}\left\{\begin{array}{@{}l@{}}
\left(\dfrac{\delta g+\delta g_{,}}{b-c}\right)^2+\left(\dfrac{\delta h+\delta h_{,}}{c-a}\right)^2+\\[2ex]
\left(\dfrac{\delta g-\delta g_{,}}{b+c}\right)^2+\left(\dfrac{\delta h-\delta h_{,}}{c+a}\right)^2
\end{array}\right\}-\tfrac{1}{4}\left\{\begin{array}{@{}l@{}}
\left(\dfrac{1+\frac{\omega_{,}}{\omega}}{(a-b)^2}+\dfrac{1-\frac{\omega}{\omega}}{(a+b)^2}\right)\Sic{37}(\delta g^2+\delta h^2)+\\[2ex]
\left(\dfrac{1+\frac{\omega}{\omega_{,}}}{(a-b)^2}+\dfrac{1-\frac{\omega}{\omega_{,}}}{(a+b)^2}\right)(\delta g_{,}^2+\delta h_{,}^2)
\end{array}\right\}.
\]
Diese aber erhält einen negativen Werth, wenn \(\omega\) und \(\omega_{,}\) gleiche Zeichen haben und \(\delta h=\delta h_{,}=0\), \(\delta g_{,}=-\delta g\) angenommen wird; denn es ergiebt sich
\[
\delta G=\left\{\frac{1}{(b+c)^2}-\frac{1}{(b+a)^2}+\left(\frac{1}{(b+a)^2}-\frac{1}{(b-a)^2}\right)\frac{(\omega+\omega_{,})^2}{4\,\omega\,\omega_{,}}\right\}\delta g^2
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0227}{X}{211}\WHead{R}{211}{über die Bewegung eines flüssigen gleichartigen Ellipsoides.}\WSig{}{14*}}%
\Folio{R-0227}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0227}{211}}%
\noindent und hierin ist \(\frac{1}{(b+a)^2}<\frac{1}{(b-a)^2}\) und auch \(\frac{1}{(b+c)^2}<\frac{1}{(b+a)^2}\), da für \(c\leqq a\) nach Art. 7 (3) \(\frac{\tau'^2}{(b+a)^3}\geqq\frac{\tau^2}{(b-a)^3}\), folglich \(\tau'^2>\tau^2\) ist und also \(\tau^2\) nur grösser als \(\tau'^2\) sein kann, wenn \(c>a\).

Die Function hat also auch in diesem Falle kein Minimum und muss folglich in dem allein noch übrig bleibenden Falle ihr Minimum haben.

Dieses findet demnach statt für die im Art. 7 betrachtete Bewegung, wenn \(\tau^2\leqq\tau'^2\) (den oben angegebenen singulären Fall ausgenommen); und in diesem Falle würde daher, während in allen andern Fällen die Beständigkeit der Gestalt und des Bewegungszustandes nur labil ist, jede der \textls{Dirichlet}'schen Voraussetzung genügende unendlich kleine Aenderung in der Gestalt und dem Bewegungszustande der flüssigen Masse nur unendlich kleine Schwankungen zur Folge haben. Hieraus folgt freilich nicht, dass der Zustand der flüssigen Masse in diesem Falle stabil ist. Die Untersuchung, unter welchen Bedingungen dieses stattfindet, würde sich wohl, da sie auf lineare Differentialgleichungen führt, mit bekannten Mitteln ausführen lassen. Wir müssen jedoch auf die Behandlung dieser Frage in dieser Abhandlung verzichten, die nur der weiteren Entwicklung des schönen Gedankens gewidmet ist, mit welchem \textls{Dirichlet} seine wissenschaftliche Thätigkeit gekrönt hat.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0228,level=1]{XI. The vanishing of the theta functions}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0228}{XI}{212}\WHead{N}{}{}}%
\Folio{R-0228}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0228}{212}}%
\begin{center}
{\Large XI.}

\bigskip
{\large Ueber das Verschwinden der Theta-Functionen.}

\medskip
{\small (Aus Borchardt's Journal für reine und angewandte Mathematik, Bd. 65. 1865.)}
\end{center}

Die zweite Abtheilung meiner im 54. Bande des mathematischen Journals erschienenen Theorie der \textls{Abel}'schen Functionen enthält den Beweis eines Satzes über das Verschwinden der \(\vartheta\)-Functionen, welchen ich sogleich wieder anführen werde, indem ich dabei die in jener Abhandlung angewandten Bezeichnungen als dem Leser bekannt voraussetze. Alles in der Abhandlung noch Folgende enthält kurze Andeutungen über die Anwendung dieses Satzes, welcher bei unserer Methode, die sich auf die Bestimmung der Functionen durch ihre Unstetigkeiten und ihr Unendlichwerden stützt, wie man leicht sieht, die Grundlage der Theorie der \textls{Abel}'schen Functionen bilden muss. Bei dem Satze selbst und dessen Beweis ist jedoch der Umstand nicht gehörig berücksichtigt worden, dass die \(\vartheta\)-Function durch die Substitution der Integrale algebraischer Functionen Einer Veränderlichen identisch, d. h. für jeden Werth dieser Veränderlichen, verschwinden kann. Diesem Mangel abzuhelfen ist die folgende kleine Abhandlung bestimmt.

Bei der Darstellung der Untersuchungen über \(\vartheta\)-Functionen mit einer unbestimmten Anzahl von Variablen macht sich das Bedürfniss einer abkürzenden Bezeichnung einer Reihe, wie
\[
v_1,\ v_2,\ \Wdots{3},\ v_m
\]
\noindent geltend, sobald der Ausdruck von \(v_\nu\) durch \(\nu\) complicirt ist. Man könnte dieses Zeichen ganz analog den Summen- und Productenzeichen bilden; eine solche Bezeichnung würde aber zu viel Raum wegnehmen und innerhalb der Functionszeichen unbequem für den Druck sein; ich ziehe es daher vor
\[
v_1,\ v_2,\ \Wdots{3},\ v_m\ \text{durch}\ \left(\begin{array}{@{}l@{}} m\\ \nu\;(v_\nu)\\ 1\end{array}\right)
\]
\noindent zu bezeichnen, also
\[
\vartheta(v_1,\ v_2,\ \Wdots{3},\ v_p)\quad\text{durch}\quad\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(v_\nu)\\ 1\end{array}\right).
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0229}{XI}{213}\WHead{R}{213}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0229}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0229}{213}}%
\begin{center}
1.
\end{center}

Wenn man in der Function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) für die \(p\) Veränderlichen \(v\) die \(p\) Integrale \(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p\) algebraischer wie die Fläche \(T\) verzweigter Functionen von \(z\) substituirt, so erhält man eine Function von \(z\), welche in der ganzen Fläche \(T\) ausser den Linien \(b\) sich stetig ändert, beim Uebertritt von der negativen auf die positive Seite der Linie \(b_\nu\) aber den Factor \(e^{-u_\nu{}^{+} - u_\nu{}^{-} + 2e_\nu}\) erlangt. Wie im §.~22 bewiesen worden ist, wird diese Function, wenn sie nicht für alle Werthe von \(z\) verschwindet, nur für \(p\) Punkte der Fläche \(T\) unendlich klein von der ersten Ordnung. Diese Punkte wurden durch \(\eta_1, \eta_2, \Wdots{3}, \eta_p\) bezeichnet, und der Werth der Function \(u_\nu\) im Punkte \(\eta_\mu\) durch \(\alpha_\nu^{(\mu)}\). Es ergab sich dann nach den \(2p\) Modulsystemen der \(\vartheta\)-Function die Congruenz
\[
\tag*{(1)}
(e_1, e_2, \Wdots{3}, e_p) \equiv \left(\sum_1^p \alpha_1^{(\mu)} + K_1, \sum_1^p \alpha_2^{(\mu)} + K_2, \Wdots{3}, \sum_1^p \alpha_p^{(\mu)} + K_p\right),
\]
\noindent worin die Grössen \(K\) von den bis dahin noch willkürlichen additiven Constanten in den Functionen \(u\) abhingen, aber von den Grössen \(e\) und den Punkten \(\eta\) unabhängig waren.

Führt man die dort angegebene Rechnung aus, so findet sich
\[
\tag*{(2)}
2K_\nu = \sum \frac{1}{\pi i}\int (u_\nu{}^{+} + u_\nu{}^{-})\,du_{\nu'} - \varepsilon_\nu \pi i - \sum_{\mu=1}^{\mu=p} \varepsilon'_\mu a_{\mu,\nu}.
\]
\noindent In diesem Ausdrucke ist das Integral \(\int(u_\nu{}^{+} + u_\nu{}^{-})\,du_{\nu'}\) positiv durch \(b_{\nu'}\) auszudehnen, und in der Summe sind für \(\nu'\) alle Zahlen von 1 bis \(p\) ausser \(\nu\) zu setzen; \(\varepsilon_\nu = \pm 1\), je nachdem das Ende von \(l_\nu\) auf der positiven oder negativen Seite von \(a_\nu\) liegt, und \(\varepsilon'_\nu = \pm 1\), je nachdem dasselbe auf der positiven oder negativen Seite von \(b_\nu\) liegt. Die Bestimmung der Vorzeichen ist übrigens nur nöthig, wenn die Grössen \(e\) nach den in §.~22 gegebenen Gleichungen aus den Unstetigkeiten von \(\log\vartheta\) völlig bestimmt werden sollen; die obige Congruenz (1) bleibt richtig, welche Vorzeichen man wählen mag.

Wir behalten zunächst die dort gemachte vereinfachende Voraussetzung bei, dass die additiven Constanten in den Functionen \(u\) so bestimmt werden, dass die Grössen \(K\) sämmtlich gleich Null sind. Um die so gewonnenen Resultate schliesslich von dieser beschränkenden Voraussetzung zu befreien, hat man offenbar nur nöthig, überall in den \(\vartheta\)-Functionen zu den Argumenten \(-K_1, -K_2, \Wdots{3}, -K_p\) hinzuzufügen.

Wenn also die Function \(\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)\) für die \(p\) Punkte \(\eta_1, \eta_2, \Wdots{3}, \eta_p\) verschwindet \textit{und nicht identisch für jeden Werth von \(z\) verschwindet}, so ist%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0230}{XI}{214}\WHead{L}{214}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0230}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0230}{214}}%
\[
(e_1, e_2, \Wdots{3}, e_p) \equiv \left(\sum_1^p \alpha_1^{(\mu)}, \sum_1^p \alpha_2^{(\mu)}, \Wdots{3}, \sum_1^p \alpha_p^{(\mu)}\right).
\]

Dieser Satz gilt für ganz beliebige Werthe der Grössen \(e\), und wir haben hieraus, indem wir den Punkt \((s, z)\) mit dem Punkte \(\eta_p\) zusammenfallen liessen, geschlossen, dass
\[
\vartheta\left(-\sum_1^{p-1} \alpha_1^{(\mu)}, -\sum_1^{p-1} \alpha_2^{(\mu)}, \Wdots{3}, -\sum_1^{p-1} \alpha_p^{(\mu)}\right) = 0,
\]
\noindent oder da die \(\vartheta\)-Function gerade ist,
\[
\vartheta\left(\sum_1^{p-1} \alpha_1^{(\mu)}, \sum_1^{p-1} \alpha_2^{(\mu)}, \Wdots{3}, \sum_1^{p-1} \alpha_p^{(\mu)}\right) = 0,
\]
\noindent welches auch die Punkte \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-1}\) seien.

\begin{center}
2.
\end{center}

Der Beweis dieses Satzes bedarf jedoch einer Vervollständigung wegen des Umstandes, dass die Function
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
\noindent identisch verschwinden kann (was in der That bei jedem System von gleich verzweigten algebraischen Functionen für gewisse Werthe der Grössen \(e\) eintritt).

Wegen dieses Umstandes muss man sich begnügen, zunächst zu zeigen, dass der Satz richtig bleibt, während die Punkte \(\eta\) unabhängig von einander innerhalb endlicher Grenzen ihre Lage ändern. Hieraus folgt dann die allgemeine Richtigkeit des Satzes nach dem Principe, dass eine Function einer complexen Grösse nicht innerhalb eines endlichen Gebiets gleich Null sein kann, ohne überall gleich Null zu sein.

Wenn \(z\) gegeben ist, so können die Grössen \(e_1, e_2, \Wdots{3}, e_p\) immer so gewählt werden, dass
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
\noindent nicht verschwindet; denn sonst müsste die Function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) für jedwede Werthe der Grössen \(v\) verschwinden, und folglich müssten in ihrer Entwicklung nach ganzen Potenzen von \(e^{2v_1}, e^{2v_2}, \Wdots{3}, e^{2v_p}\) sämmtliche Coefficienten gleich Null sein, was nicht der Fall ist. Die Grössen \(e\) können sich dann von einander unabhängig innerhalb endlicher Grössengebiete ändern, ohne dass die Function
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
\noindent für diesen Werth von \(z\) verschwindet. Oder mit anderen Worten: man kann immer ein Grössengebiet \(E\) von \(2p\) Dimensionen angeben,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0231}{XI}{215}\WHead{R}{215}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0231}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0231}{215}}%
innerhalb dessen sich das System der Grössen \(e\) bewegen kann, ohne dass die Function
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
\noindent für diesen Werth von \(z\) verschwindet. Sie wird also nur für \(p\) Lagen von \((s, z)\) unendlich klein von der ersten Ordnung, und bezeichnet man diese Punkte durch \(\eta_1, \eta_2, \Wdots{3}, \eta_p\), so ist
\[
\tag*{(1)}
(e_1, e_2, \Wdots{3}, e_p) \equiv \left(\sum_1^p \alpha_1^{(\mu)}, \sum_1^p \alpha_2^{(\mu)}, \Wdots{3}, \sum_1^p \alpha_p^{(\mu)}\right).
\]
\noindent Jeder Bestimmungsweise des Systems der Grössen \(e\) innerhalb \(E\) oder jedem Punkte von \(E\) entspricht dann eine Bestimmungsweise der Punkte \(\eta\), deren Gesammtheit ein dem Grössengebiete \(E\) entsprechendes Grössengebiet \(H\) bildet. In Folge der Gleichung (1) entspricht jedem Punkte von \(H\) aber auch nur ein Punkt von \(E\); hätte also \(H\) nur \(2p - 1\), oder weniger Dimensionen, so würde \(E\) nicht \(2p\) Dimensionen haben können. Es hat folglich \(H\) \(2p\) Dimensionen. Die Schlüsse, auf welche sich unser Satz stützt, bleiben daher anwendbar für beliebige Lagen der Punkte \(\eta\) innerhalb endlicher Gebiete, und die Gleichung
\[
\vartheta\left(-\sum_1^{p-1} \alpha_1^{(\mu)}, -\sum_1^{p-1} \alpha_2^{(\mu)}, \Wdots{3}, -\sum_1^{p-1} \alpha_p^{(\mu)}\right) = 0
\]
\noindent gilt für beliebige Lagen der Punkte \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-1}\) innerhalb endlicher Gebiete und folglich allgemein.

\begin{center}
3.
\end{center}

Hieraus folgt, dass sich das Grössensystem \((e_1, e_2, \Wdots{3}, e_p)\) immer und nur auf eine Weise congruent einem Ausdrucke von der Form \(\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^p \alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right)\) setzen lässt, wenn \(\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu - e_\nu)\\ 1\end{array}\right)\) nicht für jeden Werth von \(z\) verschwindet; denn liessen sich die Punkte \(\eta_1, \eta_2, \Wdots{3}, \eta_p\) auf mehr als eine Weise so bestimmen, dass der Congruenz
\[
\left(\begin{array}{@{}l@{}} p\\ \nu\;(e_\nu)\\ 1\end{array}\right) \equiv \left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^p \alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right)
\]
\noindent genügt wäre, so würde nach dem eben bewiesenen Satze die Function \(\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu - e_\nu)\\ 1\end{array}\right)\) für mehr als \(p\) Punkte verschwinden, ohne identisch gleich Null zu sein, was unmöglich ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0232}{XI}{216}\WHead{L}{216}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0232}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0232}{216}}%
Wenn \(\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu - e_\nu)\\ 1\end{array}\right)\) identisch verschwindet, muss man, um \(\left(\begin{array}{@{}l@{}} p\\ \nu\;(e_\nu)\\ 1\end{array}\right)\) in die obige Form zu setzen,
\[
\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu + \alpha_\nu^{(1)} - u_\nu^{(1)} - e_\nu)\\ 1\end{array}\right)
\]
\noindent betrachten, und wenn diese Function identisch für jeden Werth \(z, \zeta_1, z_1\) verschwindet, die Function
\[
\vartheta\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(u_\nu + \sum_1^2 \alpha_\nu^{(\mu)} - \sum_1^2 u_\nu^{(\mu)} - e_\nu\right)\\ 1\end{array}\right).
\]
\[
\tag*{(1)}
\left\{
\begin{array}{@{}l@{}}
\text{Wir nehmen an, dass}\\[1ex]
\vartheta\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{m} \alpha_\nu^{(p+2-\mu)} - \sum_1^{m-1} u_\nu^{(p-\mu)} - e_\nu\right)\\ 1\end{array}\right)\\[1ex]
\text{identisch verschwindet,}\\[1ex]
\vartheta\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{m+1} \alpha_\nu^{(p+2-\mu)} - \sum_1^{m} u_\nu^{(p-\mu)} - e_\nu\right)\\ 1\end{array}\right)\\[1ex]
\text{aber nicht identisch verschwindet.}
\end{array}
\right.
\]
\noindent Diese letztere Function verschwindet dann, als Function von \(\zeta_{p+1}\) betrachtet, für \(\varepsilon_{p-1}, \varepsilon_{p-2}, \Wdots{3}, \varepsilon_{p-m}\), ausserdem also noch für \(p - m\) Punkte, und bezeichnet man diese mit \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-m}\), so ist
\[
\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(-\sum_{p-m+1}^{p} \alpha_\nu^{(\mu)} + e_\nu\right)\\ 1\end{array}\right) \equiv \left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{p-m} \alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right)
\]
\noindent und diese Punkte \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-m}\) können nur auf eine Weise so bestimmt werden, dass diese Congruenz erfüllt wird, weil sonst die Function für mehr als \(p\) Punkte verschwinden würde. Dieselbe Function verschwindet, als Function von \(z_{p-1}\) betrachtet, ausser für
\[
\eta_{p+1}, \eta_p, \Wdots{3}, \eta_{p-m+1}
\]
\noindent noch für \(p - m - 1\) Punkte, und bezeichnet man diese durch
\[
\varepsilon_1, \varepsilon_2, \Wdots{3}, \varepsilon_{p-m-1},
\]
\noindent so ist
\[
\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(-\sum_{p-m}^{p-2} u_\nu^{(\mu)} - e_\nu\right)\\ 1\end{array}\right) \equiv \left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{p-m-1} u_\nu^{(\mu)}\right)\\ 1\end{array}\right),
\]
\noindent und die Punkte \(\varepsilon_1, \varepsilon_2, \Wdots{3}, \varepsilon_{p-m-1}\) sind durch diese Congruenz völlig bestimmt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0233}{XI}{217}\WHead{R}{217}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0233}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0233}{217}}%
Unter der gemachten Voraussetzung (1) können also, um den Congruenzen
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(e_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p}\alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right)\tag*{(2)}
\]
\noindent und
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(-e_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p-2}u_\nu^{(\mu)}\right)\\ 1\end{array}\right)\tag*{(3)}
\]
\noindent zu genügen, \(m\) von den Punkten \(\eta\) und \(m-1\) von den Punkten \(\varepsilon\) beliebig gewählt werden, dadurch aber sind die übrigen bestimmt. Offenbar gelten diese Sätze auch umgekehrt, d.~h. die Function verschwindet, wenn eine dieser Bedingungen erfüllt ist. Wenn also die Congruenz (2) auf mehr als eine Weise lösbar ist, so ist auch die Congruenz (3) lösbar, und wenn von den Punkten \(\eta\) \(m\), aber nicht mehr, beliebig gewählt werden können, so können von den Punkten \(\varepsilon\) \(m-1\) beliebig gewählt werden und dadurch sind die übrigen bestimmt, und umgekehrt.

Auf ganz ähnlichem Wege ergiebt sich, dass, wenn
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)=0
\]
\noindent ist, die Congruenzen
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p-1}\alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right),\tag*{(4)}
\]
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(-r_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p-1}u_\nu^{(\mu)}\right)\\ 1\end{array}\right)\tag*{(5)}
\]
\noindent immer lösbar sind; und zwar können sowohl von den Punkten \(\eta\) als von den Punkten \(\varepsilon\) \(m\) beliebig gewählt werden, und es sind dadurch die übrigen \(p-1-m\) bestimmt, wenn
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\right)\\ 1\end{array}\right)
\]
\noindent identisch gleich Null ist,
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{m+1}u_\nu^{(\mu)}-\sum_{1}^{m+1}\alpha_\nu^{(\mu)}+r_\nu\right)\\ 1\end{array}\right)
\]
\noindent aber nicht identisch gleich Null ist, wobei der Fall \(m=0\) nicht ausgeschlossen ist. Dieser Satz lässt sich auch umkehren. Wenn also von den Punkten \(\eta\) \(m\) und nicht mehr beliebig gewählt werden können,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0234}{XI}{218}\WHead{L}{218}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0234}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0234}{218}}%
so ist die Voraussetzung desselben erfüllt; und es können folglich auch von den Punkten \(\varepsilon\) \(m\) und nicht mehr beliebig gewählt werden.

\begin{center}4.\end{center}

\[
\left\{\parbox{.84\linewidth}{\hspace*{2em}Bezeichnen wir die Derivirte von\par\centerline{\(\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\)}\noindent nach \(v_\nu\) mit \(\vartheta'_{\nu}\), die zweite Derivirte nach \(v_\nu\) und \(v_\mu\) mit \(\vartheta''_{\nu,\,\mu}\) u.~s.~f.,}\right.\tag*{(1)}
\]
\noindent so sind, wenn
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)
\]
\noindent identisch für jeden Werth von \(z_1\) und \(\zeta_1\) verschwindet, sämmtliche Functionen \(\vartheta'\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\) gleich Null. In der That geht die Gleichung
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)=0,
\]
\noindent wenn \(s_1\) und \(z_1\) unendlich wenig von \(\sigma_1\) und \(\zeta_1\) verschieden sind, über in die Gleichung
\[
\sum_{1}^{p}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)d\alpha_\mu^{(1)}=0.
\]
\noindent Nehmen wir an, dass
\[
du_\mu=\frac{\varphi_\mu(s,\,z)\,dz}{\frac{\partial F}{\partial s}}
\]
\noindent sei, so verwandelt sich diese Gleichung nach Weglassung des Factors \(\frac{d\zeta_1}{\frac{\partial F(\sigma_1,\,\zeta_1)}{\partial\sigma_1}}\) in
\[
\sum_{1}^{p}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(\sigma_1,\,\zeta_1)=0;
\]
\noindent und da zwischen den Functionen \(\varphi\) keine lineare Gleichung mit constanten Coefficienten stattfindet, so folgt hieraus, dass sämmtliche erste Derivirten von \(\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\) für \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=r_\nu)\) verschwinden müssen.

Um den umgekehrten Satz zu beweisen, nehmen wir an, dass \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=r_\nu)\) und \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=t_\nu)\) zwei Werthsysteme seien, für welche die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0235}{XI}{219}\WHead{R}{219}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0235}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0235}{219}}%
Function \(\vartheta\) verschwindet, ohne für \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\) und \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=u_\nu^{(1)}-\alpha_\nu^{(1)}+t_\nu)\) identisch zu verschwinden, und bilden den Ausdruck
\[
\frac{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)}{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)}.\tag*{(2)}
\]

Betrachten wir diesen Ausdruck als Function von \(z_1\), so ergiebt sich, dass er eine algebraische Function von \(z_1\) und zwar eine rationale Function von \(s_1\) und \(z_1\) ist, da Nenner und Zähler in \(T''\) stetig sind und an den Querschnitten dieselben Factoren erlangen. Für \(z_1=\zeta_1\) und \(s_1=\sigma_1\) werden Nenner und Zähler unendlich klein von der zweiten Ordnung, so dass die Function endlich bleibt; die übrigen Werthe aber, für welche Nenner oder Zähler verschwinden, sind, wie oben bewiesen, durch die Werthe der Grössen \(r\) und der Grössen \(t\) völlig bestimmt, also von \(\zeta_1\) ganz unabhängig. Da nun eine algebraische Function durch die Werthe, für welche sie Null und unendlich wird, bis auf einen constanten Factor bestimmt ist, so ist der Ausdruck gleich einer rationalen von \(\zeta_1\) unabhängigen Function von \(s_1\) und \(z_1\), \(\chi(s_1,\,z_1)\), multiplicirt in eine Constante, d.~h. eine von \(z_1\) unabhängige Grösse. Da der Ausdruck symmetrisch in Bezug auf die Grössensysteme \((s_1,\,z_1)\) und \((\sigma_1,\,\zeta_1)\) ist, so ist diese Constante gleich \(\chi(\sigma_1,\,\zeta_1)\), multiplicirt in eine auch von \(\zeta_1\) unabhängige Grösse \(A\). Setzt man nun
\[
\sqrt{A}\,\chi(s,\,z)=\varrho(s,\,z),
\]
\noindent so erhält man für unsern Ausdruck (2) den Werth
\[
\varrho(s_1,\,z_1)\,\varrho(\sigma_1,\,\zeta_1),\tag*{(3)}
\]
\noindent wo \(\varrho(s,\,z)\) eine rationale Function von \(s\) und \(z\) ist.

Um diese zu bestimmen, hat man nur nöthig \(\zeta_1=z_1\) und \(\sigma_1=s_1\) werden zu lassen; es ergiebt sich dann
\[
(\varrho(s_1,\,z_1))^2=\left\{\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)du_\mu^{(1)}}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)du_\mu^{(1)}}\right\}^2
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0236}{XI}{220}\WHead{L}{220}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0236}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0236}{220}}%
\noindent oder nach Ausziehung der Quadratwurzel und Weghebung des Factors \(\frac{dz_1}{\frac{\partial F(s_1,\,z_1)}{\partial s_1}}\)
\[
\varrho(s_1,\,z_1)=\pm\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}.\tag*{(4)}
\]
\noindent Man hat daher aus (3) und (4) die Gleichung
\[
\left\{\begin{array}{@{}l@{}}
\displaystyle\quad\frac{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)}{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)}\\[4ex]
\displaystyle=\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}\cdot\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(\sigma_1,\,\zeta_1)}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)\varphi_\mu(\sigma_1,\,\zeta_1)}.
\end{array}\right.\tag*{(5)}
\]

Aus dieser Gleichung folgt, dass
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)
\]
\noindent für jeden Werth von \(z_1\) und \(\zeta_1\) gleich Null sein muss, wenn die ersten Derivirten der Function \(\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\) für \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=r_\nu)\) sämmtlich verschwinden.

\begin{center}5.\end{center}

Wenn
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{m}\alpha_\nu^{(\mu)}-\sum_{1}^{m}u_\nu^{(\mu)}+r_\nu\right)\\ 1\end{array}\right)\tag*{(1)}
\]
\noindent identisch, d.~h. für jedwede Werthe von \(\begin{array}{@{}c@{}}m\\ \mu\\ 1\end{array}(\sigma_\mu,\,\zeta_\mu)\) und \(\begin{array}{@{}c@{}}m\\ \mu\\ 1\end{array}(s_\mu,\,z_\mu)\), verschwindet, so findet man auf dem oben angegebenen Wege zunächst, indem man \(\zeta_m=z_m\), \(\sigma_m=s_m\) werden lässt, dass die ersten Derivirten der Function
\[
\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\ \text{für}\ \begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}\left(v_\nu=\sum_{1}^{m-1}\alpha_\nu^{(\mu)}-\sum_{1}^{m-1}u_\nu^{(\mu)}+r_\nu\right)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0237}{XI}{221}\WHead{R}{221}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0237}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0237}{221}}%
\noindent sämmtlich verschwinden, dann, indem man \(\zeta_{m-1}-z_{m-1}\), \(\sigma_{m-1}-s_{m-1}\) unendlich klein werden lässt, dass für
\[
\overset{p}{\underset{1}{\nu}}\left(v_\nu=\sum_{1}^{m-2}\alpha_\nu^{(\mu)}-\sum_{1}^{m-2}u_\nu^{(\mu)}+r_\nu\right)
\]
auch die zweiten Derivirten sämmtlich verschwinden; und offenbar ergiebt sich allgemein, dass die Derivirten \(n\)ter Ordnung sämmtlich verschwinden für
\[
\overset{p}{\underset{1}{\nu}}\left(v_\nu=\sum_{1}^{m-n}\alpha_\nu^{(\mu)}-\sum_{1}^{m-n}u_\nu^{(\mu)}+r_\nu\right),
\]
welche Werthe auch die Grössen \(z\) und die Grössen \(\zeta\) haben mögen.

Es folgt hieraus, dass unter der gegenwärtigen Voraussetzung (1) für \(\overset{p}{\underset{1}{\nu}}(v_\nu=r_\nu)\) die ersten bis \(m\)ten Derivirten der Function
\[
\vartheta(v_1, v_2, \Wdots{3}, v_p)
\]
sämmtlich gleich Null sind.

Um zu zeigen, dass dieser Satz auch umgekehrt gilt, beweisen wir zunächst, dass wenn
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m-1}\alpha_\nu^{(\mu)}-\sum_{1}^{m-1}u_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
identisch verschwindet und die Grössen \(\vartheta^{(m)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) sämmtlich gleich Null sind, auch
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}\alpha_\nu^{(\mu)}-\sum_{1}^{m}u_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
identisch verschwinden muss und verallgemeinern zu diesem Zwecke die Gleichung §. 4, (5).

Wir nehmen an, dass
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m-1}u_\nu^{(\mu)}-\sum_{1}^{m-1}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
identisch verschwinde,
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
aber nicht identisch verschwinde, behalten in Bezug auf die Grössen \(t\) die frühere Voraussetzung bei und betrachten den Ausdruck%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0238}{XI}{222}\WHead{L}{222}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0238}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0238}{222}}%
\[
\dfrac{\left\{\begin{array}{l}
\displaystyle\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}\alpha_\nu^{(\mu)}-\sum_{1}^{m}u_\nu^{(\mu)}+r_\nu\Bigr)\right)\times\\[1ex]
\displaystyle\qquad\WRprod_{\varrho,\,\varrho'}\vartheta\left(\overset{p}{\underset{1}{\nu}}(u_\nu^{(\varrho)}-u_\nu^{(\varrho')}+t_\nu)\right)\vartheta\left(\overset{p}{\underset{1}{\nu}}(\alpha_\nu^{(\varrho)}-\alpha_\nu^{(\varrho')}+t_\nu)\right)
\end{array}\right\}}{\left(\WRprod_{1}^{m}\right)^{2}\vartheta\left(\overset{p}{\underset{1}{\nu}}(u_\nu^{(\varrho)}-\alpha_\nu^{(\varrho')}+t_\nu)\right)\vartheta\left(\overset{p}{\underset{1}{\nu}}(\alpha_\nu^{(\varrho)}-u_\nu^{(\varrho')}+t_\nu)\right)}\tag*{(2)}
\]
In diesem Ausdrucke sind unter den Productzeichen sowohl für \(\varrho\), als für \(\varrho'\) sämmtliche Werthe von 1 bis \(m\) zu setzen, im Zähler aber die Fälle, wo \(\varrho=\varrho'\) würde, wegzulassen.

Betrachten wir diesen Ausdruck als Function von \(z_1\), so ergiebt sich, dass er an den Querschnitten den Factor 1 erlangt und folglich eine algebraische Function von \(z_1\) ist. Für \(z_1=\zeta_\varrho\) und \(s_1=\sigma_\varrho\) werden Nenner und Zähler unendlich klein von der zweiten Ordnung, der Bruch bleibt also endlich; die übrigen Werthe aber, für welche Zähler und Nenner verschwinden, sind durch die Grössen \(\overset{m}{\underset{2}{\mu}}(s_\mu, z_\mu)\), die Grössen \(r\) und die Grössen \(t\), wie oben (§. 3) bewiesen, völlig bestimmt, und folglich von den Grössen \(\zeta\) ganz unabhängig. Da der Ausdruck nun eine symmetrische Function von den Grössen \(z\) ist, so gilt dasselbe für jedes beliebige \(z_\mu\): er ist eine algebraische Function von \(z_\mu\), und die Werthe dieser Grösse, für welche er unendlich gross oder unendlich klein wird, sind von den Grössen \(\zeta\) unabhängig. Er ist daher gleich einer von den Grössen \(\zeta\) unabhängigen algebraischen Function der Grössen \(z\), \(\chi(z_1, z_2, \Wdots{3}, z_m)\), multiplicirt in einen von den Grössen \(z\) unabhängigen Factor. Da er aber ungeändert bleibt, wenn man die Grössen \(z\) mit den Grössen \(\zeta\) vertauscht, so ist dieser Factor gleich \(\chi(\zeta_1, \zeta_2, \Wdots{3}, \zeta_m)\), multiplicirt mit einer von den Grössen \(z\) und den Grössen \(\zeta\) unabhängigen Constanten \(A\); und wir können daher, wenn wir \(\sqrt{A}\,\chi(z_1, z_2, \Wdots{3}, z_m)=\psi(z_1, z_2, \Wdots{3}, z_m)\) setzen, unserm Ausdrucke (2) die Form
\[
\psi(z_1, z_2, \Wdots{3}, z_m)\,\psi(\zeta_1, \zeta_2, \Wdots{3}, \zeta_m)\tag*{(3)}
\]
geben, wo \(\psi(z_1, z_2, \Wdots{3}, z_m)\) eine algebraische von den Grössen \(\zeta\) unabhängige Function der Grössen \(z\) ist, welche in Folge ihrer Verzweigungsart sich rational in \(\overset{m}{\underset{1}{\mu}}(s_\mu, z_\mu)\) ausdrücken lassen muss. Lässt man nun die Punkte \(\eta\) mit den Punkten \(\varepsilon\) zusammenfallen, so dass die Grössen \(\zeta_\mu-z_\mu\) und die Grössen \(\sigma_\mu-s_\mu\) sämmtlich unendlich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0239}{XI}{223}\WHead{R}{223}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0239}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0239}{223}}%
klein werden, so ergiebt sich, wenn man die Derivirten von \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) wie oben (§. 4, (1)) bezeichnet,
\[
\psi(z_1, z_2, \Wdots{3}, z_m)=\pm\dfrac{\biggl(\sum_{1}^{p}\biggr)^{m}\vartheta^{(m)}_{\nu_1, \nu_2, \Wdots{3}, \nu_m}\left(\overset{p}{\underset{1}{\varrho}}(r_\varrho)\right)du_{\nu_1}^{(1)}\,du_{\nu_2}^{(2)}\,\Wdots{3}\,du_{\nu_m}^{(m)}}{\WRprod_{\mu=1}^{\mu=m}\sum_{\nu=1}^{\nu=p}\vartheta'_\nu\left(\overset{p}{\underset{1}{\varrho}}(r_\varrho)\right)\Sic{38}du_\nu^{(\mu)}},\tag*{(4)}
\]
wo die Summationen im Zähler sich auf \(\nu_1, \nu_2, \Wdots{3}, \nu_m\) beziehen. Es ist kaum nöthig zu bemerken, dass die Wahl des Vorzeichens gleichgültig ist, da sie auf den Werth von \(\psi(z_1, z_2, \Wdots{3}, z_m)\,\psi(\zeta_1, \zeta_2, \Wdots{3}, \zeta_m)\) keinen Einfluss hat, und dass statt der Grössen \(du_1^{(\mu)}\), \(du_2^{(\mu)}\), \(\Wdots{3}\), \(du_p^{(\mu)}\) auch, im Zähler und Nenner gleichzeitig, die ihnen proportionalen Grössen \(\varphi_1(s_\mu, z_\mu)\), \(\varphi_2(s_\mu, z_\mu)\), \(\Wdots{3}\), \(\varphi_p(s_\mu, z_\mu)\) eingeführt werden können.

Aus der in (2), (3) und (4) enthaltenen Gleichung, welche für den Fall bewiesen ist, dass
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m-1}u_\nu^{(\mu)}-\sum_{1}^{m-1}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
gleich Null und
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
von Null verschieden ist, folgt, dass
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
nicht von Null verschieden sein kann, wenn die Functionen \(\vartheta^{(m)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) sämmtlich gleich Null sind.

Wenn also die Functionen \(\vartheta^{(m+1)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) sämmtlich gleich Null sind, so folgt aus der Gültigkeit der Gleichung
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{n}u_\nu^{(\mu)}-\sum_{1}^{n}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)=0
\]
für \(n=m\) ihre Gültigkeit für \(n=m+1\). Gilt daher die Gleichung für \(n=0\), oder ist \(\vartheta\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)=0\), und verschwinden die ersten bis%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0240}{XI}{224}\WHead{L}{224}{XI. Ueber das Verschwinden der Theta-Functionen.}}%
\Folio{R-0240}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0240}{224}}%
\(m\)ten Derivirten der Function \(\vartheta\left(\overset{p}{\underset{1}{\nu}}(v_\nu)\right)\) für \(\overset{p}{\underset{1}{\nu}}(v_\nu=r_\nu)\) sämmtlich, die \((m+1)\)ten aber nicht sämmtlich, so gilt die Gleichung auch für alle grösseren Werthe von \(n\) bis \(n=m\), aber nicht für \(n=m+1\); denn aus \(\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum\limits_{1}^{m+1}u_\nu^{(\mu)}-\sum\limits_{1}^{m+1}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)=0\) würde, wie wir vorher schon gefunden hatten, folgen, dass die Grössen \(\vartheta^{(m+1)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) sämmtlich verschwinden müssten.

\begin{center}
6.
\end{center}

Fassen wir das eben Bewiesene mit dem Früheren zusammen, so erhalten wir folgendes Resultat:

Ist \(\vartheta(r_1, r_2, \Wdots{3}, r_p)=0\), so lassen sich \((p-1)\) Punkte \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-1}\) so bestimmen, dass
\[
(r_1, r_2, \Wdots{3}, r_p)\equiv\left(\sum_{1}^{p-1}\alpha_1^{(\mu)},\ \sum_{1}^{p-1}\alpha_2^{(\mu)},\ \Wdots{3},\ \sum_{1}^{p-1}\alpha_p^{(\mu)}\right);
\]
und umgekehrt.

Wenn ausser der Function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) auch ihre ersten bis \(m\)ten Derivirten für \(v_1=r_1\), \(v_2=r_2\), \(\Wdots{3}\), \(v_p=r_p\) sämmtlich gleich Null, die \((m+1)\)ten aber nicht sämmtlich gleich Null sind, so können \(m\) von diesen Punkten \(\eta\), ohne dass die Grössen \(r\) sich ändern, beliebig gewählt werden und dadurch sind die übrigen \(p-1-m\) völlig bestimmt.

Und umgekehrt:

Wenn \(m\) und nicht mehr von den Punkten \(\eta\), ohne dass sich die Grössen \(r\) ändern, beliebig gewählt werden können, so sind ausser der Function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) auch ihre ersten bis \(m\)ten Derivirten für \(v_1=r_1\), \(v_2=r_2\), \(\Wdots{3}\), \(v_p=r_p\) sämmtlich gleich Null, die \((m+1)\)ten aber nicht sämmtlich gleich Null.

Die vollständige Untersuchung aller besondern Fälle, welche bei dem Verschwinden einer \(\vartheta\)-Function eintreten können, war weniger nöthig wegen der besondern Systeme von gleichverzweigten algebraischen Functionen, für welche diese Fälle eintreten, als vielmehr deshalb, weil ohne diese Untersuchung Lücken in dem Beweise der Sätze entstehen würden, welche auf unsern Satz über das Verschwinden einer \(\vartheta\)-Function gegründet werden.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0241,level=1]{Second division}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0241}{Div2}{225}\WHead{N}{}{}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{15}}%
\PrintInfo{\WPage{R}{0242}{Div2}{226}\WHead{N}{}{}}%
\Folio{R-0241}{Works\enspace / \enspace Second division}{rie-contents}{\PrintNumber{R-0241}{225}--\PrintNumber{R-0242}{226}}%
\begin{center}
{\Large Zweite Abtheilung.}
\end{center}

\WRule[.08\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0243,level=1]{XII. Representation by a trigonometric series}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0243}{XII}{227}\WHead{N}{}{}\WSig{}{15*}}%
\Folio{R-0243}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0243}{227}}%
\begin{center}
{\Large XII.\par}

\medskip
{\large Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe.\par}

\medskip
{\small (Aus dem dreizehnten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)\WMark{*)}\PrintNote{R-0243-1}{227}{\WMark{*)}\, Diese Abhandlung ist im Jahre 1854 von dem Verfasser behufs seiner Habilitation an der Universität zu Göttingen der philosophischen Facultät eingereicht. Wiewohl der Verfasser ihre Veröffentlichung, wie es scheint, nicht beabsichtigt hat, so wird doch die hiermit erfolgende Herausgabe derselben in gänzlich ungeänderter Form sowohl durch das hohe Interesse des Gegenstandes an sich als durch die in ihr niedergelegte Behandlungsweise der wichtigsten Principien der Infinitesimal-Analysis wohl hinlänglich gerechtfertigt erscheinen.\par Braunschweig, im Juli 1867.\hfill R. \textls{Dedekind}.}\par}
\end{center}

Der folgende Aufsatz über die trigonometrischen Reihen besteht aus zwei wesentlich verschiedenen Theilen. Der erste Theil enthält eine Geschichte der Untersuchungen und Ansichten über die willkürlichen (graphisch gegebenen) Functionen und ihre Darstellbarkeit durch trigonometrische Reihen. Bei ihrer Zusammenstellung war es mir vergönnt, einige Winke des berühmten Mathematikers zu benutzen, welchem man die erste gründliche Arbeit über diesen Gegenstand verdankt. Im zweiten Theile liefere ich über die Darstellbarkeit einer Function durch eine trigonometrische Reihe eine Untersuchung, welche auch die bis jetzt noch unerledigten Fälle umfasst. Es war nöthig, ihr einen kurzen Aufsatz über den Begriff eines bestimmten Integrales und den Umfang seiner Gültigkeit voraufzuschicken.

\begin{center}
\RDest{hist-6290}\textbf{Geschichte der Frage über die Darstellbarkeit einer willkürlich gegebenen Function durch eine trigonometrische Reihe.}

\medskip
\RDest{hist-6293}1.
\end{center}

Die von \textls{Fourier} so genannten trigonometrischen Reihen, d. h. die Reihen von der Form
\[
\begin{aligned}
a_1 \sin x + a_2 \sin 2x + a_3 \sin 3x + \cdots\\
{}+ \tfrac{1}{2} b_0 + b_1 \cos x + b_2 \cos 2x + b_3 \cos 3x + \cdots
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0244}{XII}{228}\WHead{L}{228}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0244}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0244}{228}}%
\noindent spielen in demjenigen Theile der Mathematik, wo ganz willkürliche Functionen vorkommen, eine bedeutende Rolle; ja, es lässt sich mit Grund behaupten, dass die wesentlichsten Fortschritte in diesem für die Physik so wichtigen Theile der Mathematik von der klareren Einsicht in die Natur dieser Reihen abhängig gewesen sind. Schon gleich bei den ersten mathematischen Untersuchungen, die auf die Betrachtung willkürlicher Functionen führten, kam die Frage zur Sprache, ob sich eine solche ganz willkürliche Function durch eine Reihe von obiger Form ausdrücken lasse.

Es geschah dies in der Mitte des vorigen Jahrhunderts bei Gelegenheit der Untersuchungen über die schwingenden Saiten, mit welchen sich damals die berühmtesten Mathematiker beschäftigten. Ihre Ansichten über unsern Gegenstand lassen sich nicht wohl darstellen, ohne auf dieses Problem einzugehen.

Unter gewissen Voraussetzungen, die in der Wirklichkeit näherungsweise zutreffen, wird bekanntlich die Form einer gespannten in einer Ebene schwingenden Saite, wenn \(x\) die Entfernung eines unbestimmten ihrer Punkte von ihrem Anfangspunkte, \(y\) seine Entfernung aus der Ruhelage zur Zeit \(t\) bedeutet, durch die partielle Differentialgleichung
\[
\frac{\partial^2 y}{\partial t^2} = \alpha\alpha \frac{\partial^2 y}{\partial x^2}
\]
bestimmt, wo \(\alpha\) von \(t\) und bei einer überall gleich dicken Saite von \(x\) unabhängig ist.

Der erste, welcher eine allgemeine Lösung dieser Differentialgleichung gab, war d'\textls{Alembert}.

Er zeigte\WMark{*)}\PrintNote{R-0244-1}{228}{\WMark{*)}\, Mémoires de l'académie de Berlin. 1747. pag. 214.}, dass jede Function von \(x\) und \(t\), welche für \(y\) gesetzt, die Gleichung zu einer identischen macht, in der Form
\[
f(x + \alpha t) + \varphi(x - \alpha t)
\]
enthalten sein müsse, wie sich dies durch Einführung der unabhängig veränderlichen Grössen \(x + \alpha t\), \(x - \alpha t\) anstatt \(x\), \(t\) ergiebt, wodurch
\[
\frac{\partial^2 y}{\partial x^2} - \frac{1}{\alpha\alpha}\frac{\partial^2 y}{\partial t^2} \quad\text{in}\quad 4\,\frac{\partial\frac{\partial y}{\partial(x + \alpha t)}}{\partial(x - \alpha t)}
\]
übergeht.

Ausser dieser partiellen Differentialgleichung, welche sich aus den allgemeinen Bewegungsgesetzen ergiebt, muss nun \(y\) noch die Bedingung erfüllen, in den Befestigungspunkten der Saite stets \(= 0\) zu sein; man hat also, wenn in dem einen dieser Punkte \(x = 0\), in dem andern \(x = l\) ist,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\rightskip=0pt plus .36em\relax%
\PrintInfo{\WPage{R}{0245}{XII}{229}\WHead{R}{229}{durch eine trigonometrische Reihe.}}%
\Folio{R-0245}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0245}{229}}%
\[
f(\alpha t) = -\varphi(-\alpha t),\quad f(l + \alpha t) = -\varphi(l - \alpha t)
\]
und folglich
\[
\begin{gathered}
f(z) = -\varphi(-z) = -\varphi(l - (l + z)) = f(2l + z),\\
y = f(\alpha t + x) - f(\alpha t - x).
\end{gathered}
\]

Nachdem d'\textls{Alembert} dies für die allgemeine Lösung des Problems geleistet hatte, beschäftigt er sich in einer Fortsetzung\WMark{*)}\PrintNote{R-0245-1}{229}{\WMark{*)}\, Ibid. pag. 220.} seiner Abhandlung mit der Gleichung \(f(z) = f(2l + z)\); d. h. er sucht analytische Ausdrücke, welche unverändert bleiben, wenn \(z\) um \(2l\) wächst.

Es war ein wesentliches Verdienst \textls{Euler}'s, der im folgenden Jahrgange der Berliner Abhandlungen\WMark{**)}\PrintNote{R-0245-2}{229}{\WMark{**)}\, Mémoires de l'académie de Berlin. 1748. pag. 69.} eine neue Darstellung dieser d'\textls{Alembert}'schen Arbeiten gab, dass er das Wesen der Bedingungen, welchen die Function \(f(z)\) genügen muss, richtiger erkannte. Er bemerkte, dass der Natur des Problems nach die Bewegung der Saite vollständig bestimmt sei, wenn für irgend einen Zeitpunkt die Form der Saite und die Geschwindigkeit jedes Punktes \(\Bigl(\)also \(y\) und \(\frac{\partial y}{\partial t}\Bigr)\) gegeben seien, und zeigte, dass sich, wenn man diese beiden Functionen sich durch willkürlich gezogene Curven bestimmt denkt, daraus stets durch eine einfache geometrische Construction die d'\textls{Alembert}'sche Function \(f(z)\) finden lässt. In der That, nimmt man an, dass für
\[
t = 0,\ y = g(x)\ \text{ und }\ \frac{\partial y}{\partial t} = h(x)
\]
sei, so erhält man für die Werthe von \(x\) zwischen \(0\) und \(l\)
\[
f(x) - f(-x) = g(x),\quad f(x) + f(-x) = \frac{1}{\alpha}\int h(x)\,dx
\]
und folglich die Function \(f(z)\) zwischen \(-l\) und \(l\); hieraus aber ergiebt sich ihr Werth für jeden andern Werth von \(z\) vermittelst der Gleichung
\[
f(z) = f(2l + z).
\]
Dies ist in abstracten, aber jetzt allgemein geläufigen Begriffen dargestellt, die \textls{Euler}'sche Bestimmung der Function \(f(z)\).

Gegen diese Ausdehnung seiner Methode durch \textls{Euler} verwahrte sich indess d'\textls{Alembert} sofort\WMark{***)}\PrintNote{R-0245-3}{229}{\WMark{***)}\, Mémoires de l'académie de Berlin. 1750. pag. 358. En effet on ne peut ce me semble exprimer \(y\) analytiquement d'une manière plus générale, qu'en la supposant une fonction de \(t\) et de \(x\). Mais dans cette supposition on ne trouve la solution du problème que pour les cas où les différentes figures de la corde vibrante peuvent être renfermées dans une seule et même équation.}, weil seine Methode nothwendig voraussetze, dass \(y\) sich in \(t\) und \(x\) analytisch ausdrücken lasse.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0246}{XII}{230}\WHead{L}{230}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0246}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0246}{230}}%
Ehe eine Antwort \textls{Euler}'s hierauf erfolgte, erschien eine dritte von diesen beiden ganz verschiedene Behandlung dieses Gegenstandes von Daniel \textls{Bernoulli}\WMark{*)}\PrintNote{R-0246-1}{230}{\WMark{*)}\, Mémoires de l'académie de Berlin. 1753. p. 147.}. Schon vor d'\textls{Alembert} hatte \textls{Taylor}\WMark{**)}\PrintNote{R-0246-2}{230}{\WMark{**)}\, Taylor de methodo incrementorum.} gesehen, dass \(\frac{\partial^2 y}{\partial t^2} = \alpha\alpha\frac{\partial^2 y}{\partial x^2}\) und zugleich \(y\) für \(x = 0\) und für \(x = l\) stets gleich \(0\) sei, wenn man \(y = \sin\frac{n\pi x}{l}\cos\frac{n\pi\alpha t}{l}\) und hierin für \(n\) eine ganze Zahl setze. Er erklärte hieraus die physikalische Thatsache, dass eine Saite ausser ihrem Grundtone auch den Grundton einer \(\frac{1}{2}\), \(\frac{1}{3}\), \(\frac{1}{4}\), \Wdots{3} so langen (übrigens ebenso beschaffenen) Saite geben könne, und hielt seine particuläre Lösung für allgemein, d. h. er glaubte, die Schwingung der Saite würde stets, wenn die ganze Zahl \(n\) der Höhe des Tons gemäss bestimmt würde, wenigstens sehr nahe durch die Gleichung ausgedrückt. Die Beobachtung, dass eine Saite ihre verschiedenen Töne gleichzeitig geben könne, führte nun \textls{Bernoulli} zu der Bemerkung, dass die Saite (der Theorie nach) auch der Gleichung
\[
y = \Wsum a_n \sin\frac{n\pi x}{l}\cos\frac{n\pi\alpha}{l}(t - \beta_n)
\]
gemäss schwingen könne, und weil sich aus dieser Gleichung alle beobachteten Modificationen der Erscheinung erklären liessen, so hielt er sie für die allgemeinste\WMark{***)}\PrintNote{R-0246-3}{230}{\WMark{***)}\, l. c. p. 157. art. XIII.}. Um diese Ansicht zu stützen, untersuchte er die Schwingungen eines masselosen gespannten Fadens, der in einzelnen Punkten mit endlichen Massen beschwert ist, und zeigte, dass die Schwingungen desselben stets in eine der Zahl der Punkte gleiche Anzahl von solchen Schwingungen zerlegt werden kann, deren jede für alle Massen gleich lange dauert.

Diese Arbeiten \textls{Bernoulli}'s veranlassten einen neuen Aufsatz \textls{Euler}'s, welcher unmittelbar nach ihnen unter den Abhandlungen der Berliner Akademie abgedruckt ist\WMark{\textdagger)}\PrintNote{R-0246-4}{230}{\WMark{\textdagger)}\, Mémoires de l'académie de Berlin. 1753. p. 196.}. Er hält darin d'\textls{Alembert} gegenüber fest\WMark{\textdagger\textdagger)}\PrintNote{R-0246-5}{230}{\WMark{\textdagger\textdagger)}\, l. c. p. 214.}, dass die Function \(f(z)\) eine zwischen den Grenzen \(-l\) und \(l\) ganz willkürliche sein könne, und bemerkt\WMark{\textdagger\textdagger\textdagger)}\PrintNote{R-0246-6}{230}{\WMark{\textdagger\textdagger\textdagger)}\, l. c. art. III--X.}, dass \textls{Bernoulli}'s Lösung (welche er schon früher als eine besondere aufgestellt hatte) dann allgemein sei und zwar nur dann allgemein sei, wenn die Reihe
\[
\begin{aligned}
a_1 \sin\frac{x\pi}{l} + a_2 \sin\frac{2x\pi}{l} + \cdots\\
{}+ \tfrac{1}{2} b_0 + b_1 \cos\frac{x\pi}{l} + b_2 \cos\frac{2x\pi}{l} + \cdots
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0247}{XII}{231}\WHead{R}{231}{durch eine trigonometrische Reihe.}}%
\Folio{R-0247}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0247}{231}}%
\noindent für die Abscisse \(x\) die Ordinate einer zwischen den Abscissen \(0\) und \(l\) ganz willkürlichen Curve darstellen könne. Nun wurde es damals von Niemand bezweifelt, dass alle Umformungen, welche man mit einem analytischen Ausdrucke --- er sei endlich oder unendlich --- vornehmen könne, für jedwede Werthe der unbestimmten Grössen gültig seien oder doch nur in ganz speciellen Fällen unanwendbar würden. Es schien daher unmöglich, eine algebraische Curve oder überhaupt eine analytisch gegebene nicht periodische Curve durch obigen Ausdruck darzustellen, und \textls{Euler} glaubte daher, die Frage gegen \textls{Bernoulli} entscheiden zu müssen.

Der Streit zwischen \textls{Euler} und \textls{d'Alembert} war indess noch immer unerledigt. Dies veranlasste einen jungen, damals noch wenig bekannten Mathematiker, \textls{Lagrange}, die Lösung der Aufgabe auf einem ganz neuen Wege zu versuchen, auf welchem er zu \textls{Euler}'s Resultaten gelangte. Er unternahm es\WMark{*)}\PrintNote{R-0247-1}{231}{\WMark{*)}\, Miscellanea Taurinensia. Tom. I. Recherches sur la nature et la propagation du son.}, die Schwingungen eines masselosen Fadens zu bestimmen, welcher mit einer endlichen unbestimmten Anzahl gleich grosser Massen in gleich grossen Abständen beschwert ist, und untersuchte dann, wie sich diese Schwingungen ändern, wenn die Anzahl der Massen in's Unendliche wächst. Mit welcher Gewandtheit, mit welchem Aufwande analytischer Kunstgriffe er aber auch den ersten Theil dieser Untersuchung durchführte, so liess der Uebergang vom Endlichen zum Unendlichen doch viel zu wünschen übrig, so dass \textls{d'Alembert} in einer Schrift, welche er an die Spitze seiner opuscules mathématiques stellte, fortfahren konnte, \textls{seiner} Lösung den Ruhm der grössten Allgemeinheit zu vindiciren. Die Ansichten der damaligen berühmten Mathematiker waren und blieben daher in dieser Sache getheilt; denn auch in spätern Arbeiten behielt jeder im Wesentlichen seinen Standpunkt bei.

Um also schliesslich ihre bei Gelegenheit dieses Problems entwickelten Ansichten über die willkürlichen Functionen und über die Darstellbarkeit derselben durch eine trigonometrische Reihe zusammenzustellen, so hatte \textls{Euler} zuerst diese Functionen in die Analysis eingeführt und, auf geometrische Anschauung gestützt, die Infinitesimalrechnung auf sie angewandt. \textls{Lagrange}\WMark{**)}\PrintNote{R-0247-2}{231}{\WMark{**)}\, Miscellanea Taurinensia. Tom. II. Pars math. pag. 18.} hielt \textls{Euler}'s Resultate (seine geometrische Construction des Schwingungsverlaufs) für richtig; aber ihm genügte die \textls{Euler}'sche geometrische Behandlung dieser%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0248}{XII}{232}\WHead{L}{232}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0248}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0248}{232}}%
Functionen nicht. \textls{D'Alembert}\WMark{*)}\PrintNote{R-0248-1}{232}{\WMark{*)}\, Opuscules mathématiques p. d'Alembert. Tome premier. 1761. pag. 16. art. VII---XX.} dagegen ging auf die \textls{Euler}'sche Auffassungsweise der Differentialgleichung ein und beschränkte sich, die Richtigkeit seiner Resultate anzufechten, weil man bei ganz willkürlichen Functionen nicht wissen könne, ob ihre Differentialquotienten stetig seien. Was die \textls{Bernoulli}'sche Lösung betraf, so kamen alle drei darin überein, sie nicht für allgemein zu halten; aber während \textls{d'Alembert}\WMark{**)}\PrintNote{R-0248-2}{232}{\WMark{**)}\, Opuscules mathématiques. Tome I. pag. 42. art. XXIV.}, um \textls{Bernoulli}'s Lösung für minder allgemein, als die seinige, erklären zu können, behaupten musste, dass auch eine analytisch gegebene periodische Function sich nicht immer durch eine trigonometrische Reihe darstellen lasse, glaubte \textls{Lagrange}\WMark{***)}\PrintNote{R-0248-3}{232}{\WMark{***)}\, Misc. Taur. Tom. III. Pars math. pag. 221. art. XXV.} diese Möglichkeit beweisen zu können.

\begin{center}\RDest{hist-6400}2.\end{center}

Fast fünfzig Jahre vergingen, ohne dass in der Frage über die analytische Darstellbarkeit willkürlicher Functionen ein wesentlicher Fortschritt gemacht wurde. Da warf eine Bemerkung \textls{Fourier}'s ein neues Licht auf diesen Gegenstand; eine neue Epoche in der Entwicklung dieses Theils der Mathematik begann, die sich bald auch äusserlich in grossartigen Erweiterungen der mathematischen Physik kund that. \textls{Fourier} bemerkte, dass in der trigonometrischen Reihe
\[
f(x)=\left\{\begin{array}{r}
a_1\sin x+a_2\sin 2x+\Wcdots{3}\\
+\frac{1}{2}\,b_0+b_1\cos x+b_2\cos 2x+\Wcdots{3}
\end{array}\right.
\]
die Coefficienten sich durch die Formeln
\[
a_n=\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(x)\sin nxdx,\quad b_n=\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(x)\cos nxdx
\]
bestimmen lassen. Er sah, dass diese Bestimmungsweise auch anwendbar bleibe, wenn die Function \(f(x)\) ganz willkürlich gegeben sei; er setzte für \(f(x)\) eine so genannte discontinuirliche Function (die Ordinate einer gebrochenen Linie für die Abscisse \(x\)) und erhielt so eine Reihe, welche in der That stets den Werth der Function gab.

Als \textls{Fourier} in einer seiner ersten Arbeiten über die Wärme, welche er der französischen Akademie vorlegte\WMark{\dag)}\PrintNote{R-0248-4}{232}{\WMark{\dag)}\, Bulletin des sciences p. la soc. philomatique. Tome I. p. 112.}, (21. Dec. 1807) zuerst den Satz aussprach, dass eine ganz willkürlich (graphisch) gegebene Function sich durch eine trigonometrische Reihe ausdrücken lasse,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0249}{XII}{233}\WHead{R}{233}{durch eine trigonometrische Reihe.}}%
\Folio{R-0249}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0249}{233}}%
war diese Behauptung dem greisen \textls{Lagrange} so unerwartet, dass er ihr auf das Entschiedenste entgegentrat. Es soll\WMark{*)}\PrintNote{R-0249-1}{233}{\WMark{*)}\, Nach einer mündlichen Mittheilung des Herrn Professor Dirichlet.} sich hierüber noch ein Schriftstück im Archiv der Pariser Akademie befinden. Dessenungeachtet verweist\WMark{**)}\PrintNote{R-0249-2}{233}{\WMark{**)}\, Unter Andern in dem verbreiteten Traité de mécanique Nro. 323. p. 638.} \textls{Poisson} überall, wo er sich der trigonometrischen Reihen zur Darstellung willkürlicher Functionen bedient, auf eine Stelle in \textls{Lagrange}'s Arbeiten über die schwingenden Saiten, wo sich diese Darstellungsweise finden soll. Um diese Behauptung, die sich nur aus der bekannten Rivalität zwischen \textls{Fourier} und \textls{Poisson} erklären lässt\WMark{***)}\PrintNote{R-0249-3}{233}{\WMark{***)}\, Der Bericht im bulletin des sciences über die von Fourier der Akademie vorgelegte Abhandlung ist von Poisson.}, zu widerlegen, sehen wir uns genöthigt, noch einmal auf die Abhandlung \textls{Lagrange}'s zurückzukommen; denn über jenen Vorgang in der Akademie findet sich nichts veröffentlicht.

Man findet in der That an der von \textls{Poisson} citirten Stelle\WMark{\dag)}\PrintNote{R-0249-4}{233}{\WMark{\dag)}\, Misc. Taur. Tom. III. Pars math. pag. 261.} die Formel:
\[
\begin{array}{r}
\text{„}y=2{\textstyle\int}Y\sin X\pi\,dX\times\sin x\pi+2{\textstyle\int}Y\sin 2X\pi\,dX\times\sin 2x\pi\\
+2{\textstyle\int}Y\sin 3X\pi\,dX\times\sin 3x\pi+\text{etc.}+2{\textstyle\int}Y\sin nX\pi\,dX\times\sin nx\pi,
\end{array}
\]
de sorte que, lorsque \(x=X\), on aura \(y=Y\), \(Y\) étant l'ordonnée qui répond à l'abscisse \(X\).“

Diese Formel sieht nun allerdings ganz so aus wie die \textls{Fourier}'sche Reihe, so dass bei flüchtiger Ansicht eine Verwechselung leicht möglich ist; aber dieser Schein rührt bloss daher, weil \textls{Lagrange} das Zeichen \(\int dX\) anwandte, wo er heute das Zeichen \(\Wsum\Delta X\) angewandt haben würde. Sie giebt die Lösung der Aufgabe, die endliche Sinusreihe
\[
a_1\sin x\pi+a_2\sin 2x\pi+\Wcdots{3}+a_n\sin nx\pi
\]
so zu bestimmen, dass sie für die Werthe
\[
\frac{1}{n+1},\ \frac{2}{n+1},\ \Wcdots{3},\ \frac{n}{n+1}
\]
von \(x\), welche \textls{Lagrange} unbestimmt durch \(X\) bezeichnet, gegebene Werthe erhält. Hätte \textls{Lagrange} in dieser Formel \(n\) unendlich gross werden lassen, so wäre er allerdings zu dem \textls{Fourier}'schen Resultat gelangt. Wenn man aber seine Abhandlung durchliest, so sieht man, dass er weit davon entfernt ist zu glauben, eine ganz willkürliche Function lasse sich wirklich durch eine unendliche Sinusreihe darstellen. Er hatte vielmehr die ganze Arbeit gerade unternommen, weil er glaubte, diese willkürlichen Functionen liessen sich nicht durch eine%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0250}{XII}{234}\WHead{L}{234}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0250}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0250}{234}}%
Formel ausdrücken, und von der trigonometrischen Reihe glaubte er, dass sie jede analytisch gegebene periodische Function darstellen könne. Freilich erscheint es uns jetzt kaum denkbar, dass \textls{Lagrange} von seiner Summenformel nicht zur \textls{Fourier}'schen Reihe gelangt sein sollte; aber dies erklärt sich daraus, dass durch den Streit zwischen \textls{Euler} und \textls{d'Alembert} sich bei ihm im Voraus eine bestimmte Ansicht über den einzuschlagenden Weg gebildet hatte. Er glaubte das Schwingungsproblem für eine unbestimmte endliche Anzahl von Massen erst vollständig absolviren zu müssen, bevor er seine Grenzbetrachtungen anwandte. Diese erfordern eine ziemlich ausgedehnte Untersuchung\WMark{*)}\PrintNote{R-0250-1}{234}{\WMark{*)}\, Misc. Taur. Tom. III. Pars math. S. 251.}, welche unnöthig war, wenn er die \textls{Fourier}'sche Reihe kannte.

Durch \textls{Fourier} war nun zwar die Natur der trigonometrischen Reihen vollkommen richtig erkannt\WMark{**)}\PrintNote{R-0250-2}{234}{\WMark{**)}\, Bulletin d. sc. Tom. I. p. 115. Les coefficients \(a\), \(a'\), \(a''\), \Wdots{3}, étant ainsi déterminés etc.}; sie wurden seitdem in der mathematischen Physik zur Darstellung willkürlicher Functionen vielfach angewandt, und in jedem einzelnen Falle überzeugte man sich leicht, dass die \textls{Fourier}'sche Reihe wirklich gegen den Werth der Function convergire; aber es dauerte lange, ehe dieser wichtige Satz allgemein bewiesen wurde.

Der Beweis, welchen \textls{Cauchy} in einer der Pariser Akademie am 27. Febr. 1826 vorgelesenen Abhandlung gab\WMark{***)}\PrintNote{R-0250-3}{234}{\WMark{***)}\, Mémoires de l'ac. d. sc. de Paris. Tom. VI. p. 603.}, ist unzureichend, wie \textls{Dirichlet} gezeigt hat\WMark{\dag)}\PrintNote{R-0250-4}{234}{\WMark{\dag)}\, Crelle Journal für die Mathematik. Bd. IV. p. 157 \& 158.}. \textls{Cauchy} setzt voraus, dass, wenn man in der willkürlich gegebenen periodischen Function \(f(x)\) für \(x\) ein complexes Argument \(x+yi\) setzt, diese Function für jeden Werth von \(y\) endlich sei. Dies findet aber \textls{nur} Statt, wenn die Function gleich einer constanten Grösse ist. Man sieht indess leicht, dass diese Voraussetzung für die ferneren Schlüsse nicht nothwendig ist. Es reicht hin, wenn eine Function \(\varphi(x+yi)\) vorhanden ist, welche für alle positiven Werthe von \(y\) endlich ist und deren reeller Theil für \(y=0\) der gegebenen periodischen Function \(f(x)\) gleich wird. Will man diesen Satz, der in der That richtig ist\WMark{\dag\dag)}\PrintNote{R-0250-5}{234}{\WMark{\dag\dag)}\, Der Beweis findet sich in der Inauguraldissertation des Verfassers.}, voraussetzen, so führt allerdings der von \textls{Cauchy} eingeschlagene Weg zum Ziele, wie umgekehrt dieser Satz sich aus der \textls{Fourier}'schen Reihe ableiten lässt.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0251}{XII}{235}\WHead{R}{235}{durch eine trigonometrische Reihe.}}%
\Folio{R-0251}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0251}{235}}%
\begin{center}\RDest{hist-6457}3.\end{center}

Erst im Januar 1829 erschien im Journal von \textls{Crelle}\WMark{*)}\PrintNote{R-0251-1}{235}{\WMark{*)}\, Bd. IV. pag. 157.} eine Abhandlung von \textls{Dirichlet}, worin für Functionen, die durchgehends eine Integration zulassen und nicht unendlich viele Maxima und Minima haben, die Frage ihrer Darstellbarkeit durch trigonometrische Reihen in aller Strenge entschieden wurde.

Die Erkenntniss des zur Lösung dieser Aufgabe einzuschlagenden Weges ergab sich ihm aus der Einsicht, dass die unendlichen Reihen in zwei wesentlich verschiedene Klassen zerfallen, je nachdem sie, wenn man sämmtliche Glieder positiv macht, convergent bleiben oder nicht. In den ersteren können die Glieder beliebig versetzt werden, der Werth der letzteren dagegen ist von der Ordnung der Glieder abhängig. In der That, bezeichnet man in einer Reihe zweiter Klasse die positiven Glieder der Reihe nach durch
\[
a_1,\ a_2,\ a_3,\ \Wdots{3},
\]
\noindent die negativen durch
\[
-b_1,\ -b_2,\ -b_3,\ \Wdots{3},
\]
\noindent so ist klar, dass sowohl \(\Wsum a\), als \(\Wsum b\) unendlich sein müssen; denn wären beide endlich, so würde die Reihe auch nach Gleichmachung der Zeichen convergiren; wäre aber \textls{eine} unendlich, so würde die Reihe divergiren. Offenbar kann nun die Reihe durch geeignete Anordnung der Glieder einen beliebig gegebenen Werth \(C\) erhalten. Denn nimmt man abwechselnd so lange positive Glieder der Reihe, bis ihr Werth grösser als \(C\) wird, und so lange negative, bis ihr Werth kleiner als \(C\) wird, so wird die Abweichung von \(C\) nie mehr betragen, als der Werth des dem letzten Zeichenwechsel voraufgehenden Gliedes. Da nun sowohl die Grössen \(a\), als die Grössen \(b\) mit wachsendem Index zuletzt unendlich klein werden, so werden auch die Abweichungen von \(C\), wenn man in der Reihe nur hinreichend weit fortgeht, beliebig klein werden, d. h. die Reihe wird gegen \(C\) convergiren.

Nur auf die Reihen erster Klasse sind die Gesetze endlicher Summen anwendbar; nur sie können wirklich als Inbegriff ihrer Glieder betrachtet werden, die Reihen der zweiten Klasse nicht; ein Umstand, welcher von den Mathematikern des vorigen Jahrhunderts übersehen wurde, hauptsächlich wohl aus dem Grunde, weil die Reihen, welche nach steigenden Potenzen einer veränderlichen Grösse fortschreiten, allgemein zu reden (d. h. einzelne Werthe dieser Grösse ausgenommen), zur ersten Klasse gehören.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0252}{XII}{236}\WHead{L}{236}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0252}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0252}{236}}%
Die \textls{Fourier}'sche Reihe gehört nun offenbar nicht nothwendig zur ersten Klasse; ihre Convergenz konnte also gar nicht, wie \textls{Cauchy} vergeblich\WMark{*)}\PrintNote{R-0252-1}{236}{\WMark{*)}\, Dirichlet in Crelle's Journal. Bd. IV. pag. 158. Quoi qu'il en soit de cette première observation, \Wdots{3} à mesure que \(n\) croît.} versucht hatte, aus dem Gesetze, nach welchem die Glieder abnehmen, abgeleitet werden. Es musste vielmehr gezeigt werden, dass die endliche Reihe
\begin{gather*}
\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\sin\alpha d\alpha\sin x+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\sin 2\alpha d\alpha\sin 2x+\Wcdots{3}\\
+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\sin n\alpha d\alpha\sin nx\\
+\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}f(\alpha)d\alpha+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\cos\alpha d\alpha\cos x+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\cos 2\alpha d\alpha\cos 2x+\Wcdots{3}\\
+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\cos n\alpha d\alpha\cos nx,
\end{gather*}
\noindent oder, was dasselbe ist, das Integral
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\,\frac{\sin\dfrac{2n+1}{2}\,(x-\alpha)}{\sin\dfrac{x-\alpha}{2}}\,d\alpha
\]
\noindent sich, wenn \(n\) in's Unendliche wächst, dem Werthe \(f(x)\) unendlich annähert.

\textls{Dirichlet} stützt diesen Beweis auf die beiden Sätze:

\noindent 1)\quad Wenn \(0<c\mathrel{\overset{=}{<}}\frac{\pi}{2}\), nähert sich \(\displaystyle\int\limits_{0}^{c}\varphi(\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\,d\beta\) mit wachsendem \(n\) zuletzt unendlich dem Werth \(\frac{\pi}{2}\,\varphi(0)\);

\noindent 2)\quad wenn \(0<b<c\mathrel{\overset{=}{<}}\frac{\pi}{2}\), nähert sich \(\displaystyle\int\limits_{b}^{c}\varphi(\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\,d\beta\) mit wachsendem \(n\) zuletzt unendlich dem Werth 0,

\noindent vorausgesetzt, dass die Function \(\varphi(\beta)\) zwischen den Grenzen dieser Integrale entweder immer abnimmt, oder immer zunimmt.

Mit Hülfe dieser beiden Sätze lässt sich, wenn die Function \(f\) nicht unendlich oft vom Zunehmen zum Abnehmen oder vom Abnehmen zum Zunehmen übergeht, das Integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0253}{XII}{237}\WHead{R}{237}{durch eine trigonometrische Reihe.}}%
\Folio{R-0253}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0253}{237}}%
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\,\frac{\sin\dfrac{2n+1}{2}\,(x-\alpha)}{\sin\dfrac{x-\alpha}{2}}\,d\alpha
\]
\noindent offenbar in eine \textls{endliche} Anzahl von Gliedern zerlegen, von denen eins\WMark{*)}\PrintNote{R-0253-1}{237}{\WMark{*)}\, Es ist nicht schwer zu beweisen, dass der Werth einer Function \(f\), welche nicht unendlich viele Maxima und Minima hat, stets, sowohl wenn der Argumentwerth abnehmend, als wenn er zunehmend gleich \(x\) wird, entweder festen Grenzwerthen \(f(x+0)\) und \(f(x-0)\) (nach Dirichlet's Bezeichnung in Dove's Repertorium der Physik. Bd. 1. pag. 170) sich nähern, oder unendlich gross werden müsse. \WMark{(\textsuperscript{1})}} gegen \(\frac{1}{2}f(x+0)\), ein anderes gegen \(\frac{1}{2}f(x-0)\), die übrigen aber gegen 0 convergiren, wenn \(n\) ins Unendliche wächst.

Hieraus folgt, dass durch eine trigonometrische Reihe \textls{jede} sich nach dem Intervall \(2\pi\) periodisch wiederholende Function darstellbar ist, welche

1) durchgehends eine Integration zulässt,

2) nicht unendlich viele Maxima und Minima hat und

3) wo ihr Werth sich sprungweise ändert, den Mittelwerth zwischen den beiderseitigen Grenzwerthen annimmt.

Eine Function, welche die ersten beiden Eigenschaften hat, die dritte aber nicht, kann durch eine trigonometrische Reihe offenbar nicht dargestellt werden; denn die trigonometrische Reihe, die sie ausser den Unstetigkeiten darstellt, würde in den Unstetigkeitspunkten selbst von ihr abweichen. Ob und wann aber eine Function, welche die ersten beiden Bedingungen nicht erfüllt, durch eine trigonometrische Reihe darstellbar sei, bleibt durch diese Untersuchung unentschieden.

Durch die Arbeit \textls{Dirichlet's} ward einer grossen Menge wichtiger analytischer Untersuchungen eine feste Grundlage gegeben. Es war ihm gelungen, indem er den Punkt, wo \textls{Euler} irrte, in volles Licht brachte, eine Frage zu erledigen, die so viele ausgezeichnete Mathematiker seit mehr als siebzig Jahren (seit dem Jahre 1753) beschäftigt hatte. In der That für alle Fälle der Natur, um welche es sich allein handelte, war sie vollkommen erledigt, denn so gross auch unsere Unwissenheit darüber ist, wie sich die Kräfte und Zustände der Materie nach Ort und Zeit im Unendlichkleinen ändern, so können wir doch sicher annehmen, dass die Functionen, auf welche sich die \textls{Dirichlet}'sche Untersuchung nicht erstreckt, in der Natur nicht vorkommen.

Dessenungeachtet scheinen diese von \textls{Dirichlet} unerledigten Fälle aus einem zweifachen Grunde Beachtung zu verdienen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0254}{XII}{238}\WHead{L}{238}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0254}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0254}{238}}%
Erstlich steht, wie \textls{Dirichlet} selbst am Schlusse seiner Abhandlung bemerkt, dieser Gegenstand mit den Principien der Infinitesimalrechnung in der engsten Verbindung und kann dazu dienen, diese Principien zu grösserer Klarheit und Bestimmtheit zu bringen. In dieser Beziehung hat die Behandlung desselben ein unmittelbares Interesse.

Zweitens aber ist die Anwendbarkeit der \textls{Fourier}'schen Reihen nicht auf physikalische Untersuchungen beschränkt; sie ist jetzt auch in einem Gebiete der reinen Mathematik, der Zahlentheorie, mit Erfolg angewandt, und hier scheinen gerade diejenigen Functionen, deren Darstellbarkeit durch eine trigonometrische Reihe \textls{Dirichlet} nicht untersucht hat, von Wichtigkeit zu sein.

Am Schlusse seiner Abhandlung verspricht freilich \textls{Dirichlet}, später auf diese Fälle zurückzukommen, aber dieses Versprechen ist bis jetzt unerfüllt geblieben. Auch die Arbeiten von \textls{Dirksen} und \textls{Bessel} über die Cosinus- und Sinusreihen leisten diese Ergänzung nicht; sie stehen vielmehr der \textls{Dirichlet}'schen an Strenge und Allgemeinheit nach. Der mit ihr fast ganz gleichzeitige Aufsatz \textls{Dirksen's}\WMark{*)}\PrintNote{R-0254-1}{238}{\WMark{*)}\, Crelle's Journal. Bd. IV. p. 170.}, welcher offenbar ohne Kenntniss derselben geschrieben ist, schlägt zwar im Allgemeinen einen richtigen Weg ein, enthält aber im Einzelnen einige Ungenauigkeiten. Denn abgesehen davon, dass er in einem speciellen Falle\WMark{**)}\PrintNote{R-0254-2}{238}{\WMark{**)}\, l. c. Formel 22.} für die Summe der Reihe ein falsches Resultat findet, stützt er sich in einer Nebenbetrachtung auf eine nur in besonderen Fällen mögliche Reihenentwicklung\WMark{***)}\PrintNote{R-0254-3}{238}{\WMark{***)}\, l. c. Art. 3.}, so dass sein Beweis nur für Functionen mit überall endlichen ersten Differentialquotienten vollständig ist. \textls{Bessel}\WMark{\dag)}\PrintNote{R-0254-4}{238}{\WMark{\dag)}\, Schumacher. Astronomische Nachrichten. Nro. 374 (Bd. 16. p. 229).} sucht den \textls{Dirichlet}'schen Beweis zu vereinfachen. Aber die Aenderungen in diesem Beweise gewähren keine wesentliche Vereinfachung in den Schlüssen, sondern dienen höchstens dazu, ihn in geläufigere Begriffe zu kleiden, während seine Strenge und Allgemeinheit beträchtlich darunter leidet.

Die Frage über die Darstellbarkeit einer Function durch eine trigonometrische Reihe ist also bis jetzt nur unter den beiden Voraussetzungen entschieden, dass die Function durchgehends eine Integration zulässt und nicht unendlich viele Maxima und Minima hat. Wenn die letztere Voraussetzung nicht gemacht wird, so sind die beiden Integraltheoreme \textls{Dirichlet's} zur Entscheidung der Frage unzulänglich; wenn aber die erstere wegfällt, so ist schon die \textls{Fourier}'sche%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0255}{XII}{239}\WHead{R}{239}{durch eine trigonometrische Reihe.}}%
\Folio{R-0255}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0255}{239}}%
Coefficientenbestimmung nicht anwendbar. Der im Folgenden, wo diese Frage ohne besondere Voraussetzungen über die Natur der Function untersucht werden soll, eingeschlagene Weg ist hierdurch, wie man sehen wird, bedingt; ein so directer Weg, wie der \textls{Dirichlet}'s, ist der Natur der Sache nach nicht möglich.

\begin{center}
\RDest{hist-6542}\textbf{Ueber den Begriff eines bestimmten Integrals und den Umfang seiner Gültigkeit.}
\end{center}

\begin{center}
\RDest{hist-6545}4.
\end{center}

Die Unbestimmtheit, welche noch in einigen Fundamentalpunkten der Lehre von den bestimmten Integralen herrscht, nöthigt uns, Einiges voraufzuschicken über den Begriff eines bestimmten Integrals und den Umfang seiner Gültigkeit.

Also zuerst: Was hat man unter \(\int\limits_a^b f(x)\,dx\) zu verstehen?

Um dieses festzusetzen, nehmen wir zwischen \(a\) und \(b\) der Grösse nach auf einander folgend, eine Reihe von Werthen \(x_1, x_2, \Wdots{3}, x_{n-1}\) an und bezeichnen der Kürze wegen \(x_1 - a\) durch \(\delta_1\), \(x_2 - x_1\) durch \(\delta_2, \Wdots{3}, b - x_{n-1}\) durch \(\delta_n\) und durch \(\varepsilon\) einen positiven ächten Bruch. Es wird alsdann der Werth der Summe
\[
\begin{aligned}
S &= \delta_1 f(a + \varepsilon_1\delta_1) + \delta_2 f(x_1 + \varepsilon_2\delta_2) + \delta_3 f(x_2 + \varepsilon_3\delta_3) + \Wcdots{3}\\
&\qquad\qquad\qquad\qquad + \delta_n f(x_{n-1} + \varepsilon_n\delta_n)
\end{aligned}
\]
\noindent von der Wahl der Intervalle \(\delta\) und der Grössen \(\varepsilon\) abhängen. Hat sie nun die Eigenschaft, wie auch \(\delta\) und \(\varepsilon\) gewählt werden mögen, sich einer festen Grenze \(A\) unendlich zu nähern, sobald sämmtliche \(\delta\) unendlich klein werden, so heisst dieser Werth \(\int\limits_a^b f(x)\,dx\).

Hat sie diese Eigenschaft nicht, so hat \(\int\limits_a^b f(x)\,dx\) keine Bedeutung. Man hat jedoch in mehreren Fällen versucht, diesem Zeichen auch dann eine Bedeutung beizulegen, und unter diesen Erweiterungen des Begriffs eines bestimmten Integrals ist \textls{eine} von allen Mathematikern angenommen. Wenn nämlich die Function \(f(x)\) bei Annäherung des Arguments an einen einzelnen Werth \(c\) in dem Intervalle \((a, b)\) unendlich gross wird, so kann offenbar die Summe \(S\), welchen Grad von Kleinheit man auch den \(\delta\) vorschreiben möge, jeden beliebigen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0256}{XII}{240}\WHead{L}{240}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0256}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0256}{240}}%
Werth erhalten; sie hat also keinen Grenzwerth, und \(\int\limits_a^b f(x)\,dx\) würde nach dem Obigen keine Bedeutung haben. Wenn aber alsdann
\[
\int\limits_a^{c-\alpha_1} f(x)\,dx + \int\limits_{c+\alpha_2}^b f(x)\,dx
\]
\noindent sich, wenn \(\alpha_1\) und \(\alpha_2\) unendlich klein werden, einer festen Grenze nähert, so versteht man unter \(\int\limits_a^b f(x)\,dx\) diesen Grenzwerth.

Andere Festsetzungen von \textls{Cauchy} über den Begriff des bestimmten Integrales in den Fällen, wo es dem Grundbegriffe nach ein solches nicht giebt, mögen für einzelne Klassen von Untersuchungen zweckmässig sein; sie sind indess nicht allgemein eingeführt und dazu, schon wegen ihrer grossen Willkürlichkeit, wohl kaum geeignet.

\begin{center}
\RDest{hist-6576}5.
\end{center}

Untersuchen wir jetzt zweitens den Umfang der Gültigkeit dieses Begriffs oder die Frage: in welchen Fällen lässt eine Function eine Integration zu und in welchen nicht?

Wir betrachten zunächst den Integralbegriff im engern Sinne, d. h. wir setzen voraus, dass die Summe \(S\), wenn sämmtliche \(\delta\) unendlich klein werden, convergirt. Bezeichnen wir also die grösste Schwankung der Function zwischen \(a\) und \(x_1\), d. h. den Unterschied ihres grössten und kleinsten Werthes in diesem Intervalle, durch \(D_1\), zwischen \(x_1\) und \(x_2\) durch \(D_2 \Wdots{3}\), zwischen \(x_{n-1}\) und \(b\) durch \(D_n\), so muss
\[
\delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n
\]
\noindent mit den Grössen \(\delta\) unendlich klein werden. Wir nehmen ferner an, dass, so lange sämmtliche \(\delta\) kleiner als \(d\) bleiben, der grösste Werth, den diese Summe erhalten kann, \(\Delta\) sei; \(\Delta\) wird alsdann eine Function von \(d\) sein, welche mit \(d\) immer abnimmt und mit dieser Grösse unendlich klein wird. Ist nun die Gesammtgrösse der Intervalle, in welchen die Schwankungen grösser als \(\sigma\) sind, \(= s\), so wird der Beitrag dieser Intervalle zur Summe \(\delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n\) offenbar \(\geqq \sigma s\). Man hat daher
\[
\sigma s \mathrel{\overset{=}{<}} \delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n \mathrel{\overset{=}{<}} \Delta, \text{ folglich } s \mathrel{\overset{=}{<}} \frac{\Delta}{\sigma}.
\]
\noindent \(\frac{\Delta}{\sigma}\) kann nun, wenn \(\sigma\) gegeben ist, immer durch geeignete Wahl von%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0257}{XII}{241}\WHead{R}{241}{durch eine trigonometrische Reihe.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{16}}%
\Folio{R-0257}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0257}{241}}%
\(d\) beliebig klein gemacht werden; dasselbe gilt daher von \(s\), und es ergiebt sich also:

Damit die Summe \(S\), wenn sämmtliche \(\delta\) unendlich klein werden, convergirt, ist ausser der Endlichkeit der Function \(f(x)\) noch erforderlich, dass die Gesammtgrösse der Intervalle, in welchen die Schwankungen \(> \sigma\) sind, was auch \(\sigma\) sei, durch geeignete Wahl von \(d\) beliebig klein gemacht werden kann.

Dieser Satz lässt sich auch umkehren:

Wenn die Function \(f(x)\) immer endlich ist, und bei unendlichem Abnehmen sämmtlicher Grössen \(\delta\) die Gesammtgrösse \(s\) der Intervalle, in welchen die Schwankungen der Function \(f(x)\) grösser, als eine gegebene Grösse \(\sigma\), sind, stets zuletzt unendlich klein wird, so convergirt die Summe \(S\), wenn sämmtliche \(\delta\) unendlich klein werden.

Denn diejenigen Intervalle, in welchen die Schwankungen \(> \sigma\) sind, liefern zur Summe \(\delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n\) einen Beitrag, kleiner als \(s\), multiplicirt in die grösste Schwankung der Function zwischen \(a\) und \(b\), welche (n. V.) endlich ist; die übrigen Intervalle einen Beitrag \(< \sigma\,(b - a)\). Offenbar kann man nun erst \(\sigma\) beliebig klein annehmen und dann immer noch die Grösse der Intervalle (n. V.) so bestimmen, dass auch \(s\) beliebig klein wird, wodurch der Summe \(\delta_1 D_1 + \Wcdots{3} + \delta_n D_n\) jede beliebige Kleinheit gegeben, und folglich der Werth der Summe \(S\) in beliebig enge Grenzen eingeschlossen werden kann.

Wir haben also Bedingungen gefunden, welche nothwendig und hinreichend sind, damit die Summe \(S\) bei unendlichem Abnehmen der Grössen \(\delta\) convergire und also im engern Sinne von einem Integrale der Function \(f(x)\) zwischen \(a\) und \(b\) die Rede sein könne. \WMark{(\textsuperscript{2})}

Wird nun der Integralbegriff wie oben erweitert, so ist offenbar, damit die Integration durchgehends möglich sei, die letzte der beiden gefundenen Bedingungen auch dann noch nothwendig; an die Stelle der Bedingung, dass die Function immer endlich sei, aber tritt die Bedingung, dass die Function \textls{nur} bei Annäherung des Arguments an \textls{einzelne} Werthe unendlich werde, und dass sich ein bestimmter Grenzwerth ergebe, wenn die Grenzen der Integration diesen Werthen unendlich genähert werden.

\begin{center}
\RDest{hist-6610}6.
\end{center}

Nachdem wir die Bedingungen für die Möglichkeit eines bestimmten Integrals im Allgemeinen, d. h. ohne besondere Voraussetzungen über die Natur der zu integrirenden Function, untersucht haben, soll nun diese Untersuchung in besonderen Fällen theils angewandt, theils%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0258}{XII}{242}\WHead{L}{242}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0258}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0258}{242}}%
weiter ausgeführt werden, und zwar zunächst für die Functionen, welche zwischen je zwei noch so engen Grenzen unendlich oft unstetig sind.

Da diese Functionen noch nirgends betrachtet sind, wird es gut sein, von einem bestimmten Beispiele auszugehen. Man bezeichne der Kürze wegen durch \((x)\) den Ueberschuss von \(x\) über die nächste ganze Zahl, oder, wenn \(x\) zwischen zweien in der Mitte liegt und diese Bestimmung zweideutig wird, den Mittelwerth aus den beiden Werthen \(\tfrac{1}{2}\) und \(-\tfrac{1}{2}\), also die Null, ferner durch \(n\) eine ganze, durch \(p\) eine ungerade Zahl und bilde alsdann die Reihe
\[
f(x) = \frac{(x)}{1} + \frac{(2x)}{4} + \frac{(3x)}{9} + \Wcdots{3} = \sum_{1,\,\infty} \frac{(nx)}{nn};
\]
\noindent so convergirt, wie leicht zu sehen, diese Reihe für jeden Werth von \(x\); ihr Werth nähert sich, sowohl, wenn der Argumentwerth stetig abnehmend, als wenn er stetig zunehmend gleich \(x\) wird, stets einem festen Grenzwerth, und zwar ist, wenn \(x = \frac{p}{2n}\) (wo \(p\), \(n\) relative Primzahlen)
\[
\begin{aligned}
f(x+0) &= f(x) - \frac{1}{2nn}\,(1 + \tfrac{1}{9} + \tfrac{1}{25} + \Wcdots{3}) = f(x) - \frac{\pi\pi}{16nn},\\
f(x-0) &= f(x) + \frac{1}{2nn}\,(1 + \tfrac{1}{9} + \tfrac{1}{25} + \Wcdots{3}) = f(x) + \frac{\pi\pi}{16nn},
\end{aligned}
\]
\noindent sonst aber überall \(f(x+0) = f(x)\), \(f(x-0) = f(x)\).

Diese Function ist also für jeden rationalen Werth von \(x\), der in den kleinsten Zahlen ausgedrückt ein Bruch mit geradem Nenner ist, unstetig, also zwischen je zwei noch so engen Grenzen unendlich oft, so jedoch, dass die Zahl der Sprünge, welche grösser als eine gegebene Grösse sind, immer endlich ist. Sie lässt durchgehends eine Integration zu. In der That genügen hierzu neben ihrer Endlichkeit die beiden Eigenschaften, dass sie für jeden Werth von \(x\) beiderseits einen Grenzwerth \(f(x+0)\) und \(f(x-0)\) hat, und dass die Zahl der Sprünge, welche grösser oder gleich einer gegebenen Grösse \(\sigma\) sind, stets endlich ist. Denn wenden wir unsere obige Untersuchung an, so lässt sich offenbar in Folge dieser beiden Umstände \(d\) stets so klein annehmen, dass in sämmtlichen Intervallen, welche diese Sprünge nicht enthalten, die Schwankungen kleiner als \(\sigma\) sind, und dass die Gesammtgrösse der Intervalle, welche diese Sprünge enthalten, beliebig klein wird.

Es verdient bemerkt zu werden, dass die Functionen, welche nicht unendlich viele Maxima und Minima haben (zu welchen übrigens die eben betrachtete nicht gehört), wo sie nicht unendlich werden, stets%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0259}{XII}{243}\WHead{R}{243}{durch eine trigonometrische Reihe.}\WSig{}{16*}}%
\Folio{R-0259}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0259}{243}}%
diese beiden Eigenschaften besitzen und daher allenthalben, wo sie nicht unendlich werden, eine Integration zulassen, wie sich auch leicht direct zeigen lässt. \WMark{(\textsuperscript{3})}

Um jetzt den Fall, wo die zu integrirende Function \(f(x)\) für einen einzelnen Werth unendlich gross wird, näher in Betracht zu ziehen, nehmen wir an, dass dies für \(x=0\) stattfinde, so dass bei abnehmendem positiven \(x\) ihr Werth zuletzt über jede gegebene Grenze wächst.

Es lässt sich dann leicht zeigen, dass \(x\,f(x)\) bei abnehmendem \(x\) von einer endlichen Grenze \(a\) an, nicht fortwährend grösser als eine endliche Grösse \(c\) bleiben könne. Denn dann wäre
\[
\int\limits_{x}^{a}f(x)\,dx>c\int\limits_{x}^{a}\frac{dx}{x}\,,
\]
\noindent also grösser als \(c\left(\log\frac{1}{x}-\log\frac{1}{a}\right)\), welche Grösse mit abnehmendem \(x\) zuletzt in's Unendliche wächst. Es muss also \(x\,f(x)\), wenn diese Function nicht in der Nähe von \(x=0\) unendlich viele Maxima und Minima hat, nothwendig mit \(x\) unendlich klein werden, damit \(f(x)\) einer Integration fähig sein könne. Wenn andererseits
\[
f(x)\,x^{\alpha}=\frac{f(x)\,dx\,(1-\alpha)}{d\,(x^{1-\alpha})}
\]
\noindent bei einem Werth von \(\alpha<1\) mit \(x\) unendlich klein wird, so ist klar, dass das Integral bei unendlichem Abnehmen der unteren Grenze convergirt.

Ebenso findet man, dass im Falle der Convergenz des Integrals die Functionen
\begin{gather*}
f(x)\,x\log\frac{1}{x}=\frac{f(x)\,dx}{-d\log\log\frac{1}{x}}\,,\,f(x)\,x\log\frac{1}{x}\log\log\frac{1}{x}=\frac{f(x)\,dx}{-d\log\log\log\frac{1}{x}}\quad\Wcdots{3}\,,\\
f(x)\,x\log\frac{1}{x}\log\log\frac{1}{x}\Wcdots{3}\log^{n-1}\frac{1}{x}\log^{n}\frac{1}{x}=\frac{f(x)\,dx}{-d\log^{1+n}\frac{1}{x}}
\end{gather*}
\noindent nicht bei abnehmendem \(x\) von einer endlichen Grenze an fortwährend grösser als eine endliche Grösse bleiben können, und also, wenn sie nicht unendlich viele Maxima und Minima haben, mit \(x\) unendlich klein werden müssen; dass dagegen das Integral \(\int f(x)\,dx\) bei unendlichem Abnehmen der unteren Grenze convergire, sobald
\[
f(x)\,x\log\frac{1}{x}\Wcdots{3}\log^{n-1}\frac{1}{x}\left(\log^{n}\frac{1}{x}\right)^{\alpha}=\frac{f(x)\,dx\,(1-\alpha)}{-d\left(\log^{n}\frac{1}{x}\right)^{1-\alpha}}
\]
\noindent für \(\alpha>1\) mit \(x\) unendlich klein wird.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0260}{XII}{244}\WHead{L}{244}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0260}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0260}{244}}%
Hat aber die Function \(f(x)\) unendlich viele Maxima und Minima, so lässt sich über die Ordnung ihres Unendlichwerdens nichts bestimmen. In der That, nehmen wir an, die Function sei ihrem absoluten Werthe nach, wovon die Ordnung des Unendlichwerdens allein abhängt, gegeben, so wird man immer durch geeignete Bestimmung des Zeichens bewirken können, dass das Integral \(\int f(x)\,dx\) bei unendlichem Abnehmen der unteren Grenze convergire. Als Beispiel einer solchen Function, welche unendlich wird und zwar so, dass ihre Ordnung (die Ordnung von \(\frac{1}{x}\) als Einheit genommen) unendlich gross ist, mag die Function
\[
\frac{d\left(x\cos e^{\frac{1}{x}}\right)}{dx}=\cos e^{\frac{1}{x}}+\frac{1}{x}\,e^{\frac{1}{x}}\sin e^{\frac{1}{x}}
\]
\noindent dienen.

Das möge über diesen im Grunde in ein anderes Gebiet gehörigen Gegenstand genügen; wir gehen jetzt an unsere eigentliche Aufgabe, eine allgemeine Untersuchung über die Darstellbarkeit einer Function durch eine trigonometrische Reihe.

\begin{center}
\RDest{hist-6681}\textbf{Untersuchung der Darstellbarkeit einer Function durch eine trigonometrische Reihe ohne besondere Voraussetzungen über die Natur der Function.}
\end{center}

\begin{center}
\RDest{hist-6684}7.
\end{center}

Die bisherigen Arbeiten über diesen Gegenstand hatten den Zweck, die \textls{Fourier}'sche Reihe für die in der Natur vorkommenden Fälle zu beweisen; es konnte daher der Beweis für eine ganz willkürlich angenommene Function begonnen, und später der Gang der Function behufs des Beweises willkürlichen Beschränkungen unterworfen werden, wenn sie nur jenen Zweck nicht beeinträchtigten. Für unsern Zweck darf derselbe nur den zur Darstellbarkeit der Function nothwendigen Bedingungen unterworfen werden; es müssen daher zunächst zur Darstellbarkeit nothwendige Bedingungen aufgesucht und aus diesen dann zur Darstellbarkeit hinreichende ausgewählt werden. Während also die bisherigen Arbeiten zeigten: wenn eine Function diese und jene Eigenschaften hat, so ist sie durch die \textls{Fourier}'sche Reihe darstellbar; müssen wir von der umgekehrten Frage ausgehen: Wenn eine Function durch eine trigonometrische Reihe darstellbar ist, was folgt daraus über ihren Gang, über die Aenderung ihres Werthes bei stetiger Aenderung des Arguments?%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0261}{XII}{245}\WHead{R}{245}{durch eine trigonometrische Reihe.}}%
\Folio{R-0261}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0261}{245}}%
Demnach betrachten wir die Reihe
\[
\begin{array}{r}
a_1\sin x+a_2\sin 2x+\Wcdots{3}\\
+\frac{1}{2}\,b_0+b_1\cos x+b_2\cos 2x+\Wcdots{3}
\end{array}
\]
\noindent oder, wenn wir der Kürze wegen
\[
\tfrac{1}{2}\,b_0=A_0,\ a_1\sin x+b_1\cos x=A_1,\ a_2\sin 2x+b_2\cos 2x=A_2,\ \Wdots{3}
\]
\noindent setzen, die Reihe
\[
A_0+A_1+A_2+\Wcdots{3}
\]
\noindent als gegeben. Wir bezeichnen diesen Ausdruck durch \(\varOmega\) und seinen Werth durch \(f(x)\), so dass diese Function nur für diejenigen Werthe von \(x\) vorhanden ist, wo die Reihe convergirt.

Zur Convergenz einer Reihe ist nothwendig, dass ihre Glieder zuletzt unendlich klein werden. Wenn die Coefficienten \(a_n\), \(b_n\) mit wachsendem \(n\) in's Unendliche abnehmen, so werden die Glieder der Reihe \(\varOmega\) für jeden Werth von \(x\) zuletzt unendlich klein; andernfalls kann dies nur für besondere Werthe von \(x\) stattfinden. Es ist nöthig, beide Fälle getrennt zu behandeln.

\begin{center}
\RDest{hist-6713}8.
\end{center}

Wir setzen also zunächst voraus, dass die Glieder der Reihe \(\varOmega\) für jeden Werth von \(x\) zuletzt unendlich klein werden.

Unter dieser Voraussetzung convergirt die Reihe
\[
C+C'x+A_0\frac{xx}{2}-A_1-\frac{A_2}{4}-\frac{A_3}{9}\Wcdots{3}=F(x)\,,
\]
\noindent welche man aus \(\varOmega\) durch zweimalige Integration jedes Gliedes nach \(x\) erhält, für jeden Werth von \(x\). Ihr Werth \(F(x)\) ändert sich mit \(x\) stetig, und diese Function \(F\) von \(x\) lässt folglich allenthalben eine Integration zu.

Um Beides --- die Convergenz der Reihe und die Stetigkeit der Function \(F(x)\) --- einzusehen, bezeichne man die Summe der Glieder bis \(-\frac{A_n}{nn}\) einschliesslich durch \(N\), den Rest der Reihe, d.~h. die Reihe
\[
-\frac{A_{n+1}}{(n+1)^2}-\frac{A_{n+2}}{(n+2)^2}-\Wcdots{3}
\]
\noindent durch \(R\) und den grössten Werth von \(A_m\) für \(m>n\) durch \(\varepsilon\). Alsdann bleibt der Werth von \(R\), wie weit man diese Reihe fortsetzen möge, offenbar abgesehen vom Zeichen
\[
<\varepsilon\left(\frac{1}{(n+1)^2}+\frac{1}{(n+2)^2}+\Wcdots{3}\right)<\frac{\varepsilon}{n}
\]
\noindent und kann also in beliebig kleine Grenzen eingeschlossen werden, wenn man \(n\) nur hinreichend gross annimmt; folglich convergirt die Reihe.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0262}{XII}{246}\WHead{L}{246}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0262}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0262}{246}}%
Ferner ist die Function \(F(x)\) stetig; d.~h. ihrer Aenderung kann jede Kleinheit gegeben werden, wenn man der entsprechenden Aenderung von \(x\) eine hinreichende Kleinheit vorschreibt. Denn die Aenderung von \(F(x)\) setzt sich zusammen aus der Aenderung von \(R\) und von \(N\); offenbar kann man nun erst \(n\) so gross annehmen, dass \(R\), was auch \(x\) sei, und folglich auch die Aenderung von \(R\) für jede Aenderung von \(x\) beliebig klein wird, und dann die Aenderung von \(x\) so klein annehmen, dass auch die Aenderung von \(N\) beliebig klein wird.

Es wird gut sein, einige Sätze über diese Function \(F(x)\), deren Beweise den Faden der Untersuchung unterbrechen würden, voraufzuschicken.

Lehrsatz 1. Falls die Reihe \(\varOmega\) convergirt, convergirt
\[
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\,\alpha\beta}\,,
\]
\noindent wenn \(\alpha\) und \(\beta\) so unendlich klein werden, dass ihr Verhältniss endlich bleibt, gegen denselben Werth wie die Reihe.

In der That wird
\begin{gather*}
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\,\alpha\beta}\\
=A_0+A_1\frac{\sin\alpha}{\alpha}\,\frac{\sin\beta}{\beta}+A_2\frac{\sin 2\,\alpha}{2\,\alpha}\,\frac{\sin 2\,\beta}{2\beta}+A_3\frac{\sin 3\,a}{3\,\alpha}\Sic{39}\,\frac{\sin 3\,\beta}{3\,\beta}+\Wcdots{3}
\end{gather*}
\noindent oder, um den einfacheren Fall, wo \(\beta=\alpha\), zuerst zu erledigen,
\[
\frac{F(x+2\alpha)-2F(x)+F(x-2\alpha)}{4\,\alpha\alpha}=A_0+A_1\left(\frac{\sin\alpha}{\alpha}\right)^2+A_2\left(\frac{\sin 2\,\alpha}{2\,\alpha}\right)^2+\Wcdots{3}
\]
\noindent Ist die unendliche Reihe
\[
A_0+A_1+A_2+\cdot\ \ \cdot=f(x)\,,
\]
\noindent die Reihe
\[
A_0+A_1+\Wcdots{3}+A_{n-1}=f(x)+\varepsilon_n\,,
\]
\noindent so muss sich für eine beliebig gegebene Grösse \(\delta\) ein Werth \(m\) von \(n\) angeben lassen, so dass, wenn \(n>m\), \(\varepsilon_n<\delta\) wird. Nehmen wir nun \(\alpha\) so klein an, dass \(m\alpha<\pi\), setzen wir ferner mittelst der Substitution
\[
A_n=\varepsilon_{n+1}-\varepsilon_n\,,
\]
\noindent \(\displaystyle\sum_{0,\,\infty}\left(\frac{\sin n\alpha}{n\alpha}\right)^2A_n\) in die Form
\[
f(x)+\sum_{1,\,\infty}\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\},
\]
\noindent und theilen wir diese letztere unendliche Reihe in drei Theile, indem wir
\begin{itemize}
\item[1)] die Glieder vom Index 1 bis \(m\) einschliesslich,
\item[2)] vom Index \(m+1\) bis zur grössten unter \(\frac{\pi}{\alpha}\) liegenden ganzen Zahl, welche \(s\) sei,
\item[3)] von \(s+1\) bis unendlich,
\end{itemize}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0263}{XII}{247}\WHead{R}{247}{durch eine trigonometrische Reihe.}}%
\Folio{R-0263}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0263}{247}}%
zusammenfassen, so besteht der erste Theil aus einer endlichen Anzahl stetig sich ändernder Glieder und kann daher seinem Grenzwerth 0 beliebig genähert werden, wenn man \(\alpha\) hinreichend klein werden lässt; der zweite Theil ist, da der Factor von \(\varepsilon_n\) beständig positiv ist, offenbar abgesehen vom Zeichen
\[
<\delta\left\{\left(\frac{\sin m\alpha}{m\alpha}\right)^2-\left(\frac{\sin s\alpha}{s\alpha}\right)^2\right\};
\]
um endlich den dritten Theil in Grenzen einzuschliessen, zerlege man das allgemeine Glied in
\[
\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)\Sic{40}-\left(\frac{\sin(n-1)\,\alpha}{n\alpha}\right)^2\right\}
\]
und
\[
\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{n\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}=-\,\varepsilon_n\,\frac{\sin(2n-1)\,\alpha\,\sin\alpha}{(n\alpha)^2};
\]
so leuchtet ein, dass es
\[
<\delta\left\{\frac{1}{(n-1)^2\alpha\alpha}-\frac{1}{nn\alpha\alpha}\right\}+\delta\,\frac{1}{nn\alpha}
\]
und folglich die Summe von \(n=s+1\) bis \(n=\infty\)
\[
<\delta\left\{\frac{1}{(s\alpha)^2}+\frac{1}{s\alpha}\right\},
\]
welcher Werth für ein unendlich kleines \(\alpha\) in
\[
\delta\left\{\frac{1}{\pi\pi}+\frac{1}{\pi}\right\}\quad\text{übergeht.}
\]

Die Reihe
\[
\sum\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}
\]
nähert sich daher mit abnehmendem \(\alpha\) einem Grenzwerth, der nicht grösser als
\[
\delta\left\{1+\frac{1}{\pi}+\frac{1}{\pi\pi}\right\}
\]
sein kann, also Null sein muss, und folglich convergirt
\[
\frac{F(x+2\alpha)-2F(x)+F(x-2\alpha)}{4\alpha\alpha},
\]
welches
\[
=f(x)+\sum\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\},
\]
mit in’s Unendliche abnehmendem \(\alpha\) gegen \(f(x)\), wodurch unser Satz für den Fall \(\beta=\alpha\) bewiesen ist.

Um ihn allgemein zu beweisen, sei
\begin{align*}
F(x+\alpha+\beta)-2F(x)+F(x-\alpha-\beta)&=(\alpha+\beta)^2\,(f(x)+\delta_1)\\
F(x+\alpha-\beta)-2F(x)+F(x-\alpha+\beta)&=(\alpha-\beta)^2\,(f(x)+\delta_2),
\end{align*}
woraus%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0264}{XII}{248}\WHead{L}{248}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0264}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0264}{248}}%
\begin{gather*}
F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)\\
=4\alpha\beta\,f(x)+(\alpha+\beta)^2\,\delta_1-(\alpha-\beta)^2\,\delta_2\,.
\end{gather*}
In Folge des eben Bewiesenen werden nun \(\delta_1\) und \(\delta_2\) unendlich klein, sobald \(\alpha\) und \(\beta\) unendlich klein werden; es wird also auch
\[
\frac{(\alpha+\beta)^2}{4\alpha\beta}\,\delta_1-\frac{(\alpha-\beta)^2}{4\alpha\beta}\,\delta_2
\]
unendlich klein, wenn dabei die Coefficienten von \(\delta_1\) und \(\delta_2\) nicht unendlich gross werden, was nicht stattfindet, wenn zugleich \(\frac{\beta}{\alpha}\) endlich bleibt; und folglich convergirt alsdann
\[
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\alpha\beta}
\]
gegen \(f(x)\), w. z. b. w.

Lehrsatz 2.
\[
\frac{F(x+2\alpha)+F(x-2\alpha)-2F(x)}{2\alpha}
\]
wird stets mit \(\alpha\) unendlich klein.

Um dieses zu beweisen, theile man die Reihe
\[
\sum A_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2
\]
in drei Gruppen, von welchen die erste alle Glieder bis zu einem festen Index \(m\) enthält, von dem an \(A_n\) immer kleiner als \(\varepsilon\) bleibt, die zweite alle folgenden Glieder, für welche \(n\alpha\mathrel{\overset{=}{<}}\) als eine feste Grösse \(c\) ist, die dritte den Rest der Reihe umfasst. Es ist dann leicht zu sehen, dass, wenn \(\alpha\) in’s Unendliche abnimmt, die Summe der ersten endlichen Gruppe endlich bleibt, d. h. \(<\) eine feste Grösse \(Q\); die der zweiten \(<\varepsilon\,\frac{c}{\alpha}\), die der dritten
\[
<\varepsilon\sum_{c\,<\,n\alpha}\frac{1}{nn\alpha\alpha}<\frac{\varepsilon}{\alpha c}.
\]
Folglich bleibt
\begin{gather*}
\frac{F(x+2\alpha)+F(x-2\alpha)-2F(x)}{2\alpha},\ \text{welches}=2\alpha\sum A_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2,\\
<2\left(Q\alpha+\varepsilon\,(c+\frac{1}{c})\right),
\end{gather*}
woraus der z. b. Satz folgt.

Lehrsatz 3. Bezeichnet man durch \(b\) und \(c\) zwei beliebige Constanten, die grössere durch \(c\), und durch \(\lambda(x)\) eine Function, welche nebst ihrem ersten Differentialquotienten zwischen \(b\) und \(c\) immer stetig ist und an den Grenzen gleich Null wird, und von welcher der zweite Differentialquotient nicht unendlich viele Maxima und Minima hat, so wird das Integral%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0265}{XII}{249}\WHead{R}{249}{durch eine trigonometrische Reihe.}}%
\Folio{R-0265}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0265}{249}}%
\[
\mu\mu\int\limits_b^c F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx,
\]
wenn \(\mu\) in’s Unendliche wächst, zuletzt kleiner als jede gegebene Grösse.

Setzt man für \(F(x)\) seinen Ausdruck durch die Reihe, so erhält man für
\[
\mu\mu\int\limits_b^c F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx
\]
die Reihe \((\varPhi)\)
\begin{gather*}
\mu\mu\int\limits_b^c\left(C+C'x+A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a)\,\lambda(x)\,dx\\
-\sum_{1,\,\infty}\frac{\mu\mu}{nn}\int\limits_b^c A_n\cos\mu\,(x-a)\,\lambda(x)\,dx\,.
\end{gather*}

Nun lässt sich \(A_n\cos\mu\,(x-a)\) offenbar als ein Aggregat von \(\cos(\mu+n)(x-a)\), \(\sin(\mu+n)(x-a)\), \(\cos(\mu-n)(x-a)\), \(\sin(\mu-n)(x-a)\) ausdrücken, und bezeichnet man in demselben die Summe der beiden ersten Glieder durch \(B_{\mu+n}\), die Summe der beiden letzten Glieder durch \(B_{\mu-n}\), so hat man \(\cos\mu\,(x-a)\,A_n=B_{\mu+n}+B_{\mu-n}\),
\[
\frac{d^2B_{\mu+n}}{dx^2}=-\,(\mu+n)^2\,B_{\mu+n},\quad\frac{d^2B_{\mu-n}}{dx^2}=-\,(\mu-n)^2\,B_{\mu-n},
\]
und es werden \(B_{\mu+n}\) und \(B_{\mu-n}\) mit wachsendem \(n\), was auch \(x\) sei, zuletzt unendlich klein.

Das allgemeine Glied der Reihe \((\varPhi)\)
\[
-\,\frac{\mu\mu}{nn}\int\limits_b^c A_n\cos\mu\,(x-a)\,\lambda(x)\,dx
\]
wird daher
\[
=\frac{\mu^2}{n^2(\mu+n)^2}\int\limits_b^c\frac{d^2B_{\mu+n}}{dx^2}\,\lambda(x)\,dx+\frac{\mu^2}{n^2(\mu-n)^2}\int\limits_b^c\frac{d^2B_{\mu-n}}{dx^2}\,\lambda(x)\,dx
\]
oder durch zweimalige partielle Integration, indem man zuerst \(\lambda(x)\), dann \(\lambda'(x)\) als constant betrachtet,
\[
=\frac{\mu^2}{n^2(\mu+n)^2}\int\limits_b^c B_{\mu+n}\,\lambda''(x)\,dx+\frac{\mu^2}{n^2(\mu-n)^2}\int\limits_b^c B_{\mu-n}\,\lambda''(x)\,dx,
\]
da \(\lambda(x)\) und \(\lambda'(x)\) und daher auch die aus dem Integralzeichen tretenden Glieder an den Grenzen \(=0\) werden.

Man überzeugt sich nun leicht, dass \(\int\limits_b^c B_{\mu\pm n}\,\lambda''(x)\,dx\), wenn \(\mu\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0266}{XII}{250}\WHead{L}{250}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0266}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0266}{250}}%
in’s Unendliche wächst, was auch \(n\) sei, unendlich klein wird; denn dieser Ausdruck ist gleich einem Aggregat der Integrale
\[
\int\limits_b^c\cos(\mu\pm n)\,(x-a)\,\lambda''(x)\,dx,\quad\int\limits_b^c\sin(\mu\pm n)\,(x-\alpha)\Sic{41}\,\lambda''(x)\,dx,
\]
und wenn \(\mu\pm n\) unendlich gross wird, so werden diese Integrale, wenn aber nicht, weil dann \(n\) unendlich gross wird, ihre Coefficienten in diesem Ausdrucke unendlich klein.

Zum Beweise unseres Satzes genügt es daher offenbar, wenn von der Summe
\[
\sum\frac{\mu^2}{(\mu-n)^2\,n^2}
\]
über alle ganzen Werthe von \(n\) ausgedehnt, welche den Bedingungen \(n<-\,c'\), \(c''<n<\mu-c'''\), \(\mu+c^{IV}<n\) genügen, für irgend welche positive Werthe der Grössen \(c\) gezeigt wird, dass sie, wenn \(\mu\) unendlich gross wird, endlich bleibt. Denn abgesehen von den Gliedern, für welche \(-\,c'<n<c''\), \(\mu-c'''<n<\mu+c^{IV}\), welche offenbar unendlich klein werden und von endlicher Anzahl sind, bleibt die Reihe \((\varPhi)\) offenbar kleiner als diese Summe, multiplicirt mit dem grössten Werthe von \(\int\limits_b^c B_{\mu\pm n}\,\lambda''(x)\,dx\), welcher unendlich klein wird.

Nun ist aber, wenn die Grössen \(c>1\) sind, die Summe
\[
\sum\frac{\mu^2}{(\mu-n)^2\,n^2}=\frac{1}{\mu}\sum\frac{\frac{1}{\mu}}{\left(1-\frac{n}{\mu}\right)^2\left(\frac{n}{\mu}\right)^2},
\]
in den obigen Grenzen, kleiner als
\[
\frac{1}{\mu}\int\frac{dx}{(1-x)^2\,x^2},
\]
ausgedehnt von
\[
-\infty\text{ bis }-\frac{c'-1}{\mu},\ \frac{c''-1}{\mu}\text{ bis }1-\frac{c'''-1}{\mu},\ 1+\frac{c^{IV}-1}{\mu}\text{ bis }\infty;
\]
denn zerlegt man das ganze Intervall von \(-\infty\) bis \(+\infty\) von Null anfangend in Intervalle von der Grösse \(\frac{1}{\mu}\), und ersetzt man überall die Function unter dem Integralzeichen durch den kleinsten Werth in jedem Intervall, so erhält man, da diese Function zwischen den Integrationsgrenzen nirgends ein Maximum hat, sämmtliche Glieder der Reihe.

Führt man die Integration aus, so erhält man
\[
\frac{1}{\mu}\int\frac{dx}{x^2\,(1-x)^2}=\frac{1}{\mu}\left(-\,\frac{1}{x}+\frac{1}{1-x}+2\log x-2\log(1-x)\right)+\text{const.}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0267}{XII}{251}\WHead{R}{251}{durch eine trigonometrische Reihe.}}%
\Folio{R-0267}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0267}{251}}%
\noindent und folglich zwischen den obigen Grenzen einen Werth, der mit \(\mu\) nicht unendlich gross wird. \WMark{(\textsuperscript{4})}

\begin{center}
\RDest{hist-6958}9.
\end{center}

Mit Hülfe dieser Sätze lässt sich über die Darstellbarkeit einer Function durch eine trigonometrische Reihe, deren Glieder für jeden Argumentwerth zuletzt unendlich klein werden, Folgendes feststellen:

I. Wenn eine nach dem Intervall \(2\pi\) periodisch sich wiederholende Function \(f(x)\) durch eine trigonometrische Reihe, deren Glieder für jeden Werth von \(x\) zuletzt unendlich klein werden, darstellbar sein soll, so muss es eine stetige Function \(F(x)\) geben, von welcher \(f(x)\) so abhängt, dass
\[
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\alpha\beta},
\]
wenn \(\alpha\) und \(\beta\) unendlich klein werden und dabei ihr Verhältniss endlich bleibt, gegen \(f(x)\) convergirt.

Es muss ferner
\[
\mu\mu\int\limits_{b}^{c}F(x)\cos\mu(x-a)\,\lambda(x)\,dx,
\]
wenn \(\lambda(x)\) und \(\lambda'(x)\) an den Grenzen des Integrals \(=0\) und zwischen denselben immer stetig sind, und \(\lambda''(x)\) nicht unendlich viele Maxima und Minima hat, mit wachsendem \(\mu\) zuletzt unendlich klein werden.

II. Wenn umgekehrt diese beiden Bedingungen erfüllt sind, so giebt es eine trigonometrische Reihe, in welcher die Coefficienten zuletzt unendlich klein werden, und welche überall, wo sie convergirt, die Function darstellt.

Denn bestimmt man die Grössen \(C'\), \(A_0\) so, dass
\[
F(x)-C'x-A_0\,\frac{xx}{2}
\]
eine nach dem Intervall \(2\pi\) periodisch wiederkehrende Function ist und entwickelt diese nach \textls{Fourier}'s Methode in die trigonometrische Reihe
\[
C-\frac{A_1}{1}-\frac{A_2}{4}-\frac{A_3}{9}-\Wcdots{3},
\]
indem man
\begin{gather*}
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)dt=C,\\
\frac{1}{\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\cos n(x-t)\,dt=-\frac{A_n}{nn}
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0268}{XII}{252}\WHead{L}{252}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0268}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0268}{252}}%
\noindent setzt, so muss (n. V.)
\[
A_n=-\frac{nn}{\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\cos n(x-t)\,dt
\]
mit wachsendem \(n\) zuletzt unendlich klein werden; woraus nach Satz 1 des vorigen Art. folgt, dass die Reihe
\[
A_0+A_1+A_2+\Wcdots{3}
\]
überall, wo sie convergirt, gegen \(f(x)\) convergirt. \WMark{(\textsuperscript{5})}

III. Es sei \(b<x<c\), und \(\varrho(t)\) eine solche Function, dass \(\varrho(t)\) und \(\varrho'(t)\) für \(t=b\) und \(t=c\) den Werth 0 haben und zwischen diesen Werthen stetig sich ändern, \(\varrho''(t)\) nicht unendlich viele Maxima und Minima hat, und dass ferner für \(t=x\) \(\varrho(t)=1\), \(\varrho'(t)=0\), \(\varrho''(t)=0\), \(\varrho'''(t)\) und \(\varrho^{IV}(t)\) aber endlich und stetig sind; so wird der Unterschied zwischen der Reihe
\[
A_0+A_1+\Wcdots{3}+A_n
\]
und dem Integral
\[
\frac{1}{2\pi}\int\limits_{b}^{c}F(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{(x-t)}{2}}}{dt^2}\,\varrho(t)\,dt
\]
mit wachsendem \(n\) zuletzt unendlich klein. Die Reihe
\[
A_0+A_1+A_2+\Wcdots{3}
\]
wird daher convergiren oder nicht convergiren, je nachdem
\[
\frac{1}{2\pi}\int\limits_{b}^{c}F(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\varrho(t)\,dt
\]
sich mit wachsendem \(n\) zuletzt einer festen Grenze nähert oder dies nicht stattfindet.

In der That wird
\[
A_1+A_2+\Wcdots{3}A_n\Sic{42}=\frac{1}{\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\sum_{1,\,n}-nn\cos n(x-t)\,dt,
\]
oder, da
\[
2\sum_{1,\,n}-nn\cos n(x-t)=2\sum_{1,\,n}\frac{d^2\cos n(x-t)}{dt^2}=\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}
\]
ist,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0269}{XII}{253}\WHead{R}{253}{durch eine trigonometrische Reihe.}}%
\Folio{R-0269}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0269}{253}}%
\[
=\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,dt.
\]
Nun wird aber nach Satz 3 des vorigen Art.
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\lambda(t)\,dt
\]
bei unendlichem Zunehmen von \(n\) unendlich klein, wenn \(\lambda(t)\) nebst ihrem ersten Differentialquotienten stetig ist, \(\lambda''(t)\) nicht unendlich viele Maxima und Minima hat, und für \(t=x\) \(\lambda(t)=0\), \(\lambda'(t)=0\), \(\lambda''(t)=0\), \(\lambda'''(t)\) und \(\lambda^{IV}(t)\) aber endlich und stetig sind. \WMark{(\textsuperscript{6})}

Setzt man hierin \(\lambda(t)\) ausserhalb der Grenzen \(b\), \(c\) gleich 1 und zwischen diesen Grenzen \(=1-\varrho(t)\), was offenbar verstattet ist, so folgt, dass die Differenz zwischen der Reihe \(A_1+\Wcdots{3}+A_n\) und dem Integral
\[
\frac{1}{2\pi}\int\limits_{b}^{c}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\varrho(t)\,dt
\]
mit wachsendem \(n\) zuletzt unendlich klein wird. Man überzeugt sich aber leicht durch partielle Integration, dass
\[
\frac{1}{2\pi}\int\limits_{b}^{c}\Bigl(C't+A^0\Sic{43}\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\varrho(t)\,dt,
\]
wenn \(n\) unendlich gross wird, gegen \(A_0\) convergirt, wodurch man obigen Satz erhält.

\begin{center}
\RDest{hist-7057}10.
\end{center}

Aus dieser Untersuchung hat sich also ergeben, dass, wenn die Coefficienten der Reihe \(\varOmega\) zuletzt unendlich klein werden, dann die Convergenz der Reihe für einen bestimmten Werth von \(x\) nur abhängt von dem Verhalten der Function \(f(x)\) in unmittelbarer Nähe dieses Werthes.

Ob nun die Coefficienten der Reihe zuletzt unendlich klein werden,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0270}{XII}{254}\WHead{L}{254}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0270}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0270}{254}}%
wird in vielen Fällen nicht aus ihrem Ausdrucke durch bestimmte Integrale, sondern auf anderm Wege entschieden werden müssen. Es verdient indess ein Fall hervorgehoben zu werden, wo sich dies unmittelbar aus der Natur der Function entscheiden lässt, wenn nämlich die Function \(f(x)\) durchgehends endlich bleibt und eine Integration zulässt.

In diesem Falle muss, wenn man das ganze Intervall von \(-\pi\) bis \(\pi\) der Reihe nach in Stücke von der Grösse
\[
\delta_1,\ \delta_2,\ \delta_3,\ \Wdots{3}
\]
zerlegt, und durch \(D_1\) die grösste Schwankung der Function im ersten, durch \(D_2\) im zweiten, u. s. w. bezeichnet,
\[
\delta_1D_1+\delta_2D_2+\delta_3D_3+\Wcdots{3}
\]
unendlich klein werden, sobald sämmtliche \(\delta\) unendlich klein werden.

Zerlegt man aber das Integral \(\int\limits_{-\pi}^{\pi}f(x)\sin n(x-a)\,dx\), in welcher Form von dem Factor \(\frac{1}{\pi}\) abgesehen die Coefficienten der Reihe enthalten sind, oder was dasselbe ist, \(\int\limits_{a}^{a+2\pi}f(x)\sin n(x-a)\,dx\) von \(x=a\) anfangend in Integrale vom Umfange \(\frac{2\pi}{n}\), so liefert jedes derselben zur Summe einen Beitrag kleiner als \(\frac{2}{n}\), multiplicirt mit der grössten Schwankung in seinem Intervall, und ihre Summe ist also kleiner als eine Grösse, welche n. V. mit \(\frac{2\pi}{n}\) unendlich klein werden muss.

In der That: diese Integrale haben die Form
\[
\int\limits_{a+\frac{s}{n}2\pi}^{a+\frac{s+1}{n}2\pi}f(x)\sin n(x-a)\,dx.
\]
Der Sinus wird in der ersten Hälfte positiv, in der zweiten negativ. Bezeichnet man also den grössten Werth von \(f(x)\) in dem Intervall des Integrals durch \(M\), den kleinsten durch \(m\), so ist einleuchtend, dass man das Integral vergrössert, wenn man in der ersten Hälfte \(f(x)\) durch \(M\), in der zweiten durch \(m\) ersetzt, dass man aber das Integral verkleinert, wenn man in der ersten Hälfte \(f(x)\) durch \(m\) und in der zweiten durch \(M\) ersetzt. Im ersteren Falle aber erhält man den Werth \(\frac{2}{n}(M-m)\), im letzteren \(\frac{2}{n}(m-M)\). Es ist daher dies%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0271}{XII}{255}\WHead{R}{255}{durch eine trigonometrische Reihe.}}%
\Folio{R-0271}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0271}{255}}%
Integral abgesehen vom Zeichen kleiner als \(\frac{2}{n}\,(M-m)\) und das Integral
\[\int\limits_{a}^{a+2\pi} f(x)\sin n\,(x-a)\,dx\]
\noindent kleiner als
\[\frac{2}{n}\,(M_1-m_1)+\frac{2}{n}\,(M_2-m_2)+\frac{2}{n}\,(M_3-m_3)+\cdots,\]
\noindent wenn man durch \(M_s\) den grössten, durch \(m_s\) den kleinsten Werth von \(f(x)\) im \(s\)ten Intervall bezeichnet; diese Summe aber muss, wenn \(f(x)\) einer Integration fähig ist, unendlich klein werden, sobald \(n\) unendlich gross und also der Umfang der Intervalle \(\frac{2\pi}{n}\) unendlich klein wird.

In dem vorausgesetzten Falle werden daher die Coefficienten der Reihe unendlich klein.

\begin{center}\RDest{hist-7101}11.\end{center}

Es bleibt nun noch der Fall zu untersuchen, wo die Glieder der Reihe \(\varOmega\) für den Argumentwerth \(x\) zuletzt unendlich klein werden, ohne dass dies für jeden Argumentwerth stattfindet. Dieser Fall lässt sich auf den vorigen zurückführen.

Wenn man nämlich in den Reihen für den Argumentwerth \(x+t\) und \(x-t\) die Glieder gleichen Ranges addirt, so erhält man die Reihe
\[2A_0+2A_1\cos t+2A_2\cos 2t+\cdots,\]
\noindent in welcher die Glieder für jeden Werth von \(t\) zuletzt unendlich klein werden und auf welche also die vorige Untersuchung angewandt werden kann.

Bezeichnet man zu diesem Ende den Werth der unendlichen Reihe
\[C+C'x+A_0\,\frac{xx}{2}+A_0\,\frac{tt}{2}-A_1\,\frac{\cos t}{1}-A_2\,\frac{\cos 2t}{4}-A_3\,\frac{\cos 3t}{9}-\cdots\]
\noindent durch \(G(t)\), so dass \(\frac{F(x+t)+F(x-t)}{2}\) überall, wo die Reihen für \(F(x+t)\) und \(F(x-t)\) convergiren, \(=G(t)\) ist, so ergiebt sich Folgendes:

I. Wenn die Glieder der Reihe \(\varOmega\) für den Argumentwerth \(x\) zuletzt unendlich klein werden, so muss
\[\mu\mu\int\limits_{b}^{c} G(t)\cos\mu\,(t-a)\,\lambda(t)\,dt,\]
\noindent wenn \(\lambda\) eine Function wie oben --- Art.~9 --- bezeichnet, mit%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0272}{XII}{256}\WHead{L}{256}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0272}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0272}{256}}%
wachsendem \(\mu\) zuletzt unendlich klein werden. Der Werth dieses Integrals setzt sich zusammen aus den beiden Bestandtheilen
\[\mu\mu\int\limits_{b}^{c}\frac{F(x+t)}{2}\cos\mu\,(t-a)\,\lambda(t)\,dt\ \text{ und }\ \mu\mu\int\limits_{b}^{c}\frac{F(x-t)}{2}\cos\mu\,(t-a)\,\lambda(t)\,dt,\]
\noindent wofern diese Ausdrücke einen Werth haben. Das Unendlichkleinwerden desselben wird daher bewirkt durch das Verhalten der Function \(F\) an zwei symmetrisch zu beiden Seiten von \(x\) gelegenen Stellen. Es ist aber zu bemerken, dass hier Stellen vorkommen müssen, wo jeder Bestandtheil für sich nicht unendlich klein wird; denn sonst würden die Glieder der Reihe für jeden Argumentwerth zuletzt unendlich klein werden. Es müssen also dann die Beiträge der symmetrisch zu beiden Seiten von \(x\) gelegenen Stellen einander aufheben, so dass ihre Summe für ein unendliches \(\mu\) unendlich klein wird. Hieraus folgt, dass die Reihe \(\varOmega\) nur für solche Werthe der Grösse \(x\) convergiren kann, zu welchen die Stellen, wo nicht
\[\mu\mu\int\limits_{b}^{c}F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx\]
\noindent für ein unendliches \(\mu\) unendlich klein wird, symmetrisch liegen. Offenbar kann daher nur dann, wenn die Anzahl dieser Stellen unendlich gross ist, die trigonometrische Reihe mit nicht in's Unendliche abnehmenden Coefficienten für eine unendliche Anzahl von Argumentwerthen convergiren.

Umgekehrt ist
\[A_n=-\,nn\,\frac{2}{\pi}\int\limits_{0}^{\pi}\Bigl(G(t)-A_0\,\frac{tt}{2}\Bigr)\cos nt\,dt\]
\noindent und wird also mit wachsendem \(n\) zuletzt unendlich klein, wenn
\[\mu\mu\int\limits_{b}^{c}G(t)\cos\mu\,(t-a)\,\lambda(t)\,dt\]
\noindent für ein unendliches \(\mu\) immer unendlich klein wird.

II. Wenn die Glieder der Reihe \(\varOmega\) für den Argumentwerth \(x\) zuletzt unendlich klein werden, so hängt es nur von dem Gange der Function \(G(t)\) für ein unendlich kleines \(t\) ab, ob die Reihe convergirt oder nicht, und zwar wird der Unterschied zwischen
\[A_0+A_1+\cdots+A_n\]
\noindent und dem Integrale%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0273}{XII}{257}\WHead{R}{257}{durch eine trigonometrische Reihe.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{17}}%
\Folio{R-0273}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0273}{257}}%
\[\frac{1}{\pi}\int\limits_{0}^{b}G(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}\,t}{\sin\dfrac{t}{2}}}{dt^{2}}\,\varrho(t)\,dt\]
\noindent mit wachsendem \(n\) zuletzt unendlich klein, wenn \(b\) eine zwischen \(0\) und \(\pi\) enthaltene noch so kleine Constante und \(\varrho(t)\) eine solche Function bezeichnet, dass \(\varrho(t)\) und \(\varrho'(t)\) immer stetig und für \(t=b\) gleich Null sind, \(\varrho''(t)\) nicht unendlich viele Maxima und Minima hat, und für \(t=0\), \(\varrho(t)=1\), \(\varrho'(t)=0\), \(\varrho''(t)=0\), \(\varrho'''(t)\) und \(\varrho''''(t)\) aber endlich und stetig sind.

\begin{center}\RDest{hist-7144}12.\end{center}

Die Bedingungen für die Darstellbarkeit einer Function durch eine trigonometrische Reihe können freilich noch etwas beschränkt und dadurch unsere Untersuchungen ohne besondere Voraussetzungen über die Natur der Function noch etwas weiter geführt werden. So z.~B. kann in dem zuletzt erhaltenen Satze die Bedingung, dass \(\varrho''(0)=0\) sei, weggelassen werden, wenn man in dem Integrale
\[\frac{1}{\pi}\int\limits_{0}^{b}G(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}\,t}{\sin\dfrac{t}{2}}}{dt^{2}}\,\varrho(t)\,dt\]
\noindent \(G(t)\) durch \(G(t)-G(0)\) ersetzt. Es wird aber dadurch nichts Wesentliches gewonnen.

Indem wir uns daher zur Betrachtung besonderer Fälle wenden, wollen wir zunächst der Untersuchung für eine Function, welche nicht unendlich viele Maxima und Minima hat, diejenige Vervollständigung zu geben suchen, deren sie nach den Arbeiten \textls{Dirichlet's} noch fähig ist.

Es ist oben bemerkt, dass eine solche Function allenthalben integrirt werden kann, wo sie nicht unendlich wird, und es ist offenbar, dass dies nur für eine endliche Anzahl von Argumentwerthen eintreten kann. Auch lässt der Beweis \textls{Dirichlet's}, dass in dem Integralausdrucke für das \(n\)te Glied der Reihe und für die Summe ihrer \(n\) ersten Glieder der Beitrag aller Strecken mit Ausnahme derer, wo die Function unendlich wird, und der dem Argumentwerth der Reihe unendlich nahe liegenden mit wachsendem \(n\) zuletzt unendlich klein wird, und dass%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0274}{XII}{258}\WHead{L}{258}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0274}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0274}{258}}%
\[\int\limits_{x}^{x+b} f(t)\,\frac{\sin\dfrac{2n+1}{2}\,(x-t)}{\sin\dfrac{x-t}{2}}\,dt,\]
\noindent wenn \(0<b<\pi\) und \(f(t)\) zwischen den Grenzen des Integrals nicht unendlich wird, für ein unendliches \(n\) gegen \(\pi f(x+0)\) convergirt, in der That nichts zu wünschen übrig, wenn man die unnöthige Voraussetzung, dass die Function stetig sei, weglässt. Es bleibt also nur noch zu untersuchen, in welchen Fällen in diesen Integralausdrücken der Beitrag der Stellen, wo die Function unendlich wird, mit wachsendem \(n\) zuletzt unendlich klein wird. Diese Untersuchung ist noch nicht erledigt; sondern es ist nur gelegentlich von \textls{Dirichlet} gezeigt, dass dies stattfindet unter der Voraussetzung, dass die darzustellende Function eine Integration zulässt, was nicht nothwendig ist.

Wir haben oben gesehen, dass, wenn die Glieder der Reihe \(\varOmega\) für jeden Werth von \(x\) zuletzt unendlich klein werden, die Function \(F(x)\), deren zweiter Differentialquotient \(f(x)\) ist, endlich und stetig sein muss, und dass
\[\frac{F(x+\alpha)-2\,F(x)+F(x-\alpha)}{\alpha}\]
\noindent mit \(\alpha\) stets unendlich klein wird. Wenn nun \(F'(x+t)-F'(x-t)\) nicht unendlich viele Maxima und Minima hat, so muss es, wenn \(t\) Null wird, gegen einen festen Grenzwerth \(L\) convergiren oder unendlich gross werden, und es ist offenbar, dass
\[\frac{1}{\alpha}\int\limits_{0}^{\alpha}(F'(x+t)-F'(x-t))\,dt=\frac{F(x+\alpha)-2\,F(x)+F(x-\alpha)}{\alpha}\]
\noindent dann ebenfalls gegen \(L\) oder gegen \(\infty\) convergiren muss und daher nur unendlich klein werden kann, wenn \(F'(x+t)-F'(x-t)\) gegen Null convergirt. Es muss daher, wenn \(f(x)\) für \(x=a\) unendlich gross wird, doch immer \(f(a+t)+f(a-t)\) bis an \(t=0\) integrirt werden können. Dies reicht hin, damit
\[\biggl(\int\limits_{b}^{a-\varepsilon}+\int\limits_{a+\varepsilon}^{c}\biggr)dx\,(f(x)\cos n\,(x-a))\]
\noindent mit abnehmendem \(\varepsilon\) convergire und mit wachsendem \(n\) unendlich klein werde. Weil ferner die Function \(F(x)\) endlich und stetig ist, so muss \(F'(x)\) bis an \(x=a\) eine Integration zulassen und \((x-a)\,F'(x)\) mit \((x-a)\) unendlich klein werden, wenn diese Function nicht unendlich viele Maxima und Minima hat; woraus folgt, dass
\[\frac{d\,(x-a)\,F'(x)}{dx}=(x-a)\,f(x)+F'(x)\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0275}{XII}{259}\WHead{R}{259}{durch eine trigonometrische Reihe.}\WSig{}{17*}}%
\Folio{R-0275}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0275}{259}}%
\noindent und also auch \((x-a)\,f(x)\) bis an \(x=a\) integrirt werden kann. Es kann daher auch \(\int f(x)\sin n\,(x-a)\,dx\) bis an \(x=a\) integrirt werden, und damit die Coefficienten der Reihe zuletzt unendlich klein werden, ist offenbar nur noch nöthig, dass
\[ \int\limits_{b}^{c} f(x)\sin n\,(x-a)\,dx,\ \text{ wo }\ b<a<c, \]
mit wachsendem \(n\) zuletzt unendlich klein werde. Setzt man
\[ f(x)\,(x-a)=\varphi(x), \]
so ist, wenn diese Function nicht unendlich viele Maxima und Minima hat, für ein unendliches \(n\)
\[ \int\limits_{b}^{c} f(x)\sin n\,(x-a)\,dx=\int\limits_{b}^{c}\frac{\varphi(x)}{x-a}\sin n\,(x-a)\,dx=\pi\,\frac{\varphi(a+0)+\varphi(a-0)}{2}, \]
wie \textls{Dirichlet} gezeigt hat. Es muss daher
\[ \varphi(a+t)+\varphi(a-t)=f(a+t)\,t-f(a-t)\,t \]
mit \(t\) unendlich klein werden, und da
\[ f(a+t)+f(a-t) \]
bis an \(t=0\) integrirt werden kann und folglich auch
\[ f(a+t)\,t+f(a-t)\,t \]
mit \(t\) unendlich klein wird, so muss sowohl \(f(a+t)\,t\), als \(f(a-t)\,t\) mit abnehmendem \(t\) zuletzt unendlich klein werden. Von Functionen, welche unendlich viele Maxima und Minima haben, abgesehen, ist es also zur Darstellbarkeit der Function \(f(x)\) durch eine trigonometrische Reihe mit in's Unendliche abnehmenden Coefficienten hinreichend und nothwendig, dass, wenn sie für \(x=a\) unendlich wird, \(f(a+t)\,t\) und \(f(a-t)\,t\) mit \(t\) unendlich klein werden und \(f(a+t)+f(a-t)\) bis an \(t=0\) integrirt werden kann.

Durch eine trigonometrische Reihe, deren Coefficienten nicht zuletzt unendlich klein werden, kann eine Function \(f(x)\), welche nicht unendlich viele Maxima und Minima hat, da
\[ \mu\mu\int\limits_{b}^{c} F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx \]
nur für eine endliche Anzahl von Stellen für ein unendliches \(\mu\) nicht unendlich klein wird, auch nur für eine endliche Anzahl von Argumentwerthen dargestellt werden, wobei es unnöthig ist länger zu verweilen.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0276}{XII}{260}\WHead{L}{260}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0276}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0276}{260}}%
\begin{center}\RDest{hist-7197}13.\end{center}

Was die Functionen betrifft, welche unendlich viele Maxima und Minima haben, so ist es wohl nicht überflüssig zu bemerken, dass eine Function \(f(x)\), welche unendlich viele Maxima und Minima hat, einer Integration durchgehends fähig sein kann, ohne durch die \textls{Fourier}'sche Reihe darstellbar zu sein. \WMark{(\textsuperscript{7})} Dies findet z. B. statt, wenn \(f(x)\) zwischen 0 und \(2\pi\) gleich
\[ \frac{d\left(x^{\nu}\cos\frac{1}{x}\right)}{dx},\ \text{ und }\ 0<\nu<\tfrac{1}{2} \]
ist. Denn es wird in dem Integral \(\int\limits_{0}^{2\pi} f(x)\cos n\,(x-a)\,dx\) mit wachsendem \(n\) der Beitrag derjenigen Stelle, wo \(x\) nahe \(=\sqrt{\frac{1}{n}}\) ist, allgemein zu reden, zuletzt unendlich gross, so dass das Verhältniss dieses Integrals zu
\[ \tfrac{1}{2}\sin\left(2\sqrt{n}-n\,a+\frac{\pi}{4}\right)\sqrt{\pi}\,n^{\frac{1-2\nu}{4}} \]
gegen 1 convergirt, wie man auf dem gleich anzugebenden Wege finden wird. Um dabei das Beispiel zu verallgemeinern, wodurch das Wesen der Sache mehr hervortritt, setze man
\[ \int f(x)\,dx=\varphi(x)\cos\psi(x) \]
und nehme an, dass \(\varphi(x)\) für ein unendlich kleines \(x\) unendlich klein und \(\psi(x)\) unendlich gross werde, übrigens aber diese Functionen nebst ihren Differentialquotienten stetig seien und nicht unendlich viele Maxima und Minima haben. Es wird dann
\[ f(x)=\varphi'(x)\cos\psi(x)-\varphi(x)\,\psi'(x)\sin\psi(x) \]
und
\[ \int f(x)\cos n\,(x-a)\,dx \]
gleich der Summe der vier Integrale
\begin{gather*}
\tfrac{1}{2}\int\varphi'(x)\cos\bigl(\psi(x)\pm n(x-a)\bigr)\,dx,\\
-\tfrac{1}{2}\int\varphi(x)\,\psi'(x)\sin\bigl(\psi(x)\pm n(x-a)\bigr)\,dx.
\end{gather*}
Man betrachte nun, \(\psi(x)\) positiv genommen, das Glied
\[ -\tfrac{1}{2}\int\varphi(x)\,\psi'(x)\sin\bigl(\psi(x)+n\,(x-a)\bigr)\,dx \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0277}{XII}{261}\WHead{R}{261}{durch eine trigonometrische Reihe.}}%
\Folio{R-0277}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0277}{261}}%
\noindent und untersuche in diesem Integrale die Stelle, wo die Zeichenwechsel des Sinus sich am langsamsten folgen. Setzt man
\[ \psi(x)+n\,(x-a)=y, \]
so geschieht dies, wo \(\frac{dy}{dx}=0\) ist, und also,
\[ \psi'(\alpha)+n=0 \]
gesetzt, für \(x=\alpha\). Man untersuche also das Verhalten des Integrals
\[ -\tfrac{1}{2}\int\limits_{\alpha-\varepsilon}^{\alpha+\varepsilon}\varphi(x)\,\psi'(x)\sin y\,dx \]
für den Fall, dass \(\varepsilon\) für ein unendliches \(n\) unendlich klein wird, und führe hiezu \(y\) als Variable ein. Setzt man
\[ \psi(\alpha)+n\,(\alpha-a)=\beta, \]
so wird für ein hinreichend kleines \(\varepsilon\)
\[ y=\beta+\psi''(\alpha)\,\frac{(x-\alpha)^2}{2}+\Wcdots{3} \]
und zwar ist \(\psi''(\alpha)\) positiv, da \(\psi(x)\) für ein unendlich kleines \(x\) positiv unendlich wird; es wird ferner
\[ \frac{dy}{dx}=\psi''(\alpha)\,(x-\alpha)=\pm\sqrt{2\psi''(\alpha)\,(y-\beta)}, \]
je nachdem \(x-\alpha\gtrless 0\), und
\begin{gather*}
-\tfrac{1}{2}\int\limits_{\alpha-\varepsilon}^{\alpha+\varepsilon}\varphi(x)\,\psi'(x)\sin y\,dx\\
=\tfrac{1}{2}\Biggl(\int\limits_{\beta+\psi''(\alpha)\frac{\varepsilon\varepsilon}{2}}^{\beta}-\int\limits_{\beta}^{\beta+\psi''(\alpha)\frac{\varepsilon\varepsilon}{2}}\Biggr)\left(\sin y\,\frac{dy}{\sqrt{y-\beta}}\right)\frac{\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\,\psi''(\alpha)}}\\
=-\int\limits_{0}^{\psi''(\alpha)\frac{\varepsilon\varepsilon}{2}}\sin(y+\beta)\,\frac{dy}{\sqrt{y}}\,\frac{\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\,\psi''(a)}}\Sic{44}.
\end{gather*}
Lässt man also mit wachsendem \(n\) die Grösse \(\varepsilon\) so abnehmen, dass \(\psi''(\alpha)\varepsilon\varepsilon\) unendlich gross wird, so wird, falls
\[ \int\limits_{0}^{\infty}\sin(y+\beta)\,\frac{dy}{\sqrt{y}}, \]
welches bekanntlich gleich ist \(\sin\left(\beta+\frac{\pi}{4}\right)\sqrt{\pi}\), nicht Null ist, von Grössen niederer Ordnung abgesehen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0278}{XII}{262}\WHead{L}{262}{XII. Ueber die Darstellbarkeit einer Function}}%
\Folio{R-0278}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0278}{262}}%
\[ -\tfrac{1}{2}\int\limits_{\alpha-\varepsilon}^{\alpha+\varepsilon}\varphi(x)\psi'(x)\sin(\psi(x)+n(x-a))dx=-\sin\left(\beta+\frac{\pi}{4}\right)\frac{\sqrt{\pi}\,\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\,\psi''(\alpha)}}. \]
Es wird daher, wenn diese Grösse nicht unendlich klein wird, das Verhältniss von
\[ \int\limits_{0}^{2\pi} f(x)\cos n(x-a)\,dx \]
zu dieser Grösse, da dessen übrige Bestandtheile unendlich klein werden, bei unendlichem Zunehmen von \(n\) gegen 1 convergiren.

Nimmt man an, dass \(\varphi(x)\) und \(\psi'(x)\) für ein unendlich kleines \(x\) mit Potenzen von \(x\) von gleicher Ordnung sind und zwar \(\varphi(x)\) mit \(x^{\nu}\) und \(\psi'(x)\) mit \(x^{-\mu-1}\), so dass \(\nu>0\) und \(\mu\geqq 0\) sein muss, so wird für ein unendliches \(n\)
\[ \frac{\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\psi''(\alpha)}} \]
von gleicher Ordnung mit \(\alpha^{\nu-\frac{\mu}{2}}\) und daher nicht unendlich klein, wenn \(\mu\geqq 2\nu\). Ueberhaupt aber wird, wenn \(x\psi'(x)\) oder, was damit identisch ist, wenn \(\frac{\psi(x)}{\log x}\) für ein unendlich kleines \(x\) unendlich gross ist, sich \(\varphi(x)\) immer so annehmen lassen, dass für ein unendlich kleines \(x\) \(\varphi(x)\) unendlich klein,
\[ \varphi(x)\,\frac{\psi'(x)}{\sqrt{2\,\psi''(x)}}=\frac{\varphi(x)}{\sqrt{-2\,\frac{d}{dx}\,\frac{1}{\psi'(x)}}}=\frac{\varphi(x)}{\sqrt{-2\lim\frac{1}{x\,\psi'(x)}}} \]
aber unendlich gross wird, und folglich \(\int\limits_{x} f(x)\,dx\) bis an \(x=0\) erstreckt werden kann, während
\[ \int\limits_{0}^{2\pi} f(x)\cos n\,(x-a)\,dx \]
für ein unendliches \(n\) nicht unendlich klein wird. Wie man sieht, heben sich in dem Integrale \(\int\limits_{x} f(x)\,dx\) bei unendlichem Abnehmen von \(x\) die Zuwachse des Integrals, obwohl ihr Verhältniss zu den Aenderungen von \(x\) sehr rasch wächst, wegen des raschen Zeichenwechsels der Function \(f(x)\) einander auf; durch das Hinzutreten des Factors \(\cos n\,(x-a)\) aber wird hier bewirkt, dass diese Zuwachse sich summiren.

Ebenso wohl aber, wie hienach für eine Function trotz der durchgängigen Möglichkeit der Integration die \textls{Fourier}'sche Reihe nicht convergiren und selbst ihr Glied zuletzt unendlich gross werden kann,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0279}{XII}{263}\WHead{R}{263}{durch eine trigonometrische Reihe.}}%
\Folio{R-0279}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0279}{263}}%
--- ebenso wohl können trotz der durchgängigen Unmöglichkeit der Integration von \(f(x)\) zwischen je zwei noch so nahen Werthen unendlich viele Werthe von \(x\) liegen, für welche die Reihe \(\varOmega\) convergirt.

Ein Beispiel liefert, \((nx)\) in der Bedeutung, wie oben (Art. 6.) genommen, die durch die Reihe
\[
\sum_{1,\,\infty}\frac{(nx)}{n}
\]
gegebene Function, welche für jeden rationalen Werth von \(x\) vorhanden ist und sich durch die trigonometrische Reihe
\[
\sum_{1,\,\infty}\frac{{}^{n}\Sigma^{\theta}-(-1)^{\theta}}{n\pi}\sin 2nx\pi,\quad\WMark{(\textsuperscript{8})}
\]
wo für \(\theta\) alle Theiler von \(n\) zu setzen sind, darstellen lässt, welche aber in keinem noch so kleinen Grössenintervall zwischen endlichen Grenzen enthalten ist und folglich nirgends eine Integration zulässt.

Ein anderes Beispiel erhält man, wenn man in den Reihen
\[
\sum_{0,\,\infty}c_n\cos nnx,\qquad\sum_{1,\,\infty}c_n\sin nnx
\]
für \(c_0\), \(c_1\), \(c_2\), \Wdots{3} positive Grössen setzt, welche immer abnehmen und zuletzt unendlich klein werden, während \(\Wsum\limits_{1,\,n}^{s}c_s\) mit \(n\) unendlich gross wird. Denn wenn das Verhältniss von \(x\) zu \(2\pi\) rational und in den kleinsten Zahlen ausgedrückt, ein Bruch mit dem Nenner \(m\) ist, so werden offenbar diese Reihen convergiren oder in's Unendliche wachsen, je nachdem
\[
\sum_{0,\,m-1}\cos nnx,\qquad\sum_{0,\,m-1}\sin nnx
\]
gleich Null oder nicht gleich Null sind. Beide Fälle aber treten nach einem bekannten Theoreme der Kreistheilung\WMark{*)}\PrintNote{R-0279-1}{263}{\WMark{*)}\, Disquis. ar. pag. 636 art. 356. (\textls{Gauss} Werke Bd. I. pag. 442.)} zwischen je zwei noch so engen Grenzen für unendlich viele Werthe von \(x\) ein.

In einem eben so grossen Umfange kann die Reihe \(\varOmega\) auch convergiren, ohne dass der Werth der Reihe
\[
C'+A_0x-\sum\frac{1}{nn}\frac{dA_n}{dx},
\]
welche man durch Integration jedes Gliedes aus \(\varOmega\) erhält, durch ein noch so kleines Grössenintervall integrirt werden könnte.

Wenn man z. B. den Ausdruck%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0280}{XII}{264}\WHead{L}{264}{XII. Ueber die Darstellbarkeit einer Function etc.}}%
\Folio{R-0280}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0280}{264}}%
\[
\sum_{1,\,\infty}\frac{1}{n^{3}}(1-q^{n})\log\left(\frac{-\log(1-q^{n})}{q^{n}}\right),
\]
wo die Logarithmen so zu nehmen sind, dass sie für \(q=0\) verschwinden, nach steigenden Potenzen von \(q\) entwickelt und darin \(q=e^{xi}\) setzt, so bildet der imaginäre Theil eine trigonometrische Reihe, welche zweimal nach \(x\) differentiirt in jedem Grössenintervall unendlich oft convergirt, während ihr erster Differentialquotient unendlich oft unendlich wird.

In demselben Umfange, d. h. zwischen je zwei noch so nahen Argumentwerthen unendlich oft, kann die trigonometrische Reihe auch selbst dann convergiren, wenn ihre Coefficienten nicht zuletzt unendlich klein werden. Ein einfaches Beispiel einer solchen Reihe bildet die unendliche Reihe \(\Wsum\limits_{1,\,\infty}\sin(n!\,x\pi)\), wo \(n!\), wie gebräuchlich,
\[
=1\pdot 2\pdot 3\Wdots{3}n,
\]
welche nicht bloss für jeden rationalen Werth von \(x\) convergirt, indem sie sich in eine endliche verwandelt, sondern auch für eine unendliche Anzahl von irrationalen, von denen die einfachsten sind \(\sin 1\), \(\cos 1\), \(\frac{2}{e}\) und deren Vielfache, ungerade Vielfache von \(e\), \(\dfrac{e-\dfrac{1}{e}}{4}\), u. s. w. \WMark{(\textsuperscript{9})}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0281}{XII}{265}\WHead{N}{}{Inhalt.}}%
\Folio{R-0281}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0281}{265}}%
\noindent\begin{tabular}{@{}p{4.6em}@{}p{\dimexpr\linewidth-4.6em\relax}@{}}
\multicolumn{2}{@{}r@{}}{\scriptsize Seite}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1em\hangafter=1\relax \RJump{hist-6290}{Geschichte der Frage über die Darstellbarkeit einer Function durch eine trigonometrische Reihe.}}\\
\RJump{hist-6293}{\hspace*{1.4em}§.~1.} & \RJump{hist-6293}{Von \textls{Euler} bis \textls{Fourier}.}\\
 & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6293}{Ursprung der Frage in dem Streite über die Tragweite der d'\textls{Alembert}'schen und \textls{Bernoulli}'schen Lösung des Problems der schwingenden Saiten im Jahre 1753. Ansichten von \textls{Euler}, d'\textls{Alembert}, \textls{Lagrange} }\RDots\makebox[2.2em][r]{\RNum{hist-6293}{227}}\\
\RJump{hist-6400}{\hspace*{1.4em}§.~2.} & \RJump{hist-6400}{Von \textls{Fourier} bis \textls{Dirichlet}.}\\
 & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6400}{Richtige Ansicht \textls{Fourier}'s, bekämpft von \textls{Lagrange}. 1807. \textls{Cauchy}. 1826 }\RDots\makebox[2.2em][r]{\RNum{hist-6400}{232}}\\
\RJump{hist-6457}{\hspace*{1.4em}§.~3.} & \RJump{hist-6457}{Seit \textls{Dirichlet}.}\\
 & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6457}{Erledigung der Frage durch \textls{Dirichlet} für die in der Natur vorkommenden Functionen. 1829. \textls{Dirksen}. \textls{Bessel}. 1839. }\RDots\makebox[2.2em][r]{\RNum{hist-6457}{235}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1em\hangafter=1\relax \RJump{hist-6542}{Ueber den Begriff eines bestimmten Integrals und den Umfang seiner Gültigkeit.}}\\
\RJump{hist-6545}{\hspace*{1.4em}§.~4.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6545}{Definition eines bestimmten Integrals }\RDots\makebox[2.2em][r]{\RNum{hist-6545}{239}}\\
\RJump{hist-6576}{\hspace*{1.4em}§.~5.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6576}{Bedingungen der Möglichkeit eines bestimmten Integrals }\RDots\makebox[2.2em][r]{\RNum{hist-6576}{240}}\\
\RJump{hist-6610}{\hspace*{1.4em}§.~6.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6610}{Besondere Fälle }\RDots\makebox[2.2em][r]{\RNum{hist-6610}{241}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1em\hangafter=1\relax \RJump{hist-6681}{Untersuchung der Darstellbarkeit einer Function durch eine trigonometrische Reihe, ohne besondere Voraussetzungen über die Natur der Function.}}\\
\RJump{hist-6684}{\hspace*{1.4em}§.~7.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6684}{Plan der Untersuchung }\RDots\makebox[2.2em][r]{\RNum{hist-6684}{244}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1.9em\hangafter=1\relax \RJump{hist-6713}{\makebox[1.9em][l]{\hspace*{.3em}I.}Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe, deren Coefficienten zuletzt unendlich klein werden.}}\\
\RJump{hist-6713}{\hspace*{1.4em}§.~8.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6713}{Beweise einiger für diese Untersuchung wichtigen Sätze }\RDots\makebox[2.2em][r]{\RNum{hist-6713}{245}}\\
\RJump{hist-6958}{\hspace*{1.4em}§.~9.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6958}{Bedingungen für die Darstellbarkeit einer Function durch eine trigonometrische Reihe mit in's Unendliche abnehmenden Coefficienten }\hfill\makebox[2.2em][r]{\RNum{hist-6958}{251}}\\
\RJump{hist-7057}{\hspace*{1.4em}§.~10.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7057}{Die Coefficienten der \textls{Fourier}'schen Reihe werden zuletzt unendlich klein, wenn die darzustellende Function durchgehends endlich bleibt und eine Integration zulässt }\RDots\makebox[2.2em][r]{\RNum{hist-7057}{253}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1.9em\hangafter=1\relax \RJump{hist-7101}{\makebox[1.9em][l]{II.}Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe mit nicht in's Unendliche abnehmenden Coefficienten.}}\\
\RJump{hist-7101}{\hspace*{1.4em}§.~11.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7101}{Zurückführung dieses Falles auf den vorigen }\RDots\makebox[2.2em][r]{\RNum{hist-7101}{255}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\relax \RJump{hist-7144}{Betrachtung besonderer Fälle.}}\\
\RJump{hist-7144}{\hspace*{1.4em}§.~12.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7144}{Functionen, welche nicht unendlich viele Maxima und Minima haben }\hfill\makebox[2.2em][r]{\RNum{hist-7144}{257}}\\
\RJump{hist-7197}{\hspace*{1.4em}§.~13.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7197}{Functionen, welche unendlich viele Maxima und Minima haben }\RDots\makebox[2.2em][r]{\RNum{hist-7197}{260}}\\
\end{tabular}

\WRule[.14\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0282,level=1]{Notes to XII}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0282}{XII-Notes}{266}\WHead{N}{}{}}%
\Folio{R-0282}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0282}{266}}%
\begin{center}\large\textls{Anmerkungen.}\end{center}

(1) (Zu Seite 237. Anmerkung.) Nehmen wir an, dass die Function \(f(x)\) in dem Intervalle \(\Delta\) zwischen \(x\) und \(x_1 > x\) nicht wachse, und bezeichnen wir mit \(g\) die obere Grenze der Werthe, die \(f(x+\xi)\) für \(0<\xi<\Delta\) annimmt, d. h. einen Werth, der von keinem dieser Functionswerthe überschritten, aber mit jedem beliebigen Grad von Annäherung erreicht wird, so wird \(g - f(x+\xi)\) mit wachsendem \(\xi\) niemals abnehmen, während es doch beliebig klein werden soll, d. h. es ist \(\mathop{\mathrm{Lim}}\limits_{\xi=0}\,(g - f(x+\xi)) = 0\), \(g = f(x+0)\). Der Satz, dass ein System reeller Zahlen \(\mathfrak{S}\), dessen in endlicher oder unendlicher Zahl vorhandene Individuen \(s\) einen endlichen Zahlwerth nicht übersteigen, eine obere Grenze hat, ist wohl zuerst von Weierstrass präcis ausgesprochen und bewiesen (vgl. O. Biermann, Theorie der analytischen Functionen §. 16. Leipzig, Teubner, 1884). Sehr einfach ist der Beweis auf Grund der Anschauungen von Dedekind über Irrationalzahlen (Stetigkeit und irrationale Zahlen, Braunschweig, Vieweg, 1872). Theilt man nämlich die reelle Zahlenreihe in zwei Theile \(A\) und \(B\) ein, so dass jede Zahl \(a\) in \(A\) von Zahlen des Systems \(\mathfrak{S}\) überschritten, jede Zahl \(b\) in \(B\) nicht überschritten wird, so werden diese beiden Theile \(A\) und \(B\) durch eine existirende Zahl \(g\) getrennt, der offenbar die charakterischen\Sic{45} Merkmale der oberen Grenze von \(\mathfrak{S}\) zukommen.

(2) (Zu Seite 241.) Es findet sich hierzu eine fragmentarische handschriftliche Bemerkung von Riemann, die wir folgendermassen herzustellen versuchen, da sie zur Vervollständigung des Beweises nothwendig ist, dass das Verschwinden von \(\Delta\) mit \(d\) auch die für die Convergenz von \(S\) ausreichende Bedingung ist. Es könnte scheinen als ob, wenn auch bei zwei verschiedenen Eintheilungen, in denen die Intervalle \(\delta'\), \(\delta''\) kleiner als \(d\) und folglich der Unterschied zwischen dem grössten und kleinsten Werthe (oberer und unterer Grenze) der Summe \(S\), die für die beiden Eintheilungen mit \(S'\), \(S''\) bezeichnet sei, kleiner als eine gegebene Grösse \(\varepsilon\) ist, doch die Summen \(S'\), \(S''\) selbst um ein endliches Stück auseinander liegen könnten. Um die Unmöglichkeit hiervon einzusehen, bilde man eine dritte Eintheilung \(\delta\), der die Summe \(S\) entspreche, indem man \(\delta'\) und \(\delta''\) gleichzeitig ausführt. Da nun jedes Element \(\delta'\) aus einer ganzen Anzahl von Elementen \(\delta\) besteht, so wird, wenn ein beliebiger Werth von \(S\) betrachtet wird, die Summe der diesen Elementen \(\delta\) entsprechenden Glieder von \(S\) zwischen dem grössten und kleinsten Werth des dem Element \(\delta'\) entsprechenden Gliedes von \(S'\) liegen, und folglich auch die ganze Summe \(S\) zwischen dem grössten und kleinsten Werth von \(S'\) und ebenso auch zwischen dem grössten und kleinsten Werth von \(S''\); folglich können \(S\), \(S'\), \(S''\) nicht um mehr als \(\varepsilon\) von einander verschieden sein.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0283}{XII-Notes}{267}\WHead{R}{267}{Anmerkungen.}}%
\Folio{R-0283}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0283}{267}}%
(3) (Zu Seite 243.) Dass jede endliche Function \(f(x)\), die zwischen den Grenzen \(a\) und \(b\) nicht wächst, und folglich jede Function, die nicht unendlich viele Maxima und Minima hat, einer Integration fähig ist, beweist man so.

Sei
\[
\begin{gathered}
a = x_1 < x_2 < x_3 \Wcdots{3} < x_n = b,\\
\delta_1 = x_2 - x_1,\ \ \delta_2 = x_3 - x_2,\ \Wcdots{3}\ \delta_{n-1} = x_n - x_{n-1},\\
D_1 = f(x_1) - f(x_2),\ \ D_2 = f(x_2) - f(x_3),\ \Wcdots{3}\ D_{n-1} = f\bigl(x_{n-1}\bigr) - f\bigl(x_n\bigr),\\
D_1 + D_2 + \Wcdots{3} + D_{n-1} = f(a) - f(b).
\end{gathered}
\]
Da nach Voraussetzung \(f(x)\) nicht wächst, so sind die Grössen \(D_1, D_2, \Wcdots{3}\ D_{n-1}\) die grössten Schwankungen in den Intervallen \(\delta_1, \delta_2 \Wdots{3}, \delta_{n-1}\) und alle positiv oder wenigstens keines von ihnen negativ. Ist \(m\) die Anzahl derjenigen Intervalle, in denen \(D > \sigma\), so ist \(m\sigma < f(a) - f(b)\) oder
\[
m < \frac{f(a) - f(b)}{\sigma}.
\]
Sind also die sämmtlichen Intervalle \(\delta\) kleiner als \(d\), so ist die Gesammtgrösse der Intervalle, von denen die grösste Schwankung grösser als \(\sigma\) ist, \(\displaystyle < \frac{f(a) - f(b)}{\sigma}\, d\) und wird also, w. z. b. w., mit \(d\) zugleich unendlich klein.

(4) (Zu Seite 251.) Die hier gebrauchten Grössen \(B_{\mu\pm n}\) haben den Ausdruck
\begin{align*}
B_{\mu+n} &= \tfrac{1}{2}\cos(\mu+n)(x-a)\bigl(a_n\sin na + b_n\cos na\bigr)\\
&\quad + \tfrac{1}{2}\sin(\mu+n)(x-a)\bigl(a_n\cos na - b_n\sin na\bigr),\\
B_{\mu-n} &= \tfrac{1}{2}\cos(\mu-n)(x-a)\bigl(a_n\sin na + b_n\cos na\bigr)\\
&\quad - \tfrac{1}{2}\sin(\mu-n)(x-a)\bigl(a_n\cos na - b_n\sin na\bigr).
\end{align*}
Zur Ergänzung ist noch zu beweisen, dass auch
\[
\mu\mu\int\limits_b^c \left(C + C'x + A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a)\,\lambda\,(x)\,dx
\]
den Grenzwerth 0 hat. Dies erreicht man wohl am einfachsten, wenn man
\[
\begin{gathered}
\left(C + C'x + A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a) = -\,\frac{1}{\mu\mu}\,\frac{d^2B}{dx^2},\\
B = \left(C - \frac{3A_0}{\mu\mu} + C'x + A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a) - 2\left(C' + A_0x\right)\frac{\sin\mu\,(x-\alpha)}{\mu}\Sic{46}
\end{gathered}
\]
setzt und eine zweimalige partielle Integration anwendet. Dass Integrale wie
\[
\int\limits_b^c \cos\mu\,(x-a)\,\lambda''\,(x)\,dx, \qquad \int\limits_b^c \sin\mu\,(x-a)\,\lambda''\,(x)\,dx
\]
mit unendlich wachsendem \(\mu\) verschwinden, kann man entweder nach der Dirichlet'schen Methode, oder einfacher mittels des du Bois-Reymond'schen Mittelwerthsatzes beweisen, wonach, wenn \(\varphi\,(x)\) eine zwischen den Grenzen \(b\) und \(c\) nicht wachsende oder nicht abnehmende Function und \(\xi\) ein zwischen \(b\) und \(c\) gelegener Werth ist,
\[
\int\limits_b^c f(x)\,\varphi\,(x)\,dx = \varphi\,(b)\int\limits_b^\xi f(x)\,dx + \varphi\,(c)\int\limits_\xi^c f(x)\,dx.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0284}{XII-Notes}{268}\WHead{L}{268}{Anmerkungen.}}%
\Folio{R-0284}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0284}{268}}%
(5) (Zu Seite 252.) Die unter II. aufgestellten Sätze bedürfen einer Erläuterung:

Da die Function \(f(x)\) um \(2\pi\) periodisch angenommen ist, so muss
\[
F(x+2\pi) - F(x) = \varphi\,(x)
\]
die Eigenschaft haben, dass
\[
\frac{\varphi\,(x+\alpha+\beta) - \varphi\,(x+\alpha-\beta) - \varphi\,(x-\alpha+\beta) + \varphi\,(x-\alpha-\beta)}{4\alpha\beta}
\]
unter der im Text gemachten Voraussetzung sich mit \(\alpha\) und \(\beta\) der Grenze 0 nähert. Es ist daher \(\varphi\,(x)\) eine lineare Function von \(x\), und folglich lassen sich die Constanten \(C'\), \(A_0\) so bestimmen, dass
\[
\varPhi\,(x) = F(x) - C'x - A_0\,\frac{xx}{2}
\]
eine um \(2\pi\) periodische Function von \(x\) ist.

Nun ist über die Function \(F(x)\) weiter die Voraussetzung gemacht, dass für beliebige Grenzen \(b\), \(c\)
\[
\mu\mu\int\limits_b^c F(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx
\]
mit unendlich wachsendem \(\mu\) sich der Grenze 0 nähere, wenn \(\lambda\,(x)\) den im Text angegebenen Bedingungen genügt, woraus folgt, dass unter den gleichen Voraussetzungen
\[
\mu\mu\int\limits_b^c \varPhi\,(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx
\]
sich der Grenze 0 nähert.

Es sei nun \(b < -\pi\), \(c > \pi\), und man nehme, was zulässig ist, \(\lambda\,(x)\) im Intervall von \(-\pi\) bis \(+\pi = 1\), so folgt, dass auch:
\[
\begin{gathered}
\mu\mu\int\limits_b^{-\pi} \varPhi\,(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx + \mu\mu\int\limits_\pi^c \varPhi\,(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx\\
+\,\mu\mu\int\limits_{-\pi}^{+\pi} \varPhi\,(x)\cos\mu\,(x-a)\,dx
\end{gathered}
\]
Null zur Grenze hat. Nun kann man, wenn \(\mu\) eine ganze Zahl \(n\) ist, mit Rücksicht auf die Periodicität von \(\varPhi\,(x)\) für diese Summe setzen:
\[
nn\int\limits_{b+2\pi}^c \varPhi\,(x)\cos n\,(x-a)\,\lambda_1\,(x)\,dx + nn\int\limits_{-\pi}^{+\pi} \varPhi\,(x)\cos n\,(x-a)\,dx,
\]
wenn in dem Intervall von \(b+2\pi\) bis \(\pi\) \(\lambda_1\,(x) = \lambda\,(x-2\pi)\) und in dem Intervall von \(\pi\) bis \(c\) \(\lambda_1\,(x) = \lambda\,(x)\) ist, so dass \(\lambda_1\,(x)\) zwischen den Grenzen \(b+2\pi\) und \(c\) den Voraussetzungen über die Function \(\lambda\,(x)\) genügt. Demnach hat das erste Glied der obigen Summe für sich den Grenzwerth 0, und folglich ist auch der Grenzwerth von
\[
\mu\mu\int\limits_{-\pi}^{+\pi} \varPhi\,(x)\cos\mu\,(x-a)\,dx
\]
gleich Null.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0285}{XII-Notes}{269}\WHead{R}{269}{Anmerkungen.}}%
\Folio{R-0285}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0285}{269}}%
(6) (Zu Seite 253.) Hier scheint für die Function \(\lambda(x)\) die Bedingung hinzugefügt werden zu müssen, dass sie sich nach dem Intervall \(2\pi\) periodisch wiederholt (die mit der nachher gemachten Annahme verträglich ist). In der That würde z. B. das in Rede stehende Integral nicht sich der Grenze 0 nähern, wenn \(F(t)-C't-A_0\,\dfrac{tt}{2}=\text{const.}\) und \(\lambda(t)=(x-t)^3\) gesetzt würde. Dagegen lässt sich unter der Voraussetzung der Periodicität von \(\lambda(x)\) das Verschwinden dieses Integrals durch Ausführung der Differentiation
\[
\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}
\]
\noindent durch Anwendung des Satzes 3, Art. 8 und eines ähnlichen Verfahrens wie in der Anmerkung (5) leicht darthun.

Gegen die Anmerkungen (5) (6), die in der ersten Auflage dieser Gesammtausgabe die Nummern (1) (2) hatten, hat Ascoli in einer Abhandlung über trigonometrische Reihen (Accademia dei Lincei 1880) verschiedene Bedenken erhoben. Sie sollen gleichwohl hier unverändert bleiben; nur möge Folgendes beigefügt werden.

Der Beweis des Satzes, nach dem die in der Anmerkung (5) mit \(\varphi(x)\) bezeichnete Function eine lineare sein muss (für den ich auf eine Abhandlung von G. Cantor in Crelle's Journal Bd. 72, S. 141 verweise), setzt allerdings voraus, dass die Function \(f(x)\) für jeden Werth von \(x\) existirt (also auch endlich ist). Mir scheinen aber die Nummern I, II des Art. 9 überhaupt nur dann ganz verständlich, wenn diese Existenz vorausgesetzt wird, selbst dann, wenn man wie Ascoli will, die Forderung, durch Hinzufügung eines Ausdrucks \(-C'x-A_0\,\dfrac{xx}{2}\) in eine periodische Function verwandelt zu werden, unter die Bedingungen für die Function \(F(x)\) mit aufnimmt. Lässt man die Voraussetzung der durchgängigen Existenz von \(f(x)\) fallen, so kann es unendlieh\Sic{47} viele verschiedene Functionen \(F(x)\) geben, die sich nicht blos um lineare Ausdrücke von einander unterscheiden. Art. 9, III behält allerdings seine Bedeutung auch dann noch, wenn die durchgehende Existenz von \(f(x)\) nicht vorausgesetzt wird, sondern wie in Art. 8 \(F(x)\) durch die Reihe \(C-\dfrac{A_1}{1}-\dfrac{A_2}{4}-\dfrac{A_3}{9}\Wcdots{3}\) definirt ist.

Bei der Anmerkung (6) ist zuzugeben, dass es genügt, da die Function \(\lambda(t)\) in den Formeln des Textes nur in dem Intervall \(-\pi\) bis \(+\pi\) vorkommt, nicht die Periodicität von \(\lambda(t)\) und \(\lambda'(t)\), sondern nur die Formeln \(\lambda(\pi)=\lambda(-\pi)\), \(\lambda'(\pi)=\lambda'(-\pi)\) vorauszusetzen, also nicht eigentlich die Periodicität, sondern die Möglichkeit der stetigen periodischen Fortsetzung. Da aber die Function \(F(t)-C't-\dfrac{A_0}{2}\,t^2\) auf Seite 251 durch die Reihe \(C-\dfrac{A_1}{1}-\dfrac{A_2}{4}-\dfrac{A_3}{9}\Wcdots{3}\) und nicht wie Ascoli annimmt, durch \(-\dfrac{A_1}{1}-\dfrac{A_2}{4}-\dfrac{A_3}{9}\Wcdots{3}\) definirt ist, so ist die Annahme des Beispiels, dass \(F(t)-c't\Sic{48}-\dfrac{A_0}{2}\,t^2\) eine von Null verschiedene Constante sei, sehr wohl zulässig.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0286}{XII-Notes}{270}\WHead{L}{270}{Anmerkungen.}}%
\Folio{R-0286}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0286}{270}}%
Auch das Verfahren, das ich nach Analogie der Note (5) zum Beweis des Verschwindens des Integrals
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{+\pi}\Phi(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\lambda(t)\,dt
\]
\noindent angewandt habe, muss ich etwas genauer darlegen.

Führt man die Differentiation unter dem Integral aus, so erhält man einen mehrgliedrigen Ausdruck, dessen einer Term, wenn zur Abkürzung \(\dfrac{2n+1}{2}=\mu\) gesetzt wird, lautet
\[
-\mu^2\int\limits_{-\pi}^{+\pi}\Phi(t)\,\frac{\lambda(t)}{\sin\dfrac{x-t}{2}}\,\sin\mu\,(x-t)\,dt\,,
\]
\noindent oder wenn \(\lambda(t)=\lambda_1(t)\,\sin\dfrac{x-t}{2}\) und \(x=a+\pi\) gesetzt wird,
\[
(-1)^n\Sic{49}\,\mu^2\int\limits_{-\pi}^{+\pi}\Phi(t)\,\lambda_1(t)\,\cos\mu\,(a-t)\,dt\,.
\]

Man wähle nun \(b\), \(c\) so, dass das Intervall von \(b\) bis \(c\) das Intervall von \(-\pi\) bis \(+\pi\) einschliesst und bestimme im ersteren Intervall eine Function \(\lambda(t)\) so, dass zwischen \(-\pi\) und \(+\pi\) \(\lambda(t)=\lambda_1(t)\), an den Grenzen aber \(\lambda(t)\) und \(\lambda'(t)\) verschwinden, ferner eine Function \(\lambda_2(t)\) in dem Intervall von \(b+2\pi\) bis \(c\) so, dass zwischen \(b+2\pi\) und \(\pi\) \(\lambda_2(t)=-\lambda(t-2\pi)\) und zwischen \(\pi\) und \(c\) \(\lambda_2(t)=\lambda(t)\) wird, was also voraussetzt, dass \(\lambda_2(\pi)=-\lambda_1(-\pi)\), \(\lambda_2'(\pi)=\Sic{50}\lambda_1'(-\pi)\) sei. Dann ergiebt sich wie in der Anmerkung (5)
\begin{multline*}
\mu^2\int\limits_{-\pi}^{+\pi}\Phi(t)\,\lambda_1(t)\,\cos\mu\,(a-t)\,dt=\mu^2\int\limits_{b}^{c}\Phi(t)\,\lambda(t)\,\cos\mu\,(a-t)\,dt\\
-\mu^2\int\limits_{b+2\pi}^{c}\Phi(t)\,\lambda_2(t)\,\cos\mu\,(a-t)\,dt
\end{multline*}
\noindent und die beiden Bestandtheile rechts verschwinden nach Satz 3, Art. 8 mit unendlich wachsendem \(\mu\). Ebenso verfährt man mit den übrigen Bestandtheilen des vorliegenden Integrals.

(7) (Zu Seite 260.) Es möge hier auf die Arbeiten von P. du Bois-Reymond hingewiesen werden, die nach Riemann die Theorie der trigonometrischen Reihen noch wesentlich gefördert haben. Es ist dort durch Beispiele nachgewiesen, dass es selbst durchaus endliche und stetige Functionen mit unendlich vielen Maxima und Minima giebt, die eine Darstellung durch trigonometrische Reihen nicht gestatten.

(8) (Zu Seite 263.) Das Zeichen \(\Wsum^{\Theta}-(-1)^{\Theta}\) ist als eine Summe von positiven und negativen Einheiten zu verstehen, so dass jedem geraden Theiler von \(n\) ein negatives, jedem ungeraden ein positives Glied entspricht. Man findet%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0287}{XII-Notes}{271}\WHead{R}{271}{Anmerkungen.}}%
\Folio{R-0287}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0287}{271}}%
diese Entwicklung (wenn auch auf einem nicht ganz einwurfsfreien Wege), wenn man die Function \((x)\) durch die bekannte Formel
\[
-\sum_{1,\infty}^{m}(-1)^m\,\frac{\sin 2m\,\pi x}{m\pi}
\]
\noindent ausdrückt, dies in die Summe \(\Wsum\dfrac{(nx)}{n}\) einsetzt und die Ordnung der Summationen vertauscht.

(9) (Zu Seite 264.) Der Werth \(x=\tfrac{1}{4}\left(e-\dfrac{1}{e}\right)\) gehört, wie \textls{Genochi}\Sic{51} in einem diese Beispiele betreffenden Aufsatz bemerkt (Intorno ad alcune serie, Torino 1875) nicht zu den Werthen von \(x\), für welche die Reihe \(\displaystyle\sum_{1,\infty}\sin(n!\,x\pi)\) convergirt. Aber auch für \(x=\tfrac{1}{2}\left(e-\dfrac{1}{e}\right)\) ist die Reihe nicht, wie \textls{Genochi}\Sic{52} angiebt, convergent.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0288,level=1]{XIII. The hypotheses underlying geometry}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0288}{XIII}{272}\WHead{N}{}{}}%
\Folio{R-0288}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0288}{272}}%
\begin{center}
{\Large XIII.}

\medskip
{\large Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}

\medskip
{\small (Aus dem dreizehnten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)\WMark{*)}\PrintNote{R-0288-1}{272}{\WMark{*)}\, Diese Abhandlung ist am 10. Juni 1854 von dem Verfasser bei dem zum Zweck seiner Habilitation veranstalteten Colloquium mit der philosophischen Facultät zu Göttingen vorgelesen worden. Hieraus erklärt sich die Form der Darstellung, in welcher die analytischen Untersuchungen nur angedeutet werden konnten; einige Ausführungen derselben findet man in der Beantwortung der Pariser Preisaufgabe nebst den Anmerkungen zu derselben.}}

\medskip
\RDest{hist-7526}\textbf{\textls{Plan der Untersuchung.}}
\end{center}

Bekanntlich setzt die Geometrie sowohl den Begriff des Raumes, als die ersten Grundbegriffe für die Constructionen im Raume als etwas Gegebenes voraus. Sie giebt von ihnen nur Nominaldefinitionen, während die wesentlichen Bestimmungen in Form von Axiomen auftreten. Das Verhältniss dieser Voraussetzungen bleibt dabei im Dunkeln; man sieht weder ein, ob und in wie weit ihre Verbindung nothwendig, noch a priori, ob sie möglich ist.

Diese Dunkelheit wurde auch von \textls{Euklid} bis auf \textls{Legendre}, um den berühmtesten neueren Bearbeiter der Geometrie zu nennen, weder von den Mathematikern, noch von den Philosophen, welche sich damit beschäftigten, gehoben. Es hatte dies seinen Grund wohl darin, dass der allgemeine Begriff mehrfach ausgedehnter Grössen, unter welchem die Raumgrössen enthalten sind, ganz unbearbeitet blieb. Ich habe mir daher zunächst die Aufgabe gestellt, den Begriff einer mehrfach ausgedehnten Grösse aus allgemeinen Grössenbegriffen zu construiren. Es wird daraus hervorgehen, dass eine mehrfach ausgedehnte Grösse verschiedener Massverhältnisse fähig ist und der Raum also nur einen besonderen Fall einer dreifach ausgedehnten Grösse bildet. Hiervon aber ist eine nothwendige Folge, dass die Sätze der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0289}{XIII}{273}\WHead{R}{273}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{18}}%
\Folio{R-0289}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0289}{273}}%
Geometrie sich nicht aus allgemeinen Grössenbegriffen ableiten lassen, sondern dass diejenigen Eigenschaften, durch welche sich der Raum von anderen denkbaren dreifach ausgedehnten Grössen unterscheidet, nur aus der Erfahrung entnommen werden können. Hieraus entsteht die Aufgabe, die einfachsten Thatsachen aufzusuchen, aus denen sich die Massverhältnisse des Raumes bestimmen lassen --- eine Aufgabe, die der Natur der Sache nach nicht völlig bestimmt ist; denn es lassen sich mehrere Systeme einfacher Thatsachen angeben, welche zur Bestimmung der Massverhältnisse des Raumes hinreichen; am wichtigsten ist für den gegenwärtigen Zweck das von \textls{Euklid} zu Grunde gelegte. Diese Thatsachen sind wie alle Thatsachen nicht nothwendig, sondern nur von empirischer Gewissheit, sie sind Hypothesen; man kann also ihre Wahrscheinlichkeit, welche innerhalb der Grenzen der Beobachtung allerdings sehr gross ist, untersuchen und hienach über die Zulässigkeit ihrer Ausdehnung jenseits der Grenzen der Beobachtung, sowohl nach der Seite des Unmessbargrossen, als nach der Seite des Unmessbarkleinen urtheilen.

\begin{center}
\RDest{hist-7539}\textbf{I. Begriff einer \(n\)fach ausgedehnten Grösse.}
\end{center}

Indem ich nun von diesen Aufgaben zunächst die erste, die Entwicklung des Begriffs mehrfach ausgedehnter Grössen, zu lösen versuche, glaube ich um so mehr auf eine nachsichtige Beurtheilung Anspruch machen zu dürfen, da ich in dergleichen Arbeiten philosophischer Natur, wo die Schwierigkeiten mehr in den Begriffen, als in der Construction liegen, wenig geübt bin und ich ausser einigen ganz kurzen Andeutungen, welche Herr Geheimer Hofrath \textls{Gauss} in der zweiten Abhandlung über die biquadratischen Reste, in den Göttingenschen gelehrten Anzeigen und in seiner Jubiläumsschrift darüber gegeben hat, und einigen philosophischen Untersuchungen \textls{Herbart}'s, durchaus keine Vorarbeiten benutzen konnte.

\begin{center}
\RDest{hist-7545}1.
\end{center}

Grössenbegriffe sind nur da möglich, wo sich ein allgemeiner Begriff vorfindet, der verschiedene Bestimmungsweisen zulässt. Je nachdem unter diesen Bestimmungsweisen von einer zu einer andern ein stetiger Uebergang stattfindet oder nicht, bilden sie eine stetige oder discrete Mannigfaltigkeit; die einzelnen Bestimmungsweisen heissen im erstern Falle Punkte, im letztern Elemente dieser Mannigfaltigkeit. Begriffe, deren Bestimmungsweisen eine discrete Mannigfaltigkeit bilden, sind so häufig, dass sich für beliebig gegebene Dinge wenigstens%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0290}{XIII}{274}\WHead{L}{274}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0290}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0290}{274}}%
in den gebildeteren Sprachen immer ein Begriff auffinden lässt, unter welchem sie enthalten sind (und die Mathematiker konnten daher in der Lehre von den discreten Grössen unbedenklich von der Forderung ausgehen, gegebene Dinge als gleichartig zu betrachten), dagegen sind die Veranlassungen zur Bildung von Begriffen, deren Bestimmungsweisen eine stetige Mannigfaltigkeit bilden, im gemeinen Leben so selten, dass die Orte der Sinnengegenstände und die Farben wohl die einzigen einfachen Begriffe sind, deren Bestimmungsweisen eine mehrfach ausgedehnte Mannigfaltigkeit bilden. Häufigere Veranlassung zur Erzeugung und Ausbildung dieser Begriffe findet sich erst in der höhern Mathematik.

Bestimmte, durch ein Merkmal oder eine Grenze unterschiedene Theile einer Mannigfaltigkeit heissen Quanta. Ihre Vergleichung der Quantität nach geschieht bei den discreten Grössen durch Zählung, bei den stetigen durch Messung. Das Messen besteht in einem Aufeinanderlegen der zu vergleichenden Grössen; zum Messen wird also ein Mittel erfordert, die eine Grösse als Massstab für die andere fortzutragen. Fehlt dieses, so kann man zwei Grössen nur vergleichen, wenn die eine ein Theil der andern ist, und auch dann nur das Mehr oder Minder, nicht das Wieviel entscheiden. Die Untersuchungen, welche sich in diesem Falle über sie anstellen lassen, bilden einen allgemeinen von Massbestimmungen unabhängigen Theil der Grössenlehre, wo die Grössen nicht als unabhängig von der Lage existirend und nicht als durch eine Einheit ausdrückbar, sondern als Gebiete in einer Mannigfaltigkeit betrachtet werden. Solche Untersuchungen sind für mehrere Theile der Mathematik, namentlich für die Behandlung der mehrwerthigen analytischen Functionen ein Bedürfniss geworden, und der Mangel derselben ist wohl eine Hauptursache, dass der berühmte \textls{Abel}'sche Satz und die Leistungen von \textls{Lagrange}, \textls{Pfaff}, \textls{Jacobi} für die allgemeine Theorie der Differentialgleichungen so lange unfruchtbar geblieben sind. Für den gegenwärtigen Zweck genügt es, aus diesem allgemeinen Theile der Lehre von den ausgedehnten Grössen, wo weiter nichts vorausgesetzt wird, als was in dem Begriffe derselben schon enthalten ist, zwei Punkte hervorzuheben, wovon der erste die Erzeugung des Begriffs einer mehrfach ausgedehnten Mannigfaltigkeit, der zweite die Zurückführung der Ortsbestimmungen in einer gegebenen Mannigfaltigkeit auf Quantitätsbestimmungen betrifft und das wesentliche Kennzeichen einer \(n\)fachen Ausdehnung deutlich machen wird.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0291}{XIII}{275}\WHead{R}{275}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}\WSig{}{18*}}%
\Folio{R-0291}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0291}{275}}%
\begin{center}
\RDest{hist-7564}2.
\end{center}

Geht man bei einem Begriffe, dessen Bestimmungsweisen eine stetige Mannigfaltigkeit bilden, von einer Bestimmungsweise auf eine bestimmte Art zu einer andern über, so bilden die durchlaufenen Bestimmungsweisen eine einfach ausgedehnte Mannigfaltigkeit, deren wesentliches Kennzeichen ist, dass in ihr von einem Punkte nur nach zwei Seiten, vorwärts oder rückwärts, ein stetiger Fortgang möglich ist. Denkt man sich nun, dass diese Mannigfaltigkeit wieder in eine andere, völlig verschiedene, übergeht, und zwar wieder auf bestimmte Art, d. h. so, dass jeder Punkt in einen bestimmten Punkt der andern übergeht, so bilden sämmtliche so erhaltene Bestimmungsweisen eine zweifach ausgedehnte Mannigfaltigkeit. In ähnlicher Weise erhält man eine dreifach ausgedehnte Mannigfaltigkeit, wenn man sich vorstellt, dass eine zweifach ausgedehnte in eine völlig verschiedene auf bestimmte Art übergeht, und es ist leicht zu sehen, wie man diese Construction fortsetzen kann. Wenn man, anstatt den Begriff als bestimmbar, seinen Gegenstand als veränderlich betrachtet, so kann diese Construction bezeichnet werden als eine Zusammensetzung einer Veränderlichkeit von \(n+1\) Dimensionen aus einer Veränderlichkeit von \(n\) Dimensionen und aus einer Veränderlichkeit von Einer Dimension.

\begin{center}
\RDest{hist-7570}3.
\end{center}

Ich werde nun zeigen, wie man umgekehrt eine Veränderlichkeit, deren Gebiet gegeben ist, in eine Veränderlichkeit von einer Dimension und eine Veränderlichkeit von weniger Dimensionen zerlegen kann. Zu diesem Ende denke man sich ein veränderliches Stück einer Mannigfaltigkeit von Einer Dimension --- von einem festen Anfangspunkte an gerechnet, so dass die Werthe desselben unter einander vergleichbar sind ---, welches für jeden Punkt der gegebenen Mannigfaltigkeit einen bestimmten mit ihm stetig sich ändernden Werth hat, oder mit andern Worten, man nehme innerhalb der gegebenen Mannigfaltigkeit eine stetige Function des Orts an, und zwar eine solche Function, welche nicht längs eines Theils dieser Mannigfaltigkeit constant ist. Jedes System von Punkten, wo die Function einen constanten Werth hat, bildet dann eine stetige Mannigfaltigkeit von weniger Dimensionen, als die gegebene. Diese Mannigfaltigkeiten gehen bei Aenderung der Function stetig in einander über; man wird daher annehmen können, dass aus einer von ihnen die übrigen hervorgehen, und es wird dies, allgemein zu reden, so geschehen können, dass jeder Punkt in einen bestimmten Punkt der andern übergeht; die Ausnahmsfälle, deren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0292}{XIII}{276}\WHead{L}{276}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0292}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0292}{276}}%
Untersuchung wichtig ist, können hier unberücksichtigt bleiben. Hierdurch wird die Ortsbestimmung in der gegebenen Mannigfaltigkeit zurückgeführt auf eine Grössenbestimmung und auf eine Ortsbestimmung in einer minderfach ausgedehnten Mannigfaltigkeit. Es ist nun leicht zu zeigen, dass diese Mannigfaltigkeit \(n-1\) Dimensionen hat, wenn die gegebene Mannigfaltigkeit eine \(n\)fach ausgedehnte ist. Durch \(n\)malige Wiederholung dieses Verfahrens wird daher die Ortsbestimmung in einer \(n\)fach ausgedehnten Mannigfaltigkeit auf \(n\) Grössenbestimmungen, und also die Ortsbestimmung in einer gegebenen Mannigfaltigkeit, wenn dieses möglich ist, auf eine endliche Anzahl von Quantitätsbestimmungen zurückgeführt. Es giebt indess auch Mannigfaltigkeiten, in welchen die Ortsbestimmung nicht eine endliche Zahl, sondern entweder eine unendliche Reihe oder eine stetige Mannigfaltigkeit von Grössenbestimmungen erfordert. Solche Mannigfaltigkeiten bilden z. B. die möglichen Bestimmungen einer Function für ein gegebenes Gebiet, die möglichen Gestalten ein erräumlichen\Sic{53} Figur u. s. w.

\begin{center}
\RDest{hist-7582}\textbf{II. Massverhältnisse, deren eine Mannigfaltigkeit von \(n\) Dimensionen fähig ist, unter der Voraussetzung, dass die Linien unabhängig von der Lage eine Länge besitzen, also jede Linie durch jede messbar ist.}
\end{center}

Es folgt nun, nachdem der Begriff einer \(n\)fach ausgedehnten Mannigfaltigkeit construirt und als wesentliches Kennzeichen derselben gefunden worden ist, dass sich die Ortsbestimmung in derselben auf \(n\) Grössenbestimmungen zurückführen lässt, als zweite der oben gestellten Aufgaben eine Untersuchung über die Massverhältnisse, deren eine solche Mannigfaltigkeit fähig ist, und über die Bedingungen, welche zur Bestimmung dieser Massverhältnisse hinreichen. Diese Massverhältnisse lassen sich nur in abstracten Grössenbegriffen untersuchen und im Zusammenhange nur durch Formeln darstellen; unter gewissen Voraussetzungen kann man sie indess in Verhältnisse zerlegen, welche einzeln genommen einer geometrischen Darstellung fähig sind, und hiedurch wird es möglich, die Resultate der Rechnung geometrisch auszudrücken. Es wird daher, um festen Boden zu gewinnen, zwar eine abstracte Untersuchung in Formeln nicht zu vermeiden sein, die Resultate derselben aber werden sich im geometrischen Gewande darstellen lassen. Zu Beidem sind die Grundlagen enthalten in der berühmten Abhandlung des Herrn Geheimen Hofraths \textls{Gauss} über die krummen Flächen.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0293}{XIII}{277}\WHead{R}{277}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0293}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0293}{277}}%
\begin{center}
\RDest{hist-7593}1.
\end{center}

Massbestimmungen erfordern eine Unabhängigkeit der Grössen vom Ort, die in mehr als einer Weise stattfinden kann; die zunächst sich darbietende Annahme, welche ich hier verfolgen will, ist wohl die, dass die Länge der Linien unabhängig von der Lage sei, also jede Linie durch jede messbar sei. Wird die Ortsbestimmung auf Grössenbestimmungen zurückgeführt, also die Lage eines Punktes in der gegebenen \(n\)fach ausgedehnten Mannigfaltigkeit durch \(n\) veränderliche Grössen \(x_1\), \(x_2\), \(x_3\), und so fort bis \(x_n\) ausgedrückt, so wird die Bestimmung einer Linie darauf hinauskommen, dass die Grössen \(x\) als Functionen Einer Veränderlichen gegeben werden. Die Aufgabe ist dann, für die Länge der Linien einen mathematischen Ausdruck aufzustellen, zu welchem Zwecke die Grössen \(x\) als in Einheiten ausdrückbar betrachtet werden müssen. Ich werde diese Aufgabe nur unter gewissen Beschränkungen behandeln und beschränke mich erstlich auf solche Linien, in welchen die Verhältnisse zwischen den Grössen \(dx\) --- den zusammengehörigen Aenderungen der Grössen \(x\) --- sich stetig ändern; man kann dann die Linien in Elemente zerlegt denken, innerhalb deren die Verhältnisse der Grössen \(dx\) als constant betrachtet werden dürfen, und die Aufgabe kommt dann darauf zurück, für jeden Punkt einen allgemeinen Ausdruck des von ihm ausgehenden Linienelements \(ds\) aufzustellen, welcher also die Grössen \(x\) und die Grössen \(dx\) enthalten wird. Ich nehme nun zweitens an, dass die Länge des Linienelements, von Grössen zweiter Ordnung abgesehen, ungeändert bleibt, wenn sämmtliche Punkte desselben dieselbe unendlich kleine Ortsänderung erleiden, worin zugleich enthalten ist, dass, wenn sämmtliche Grössen \(dx\) in demselben Verhältnisse wachsen, das Linienelement sich ebenfalls in diesem Verhältnisse ändert. Unter diesen Annahmen wird das Linienelement eine beliebige homogene Function ersten Grades der Grössen \(dx\) sein können, welche ungeändert bleibt, wenn sämmtliche Grössen \(dx\) ihr Zeichen ändern, und worin die willkürlichen Constanten stetige Functionen der Grössen \(x\) sind. Um die einfachsten Fälle zu finden, suche ich zunächst einen Ausdruck für die \((n-1)\)fach ausgedehnten Mannigfaltigkeiten, welche vom Anfangspunkte des Linienelements überall gleich weit abstehen, d. h. ich suche eine stetige Function des Orts, welche sie von einander unterscheidet. Diese wird vom Anfangspunkt aus nach allen Seiten entweder ab- oder zunehmen müssen; ich will annehmen, dass sie nach allen Seiten zunimmt und also in dem Punkte ein Minimum hat. Es muss dann, wenn ihre ersten und zweiten Differentialquotienten endlich sind, das Differential%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0294}{XIII}{278}\WHead{L}{278}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0294}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0294}{278}}%
erster Ordnung verschwinden und das zweiter Ordnung darf nie negativ werden; ich nehme an, dass es immer positiv bleibt. Dieser Differentialausdruck zweiter Ordnung bleibt alsdann constant, wenn \(ds\) constant bleibt, und wächst im quadratischen Verhältnisse, wenn die Grössen \(dx\) und also auch \(ds\) sich sämmtlich in demselben Verhältnisse ändern; er ist also \(=\mathrm{const.}\,ds^2\) und folglich ist \(ds=\) der Quadratwurzel aus einer immer positiven ganzen homogenen Function zweiten Grades der Grössen \(dx\), in welcher die Coefficienten stetige Functionen der Grössen \(x\) sind. Für den Raum wird, wenn man die Lage der Punkte durch rechtwinklige Coordinaten ausdrückt, \(ds=\sqrt{\Wsum(dx)^2}\); der Raum ist also unter diesem einfachsten Falle enthalten. Der nächst einfache Fall würde wohl die Mannigfaltigkeiten umfassen, in welchen sich das Linienelement durch die vierte Wurzel aus einem Differentialausdrucke vierten Grades ausdrücken lässt. Die Untersuchung dieser allgemeinern Gattung würde zwar keine wesentlich andere Principien erfordern, aber ziemlich zeitraubend sein und verhältnissmässig auf die Lehre vom Raume wenig neues Licht werfen, zumal da sich die Resultate nicht geometrisch ausdrücken lassen; ich beschränke mich daher auf die Mannigfaltigkeiten, wo das Linienelement durch die Quadratwurzel aus einem Differentialausdruck zweiten Grades ausgedrückt wird. Man kann einen solchen Ausdruck in einen andern ähnlichen transformiren, indem man für die \(n\) unabhängigen Veränderlichen Functionen von \(n\) neuen unabhängigen Veränderlichen setzt. Auf diesem Wege wird man aber nicht jeden Ausdruck in jeden transformiren können; denn der Ausdruck enthält \(n\frac{n+1}{2}\) Coefficienten, welche willkürliche Functionen der unabhängigen Veränderlichen sind; durch Einführung neuer Veränderlicher wird man aber nur \(n\) Relationen genügen und also nur \(n\) der Coefficienten gegebenen Grössen gleich machen können. Es sind dann die übrigen \(n\frac{n-1}{2}\) durch die Natur der darzustellenden Mannigfaltigkeit schon völlig bestimmt, und zur Bestimmung ihrer Massverhältnisse also \(n\frac{n-1}{2}\) Functionen des Orts erforderlich. Die Mannigfaltigkeiten, in welchen sich, wie in der Ebene und im Raume, das Linienelement auf die Form \(\sqrt{\Wsum dx^2}\) bringen lässt, bilden daher nur einen besondern Fall der hier zu untersuchenden Mannigfaltigkeiten; sie verdienen wohl einen besonderen Namen, und ich will also diese Mannigfaltigkeiten, in welchen sich das Quadrat des Linienelements auf die Summe der Quadrate von selbständigen Differentialien bringen lässt, eben nennen. Um nun die wesentlichen Verschiedenheiten sämmtlicher in der vorausgesetzten Form darstellbarer Mannigfaltigkeiten%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0295}{XIII}{279}\WHead{R}{279}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0295}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0295}{279}}%
übersehen zu können, ist es nöthig, die von der Darstellungsweise herrührenden zu beseitigen, was durch Wahl der veränderlichen Grössen nach einem bestimmten Princip erreicht wird.

\begin{center}
\RDest{hist-7611}2.
\end{center}

Zu diesem Ende denke man sich von einem beliebigen Punkte aus das System der von ihm ausgehenden kürzesten Linien construirt; die Lage eines unbestimmten Punktes wird dann bestimmt werden können durch die Anfangsrichtung der kürzesten Linie, in welcher er liegt, und durch seine Entfernung in derselben vom Anfangspunkte und kann daher durch die Verhältnisse der Grössen \(dx^0\), d. h. der Grössen \(dx\) im Anfang dieser kürzesten Linie und durch die Länge \(s\) dieser Linie ausgedrückt werden. Man führe nun statt \(dx^0\) solche aus ihnen gebildete lineare Ausdrücke \(d\alpha\) ein, dass der Anfangswerth des Quadrats des Linienelements gleich der Summe der Quadrate dieser Ausdrücke wird, so dass die unabhängigen Variabeln sind: die Grösse \(s\) und die Verhältnisse der Grössen \(d\alpha\); und setze schliesslich statt \(d\alpha\) solche ihnen proportionale Grössen \(x_1, x_2, \Wdots{3}, x_n\), dass die Quadratsumme \(=s^2\) wird. Führt man diese Grössen ein, so wird für unendlich kleine Werthe von \(x\) das Quadrat des Linienelements \(=\Wsum dx^2\), das Glied der nächsten Ordnung in demselben aber gleich einem homogenen Ausdruck zweiten Grades der \(n\frac{n-1}{2}\) Grössen \((x_1\,dx_2-x_2\,dx_1)\), \((x_1\,dx_3-x_3\,dx_1)\), \(\Wdots{3}\), also eine unendlich kleine Grösse von der vierten Dimension, so dass man eine endliche Grösse erhält, wenn man sie durch das Quadrat des unendlich kleinen Dreiecks dividirt, in dessen Eckpunkten die Werthe der Veränderlichen sind \((0, 0, 0, \Wdots{3})\), \((x_1, x_2, x_3, \Wdots{3})\), \((dx_1, dx_2, dx_3, \Wdots{4})\). Diese Grösse behält denselben Werth, so lange die Grössen \(x\) und \(dx\) in denselben binären Linearformen enthalten sind, oder so lange die beiden kürzesten Linien von den Werthen 0 bis zu den Werthen \(x\) und von den Werthen 0 bis zu den Werthen \(dx\) in demselben Flächenelement bleiben, und hängt also nur von Ort und Richtung desselben ab. Sie wird offenbar \(=0\), wenn die dargestellte Mannigfaltigkeit eben, d. h. das Quadrat des Linienelements auf \(\Wsum dx^2\) reducirbar ist, und kann daher als das Mass der in diesem Punkte in dieser Flächenrichtung stattfindenden Abweichung der Mannigfaltigkeit von der Ebenheit angesehen werden. Multiplicirt mit \(-\frac{3}{4}\) wird sie der Grösse gleich, welche Herr Geheimer Hofrath \textls{Gauss} das Krümmungsmass einer Fläche genannt hat. Zur Bestimmung der Massverhältnisse einer \(n\)fach ausgedehnten in der vorausgesetzten Form darstellbaren Mannigfaltigkeit wurden vorhin \(n\frac{n-1}{2}\) Functionen des Orts nöthig gefunden;%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0296}{XIII}{280}\WHead{L}{280}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0296}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0296}{280}}%
wenn also das Krümmungsmass in jedem Punkte in \(n\frac{n-1}{2}\) Flächenrichtungen gegeben wird, so werden daraus die Massverhältnisse der Mannigfaltigkeit sich bestimmen lassen, wofern nur zwischen diesen Werthen keine identischen Relationen stattfinden, was in der That, allgemein zu reden, nicht der Fall ist. Die Massverhältnisse dieser Mannigfaltigkeiten, wo das Linienelement durch die Quadratwurzel aus einem Differentialausdruck zweiten Grades dargestellt wird, lassen sich so auf eine von der Wahl der veränderlichen Grössen völlig unabhängige Weise ausdrücken. Ein ganz ähnlicher Weg lässt sich zu diesem Ziele auch bei den Mannigfaltigkeiten einschlagen, in welchen das Linienelement durch einen weniger einfachen Ausdruck, z. B. durch die vierte Wurzel aus einem Differentialausdruck vierten Grades, ausgedrückt wird. Es würde sich dann das Linienelement, allgemein zu reden, nicht mehr auf die Form der Quadratwurzel aus einer Quadratsumme von Differentialausdrücken bringen lassen und also in dem Ausdrucke für das Quadrat des Linienelements die Abweichung von der Ebenheit eine unendlich kleine Grösse von der zweiten Dimension sein, während sie bei jenen Mannigfaltigkeiten eine unendlich kleine Grösse von der vierten Dimension war. Diese Eigenthümlichkeit der letztern Mannigfaltigkeiten kann daher wohl Ebenheit in den kleinsten Theilen genannt werden. Die für den jetzigen Zweck wichtigste Eigenthümlichkeit dieser Mannigfaltigkeiten, derentwegen sie hier allein untersucht worden sind, ist aber die, dass sich die Verhältnisse der zweifach ausgedehnten geometrisch durch Flächen darstellen und die der mehrfach ausgedehnten auf die der in ihnen enthaltenen Flächen zurückführen lassen, was jetzt noch einer kurzen Erörterung bedarf.

\begin{center}
\RDest{hist-7623}3.
\end{center}

In die Auffassung der Flächen mischt sich neben den inneren Massverhältnissen, bei welchen nur die Länge der Wege in ihnen in Betracht kommt, immer auch ihre Lage zu ausser ihnen gelegenen Punkten. Man kann aber von den äussern Verhältnissen abstrahiren, indem man solche Veränderungen mit ihnen vornimmt, bei denen die Länge der Linien in ihnen ungeändert bleibt, d. h. sie sich beliebig --- ohne Dehnung --- gebogen denkt, und alle so auseinander entstehenden Flächen als gleichartig betrachtet. Es gelten also z. B. beliebige cylindrische oder conische Flächen einer Ebene gleich, weil sie sich durch blosse Biegung aus ihr bilden lassen, wobei die innern Massverhältnisse bleiben, und sämmtliche Sätze über dieselben --- also die ganze Planimetrie --- ihre Gültigkeit behalten; dagegen gelten sie%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0297}{XIII}{281}\WHead{R}{281}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0297}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0297}{281}}%
als wesentlich verschieden von der Kugel, welche sich nicht ohne Dehnung in eine Ebene verwandeln lässt. Nach der vorigen Untersuchung werden in jedem Punkte die innern Massverhältnisse einer zweifach ausgedehnten Grösse, wenn sich das Linienelement durch die Quadratwurzel aus einem Differentialausdruck zweiten Grades ausdrücken lässt, wie dies bei den Flächen der Fall ist, charakterisirt durch das Krümmungsmass. Dieser Grösse lässt sich nun bei den Flächen die anschauliche Bedeutung geben, dass sie das Product aus den beiden Krümmungen der Fläche in diesem Punkte ist, oder auch, dass das Product derselben in ein unendlich kleines aus kürzesten Linien gebildetes Dreieck gleich ist dem halben Ueberschusse seiner Winkelsumme über zwei Rechte in Theilen des Halbmessers. Die erste Definition würde den Satz voraussetzen, dass das Product der beiden Krümmungshalbmesser bei der blossen Biegung einer Fläche ungeändert bleibt, die zweite, dass an demselben Orte der Ueberschuss der Winkelsumme eines unendlich kleinen Dreiecks über zwei Rechte seinem Inhalte proportional ist. Um dem Krümmungsmass einer \(n\)fach ausgedehnten Mannigfaltigkeit in einem gegebenen Punkte und einer gegebenen durch ihn gelegten Flächenrichtung eine greifbare Bedeutung zu geben, muss man davon ausgehen, dass eine von einem Punkte ausgehende kürzeste Linie völlig bestimmt ist, wenn ihre Anfangsrichtung gegeben ist. Hienach wird man eine bestimmte Fläche erhalten, wenn man sämmtliche von dem gegebenen Punkte ausgehenden und in dem gegebenen Flächenelement liegenden Anfangsrichtungen zu kürzesten Linien verlängert, und diese Fläche hat in dem gegebenen Punkte ein bestimmtes Krümmungsmass, welches zugleich das Krümmungsmass der \(n\)fach ausgedehnten Mannigfaltigkeit in dem gegebenen Punkte und der gegebenen Flächenrichtung ist.

\begin{center}
\RDest{hist-7635}4.
\end{center}

Es sind nun noch, ehe die Anwendung auf den Raum gemacht wird, einige Betrachtungen über die ebenen Mannigfaltigkeiten im Allgemeinen nöthig, d. h. über diejenigen, in welchen das Quadrat des Linienelements durch eine Quadratsumme vollständiger Differentialien darstellbar ist.

In einer ebenen \(n\)fach ausgedehnten Mannigfaltigkeit ist das Krümmungsmass in jedem Punkte in jeder Richtung Null; es reicht aber nach der frühern Untersuchung, um die Massverhältnisse zu bestimmen, hin zu wissen, dass es in jedem Punkte in \(n\frac{n-1}{2}\) Flächenrichtungen, deren Krümmungsmasse von einander unabhängig sind,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0298}{XIII}{282}\WHead{L}{282}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0298}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0298}{282}}%
Null sei. Die Mannigfaltigkeiten, deren Krümmungsmass überall \(=0\) ist, lassen sich betrachten als ein besonderer Fall derjenigen Mannigfaltigkeiten, deren Krümmungsmass allenthalben constant ist. Der gemeinsame Charakter dieser Mannigfaltigkeiten, deren Krümmungsmass constant ist, kann auch so ausgedrückt werden, dass sich die Figuren in ihnen ohne Dehnung bewegen lassen. Denn offenbar würden die Figuren in ihnen nicht beliebig verschiebbar und drehbar sein können, wenn nicht in jedem Punkte in allen Richtungen das Krümmungsmass dasselbe wäre. Andererseits aber sind durch das Krümmungsmass die Massverhältnisse der Mannigfaltigkeit vollständig bestimmt; es sind daher um einen Punkt nach allen Richtungen die Massverhältnisse genau dieselben, wie um einen andern, und also von ihm aus dieselben Constructionen ausführbar, und folglich kann in den Mannigfaltigkeiten mit constantem Krümmungsmass den Figuren jede beliebige Lage gegeben werden. Die Massverhältnisse dieser Mannigfaltigkeiten hängen nur von dem Werthe des Krümmungsmasses ab, und in Bezug auf die analytische Darstellung mag bemerkt werden, dass, wenn man diesen Werth durch \(\alpha\) bezeichnet, dem Ausdruck für das Linienelement die Form
\[
\frac{1}{1+\frac{\alpha}{4}\Wsum x^2}\sqrt{\Wsum dx^2}
\]
\noindent gegeben werden kann.

\begin{center}
\RDest{hist-7653}5.
\end{center}

Zur geometrischen Erläuterung kann die Betrachtung der \textls{Flächen} mit constantem Krümmungsmass dienen. Es ist leicht zu sehen, dass sich die Flächen, deren Krümmungsmass positiv ist, immer auf eine Kugel, deren Radius gleich 1 dividirt durch die Wurzel aus dem Krümmungsmass ist, wickeln lassen werden; um aber die ganze Mannigfaltigkeit dieser Flächen zu übersehen, gebe man einer derselben die Gestalt einer Kugel und den übrigen die Gestalt von Umdrehungsflächen, welche sie im Aequator berühren. Die Flächen mit grösserem Krümmungsmass, als diese Kugel, werden dann die Kugel von innen berühren und eine Gestalt annehmen, wie der äussere der Axe abgewandte Theil der Oberfläche eines Ringes; sie würden sich auf Zonen von Kugeln mit kleinerem Halbmesser wickeln lassen, aber mehr als einmal herumreichen. Die Flächen mit kleinerem positiven Krümmungsmass wird man erhalten, wenn man aus Kugelflächen mit grösserem Radius ein von zwei grössten Halbkreisen begrenztes Stück ausschneidet und die Schnittlinien zusammenfügt. Die Fläche mit dem%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0299}{XIII}{283}\WHead{R}{283}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0299}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0299}{283}}%
Krümmungsmass Null wird eine auf dem Aequator stehende Cylinderfläche sein; die Flächen mit negativem Krümmungsmass aber werden diesen Cylinder von aussen berühren und wie der innere der Axe zugewandte Theil der Oberfläche eines Ringes geformt sein. Denkt man sich diese Flächen als Ort für in ihnen bewegliche Flächenstücke, wie den Raum als Ort für Körper, so sind in allen diesen Flächen die Flächenstücke ohne Dehnung beweglich. Die Flächen mit positivem Krümmungsmass lassen sich stets so formen, dass die Flächenstücke auch ohne Biegung beliebig bewegt werden können, nämlich zu Kugelflächen, die mit negativem aber nicht. Ausser dieser Unabhängigkeit der Flächenstücke vom Ort findet bei der Fläche mit dem Krümmungsmass Null auch eine Unabhängigkeit der Richtung vom Ort statt, welche bei den übrigen Flächen nicht stattfindet.

\begin{center}
\RDest{hist-7665}\textbf{III. Anwendung auf den Raum.}
\end{center}

\begin{center}
\RDest{hist-7669}1.
\end{center}

Nach diesen Untersuchungen über die Bestimmung der Massverhältnisse einer \(n\)fach ausgedehnten Grösse lassen sich nun die Bedingungen angeben, welche zur Bestimmung der Massverhältnisse des Raumes hinreichend und nothwendig sind, wenn Unabhängigkeit der Linien von der Lage und Darstellbarkeit des Linienelements durch die Quadratwurzel aus einem Differentialausdrucke zweiten Grades, also Ebenheit in den kleinsten Theilen vorausgesetzt wird.

Sie lassen sich erstens so ausdrücken, dass das Krümmungsmass in jedem Punkte in drei Flächenrichtungen \(=0\) ist, und es sind daher die Massverhältnisse des Raumes bestimmt, wenn die Winkelsumme im Dreieck allenthalben gleich zwei Rechten ist.

Setzt man aber zweitens, wie \textls{Euklid}, nicht bloss eine von der Lage unabhängige Existenz der Linien, sondern auch der Körper voraus, so folgt, dass das Krümmungsmass allenthalben constant ist, und es ist dann in allen Dreiecken die Winkelsumme bestimmt, wenn sie in Einem bestimmt ist.

Endlich könnte man drittens, anstatt die Länge der Linien als unabhängig von Ort und Richtung anzunehmen, auch eine Unabhängigkeit ihrer Länge und Richtung vom Ort voraussetzen. Nach dieser Auffassung sind die Ortsänderungen oder Ortsverschiedenheiten complexe in drei unabhängige Einheiten ausdrückbare Grössen.

\begin{center}
\RDest{hist-7681}2.
\end{center}

Im Laufe der bisherigen Betrachtungen wurden zunächst die Ausdehnungs- oder Gebietsverhältnisse von den Massverhältnissen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0300}{XIII}{284}\WHead{L}{284}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0300}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0300}{284}}%
gesondert, und gefunden, dass bei denselben Ausdehnungsverhältnissen verschiedene Massverhältnisse denkbar sind; es wurden dann die Systeme einfacher Massbestimmungen aufgesucht, durch welche die Massverhältnisse des Raumes völlig bestimmt sind und von welchen alle Sätze über dieselben eine nothwendige Folge sind; es bleibt nun die Frage zu erörtern, wie, in welchem Grade und in welchem Umfange diese Voraussetzungen durch die Erfahrung verbürgt werden. In dieser Beziehung findet zwischen den blossen Ausdehnungsverhältnissen und den Massverhältnissen eine wesentliche Verschiedenheit statt, insofern bei erstern, wo die möglichen Fälle eine discrete Mannigfaltigkeit bilden, die Aussagen der Erfahrung zwar nie völlig gewiss, aber nicht ungenau sind, während bei letztern, wo die möglichen Fälle eine stetige Mannigfaltigkeit bilden, jede Bestimmung aus der Erfahrung immer ungenau bleibt --- es mag die Wahrscheinlichkeit, dass sie nahe richtig ist, noch so gross sein. Dieser Umstand wird wichtig bei der Ausdehnung dieser empirischen Bestimmungen über die Grenzen der Beobachtung in's Unmessbargrosse und Unmessbarkleine; denn die letztern können offenbar jenseits der Grenzen der Beobachtung immer ungenauer werden, die ersteren aber nicht.

Bei der Ausdehnung der Raumconstructionen in's Unmessbargrosse ist Unbegrenztheit und Unendlichkeit zu scheiden; jene gehört zu den Ausdehnungsverhältnissen, diese zu den Massverhältnissen. Dass der Raum eine unbegrenzte dreifach ausgedehnte Mannigfaltigkeit sei, ist eine Voraussetzung, welche bei jeder Auffassung der Aussenwelt angewandt wird, nach welcher in jedem Augenblicke das Gebiet der wirklichen Wahrnehmungen ergänzt und die möglichen Orte eines gesuchten Gegenstandes construirt werden und welche sich bei diesen Anwendungen fortwährend bestätigt. Die Unbegrenztheit des Raumes besitzt daher eine grössere empirische Gewissheit, als irgend eine äussere Erfahrung. Hieraus folgt aber die Unendlichkeit keineswegs; vielmehr würde der Raum, wenn man Unabhängigkeit der Körper vom Ort voraussetzt, ihm also ein constantes Krümmungsmass zuschreibt, nothwendig endlich sein, so bald dieses Krümmungsmass einen noch so kleinen positiven Werth hätte. Man würde, wenn man die in einem Flächenelement liegenden Anfangsrichtungen zu kürzesten Linien verlängert, eine unbegrenzte Fläche mit constantem positiven Krümmungsmass, also eine Fläche erhalten, welche in einer ebenen dreifach ausgedehnten Mannigfaltigkeit die Gestalt einer Kugelfläche annehmen würde und welche folglich endlich ist.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0301}{XIII}{285}\WHead{R}{285}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0301}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0301}{285}}%
\begin{center}\RDest{hist-7700}3.\end{center}

Die Fragen über das Unmessbargrosse sind für die Naturerklärung müssige Fragen. Anders verhält es sich aber mit den Fragen über das Unmessbarkleine. Auf der Genauigkeit, mit welcher wir die Erscheinungen in's Unendlichkleine verfolgen, beruht wesentlich die Erkenntniss ihres Causalzusammenhangs. Die Fortschritte der letzten Jahrhunderte in der Erkenntniss der mechanischen Natur sind fast allein bedingt durch die Genauigkeit der Construction, welche durch die Erfindung der Analysis des Unendlichen und die von \textls{Archimed}, \textls{Galiläi} und \textls{Newton} aufgefundenen einfachen Grundbegriffe, deren sich die heutige Physik bedient, möglich geworden ist. In \textls{den} Naturwissenschaften aber, wo die einfachen Grundbegriffe zu solchen Constructionen bis jetzt fehlen, verfolgt man, um den Causalzusammenhang zu erkennen, die Erscheinungen in's räumlich Kleine, so weit es das Mikroskop nur gestattet. Die Fragen über die Massverhältnisse des Raumes im Unmessbarkleinen gehören also nicht zu den müssigen.

Setzt man voraus, dass die Körper unabhängig vom Ort existiren, so ist das Krümmungsmass überall constant, und es folgt dann aus den astronomischen Messungen, dass es nicht von Null verschieden sein kann; jedenfalls müsste sein reciprocer Werth eine Fläche sein, gegen welche das unsern Teleskopen zugängliche Gebiet verschwinden müsste. Wenn aber eine solche Unabhängigkeit der Körper vom Ort nicht stattfindet, so kann man aus den Massverhältnissen im Grossen nicht auf die im Unendlichkleinen schliessen; es kann dann in jedem Punkte das Krümmungsmass in drei Richtungen einen beliebigen Werth haben, wenn nur die ganze Krümmung jedes messbaren Raumtheils nicht merklich von Null verschieden ist; noch complicirtere Verhältnisse können eintreten, wenn die vorausgesetzte Darstellbarkeit eines Linienelements durch die Quadratwurzel aus einem Differentialausdruck zweiten Grades nicht stattfindet. Nun scheinen aber die empirischen Begriffe, in welchen die räumlichen Massbestimmungen gegründet sind, der Begriff des festen Körpers und des Lichtstrahls, im Unendlichkleinen ihre Gültigkeit zu verlieren; es ist also sehr wohl denkbar, dass die Massverhältnisse des Raumes im Unendlichkleinen den Voraussetzungen der Geometrie nicht gemäss sind, und dies würde man in der That annehmen müssen, sobald sich dadurch die Erscheinungen auf einfachere Weise erklären liessen.

Die Frage über die Gültigkeit der Voraussetzungen der Geometrie im Unendlichkleinen hängt zusammen mit der Frage nach dem innern Grunde der Massverhältnisse des Raumes. Bei dieser Frage, welche%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0302}{XIII}{286}\WHead{L}{286}{XIII. Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.}}%
\Folio{R-0302}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0302}{286}}%
wohl noch zur Lehre vom Raume gerechnet werden darf, kommt die obige Bemerkung zur Anwendung, dass bei einer discreten Mannigfaltigkeit das Princip der Massverhältnisse schon in dem Begriffe dieser Mannigfaltigkeit enthalten ist, bei einer stetigen aber anders woher hinzukommen muss. Es muss also entweder das dem Raume zu Grunde liegende Wirkliche eine discrete Mannigfaltigkeit bilden, oder der Grund der Massverhältnisse ausserhalb, in darauf wirkenden bindenden Kräften, gesucht werden.

Die Entscheidung dieser Fragen kann nur gefunden werden, indem man von der bisherigen durch die Erfahrung bewährten Auffassung der Erscheinungen, wozu \textls{Newton} den Grund gelegt, ausgeht und diese durch Thatsachen, die sich aus ihr nicht erklären lassen, getrieben allmählich umarbeitet; solche Untersuchungen, welche, wie die hier geführte, von allgemeinen Begriffen ausgehen, können nur dazu dienen, dass diese Arbeit nicht durch die Beschränktheit der Begriffe gehindert und der Fortschritt im Erkennen des Zusammenhangs der Dinge nicht durch überlieferte Vorurtheile gehemmt wird.

Es führt dies hinüber in das Gebiet einer andern Wissenschaft, in das Gebiet der Physik, welches wohl die Natur der heutigen Veranlassung nicht zu betreten erlaubt.

\WRule

\Needspace{.36\textheight}\linespread{.98}\normalsize\parskip=0pt\begin{center}\large\textls{Uebersicht}.\end{center}

\noindent\begin{tabular}{@{}b{.9\linewidth}@{\hspace{.02\linewidth}}r@{}}
 & {\scriptsize Seite}\\
\RJump{hist-7526}{Plan der Untersuchung}\dotfill & \RNum{hist-7526}{272}\\
\hangindent=2em\RJump{hist-7539}{\makebox[2em][l]{I.}Begriff einer \(n\)\,fach ausgedehnten Grösse\WMark{*)}}\dotfill & \RNum{hist-7539}{273}\\
\hangindent=3.2em\RJump{hist-7545}{\makebox[3.2em][l]{\hspace*{.6em}§.~1.}Stetige und discrete Mannigfaltigkeiten. Bestimmte Theile einer Mannigfaltigkeit heissen Quanta. Eintheilung der Lehre von den stetigen Grössen in die Lehre} & \\
\hangindent=5.3em\RJump{hist-7545}{\makebox[5.3em][l]{\hspace*{4.1em}1)}von den blossen Gebietsverhältnissen, bei welcher eine Unabhängigkeit der Grössen vom Ort nicht vorausgesetzt wird,} & \\
\hangindent=5.3em\RJump{hist-7545}{\makebox[5.3em][l]{\hspace*{4.1em}2)}von den Massverhältnissen, bei welcher eine solche Unabhängigkeit vorausgesetzt werden muss}\dotfill & \RNum{hist-7545}{273}\\
\hangindent=3.2em\RJump{hist-7564}{\makebox[3.2em][l]{\hspace*{.6em}§.~2.}Erzeugung des Begriffs einer einfach, zweifach, \Wdots{3}, \(n\)\,fach ausgedehnten Mannigfaltigkeit}\dotfill & \RNum{hist-7564}{275}\\
\hangindent=3.2em\RJump{hist-7570}{\makebox[3.2em][l]{\hspace*{.6em}§.~3.}Zurückführung der Ortsbestimmung in einer gegebenen Mannigfaltigkeit auf Quantitätsbestimmungen. Wesentliches Kennzeichen einer \(n\)\,fach ausgedehnten Mannigfaltigkeit}\dotfill & \RNum{hist-7570}{275}\\
\hangindent=2em\RJump{hist-7582}{\makebox[2em][l]{II.}Massverhältnisse, deren eine Mannigfaltigkeit von \(n\) Dimensionen fähig} & \\
\end{tabular}\PrintNote{R-0302-1}{286}{\WMark{*)}\, Art.~I. bildet zugleich die Vorarbeit für Beiträge zur analysis situs.}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0303}{XIII}{287}\WHead{R}{287}{Uebersicht.}}%
\Folio{R-0303}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0303}{287}}%
\linespread{.98}\normalsize\parskip=0pt%
\noindent\begin{tabular}{@{}b{.9\linewidth}@{\hspace{.02\linewidth}}r@{}}
 & {\scriptsize Seite}\\
\hangindent=2em\leavevmode\RJump{hist-7582}{\hspace*{2em}ist\WMark{*)}, unter der Voraussetzung, dass die Linien unabhängig von der Lage eine Länge besitzen, also jede Linie durch jede messbar ist}\dotfill & \RNum{hist-7582}{276}\\
\hangindent=3.2em\RJump{hist-7593}{\makebox[3.2em][l]{\hspace*{.6em}§.~1.}Ausdruck des Linienelements. Als eben werden solche Mannigfaltigkeiten betrachtet, in denen das Linienelement durch die Wurzel aus einer Quadratsumme vollständiger Differentialien ausdrückbar ist}\dotfill & \RNum{hist-7593}{277}\\
\hangindent=3.2em\RJump{hist-7611}{\makebox[3.2em][l]{\hspace*{.6em}§.~2.}Untersuchung der \(n\)\,fach ausgedehnten Mannigfaltigkeiten, in welchen das Linienelement durch die Quadratwurzel aus einem Differentialausdruck zweiten Grades dargestellt werden kann. Mass ihrer Abweichung von der Ebenheit (Krümmungsmass) in einem gegebenen Punkte und einer gegebenen Flächenrichtung. Zur Bestimmung ihrer Massverhältnisse ist es (unter gewissen Beschränkungen) zulässig und hinreichend, dass das Krümmungsmass in jedem Punkte in \(n\,\dfrac{n-1}{2}\) Flächenrichtungen beliebig gegeben wird}\dotfill & \RNum{hist-7611}{279}\\
\hangindent=3.2em\RJump{hist-7623}{\makebox[3.2em][l]{\hspace*{.6em}§.~3.}Geometrische Erläuterung}\dotfill & \RNum{hist-7623}{280}\\
\hangindent=3.2em\RJump{hist-7635}{\makebox[3.2em][l]{\hspace*{.6em}§.~4.}Die ebenen Mannigfaltigkeiten (in denen das Krümmungsmass allenthalben \(=0\) ist) lassen sich betrachten als einen besondern Fall der Mannigfaltigkeiten mit constantem Krümmungsmass. Diese können auch dadurch definirt werden, dass in ihnen Unabhängigkeit der \(n\)\,fach ausgedehnten Grössen vom Ort (Bewegbarkeit derselben ohne Dehnung) stattfindet}\dotfill & \RNum{hist-7635}{281}\\
\hangindent=3.2em\RJump{hist-7653}{\makebox[3.2em][l]{\hspace*{.6em}§.~5.}Flächen mit constantem Krümmungsmasse}\dotfill & \RNum{hist-7653}{282}\\
\hangindent=2em\RJump{hist-7665}{\makebox[2em][l]{III.}Anwendung auf den Raum}\dotfill & \RNum{hist-7665}{283}\\
\hangindent=3.2em\RJump{hist-7669}{\makebox[3.2em][l]{\hspace*{.6em}§.~1.}Systeme von Thatsachen, welche zur Bestimmung der Massverhältnisse des Raumes, wie die Geometrie sie voraussetzt, hinreichen}\dotfill & \RNum{hist-7669}{283}\\
\hangindent=3.2em\RJump{hist-7681}{\makebox[3.2em][l]{\hspace*{.6em}§.~2.}In wie weit ist die Gültigkeit dieser empirischen Bestimmungen wahrscheinlich jenseits der Grenzen der Beobachtung im Unmessbargrossen?} & \RNum{hist-7681}{283}\\
\hangindent=3.2em\RJump{hist-7700}{\makebox[3.2em][l]{\hspace*{.6em}§.~3.}In wie weit im Unendlichkleinen? Zusammenhang dieser Frage mit der Naturerklärung\WMark{**)}}\dotfill & \RNum{hist-7700}{285}\\
\end{tabular}\PrintNote{R-0303-1}{287}{\WMark{*)}\, Die Untersuchung über die möglichen Massbestimmungen einer \(n\)\,fach ausgedehnten Mannigfaltigkeit ist sehr unvollständig, indess für den gegenwärtigen Zweck wohl ausreichend.}\PrintNote{R-0303-2}{287}{\WMark{**)}\, Der §.~3 des Art.~III bedarf noch einer Umarbeitung und weiteren Ausführung.\newline\hspace*{1.5em}(Bemerkungen von Riemann.)}
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0304,level=1]{XIV. A contribution to electrodynamics}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0304}{XIV}{288}\WHead{N}{}{}}%
\Folio{R-0304}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0304}{288}}%
\begin{center}
{\large XIV.}

{\large Ein Beitrag zur Elektrodynamik.}

{\small (Aus Poggendorff's Annalen der Physik und Chemie, Bd. CXXXI.)}
\end{center}

Der Königlichen Societät erlaube ich mir eine Bemerkung mitzutheilen, welche die Theorie der Elektricität und des Magnetismus mit der des Lichts und der strahlenden Wärme in einen nahen Zusammenhang bringt. Ich habe gefunden, dass die elektrodynamischen Wirkungen galvanischer Ströme sich erklären lassen, wenn man annimmt, dass die Wirkung einer elektrischen Masse auf die übrigen nicht momentan geschieht, sondern sich mit einer constanten (der Lichtgeschwindigkeit innerhalb der Grenzen der Beobachtungsfehler gleichen) Geschwindigkeit zu ihnen fortpflanzt. Die Differentialgleichung für die Fortpflanzung der elektrischen Kraft wird bei dieser Annahme dieselbe, wie die für die Fortpflanzung des Lichts und der strahlenden Wärme.

Es seien \(S\) und \(S'\) zwei von constanten galvanischen Strömen durchflossene und gegen einander nicht bewegte Leiter, \(\varepsilon\) sei ein elektrisches Massentheilchen im Leiter \(S\), welches sich zur Zeit \(t\) im Punkte \((x, y, z)\) befinde, \(\varepsilon'\) ein elektrisches Massentheilchen von \(S'\) und befinde sich zur Zeit \(t\) im Punkte \((x', y', z')\). Ueber die Bewegung der elektrischen Massentheilchen, welche in jedem Leitertheilchen für die positiv und negativ elektrischen entgegengesetzt ist, mache ich die Voraussetzung, dass sie in jedem Augenblicke so vertheilt sind, dass die Summen
\[
\Wsum\varepsilon f(x, y, z),\ \Wsum\varepsilon' f(x', y', z'),
\]
\noindent über sämmtliche Massentheilchen der Leiter ausgedehnt gegen dieselben Summen, wenn sie nur über die positiv elektrischen oder nur über die negativ elektrischen Massentheilchen ausgedehnt werden, vernachlässigt werden dürfen, sobald die Function \(f\) und ihre Differentialquotienten stetig sind.

Diese Voraussetzung kann auf sehr mannigfaltige Weise erfüllt werden. Nimmt man z. B. an, dass die Leiter in den kleinsten Theilen krystallinisch sind, so dass sich dieselbe relative Vertheilung der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0305}{XIV}{289}\WHead{R}{289}{XIV. Ein Beitrag zur Elektrodynamik.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{19}}%
\Folio{R-0305}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0305}{289}}%
Elektricitäten in bestimmten gegen die Dimensionen der Leiter unendlich kleinen Abständen periodisch wiederholt, so sind, wenn \(\beta\) die Länge einer solchen Periode bezeichnet, jene Summen unendlich klein, wie \(c\beta^n\), wenn \(f\) und ihre Derivirten bis zur \((n-1)\) ten Ordnung stetig sind, und unendlich klein wie \(e^{-\frac{c}{\beta}}\), wenn sie sämmtlich stetig sind.

\begin{center}
\textbf{Erfahrungsmässiges Gesetz der elektrodynamischen Wirkungen.}
\end{center}

Sind die specifischen Stromintensitäten nach mechanischem Mass zur Zeit \(t\) im Punkte \((x, y, z)\) parallel den drei Axen \(u, v, w\), und im Punkte \((x', y', z')\) \(u', v', w'\), und bezeichnet \(r\) die Entfernung beider Punkte, \(c\) die von \textls{Kohlrausch} und \textls{Weber} bestimmte Constante, so ist der Erfahrung nach das Potential der von \(S\) auf \(S'\) ausgeübten Kräfte
\[
-\frac{2}{cc}\int\!\int\frac{uu'+vv'+ww'}{r}\,dS\,dS',
\]
\noindent dieses Integral über sämmtliche Elemente \(dS\) und \(dS'\) der Leiter \(S\) und \(S'\) ausgedehnt. Führt man statt der specifischen Stromintensitäten die Producte aus den Geschwindigkeiten in die specifischen Dichtigkeiten und dann für die Producte aus diesen in die Volumelemente die in ihnen enthaltenen Massen ein, so geht dieser Ausdruck über in
\[
\Wsum\Wsum\frac{\varepsilon\varepsilon'}{cc}\,\frac{1}{r}\,\frac{dd'(r^2)}{dt\,dt},
\]
\noindent wenn die Aenderung von \(r^2\) während der Zeit \(dt\), welche von der Bewegung von \(\varepsilon\) herrührt, durch \(d\), und die von der Bewegung von \(\varepsilon'\) herrührende durch \(d'\) bezeichnet wird.

Dieser Ausdruck kann durch Hinwegnahme von
\[
\frac{d\Wsum\Wsum\dfrac{\varepsilon\varepsilon'}{cc}\,\dfrac{1}{r}\,\dfrac{d'(r^2)}{dt}}{dt},
\]
\noindent welches durch die Summirung nach \(\varepsilon\) verschwindet, in
\[
-\Wsum\Wsum\frac{\varepsilon\varepsilon'}{cc}\,\frac{d\left(\dfrac{1}{r}\right)}{dt}\,\frac{d'(r^2)}{dt}
\]
\noindent und dieses wieder durch Addition von
\[
\frac{d'\Wsum\Wsum\dfrac{\varepsilon\varepsilon'}{cc}\,rr\,\dfrac{d\left(\dfrac{1}{r}\right)}{dt}}{dt},
\]
\noindent welches durch die Summation nach \(\varepsilon'\) Null wird, in%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0306}{XIV}{290}\WHead{L}{290}{XIV. Ein Beitrag zur Elektrodynamik.}}%
\Folio{R-0306}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0306}{290}}%
\[
\Wsum\Wsum\varepsilon\varepsilon'\frac{rr}{cc}\,\frac{dd'\left(\dfrac{1}{r}\right)}{dt\,dt}
\]
\noindent verwandelt werden.

\begin{center}
\textbf{Ableitung dieses Gesetzes aus der neuen Theorie.}
\end{center}

Nach der bisherigen Annahme über die elektrostatische Wirkung wird die Potentialfunction \(U\) beliebig vertheilter elektrischer Massen, wenn \(\varrho\) ihre Dichtigkeit im Punkte \((x, y, z)\) bezeichnet, durch die Bedingung
\[
\frac{\partial^2 U}{\partial x^2}+\frac{\partial^2 U}{\partial y^2}+\frac{\partial^2 U}{\partial z^2}-4\pi\varrho=0,
\]
\noindent und durch die Bedingung, dass \(U\) stetig und in unendlicher Entfernung von wirkenden Massen constant sei, bestimmt. Ein particulares Integral der Gleichung
\[
\frac{\partial^2 U}{\partial x^2}+\frac{\partial^2 U}{\partial y^2}+\frac{\partial^2 U}{\partial z^2}=0,
\]
\noindent welches überall ausser dem Punkte \((x', y', z')\) stetig bleibt, ist
\[
\frac{f(t)}{r}
\]
\noindent und diese Function bildet die vom Punkte \((x', y', z')\) aus erzeugte Potentialfunction, wenn sich in demselben zur Zeit \(t\) die Masse \(-f(t)\) befindet.

Statt dessen nehme ich nun an, dass die Potentialfunction \(U\) durch die Bedingung
\[
\frac{\partial^2 U}{\partial t^2}-\alpha\alpha\left(\frac{\partial^2 U}{\partial x^2}+\frac{\partial^2 U}{\partial y^2}+\frac{\partial^2 U}{\partial z^2}\right)+\alpha\alpha 4\pi\varrho=0
\]
\noindent bestimmt wird, so dass die vom Punkte \((x', y', z')\) aus erzeugte Potentialfunction, wenn sich in demselben zur Zeit \(t\) die Masse \(-f(t)\) befindet,
\[
=\frac{f\left(t-\dfrac{r}{\alpha}\right)}{r}
\]
\noindent wird.

Bezeichnet man die Coordinaten der Masse \(\varepsilon\) zur Zeit \(t\) durch \(x_t, y_t, z_t\), und die der Masse \(\varepsilon'\) zur Zeit \(t'\) durch \(x'_{t'}, y'_{t'}, z'_{t'}\), und setzt zur Abkürzung
\[
\bigl((x_t-x'_{t'})^2+(y_t-y'_{t'})^2+(z_t-z'_{t'})^2\bigr)^{-\frac{1}{2}}=\frac{1}{r(t, t')}=F(t, t'),
\]
\noindent so wird nach dieser Annahme das Potential von \(\varepsilon\) auf \(\varepsilon'\) zur Zeit \(t\)
\[
=-\varepsilon\varepsilon' F\left(t-\frac{r}{\alpha}, t\right).
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0307}{XIV}{291}\WHead{R}{291}{XIV. Ein Beitrag zur Elektrodynamik.}\WSig{}{19*}}%
\Folio{R-0307}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0307}{291}}%
Das Potential der von sämmtlichen Massen \(\varepsilon\) des Leiters \(S\) auf die Massen \(\varepsilon'\) des Leiters \(S'\) von der Zeit 0 bis zur Zeit \(t\) ausgeübten Kräfte wird daher
\[
P = -\int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' F\left(t - \frac{r}{\alpha}, \tau\right)\Sic{54} d\tau,
\]
\noindent die Summen über sämmtliche Massen beider Leiter ausgedehnt.

Da die Bewegung für entgegengesetzt elektrische Massen in jedem Leitertheilchen entgegengesetzt ist, so erlangt die Function \(F(t, t')\) durch die Derivation nach \(t\) die Eigenschaft, mit \(\varepsilon\), und durch die Derivation nach \(t'\) die Eigenschaft, mit \(\varepsilon'\) ihr Zeichen zu ändern. Bei der vorausgesetzten Vertheilung der Elektricitäten wird daher, wenn man die Derivationen nach \(t\) durch obere und nach \(t'\) durch untere Accente bezeichnet, \(\Wsum\Wsum\varepsilon\varepsilon' F_{n'}^{(n)}(\tau, \tau)\), über sämmtliche elektrische Massen ausgedehnt, nur dann nicht unendlich klein gegen die über die elektrischen Massen einer Art erstreckte Summe, wenn \(n\) und \(n'\) beide ungerade sind.

Man nehme nun an, dass die elektrischen Massen während der Fortpflanzungszeit der Kraft von einem Leiter zum anderen nur einen sehr kleinen Weg zurücklegen, und betrachte die Wirkung während eines Zeitraums, gegen welchen die Fortpflanzungszeit verschwindet. In dem Ausdrucke von \(P\) kann man dann zunächst
\[
F\left(\tau - \frac{r}{\alpha}, \tau\right)
\]
\noindent durch
\[
F\left(\tau - \frac{r}{\alpha}, \tau\right) - F(\tau, \tau) = -\int\limits_{0}^{\frac{r}{\alpha}} F'(\tau - \sigma, \tau)\, d\sigma
\]
\noindent ersetzen, da \(\Wsum\Wsum\varepsilon\varepsilon' F(\tau, \tau)\) vernachlässigt werden darf. Man erhält dadurch
\[
P = \int\limits_{0}^{t} d\tau \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} F'(\tau - \sigma, \tau)\, d\sigma,
\]
\noindent oder wenn man die Ordnung der Integrationen umkehrt und \(\tau + \sigma\) für \(\tau\) setzt,
\[
P = \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} d\sigma \int\limits_{-\sigma}^{t-\sigma} d\tau F'(\tau, \tau + \sigma).
\]

Verwandelt man die Grenzen des innern Integrals in 0 und \(t\), so wird dadurch an der obern Grenze der Ausdruck%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0308}{XIV}{292}\WHead{L}{292}{XIV. Ein Beitrag zur Elektrodynamik.}}%
\Folio{R-0308}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0308}{292}}%
\[
H(t) = \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} d\sigma \int\limits_{-\sigma}^{0} d\tau F'(t + \tau, t + \tau + \sigma)
\]
\noindent hinzugefügt, und an der untern Grenze der Werth dieses Ausdrucks für \(t = 0\) hinweggenommen. Man hat also
\[
P = \int\limits_{0}^{t} d\tau \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} d\sigma F'(\tau, \tau + \sigma) - H(t) + H(0).
\]

In diesem Ausdruck kann man \(F'(\tau, \tau+\sigma)\) durch \(F'(\tau, \tau+\sigma)-F'(\tau, \tau)\) ersetzen, da
\[
\Wsum\Wsum\varepsilon\varepsilon' \frac{r}{\alpha} F'(\tau, \tau)
\]
\noindent vernachlässigt werden darf. Man erhält dadurch als Factor von \(\varepsilon\varepsilon'\) einen Ausdruck, der sowohl mit \(\varepsilon\) als mit \(\varepsilon'\) sein Zeichen ändert, so dass sich bei den Summationen die Glieder nicht gegen einander aufheben, und unendlich kleine Bruchtheile der einzelnen Glieder vernachlässigt werden dürfen. Es ergiebt sich daher, indem man
\[
F'(\tau, \tau + \sigma) - F'(\tau, \tau)\ \text{ durch }\ \sigma\, \frac{d d'\left(\frac{1}{r}\right)}{d\tau\, d\tau}
\]
\noindent ersetzt und die Integration nach \(\sigma\) ausführt, bis auf einen zu vernachlässigenden Bruchtheil
\[
P = \int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' \frac{rr}{2\alpha\alpha} \frac{d d'\left(\frac{1}{r}\right)}{d\tau\, d\tau}\, d\tau - H(t) + H(0).
\]

Es ist leicht zu sehen, dass \(H(t)\) und \(H(0)\) vernachlässigt werden dürfen; denn es ist
\[
F'(t + \tau, t + \tau + \sigma) = \frac{d\left(\frac{1}{r}\right)}{dt} + \frac{d^{2}\left(\frac{1}{r}\right)}{dt^{2}}\tau + \frac{d d'\left(\frac{1}{r}\right)}{dt\, dt}(\tau + \sigma) + \Wcdots{3},
\]
\noindent folglich:
\[
H(t) = \Wsum\Wsum\varepsilon\varepsilon' \left(\frac{rr}{2\alpha\alpha} \frac{d\left(\frac{1}{r}\right)}{dt} - \frac{r^{3}}{6\alpha^{3}} \frac{d^{2}\left(\frac{1}{r}\right)}{dt^{2}} + \frac{r^{3}}{6\alpha^{3}} \frac{d d'\left(\frac{1}{r}\right)}{dt\, dt} + \Wcdots{3}\right).
\]
\noindent Hierin aber ist nur das erste Glied des Factors von \(\varepsilon\varepsilon'\) mit dem Factor in dem ersten Bestandtheile von \(P\) von gleicher Ordnung, und dieses liefert wegen der Summation nach \(\varepsilon'\) nur einen zu vernachlässigenden Bruchtheil desselben.

Der Werth von \(P\), welcher sich aus unserer Theorie ergiebt, stimmt mit dem erfahrungsmässigen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0309}{XIV}{293}\WHead{R}{293}{XIV. Ein Beitrag zur Elektrodynamik.}}%
\Folio{R-0309}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0309}{293}}%
\[
P = \int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' \frac{rr}{cc} \frac{d d'\left(\frac{1}{r}\right)}{d\tau\, d\tau}\, d\tau
\]
\noindent überein, wenn man \(\alpha\alpha = \frac{1}{2}cc\) annimmt.

Nach der Bestimmung von \textls{Weber} und \textls{Kohlrausch} ist
\[
c = 439450\cdot 10^{6}\, \frac{\text{Millimeter}}{\text{Secunde}},
\]
\noindent woraus sich \(\alpha\) zu 41949 geographischen Meilen in der Secunde ergiebt, während für die Lichtgeschwindigkeit von \textls{Busch} aus \textls{Bradley}'s Aberrationsbeobachtungen 41994 Meilen, und von \textls{Fizeau} durch directe Messung 41882 Meilen gefunden worden sind.

\WRule

\begingroup\small
Dieser Aufsatz wurde von \textls{Riemann} der Königl. Gesellschaft der Wissenschaften zu Göttingen am 10. Februar 1858 überreicht, wie aus einer dem Titel des Manuscriptes hinzugefügten Bemerkung des damaligen Secretärs der Gesellschaft hervorgeht, später aber wieder zurückgezogen. Nachdem der Aufsatz nach \textls{Riemann}'s Tode veröffentlicht worden war, wurde er durch \textls{Clausius} (Poggendorff's Annalen Bd. CXXXV p. 606) einer Kritik unterworfen, deren wesentlichster Einwand in Folgendem besteht:

Nach den Voraussetzungen hat die Summe:
\[
P = -\int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' F\left(\tau - \frac{r}{\alpha}, \tau\right) d\tau
\]
\noindent einen verschwindend kleinen Werth. Die Operation, vermöge deren später dafür ein nicht verschwindend kleiner Werth gefunden wird, muss daher einen Irrthum enthalten, den \textls{Clausius} in der Ausführung einer unberechtigten Umkehrung der Integrationsfolge findet.

Der Einwand scheint mir begründet und ich bin mit \textls{Clausius} der Meinung, dass \textls{Riemann} sich denselben selbst gemacht und deshalb die Arbeit vor der Publication zurückgezogen hat.

Obwohl damit der wesentlichste Inhalt der \textls{Riemann}'schen Deduction dahinfallen würde, habe ich mich doch zur Aufnahme dieses Aufsatzes in die vorliegende Sammlung entschlossen, weil ich nicht zu entscheiden wagte, ob er nicht doch noch Keime zu weiteren fruchtbaren Gedanken über diese höchst interessante Frage enthält. \hfill W.
\par\endgroup

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0310,level=1]{XV. Periods of a single-valued function}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0310}{XV}{294}\WHead{N}{}{}}%
\Folio{R-0310}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0310}{294}}%
\begin{center}
{\Large XV.}

\bigskip
{\large Beweis des Satzes, dass eine einwerthige mehr als \(2n\)fach periodische Function von \(n\) Veränderlichen unmöglich ist.}

\medskip
{\small (Auszug aus einem Schreiben \textls{Riemann's} an Herrn \textls{Weierstrass}.)}

{\small (Aus Borchardt's Journal für reine und angewandte Mathematik, Bd. 71.)}
\end{center}

\Wdots{3} Den Beweis des Satzes, auf welchen Sie neulich die Unterhaltung lenkten, dass eine einwerthige mehr als \(2n\)fach periodische Function von \(n\) Veränderlichen unmöglich ist, habe ich im Gespräch wohl nicht ganz klar ausgedrückt, auch nur die Grundgedanken angegeben; ich theile ihn Ihnen daher hier noch einmal mit.

Es sei \(f\) eine \(2n\)fach periodische Function von \(n\) Veränderlichen \(x_1, x_2, \Wdots{3}, x_n\) und --- ich darf wohl meine Ihnen bekannten Benennungen gebrauchen --- der Periodicitätsmodul von \(x_\nu\) für die \(\mu\)te Periode \(a_\mu^\nu\). Es lassen sich dann bekanntlich die Grössen \(x\) in die Form
\[ x_\nu = \sum_{\mu=1}^{\mu=2n} a_\mu^\nu \xi_\mu \ \text{ für }\ \nu = 1, 2, \Wdots{3}, n \]
setzen\WMark{*)}\PrintNote{R-0310-1}{294}{\WMark{*)}\, Dies ist nicht immer der Fall, sondern nur, wenn die \(2n\) Gleichungen, durch welche die Grössen \(\xi\) bestimmt werden, von einander unabhängig sind; die Ausnahmen sind aber leicht zu behandeln.}, so dass die Grössen \(\xi\) reell sind. Lässt man nun die Grössen \(\xi\) die Werthe von 0 bis 1 mit Ausschluss eines von diesen Grenzwerthen durchlaufen, so hat das dadurch entstehende \(2n\)fach ausgedehnte Grössengebiet die Eigenschaft, dass jedes System von Werthen der \(n\) Veränderlichen einem und nur einem Werthsysteme innerhalb dieses Grössengebiets nach den \(2n\) Modulsystemen congruent ist. Ich werde, um mich später kürzer ausdrücken zu können, dieses Gebiet „das bei diesen \(2n\) Modulsystemen periodisch sich wiederholende Grössengebiet“ nennen.

Hat die Function nun noch ein \((2n+1)\)tes Modulsystem, welches sich nicht aus den \(2n\) ersten Modulsystemen zusammensetzen lässt, so%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0311}{XV}{295}\WHead{R}{295}{XV. Beweis des Satzes, dass eine einwerthige etc.}}%
\Folio{R-0311}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0311}{295}}%
kann man die einem Grössensysteme nach diesem Modulsysteme congruenten Grössensysteme auf innerhalb dieses Gebiets liegende nach den \(2n\) ersten Modulsystemen ihnen congruente zurückführen und dadurch offenbar beliebig viele innerhalb dieses Gebiets liegende und nach den \(2n+1\) Modulsystemen einander congruente Grössensysteme erhalten, wenn nicht zwei von den nach dem \((2n+1)\)ten Modulsysteme congruente Grössensysteme auch nach den \(2n\) ersten Modulsystemen congruent sind. In diesem Falle würden zwischen den \(2n+1\) Modulsystemen \(n\) Gleichungen von der Form
\[ \sum_{\mu=1}^{\mu=2n+1} a_\mu^\nu m_\mu = 0, \]
worin die Grössen \(m\) ganze Zahlen wären, stattfinden, und folglich, wie ich später zeigen werde, die \(2n+1\) Modulsysteme sich aus \(2n\) Modulsystemen zusammensetzen lassen.

Man theile nun für jede der Grössen \(\xi\) die Strecke von 0 bis 1 in \(q\) gleiche Theile, wodurch das bei den \(2n\) ersten Modulsystemen periodisch wiederkehrende Gebiet in \(q^{2n}\) Gebiete zerfällt, in deren jedem sich die Grössen \(\xi\) nur um \(\frac{1}{q}\) ändern. Offenbar müssen dann von mehr als \(q^{2n}\) nach den \(2n+1\) Modulsystemen einander congruenten und in jenem Gebiete liegenden Grössensystemen nothwendig zwei in dasselbe Theilgebiet fallen, so dass sich die Werthe derselben Grösse \(\xi\) in beiden keinenfalls um mehr als \(\frac{1}{q}\) von einander unterscheiden. Die Function bleibt also dann ungeändert, während keine der Grössen \(\xi\) um mehr als \(\frac{1}{q}\) geändert wird, und ist folglich, da \(q\) beliebig gross genommen werden kann, wenn sie stetig ist, eine Function von weniger als \(n\) linearen Ausdrücken der Grössen \(x\).

Es ist nun noch zu zeigen, dass sich \(2n+1\) Modulsysteme, zwischen denen die \(n\) Gleichungen
\[ \sum_{\mu=1}^{\mu=2n+1} a_\mu^\nu m_\mu = 0 \]
stattfinden, aus \(2n\) Modulsystemen zusammensetzen lassen.

Man kann zunächst leicht beweisen, dass sich zu einem Modulsysteme
\[ \sum_{\mu=1}^{\mu=2n} a_\mu^\nu m_\mu = b_1^\nu, \]
worin die Grössen \(m\) ganze Zahlen ohne gemeinschaftlichen Theiler sind, immer \(2n-1\) andere Modulsysteme \(b_2, b_3, \Wdots{3}, b_{2n}\) so finden lassen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0312}{XV}{296}\WHead{L}{296}{XV. Beweis des Satzes, dass eine einwerthige etc.}}%
\Folio{R-0312}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0312}{296}}%
dass Congruenz nach den Modulsystemen \(a\) mit Congruenz nach den Modulsystemen \(b\) identisch ist. Es seien \(\theta_1\) der grösste gemeinschaftliche Theiler von \(m_1\) und \(m_2\) und \(\alpha, \beta\) zwei der Gleichung
\[ \beta m_1 - \alpha m_2 = \theta_1 \]
genügende ganze Zahlen. Setzt man dann
\[ a_1^\nu m_1 + a_2^\nu m_2 = c_1^\nu \theta_1 \]
und
\[ \alpha a_1^\nu + \beta a_2^\nu = b_{2n}^\nu, \]
so hat man
\[ a_1^\nu = \beta c_1^\nu - \tfrac{m_2}{\theta_1} b_{2n}^\nu, \quad a_2^\nu = -\alpha c_1^\nu + \tfrac{m_1}{\theta_1} b_{2n}^\nu . \]
Es lassen sich also auch umgekehrt die Modulsysteme \(a_1\) und \(a_2\) aus den Modulsystemen \(b_{2n}\) und \(c_1\) zusammensetzen, und folglich ist Congruenz nach jenen mit Congruenz nach diesen gleichbedeutend. Man kann daher die Modulsysteme \(a_1\) und \(a_2\) durch die Modulsysteme \(c_1\) und \(b_{2n}\) ersetzen. Auf dieselbe Weise kann man nun, wenn \(\theta_2\) der grösste gemeinschaftliche Theiler von \(\theta_1\) und \(m_2\Sic{55}\) ist, die Modulsysteme \(c_1\) und \(a_3\) durch das Modulsystem
\[ \tfrac{1}{\theta_2}(\theta_1 c_1^\nu + m_3 a_3^\nu) = c_2^\nu \]
und durch ein Modulsystem \(b_{2n-1}\) ersetzen. Durch Fortsetzung dieses Verfahrens erhält man offenbar den zu beweisenden Satz. Der Inhalt des periodisch sich wiederholenden Gebiets ist für die neuen Modulsysteme \(b\) derselbe wie für die alten.

Mit Hülfe dieses Satzes lassen sich in den \(n\) Gleichungen
\[ \sum_{1}^{2n+1} a_\mu^\nu m_\mu = 0 \]
die \(2n\) ersten Modulsysteme so durch \(2n\) neue \(b_1, b_2, \Wdots{3}, b_{2n}\) ersetzen, dass diese Gleichungen die Form
\[ p b_1^\nu - q a_{2n+1}^\nu = 0 \]
annehmen, worin \(p\) und \(q\) ganze Zahlen ohne gemeinschaftlichen Theiler sind. Sind nun \(\gamma, \delta\) zwei der Gleichung
\[ p\delta + q\gamma = 1 \]
genügende ganze Zahlen, so lassen sich offenbar die beiden Modulsysteme \(b_1\) und \(a_{2n+1}\) durch das eine Modulsystem
\[ \gamma b_1^\nu + \delta a_{2n+1}^\nu = \frac{a_{2n+1}^\nu}{p} = \frac{b_1^\nu}{q} \]
ersetzen. Sämmtliche Modulsysteme, welche sich aus den Modulsystemen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0313}{XV}{297}\WHead{R}{297}{XV. Beweis des Satzes, dass eine einwerthige etc.}}%
\Folio{R-0313}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0313}{297}}%
\(a_1, a_2, \Wdots{3}, a_{2n+1}\) zusammensetzen lassen, können also auch aus den \(2n\) Modulsystemen \(\frac{b_1}{q}, b_2, b_3, \Wdots{3}, b_{2n}\) zusammengesetzt werden, und umgekehrt. Der Inhalt des periodisch wiederkehrenden Gebiets beträgt für diese \(2n\) Modulsysteme nur \(\frac{1}{q}\) von dem für die \(2n\) ersten Modulsysteme \(a\). Hat die Function nun ausser diesen Modulsystemen noch ein durch ähnliche ganzzahlige Gleichungen mit ihnen verbundenes, so lassen sich wieder \(2n\) neue Modulsysteme finden, aus welchen sich alle diese Modulsysteme zusammensetzen lassen, und der Inhalt des periodisch sich wiederholenden Gebiets wird dabei wieder auf einen aliquoten Theil reducirt. Wenn dieses Gebiet unendlich klein wird, so wird die Function eine Function von weniger als \(n\) linearen Ausdrücken der Veränderlichen und zwar von \(n-1\) oder \(n-2\) oder \(n-m\), jenachdem nur eine, oder zwei oder \(m\) Dimensionen dieses Grössengebiets unendlich klein werden. Soll dies aber nicht eintreten, so muss die Operation schliesslich abbrechen, und man wird also zu \(2n\) Modulsystemen gelangen, aus welchen sich sämmtliche Modulsysteme der Function zusammensetzen lassen.

\hspace*{1.5em}Göttingen, den 26ten October 1859.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0314,level=1]{XVI. Letter to Enrico Betti}%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0314}{XVI}{298}\WHead{N}{}{}}%
\Folio{R-0314}{Works\enspace / \enspace XVI}{rie-contents}{\PrintNumber{R-0314}{298}}%
\begin{center}
{\Large XVI.}

\medskip
{\large Estratto di una lettera scritta in lingua Italiana il dì 21 Gennaio 1864 al Sig. Professore Enrico Betti.}

\medskip
{\small\textbf{(Annali di Matematica, Ser. 1, T. VII.)}}
\end{center}

\hspace*{2em}Carissimo Amico

\Wdots{3} Per trovare l'attrazione di un cilindro omogeneo retto ellisoidale qualunque, io considero, introducendo coordinate rettangolari \(x\), \(y\), \(z\), il cilindro infinito limitato della diseguaglianza:
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}>0
\]
\noindent ripieno di massa di densità costante \(+1\), se \(z<0\), e di densità \(-1\), se \(z>0\). Allora se poniamo, come è solito, il potenziale nel punto \(x\), \(y\), \(z\) eguale a \(V\) e
\[
\frac{\partial V}{\partial x}=X,\quad \frac{\partial V}{\partial y}=Y,\quad \frac{\partial V}{\partial z}=Z,
\]
\noindent si ha per \(z=0\), \(V=0\), \(X=0\), \(Y=0\).

\(Z\) è eguale al potenziale dell' ellisse:
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}>0
\]
\noindent colla densità 2, e si trova col metodo di \textls{Dirichlet}, se denotiamo con \(\sigma\) la radice maggiore dell' equazione:
\[
1-\frac{x^2}{a^2+s}-\frac{y^2}{b^2+s}-\frac{z^2}{s}=F=0,
\]
\noindent e
\[
\sqrt{\Bigl(1+\frac{s}{a^2}\Bigr)\Bigl(1+\frac{s}{b^2}\Bigr)s}
\]
\noindent con \(D\):
\[
4\int\limits_{\sigma}^{\infty}\frac{\sqrt{F}\,ds}{D}.
\]
\noindent \(X\) ed \(Y\) si possono determinare dalle equazioni:
\[
\frac{\partial X}{\partial z}=\frac{\partial Z}{\partial x},\quad \frac{\partial Y}{\partial z}=\frac{\partial Z}{\partial y}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0315}{XVI}{299}\WHead{R}{299}{XVI. Estratto di una lettera scritta in lingua Italiana etc.}}%
\Folio{R-0315}{Works\enspace / \enspace XVI}{rie-contents}{\PrintNumber{R-0315}{299}}%
\noindent e dalle condizioni:
\[
X=0,\ \ Y=0
\]
\noindent per \(z=0\).

Per effettuare questa determinazione conviene di sostituire invece di \(\displaystyle 4\int\limits_{\sigma}^{\infty}\), \(\displaystyle 2\int\limits_{\infty}^{\infty}\) esteso per il contorno intero di un pezzo del Piano degli \(s\), che contiene il valore \(\sigma\) senza contenere verun altro valore di diramazione o di discontinuità della funzione sotto il segno integrale. Se denotiamo le radici di \(F=0\) in ordine di grandezza con \(\sigma\), \(\sigma'\), \(\sigma''\) questi valori sono tutti reali e in ordine di grandezza:
\[
\sigma, 0, \sigma', -b^2, \sigma'', -a^2,
\]
\noindent in modo che:
\[
\sigma>0>\sigma'>-b^2>\sigma''>-a^2.
\]
\noindent Posto
\[
F=t-\frac{z^2}{s}
\]
\noindent viene
\[
Z=2\int\limits_{\infty}^{\infty}\frac{\sqrt{ts-z^2}}{D\sqrt{s}}\,ds,
\]
\[
\frac{\partial X}{\partial z}=\frac{\partial Z}{\partial x}=\int\limits_{\infty}^{\infty}\frac{s\dfrac{\partial t}{\partial x}(ts-z^2)^{-\frac{1}{2}}}{D\sqrt{s}}\,ds;
\]
\noindent ma:
\[
\int\limits_{0}^{z}(ts-z^2)^{-\frac{1}{2}}\,dz=\int\limits_{0}^{\frac{z}{\sqrt{ts}}}(1-\xi^2)^{-\frac{1}{2}}\,d\xi=\int\limits_{0}^{\frac{z}{\sqrt{ts}}}\Bigl(\frac{1}{\xi^2}-1\Bigr)^{-\frac{1}{2}}d\log\xi,
\]
\noindent e:
\[
\frac{s\dfrac{\partial t}{\partial x}\,ds}{D\sqrt{s}}=-2abx(a^2+s)^{-\frac{3}{2}}(b^2+s)^{-\frac{1}{2}}ds=\frac{4abx}{b^2-a^2}\,d\sqrt{\frac{b^2+s}{a^2+s}}.
\]
\noindent Dunque si trova per integrazione parziale:
\[
X=\frac{2abxz}{b^2-a^2}\int\limits_{\infty}^{\infty}\sqrt{\frac{b^2+s}{a^2+s}}\,(ts-z^2)^{-\frac{1}{2}}\,d\log ts.
\]
\noindent Se si prende la via dell' integrazione come nella espressione di \(Z\) il valore dell' integrale sodisfa sempre alla condizione:
\[
\frac{\partial X}{\partial z}=\frac{\partial Z}{\partial x};
\]
\noindent ma può differire di funzioni di \(x\) e di \(y\), la funzione sotto segno integrale essendo discontinua anche per \(t=0\). Dunque occorre una determinazione olteriore della via dell' integrazione.%
\par\endgroup%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0316}{XVI}{300}\WHead{L}{300}{XVI. Estratto di una lettere scritta in lingua Italiana etc.}}%
\Folio{R-0316}{Works\enspace / \enspace XVI}{rie-contents}{\PrintNumber{R-0316}{300}}%
Nella espressione di \(\dfrac{\partial X}{\partial z}=\dfrac{\partial Z}{\partial x}\) la funzione sotto segno integrale è continua per \(s=0\); dunque il pezzo del piano degli \(s\), per il cui contorno l'integrale è esteso, deve contenere \(s=\sigma\) e può contenere o no \(s=0\), ma nessuno altro dei valori sopra notati. Nella espressione di \(X\) questo pezzo deve essere determinato in modo che \(X\) sia \(=0\) per \(z=0\); e affinchè ciò avvenga, dovendo contenere \(s=\sigma\), deve anche contenere la maggiore radice di \(ts=0\) (la quale è la maggiore radice di \(t=0\), se
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}<0,
\]
\noindent ed è \(=0\), se:
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}>0)
\]
\noindent ma nessun altra radice di \(ts=0\). Perchè per \(z=0\) le radici di \(F=0\) coincidono colle radici di \(ts=0\), e se la via dell' integrazione passasse tra due valori di discontinuità che coincidono per \(z=0\), doverebbe per \(z=0\) passare per questo valore in modo che l'integrale nella espressione di \(X\) diverrebbe infinito ed il valore nonostante il fattore \(z\) rimarrebbe finito. -{}-

\begin{flushright}
Vostro aff\textsuperscript{mo} Amico \textls{Riemann}.\hspace*{2em}
\end{flushright}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0317,level=1]{XVII. The surface of least area with a given boundary}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0317}{XVII}{301}\WHead{N}{}{}}%
\Folio{R-0317}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0317}{301}}%
\begin{center}
{\Large XVII.}
\end{center}

\begin{center}
{\Large Ueber die Fläche vom kleinsten Inhalt bei gegebener Begrenzung. \WMark{*)}\PrintNote{R-0317-1}{301}{\WMark{*)}\, Dieser Abhandlung liegt ein Manuscript \textls{Riemann}'s zu Grunde, welches nach der eigenen Aeusserung des Verfassers in den Jahren 1860 und 1861 entstanden ist. Dieses Manuscript, welches in gedrängter Kürze nur die Formeln und keinen Text enthält, wurde mir von \textls{Riemann} im April 1866 zur Bearbeitung anvertraut. Es ist daraus die Abhandlung hervorgegangen, welche ich am 6. Januar 1867 der Königlichen Gesellschaft der Wissenschaften zu Göttingen eingereicht habe, und welche im 13. Band der Abhandlungen dieser Gesellschaft abgedruckt ist. Diese Abhandlung kommt hier in sorgfältiger Ueberarbeitung zum zweiten Male zum Abdruck.\hfill K. \textls{Hattendorff}.}}
\end{center}

\begin{center}
1.
\end{center}

Eine Fläche lässt sich im Sinne der analytischen Geometrie darstellen, indem man die rechtwinkligen Coordinaten \(x\), \(y\), \(z\) eines in ihr beweglichen Punktes als eindeutige Functionen von zwei unabhängigen veränderlichen Grössen \(p\) und \(q\) angiebt. Nehmen dann \(p\) und \(q\) bestimmte constante Werthe an, so entspricht dieser einen Combination immer nur ein einziger Punkt der Fläche. Die unabhängigen Variabeln \(p\) und \(q\) können in sehr mannigfacher Weise gewählt werden. Für eine einfach zusammenhängende Fläche geschieht dies zweckmässig wie folgt. Man lässt die Fläche längs der ganzen Begrenzung abnehmen um einen Flächenstreifen, dessen Breite überall unendlich klein in derselben Ordnung ist. Durch Wiederholung dieses Verfahrens wird die Fläche fortwährend verkleinert, bis sie in einen Punkt übergeht. Die hierbei der Reihe nach auftretenden Begrenzungscurven sind in sich zurücklaufende, von einander getrennte Linien. Man kann sie dadurch unterscheiden, dass man in jeder von ihnen der Grösse \(p\) einen besondern constanten Werth beilegt, der um ein Unendlichkleines zu- oder abnimmt, je nachdem man zu der benachbarten umschliessenden oder umschlossenen Curve übergeht. Die Function \(p\) hat dann einen constanten Maximalwerth in der Begrenzung der Fläche und einen Minimalwerth in dem einen Punkte im Innern, in welchen die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0318}{XVII}{302}\WHead{L}{302}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0318}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0318}{302}}%
allmählich abnehmende Fläche zuletzt zusammenschrumpft. Den Uebergang von einer Begrenzung der abnehmenden Fläche zur nächsten kann man dadurch hergestellt denken, dass man jeden Punkt der Curve \((p)\) in einen bestimmten unendlich nahen Punkt der Curve \((p+dp)\) übergehen lässt. Die Wege der einzelnen Punkte bilden dann ein zweites System von Curven, die von dem Punkte des Minimalwerthes von \(p\) strahlenförmig nach der Begrenzung der Fläche verlaufen. In jeder dieser Curven legt man \(q\) einen besondern constanten Werth bei, der in einer beliebig gewählten Anfangscurve am kleinsten ist und von da beim Uebergange von einer Curve des zweiten Systems zur andern stetig wächst, wenn man zum Zweck des Ueberganges irgend eine Curve \((p)\) in bestimmter Richtung durchläuft. Beim Uebergange von der letzten Curve \((q)\) zur Anfangscurve ändert sich \(q\) sprungweise um eine endliche Constante.

Um eine mehrfach zusammenhängende Fläche ebenso zu behandeln, kann man sie zuvor durch Querschnitte in eine einfach zusammenhängende zerlegen.

Irgend ein Punkt der Fläche lässt sich hiernach als Durchschnitt einer bestimmten Curve des Systems \((p)\) mit einer bestimmten Curve des Systems \((q)\) auffassen. Die in dem Punkte \((p, q)\) errichtete Normale verläuft von der Fläche aus in zwei entgegengesetzten Richtungen, der positiven und der negativen. Zu ihrer Unterscheidung hat man über die gegenseitige Lage der wachsenden positiven Normale, der wachsenden \(p\) und der wachsenden \(q\) eine Bestimmung zu treffen. Ist nichts anderes festgesetzt, so möge, von der positiven \(x\)-Axe aus gesehen, die positive \(y\)-Axe auf dem kürzesten Wege in die positive \(z\)-Axe übergeführt werden durch eine Drehung von rechts nach links. Und die Richtung der wachsenden positiven Normale liege zu den Richtungen der wachsenden \(p\) und der wachsenden \(q\), wie die positive \(x\)-Axe zur positiven \(y\)-Axe und zur positiven \(z\)-Axe. Die Seite der Fläche, auf welcher die positive Normale liegt, soll die positive Seite der Fläche genannt werden.

\begin{center}
2.
\end{center}

Ueber das Gebiet der Fläche sei ein Integral zu erstrecken, dessen Element gleich ist dem Element \(dpdq\) multiplicirt in eine Functionaldeterminante, also
\[ \int\!\!\int\Bigl(\frac{\partial f}{\partial p}\frac{\partial g}{\partial q}-\frac{\partial f}{\partial q}\frac{\partial g}{\partial p}\Bigr)dpdq, \]
wofür zur Abkürzung geschrieben werden soll
\[ \textstyle\int\!\!\int(df\,dg). \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0319}{XVII}{303}\WHead{R}{303}{bei gegebener Begrenzung.}}%
\Folio{R-0319}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0319}{303}}%
Denkt man sich \(f\) und \(g\) als unabhängige Variable eingeführt, so geht das Integral über in \(\int\!\!\int df\,dg\), und es lässt sich die Integration nach \(f\) oder nach \(g\) ausführen. Die wirkliche Eiusetzung\Sic{56} von \(f\) und \(g\) als unabhängigen Variabeln verursacht aber Schwierigkeiten oder wenigstens weitläufige Unterscheidungen, wenn dieselbe Werthecombination von \(f\) und \(g\) in mehreren Punkten der Fläche oder in einer Linie vorhanden ist. Sie ist ganz unmöglich, wenn \(f\) und \(g\) complex sind.

Es ist daher zweckmässig, zur Ausführung der Integration nach \(f\) oder \(g\) das Verfahren von \textls{Jacobi} (Crelle's Journal Bd. 27 p. 208) anzuwenden, bei welchem \(p\) und \(q\) als unabhängige Variable beibehalten werden. Um in Beziehung auf \(f\) zu integriren, hat man die Functionaldeterminante in die Form zu bringen
\[ \frac{\partial\left(f\frac{\partial g}{\partial q}\right)}{\partial p}-\frac{\partial\left(f\frac{\partial g}{\partial p}\right)}{\partial q} \]
und erhält zunächst
\[ \int\frac{\partial\left(f\frac{\partial g}{\partial p}\right)}{\partial q}dq=0, \]
weil die Integration durch eine in sich zurücklaufende Linie erstreckt wird. Dagegen ist
\[ \int\frac{\partial\left(f\frac{\partial g}{\partial q}\right)}{\partial p}dp \]
in der Richtung der wachsenden \(p\) zu nehmen, d. h. von dem Minimalpunkte im Innern durch eine Curve \((q)\) bis zur Begrenzung. Man erhält \(f\frac{\partial g}{\partial q}\) und zwar den Werth, den dieser Ausdruck in der Begrenzung annimmt, da an der untern Grenze des Integrals \(\frac{\partial g}{\partial q}=0\) ist. Folglich wird
\[ \int\!\!\int(df\,dg)=\int f\frac{\partial g}{\partial q}dq=\int f\,dg \]
und das einfache Integral rechts ist in der Richtung der wachsenden \(q\) durch die Begrenzung erstreckt. Andererseits hat man nach der eingeführten Bezeichnung \((df\,dg)=-(dg\,df)\), und daher
\[ \textstyle\int\!\!\int(df\,dg)=-\int\!\!\int(dg\,df)=-\int g\,df, \]
wobei das einfache Integral rechts ebenfalls in der Richtung der wachsenden \(q\) durch die Begrenzung der Fläche zu nehmen ist.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0320}{XVII}{304}\WHead{L}{304}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0320}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0320}{304}}%
\begin{center}
3.
\end{center}

Die Fläche, deren Punkte durch die Curvensysteme \((p)\), \((q)\) festgelegt sind, soll in der folgenden Weise auf einer Kugel vom Radius 1 abgebildet werden. Im Punkte \((p, q)\) der Fläche, dessen rechtwinklige Coordinaten \(x\), \(y\), \(z\) sind, ziehe man die positive Normale und lege zu ihr eine Parallele durch den Mittelpunkt der Kugel. Der Endpunkt dieser Parallelen auf der Kugeloberfläche ist die Abbildung des Punktes \((x, y, z)\). Durchläuft der Punkt \((x, y, z)\) auf der stetig gekrümmten Fläche eine zusammenhängende Linie, so wird auch die Abbildung derselben auf der Kugel eine zusammenhängende Linie sein. Auf dieselbe Weise erhält man als Abbildung eines Flächenstücks ein Flächenstück, als Abbildung der ganzen Fläche eine Fläche, welche die Kugel oder einen Theil derselben einfach oder mehrfach bedeckt.

Der Punkt auf der Kugel, welcher die Richtung der positiven \(x\)-Axe angiebt, werde zum Pol gewählt und der Anfangsmeridian durch den Punkt gelegt, welcher der positiven \(y\)-Axe entspricht. Die Abbildung des Punktes \((x, y, z)\) wird dann auf der Kugel festgelegt durch ihre Poldistanz \(r\) und den Winkel \(\varphi\), welchen ihr Meridian mit dem Anfangsmeridian einschliesst. Für das Vorzeichen von \(\varphi\) gilt die Bestimmung, dass der der positiven \(z\)-Axe entsprechende Punkt die Coordinaten \(r=\frac{\pi}{2}\), \(\varphi=+\frac{\pi}{2}\) haben soll.

\begin{center}
4.
\end{center}

Hiernach erhält man als Differential-Gleichung der Fläche
\[ \cos r\,dx+\sin r\cos\varphi\,dy+\sin r\sin\varphi\,dz=0. \tag*{(1)} \]

Sind \(y\) und \(z\) die unabhängigen Variabeln, so ergeben sich für \(r\) und \(\varphi\) die Gleichungen
\[ \begin{aligned}
\cos r&=\frac{1}{\pm\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}},\\
\sin r\cos\varphi&=\frac{\frac{\partial x}{\partial y}}{\mp\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}},\\
\sin r\sin\varphi&=\frac{\frac{\partial x}{\partial z}}{\mp\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}},
\end{aligned} \]
in welchen gleichzeitig entweder die oberen oder die unteren Vorzeichen gelten.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0321}{XVII}{305}\WHead{R}{305}{bei gegebener Begrenzung.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{20}}%
\Folio{R-0321}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0321}{305}}%
Ein Parallelogramm auf der positiven Seite der Fläche, begrenzt von den Curven \((p)\) und \((p+dp)\), \((q)\) und \((q+dq)\), projicirt sich auf der \(yz\)-Ebene in einem Flächenelemente, dessen Inhalt gleich dem absoluten Werthe von \((dy\,dz)\) ist. Das Vorzeichen dieser Functionaldeterminante ist verschieden, je nachdem die im Punkte \((p, q)\) errichtete positive Normale mit der positiven \(x\)-Axe einen spitzen oder stumpfen Winkel einschliesst. In dem ersten Falle liegen nämlich die Projectionen von \(dp\) und \(dq\) in der \(yz\)-Ebene ebenso zu einander wie die positive \(y\)-Axe zur positiven \(z\)-Axe, im zweiten Falle umgekehrt. Daher ist die Functionaldeterminante im ersten Falle positiv, im zweiten negativ. Und der Ausdruck
\[ \frac{1}{\cos r}(dy\,dz) \]
ist immer positiv. Er giebt den Inhalt des unendlich kleinen Parallelogramms auf der Fläche. Um also den Inhalt der Fläche selbst zu erhalten, hat man das Doppelintegral
\[ S=\int\!\!\int\frac{1}{\cos r}(dy\,dz) \]
über die ganze Fläche zu erstrecken.

Soll dieser Inhalt ein Minimum sein, so ist die erste Variation des Doppelintegrals \(=0\) zu setzen. Man erhält
\[ \int\!\!\int\frac{\frac{\partial x}{\partial y}\frac{\partial\delta x}{\partial y}+\frac{\partial x}{\partial z}\frac{\partial\delta x}{\partial z}}{\pm\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}}(dy\,dz)=0, \]
und es gilt das obere oder das untere Zeichen vor der Wurzel, je nachdem \((dy\,dz)\) positiv oder negativ ist. Die linke Seite lässt sich schreiben
\[ \begin{aligned}
&\int\!\!\int\frac{\partial}{\partial y}(-\sin r\cos\varphi\,\delta x)(dy\,dz)\\
+{}&\int\!\!\int\frac{\partial}{\partial z}(-\sin r\sin\varphi\,\delta x)(dy\,dz)\\
-{}&\int\!\!\int\delta x\frac{\partial}{\partial y}(-\sin r\cos\varphi)(dy\,dz)\\
-{}&\int\!\!\int\delta x\frac{\partial}{\partial z}(-\sin r\sin\varphi)(dy\,dz).
\end{aligned} \]
Die beiden ersten Integrale reduciren sich auf einfache Integrale, die in der Richtung der wachsenden \(q\) durch die Begrenzung der Fläche zu nehmen sind, nämlich
\[ \textstyle\int\delta x(-\sin r\cos\varphi\,dz+\sin r\sin\varphi\,dy). \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0322}{XVII}{306}\WHead{L}{306}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0322}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0322}{306}}%
\noindent Der Werth ist $=0$, da in der Begrenzung $\delta x=0$ ist. Die Bedingung des Minimum lautet also
\[
\int\int\delta x\left(\frac{\partial\,(\sin r\cos\varphi)}{\partial y}+\frac{\partial\,(\sin r\sin\varphi)}{\partial z}\right)(dy\,dz)=0.
\]
Sie wird erfüllt, wenn
\[
-\sin r\sin\varphi\,dy+\sin r\cos\varphi\,dz=d\mathfrak{x}\tag*{(2)}
\]
ein vollständiges Differential ist.

\begin{center}5.\end{center}

Die Coordinaten $r$ und $\varphi$ auf der Kugel lassen sich ersetzen durch eine complexe Grösse $\eta=\mathrm{tg}\,\frac{r}{2}\,e^{\varphi i}$, deren geometrische Bedeutung leicht zu erkennen ist. Legt man nämlich an die Kugel im Pol eine Tangentialebene, deren positive Seite von der Kugel abgekehrt ist, und zieht vom Gegenpol eine Gerade durch den Punkt $(r,\ \varphi)$, so trifft diese die Tangentialebene in einem Punkte, der die complexe Grösse $2\eta$ repräsentirt. Dem Pol entspricht $\eta=0$, dem Gegenpol $\eta=\infty$. Für die Punkte, welche die Richtungen der positiven $y$- und der positiven $z$-Axe angeben, ist $\eta=+1$ und resp.\ $=+i$.

Führt man noch die complexen Grössen
\[
\eta'=\mathrm{tg}\,\tfrac{r}{2}\,e^{-\varphi i},\ s=y+zi,\ s'=y-zi
\]
ein, so gehen die Gleichungen (1) und (2) über in folgende:
\begin{align*}
&(1-\eta\eta')\,dx+\eta'\,ds+\eta\,ds'=0,\tag*{(1*)}\\
&(1+\eta\eta')\,d\mathfrak{x}\,i-\eta'\,ds+\eta\,ds'=0.\tag*{(2*)}
\end{align*}
Diese lassen sich durch Addition und Subtraction verbinden. Dabei werde
\[
x+\mathfrak{x}i=2X,\quad x-\mathfrak{x}i=2X'
\]
gesetzt, so dass umgekehrt $x=X+X'$ ist. Das Problem findet dann seinen analytischen Ausdruck in den beiden Gleichungen
\begin{align*}
&ds-\eta\,dX+\frac{1}{\eta'}\,dX'=0,\tag*{(3)}\\[1ex]
&ds'+\frac{1}{\eta}\,dX-\eta'\,dX'=0.\tag*{(4)}
\end{align*}

Betrachtet man $X$ und $X'$ als unabhängige Variable und stellt die Bedingungen dafür auf, das\Sic{57} $ds$ und $ds'$ vollständige Differentiale sind, so findet sich
\[
\frac{\partial\eta}{\partial X'}=0,\ \frac{\partial\eta'}{\partial X}=0,
\]
d.~h. es ist $\eta$ nur von $X$, $\eta'$ nur von $X'$ abhängig, und deshalb umgekehrt $X$ eine Function nur von $\eta$, $X'$ eine Function nur von $\eta'$.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0323}{XVII}{307}\WHead{R}{307}{bei gegebener Begrenzung.}\WSig{}{20*}}%
\Folio{R-0323}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0323}{307}}%
Hiernach ist die Aufgabe darauf zurückgeführt, $\eta$ als Function der complexen Variabeln $X$ oder umgekehrt $X$ als Function der complexen Variabeln $\eta$ so zu bestimmen, dass zugleich den Grenzbedingungen Genüge geleistet werde. Kennt man $\eta$ als Function von $X$, so ergiebt sich daraus $\eta'$, indem man in dem Ausdrucke von $\eta$ jede complexe Zahl in die conjugirte verwandelt. Alsdann hat man nur noch die Gleichungen (3) und (4) zu integriren, um die Ausdrücke für $s$ und $s'$ zu erlangen. Aus diesen erhält man endlich durch Elimination von $\mathfrak{x}$ eine Gleichung zwischen $x$, $y$, $z$, die Gleichung der Minimalfläche.

\begin{center}6.\end{center}

Sind die Gleichungen (3) und (4) integrirt, so lässt sich auch der Inhalt der Minimalfläche selbst leicht angeben, nämlich
\[
S=\int\int\frac{1}{\cos r}\,(dy\,dz)=\int\int\frac{1+\eta\eta'}{1-\eta\eta'}\,(dy\,dz).
\]
Die Functionaldeterminante $(dy\,dz)$ formt sich in folgender Weise um
\begin{align*}
(dy\,dz)&=\left(\frac{\partial y}{\partial s}\frac{\partial z}{\partial s'}-\frac{\partial y}{\partial s'}\frac{\partial z}{\partial s}\right)(ds\,ds')\\
&=\frac{i}{2}\,(ds\,ds')\\
&=\frac{i}{2}\left(\eta\eta'-\frac{1}{\eta\eta'}\right)\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}\,(d\eta\,d\eta').
\end{align*}
Danach erhält man
\begin{align*}
2iS&=\int\int\left(2+\eta\eta'+\frac{1}{\eta\eta'}\right)\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}\,(d\eta\,d\eta')\\
&=\int\int\left(2\,\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}+\frac{\partial s}{\partial\eta}\frac{\partial s'}{\partial\eta'}+\frac{\partial s}{\partial\eta'}\frac{\partial s'}{\partial\eta}\right)(d\eta\,d\eta')\\
&=2\int\int\left(\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}+\frac{\partial y}{\partial\eta}\frac{\partial y}{\partial\eta'}+\frac{\partial z}{\partial\eta}\frac{\partial z}{\partial\eta'}\right)(d\eta\,d\eta').
\end{align*}

Zur weiteren Umformung dieses Ausdruckes kann man $y$ aus $Y$ und $Y'$, $z$ aus $Z$ und $Z'$ ebenso zusammensetzen wie $x$ aus $X$ und $X'$, so dass die Gleichungen gelten
\begin{align*}
X&=\int\frac{\partial x}{\partial\eta}\,d\eta,\ X'=\int\frac{\partial x}{\partial\eta'}\,d\eta',\\
Y&=\int\frac{\partial y}{\partial\eta}\,d\eta,\ Y'=\int\frac{\partial y}{\partial\eta'}\,d\eta',\\
Z&=\int\frac{\partial z}{\partial\eta}\,d\eta,\ Z'=\int\frac{\partial z}{\partial\eta'}\,d\eta'.\\
x&=X+X',\ \mathfrak{x}i=X-X',\\
y&=Y+Y',\ \mathfrak{y}i=Y-Y',\\
z&=Z+Z',\ \mathfrak{z}i=Z-Z'.\ \WMark{(\textsuperscript{1})}
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0324}{XVII}{308}\WHead{L}{308}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0324}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0324}{308}}%
\noindent Alsdann erhält man schliesslich
\begin{align*}
S&=-i{\textstyle\int\int}[(dX\,dX')+(dY\,dY')+(dZ\,dZ')]\tag*{(5)}\\
&=\tfrac{1}{2}{\textstyle\int\int}[(dx\,d\mathfrak{x})+(dy\,d\mathfrak{y})+(dz\,d\mathfrak{z})].
\end{align*}

\begin{center}7.\end{center}

Die Minimalfläche und ihre Abbildungen auf der Kugel wie in den Ebenen, deren Punkte resp.\ die complexen Grössen $\eta$, $X$, $Y$, $Z$ repräsentiren, sind einander in den kleinsten Theilen ähnlich. Man erkennt dies sofort, wenn man das Quadrat des Linearelementes in diesen Flächen ausdrückt. Dasselbe ist

\noindent\begin{tabular}{@{}l@{\hspace{5em}}l@{}}
auf der Kugel & $\sin r^2\OldSquare{}\,d\log\eta\,d\log\eta'$,\\[1ex]
in der Ebene der $\eta$ & $d\eta\,d\eta'$\\[1ex]
in der Ebene der $X$ & $\dfrac{\partial x}{\partial\eta}\dfrac{\partial x}{\partial\eta'}\,d\eta\,d\eta'$,\\[1ex]
in der Ebene der $Y$ & $\dfrac{\partial y}{\partial\eta}\dfrac{\partial y}{\partial\eta'}\,d\eta\,d\eta'$,\\[1ex]
in der Ebene der $Z$ & $\dfrac{\partial z}{\partial\eta}\dfrac{\partial z}{\partial\eta'}\,d\eta\,d\eta'$,\\[1ex]
\multicolumn{2}{@{}l}{in der Minimalfläche selbst}
\end{tabular}
\begin{align*}
dx^2+dy^2+dz^2&=(dX+dX')^2+(dY+dY')^2+(dZ+dZ')^2\\
&=2\,(dX\,dX'+dY\,dY'+dZ\,dZ')\\
&=2\left(\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}+\frac{\partial y}{\partial\eta}\frac{\partial y}{\partial\eta'}+\frac{\partial z}{\partial\eta}\frac{\partial z}{\partial\eta'}\right)d\eta\,d\eta'.
\end{align*}
Es ist nämlich nach den Gleichungen (3) und (4), wenn man darin $\eta$ und $\eta'$ als unabhängige Variable ansieht:
\begin{align*}
\eta\,\frac{dX}{d\eta}&=\frac{\partial s}{\partial\eta}=-\eta^2\frac{\partial s'}{\partial\eta},\\
\eta'\frac{dX'}{d\eta'}&=\frac{\partial s'}{\partial\eta'}=-\eta'^2\frac{\partial s}{\partial\eta'}
\end{align*}
und deshalb
\begin{align*}
&dX^2+dY^2+dZ^2=0,\\
&dX'^2+dY'^2+dZ'^2=0.
\end{align*}
Das Verhältniss von irgend zwei der obigen Quadrate von Linearelementen ist unabhängig von $d\eta$ und $d\eta'$, d.~h. von der Richtung des Elementes, und darin beruht die in den kleinsten Theilen ähnliche Abbildung. Da die Linearvergrösserung bei der Abbildung in irgend einem Punkte nach allen Richtungen dieselbe ist, so erhält man die Flächenvergrösserung gleich dem Quadrat der Linearvergrösserung. Das Quadrat des Linearelementes in der Minimalfläche ist aber gleich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0325}{XVII}{309}\WHead{R}{309}{bei gegebener Begrenzung.}}%
\Folio{R-0325}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0325}{309}}%
der doppelten Summe der Quadrate der entsprechenden Linearelemente in den Ebenen der $X$, der $Y$ und der $Z$. Daher ist auch das Flächenelement in der Minimalfläche gleich der doppelten Summe der entsprechenden Flächenelemente in jenen Ebenen. Dasselbe gilt von der ganzen Fläche und ihren Abbildungen in den Ebenen der $X$, $Y$, $Z$.

\begin{center}8.\end{center}

Eine wichtige Folgerung lässt sich noch aus dem Satze von der Aehnlichkeit in den kleinsten Theilen ziehen, wenn man eine neue complexe Variable $\eta_1$ dadurch einführt, dass man auf der Kugel den Pol in einen beliebigen Punkt $(\eta=\alpha)$ verlegt und den Anfangsmeridian beliebig wählt. Hat dann $\eta_1$ für das neue Coordinatensystem dieselbe Bedeutung wie $\eta$ für das alte, so kann man jetzt ein unendlich kleines Dreieck auf der Kugel sowohl in der Ebene der $\eta$ als in der der $\eta_1$ abbilden. Die beiden Bilder sind dann auch Abbildungen von einander und in den kleinsten Theilen ähnlich. Für den Fall der directen Aehnlichkeit ergiebt sich ohne Weiteres, dass $\frac{d\eta_1}{d\eta}$ unabhängig ist von der Richtung der Verschiebung von $\eta$, d.~h. dass $\eta_1$ eine Function der complexen Variabeln $\eta$ ist. Den Fall der inversen (symmetrischen) Aehnlichkeit kann man auf den vorigen zurückführen, indem man statt $\eta_1$ die conjugirte complexe Grösse nimmt. Um nun $\eta_1$ als Function von $\eta$ auszudrücken, hat man zu beachten, dass $\eta_1=0$ ist in dem einen Punkte der Kugel, für welchen $\eta=\alpha$, und $\eta_1=\infty$ in dem diametral gegenüberliegenden Punkte, d.~h. für $\eta=-\frac{1}{\alpha'}\cdot$ Danach ergiebt sich $\eta_1=c\,\frac{\eta-\alpha}{1+\alpha'\eta}\cdot$ Zur Bestimmung der Constanten $c$ dient die Bemerkung, dass, wenn $\eta_1=\beta$ ist für $\eta=0$, daraus $\eta_1=-\frac{1}{\beta'}$ gefunden wird für $\eta=\infty$. Es ist also $\beta=-c\alpha$ und $-\frac{1}{\beta'}=\frac{c}{\alpha'}$, d.~h. $\beta=-\frac{\alpha}{c'}\cdot$ Hieraus ergiebt sich $cc'=1$ und daher $c=e^{\theta i}$ für ein reelles $\theta$. Die Grössen $\alpha$ und $\theta$ können beliebige Werthe erhalten: $\alpha$ hängt von der Lage des neuen Pols, $\theta$ von der Lage des neuen Anfangsmeridians ab. Diesem neuen Coordinatensystem auf der Kugel entsprechen die Richtungen der Axen eines neuen rechtwinkligen Systems. Es mögen in dem neuen System $x_1$, $s_1$, ${s_1}'$ dasselbe bezeichnen wie $x$, $s$, $s'$ in dem alten. Dann erlangt man die Transformationsformeln%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0326}{XVII}{310}\WHead{L}{310}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0326}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0326}{310}}%
\[
\eta_1=\frac{\eta-\alpha}{1+\alpha'\eta}\,e^{\theta i},
\]
\begin{align*}
(1+\alpha\alpha')\,x_1\qquad &= (1-\alpha\alpha')\,x+\alpha's+\alpha s', \tag*{(6)}\\
(1+\alpha\alpha')\,s_1\,e^{-\theta i} &= \quad-\quad 2\alpha x+\quad s-\alpha^2s',\\
(1+\alpha\alpha')\,s_1'\,e^{\theta i}\; &= \quad-\quad 2\alpha'x-\alpha'^2s+\quad s'.
\end{align*}

\begin{center}9.\end{center}

Aus den Transformationsformeln (6) berechnen wir
\[
\left(\frac{d\eta_1}{d\eta}\right)^2\,\frac{\partial x_1}{\partial\eta_1}=\frac{\eta_1}{\eta}\,\frac{\partial x}{\partial\eta}
\]

\noindent oder
\[
(d\log\eta_1)^2\,\frac{d\,x_1}{\partial\log\eta_1}\Sic{58}=(d\log\eta)^2\,\frac{\partial x}{\partial\log\eta}.
\]

\noindent Hiernach empfiehlt es sich, eine neue complexe Grösse \(u\) einzuführen, welche durch die Gleichung definirt wird
\[
u=\int\sqrt{i\,\frac{\partial x}{\partial\log\eta}}\,d\log\eta, \tag*{(7)}
\]

\noindent und die von der Lage des Coordinatensystems \((x,\ y,\ z)\) unabhängig ist. Gelingt es dann, \(u\) als Function von \(\eta\) zu bestimmen, so erhält man
\[
x=-\,i\int\left(\frac{du}{d\log\eta}\right)^2 d\log\eta+i\int\left(\frac{du'}{d\log\eta'}\right)^2 d\log\eta'. \tag*{(8)}
\]

\noindent \(x\) ist der Abstand des zu \(\eta\) gehörigen Punktes der Minimalfläche von einer Ebene, die durch den Anfangspunkt der Coordinaten rechtwinklig zur Richtung \(\eta=0\) gelegt ist. Man erhält den Abstand desselben Punktes der Minimalfläche von einer durch den Anfangspunkt der Coordinaten gelegten Ebene, die rechtwinklig auf der Richtung \(\eta=\alpha\) steht, indem man in (8) \(\frac{\eta-\alpha}{1+\alpha'\eta}\,e^{\theta i}\) statt \(\eta\) setzt. Speciell also für \(\alpha=1\) und \(\alpha=i\)
\[
\begin{split}
y={}&-\,\frac{i}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta-\frac{1}{\eta}\right)d\log\eta\\
&+\,\frac{i}{2}\int\left(\frac{du'}{d\log\eta'}\right)^2\left(\eta'-\frac{1}{\eta'}\right)d\log\eta'.
\end{split}\tag*{(9)}
\]
\[
\begin{split}
z={}&-\,\frac{1}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta+\frac{1}{\eta}\right)d\log\eta\\
&-\,\frac{1}{2}\int\left(\frac{du'}{d\log\eta'}\right)^2\left(\eta'+\frac{1}{\eta'}\right)d\log\eta'.
\end{split}\tag*{(10)}
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0327}{XVII}{311}\WHead{R}{311}{bei gegebener Begrenzung.}}%
\Folio{R-0327}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0327}{311}}%
\begin{center}10.\end{center}

Die Grösse \(u\) ist als Function von \(\eta\) zu bestimmen, d. h. als einwerthige Function des Ortes in derjenigen Fläche, welche, über die \(\eta\)-Ebene ausgebreitet, die Minimalfläche in den kleinsten Theilen ähnlich abbildet. Daher kommt es vor allen Dingen auf die Unstetigkeiten und Verzweigungen in dieser Abbildung an. Bei der Untersuchung derselben hat man Punkte im Innern der Fläche von Begrenzungspunkten zu unterscheiden.

Handelt es sich um einen Punkt im Innern der Minimalfläche, so lege man in ihn den Anfangspunkt des Coordinatensystems \((x,\ y,\ z)\), die Axe der positiven \(x\) in die positive Normale, folglich die \(yz\)-Ebene tangential. Dann fehlen in der Entwicklung von \(x\) das freie Glied und die in \(y\) und \(z\) multiplicirten Glieder. Durch geeignet gewählte Richtung der \(y\)-Axe und der \(z\)-Axe kann man auch das in \(yz\) multiplicirte Glied verschwinden lassen. Die partielle Differentialgleichung der Minimalfläche reducirt sich unter dieser Voraussetzung für unendlich kleine Werthe von \(y\) und \(z\) auf \(\frac{\partial^2x}{\partial y^2}+\frac{\partial^2x}{\partial z^2}=0\). Das Krümmungsmass ist also negativ, die Haupt-Krümmungsradien sind einander entgegengesetzt gleich. Die Tangentialebene theilt die Fläche in vier Quadranten, wenn die Krümmungshalbmesser nicht \(\infty\) sind. Diese Quadranten liegen abwechselnd über und unter der Tangentialebene. Beginnt die Entwicklung von \(x\) erst mit den Gliedern \(n\)ter Ordnung \((n>2)\), so sind die Krümmungsradien \(\infty\), und die Tangentialebene theilt die Fläche in \(2n\) Sectoren, die abwechselnd über und unter jener Ebene liegen und von den Krümmungslinien halbirt werden. \WMark{(\textsuperscript{2})}

Will man nun \(X\) als Function der complexen Variabeln \(Y\) ansehen, so ergiebt sich in dem Falle der vier Sectoren
\[
\log X=2\log Y+\text{funct. cont.},
\]

\noindent in dem Falle der \(2n\) Sectoren
\[
\log X=n\log Y+\text{f. c.}
\]

\noindent Und da nach (8) und (9) \(\frac{dX}{dY}=\frac{-2\eta}{1-\eta\eta}\) ist, so beginnt die Entwicklung von \(\eta\) im ersten Falle mit der ersten, im zweiten mit der \((n-1)\)ten Potenz von \(Y\). Umgekehrt wird also, wenn \(Y\) als Function von \(\eta\) angesehen werden soll, die Entwicklung im ersten Falle nach ganzen Potenzen von \(\eta\), im zweiten nach ganzen Potenzen von \(\eta^{\frac{1}{n-1}}\) fortschreiten. D. h. die Abbildung auf der \(\eta\)-Ebene hat an der betreffenden Stelle keinen oder einen \((n-2)\)fachen Verzweigungspunkt, je nachdem der erste oder der zweite Fall eintritt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0328}{XVII}{312}\WHead{L}{312}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0328}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0328}{312}}%
Was \(u\) betrifft, so ergiebt sich \(\frac{du}{d\log Y}=\frac{du}{d\log\eta}\,\frac{d\log\eta}{d\log Y}\), also mit Hülfe der Gleichung (9)
\[
\left(\frac{du}{d\log Y}\right)^2=-\,2i\,\frac{dY}{d\eta}\,\frac{\eta^2}{1-\eta^2}\left(\frac{d\eta}{dY}\right)^2\frac{Y^2}{\eta^2}.
\]

\noindent Demnach ist in einem \((n-2)\)fachen Verzweigungspunkte der Abbildung auf der \(\eta\)-Ebene
\[
\log\frac{du}{d\log Y}=\frac{n}{2}\log Y+\text{f. c.}
\]

\noindent oder
\[
\log\frac{du}{dY}=\left(\frac{n}{2}-1\right)\log Y+\text{f. c.}
\]

\begin{center}11.\end{center}

Die weitere Untersuchung soll zunächst auf den Fall beschränkt werden, dass die gegebene Begrenzung aus geraden Linien besteht. Dann lässt sich die Abbildung der Begrenzung auf der \(\eta\)-Ebene wirklich herstellen. Die in irgend welchen Punkten einer geraden Begrenzungslinie errichteten Normalen liegen in parallelen Ebenen, und daher ist die Abbildung auf der Kugel ein Bogen eines grössten Kreises.

Um einen Punkt im Innern einer geraden Begrenzungslinie zu untersuchen, legt man wie vorher in ihn den Anfangspunkt der Coordinaten, die positive \(x\)-Axe in die positive Normale. Dann fällt die ganze Begrenzungslinie in die \(yz\)-Ebene. Der reelle Theil von \(X\) ist demnach in der ganzen Begrenzungslinie \(=0\). Geht man also durch das Innere der Minimalfläche um den Anfangspunkt der Coordinaten herum von einem vorangehenden bis zu einem nachfolgenden Begrenzungspunkte, so muss dabei der Arcus von \(X\) sich ändern um \(n\pi\), ein ganzes Vielfaches von \(\pi\). Der Arcus von \(Y\) ändert sich gleichzeitig um \(\pi\). Man hat also, wie vorher
\begin{align*}
\log X &= \;n\log Y+\text{f. c.}\\
\log\eta &= (n-1)\log Y+\text{f. c.}\\
\log\frac{du}{dY} &= \left(\frac{n}{2}-1\right)\log Y+\text{f. c.}
\end{align*}

\noindent Dem betrachteten Begrenzungspunkte entspricht ein \((n-2)\)facher Verzweigungspunkt in der Abbildung auf der \(\eta\)-Ebene. In dieser Abbildung macht das auf den Punkt folgende Begrenzungsstück mit dem ihm vorhergehenden den Winkel \((n-1)\,\pi\).

\begin{center}12.\end{center}

Bei dem Uebergange von einer Begrenzungslinie zur folgenden hat man zwei Fälle zu unterscheiden. Entweder treffen sie zusammen in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0329}{XVII}{313}\WHead{R}{313}{bei gegebener Begrenzung.}}%
\Folio{R-0329}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0329}{313}}%
einem im Endlichen liegenden Schnittpunkte, oder sie erstrecken sich ins Unendliche.

Im ersten Falle sei \(\alpha\pi\) der im Innern der Minimalfläche liegende Winkel der beiden Begrenzungslinien. Legt man den Anfangspunkt der Coordinaten in den zu untersuchenden Eckpunkt, die positive \(x\)-Axe in die positive Normale, so ist in beiden Begrenzungslinien der reelle Theil von \(X=0\). Beim Uebergange von der ersten Begrenzungslinie zur folgenden ändert sich also der Arcus von \(X\) um \(m\pi\), ein ganzes Vielfaches von \(\pi\), der Arcus von \(Y\) um \(\alpha\pi\). Man hat daher
\begin{gather*}
\frac{\alpha}{m}\,\log X=\log Y+\text{f. c.}\\
\left(1-\frac{\alpha}{m}\right)\log X=\log\eta\;+\text{f. c.}\\
\log\frac{du}{dY}=\left(\frac{m}{2\alpha}-1\right)\log Y+\text{f. c.}
\end{gather*}

Erstreckt sich die Fläche zwischen zwei auf einander folgenden Begrenzungsgeraden ins Unendliche, so lege man die positive \(x\)-Axe in ihre kürzeste Verbindungslinie, parallel der positiven Normalen im Unendlichen. Die Länge der kürzesten Verbindungslinie sei \(A\), und \(\alpha\pi\) der Winkel, welchen die Projection der Minimalfläche in der \(yz\)-Ebene ausfüllt. Dann bleiben die reellen Theile von \(X\) und \(i\log\eta\) im Unendlichen endlich und stetig und nehmen in den begrenzenden Geraden constante Werthe an. Hieraus ergiebt sich (für \(y=\infty, z=\infty\))
\begin{align*}
X &= -\,\frac{Ai}{2\alpha\pi}\log\eta+\text{f. c.}\\
u &= \sqrt{\frac{A}{2\alpha\pi}}\,\log\eta+\text{f. c.}\\
Y &= -\,\frac{Ai}{4\alpha\pi}\;\frac{1}{\eta}+\text{f. c.}\ \WMark{(\textsuperscript{3})}
\end{align*}

Legt man die \(x_1\)-Axe eines Coordinatensystems in eine begrenzende Gerade, die \(x_2\)-Axe eines andern Systems in die zweite begrenzende Gerade u. s. f., so ist in der ersten Linie \(\log\eta_1\), in der zweiten \(\log\eta_2\) u. s. f. rein imaginär, da die Normale zu der betreffenden Axe der \(x_1\), der \(x_2\) u. s. f. senkrecht steht. Es ist also \(i\,\frac{\partial x_1}{\partial\log\eta_1}\) in der ersten Begrenzungslinie reell, \(i\,\frac{\partial x_2}{\partial\log\eta_2}\) in der zweiten u. s. f. Da aber auch für ein beliebiges Coordinatensystem \((x,\ y,\ z)\) immer
\[
\sqrt{i\,\frac{\partial x}{\partial\log\eta}}\,d\log\eta=\sqrt{i\,\frac{\partial x_1}{\partial\log\eta_1}}\,d\log\eta_1=\sqrt{i\,\frac{\partial x_2}{\partial\log\eta_2}}\,d\log\eta_2\Wdots{3}
\]

\noindent ist, so findet sich, dass in jeder geraden Begrenzungslinie%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0330}{XVII}{314}\WHead{L}{314}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0330}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0330}{314}}%
\[
du=\sqrt{i\,\frac{\partial x}{\partial\log\eta}}\,d\log\eta
\]
\noindent entweder reelle oder rein imaginäre Werthe besitzt.

\begin{center}
13.
\end{center}

Die Minimalfläche ist bestimmt, sobald man eine der Grössen \(u\), \(\eta\), \(X\), \(Y\), \(Z\) durch eine der übrigen ausgedrückt hat. Dies gelingt in vielen Fällen. Besondere Beachtung verdienen darunter diejenigen, in welchen \(\dfrac{du}{d\log\eta}\) eine algebraische Function von \(\eta\) ist. Dazu ist nöthig und hinreichend, dass die Abbildung auf der Kugel und ihre symmetrischen und congruenten Fortsetzungen eine geschlossene Fläche bilden, welche die ganze Kugel einfach oder mehrfach bedeckt.

Im Allgemeinen aber wird es schwierig sein, direct eine der Grössen \(u\), \(\eta\), \(X\), \(Y\), \(Z\) durch eine der übrigen auszudrücken. Statt dessen kann man aber auch jede von ihnen als Function einer neuen zweckmässig gewählten unabhängigen Variabeln bestimmen. Wir führen eine solche unabhängige Variable \(t\) ein, dass die Abbildung der Fläche auf der \(t\)-Ebene die halbe unendliche Ebene einfach bedeckt, und zwar diejenige Hälfte, für welche der imaginäre Theil von \(t\) positiv ist. In der That ist es immer möglich, \(t\) als Function von \(u\) (oder von irgend einer der übrigen Grössen \(\eta\), \(X\), \(Y\), \(Z\)) in der Fläche so zu bestimmen, dass der imaginäre Theil in der Begrenzung \(=0\) ist, und dass sie in einem beliebigen Begrenzungspunkte (\(u=b\)) unendlich von der ersten Ordnung wird, d. h.
\[
t=\frac{\text{const.}}{u-b}+\text{f. c.}\qquad(u=b).
\]
\noindent Der Arcus des Factors von \(\dfrac{1}{u-b}\) ist durch die Bedingung bestimmt, dass der imaginäre Theil von \(t\) in der Begrenzung \(=0\), im Innern der Fläche positiv sein soll. Es bleibt also in dem Ausdrucke von \(t\) nur der Modul dieses Factors und eine additive Constante willkürlich.

Es sei \(t=a_1\), \(a_2\), \Wdots{2}, für die Verzweigungspunkte im Innern der Abbildung auf der \(\eta\)-Ebene, \(t=b_1\), \(b_2\), \Wdots{3} für die Verzweigungspunkte in der Begrenzung, die nicht Eckpunkte sind, \(t=c_1\), \(c_2\), \Wdots{3} für die Eckpunkte, \(t=e_1\), \(e_2\), \Wdots{3} für die ins Unendliche sich erstreckenden Sectoren. Wir wollen der Einfachheit wegen voraussetzen, dass die sämmtlichen Grössen \(a\), \(b\), \(c\), \(e\) im endlichen Gebiete der \(t\)-Ebene liegen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0331}{XVII}{315}\WHead{R}{315}{bei gegebener Begrenzung.}}%
\Folio{R-0331}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0331}{315}}%
Dann hat man
\[
\begin{array}{@{}l@{\quad}l@{\qquad}r@{\;}l@{}}
\text{für} & t=a & \log\dfrac{du}{dt} & {}=\left(\dfrac{n}{2}-1\right)\log(t-a)+\text{f. c.},\\[1ex]
\text{„} & t=b & \log\dfrac{du}{dt} & {}=\left(\dfrac{n}{2}-1\right)\log(t-b)+\text{f. c.},\\[1ex]
\text{„} & t=c & \log\dfrac{du}{dt} & {}=\left(\dfrac{m}{2}-1\right)\log(t-c)+\text{f. c.},\\[1ex]
\text{„} & t=e & u & {}=\sqrt{\dfrac{A\alpha}{2\pi}}\log(t-e)+\text{f. c.}
\end{array}
\]

Man kann die Untersuchung auf den Fall \(n=3\), \(m=1\) beschränken, d. h. auf einfache Verzweigungspunkte, und den allgemeinen Fall aus diesem dadurch ableiten, dass man mehrere einfache Verzweigungspunkte zusammenfallen lässt.

Um den Ausdruck für \(\dfrac{du}{dt}\) zu bilden, hat man zu beachten, dass längs der Begrenzung \(dt\) reell, \(du\) entweder reell oder rein imaginär ist. Demnach ist \(\left(\dfrac{du}{dt}\right)^2\) reell, wenn \(t\) reell ist. Diese Function kann man über die Linie der reellen Werthe von \(t\) hinüber stetig fortsetzen, indem man die Bestimmung trifft, dass für conjugirte Werthe \(t\) und \(t'\) der Variabeln auch die Function conjugirte Werthe haben soll. Alsdann ist \(\left(\dfrac{du}{dt}\right)^2\) für die ganze \(t\)-Ebene bestimmt und zeigt sich einwerthig.

Es seien \(a'_1\), \(a'_2\), \Wdots{3} die conjugirten Werthe zu \(a_1\), \(a_2\), \Wdots{3}, und das Product \((t-a_1)(t-a_2)\) \Wdots{3} werde mit \(\varPi(t-a)\) bezeichnet Alsdann ist
\[
u=\text{const.}+\int\sqrt{\frac{\varPi(t-a)\,\varPi(t-a')\,\varPi(t-b)}{\varPi(t-c)}}\,\frac{\text{const.}\,dt}{\varPi(t-e)}\,. \tag*{(11)}
\]

Die Constanten \(a\), \(b\), \(c\) etc. müssen so bestimmt werden, dass für
\[
t=e\quad u=\sqrt{\frac{A\alpha}{2\pi}}\log(t-e)+\text{f. c.}
\]
\noindent wird. Damit \(u\) für alle Werthe von \(t\) ausser \(a\), \(b\), \(c\), \(e\) endlich und stetig bleibe, muss für die Anzahl dieser letztgenannten Werthe eine Relation bestehen. Es muss die Differenz der Anzahl der Eckpunkte und der in der Begrenzung liegenden Verzweigungspunkte um 4 grösser sein als die doppelte Differenz der Anzahl der innern Verzweigungspunkte und der ins Unendliche verlaufenden Sectoren. Setzt man zur Abkürzung
\[
\begin{gathered}
\varPi(t-a)\,\varPi(t-a')\,\varPi(t-b)=\varphi(t),\\
\varPi(t-c)\,\varPi(t-e)^2=\chi(t),
\end{gathered}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0332}{XVII}{316}\WHead{L}{316}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0332}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0332}{316}}%
\noindent d. h.
\[
\frac{du}{dt}=\text{const.}\sqrt{\frac{\varphi(t)}{\chi(t)}}\,,
\]
\noindent so ist die ganze Function \(\varphi(t)\) vom Grade \(\nu-4\), wenn \(\chi(t)\) vom Grade \(\nu\) ist. Hier bedeutet \(\nu\) die Anzahl der Eckpunkte vermehrt um die doppelte Anzahl der ins Unendliche verlaufenden Sectoren.

\begin{center}
14.
\end{center}

Es ist noch \(\eta\) als Function von \(t\) auszudrücken. Direct gelangt man dazu nur in den einfachsten Fällen. Im Allgemeinen ist der folgende Weg einzuschlagen. Es sei \(v\) eine noch näher zu bestimmende Function von \(t\), die als bekannt vorausgesetzt wird. In den Gleichungen (8), (9), (10) kommt es wesentlich an auf \(\dfrac{du}{d\log\eta}\), wofür man auch schreiben kann \(\dfrac{du}{dv}\,\dfrac{dv}{d\log\eta}\cdot\) Der letzte Factor lässt sich ansehen als Product der beiden Factoren
\[
k_1=\sqrt{\frac{dv}{d\eta}},\qquad k_2=\eta\sqrt{\frac{dv}{d\eta}}, \tag*{(12)}
\]
\noindent die der Differentialgleichung erster Ordnung genügen
\[
k_1\,\frac{dk_2}{dv}-k_2\,\frac{dk_1}{dv}=1, \tag*{(13)}
\]
\noindent sowie der Differentialgleichung zweiter Ordnung
\[
\frac{1}{k_1}\,\frac{d^2k_1}{dv^2}=\frac{1}{k_2}\,\frac{d^2k_2}{dv^2}. \tag*{(14)}
\]

Gelingt es also, die eine oder die andere Seite dieser letzten Gleichung als Function von \(t\) auszudrücken, so lässt sich eine homogene lineäre Differentialgleichung zweiter Ordnung herstellen, von welcher \(k_1\) und \(k_2\) particuläre Integrale sind. Es sei \(k\) das vollständige Integral. Wir ersetzen \(\dfrac{d^2k}{dv^2}\) durch das ihm gleichbedeutende
\[
\frac{\dfrac{dv}{dt}\,\dfrac{d^2k}{dt^2}-\dfrac{dk}{dt}\,\dfrac{d^2v}{dt^2}}{\left(\dfrac{dv}{dt}\right)^3}
\]
\noindent und erhalten für \(k\) die Differentialgleichung
\[
\frac{dv}{dt}\,\frac{d^2k}{dt^2}-\frac{d^2v}{dt^2}\,\frac{dk}{dt}-\left(\frac{dv}{dt}\right)^3\left\{\frac{1}{k_1}\,\frac{d^2k_1}{dv^2}\right\}k=0. \tag*{(15)}
\]

Von der Gleichung (15) seien zwei von einander unabhängige particuläre Integrale \(K_1\) und \(K_2\) gefunden, deren Quotient \(K_2:K_1=H\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0333}{XVII}{317}\WHead{R}{317}{bei gegebener Begrenzung.}}%
\Folio{R-0333}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0333}{317}}%
ein von Bögen grösster Kreise begrenztes Abbild der positiven \(t\)-Halbebene auf der Kugelfläche liefert. Dasselbe leistet dann jeder Ausdruck von der Form
\[
\eta=e^{\theta i}\,\frac{H-\alpha}{1+\alpha' H}, \tag*{(16)}
\]
\noindent worin \(\theta\) reell und \(\alpha\), \(\alpha'\) conjugirte complexe Grössen sind.

Die Function \(v\) ist so zu wählen, dass für endliche Werthe von \(t\) die Unstetigkeiten von \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) nicht ausserhalb der Punkte \(a\), \(a'\), \(b\), \(c\), \(e\) liegen.

Setzt man
\[
\frac{dv}{dt}=\frac{1}{\sqrt{\varphi(t)\,\chi(t)}}=\frac{1}{\sqrt{f(t)}}, \tag*{(17)}
\]
\noindent so wird die Function \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) im Endlichen unstetig nur für die Punkte \(a\), \(a'\), \(b\), \(c\), und zwar für jeden unendlich in erster Ordnung. Man erhält nämlich für \(t=c\)
\[
\begin{aligned}
v-v_c&=\frac{2\sqrt{t-c}}{\sqrt{f'(c)}}\\
\eta-\eta_c&=\text{const.}\,(t-c)^\gamma.
\end{aligned}
\]

Folglich:
\[
k_1=\sqrt{\frac{dv}{d\eta}}=\text{const.}\,(v-v_c)^{\frac12-\gamma}
\]
\noindent und hieraus:
\[
\frac{1}{k}\,\frac{d^2k}{dv^2}=\tfrac14\,\frac{(\gamma\gamma-\frac14)\,f'(c)}{t-c}.
\]
\noindent Entsprechende Ausdrücke erhält man für \(t=a\), \(a'\), \(b\), in denen \(c\) resp. durch \(a\), \(a'\), \(b\), und \(\gamma\) durch 2 zu ersetzen ist.

Eine ähnliche Betrachtung lehrt, dass für \(t=e\) die Function \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) stetig bleibt.

Für \(t=\infty\) ergiebt sich
\[
\frac{1}{k}\,\frac{d^2k}{dv^2}=\left(-\frac{\nu}{2}+2\right)\left(\frac{\nu}{2}-1\right)t^{2\nu-6}.
\]
\noindent Demnach lautet der Ausdruck für \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) wie folgt:
\[
\frac{1}{k}\,\frac{d^2k}{dv^2}=\tfrac14\sum\frac{(\gamma\gamma-\frac14)\,f'(g)}{(t-g)}+F(t).
\]
\noindent Die Summe bezieht sich auf alle Punkte \(g=a\), \(a'\), \(b\), \(c\), und bei \(a\), \(a'\), \(b\) ist 2 statt \(\gamma\) zu setzen. \(F(t)\) ist eine ganze Function vom Grade \((2\nu-6)\), in der die ersten beiden Coefficienten sich folgendermassen bestimmen. Man bringe \(dv\) in die Form%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0334}{XVII}{318}\WHead{L}{318}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0334}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0334}{318}}%
\[
dv=\frac{t^{-\nu+4}\,\dfrac{dt}{tt}}{\sqrt{f(t)\,t^{-2\nu+4}}}=t^{-\nu+4}\,dv_1
\]
\noindent oder kürzer \(=\alpha\,dv_1\).

Dann ergiebt sich durch Differentiation
\[
\frac{d^2}{dv^2}\left[\left(\frac{d\eta}{dv}\right)^{-\frac12}\right]=\alpha^{-\frac32}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]+\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\frac{d^2(\alpha^{\frac12})}{dv^2},
\]
\noindent folglich
\[
\left(\frac{d\eta}{dv}\right)^{\frac12}\frac{d^2}{dv^2}\left[\left(\frac{d\eta}{dv}\right)^{-\frac12}\right]=\alpha^{-2}\left(\frac{d\eta}{dv_1}\right)^{\frac12}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]+\alpha^{-\frac12}\frac{d^2(\alpha^{\frac12})}{dv^2},
\]
\noindent oder
\[
\left(\frac{d\eta}{dv_1}\right)^{\frac12}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]=t^{-2\nu+8}\,\frac1k\,\frac{d^2k}{dv^2}-\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2},
\]
\noindent oder
\begin{multline*}
\left(\frac{d\eta}{dv_1}\right)^{\frac12}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]=t^{-2\nu+8}\,\Wsum\tfrac14\,\frac{(\gamma\gamma-\frac14)\,f'(g)}{t-g}\\
+t^{-2\nu+8}\,F(t)-\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}.
\end{multline*}

Die Function auf der linken Seite ist endlich für \(t=\infty\). Folglich hat man rechts in der Entwicklung von \(t^{-2\nu+8}\,F(t)\) und von \(\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}\) die Coefficienten von \(t^2\) und resp. von \(t\) einander gleich zu setzen. Die Entwickelung von \(\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}\) giebt nach einfacher Rechnung
\[
\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}=\tfrac12\left(-\frac{\nu}{2}+2\right)t^{-\nu+5}\,\frac{d\left(t^{-\nu+2}\,f(t)\right)}{dt}.
\]

Hiernach bleiben in \(F(t)\) noch \(2\nu-7\) unbestimmte Coefficienten. Es ist aber wichtig zu bemerken, dass dieselben reell sein müssen Denn wir haben in §. 12 gefunden, dass \(du\) reell oder rein imaginär ist in allen geraden Begrenzungslinien der Minimalfläche und folglich auch an jeder Stelle in der Begrenzung der Abbildungen. Vermöge der Gleichung (17) gilt dasselbe von \(dv\). Daraus lässt sich beweisen, dass für reelle Werthe von \(t\) die Function \(\frac1k\,\frac{d^2k}{dv^2}\) nothwendigerweise reelle Werthe besitzt.

Um diesen Beweis zu führen, betrachten wir die Abbildung auf der Kugel vom Radius 1 und nehmen irgend einen Theil der Begrenzung, also den Bogen eines gewissen grössten Kreises. Im Pole dieses grössten Kreises legen wir die Tangential-Ebene an und bezeichnen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0335}{XVII}{319}\WHead{R}{319}{bei gegebener Begrenzung.}}%
\Folio{R-0335}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0335}{319}}%
sie als die Ebene der \(\eta_1\). Dann lassen sich die constanten Grössen \(\alpha_1\), \(\alpha_1'\), \(\theta_1\) so bestimmen, dass
\[
\eta_1=e^{\theta_1 i}\,\frac{H-\alpha_1}{1+\alpha_1'\,H}
\]
\noindent ist, und wir erhalten zwei Functionen \(k_1'=\sqrt{\frac{dv}{d\eta_1}}\) und \(k_2'=\eta_1\sqrt{\frac{dv}{d\eta_1}}\), die particuläre Integrale der Differentialgleichung (15) sind. Folglich haben wir
\[
\frac1k\,\frac{d^2k}{dv^2}=\frac{1}{k_1}\Sic{59}\,\frac{d^2k_1'}{dv^2}.
\]

Der eben betrachtete Theil der Begrenzung bildet sich in der \(\eta_1\)-Ebene ab durch die Gleichung
\[
\eta_1=e^{\varphi_1 i},
\]
\noindent und wenn man dies in \(k_1'\) einführt, so erkennt man leicht, dass in dem fraglichen Begrenzungstheile \(\frac{1}{k_1'}\,\frac{d^2k_1'}{dv^2}\) reell ausfällt. Folglich gilt dasselbe von \(\frac1k\,\frac{d^2k}{dv^2}\), und da diese Betrachtung für jedes einzelne Begrenzungsstück angestellt werden kann, so ist \(\frac1k\,\frac{d^2k}{dv^2}\) reell in der ganzen Begrenzung.

Nun fällt aber bei einem reellen oder rein imaginären \(dv\) die Function \(\frac{1}{k_1'}\,\frac{d^2k_1'}{dv^2}\) auch dann reell aus, wenn man allgemeiner
\[
\eta_1=\varrho_1\,e^{\varphi_1 i}
\]
\noindent setzt und den Modul \(\varrho_1\) constant nimmt. Damit also die Axe der reellen \(t\) sich auf der Kugel vom Radius 1 wirklich in Bögen \textls{grösster} Kreise abbilde, muss für jeden Begrenzungstheil \(\varrho_1=1\) sein. Dies liefert ebenso viele Bedingungsgleichungen, als einzelne Begrenzungslinien gegeben sind.

Bei dieser Untersuchung ist, wie schon im vorigen Paragraphen, vorausgesetzt, dass die Werthe \(a\), \(b\), \(c\), \(e\) sämmtlich endlich seien. Trifft dies nicht zu, so bedarf die Betrachtung einer geringen Modification.

{\small \textls{Anmerkung.} Die Aufgabe ist hiermit vollständig formulirt. Im einzelnen Falle kommt es nur darauf an, die Differentialgleichung (15) wirklich aufzustellen und zu integriren. Uebrigens ist es nicht unwichtig, zu bemerken, dass die Anzahl der in der Lösung auftretenden willkürlichen reellen Constanten ebenso gross ist wie die Anzahl der Bedingungsgleichungen, welche vermöge der Natur der Aufgabe und vermöge der Daten des Problems erfüllt sein müssen. Wir bezeichnen die Anzahl der Punkte \(a\), \(b\), \(c\), \(e\) resp. mit \(A\), \(B\), \(C\), \(E\) und beachten, dass \(2A+B+4=C+2E=\nu\) ist. In der Differentialgleichung (15) treten \(2A+B+4C+5E-10\) willkürliche reelle Constanten auf, nämlich: die\par}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0336}{XVII}{320}\WHead{L}{320}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0336}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0336}{320}}%
{\small\noindent Winkel \(\gamma\), deren Anzahl \(C\) ist; die \(2\nu-7\) Constanten der Function \(F(t)\); die reellen Grössen \(b\), \(c\), \(e\), von denen man dreien beliebige Werthe geben kann, indem man für \(t\) eine lineare Substitution mit reellen Coefficienten macht; die reellen und imaginären Theile der Grössen \(a\). Zu diesen willkürlichen Constanten kommen bei der Integration noch 10 hinzu, nämlich, wenn \(\eta=\frac{\alpha k_1+\beta k_2}{\gamma k_1+\delta k_2}\) ist, die drei complexen Verhältnisse \(\alpha:\beta:\gamma:\delta\), die für 6 reelle Constanten zu zählen sind, ein (reeller oder rein imaginärer) Factor von \(du\), und je eine additive reelle Constante in den Ausdrücken für \(x\), \(y\), \(z\). Diese Constanten müssen aber noch Bedingungsgleichungen unterworfen werden, die erfüllt sein müssen, wenn unsere Formeln wirklich eine Minimalfläche darstellen sollen. Von diesen Bedingungsgleichungen sind \(2A+B\) den Punkten \(a\), \(a'\), \(b\) entsprechend, die aussagen, dass in den in der Umgebung dieser Punkte gültigen Entwicklungen der Lösungen der Differentialgleichung (15) keine Logarithmen auftreten (vergl. Anmerkung (4)), und \(C+E\), die besagen, dass die zwischen den einzelnen Punkten \(c\), \(e\) gelegenen Stücke der Axe der reellen \(t\) sich auf der Kugel mit dem Radius 1 in \(C+E\) Bögen grösster Kreise abbilden. Sonach ist die Anzahl der in der Lösung übrig bleibenden unbestimmten Constanten \(3C+4E\).

Die Daten des Problems bestehen in den Coordinaten der Eckpunkte, und in den Winkeln, die die Richtungen der ins Unendliche verlaufenden Begrenzungslinien festlegen. Diese Daten sprechen sich in \(3C+4E\) Gleichungen aus, zu deren Erfüllung man eine ebenso grosse Zahl verfügbarer Constanten hat. \WMark{(\textsuperscript{4})}\par}

\begin{center}
\textls{Beispiele.}

15.
\end{center}

Die Begrenzung bestehe aus zwei unendlichen geraden Linien, die nicht in einer Ebene liegen. Ihre kürzeste Verbindungslinie habe die Länge \(A\), und es sei \(\alpha\pi\) der Winkel, welchen die Projection der Fläche auf der rechtwinklig gegen jene Verbindungslinie gelegten Ebene ausfüllt.

Nimmt man die kürzeste Verbindungslinie zur \(x\)-Axe, so hat in jeder der beiden Begrenzungsgeraden \(x\) einen constanten Werth. Ebenso ist \(\varphi\) in jeder der beiden Begrenzungsgeraden constant. In unendlicher Entfernung ist die positive Normale für den einen Sector parallel der positiven, für den andern Sector parallel der negativen \(x\)-Axe. Die Begrenzung bildet sich auf der Kugel in zwei grössten Kreisen ab, die durch die Pole \(\eta=0\) und \(\eta=\infty\) gehen und den Winkel \(\alpha\pi\) einschliessen.

Hiernach hat man
\[
\begin{aligned}
X&=-\frac{iA}{2\,\alpha\pi}\log\,\eta\\
s&=-\frac{iA}{2\,\alpha\pi}\left(\eta-\frac{1}{\eta'}\right)\\
s'&=-\frac{iA}{2\,\alpha\pi}\left(\frac{1}{\eta}-\eta'\right),
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0337}{XVII}{321}\WHead{R}{321}{bei gegebener Begrenzung.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{21}}%
\Folio{R-0337}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0337}{321}}%
\noindent folglich
\[
\begin{aligned}
x&=-\,i\,\frac{A}{2\,\alpha\pi}\log\left(\frac{\eta}{\eta'}\right)\\
&=-\,i\,\frac{A}{2\,\alpha\pi}\log\left(-\frac{s}{s'}\right),
\end{aligned}\tag*{(\textit{a})}
\]
\noindent worin man die Gleichung der Schraubenfläche erkennt.

\begin{center}
16.
\end{center}

Die Begrenzung bestehe aus drei geraden Linien, von denen zwei sich schneiden und die dritte zur Ebene der beiden ersten parallel läuft.

Legt man den Anfangspunkt der Coordinaten in den Schnittpunkt der beiden ersten Geraden, die positive \(x\)-Axe in die negative Normale, so bildet jener Schnittpunkt auf der Kugel sich ab im Punkte \(\eta=\infty\). Die Abbildung der beiden ersten Geraden sind grösste Halbkreise, die von \(\eta=\infty\) bis \(\eta=0\) laufen. Ihr Winkel sei \(\alpha\pi\). Die Abbildung der dritten Linie ist der Bogen eines grössten Kreises, der von \(\eta=0\) ausgeht, an einer gewissen Stelle umkehrt und in sich selbst bis zum Punkte \(\eta=0\) zurückläuft. Dieser Bogen bilde mit den beiden ersten grössten Halbkreisen die Winkel \(-\,\beta\pi\) und \(\gamma\pi\), so dass \(\beta\) und \(\gamma\) absolute Zahlen sind und \(\beta+\gamma=\alpha\) sich ergiebt. Um die Abbildung auf der halben \(t\)-Ebene zu erhalten, setzen wir fest, dass \(t=\infty\) sein soll für \(\eta=\infty\), dass dem unendlichen Sector zwischen der ersten und dritten Linie \(t=b\), dem unendlichen Sector zwischen der zweiten und dritten Linie \(t=c\), dem Umkehrpunkte der Normalen auf der dritten Linie \(t=a\) entsprechen soll. Dabei sind \(a\), \(b\), \(c\) reell und \(c>a>b\). Diesen Bestimmungen entspricht \(\eta=(t-b)^{\beta}\,(t-c)^{\gamma}\). Der Werth \(a\) hängt von \(b\) und \(c\) ab. Man hat nämlich
\[
\frac{d\log\eta}{dt}=\frac{\beta\,(t-c)+\gamma\,(t-b)}{(t-b)\,(t-c)}
\]
\noindent und dieses muss für den Umkehrpunkt \(=0\) sein, also \(a=\frac{c\beta+b\gamma}{\beta+\gamma}\). Man hat weiter nach Art. 12 und 13
\[
du=\sqrt{\frac{A\,(c-b)\,(\beta+\gamma)}{2\,\pi}}\;\frac{(t-a)^{\frac12}\,dt}{(t-b)\,(t-c)},
\]
\noindent oder wenn man \(c-b=\frac{2\,\pi}{A}\) annimmt
\[
\begin{gathered}
du=\sqrt{\beta+\gamma}\;\frac{(t-a)^{\frac12}\,dt}{(t-b)\,(t-c)},\\
\frac{du}{d\log\eta}=\frac{1}{\sqrt{(\beta+\gamma)\,(t-a)}},\\
\left(\frac{du}{d\log\eta}\right)^2 d\log\eta=\frac{dt}{(t-b)\,(t-c)}.
\end{gathered}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0338}{XVII}{322}\WHead{L}{322}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0338}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0338}{322}}%
\noindent Folglich
\begin{align*}
x &= -\,i\int\frac{dt}{(t-b)\,(t-c)}+i\int\frac{dt'}{(t'-b)\,(t'-c)},\\
y &= -\,\frac{i}{2}\int\frac{(t-b)^{\beta}\,(t-c)^{\gamma}-(t-b)^{-\beta}\,(t-c)^{-\gamma}}{(t-b)\,(t-c)}\,dt\\
&\qquad +\frac{i}{2}\int\frac{(t'-b)^{\beta}\,(t'-c)^{\gamma}-(t'-c)^{-\beta}\,(t'-c)^{-\gamma}}{(t'-b)\,(t'-c)}\Sic{60}\,dt', \tag*{(\textit{b})}\\
z &= -\,\tfrac{1}{2}\int\frac{(t-b)^{\beta}\,(t-c)^{\gamma}+(t-b)^{-\beta}\,(t-c)^{-\gamma}}{(t-b)\,(t-c)}\,dt\\
&\qquad -\tfrac{1}{2}\int\frac{(t'-b)^{\beta}\,(t'-c)^{\gamma}+(t'-b)^{-\beta}\,(t'-c)^{-\gamma}}{(t'-b)\,(t'-c)}\,dt'.
\end{align*}

\begin{center}
17.
\end{center}

Die Begrenzung bestehe aus drei einander kreuzenden geraden Linien, deren kürzeste Abstände \(A\), \(B\), \(C\) sein mögen. Zwischen je zwei begrenzenden Linien erstreckt sich die Fläche ins Unendliche. Es seien \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) die Winkel der Richtungen, in welchen die Grenzlinien des ersten, des zweiten, des dritten Sectors ins Unendliche verlaufen. Setzt man fest, dass für die drei Sectoren der Minimalfläche im Unendlichen die Grösse \(t\) resp.\ \(=0\), \(\infty\), \(1\) sein soll, so erhält man
\[
\frac{du}{dt}=\frac{\sqrt{\varphi(t)}}{t(1-t)}.
\]

\(\varphi(t)\) ist eine ganze Function zweiten Grades. Ihre Coefficienten bestimmen sich daraus, dass
\begin{flalign*}
&\text{für }t=0 & \frac{du}{d\log t} &= \sqrt{\frac{A\alpha}{2\pi}} &&\\
&\text{für }t=\infty & \frac{du}{d\log t} &= \sqrt{\frac{B\beta}{2\pi}} &&\\
&\text{für }t=1 & \frac{du}{d\log(1-t)} &= \sqrt{\frac{C\gamma}{2\pi}} &&
\end{flalign*}
\noindent sein muss.

Danach ergiebt sich
\[
\varphi(t)=\frac{A\alpha}{2\pi}(1-t)+\frac{C\gamma}{2\pi}\,t-\frac{B\beta}{2\pi}\,t(1-t).
\]

Je nachdem die Wurzeln der Gleichung \(\varphi(t)=0\) imaginär oder reell sind, hat die Abbildung auf der Kugel einen Verzweigungspunkt im Innern oder zwei Umkehrpunkte der Normalen auf der Begrenzung.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0339}{XVII}{323}\WHead{R}{323}{bei gegebener Begrenzung.}\WSig{}{21*}}%
\Folio{R-0339}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0339}{323}}%
Die Functionen \(k_1=\sqrt{\frac{dv}{d\eta}}\) und \(k_2=\eta\sqrt{\frac{dv}{d\eta}}\) werden nur für die drei Sectoren unstetig, wenn man \(\frac{dv}{d\eta}\Sic{61}=\varphi(t)\) nimmt. Und zwar ist die Unstetigkeit von \(k_1\) der Art, dass
\begin{flalign*}
&\text{für }t=0 & t^{-\frac{1}{2}+\frac{\alpha}{2}}\,k_1&, &&\\
&\text{für }t=\infty & t^{-\frac{3}{2}-\frac{\beta}{2}}\,k_1&, &&\\
&\text{für }t=1 & (1-t)^{-\frac{1}{2}+\frac{\gamma}{2}}\,k_1& &&
\end{flalign*}
\noindent einändrig und verschieden von 0 und \(\infty\) wird. \(k_1\) und \(k_2\) sind particuläre Integrale einer homogenen lineären Differentialgleichung zweiter Ordnung, die sich ergiebt, wenn man \(\frac{1}{k}\,\frac{d^2k}{dv^2}\) aus seinen Unstetigkeiten als Function von \(t\) darstellt und \(t\) statt \(v\) als unabhängige Variable in \(\frac{d^2k}{dv^2}\) einführt. Hat man das particuläre Integral \(k_1\) gefunden, so ergiebt sich \(k_2\) aus der Differentialgleichung erster Ordnung
\[
k_1\,\frac{dk_2}{dt}-k_2\,\frac{dk_1}{dt}=\varphi(t). \tag*{(\textit{c})}
\]

Das vollständige Integral der homogenen lineären Differentialgleichung zweiter Ordnung werde mit
\[
k=Q\left\{\begin{matrix}
\frac{1}{2}-\frac{\alpha}{2} & -\frac{3}{2}-\frac{\beta}{2} & \frac{1}{2}-\frac{\gamma}{2}\\[1ex]
\frac{1}{2}+\frac{\alpha}{2} & -\frac{3}{2}+\frac{\beta}{2} & \frac{1}{2}+\frac{\gamma}{2}
\end{matrix}\;t\right\} \tag*{(\textit{d})}
\]
\noindent bezeichnet. Diese Function genügt wesentlich denselben Bedingungen, die in der Abhandlung über die \textls{Gauss}'sche Reihe \(F(\alpha,\beta,\gamma,x)\) als Definition der \(P\)-Function ausgesprochen sind\WMark{*)}\PrintNote{R-0339-1}{323}{\WMark{*)}\, Beiträge zur Theorie der durch die \textls{Gauss}'sche Reihe \(F(\alpha,\beta,\gamma,x)\) darstellbaren Functionen. (S.~67 dieser Sammlung.)}. Sie weicht von der \(P\)-Function darin ab, dass die Summe der Exponenten \(-1\) ist, nicht \(+1\) wie bei \(P\).

Man kann die Function Q mit Hülfe einer Function \(P\) und ihrer ersten Derivirten ausdrücken. Zunächst ist nämlich
\[
k=t^{\frac{1}{2}-\frac{\alpha}{2}}(1-t)^{\frac{1}{2}-\frac{\gamma}{2}}\,Q\left\{\begin{matrix}
0 & \frac{-\alpha-\beta-\gamma-1}{2} & 0\\[1ex]
\alpha & \frac{-\alpha+\beta-\gamma-1}{2} & \gamma
\end{matrix}\;t\right\}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0340}{XVII}{324}\WHead{L}{324}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0340}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0340}{324}}%
\noindent Setzt man nun
\[
\sigma=P\left\{\begin{matrix}
0 & \frac{-\alpha-\beta-\gamma+1}{2} & 0\\[1ex]
\alpha & \frac{-\alpha+\beta-\gamma+1}{2} & \gamma
\end{matrix}\;t\right\},
\]
\noindent so lassen sich die Constanten \(a\), \(b\), \(c\) so bestimmen, dass
\[
k=t^{\frac{1}{2}-\frac{\alpha}{2}}(1-t)^{\frac{1}{2}-\frac{\gamma}{2}}\Bigl((a+bt)\,\sigma+ct\,(1-t)\,\frac{d\sigma}{dt}\Bigr) \tag*{(\textit{e})}
\]
\noindent wird. In der That hat man nur diesen Ausdruck in die Differentialgleichung (\textit{c}) einzusetzen und die Differentialgleichung zweiter Ordnung für \(\sigma\) zu beachten, um zu der Gleichung zu gelangen
\begin{gather*}
\varphi(t)=t^{1-\alpha}(1-t)^{1-\gamma}\Bigl(\sigma_1\,\frac{d\sigma_2}{dt}-\sigma_2\,\frac{d\sigma_1}{dt}\Bigr)F(t),\\
F(t)=a(a+c\alpha)(1-t)+(a+b)(a+b-c\gamma)t\\
-t(1-t)\Bigl(b-\frac{\alpha+\beta+\gamma-1}{2}\,c\Bigr)\Bigl(b-\frac{\alpha-\beta+\gamma-1}{2}\,c\Bigr).
\end{gather*}
\noindent Vermöge der Eigenschaften der Function \(\sigma\) kann man setzen
\[
t^{1-\alpha}(1-t)^{1-\gamma}\Bigl(\sigma_1\,\frac{d\sigma_2}{dt}-\sigma_2\,\frac{d\sigma_1}{dt}\Bigr)=1,
\]
\noindent und folglich muss \(F(t)=\varphi(t)\) sein. Hieraus ergeben sich drei Bedingungsgleichungen für \(a\), \(b\), \(c\), die eine sehr einfache Form annehmen, wenn man
\[
a+\frac{\alpha}{2}\,c=p,\quad b-\frac{\alpha+\gamma-1}{2}\,c=q,\quad a+b-\frac{\gamma}{2}\,c=-r
\]
\noindent setzt. Die Bedingungsgleichungen lauten dann
\begin{align*}
pp-\alpha\alpha(p+q+r)^2&=\frac{A\alpha}{2\pi},\\
qq-\beta\beta(p+q+r)^2&=\frac{B\beta}{2\pi},\\
rr-\gamma\gamma(p+q+r)^2&=\frac{C\gamma}{2\pi}.
\end{align*}

Mit Hülfe der Function
\[
\lambda=P\left\{\begin{matrix}
-\frac{\alpha}{2} & -\frac{\beta}{2} & \frac{1}{2}-\frac{\gamma}{2}\\[1ex]
\frac{\alpha}{2} & \frac{\beta}{2} & \frac{1}{2}+\frac{\gamma}{2}
\end{matrix}\;t\right\},
\]
\noindent deren Zweige \(\lambda_1\) und \(\lambda_2\) der Differentialgleichung genügen
\[
\lambda_1\,\frac{d\lambda_2}{d\log t}-\lambda_2\,\frac{d\lambda_1}{d\log t}=1,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0341}{XVII}{325}\WHead{R}{325}{bei gegebener Begrenzung.}}%
\Folio{R-0341}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0341}{325}}%
\noindent kann man \(k\) noch einfacher ausdrücken, nämlich
\[
k=t^{\frac{1}{2}}\Bigl((p+qt)\,\lambda+ct\,(1-t)\,\frac{d\lambda}{dt}\Bigr). \tag*{(\textit{f})}
\]

Es würde nicht schwer sein, die einzelnen Zweige der Function \(k\) in der Form von bestimmten Integralen herzustellen. Der Weg dazu ist in Art.~7 der Abhandlung über die Function \(P\) vorgezeichnet.

In dem besondern Falle, dass die drei begrenzenden geraden Linien den Coordinatenaxen parallel laufen, ist \(\alpha=\beta=\gamma=\frac{1}{2}\). Dann erhält man
\[
\lambda=P\left(\begin{matrix}
-\frac{1}{4} & -\frac{1}{4} & \frac{1}{4}\\
\frac{1}{4} & \frac{1}{4} & \frac{3}{4}
\end{matrix}\;t\right)=\left(\frac{t-1}{t}\right)^{\frac{1}{4}}P\left(\begin{matrix}
0 & -\frac{1}{4} & 0\\
\frac{1}{2} & \frac{1}{4} & \frac{1}{2}
\end{matrix}\;t\right).
\]
\noindent Der Zweig \(\lambda_1\) dieser Function ist
\[
=\left(\frac{t-1}{t}\right)^{\frac{1}{4}}\sqrt{t^{\frac{1}{2}}+(t-1)^{\frac{1}{2}}}\;\text{const.},
\]
\noindent und daraus ergiebt sich
\begin{gather*}
k_1=\sqrt{2}\,t^{\frac{1}{4}}(t-1)^{\frac{1}{4}}\sqrt{t^{\frac{1}{2}}+(t-1)^{\frac{1}{2}}}\,\Bigl\{p+qt-\frac{c}{4}-\frac{c}{4}\sqrt{t(t-1)}\Bigr\},\\
k_2=-\sqrt{2}\,t^{\frac{1}{4}}(t-1)^{\frac{1}{4}}\sqrt{t^{\frac{1}{2}}-(t-1)^{\frac{1}{2}}}\,\Bigl\{p+qt-\frac{c}{4}+\frac{c}{4}\sqrt{t(t-1)}\Bigr\}.
\end{gather*}
\noindent Mit Hülfe dieser beiden Functionen lassen sich \(dX\), \(dY\), \(dZ\) folgendermassen ausdrücken
\begin{align*}
dX&=-\,ik_1k_2\,\frac{dt}{t^2(1-t)^2},\\
dY&=-\,\frac{i}{2}\,(k_2^2-k_1^2)\,\frac{dt}{t^2(1-t)^2},\\
dZ&=-\,\frac{1}{2}\,(k_2^2+k_1^2)\,\frac{dt}{t^2(1-t)^2}.
\end{align*}
\begin{align*}
iX&=(p+q-r)^2\sqrt{\frac{t}{t-1}}+(-p+q+r)^2\sqrt{\frac{t-1}{t}}\\
&\qquad+\tfrac{1}{2}(p+3q+r)(p-q+r)\log\frac{t^{\frac{1}{2}}+(t-1)^{\frac{1}{2}}}{t^{\frac{1}{2}}-(t-1)^{\frac{1}{2}}},\\
iY&=-(p-q+r)^2\,t^{\frac{1}{2}}-(-p+q+r)^2\,t^{-\frac{1}{2}} \tag*{(\textit{g})}\\
&\qquad-\tfrac{1}{2}(p+q+3r)(p+q-r)\log\frac{1+t^{\frac{1}{2}}}{1-t^{\frac{1}{2}}},\\
iZ&=(p-q+r)^2(1-t)^{\frac{1}{2}}+(p+q-r)^2(1-t)^{-\frac{1}{2}}\\
&\qquad+\tfrac{1}{2}(3p+q+r)(-p+q+r)\log\frac{1+\sqrt{1-t}}{1-\sqrt{1-t}}.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0342}{XVII}{326}\WHead{L}{326}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0342}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0342}{326}}%
Wenn \(p, q, r\) reell sind, so geben die doppelten Coefficienten von \(i\) in den drei Grössen rechts die rechtwinkligen Coordinaten eines Punktes der Fläche.

\begin{center}
18.
\end{center}

Die Begrenzung bestehe aus vier sich schneidenden geraden Linien, die man erhält, wenn von den Kanten eines beliebigen Tetraeders zwei nicht zusammenstossende weggelassen werden. Die Abbildung auf der Kugeloberfläche ist ein sphärisches Viereck, dessen Winkel \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\), \(\delta\pi\) sein mögen. Es ergiebt sich
\[
du = \frac{C\,dt}{\sqrt{(t-a)(t-b)(t-c)(t-d)}} = \frac{C\,dt}{\sqrt{\Delta(t)}},
\]
\noindent wenn die reellen Werthe \(t = a, b, c, d\) die Punkte der \(t\)-Ebene bezeichnen, in welchen sich die Eckpunkte des Vierecks abbilden.

Soll die in §. 14 entwickelte Methode zur Bestimmung von \(\eta\) angewandt werden, so hat man hier speciell \(\varphi(t) = 1\), \(\chi(t) = \Delta(t)\), folglich \(v = \frac{u}{C}\) und
\[
k_1 = \sqrt{\frac{dv}{d\eta}}, \quad k_2 = \eta\sqrt{\frac{dv}{d\eta}}.
\]
\noindent Die Functionen \(k_1\) und \(k_2\) genügen der Differentialgleichung
\[
k_1\frac{dk_2}{dv} - k_2\frac{dk_1}{dv} = 1
\]
\noindent und sind particuläre Integrale der Differentialgleichung zweiter Ordnung
\[
\begin{aligned}
\frac{4}{k}\frac{d^2k}{dv^2} &= \frac{(\alpha\alpha - \frac{1}{4})\Delta'(a)}{t-a} + \frac{(\beta\beta - \frac{1}{4})\Delta'(b)}{t-b}\\
&\quad + \frac{(\gamma\gamma - \frac{1}{4})\Delta'(c)}{t-c} + \frac{(\delta\delta - \frac{1}{4})\Delta'(d)}{t-d} + h.
\end{aligned}
\]
\noindent Die Function \(F(t)\) des §. 14 ist hier vom zweiten Grade, aber die Coefficienten von \(t^2\) und von \(t\) sind gleich Null, also \(h\) eine Constante. In der letzten Gleichung hat man auf der linken Seite \(t\) als unabhängige Variable einzuführen und erhält
\begin{gather*}
\frac{4}{k}\left(\Delta(t)\frac{d^2k}{dt^2} + \frac{1}{2}\Delta'(t)\frac{dk}{dt}\right) \tag*{(\textit{h})}\\
= \frac{(\alpha\alpha - \frac{1}{4})\Delta'(a)}{t-a} + \frac{(\beta\beta - \frac{1}{4})\Delta'(b)}{t-b} + \frac{(\gamma\gamma - \frac{1}{4})\Delta'(c)}{t-c} + \frac{(\delta\delta - \frac{1}{4})\Delta'(d)}{t-d} + h
\end{gather*}
\noindent als die Differentialgleichung zweiter Ordnung, welcher \(k\) Genüge leisten muss.

Sind \(x\), \(y\), \(z\) als Functionen von \(t\) wirklich ausgedrückt, so treten in der Lösung noch 16 unbestimmte reelle Constanten auf, nämlich die vier Grössen \(a\), \(b\), \(c\), \(d\), von denen wie oben drei beliebig angenommen werden können, die vier Grössen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), die Grösse \(h\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0343}{XVII}{327}\WHead{R}{327}{bei gegebener Begrenzung.}}%
\Folio{R-0343}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0343}{327}}%
ferner 6 reelle Constanten in dem Ausdrucke für \(\eta\), ein constanter Factor in \(du\) und je eine additive Constante in \(x\), \(y\), \(z\). Zur Bestimmung dieser 16 Grössen sind 16 Bedingungsgleichungen vorhanden, nämlich 4 Gleichungen, welche ausdrücken, dass die vier Begrenzungslinien in der Ebene der \(\eta\) sich auf der Kugel in grössten Kreisen abbilden, und 12 Gleichungen, welche aussagen, dass \(x\), \(y\), \(z\) in den 4 Eckpunkten gegebene Werthe haben.

In dem speciellen Falle eines regulären Tetraeders ist die Abbildung auf der Kugel ein regelmässiges Viereck, in welchem jeder Winkel \(= \frac{2}{3}\pi\). Die Diagonalen halbiren sich und stehen rechtwinklig auf einander. Die den Eckpunkten diametral gegenüberliegenden Punkte der Kugeloberfläche sind die Ecken eines congruenten Vierecks. Zwischen beiden liegen vier dem ursprünglichen ebenfalls congruente Vierecke, die je zwei Eckpunkte mit dem ursprünglichen, zwei mit dem gegenüberliegenden gemein haben. Diese sechs Vierecke füllen die Kugeloberfläche einfach aus. Es wird also \(\frac{du}{d\log\eta}\) eine algebraische Function von \(\eta\) sein.

Man kann die gesuchte Minimalfläche über ihre ursprüngliche Begrenzung dadurch stetig fortsetzen, dass man sie um jede ihrer Grenzlinien als Drehungsaxe um \(180^0\) dreht. Längs einer solchen Grenzlinie haben dann die ursprüngliche Fläche und die Fortsetzung gemeinschaftliche Normalen. Wiederholt man die Construction an den neuen Flächentheilen, so lässt sich die ursprüngliche Fläche beliebig weit fortsetzen. Welche Fortsetzung man aber auch betrachte, immer bildet sie sich auf der Kugel in einem der sechs congruenten Vierecke ab. Und zwar haben die Abbildungen von zwei Flächentheilen eine Seite gemein oder sie liegen einander gegenüber, je nachdem die Flächentheile selbst in einer Grenzlinie an einander stossen oder an gegenüberliegenden Grenzlinien eines mittleren Flächentheils gelegen sind. In dem letzteren Falle können die betreffenden Flächentheile durch parallele Verschiebung zur Deckung gebracht werden. Daher muss \(\left(\frac{du}{d\log\eta}\right)^2\) unverändert bleiben, wenn \(\eta\) mit \(-\frac{1}{\eta}\) vertauscht wird.

Legt man den Pol \((\eta = 0)\) in den Mittelpunkt eines Vierecks, den Anfangsmeridian durch die Mitte einer Seite, so ist für die Eckpunkte dieses Vierecks
\[
\eta = \mathrm{tg}\,\frac{c}{2}\,e^{\pm\frac{\pi i}{4}}, \quad \mathrm{tg}\,\frac{c}{2}\,c^{\pm\frac{3\pi i}{4}}\Sic{62}
\]
\noindent und
\[
\mathrm{tg}\,\frac{c}{2} = \frac{\sqrt{3}-1}{\sqrt{2}}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0344}{XVII}{328}\WHead{L}{328}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0344}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0344}{328}}%
\noindent Punkte, denen entgegengesetzte Werthe von \(\eta\) angehören, haben dieselbe \(x\)-Coordinate. Es muss also \(\left(\frac{du}{d\log\eta}\right)^2\) bei der Vertauschung von \(\eta\) mit \(-\eta\) unverändert bleiben. Hiernach erhält man
\[
\left(\frac{du}{d\log\eta}\right)^2 = \frac{C_1}{\sqrt{\eta^4 + \eta^{-4} + 14}}.
\]

Die Constante \(C_1\) muss reell sein, damit \(du^2\) in der Begrenzung reelle Werthe besitze.

Zu demselben Resultate gelangt man auf dem folgenden Wege. Die Substitution
\[
\left\{\frac{\eta^2 + \eta^{-2} - 2\sqrt{3}\,i}{\eta^2 + \eta^{-2} + 2\sqrt{3}\,i}\right\}^3 = \left(\frac{t^2-1}{t^2+1}\right)^2
\]
\noindent liefert auf der \(t\)-Ebene eine Abbildung, die von einer geschlossenen überall stetig gekrümmten Linie begrenzt wird. Die Rechnung zeigt, dass \(d\log t\) in der Begrenzung rein imaginär ist. Folglich ist die Abbildung der Begrenzung in der \(t\)-Ebene ein Kreis um den Mittelpunkt \(t = 0\). Der Radius dieses Kreises ist \(= 1\). Den Eckpunkten
\[
\eta = \pm\,\mathrm{tg}\,\frac{c}{2}\,e^{\frac{\pi i}{4}}
\]
\noindent entspricht \(t = \pm 1\), den Eckpunkten
\[
\eta = \pm\,\mathrm{tg}\,\frac{c}{2}\,e^{\frac{-\pi i}{4}}
\]
\noindent entspricht \(t = \pm i\). Geht man an irgend einer dieser vier Stellen durch das Innere der Minimalfläche von einer Grenzlinie zur folgenden, so ändert sich dabei der Arcus von \(dt\) um \(\pi\). Daher kann man, wie in §. 13, auch hier setzen
\[
\frac{du}{dt} = \frac{C_2}{\sqrt{(t^2-1)(t^2+1)}},
\]
\noindent und es muss \(C_2^2\) rein imaginär sein, damit \(du^2\) in der Begrenzung reell ausfalle. Es findet sich \(C_1 = 3\sqrt{3}\,C_2^2\,i\).

Dieser Ausdruck stimmt mit dem vorher aufgestellten für \(\left(\frac{du}{d\log\eta}\right)^2\)\Sic{63} Zur weitern Vereinfachung nehme man
\[
\left(\frac{t^2-1}{t^2+1}\right)^2 = \omega^3, \quad \eta^2 + \eta^{-2} = 2\lambda
\]
\noindent und beachte, dass
\[
\left(\frac{du}{d\log\eta}\right)^2 d\log\eta = \left(\frac{du}{d\lambda}\right)^2\frac{d\lambda}{d\log\eta}\,d\lambda.
\]
\noindent Dann ergiebt eine sehr einfache Rechnung%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0345}{XVII}{329}\WHead{R}{329}{bei gegebener Begrenzung.}}%
\Folio{R-0345}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0345}{329}}%
\begin{align*}
X &= -i\int\left(\frac{du}{d\log\eta}\right)^2 d\log\eta = C\int\frac{d\omega}{\sqrt{\omega(1-\varrho\omega)(1-\varrho^2\omega)}},\\
Y &= -\frac{i}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta - \frac{1}{\eta}\right)d\log\eta = C\varrho^2\int\frac{d\omega}{\sqrt{\omega(1-\omega)(1-\varrho^2\omega)}}, \tag*{(\textit{i})}\\
Z &= -\frac{1}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta + \frac{1}{\eta}\right)d\log\eta = C\varrho\int\frac{d\omega}{\sqrt{\omega(1-\omega)(1-\varrho\omega)}},
\end{align*}
\noindent wenn \(\varrho = -\frac{1}{2}(1 - i\sqrt{3})\) eine dritte Wurzel der Einheit bezeichnet. Die reelle Constante \(C = \frac{1}{8}C_1\) bestimmt sich aus der gegebenen Länge der Tetraederkanten.

\begin{center}
19.
\end{center}

Endlich soll noch die Aufgabe der Minimalfläche für den Fall behandelt werden, dass die Begrenzung aus zwei beliebigen Kreisen besteht, die in parallelen Ebenen liegen. Dann kennt man die Richtung der Normalen in der Begrenzung nicht. Daher lässt sich diese auch nicht auf der Kugel abbilden. Man gelangt aber zur Lösung der Aufgabe durch die Annahme, dass alle zu den Ebenen der Grenzkreise parallel gelegten ebenen Schnitte Kreise seien. Und es wird sich zeigen, dass unter dieser Annahme der Minimalbedingung Genüge geleistet werden kann.

Legt man die \(x\)-Axe rechtwinklig gegen die Ebenen der Grenzkreise, so ist die Gleichung der Schnittcurve in einer parallelen Ebene
\[
F = y^2 + z^2 + 2\alpha y + 2\beta z + \gamma = 0, \tag*{(\textit{k})}
\]
\noindent und \(\alpha\), \(\beta\), \(\gamma\) sind als Functionen von \(x\) zu bestimmen. Zur Abkürzung werde
\[
\sqrt{\left(\frac{\partial F}{\partial x}\right)^2 + \left(\frac{\partial F}{\partial y}\right)^2 + \left(\frac{\partial F}{\partial z}\right)^2} = \frac{1}{n}
\]
\noindent gesetzt, so dass
\[
\cos r = n\frac{\partial F}{\partial x},\ \sin r\cos\varphi = n\frac{\partial F}{\partial y},\ \sin r\sin\varphi = n\frac{\partial F}{\partial z}
\]
\noindent ist. Dann lässt sich die Bedingung des Minimum in die Form bringen
\[
\frac{\partial\left(n\frac{\partial F}{\partial x}\right)}{\partial x} + \frac{\partial\left(n\frac{\partial F}{\partial y}\right)}{\partial y} + \frac{\partial\left(n\frac{\partial F}{\partial z}\right)}{\partial z} = 0
\]
\noindent oder nach Ausführung der Differentiation
\begin{gather*}
4\frac{\partial^2F}{\partial x^2}(F + \alpha^2 + \beta^2 - \gamma) + 4\frac{\partial F}{\partial x}\frac{\partial F}{\partial x} - 4\frac{\partial F}{\partial x}\frac{\partial}{\partial x}(F + \alpha^2 + \beta^2 - \gamma)\\
+ 4\cdot 2(F + \alpha^2 + \beta^2 - \gamma) = 0.
\end{gather*}

Schreibt man \(\alpha^2 + \beta^2 - \gamma = -q\) und beachtet, dass \(F = 0\) ist, so geht die letzte Gleichung über in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0346}{XVII}{330}\WHead{L}{330}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0346}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0346}{330}}%
\[
q\frac{\partial^2 F}{\partial x^2} - \frac{\partial F}{\partial x}\frac{\partial q}{\partial x} + 2q = 0 \tag*{(\textit{l})}
\]
und giebt nach einmaliger Integration
\[
\frac{1}{q}\frac{\partial F}{\partial x} + 2\int\frac{dx}{q} + \text{const.} = 0\,.
\]
Die Integrationsconstante ist von \(x\) unabhängig. Nimmt man andererseits \(\int\frac{dx}{q}\) unabhängig von \(y\) und \(z\), so muss die Integrationsconstante eine lineäre Function von \(y\) und \(z\) sein, weil \(\frac{1}{q}\frac{\partial F}{\partial x}\) eine solche ist. Man hat also
\[
\frac{1}{q}\frac{\partial F}{\partial x} + 2\int\frac{dx}{q} + 2ay + 2bz + \text{const.} = 0\,.
\]
Vergleicht man damit das Resultat der directen Differentiation von \(F\), nämlich
\[
\frac{\partial F}{\partial x} = 2y\frac{d\alpha}{dx} + 2z\frac{d\beta}{dx} + \frac{d\gamma}{dx},
\]
so ergiebt sich
\[
\frac{d\alpha}{dx} = -aq,\quad \frac{d\beta}{dx} = -bq
\]
und wenn man \(\int q\,dx = m\) setzt:
\[
\alpha = -am + d,\quad \beta = -bm + e\,.
\]
Hiernach hat man
\[
\begin{aligned}
\frac{\partial F}{\partial x} &= -2aqy - 2bqz + \frac{d\gamma}{dx},\\
\frac{\partial^2 F}{\partial x^2} &= -2ay\frac{dq}{dx} - 2bz\frac{dq}{dx} + \frac{d^2\gamma}{dx^2},
\end{aligned}
\]
und diese Ausdrücke sind in die Gleichung (\(l\)) einzuführen. Nach gehöriger Hebung erhält man
\[
q\frac{d^2\gamma}{dx^2} - \frac{dq}{dx}\frac{d\gamma}{dx} + 2q = 0,
\]
eine Gleichung, die sich weiter vereinfacht, wenn man beachtet, dass
\[
\begin{gathered}
\gamma = q + \alpha^2 + \beta^2 = q + f(m) = \frac{dm}{dx} + f(m),\\
f(m) = (a^2 + b^2)m^2 - 2(ad + be)m + d^2 + e^2.
\end{gathered}
\]

Nimmt man hieraus \(\frac{d\gamma}{dx}\) und \(\frac{d^2\gamma}{dx^2}\), so geht die Differentialgleichung, welche die Bedingung des Minimum ausdrückt, über in folgende:
\[
q\frac{d^2q}{dx^2} - \left(\frac{dq}{dx}\right)^2 + 2q + 2(a^2 + b^2)q^3 = 0\,. \tag*{(\textit{m})}
\]

Zur Ausführung der Integration setze man \(\frac{dq}{dx} = p\) und betrachte%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0347}{XVII}{331}\WHead{R}{331}{bei gegebener Begrenzung.}}%
\Folio{R-0347}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0347}{331}}%
\(q\) als unabhängige Variable. Dadurch erhält man für \(p^2\) als Function von \(q\) eine lineäre Differentialgleichung erster Ordnung, nämlich
\[
\tfrac{1}{2}q\frac{d(p^2)}{dq} - p^2 + 2q + 2(a^2 + b^2)q^3 = 0
\]
oder
\[
\frac{q^2d(p^2) - p^2d(q^2)}{q^4} = -\left(\frac{4}{q^2} + 4(a^2 + b^2)\right)dq.
\]
Das Integral lautet
\[
\frac{p^2}{q^2} = \frac{4}{q} - 4(a^2 + b^2)q + 8c. \tag*{(\textit{n})}
\]
Darin ist für \(p\) wieder \(\frac{dq}{dx}\) zu setzen, wodurch man erhält
\[
\begin{aligned}
dx &= \frac{dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}},\\
dm &= \frac{q\,dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}}.
\end{aligned}
\]
Also ergiebt sich
\begin{align*}
x &= \int\frac{dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}},\\
m &= \int\frac{q\,dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}}, \tag*{(\textit{o})}\\
y &= am - d + \sqrt{-q}\cos\psi,\\
z &= bm - e + \sqrt{-q}\sin\psi.
\end{align*}
Man hat demnach \(x\), \(y\), \(z\) als Functionen von zwei reellen Variabeln \(q\) und \(\psi\) ausgedrückt. Die Ausdrücke sind, abgesehen von algebraischen Gliedern, elliptische Integrale mit der obern Grenze \(q\). Nach der oben entwickelten allgemeinen Methode hätte man \(x\), \(y\), \(z\) erhalten als Summen von zwei conjugirten Functionen zweier conjugirter complexer Variabeln. Danach liegt die Vermuthung nahe, dass diese complexen Ausdrücke mit Hülfe der Additionstheoreme der elliptischen Functionen sich je in einen einzigen Integralausdruck mit der Variabeln \(q\) zusammenziehen lassen.

Und dies ist leicht zu bestätigen. Man hat nämlich aus den Formeln für die Richtungscoordinaten \(r\) und \(\varphi\) der Normalen
\[
\frac{\eta}{\eta'} = e^{2\varphi i} = \frac{\frac{\partial F}{\partial y} + \frac{\partial F}{\partial z}i}{\frac{\partial F}{\partial y} - \frac{\partial F}{\partial z}i} = \frac{y + zi + \alpha + \beta i}{y - zi + \alpha - \beta i} = e^{2\psi i}.
\]
Verbindet man damit die Definitionsgleichung von \(q\), nämlich:
\[
(y + zi + \alpha + \beta i)(y - zi + \alpha - \beta i) = -q,
\]
so ergiebt sich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0348}{XVII}{332}\WHead{L}{332}{XVII. Ueber die Fläche vom kleinsten Inhalt}}%
\Folio{R-0348}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0348}{332}}%
\[
\begin{aligned}
(y + zi) + (\alpha + \beta i) &= (-q)^{\frac{1}{2}}\eta^{\frac{1}{2}}\eta'^{-\frac{1}{2}},\\
(y - zi) + (\alpha - \beta i) &= (-q)^{1}\Sic{64}\eta^{-\frac{1}{2}}\eta'^{\frac{1}{2}}.
\end{aligned}
\]

Ferner hat man
\[
\mathrm{cotg}\,r = \frac{\frac{\partial F}{\partial x}}{\sqrt{\left(\frac{\partial F}{\partial y}\right)^2 + \left(\frac{\partial F}{\partial z}\right)^2}} = \frac{1}{2\sqrt{-q}}\{p - 2aq(y + \alpha) - 2bq(z + \beta)\}
\]
oder
\[
\frac{1}{\sqrt{\eta\eta'}} - \sqrt{\eta\eta'} = \frac{\cos\frac{r^2}{2}\OldSquare{} - \sin\frac{r^2}{2}}{\sin\frac{r}{2}\cos\frac{r}{2}} = \frac{1}{\sqrt{-q}}\{p - 2aq(y + \alpha) - 2bq(z + \beta)\}.
\]
Auf der rechten Seite sind für \(y + \alpha\) und \(z + \beta\) die eben gefundenen Ausdrücke in \(\eta\) und \(\eta'\) einzuführen. Dadurch geht die Gleichung über in folgende:
\[
\begin{aligned}
\frac{p}{q} = (-q)^{\frac{1}{2}}&\left[(a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} + (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\right]\\
&\qquad + (-q)^{-\frac{1}{2}}\left(\sqrt{\eta\eta'} - \frac{1}{\sqrt{\eta\eta'}}\right).
\end{aligned}
\]
Quadrirt man beide Seiten dieser Gleichung und setzt für \(\frac{p^2}{q^2}\) seinen Werth aus (\(n\)), so ergiebt sich nach gehöriger Reduction
\[
\begin{aligned}
&(-q)\left[(a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} - (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\right]^2 + \frac{1}{(-q)}\left[\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\right]^2\\
&= 8c - 2(a + bi)\left(\eta' - \frac{1}{\eta}\right) - 2(a - bi)\left(\eta - \frac{1}{\eta'}\right).
\end{aligned}
\tag*{(\textit{p})}
\]
Die so gefundene Gleichung, welche den Zusammenhang von \(q\), \(\eta\), \(\eta'\) angiebt, kann man als Integral einer Differentialgleichung für \(\eta\) und \(\eta'\) ansehen und \(q\) als Integrationsconstante auffassen. Die Differentialgleichung ergiebt sich durch unmittelbare Differentiation in folgender Form
\[
\begin{aligned}
0 = {}&\frac{d\eta}{\eta}\biggl[\frac{1}{\sqrt{-q}}\biggl(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\biggr)\\
&\qquad\qquad - \sqrt{-q}\biggl((a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} - (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\biggr)\biggr]\\
+{}&\frac{d\eta'}{\eta'}\biggl[\frac{1}{\sqrt{-q}}\biggl(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\biggr)\\
&\qquad\qquad + \sqrt{-q}\biggl((a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} - (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\biggr)\biggr].
\end{aligned}
\]
Mit Hülfe der primitiven Gleichung (\(p\)) lassen sich aber die Factoren von \(\frac{d\eta}{\eta}\) und \(\frac{d\eta'}{\eta'}\) anders ausdrücken. Man braucht nur die linke Seite%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0349}{XVII}{333}\WHead{R}{333}{bei gegebener Begrenzung.}}%
\Folio{R-0349}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0349}{333}}%
von (\(p\)) in zweifacher Weise zu einem vollständigen Quadrat zu ergänzen, indem man das fehlende doppelte Product das eine mal positiv, das andere mal negativ hinzufügt. Dadurch erhält man
\[
\begin{aligned}
&\frac{1}{\sqrt{-q}}\left(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\right) + \sqrt{-q}\left((a + bi)\sqrt{\frac{\eta'}{\eta}} - (a - bi)\sqrt{\frac{\eta}{\eta'}}\right)\\
&\qquad\qquad = \pm 2\sqrt{\left[2c + (a + bi)\frac{1}{\eta} - (a - bi)\eta\right]},\\
&\frac{1}{\sqrt{-q}}\left(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\right) - \sqrt{-q}\left((a + bi)\sqrt{\frac{\eta'}{\eta}} - (a - bi)\sqrt{\frac{\eta}{\eta'}}\right)\\
&\qquad\qquad = \pm 2\sqrt{\left[2c + (a - bi)\frac{1}{\eta'} - (a + bi)\eta'\right]}.
\end{aligned}
\]
Nimmt man die Quadratwurzeln mit gleichen Vorzeichen, so geht die Differentialgleichung über in
\[
\begin{aligned}
0 = {}&\frac{d\eta}{2\eta\sqrt{2c + (a + bi)\frac{1}{\eta} - (a - bi)\eta}}\\
+{}&\frac{d\eta'}{2\eta'\sqrt{2c + (a - bi)\frac{1}{\eta'} - (a + bi)\eta'}}.
\end{aligned}
\tag*{(\textit{q})}
\]
Ihr Integral in algebraischer Form ist in der Gleichung (\(p\)) ausgesprochen oder, was auf dasselbe hinauskommt, in den beiden Gleichungen
\begin{align*}
&\begin{aligned}[b]
\frac{1}{\sqrt{-q}}(1 + \eta\eta') &= \sqrt{\eta'[(a + bi) + 2c\eta - (a - bi)\eta^2]}\\
&{}+ \sqrt{\eta[(a - bi) + 2c\eta' - (a + bi)\eta'^2]},
\end{aligned} \tag*{(\textit{r})}\\
&\begin{aligned}[t]
\sqrt{-q}\bigl((a + bi)\eta' - (a - bi)\eta\bigr) &= \sqrt{\eta'[(a + bi) + 2c\eta - (a - bi)\eta^2]}\\
&{}- \sqrt{\eta[(a - bi) + 2c\eta' - (a + bi)\eta'^2]}.
\end{aligned}
\end{align*}
In transcendenter Form lautet das Integral
\[
\begin{aligned}
\text{const.} = {}&\int\frac{d\eta}{2\sqrt{\eta[(a + bi) + 2c\eta - (a - bi)\eta^2]}}\\
+{}&\int\frac{d\eta'}{2\sqrt{\eta'[(a - bi) + 2c\eta' - (a + bi)\eta'^2]}},
\end{aligned}
\tag*{(\textit{s})}
\]
und die Integrationsconstante lässt sich ausdrücken
\[
\text{const.} = \int\frac{dq}{2\sqrt{q[1 + 2cq - (a^2 + b^2)q^2]}},
\]
was aus der Gleichung (\(r\)) leicht hervorgeht, wenn man \(\eta\) oder \(\eta'\) constant und zwar \(= 0\) nimmt. Man erkennt darin das Additionstheorem der elliptischen Integrale erster Gattung.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0350,level=1]{Notes to XVII}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0350}{XVII-Notes}{334}\WHead{N}{}{}}%
\Folio{R-0350}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0350}{334}}%
\begin{center}
{\large\textls{Anmerkungen.}}
\end{center}

Die erste Ausgabe der Abhandlung über Flächen kleinsten Inhalts durch Hattendorff in den Abhandlungen der Gesellschaft der Wissenschaften zu Göttingen vom Jahre 1867 war eingeleitet durch eine historische Betrachtung, die bereits in der ersten Auflage dieser Gesammtausgabe als nicht von Riemann herrührend in Uebereinstimmung mit dem leider früh verstorbenen Hattendorff unterdrückt wurde. Sie ist auch in der zweiten Auflage nicht mit aufgenommen. Zu erwähnen ist aber, dass ungefähr gleichzeitig mit Riemann Weierstrass Untersuchungen über die Flächen vom kleinsten Inhalt angestellt hat, deren Resultate in den Monatsberichten der Berliner Akademie vom October und December 1866 zuerst veröffentlicht sind. Die Weierstrass'schen Arbeiten haben den Anstoss gegeben zu den weitergehenden Untersuchungen von H. A. Schwarz, von denen die erste Mittheilung im Monatsberichte der Berliner Akademie vom April 1865 gemacht ist. Die ausführliche Veröffentlichung der gekrönten Preisschrift „Bestimmung einer speciellen Minimalfläche“ erschien im Jahre 1871. Darin ist neben Anderem das in Art. 18 der Riemann'schen Abhandlung behandelte Problem der durch ein regelmässiges räumliches Viereck begrenzten Minimalfläche bis zur wirklichen Aufstellung einer Gleichung zwischen den Coordinaten \(x\), \(y\), \(z\) der Fläche durchgeführt. Zu erwähnen ist noch die an Riemann direct anknüpfende, im Jahre 1867 von der philosophischen Facultät zu Göttingen gekrönte Preisschrift von Arthur Schondorff „Ueber die Minimalfläche, deren Begrenzung von einem doppelt-gleichschenkligen räumlichen Viereck gebildet wird“.

Die Riemann'sche Abhandlung ist hier, mit wenigen nothwendigen Aenderungen, in der letzten Hattendorff'schen Bearbeitung abgedruckt. Einige Erläuterungen und Zusätze gebe ich in den nachstehenden Anmerkungen, wobei ich Mittheilungen und Winke von H. A. Schwarz mit Dank benutzt habe.

(1) (Zu Seite 307.) Es ist hierbei zu beachten, dass nach (3) und (4)
\[
2\frac{dy}{d\eta} = \left(\eta - \frac{1}{\eta}\right)\frac{dX}{d\eta},\quad 2i\frac{dz}{d\eta} = \left(\eta + \frac{1}{\eta}\right)\frac{dX}{d\eta}
\]
\noindent Functionen von \(\eta\) allein sind, und dass also auch \(Y\), \(Z\) als Functionen von \(\eta\) allein betrachtet werden können. \(Y'\), \(Z'\) sind dann die conjugierten Functionen, die nur von \(\eta'\) abhängen.

(2) (Zu Seite 311.) Für unendlich kleine Werthe von \(\eta\) (also auch von \(r\)) ergiebt sich aus (1) und (2)
\[
\begin{aligned}
\frac{dx}{dy} &= -\sin r\,\cos\varphi, & \frac{d\mathfrak{x}}{dy} &= -\sin r\,\sin\varphi,\\
\frac{dx}{dz} &= -\sin r\,\sin\varphi, & \frac{d\mathfrak{x}}{dz} &= \sin r\,\cos\varphi,
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0351}{XVII-Notes}{335}\WHead{R}{335}{Anmerkungen.}}%
\Folio{R-0351}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0351}{335}}%
\noindent also
\[
\begin{gathered}
\frac{dx}{dy} = -\frac{d\mathfrak{x}}{dz},\quad \frac{dx}{dz} = \frac{d\mathfrak{x}}{dy},\\
\frac{d^2x}{dy^2} + \frac{d^2x}{dz^2} = 0\,.
\end{gathered}
\]
\noindent Hieraus folgt, dass \(2X = x + i\mathfrak{x}\) eine Function von \(y - iz\) ist; also ist auch \(2Y\) eine Function von \(y - iz\). Da nun \(y\) der reelle Theil von \(2Y\) ist, so ergiebt sich für unendlich kleine \(\eta\), wenn eine rein imaginäre additive Constante bei \(Y\) geeignet bestimmt wird,
\[
2Y = y - iz.
\]
\noindent Wird nun auch die rein imaginäre additive Constante bei \(X\) so bestimmt, dass \(X\) mit \(\eta\) verschwindet, so ergeben sich die weiterhin benutzten Entwicklungen.

(3) (Zu Seite 313.) Wenn der Winkel \(\alpha = 0\) und also zwei Begrenzungsgerade einander parallel werden, so treten an Stelle dieser Entwickelungen die folgenden:
\[
\begin{aligned}
Y &= -\frac{iA}{2\pi}\log\eta + \text{f. c.},\\
\left(\frac{du}{d\eta}\right)^2 &= -\frac{A}{\pi\eta} + \text{f. c.},\\
X &= -\frac{iA}{\pi}\,\eta + \text{f. c.}
\end{aligned}
\]

(4) (Zu Seite 320.) Der Schlüssel zu Art. 14 ist in den Entwicklungen des Fragments XXV\Sic{65} zu suchen. Es handelt sich bei der Bestimmung von \(\eta\) als Function von \(t\) um die conforme Abbildung einer von Kreisbogen begrenzten Figur in der \(\eta\)-Ebene auf die positive \(t\)-Halbebene.

Setzt man
\[
y_1 = \sqrt{\frac{dt}{d\eta}},\quad y_2 = \eta\sqrt{\frac{dt}{d\eta}},
\tag*{(1)}
\]
\noindent so ist nach dem genannten Fragment
\[
\frac{1}{y_1}\frac{d^2y_1}{dt^2} = \frac{1}{y_2}\frac{d^2y_2}{dt^2} = \sigma
\]
\noindent eine rationale Function von \(t\), die für reelle Werthe von \(t\) reelle Werthe hat, und \(y_1\), \(y_2\) sind zwei particulare Lösungen der linearen Differentialgleichung
\[
\frac{d^2y}{dt^2} = \sigma y\,;
\tag*{(2)}
\]
\noindent \(\eta\) ist der Quotient zweier Particularlösungen dieser Gleichung. Man kann diese Gleichung dadurch transformiren, dass man \(y_1\), \(y_2\) mit einem und demselben Factor multiplicirt, ohne ihm dadurch die Eigenschaft zu nehmen, dass der Quotient zweier Particularlösungen die Function \(\eta\) giebt. Setzt man, indem man unter \(f\) zunächst eine willkürliche Function von \(t\) versteht,
\[
k = yf^{-\frac{1}{4}},
\tag*{(3)}
\]
\noindent so erhält man für \(k\) die Differentialgleichung
\[
f\frac{d^2k}{dt^2} + \frac{1}{2}f'(t)\,\frac{dk}{dt} = k\,\varPhi(t),
\tag*{(4)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0352}{XVII-Notes}{336}\WHead{L}{336}{Anmerkungen.}}%
\Folio{R-0352}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0352}{336}}%
\noindent worin
\[
\varPhi(t) = \sigma f - \frac{1}{16f}[4ff''(t) - 3f'(t)^2],
\tag*{(5)}
\]
\noindent und wenn also \(f\) eine rationale Function von \(t\) ist, so gilt das gleiche von \(\varPhi\).

Die Formeln des Art. 14 erhält man, wenn man unter \(f(t)\) die ganze rationale Function \((2\nu - 4)\)\textsuperscript{ten} Grades
\[
f(t) = \varPi(t-a)\;\varPi(t-a')\;\varPi(t-b)\;\varPi(t-c)\;\varPi(t-e)^2
\]
\noindent versteht, und die Betrachtung der Unstetigkeiten ergiebt
\[
\varPhi(t) = \frac{1}{4}\,\Wsum\,\frac{\left(\gamma\gamma - \frac{1}{4}\right)f'(g)}{t-g} + F(t),
\tag*{(6)}
\]
\noindent wenn \(F(t)\) eine ganze rationale Function vom Grade \(2\nu - 6\) mit reellen Coefficienten ist. Um auf andere Weise als im Text die Coefficienten der beiden höchsten Potenzen in der Function \(F(t)\) zu finden, beachte man, dass, wenn \(t = \infty\) ein gewöhnlicher Punkt der Fläche ist, die Entwicklung von \(\dfrac{d\eta}{dt}\) nach fallenden Potenzen von \(t\) mit \(t^{-2}\) anfängt, und dass folglich die Entwicklung \(k_1\) mit \(t^{-\frac{\nu}{2}+2}\) beginnt.

Es muss sich also die Differentialgleichung (4) durch eine Reihe von folgender Form integriren lassen
\[
k = \sum_{0,\infty}^{i} c_i t^{-\frac{\nu}{2}+2-i}
\]
\noindent und dies hat man in (4) einzusetzen, um Recursionsformeln zur successiven Berechnung der Coefficienten \(c_i\) zu erhalten. Setzt man
\[
\begin{aligned}
\varPhi(t) &= \sum^{i} h_i t^{2\nu-6-i},\\
f(t) &= \sum^{i} a_i t^{2\nu-4-i},
\end{aligned}
\]
\noindent so erhält man aus (4)
\[
\begin{aligned}
&\qquad\sum a_i t^{-i}\,\sum c_i\left(2 - \frac{\nu}{2} - i\right)\left(1 - \frac{\nu}{2} - i\right)t^{-i}\\
&+\frac{1}{2}\sum a_i(2\nu - 4 - i)t^{-i}\,\sum c_i\left(2 - \frac{\nu}{2} - i\right)t^{-i}\\
&=\sum c_i t^{-i}\,\sum h_i t^{-i}.
\end{aligned}
\]
\noindent Die Gleichsetzung der von \(t\) unabhängigen Glieder ergiebt
\[
h_0 = \left(2 - \frac{\nu}{2}\right)\left(\frac{\nu}{2} - 1\right)
\]
\noindent und die Vergleichung der Glieder mit \(t^{-1}\)
\[
h_1 = a_1\left(1 - \frac{\nu}{4}\right)(\nu - 3).
\]
\noindent \(c_0\) und \(c_1\) können nicht bestimmt werden und die Vergleichung der höheren Glieder ergiebt die Coefficienten \(c_2\), \(c_3\), \Wdots{3}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0353}{XVII-Notes}{337}\WHead{R}{337}{Anmerkungen.}\WSig{\textsc{Riemann's} gesammelte mathematische Werke.}{22}}%
\Folio{R-0353}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0353}{337}}%
Auf ganz ähnliche Weise kann man auch die in der Anmerkung zu Art. 14 erwähnten, den Punkten \(a, a', b\) entsprechenden Bedingungsgleichungen erhalten.

Setzt man nämlich \(\tau = t - a\), \(t - a'\), \(t - b\), so muss sich die Differentialgleichung (4) durch eine Reihe der Form
\[
k = \sum_{0,\infty}^{s} c_s\,\tau^{-\frac{3}{4}+s}
\]
\noindent integriren lassen. Ist nun
\[
\varPhi = \sum l_s\,\tau^{s-1},\quad f = \sum a_s\,\tau^{s+1},
\]
\noindent so ergiebt sich aus der Differentialgleichung (4)
\[
\begin{gathered}
\sum a_s\,\tau^s\,\sum c_s\left(s - \frac{3}{4}\right)\left(s - \frac{7}{4}\right)\tau^s + \frac{1}{2}\sum a_s(s+1)\,\tau^s\sum c_s\left(s - \frac{3}{4}\right)\tau^s\\
= \sum c_s\,\tau^s\,\sum l_s\,\tau^s.
\end{gathered}
\tag*{(7)}
\]
\noindent Die Vergleichung der von \(\tau\) unabhängigen Glieder giebt in Uebereinstimmung mit der Formel (6)
\[
l_0 = \frac{15}{16}\,\alpha_0\Sic{66}\,,
\]
\noindent und die beiden nächsten Potenzen von \(\tau\) ergeben
\[
\begin{gathered}
c_1\left(l_0 + \frac{7}{16}\,\alpha_0\right)\Sic{67} + c_0\left(l_1 - \frac{9}{16}\,\alpha_1\right)\Sic{68} = 0\\
c_1\left(l_1 - \frac{1}{16}\,\alpha_1\right)\Sic{69} + c_0\left(l_2 - \frac{3}{16}\,\alpha_2\right)\Sic{70} = 0\,,
\end{gathered}
\]
\noindent woraus durch Elimination von \(c_0\), \(c_1\) eine Relation zwischen \(l_0\), \(l_1\), \(l_2\) folgt. \(c_2\) kann aus (7) nicht bestimmt werden. Die höheren Glieder geben die Bestimmung der Coefficienten \(c_{3}\), \(c_4\)\Wdots{3}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0354,level=1]{XVIII. The mechanics of the ear}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0354}{XVIII}{338}\WHead{N}{}{}}%
\Folio{R-0354}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0354}{338}}%
\begin{center}
{\Large XVIII.}

\medskip
{\large Mechanik des Ohres.}

(Aus Henle und Pfeuffer's Zeitschrift für rationelle Medicin, dritte Reihe, Bd. 29.)\WMark{*)}\PrintNote{R-0354-1}{338}{\WMark{*)}\, Der grosse Mathematiker, den ein früher Tod unserer Hochschule und der Wissenschaft entriss, beschäftigte sich, angeregt durch die von \textls{Helmholtz} begründete neue Lehre von den Tonempfindungen, in seinen letzten Lebensmonaten mit der Theorie des Gehörorgans. Was sich darüber aufgezeichnet in seinen Papieren vorfand und hier mitgetheilt wird, berührt allerdings nur einen kleinen und minder wesentlichen Theil der Aufgabe; doch rechtfertigt sich ohne Zweifel die Veröffentlichung dieses Fragments durch die Bedeutung des Verfassers und durch den Werth seiner Aussprüche, wie seines Beispiels für die methodische Behandlung des Gegenstandes. Den ersten Abschnitt und den grössten Theil des zweiten hat der Verf. in Reinschrift hinterlassen; der Schluss des zweiten, vom letzten Absatze auf S. 348 an, wurde aus zerstreuten Blättern und Sätzen, in welchen R. seine ersten Entwürfe niederzulegen pflegte, zusammengestellt. Die Bemerkung, in welcher er sich gegen die \textls{Helmholtz}'sche Theorie von den Bewegungen des Ohres erklärt, würde erst durch seine eigene Ausführung verständlich geworden sein; \textls{Riemann's} gesprächsweise Aeusserungen lassen vermuthen, dass die Verschiedenheit der beiderseitigen Ansichten erst bei dem Problem der Uebertragung der Schallschwingungen auf die Organe der Schnecke hervorgetreten sein würde, und dass R. das dabei zu lösende mathematische Problem als ein hydraulisches aufgefasst habe. \hfill \textls{Schering. Henle.}}

\medskip
\textbf{1. Ueber die in der Physiologie der feineren Sinnesorgane anzuwendende Methode.}
\end{center}

Für die Physiologie eines Sinnesorganes sind ausser den allgemeinen Naturgesetzen zwei besondere Grundlagen nöthig, eine psychophysische, die erfahrungsgemässe Feststellung der Leistungen des Organes, und eine anatomische, die Erforschung seines Baues.

Es sind demnach zwei Wege möglich, um zur Kenntniss seiner Functionen zu gelangen. Man kann entweder vom Baue des Organes ausgehen und hieraus die Gesetze der Wechselwirkung seiner Theile und den Erfolg äusserer Einwirkungen zu bestimmen suchen,

oder man kann von den Leistungen des Organes ausgehen und diese zu erklären versuchen.

Bei dem ersten Wege schliesst man von gegebenen Ursachen auf die Wirkungen, bei dem zweiten sucht man zu gegebenen Wirkungen die Ursachen.

Man kann mit \textls{Newton} und \textls{Herbart} den ersten Weg den synthetischen, den zweiten den analytischen nennen.

\begin{center}
\textls{Synthetischer Weg.}
\end{center}

Der erste Weg liegt dem Anatomen am nächsten. Mit der Untersuchung der einzelnen Bestandtheile des Organs beschäftigt, fühlt er%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0355}{XVIII}{339}\WHead{R}{339}{XVIII. Mechanik des Ohres.}\WSig{}{22*}}%
\Folio{R-0355}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0355}{339}}%
sich veranlasst, bei jedem einzelnen Theile zu fragen, welchen Einfluss er auf die Thätigkeit des Organs haben möge. Dieser Weg würde auch in der Physiologie der Sinnesorgane mit demselben Erfolg eingeschlagen werden können, wie in der Physiologie der Bewegungsorgane, wenn die physikalischen Eigenschaften der einzelnen Theile sich bestimmen liessen. Die Bestimmung dieser Eigenschaften aus den Beobachtungen bleibt aber bei mikroskopischen Objecten immer mehr oder weniger ungewiss und jedenfalls im höchsten Grade ungenau.

Man ist daher zu einer Ergänzung nach Gründen der Analogie oder Teleologie genöthigt, wobei die grösste Willkür unvermeidlich ist, und aus diesem Grunde führt das synthetische Verfahren in der Physiologie der Sinnesorgane selten zu richtigen und jedenfalls nicht zu sichern Ergebnissen.

\begin{center}
\textls{Analytischer Weg.}
\end{center}

Bei dem zweiten Wege sucht man zu den Leistungen des Organes die Erklärung.

Das Geschäft zerfällt in drei Theile.

1. Das Aufsuchen einer Hypothese, welche zur Erklärung der Leistungen \textls{genügt}.

2. Die Untersuchung, in wie weit sie zur Erklärung \textls{nothwendig} ist.

3. Die Vergleichung mit der Erfahrung, um sie zu bestätigen oder zu berichtigen.

I. Man muss das Instrument gleichsam nacherfinden und in so fern die Leistungen des Organs als Zweck, seine Schöpfung als Mittel zu diesem Zweck betrachten. Aber der Zweck ist kein vermutheter, sondern ein durch die Erfahrung gegebener, und wenn man von der Herstellung des Organs absieht, kann der Begriff der Endursachen ganz ausser dem Spiele bleiben.

Zu den thatsächlichen Leistungen des Organs sucht man in dem Baue des Organs die Erklärung. Bei dem Aufsuchen dieser Erklärung hat man zuvörderst die Aufgabe des Organs zu analysiren; hieraus werden sich eine Reihe von secundären Aufgaben ergeben, und erst nachdem man sich überzeugt hat, \textls{dass} sie gelöst sein \textls{müssen}, sucht man die Art und Weise, \textls{wie} sie gelöst sind, aus dem Baue des Organs zu schliessen.

II. Nachdem aber eine Vorstellung gewonnen worden ist, welche zur Erklärung des Organs ausreicht, darf man nicht unterlassen zu untersuchen, in wie weit sie zur Erklärung \textls{nothwendig} ist. Man muss sorgfältig unterscheiden, welche Voraussetzungen unbedingt oder vielmehr in Folge unbezweifelter Naturgesetze nothwendig sind, und%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0356}{XVIII}{340}\WHead{L}{340}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0356}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0356}{340}}%
welche Vorstellungsarten vielleicht durch andere ersetzt werden können, das ganz willkürlich Hinzugedachte aber ausscheiden. Nur auf diese Weise können die nachtheiligen Folgen der Benutzung von Analogien bei dem Aufsuchen der Erklärung beseitigt werden, und auf diese Weise wird auch die Prüfung der Erklärung an der Erfahrung (durch Aufstellung von zu beantwortenden Fragen) wesentlich erleichtert.

III. Zur Prüfung der Erklärung an der Erfahrung können theils die Folgerungen dienen, die sich aus ihr für die Leistungen des Organs ergeben, theils die bei dieser Erklärung vorauszusetzenden physikalischen Eigenschaften der Bestandtheile des Organs. Was die Leistungen des Organs betrifft, so ist eine genaue Vergleichung mit der Erfahrung äusserst schwierig, und man muss die Prüfung der Theorie meist auf die Frage beschränken, ob kein Ergebniss eines Versuchs oder einer Beobachtung ihr widerspricht. Was dagegen die Folgerungen über die physikalischen Eigenschaften der Bestandtheile betrifft, so können diese von allgemeiner Tragweite sein und zu Fortschritten in der Erkenntniss der Naturgesetze Anlass geben, wie dies z. B. bei dem Aufsuchen der Erklärung der Achromasie des Auges durch \textls{Euler} der Fall war.

\WRule

Für die beiden eben einander gegenübergestellten Forschungsweisen gelten übrigens die Bezeichnungen synthetisch und analytisch nur a potiori. Genau genommen ist weder eine rein synthetische, noch eine rein analytische Forschung möglich. Denn jede Synthese stützt sich auf das Ergebniss einer vorausgehenden Analyse und jede Analyse bedarf zu ihrer Bestätigung oder Berichtigung durch die Erfahrung der nachfolgenden Synthese. Bei dem ersten Verfahren bilden die allgemeinen Bewegungsgesetze das vorausgesetzte Ergebniss einer früheren Analyse.

\WRule

Das erste vorzugsweise synthetische Verfahren ist für die Theorie der \textls{feineren Sinnesorgane} deshalb zu verwerfen, weil die Voraussetzungen für die Anwendbarkeit des Verfahrens zu unvollständig erfüllt sind, die Ergänzung der Voraussetzungen durch Analogie und Teleologie hier aber völlig willkürlich bleibt.

Bei dem zweiten vorzugsweise analytischen Verfahren kann die Hülfe der Teleologie und Analogie zwar auch nicht ganz entbehrt, wohl aber bei ihrer Benutzung die Willkürlichkeit vermieden werden, indem man

1) die Anwendung der Teleologie auf die Frage beschränkt, durch welche Mittel die \textls{thatsächlichen} Leistungen des Organs ausgeführt werden, nicht aber bei den einzelnen Bestandtheilen des Organs die Frage nach dem Nutzen aufwirft;%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0357}{XVIII}{341}\WHead{R}{341}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0357}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0357}{341}}%
2) die Anwendung von Analogien (das „Dichten von Hypothesen“) sich zwar nicht, wie \textls{Newton} will, gänzlich versagt, aber hinterher die Bedingungen, die zur Erklärung der Leistungen des Organs erfüllt sein \textls{müssen}, heraushebt, und die zur Erklärung nicht nöthigen Vorstellungen, welche durch Benutzung der Analogie herbeigeführt worden sind, davon absondert.

Nach diesen Principien müssen nun für unsern Zweck zuvörderst die Leistungen des Gehörorgans festgestellt werden. Mit welcher Schärfe, Feinheit und Treue das Ohr die Wahrnehmung des Schalles, seines Klanges und Tones, seiner Stärke und Richtung vermittelt, dieses muss durch Beobachtung und Versuch so genau, wie irgend möglich, bestimmt werden.

Ich setze diese Thatsachen als bekannt voraus. In dem Buche „die Lehre von den Tonempfindungen als physiologische Grundlage für die Theorie der Musik“ von \textls{Helmholtz}, findet man die Fortschritte zusammengestellt, welche in der so äusserst schwierigen Ermittelung der Thatsachen, die die Wahrnehmung der Töne betreffen, in neuester Zeit gemacht worden sind und zwar vorzüglich von \textls{Helmholtz} selbst.

Da ich den Folgerungen, welche \textls{Helmholtz} aus den Versuchen und Beobachtungen zieht, entgegen zu treten vielfach genöthigt bin, so glaube ich um so mehr gleich hier aussprechen zu müssen, wie sehr ich die grossen Verdienste seiner Arbeiten über unsern Gegenstand anerkenne. Sie sind aber meiner Ansicht nach nicht in seinen Theorien von den Bewegungen des Ohres zu suchen, sondern in der Verbesserung der erfahrungsmässigen Grundlage für die Theorie dieser Bewegungen.

Ebenso muss ich auch den Bau des Ohres hier als bekannt voraussetzen, und bitte den geneigten Leser, nöthigenfalls ein mit Abbildungen versehenes Handbuch der Anatomie zur Hülfe zu nehmen. Die Ergebnisse der neuesten Forschungen über den Bau der Schnecke und des Ohres überhaupt findet man dargestellt in der vor Kurzem erschienenen dritten Lieferung des zweiten Bandes von \textls{Henle}'s Handbuch der Anatomie des Menschen.

Ich betrachte es hier allein als meine Aufgabe, jene psychophysischen Thatsachen aus diesen anatomischen Thatsachen zu erklären.

Die Theile des Ohres, die für unsern Zweck in Betracht kommen, sind die Paukenhöhle und das Labyrinth, welches aus dem Vorhofe, den Bogengängen und der Schnecke besteht. Wir verfahren nun so, dass wir zunächst aus dem Baue dieser Theile zu schliessen suchen, was jeder derselben zu den Leistungen des Ohres beitragen möge, dann aber bei jedem einzelnen Theile wieder von der durch ihn zu lösenden%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0358}{XVIII}{342}\WHead{L}{342}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0358}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0358}{342}}%
Aufgabe ausgehen und zunächst die Bedingungen aufsuchen, deren Erfüllung zu einer genügenden Lösung der Aufgabe erforderlich ist.

\begin{center}
\textbf{2. Paukenhöhle.}
\end{center}

Man hat längst erkannt, dass der Apparat in der Paukenhöhle die Wirkung hat, den Druck der Luft auf das Labyrinthwasser verstärkt zu übertragen.

Nach den oben entwickelten Principien müssen wir nun aus den in der Erfahrung gegebenen Leistungen des Organs die Bedingungen ableiten, welche bei dieser Uebertragung erfüllt werden müssen. Es ergeben sich diese vorzüglich aus der Feinheit des Ohres in der Wahrnehmung des Klanges und aus der grossen Schärfe, welche das Ohr, zumal das unverkümmerte Ohr des Wilden und des Wüstenbewohners, besitzt. Versteht man unter Klang die Beschaffenheit des Schalles, welche von Stärke und Richtung desselben unabhängig ist, so wird diese offenbar durch den Apparat völlig treu mitgetheilt, wenn er die \textls{Druckänderung der Luft in jedem Augenblick in constantem Verhältniss vergrössert} auf das Labyrinthwasser überträgt.

Es ist unverfänglich, dies als Zweck des Apparats anzusehen, wenn man nur dabei nicht unterlässt, zugleich aus den Leistungen des Ohres zu bestimmen, wie weit man durch die Erfahrung berechtigt d. h. genöthigt ist, die wirkliche Erfüllung dieses Zwecks vorauszusetzen.

Wir wollen dies sogleich thun, vorher jedoch für die Beschaffenheit der Druckänderung, von welcher der Klang abhängt, einen mathematischen Ausdruck suchen. Die Curve, welche die Geschwindigkeit der Druckänderung als Function der Zeit darstellt, bestimmt die Schallwelle vollständig bis auf ihre Richtung, also auch Stärke und Klang des Schalles. Nimmt man nun statt dieser Geschwindigkeit den Logarithmus von dieser Geschwindigkeit, oder wenn man lieber will, von deren Quadrat, so erhält man eine Curve, deren Form von Richtung und Stärke des Schalles unabhängig ist, die aber den Klang vollständig bestimmt und daher „Klangcurve“ heissen möge.

Löste der Apparat seine Aufgabe vollkommen, so würden die Klangcurven des Labyrinthwassers mit den Klangcurven der Luft völlig übereinstimmen. Durch die Feinheit des Ohres in der Wahrnehmung des Klanges halten wir uns nun zu der Annahme berechtigt, dass die Klangcurve durch die Uebertragung nur sehr wenig geändert werde und also das Verhältniss zwischen den gleichzeitigen Druckänderungen der Luft und des Labyrinthwassers \textls{während eines Schalles sehr nahe constant} bleibe.

Eine langsame Veränderlichkeit dieses Verhältnisses ist damit sehr%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0359}{XVIII}{343}\WHead{R}{343}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0359}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0359}{343}}%
wohl vereinbar und wahrscheinlich. Sie würde nur eine Veränderlichkeit des Ohres in der Schätzung der Schallstärke zur Folge haben, deren Annahme die Erfahrung durchaus nicht verbietet. Würde die Klangcurve merklich geändert, so scheint eine solche Feinheit des Gehörs, wie sie sich z. B. in der Wahrnehmung geringer Verschiedenheiten der Aussprache zeigt, mir kaum denkbar. Die unmittelbare Beurtheilung der Feinheit der Klangwahrnehmungen und besonders die Schätzung der den Klangverschiedenheiten entsprechenden Verschiedenheiten der Klangcurve bleibt freilich immer sehr subjectiv.

Die Verschiedenheit des Klanges dient uns aber auch, die Entfernung der Schallquelle zu schätzen. Von dieser Klangverschiedenheit können wir die mechanische Ursache, die Veränderung der Klangcurve bei der Fortpflanzung des Schalles in der Luft durch Rechnung bestimmen.

Wir können indess dies hier nicht weiter verfolgen und wollen von dem Uebertragungsapparat nur fordern, dass er keine groben Entstellungen des Klanges bewirke, obgleich wir glauben, dass seine Treue viel grösser ist, als man gewöhnlich annimmt.

I. Der Apparat in der Paukenhöhle (im unverkümmerten Zustande) ist ein mechanischer Apparat von einer Empfindlichkeit, die Alles, was wir von Empfindlichkeit mechanischer Apparate kennen, himmelweit hinter sich lässt.

In der That ist es durchaus nicht unwahrscheinlich, dass durch denselben Schallbewegungen treu mitgetheilt werden, die so klein sind, dass sie mit dem Mikroskop nicht wahrgenommen werden könnten.

Die mechanische Kraft der schwächsten Schälle, welche das Ohr noch wahrnimmt, lässt sich freilich kaum direct schätzen; aber man kann mit Hülfe des Gesetzes, nach welchem die Stärke des Schalles bei seiner Verbreitung in der Luft abnimmt, zeigen, dass das Ohr Schälle wahrnimmt, deren mechanische Kraft Millionen Mal kleiner ist, als die der Schälle von gewöhnlicher Stärke.

In Ermangelung anderer von Fehlerquellen freier Beobachtungen berufe ich mich auf die Angabe von \textls{Nicholson}, nach welcher das Rufen der Schildwachen von Portsmouth 4 bis 5 englische Meilen weit zu Ride auf der Insel Wight bei Nacht deutlich gehört wird. Wenn man erwägt, welche Vorrichtungen \textls{Colladon} nöthig hatte, um die Verbreitung des Schalles im Wasser wahrzunehmen, so wird man zugeben, dass von einer erheblichen Verstärkung des Schalles durch Fortpflanzung im Wasser nicht die Rede sein kann und dass hier in der That die mechanische Kraft des Schalles umgekehrt proportional dem Quadrat der Entfernung und wahrscheinlich noch schneller abnimmt. Da die Entfernung von 4 bis 5 Meilen etwa 2000 Mal so gross ist%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0360}{XVIII}{344}\WHead{L}{344}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0360}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0360}{344}}%
als die Entfernung von 8 bis 10 Fuss, so ist die mechanische Kraft der das Trommelfell treffenden Schallwellen hier vier Millionen Mal kleiner, als in der Entfernung von 8 bis 10 Fuss von der Schildwache und die Bewegungen sind 2000 Mal kleiner. Man muss zugeben, dass bei den Schall-Empfindungen durchaus nichts von Verhältnissen, wie 1 zu 1000 Millionen oder 1 zu Tausend bemerkt wird. Nach den neueren Untersuchungen über das Verhältniss der psychischen Schätzung der Schallstärken zum physischen oder mechanischen Mass der Schallstärke bildet dies jedoch durchaus keinen Einwand gegen die eben erhaltenen Resultate. Wahrscheinlich ist dies Abhängigkeitsverhältniss gerade so, wie das unserer Schätzung der Lichtstärke oder Grösse der Fixsterne zu der mechanischen Kraft des uns von ihnen zugesandten Lichtes. Hier hat man bekanntlich aus den Stern-Aichungen geschlossen, dass die mechanische Kraft des Lichtes im geometrischen Verhältnisse abnimmt, wenn die Grösse des Fixsternes in arithmetischer Reihe steigt.

Theilte man dem analog die Schälle, von denen von gewöhnlicher Stärke bis zu den eben noch wahrnehmbaren, in Schälle von der ersten bis zur achten Grösse, so würde die mechanische Kraft für die Schälle zweiter Grösse etwa \({}^1/_{10}\), für die dritter \({}^1/_{100}\), \Wdots{4}, für die achter \({}^1/_{10{,}000000}\), den zehn Millionten Theil so gross sein, als für die Schälle erster Grösse, und die Weite der Bewegungen würde für die Schälle erster, dritter, fünfter, siebenter Grösse sich wie \(1:{}^1/_{10}:{}^1/_{100}:{}^1/_{1000}\) verhalten.

Ich habe oben bei der Betrachtung der das Ohr treffenden Schallwellen vor dem Trommelfell Halt gemacht, weil Einige eine Dämpfung der stärkeren Schälle (durch Spannung des Trommelfells?) annehmen. Ich muss jedoch gestehen, dass mir diese Meinung als eine völlig willkürliche Vermuthung erscheint. Es mögen allerdings, wenn ein starker Knall die Membranen des Labyrinths zu verletzen droht, Schutzvorrichtungen wirksam werden; aber ich finde in der Beschaffenheit der Gehörseindrücke durchaus nichts Analoges mit dem Beleuchtungsgrad des Gesichtsfeldes beim Auge, und wüsste durchaus nicht, was eine fortwährend veränderliche Reflexthätigkeit des M. tensor tympani für das genaue Auffassen eines Musikstücks nützen sollte. Meiner Ansicht nach hat man durchaus keinen Grund, bei dem Schalle in 10 Fuss Entfernung von der Schildwache ein anderes Verhältniss zwischen den Bewegungen der Luft vor dem Trommelfell und den Bewegungen der Steigbügelplatte anzunehmen, als in der Entfernung von 20,000 Fuss; aber selbst wenn man eine ziemlich starke Veränderlichkeit der Spannung des Trommelfells annimmt, werden unsere Schlüsse dadurch nicht beeinträchtigt. Wenn nun die Bewegungen der Steigbügelplatte%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0361}{XVIII}{345}\WHead{R}{345}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0361}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0361}{345}}%
in der Entfernung von 10 Fuss von der Schildwache wahrscheinlich zu den eben mit blossen Augen noch wahrnehmbaren gehören, so werden die Bewegungen in der Entfernung von 20,000 Fuss bei einer 2000\,fachen Vergrösserung eben wahrnehmbar sein.

II. Soll der Paukenapparat so kleine Bewegungen treu mittheilen, wie er es der Erfahrung nach thut, so müssen die festen Körper, aus denen er besteht, an den Stellen, wo sie auf einander wirken sollen, völlig genau auf einander schliessen; denn offenbar kann ein Körper einem anderen eine Bewegung nicht mittheilen, sobald er um mehr als die Weite der Bewegung von ihm absteht.

Es wird ferner nur ein kleiner Theil der mechanischen Kraft der Schallbewegung durch anderweitige Arbeit, wie Spannung von Gelenkkapseln und Membranen, für das Labyrinth verloren gehen dürfen.

Ein solcher Verlust wird vermieden durch die äusserst geringe Breite des freien Randes der Membran des Vorhofsfensters. Wäre dieser Rand breiter, so würden die Schwingungen der Steigbügelplatte beinahe ganz durch Schwingungen dieses Randes ausgeglichen werden, und auf die Membranen der Schnecke und des Schneckenfensters nur eine geringe Wirkung stattfinden.

Die Wirkung dieses Membranenrandes auf die Steigbügelplatte wird wegen der geringen Breite des Randes für die verschiedenen Lagen der Steigbügelplatte während der Schallbewegung sehr verschieden sein. Man muss daher, wenn sie den Klang nicht entstellen soll, annehmen, dass die Elasticität der Membran sehr gering ist, und die Steigbügelplatte nicht durch sie, sondern durch andere Kräfte in die richtige Gleichgewichtslage gebracht wird.

III. Da die Theile des Paukenapparates, um die erfahrungsgemässe Schärfe des Ohres möglich zu machen, fortwährend mit mehr als mikroskopischer Genauigkeit in einander greifen müssen, so scheinen Correctionsvorrichtungen wegen der Ausdehnung und Zusammenziehung der Körper durch die Wärme durchaus unentbehrlich. Die Temperaturänderungen mögen innerhalb der Paukenhöhle nur sehr klein sein; dass sie aber stattfinden, ist nicht zu bezweifeln. Für die Temperaturvertheilung im menschlichen Körper gilt, wenn die äussere Temperatur hinreichend lange constant gewesen ist, nahe das Gesetz, dass der Abstand der Temperatur an einer beliebigen Stelle des Körpers von der Hirntemperatur proportional ist dem Abstande der äusseren Temperatur von der Hirntemperatur. Dieses Gesetz ergiebt sich aus dem \textls{Newton}'schen und der Voraussetzung, dass der Wärmeleitungscoefficient und die specifische Wärme innerhalb der in Betracht kommenden Temperaturen constant sei, eine Voraussetzung, die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0362}{XVIII}{346}\WHead{L}{346}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0362}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0362}{346}}%
wahrscheinlich nahe erfüllt ist. Man kann durch dieses Gesetz aus dem Abstande der Temperatur der Paukenhöhle von der Hirntemperatur auf die Temperaturänderungen schliessen. Wenn sich nun auch der Temperaturunterschied zwischen Paukenhöhle und Hirn nicht bestimmen lässt, so kann man doch aus mehreren Gründen, aus den Communicationen mit der äusseren Luft durch den äusseren Gehörgang und die Tuba, auch wohl aus der Art und Weise der Blutversorgung der Paukenhöhle, mit grosser Wahrscheinlichkeit schliessen, dass ein merklicher Temperaturunterschied stattfindet.

Dagegen hat der Pyramidenknochen, weil er den Can. caroticus enthält, wahrscheinlich sehr nahe die Temperatur des Hirns, und wir müssen daher annehmen, dass die innere Auskleidung der Paukenhöhle ein sehr schlechter Wärmeleiter und Strahler ist.

Von den übrigen die Paukenhöhle umgebenden Knochen lässt sich freilich wohl nicht behaupten, dass sie eine so hohe Temperatur besitzen, wie das Hirn oder die Pyramide. Doch enthalten sie bedeutende Wärmequellen in Blutleitern, grossen Arterien und Venen und sind, wie die Pyramide, durch Schleimhaut und Periost gegen die Ausstrahlung in die Paukenhöhle geschützt. Wir dürfen daher annehmen, dass ihre Temperatur merklich höher ist als die der Paukenhöhle.

Wenn nun die äussere Temperatur sinkt, so wird nach dem oben angeführten Gesetze der Abstand von der Hirntemperatur allenthalben im Körper in demselben Verhältniss (auf das Doppelte) steigen, die Paukenhöhle wird sich in Folge dessen merklich, die umgebenden Knochen nur sehr wenig abkühlen, und die Gehörknöchelchen werden sich merklich zusammenziehen, während die Wände der Paukenhöhle fast ungeändert bleiben.

Viel mehr als dieses, dass die Gehörknöchelchen sich beim Sinken der äusseren Temperatur viel stärker abkühlen und zusammenziehen, als die Wände der Paukenhöhle, dürfte sich über den Einfluss der Temperatur auf den Paukenapparat bei unserer gänzlichen Unbekanntschaft mit den thermischen Eigenschaften seiner Bestandtheile nicht feststellen lassen.

IV. Ich werde nun zunächst die Veränderungen zu bestimmen suchen, welche bei einem Sinken der äusseren Temperatur in der Lage der Gehörknöchelchen eintreten, damit alle zur Berührung bestimmten Theile des Apparates fortfahren, genau auf einander zu schliessen. Der Theil des Gehörknöchelsystems, der am unveränderlichsten mit der Wand der Paukenhöhle verbunden ist, ist das Ambos-Paukengelenk. Durch Abkühlung werden alle Entfernungen in festen Körpern kleiner, also auch die Entfernung des Ambos-Steigbügelgelenks von dieser%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0363}{XVIII}{347}\WHead{R}{347}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0363}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0363}{347}}%
Gelenkfläche. Vom Hammer ist wahrscheinlich das obere Griffende derjenige Theil, welcher, wenigstens parallel dem Paukenfellring, die geringsten Verschiebungen zulässt. Da nun bei der Abkühlung die Entfernung des Ambos-Paukengelenks von dem am unveränderlichsten befestigten Punkt des oberen Hammergriffs im Paukenfell nahe ungeändert bleibt, die Entfernungen dieser Punkte vom Ambos-Hammergelenk aber beide abnehmen, so muss sich am Ambos-Hammergelenk der Winkel zwischen den nach diesen Punkten gehenden Linien etwas weiter öffnen.

Bei diesen beiden Aenderungen in der Lage der Gehörknöchelchen wird der Hammer ein wenig in der Richtung vorn-median-hinten und gleichzeitig (um das Gelenkknöpfchen des Amboses in seiner Höhe zu erhalten) sehr wenig in der Richtung vorn-oben-hinten gedreht. Der lange Fortsatz des Hammers würde dabei in der Fissur nach oben und medianwärts bewegt werden, wenn er gegen Griff und Kopf des Hammers eine und dieselbe Lage behielte. Durch die Wirkung der Abkühlung wird er aber stärker gekrümmt und dem Hammergriff genähert, so dass er sich während der Temperaturänderung wahrscheinlich nur allmählich ein wenig aus der Fissur herausbewegt.

V. Wir haben eben die Bedingungen aufgestellt, denen die Lage der Gehörknöchelchen wahrscheinlich genügt, damit sie fortwährend genau auf einander schliessen und dabei weder im Rande der Vorhofsmembran, noch im Paukenfell eine merklich ungleichmässige Spannung erzeugen. Wir fragen nun nach den \textls{Mitteln}, durch welche den Gehörknöchelchen jederzeit die richtige Lage gegeben und gesichert wird. (Es wird dies meist durch einander entgegengesetzte Kräfte geschehen, welche bei der richtigen Lage des Knöchelchens sich das Gleichgewicht halten und es, wenn es aus ihr entfernt würde, in sie zurücktreiben würden.)

Es ist klar, dass diese in den beiden die Lage der Gehörknöchelchen regulirenden Muskeln, in den Gelenkkapseln, Ligamenten, den Schleimhautfalten und den beiden Membranen, mit denen die Gehörknöchelchen verwachsen sind, gesucht werden müssten. Bei diesem Aufsuchen der Ursachen einer bestimmten Wirkung auf die Gehörknöchelchen ergeben sich jedoch, namentlich wenn man die Schleimhautfalten mit in Betracht zieht, oft mehrere Wege zur Erzielung der Wirkung als möglich. Um aus diesen verschiedenen Möglichkeiten die wahrscheinlichste herauszufinden, ist es vor allen Dingen nöthig, sich durch anatomische Untersuchungen an frischen Präparaten ein ungefähres Urtheil über die Elasticität und Spannung der Bänder, Häute etc. zu verschaffen, was mir unmöglich ist. Man darf jedoch auch hoffen, durch sorgfältige Entwicklung der Consequenzen der verschiedenen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0364}{XVIII}{348}\WHead{L}{348}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0364}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0364}{348}}%
Hypothesen bei den falschen auf Unwahrscheinlichkeiten zu stossen und diese so zu excludiren.

Es ist für unsere jetzige Untersuchung zweckmässig, zu unterscheiden zwischen dem lauschenden, zum genauen Hören adaptirten Ohr und dem nicht lauschenden Ohr, und für bestimmte Fragen zwischen dem Ohr des Neugeborenen und des Erwachsenen. Wir machen die Unterscheidung zwischen dem lauschenden und nicht lauschenden Ohr, wenn die Steigbügelplatte durch den Zug des M. tensor tympani ein wenig gegen das Labyrinthwasser gedrückt wird, so dass der Druck im Labyrinthwasser ein wenig stärker ist als in der Luft der Paukenhöhle; es werden dabei die Theile der festen Körper, deren Berührung gesichert werden soll, ein wenig gegen einander gedrückt. Diejenigen nun, welche eine solche fortwährende Spannung des Apparates (das Paukenfell etwa ausgenommen) für unwahrscheinlich halten, mögen annehmen, dass bei den Temperaturänderungen die Gehörknöchelchen durch die Wirkung der Haft- und Gelenkbänder und die allmähliche Aenderung der Contraction der Muskeln ihre Lage ändern, ohne gegen einander gedrückt zu werden, weil wir gefunden haben, dass nur dann das genaue Ineinandergreifen aller Theile des Apparats gesichert ist.

Es bleibt dann unsere Untersuchung für das lauschende, zum genauen Hören absichtlich vorgerichtete Ohr giltig, während daneben doch immer die Möglichkeit bestehen bleibt, dass das Ohr (des Wachenden?) fortwährend, wenn auch vielleicht in geringerem Grade, adaptirt ist.

Der Gehörknöchelapparat besteht aus einem aus zwei Theilen (Hammer und Ambos) zusammengesetzten, um eine Axe drehbaren Körper und aus einem mit diesem Körper articulirenden, auf das Wasser des Vorhofsfensters drückenden Stempel (dem Steigbügel). Das eine Ende der Umdrehungsaxe, der kurze Fortsatz des Amboses, ist mittelst des Ambos-Paukengelenks an der hintern Wand der Paukenhöhle befestigt, das andere Ende, der lange Fortsatz des Hammers, ragt, nur von Weichtheilen umgeben, in eine Spalte zwischen dem vordern obern Ende des Paukenfellrings und dem Felsenbein und legt sich in eine Furche dieses Ringes. (Wenigstens ist es so beim Ohr des Neugeborenen.)

Die Bestimmung der relativen Lage der Gehörknöchelchen gegen die Paukenhöhle wird sehr erleichtert durch das Verfahren von \textls{Henle}, die Paukenhöhle sich so gedreht zu denken, dass die Umdrehungsaxe horizontal von hinten nach vorn geht und das Vorhofsfenster vertical steht.

Wird der Stiel des Hammers durch Steigerung des Druckes der Luft auf das mit ihm verwachsene Trommelfell nach innen getrieben, so wird die Basis des Steigbügels gegen die Membran des (ovalen)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0365}{XVIII}{349}\WHead{R}{349}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0365}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0365}{349}}%
Vorhofsfensters gedrückt, der Druck im Labyrinthwasser gesteigert und dadurch die Membran des (runden) Schneckenfensters nach aussen getrieben.

Damit der Apparat die kleinsten Druckänderungen der Luft, in stets gleichem Verhältniss vergrössert, dem Labyrinthwasser mittheilen könne, ist es vor allen Dingen nöthig, dass \textls{der Druck des Steigbügels stets in völlig gleicher Weise auf das Labyrinthwasser wirke}. Zu diesem Ende muss

1) der Druck der Basis stets Eine und dieselbe Fläche treffen und die Richtung der Bewegung unveränderlich sein;

2) es dürfen keine Anheftungen des Steigbügels an die Wand des Vorhofsfensters stattfinden, wenigsteus\Sic{71} keine solchen, die irgend einen merklichen Einfluss auf seine Lage und Bewegung ausüben könnten;

3) der Steigbügel darf nie aufhören, gegen die Membran des Vorhofsfensters zu drücken.

Wie man bei einiger Ueberlegung leicht finden wird, würden die Druckänderungen der Luft entweder gar nicht oder nach völlig veränderten Gesetzen auf das Labyrinthwasser wirken, sobald Eine dieser Bedingungen verletzt würde.

Um die Erfüllung der 3. Bedingung zu sichern, muss durch den M. tensor tympani, welcher den Hammerstiel nach innen zieht, der Druck gegen die Membran des Vorhofsfensters stets auf einer solchen Höhe erhalten werden, dass er die grössten, beim Hören zu erwartenden Druckänderungen beträchtlich übertrifft. Wahrscheinlich wird am Schnecken- oder Vorhofsfenster eine Wirkung dieses Druckes, sei es die Spannung oder Krümmung (Ausdehnung, Formänderung) der Membran empfunden und durch den M. tensor tympani der für das genaue Hören günstigste Druck hergestellt.

Der Druck hängt nur von der Lage des Hammerstiels ab, und um die erforderliche Einstellung dieses Stiels zu bewirken, muss der Zug des Muskels gerade so stark sein, dass er der Wirkung der Spannung des Paukenfells bei dieser Einstellung das Gleichgewicht hält. Ob die Spannung des Paukenfells dabei grösser oder kleiner ist, darauf kommt gar nichts an; nur muss sie, wie wir jetzt zeigen wollen, so gross bleiben, dass nur ein sehr kleiner Theil der mechanischen Kraft der das Ohr treffenden Wellen an die Luft im Innern der Paukenhöhle verloren geht.

Wenn eine in freier Luft ausgespannte Membran von einer Schallwelle getroffen wird, so entstehen eine Schwingung der Membran, eine zurückgeworfene Luftwelle und eine weitergehende (gebrochene) Luftwelle. Wie sich die mechanische Kraft der Schallwelle auf diese drei Wirkungen vertheilt, hängt von der Spannung der Membran ab. Ist%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0366}{XVIII}{350}\WHead{L}{350}{XVIII. Mechanik des Ohres.}}%
\Folio{R-0366}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0366}{350}}%
diese Spannung sehr gering, so sind die beiden ersten Wirkungen sehr schwach, und es geht die Schallwelle fast unverändert weiter. Ist dagegen die Membran so stark gespannt, dass ihre Bewegungen nur sehr klein sind gegen die Schwingungen der Lufttheilchen in der auf sie treffenden Schallwelle, so kann sie der Luft auf der hintern Seite nur sehr kleine Bewegungen mittheilen und folglich auch ihren Druck nur wenig verändern, und es wird fast die ganze Druckänderung auf der vordern Seite zur Spannung der Membran verwandt. Ausserdem aber entsteht, wenn die Membran in \textls{freier Luft} ausgespannt ist, eine zurückgeworfene Welle.

Die Lage des Linsenbeines gegen das Vorhofsfenster kann also nicht unverändert bleiben; aber es kann durch Drehung des Amboses um seinen Befestigungspunkt (das Paukengelenk) bewirkt werden, dass das Linsenbein sich nur parallel der Längsaxe des Vorhofsfensters verschiebt, und also nur in dieser Richtung eine Drehung des Steigbügels um das Centrum der Ambosgelenkfläche nöthig ist, um die Steigbügelplatte an ihrem Platze zu erhalten. Da nun nur für diese Richtung eine Vorrichtung (der M. stapedius) vorhanden ist, den Steigbügel um das Ambosgelenkknöpfchen willkürlich zu drehen, für die darauf senkrechte aber nicht, so darf man wohl vermuthen, dass die letztere Vorrichtung eben dadurch überflüssig gemacht worden ist, dass das Ambosgelenkknöpfchen fortwährend in derselben Höhe erhalten wird.

VI. Dem Zuge der Sehne des M. tensor tympani wird zum Theil das Gleichgewicht gehalten durch die Befestigung des Hammergriffs im Paukenfell und des Paukenfells im Sulcus tympanicus. Die Anheftung des Paukenfells an dem Hammergriff reicht aber (nach v. \textls{Tröltsch} und \textls{Gerlach}) nur wenig höher, als der Insertionspunkt der Sehne, und ihr Endpunkt liegt selbst schon höher als die Endigungen des Sulcus tympanicus.

Offenbar kann also die Befestigung des Paukenfells im S. t. dem M. tensor tympani allein nicht das Gleichgewicht halten. Zum Gleichgewicht des Hammers ist vielmehr erforderlich, dass auf den oberhalb des Insertionspunkts gelegenen Theil ein gleich grosses entgegengesetzt gerichtetes Drehungsmoment wirke, wie auf den unterhalb gelegenen Griff. Man kann diese zur Herstellung des Gleichgewichts nöthige Kraft suchen

1) entweder in der Verbindung des Paukenfells mit den oberflächlichen Schichten der Haut des äusseren Gehörgangs,

2) oder in der Wirkung der hinteren Paukenfelltasche,

3) oder vielleicht in dem Zusammenwirken der Anheftungen des Hammerkopfes an die Paukenhöhlenwand durch den Ambos einerseits und anderseits durch das Lig. superius \textls{Arnoldi}. Diese Anheftungen bilden einen etwa gegen die Spitze des kurzen Fortsatzes gerichteten Winkel und drücken, wenn sie gespannt sind, diese Spitze gegen das Paukenfell.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0367,level=1]{Third division}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0367}{Div3}{351}\WHead{N}{}{}}%
\PrintInfo{\WPage{R}{0368}{Div3}{352}\WHead{N}{}{}}%
\Folio{R-0367}{Works\enspace / \enspace Third division}{rie-rest}{\PrintNumber{R-0367}{351}--\PrintNumber{R-0368}{352}}%
\centering {\LARGE Dritte Abtheilung.}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0369,level=1]{XIX. Integration and differentiation}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0369}{XIX}{353}\WHead{N}{}{}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{23}}%
\Folio{R-0369}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0369}{353}}%
\begin{center}
{\large XIX.}

\medskip
{\large Versuch einer allgemeinen Auffassung der Integration und\\
Differentiation.\WMark{*)}\PrintNote{R-0369-1}{353}{\WMark{*)}\, Diese Abhandlung trägt im Manuscript das Datum 14. Jan. 1847 und stammt also aus Riemann's Studienzeit. \textls{Riemann} dachte ohne Zweifel nicht an ihre Veröffentlichung, auch stützt sich die Betrachtung auf Grundlagen, deren Haltbarkeit er in späteren Jahren nicht mehr anerkannt haben würde. Immerhin ist die Arbeit für \textls{Riemann's} Entwicklungsgang charakteristisch, und die Resultate sind bemerkenswerth genug, um die Aufnahme in diese Sammlung zu rechtfertigen. Nachträglich hat die Aufnahme noch eine Rechtfertigung gefunden durch das Interesse, das Cayley dieser Arbeit Riemann's schenkte. (Vgl. Note on Riemann's paper „Versuch \Wdots{3}“. Mathematische Annalen Bd. 16, wo Cayley auf eine verwandte Untersuchung von sich selbst hinweist: „On a doubly infinite Series“, Quart. Journ. 1.\Sic{72} VI. p. 45--47.)}}
\end{center}

In dem folgenden Aufsatze ist der Versuch gemacht, ein Verfahren aufzustellen, mittelst dessen man aus einer gegebenen Function einer Veränderlichen eine andere Function derselben Veränderlichen ableiten könne, deren Abhängigkeit von jener ursprünglichen sich durch eine Zahl ausdrücken lässt und die für den Fall, dass diese Zahl eine ganze positive, negative oder null ist, bezüglich mit den Differentialquotienten, Integralen und der ursprünglichen Function übereinstimmt. Die Resultate der Differential- und Integral-Rechnung werden zwar als Grundlage hier vorausgesetzt, aber nicht in der Weise, dass diejenigen derselben, die für alle Differentiale und Integrale, deren Ordnung durch eine ganze Zahl ausgedrückt wird, gelten, auch auf die gebrochenen Ordnungen ausgedehnt würden; sondern sie sollen nur einerseits zur Begründung des oben angedeuteten Verfahrens benutzt werden und andrerseits als Wegweiser dienen dasselbe zu finden.

Zu diesem letzteren Zwecke wollen wir einmal die Reihe der Differentialquotienten etwas näher betrachten. Es ist klar, dass man hierbei nicht von der gewöhnlichen Definition derselben ausgehen kann, die sich auf ihr recurrentes Bildungsgesetz gründet, da man ja durch dasselbe unmöglich auf andere Glieder der Reihe, als auf solche, die ganzen Indices entsprechen, gelangen kann; man muss sich also nach%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0370}{XIX}{354}\WHead{L}{354}{XIX. Versuch einer allgemeinen Auffassung}}%
\Folio{R-0370}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0370}{354}}%
einer independenten Bestimmung derselben umsehen. Ein Mittel dazu bietet uns die Entwicklung der Function, welche aus der ursprünglichen durch Vermehrung der Veränderlichen um einen beliebigen Zuwachs entsteht, nach ganzen positiven Potenzen dieses Zuwachses dar. Denn da die bekannte Entwicklung
\[
z_{(x+h)}=\sum_{p=0}^{p=\infty}\frac{1}{1\pdot 2\Wdots{3}p}\,\frac{d^{p}z}{dx^{p}}\,h^{p}
\tag*{(1)}
\]
(wo \(z_{(x+h)}\) das bedeutet, was aus \(z_{(x)}\) wird, wenn man darin statt \(x\) \(x+h\) setzt) für jeden beliebigen Werth von \(h\) gültig ist, so müssen die Coefficienten in derselben einen ganz bestimmten Werth haben; man kann dieselben also zur Definition der Differentialquotienten verwenden. Demgemäss stellen wir folgende Definition auf: der \(n\)te Differentialquotient der Function \(z_{(x)}\) ist gleich dem Coefficienten von \(h^{n}\) in der Entwicklung von \(z_{(x+h)}\) nach ganzen positiven Potenzen von \(h\), multiplicirt in einen nach \(x\) constanten, nur von \(n\) abhängigen Factor, nämlich in \(1\pdot 2\Wdots{3}n\). Diese Betrachtungsweise der Differentialquotienten führt sehr leicht zur Feststellung einer allgemeinen Operation, in welcher die Differentiation und Integration enthalten ist und welche wir (da die Bezeichnung und Benennung derselben als die Grenze des Quotienten verschwindender Grössen bei dieser Betrachtungsweise keinen Sinn hat) durch \(\partial_{x}^{\nu}\) bezeichnen und nach dem Vorgange von \textls{Lagrange} in der Benennung „fonctions dérivées“ Ableitung benennen wollen.

Wir verstehen nämlich unter \(\partial_{x}^{\nu}z\) oder unter dem Ausdruck „\(\nu\)te Ableitung von \(z_{(x)}\) nach \(x\)“ den Coefficienten von \(h^{\nu}\) in einer nach Potenzen von \(h\), deren Exponenten um eine ganze Zahl von einander abstehen, rückwärts und vorwärts ins Unendliche fortlaufenden Entwicklung von \(z_{(x+h)}\), multiplicirt in einen nach \(x\) constanten, nur von \(\nu\) abhängigen Factor, d. h. wir definiren \(\partial_{x}^{\nu}z\) durch die Gleichung
\[
z_{(x+h)}=\sum_{\nu=-\infty}^{\nu=+\infty}k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}.
\tag*{(2)}
\]
In dieser Definition muss nun natürlich der von \(\nu\) allein abhängige Factor \(k_{\nu}\) so bestimmt werden, dass für den Fall, dass die Exponenten von \(h\) ganze Zahlen sind, die Reihe (2) in die (1) übergeht, weil nur dann die Differentialquotienten wirklich als besondere Fälle in den Ableitungen enthalten sind; sollte dies nicht möglich sein, so wäre diese Definition unserm Zwecke, eine Operation, welche die Differentiation als besondern Fall in sich schliesst, festzustellen, nicht entsprechend, und wir müssten uns also nach einem anderen Wege, ihn zu erreichen, umsehen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0371}{XIX}{355}\WHead{R}{355}{der Integration und Differentiation.}\WSig{}{23*}}%
\Folio{R-0371}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0371}{355}}%
Bevor wir aber diesen Factor zu bestimmen suchen, wollen wir erst Einiges über die Reihen von der angegebenen Form vorausschicken, da sie, wie man sieht, die Grundlagen dieses ganzen Versuchs einer Theorie der Ableitungen bilden.

Man hat wohl die Behauptung aufgestellt, man könne auf die Reihen im Allgemeinen gar keine sicheren Schlüsse gründen, sondern nur unter der Bedingung, dass man den darin vorkommenden Grössen solche Zahlenwerthe beilege, dass die Reihe convergire, d. h. dass sich ihr (wenigstens genäherter) Werth durch eine wirkliche Ziffernaddition finden lasse. Nun können wir aber, wenn, wie hier immer vorausgesetzt wird, die Coefficienten einem bestimmten Gesetze gehorchen, jeden einzelnen Theil derselben genau angeben; sie ist folglich eine in allen ihren Theilen genau begrenzte, also bestimmte Grösse; und ich sehe darin, dass der Mechanismus der Ziffernaddition nicht ausreicht, diesen ihren bestimmten Werth zu finden, keinen Grund, warum wir nicht die Gesetze, die für die Zahlengrössen als solche erwiesen sind, auf sie anwenden und die Resultate, die wir dadurch erhalten, als richtig ansehen sollten.

Um an einem Beispiele zu zeigen, dass man für eine Reihe von der Form (2) wirklich einen Werth finden kann, wollen wir durch ein Verfahren, das in vielen Fällen für diesen Zweck anwendbar ist, die Function \(x^{\mu}\) in eine nach gebrochnen Potenzen von \((x-b)\) fortlaufende Reihe entwickeln, eine Entwicklung, deren wir ohnehin im Lauf der Untersuchung bedürfen.

Die Reihe, die \(x^{\mu}\) gleich sein soll und die wir der Kürze wegen durch \(z\) bezeichnen, sei
\[
\sum_{\alpha=-\infty}^{\alpha=\infty}c_{\alpha}\,(x-b)^{\alpha}.
\]
Wenn \(z=x^{\mu}\), so ist
\[
\frac{dz}{dx}=\mu x^{\mu-1},
\]
folglich
\[
\mu z-x\,\frac{dz}{dx}=0;
\]
es muss also auch
\[
\sum\Bigl[(\mu-\alpha)\,c_{\alpha}-b\,(\alpha+1)\,c_{\alpha+1}\Bigr](x-b)^{\alpha}=0
\]
sein. Dieser Bedingung ist offenbar Genüge geleistet, sobald
\[
(\mu-\alpha)\,c_{\alpha}-b\,(\alpha+1)\,c_{\alpha+1}=0.
\]
Nun sind aber \textls{alle} Ausdrücke, welche dieser Differentialgleichung genügen, in den verschiedenen Werthen von \(kx^{\mu}\) enthalten, es muss%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0372}{XIX}{356}\WHead{L}{356}{XIX. Versuch einer allgemeinen Auffassung}}%
\Folio{R-0372}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0372}{356}}%
also die Reihe \(z\), in der das Gesetz
\[
(\mu-\alpha)\,c_{\alpha}-b\,(\alpha+1)\,c_{\alpha+1}=0
\]
stattfindet, nothwendig einem derselben gleich sein; um diesen zu finden, machen wir
\begin{gather*}
\Wdots{6}\;c_{\alpha-1}\,(x-b)^{\alpha-1}+c_{\alpha}\,(x-b)^{\alpha}=p,\\
p'=c_{\alpha+1}\,(x-b)^{\alpha+1}+c_{\alpha+2}\,(x-b)^{\alpha+2}\;\Wdots{6},
\end{gather*}
also
\[
p+p'=z=kx^{\mu};
\]
folglich
\[
\mu p-x\frac{dp}{dx}=(\mu-\alpha)\,c_{\alpha}\,(x-b)^{\alpha}=X,\quad \mu p'-x\frac{dp'}{dx}=-X.
\]
Diese Differentialgleichungen haben zum allgemeinen Integral
\begin{align*}
-\int Xx^{-\mu-1}\,dx&+k_{1}=px^{-\mu}=c_{\alpha}\,(x-b)^{\alpha}\,x^{-\mu};\\
&+c_{\alpha-1}\,(x-b)^{\alpha-1}\,x^{-\mu}\;\Wdots{8}\\
\int Xx^{-\mu-1}\,dx&+k_{2}=p'x^{-\mu}=c_{\alpha+1}\,(x-b)^{\alpha+1}\,x^{-\mu}\\
&+c_{\alpha+2}\,(x-b)^{\alpha+2}\,x^{-\mu}\;\Wdots{7}
\end{align*}
Substituirt man hierin für \(X\) seinen Werth und \(\frac{b}{y}\) für \(x\), so erhält man
\begin{align*}
px^{-\mu}&=c_{\alpha}(\mu-\alpha)\,b^{\alpha-\mu}\int y^{\mu-\alpha-1}\,(1-y)^{\alpha}\,dy+k_{1}\\
&=c_{\alpha}b^{\alpha-\mu}\,(1-y)^{\alpha}\,y^{\mu-\alpha}+c_{\alpha-1}\,b^{\alpha-1-\mu}\,(1-y)^{\alpha-1}\,y^{\mu-\alpha+1}+\Wcdots{2},\\
p'x^{-\mu}&=-c_{\alpha}\,(\mu-\alpha)\,b^{\alpha-\mu}\int y^{\mu-\alpha-1}(1-y)^{\alpha}\,dy+k_{2}\\
&=c_{\alpha+1}\,b^{\alpha+1-\mu}\,(1-y)^{\alpha+1}\,y^{\mu-\alpha-1}\\
&+c_{\alpha+2}\,b^{\alpha+2-\mu}\,(1-y)^{\alpha+2}\,y^{\mu-\alpha-2}+\Wcdots{3}
\end{align*}
In dem Falle, dass \(\mu>\alpha>-1\), verschwinden nun offenbar die Ausdrücke rechts bezüglich für \(y=0\) und \(y=1\), und die beiden Integrale werden ihnen also, das erste von \(0\) bis \(y\), das zweite von \(1\) bis \(y\) genommen, genau gleich sein, wenn dieselben zwischen diesen Grenzen continuirlich sind. Es könnte scheinen, als ob diese Bedingung verletzt wäre, so bald einige oder alle Glieder einer Reihe ins Positive oder Negative über alle Grenzen hinaus wachsen; daraus würde aber, da sich dieselben gegenseitig aufheben können, nur folgen, dass sich durch eine wirkliche Addition ein bestimmter Werth für die Reihe nicht finden lässt. Da wir nun den Schluss, als ob die Reihe in einem solchen Falle überhaupt keinen bestimmten Werth habe, nach dem Obigen nicht zugeben, so können wir die Continuität oder Discontinuität der Reihen \(px^{-\mu}\) und \(p'x^{-\mu}\) nur durch die Betrachtung der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0373}{XIX}{357}\WHead{R}{357}{der Integration und Differentiation.}}%
\Folio{R-0373}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0373}{357}}%
ihnen gleichen Integrale erfahren\WMark{*)}\PrintNote{R-0373-1}{357}{\WMark{*)}\, Behandelt man die Integrale vor der Substitution von \(\frac{b}{y}\) statt \(x\), so werden sie für \(x=0\) discontinuirlich. Man erkennt aber auch unter dieser Form leicht, dass die ihnen zugehörigen Constanten für positive und negative Werthe von \(x\) dieselben Werthe haben müssen, da der Werth der Integrale bei dem Uebergange des \(x\) von \(+\infty\) zu \(-\infty\) sich stetig ändert.}. Bekanntlich kann nun aber ein Ausdruck nur discontinuirlich werden, wenn sein Differential unendlich wird; der Ausdruck \((1-y)^{\mu-\alpha-1}y^{\alpha}\) hat aber für alle endlichen Werthe von \(y\) einen endlichen Werth, wenn die Exponenten \(\mu-\alpha-1\) und \(\alpha\) positiv sind; die Integrale ändern sich also dann stetig, und aus der Betrachtung der singulären Integrale für \(y=1\) und \(y=0\) ersieht man, dass dies auch noch stattfindet, so lange beide Exponenten grösser als \(-1\) bleiben. Es ist demnach für den Fall, dass \(\mu>\alpha>-1\) und \(y\) endlich ist\WMark{**)}\PrintNote{R-0373-2}{357}{\WMark{**)}\, Für den Fall, dass \(y=\pm\infty\), also \(x=0\), ist der Werth beider Integrale \(\infty\); folglich \(k=\infty-\infty\), d.~h. beliebig, was offenbar aus der blossen Betrachtung dieses Falles hervorgeht.},
\begin{align*}
k=zx^{-\mu}=px^{-\mu}+p'x^{-\mu}&=(\mu-\alpha)\,c_{\alpha}b^{\alpha-\mu}\int\limits_{0}^{1}(1-y)^{\mu-\alpha-1}y^{\alpha}\,dy\\
&=c_{\alpha}\,b^{\alpha-\mu}\,\frac{\varPi(\alpha)\,\varPi(\mu-\alpha)}{\varPi(\mu)}
\end{align*}
(wo \(\varPi\) das bekannte bestimmte Integral bezeichnet). Dies Resultat gilt, wie bemerkt, nur, wenn \(\mu>\alpha>-1\); es lässt sich aber auf alle Werthe von \(\mu\) und \(\alpha\) ausdehnen, wenn man das \(\varPi\) einer negativen Zahl (wie im Lauf dieser Untersuchung immer angenommen werden soll) als durch das Gesetz \(\varPi(n)=\frac{1}{n+1}\,\varPi(n+1)\) aus den positiven abgeleitet definirt. Denn erstens muss es nach dem Gesetz, welches angenommener Massen zwischen den Coefficienten der Reihe stattfindet, für jeden Werth von \(\alpha\) gelten, wenn nur einer derselben \(\lessgtr{}^{\mu}_{-1}\) ist; es ist also, wenn \(\mu\) positiv ist,
\[
kx^{\mu}=\sum_{\alpha=-\infty}^{\alpha=\infty}k\,\frac{\varPi(\mu)}{\varPi(\alpha)\,\varPi(\mu-\alpha)}\,b^{\mu-\alpha}\,(x-b)^{\alpha}
\]
oder
\[
\frac{x^{\mu}}{\varPi(\mu)}=\sum_{\alpha=-\infty}^{\alpha=\infty}\frac{b^{\mu-\alpha}}{\varPi(\mu-\alpha)}\;\frac{(x-b)^{\alpha}}{\varPi(\alpha)}\,;
\]
daraus aber erhält man durch \(n\)malige Differentiation nach \(x\)
\[
\frac{x^{\mu-n}}{\varPi(\mu-n)}=\sum\frac{b^{\mu-\alpha}}{\varPi(\mu-\alpha)}\,\frac{(x-b)^{\alpha-n}}{\varPi(\alpha-n)}\,,
\]
wodurch das Gesetz auch für negative Werthe von \(\mu\) erwiesen ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0374}{XIX}{358}\WHead{L}{358}{XIX. Versuch einer allgemeinen Auffassung}}%
\Folio{R-0374}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0374}{358}}%
Es ist also ganz allgemein
\[
\frac{x^{\mu}}{\varPi(\mu)}=\sum_{\alpha=-\infty}^{\alpha=\infty}\frac{b^{\mu-\alpha}}{\varPi(\mu-\alpha)}\;\frac{(x-b)^{\alpha}}{\varPi(\alpha)}\,.\tag*{(3)}
\]
Bemerkenswerth ist es, dass man durch diese Formel eine Reihe für \(x^{\mu}\) nicht erhält, wenn \(\mu\) eine negative ganze Zahl ist, da der Ausdruck links dann 0 wird, worauf wir später zurückkommen werden. Man sieht auch, dass es Reihen von dieser Form giebt, die der Null oder einer Constanten, für jeden Werth von \(x\), gleich sind.

Nach dieser Protestation gegen das Verdammungsurtheil, welches man den divergirenden Reihen gesprochen hat, wollen wir jetzt den eingeschlagenen Weg zur Feststellung des Begriffs der Ableitungen weiter verfolgen. Man sieht, dass der Zweck, den wir uns gesetzt haben, dass nämlich die Differentiation als besonderer Fall in der Ableitung enthalten sein soll, erfüllt ist, so bald nur die Function \(k_{\nu}\) für alle ganzen positiven Werthe von \(\nu=\frac{1}{1\pdot 2\Wdots{3}\nu}\) und für alle ganzen negativen Werthe \(=0\) ist; denn dann geht die Reihe (2) in die Reihe (1) über; dieser Bedingung kann aber offenbar durch unendlich viele verschiedene Functionen von \(\nu\) genügt werden; man kann ferner durchaus nicht annehmen, dass es nur Eine Entwicklung derselben Function nach denselben Potenzen von \(h\) gebe, d.~h. dass nur Ein System von Coefficienten einer Reihe von einer bestimmten Form einen bestimmten Werth gebe; man muss vielmehr unendlich viele verschiedene Systeme als möglich voraussetzen; wir haben also, unbeschadet unseres Zweckes, sowohl unter den verschiedenen möglichen Functionen von \(\nu\) für \(k_{\nu}\) als unter verschiedenen möglichen Systemen von Coefficienten die Wahl, und es ist offenbar am zweckmässigsten, diese Wahl womöglich so zu treffen, dass die Ableitungen noch mehreren Gesetzen gehorchen, die bei einer andern Wahl nur für Ableitungen mit ganzen Indices gültig sein würden.

Hierzu dienen folgende Betrachtungen.

Da der Ausdruck \(\Wsum k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}\) \textls{alle} in dieser Form möglichen Entwicklungen \(z_{(x+h)}\) umfassen \textls{soll}, so muss
\[
\frac{d\,\Wsum k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}}{dh}=\Wsum k_{\nu}\,\nu\,\partial_{x}^{\nu}z\,h^{\nu-1}
\]
alle in dieser Form möglichen Entwicklungen von \(\frac{dz_{(x+h)}}{dh}\) umfassen, und ebenso
\[
\frac{d\,\Wsum k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}}{dx}=\Wsum k_{\nu}\,\frac{d\partial_{x}^{\nu}z}{dx}\,h^{\nu}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0375}{XIX}{359}\WHead{R}{359}{der Integration und Differentiation.}}%
\Folio{R-0375}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0375}{359}}%
\noindent alle Entwicklungen dieser Form von \(\frac{dz_{(x+h)}}{dx}\). Bekanntlich sind nun \(\frac{dz_{(x+h)}}{dh}\) und \(\frac{dz_{(x+h)}}{dx}\) identisch; beide Ausdrücke umfassen also genau dieselben Reihen; es müssen also auch \(k_{\nu+1}(\nu+1)\,\partial_{x}^{\nu+1}z\) und \(k_{\nu}\frac{d\partial_{x}^{\nu}z}{dx}\) genau dieselben Werthe haben, d.~h. sie sind einander gleich; setzt man nun \(k_{\nu+1}(\nu+1)=k_{\nu}\), was der obigen Hauptbedingung offenbar nicht widerspricht, da für ganze Werthe von \(\nu\) vermöge derselben dies Gesetz stattfinden muss, so erreicht man dadurch, dass auch für die Ableitungen mit gebrochenen Indices
\[
\partial_{x}^{\nu+1}z=\frac{d\partial_{x}^{\nu}z}{dx}
\]
ist und folglich allgemein, wenn \(n\) eine ganze Zahl ist,
\[
\partial_{x}^{\nu+n}z=\frac{d^{n}\partial_{x}^{\nu}z}{dx^{n}}\,.\tag*{(4)}
\]

Aus dem angenommenen Gesetze für \(k_{\nu}\) folgt, dass
\[
\varPi(\nu)\,k_{\nu}=\varPi(\nu+1)\,k_{(\nu+1)}
\]
ist, es hat also die Function \(\varPi(\nu)k_{\nu}\), die wir durch \(l_{\nu}\) bezeichnen wollen, für alle Werthe von \(\nu\), die um ganze Zahlen von einander abstehen, stets denselben Werth. Wir können daher für die zweckmässigste Wahl der Function \(l_{\nu}\) nicht mehr aus der Betrachtung einer einzelnen Entwicklungsform, sondern nur aus der Combination verschiedener Schlüsse ziehen; demgemäss wollen wir versuchen, ob wir sie so wählen können, dass \(\partial_{x}^{\nu}\partial_{x}^{\mu}z=\partial_{x}^{\nu+\mu}z\) ist.

Lässt man zu diesem Zwecke \(x\) in der Formel (2) noch einmal wachsen, und bezeichnet man diesen Zuwachs durch \(k\), so ist
\[
(\alpha)\Wdots{2}\,z_{(x+h+k)}=\sum_{\mu=-\infty}^{\mu=\infty}\;\sum_{\nu=-\infty}^{\nu=\infty}l_{\mu}\,l_{\nu}\,\partial_{x}^{\mu}\partial_{x}^{\nu}z\,\frac{k^{\mu}}{\varPi(\mu)}\,\frac{h^{\nu}}{\varPi(\nu)}
\]
und dieser Ausdruck bezeichnet alle nach denselben Potenzen von \(h\) und \(k\) möglichen Entwicklungen von \(z_{(x+h+k)}\). Es ist aber auch
\begin{align*}
(\beta)\Wdots{2}\,z_{(x+h+k)}&=\sum_{\mu+\nu=-\infty}^{\mu+\nu=\infty}l_{(\mu+\nu)}\,\partial_{x}^{\mu+\nu}z\,\frac{(h+k)^{\mu+\nu}}{\varPi(\mu+\nu)}\\
&=\sum_{\mu=-\infty}^{\mu=\infty}\;\sum_{\nu=-\infty}^{\nu=\infty}l_{(\mu+\nu)}\,\partial_{x}^{\mu+\nu}z\,\frac{h^{\nu}\,k^{\mu}}{\varPi(\nu)\,\varPi(\mu)}\ \text{[vermöge (3)].}
\end{align*}
Nun bezeichnet der letzte Ausdruck \((\beta)\) zwar nicht alle möglichen Entwicklungen dieser Form von \(z_{(x+h+k)}\), da die Gleichung (3) nur%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0376}{XIX}{360}\WHead{L}{360}{XIX. Versuch einer allgemeinen Auffassung}}%
\Folio{R-0376}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0376}{360}}%
Eine Entwicklung von \(\frac{(h+k)^{\mu+\nu}}{\varPi(\mu+\nu)}\) giebt, ohne dass dies die einzig mögliche zu sein brauchte; es müssen aber alle in ihm enthaltenen Entwicklungen auch in \((\alpha)\) enthalten sein; stellt man also für die Function \(l\) das Gesetz \(l_{(\mu+\nu)}=l_{\mu}\,l_{\nu}\) auf, so werden alle Werthe von \(\partial_{x}^{\mu+\nu}z\) auch Werthe von \(\partial_{x}^{\mu}\,\partial_{x}^{\nu}z\) sein, obgleich der letzte Ausdruck auch noch andere Werthe haben kann.

Es ist also
\[
\partial_{x}^{\mu}\,\partial_{x}^{\nu}z=\partial_{x}^{\mu+\nu}z\tag*{(5)}
\]
unter der ausgesprochenen Beschränkung.

Aus \(l_{(\mu+\nu)}=l_{(\mu)}\,l_{(\nu)}\) folgt aber
\[
l_{(\mu+\nu+\pi)}=l_{(\mu+\nu)}\,l_{\pi}=l_{\mu}\,l_{\nu}\,l_{\pi}
\]
und allgemein, dass das Product der \(l\) verschiedener Zahlen gleich ist dem \(l\) ihrer Summe, oder wenn man die einzelnen Factoren einander gleich setzt \(l_{(m\nu)}=l_{(\nu)}^{m}\), so oft \(m\) eine ganze Zahl ist; bezeichnet man nun \(\frac{m\nu}{n}\) durch \(\pi\), so ist
\[
l_{m\nu}=l_{n\pi}=l_{\nu}^{m}=l_{\pi}^{n}\ \text{ oder }\ l_{\left(\frac{m}{n}\,\nu\right)}=l_{\nu}^{\frac{m}{n}}\,.
\]
Das Gesetz \(l_{\mu\nu}=l_{\nu}^{\mu}\) ist also für alle rationalen Werthe von \(\mu\), und folglich (nach dem bekannten Gesetz der Interpolation) allgemein gültig. Da nun für ganze Werthe von \(\nu\) \(l_{\nu}=1\) sein muss, so ist \(l_{\nu}=1^{\nu}\).

Sollen demnach die Gesetze (4) und (5) für die Ableitungen im Allgemeinen gelten, und die Differentiation in der Ableitung als besonderer Fall enthalten sein, so müssen wir die Ableitungen unter denjenigen Functionen von \(x\) wählen, die der Gleichung
\[
z_{(x+h)}=\sum\frac{1^{\nu}\,h^{\nu}}{\varPi(\nu)}\,\partial_{x}^{\nu}z=\sum\frac{h^{\nu}}{\varPi(\nu)}\,\partial_{x}^{\nu}z
\]
genügen. Diese Wahl wird am zweckmässigsten auf diejenigen unter ihnen fallen, welche am geschmeidigsten für die Rechnung sind; versucht man aber die Entwicklung einiger Functionen von \(x+h\) in Reihen, die nach gebrochenen Potenzen von \(h\) fortlaufen, so wird man sehen, dass am leichstesten\Sic{73} und einfachsten Entwicklungen in solche Reihen sind, in denen der Coefficient von \(\frac{h^{\nu+1}}{\varPi(\nu+1)}\) das Differential des Coefficienten von \(\frac{h^{\nu}}{\varPi(\nu)}\) ist: wir wollen also obige Begrenzung der Ableitungen dahin beschränken, dass das Zeichen \(\partial_{x}^{\nu}z\) den Coefficienten von \(\frac{h^{\nu}}{\varPi(\nu)}\) nicht in allen möglichen Entwicklungen von \(z_{(x+h)}\) bezeichnen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0377}{XIX}{361}\WHead{R}{361}{der Integration und Differentiation.}}%
\Folio{R-0377}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0377}{361}}%
soll, sondern nur in solchen, in denen der Coefficient von \(\frac{h^{\nu+1}}{\varPi(\nu+1)}\) das Differential des Coefficienten von \(\frac{h^{\nu}}{\varPi(\nu)}\) ist\WMark{*)}\PrintNote{R-0377-1}{361}{\WMark{*)}\, Aus (4) folgt zwar, dass wenn \(\displaystyle\sum \partial_x^{\nu} z\,\frac{h^{\nu}}{\varPi(\nu)}\) eine Entwicklung von \(z_{(x+h)}\) ist, \(\displaystyle\sum \frac{d\,\partial_x^{\nu} z}{dx}\,\frac{h^{\nu+1}}{\varPi(\nu+1)}\) ebenfalls eine Entwicklung von \(z_{(x+h)}\) ist, aber nicht dass diese beiden Entwicklungen identisch sind. Durch die gemachte Annahme erreicht man auch, dass die Ableitungen mit ganzen negativen Indices, die nach dem Bisherigen noch gar keinen Sinn hatten, mit den Integralen zusammenfallen, wie weiter unten bewiesen werden wird.}.

Hieraus folgt zunächst, dass \textls{Ein} Werth von \(\partial_x^{\nu} z\) nur einer Entwicklung angehören kann; denn gesetzt, ein Werth von \(\partial_x^{\nu} z\), \(p_{\nu}\), gehörte zwei Entwicklungen, \(a\) und \(b\), an, so müssten diese beiden Entwicklungen in allen folgenden Gliedern übereinstimmen, da diese durch Differentiation aus \(p_{\nu}\) entstehen. Bezeichnen wir nun die vorhergehenden Glieder in \(a\) durch \(p_{\nu-1}, p_{\nu-2}\Wdots{3}\), in \(b\) durch \(q_{\nu-1}, q_{\nu-2}\Wdots{3}\), so müssen \(p_{\nu-1}\) und \(q_{\nu-1}\) beide zum Differential \(p_{\nu}\) haben; sie können also nur um eine Constante verschieden sein, d. h.
\[
q_{\nu-1} = p_{\nu-1} + K_1 ,
\]
\noindent ebenso muss
\[
q_{\nu-2} = p_{\nu-2} + K_1 x + K_2 ,\quad q_{\nu-3} = p_{\nu-3} + K_1 \frac{x^2}{\varPi(2)} + K_2 x + K_3
\]
\noindent sein. Die Entwicklung \(b\) ist also
\[
= a + \sum_{m=\infty}^{m=1} K_m \sum_{n=0}^{n=\infty} \frac{x^n}{\varPi(n)}\,\frac{h^{\nu-n-m}}{\varPi(\nu-n-m)} = a + \sum_{m=\infty}^{m=1} K_m \frac{(x+h)^{\nu-m}}{\varPi(\nu-m)};
\]
\noindent nun soll aber für alle Werthe von \((x+h)\) \(a=b\) sein, was bekanntlich nur stattfinden kann, wenn alle Constanten null sind; dann aber sind beide Entwicklungen identisch.

Ist \(p_{\nu}\) ein Werth von \(\partial_x^{\nu} z\), so ist \(p_{\nu} + K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\) (wo \(n\) positiv und ganz und \(K\) eine endliche Constante ist) ebenfalls ein Werth desselben; denn die Reihe
\[
\begin{aligned}
\sum \biggl(p_{\nu} + K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\biggr)\frac{h^{\nu}}{\varPi(\nu)} &= \sum p_{\nu}\frac{h^{\nu}}{\varPi(\nu)} + K\frac{(x+h)^{-n}}{\varPi(-n)}\\
&= \sum p_{\nu}\frac{h^{\nu}}{\varPi(\nu)} = z_{(x+h)},
\end{aligned}
\]
\noindent und es findet in ihr das Gesetz statt
\[
\frac{d\biggl(p_{\nu} + K\frac{x^{-\nu-n}}{\varPi(\nu-n)}\biggr)}{dx}\Sic{74} = p_{\nu+1} + K\frac{x^{-\nu-n-1}}{\varPi(-\nu-n-1)}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0378}{XIX}{362}\WHead{L}{362}{XIX. Versuch einer allgemeinen Auffassung}}%
\Folio{R-0378}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0378}{362}}%
\noindent Den Inbegriff aller Werthe von \(\partial_x^{\nu} z\), die sich durch Addition von Ausdrücken von der Form \(K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\) aus einander ableiten lassen, wollen wir ein \textls{System} von Werthen nennen; es sind also alle Werthe von \(\partial_x^{\nu} z\), die demselben Systeme angehören, in dem Ausdruck
\[
p_{\nu} + \sum_{n=\infty}^{n=1} K_n \frac{x^{-\nu-n}}{\varPi(-\nu-n)} \tag*{(6)}
\]
\noindent enthalten (wo \(K_n\) endliche Constanten bedeuten).

Wir wollen nun einen Werth von \(\partial_x^{\nu} z\) zu bestimmen suchen.

Bekanntlich ist
\[
z_{(x)} = z_{(k)} + \Bigl(\frac{dz}{dx}\Bigr)_{(k)}(x-k) + \Bigl(\frac{d^2 z}{dx^2}\Bigr)_{(k)}\frac{(x-k)^2}{1\pdot 2} + \Wcdots{4},
\]
\noindent sobald \(z_{(x)}\) zwischen den Grenzen \(x\) und \(k\) continuirlich ist; setzt man hierin \(x+h\) für \(x\) und entwickelt die Glieder der Reihe mittels (3) nach Potenzen von \(h\), so erhält man
\[
\begin{aligned}
z_{(x+h)} = \sum_{\mu=-\infty}^{\mu=\infty}\frac{h^{\mu}}{\varPi(\mu)}\biggl(z_{(k)}\frac{(x-k)^{-\mu}}{\varPi(-\mu)} &{}+ \Bigl(\frac{dz}{dx}\Bigr)_{(k)}\frac{(x-k)^{-\mu+1}}{\varPi(-\mu+1)}\\
&{}+ \Bigl(\frac{d^2 z}{dx^2}\Bigr)_{(k)}\frac{(x-k)^{-\mu+2}}{\varPi(-\mu+2)} + \Wcdots{4}\biggr)
\end{aligned}
\]
\noindent und in dieser Reihe ist der Coefficient von \(\frac{h^{\mu}}{\varPi(\mu)}\) das Differential des Coefficienten von \(\frac{h^{\mu-1}}{\varPi(\mu-1)}\); er ist folglich ein Werth von \(\partial_x^{\mu} z\), den wir durch \(p_{\mu}\) bezeichnen wollen. Differentiirt man nach \(k\), so erhält man
\[
\frac{dp_{\mu}}{dk} = - z_{(k)}\frac{(x-k)^{-\mu-1}}{\varPi(-\mu-1)},\ \text{folglich}\ p_{\mu} = \int - z_{(k)}\frac{(x-k)^{-\mu-1}}{\varPi(-\mu-1)}\,dk.
\]
\noindent Nun verschwinden alle Glieder der obigen Reihe für \(k=x\); das Integral wird also von \(k\) bis \(x\)\Sic{75} genommen \(=p_{\mu}\) sein, wenn es zwischen den Grenzen continuirlich ist; dies ist aber, da \(z\) zwischen den Grenzen \(x\) und \(k\) continuirlich sein soll und \(-\mu-1>-1\), offenbar der Fall und es ist also
\[
\int\limits_{x}^{k} - z_{(k)}\frac{(x-k)^{-\mu-1}}{\varPi(-\mu-1)}\,dk = \frac{1}{\varPi(-\mu-1)}\int\limits_{k}^{x}(x-t)^{-\mu-1} z_{(t)}\,dt \tag*{(7)}
\]
\noindent ein Werth von \(\partial_x^{\mu} z\), sobald \(z\) zwischen den Grenzen \(x\) und \(k\) continuirlich und \(\mu\) negativ ist. Der derselben Entwicklnng\Sic{76} angehörige Werth von \(\partial_x^{\mu-n} z\) ist gleich
\[
\frac{1}{\varPi(-\mu+n-1)}\int\limits_{k}^{x}(x-t)^{-\mu+n-1} z_{(t)}\,dt.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0379}{XIX}{363}\WHead{R}{363}{der Integration und Differentiation.}}%
\Folio{R-0379}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0379}{363}}%
\noindent Man sieht leicht, dass, je nachdem man dem \(k\) verschiedene Werthe giebt, verschiedene Entwicklungen von \(z_{(x+h)}\) daraus hervorgehen, aber alle diese Entwicklungen gehören demselben Systeme an. Denn aus dem Werth
\[
\frac{1}{\varPi(-\mu-1)}\int\limits_{k}^{x}(x-t)^{-\mu-1} z_{(t)}\,dt
\]
\noindent geht offenbar
\[
\frac{1}{\varPi(-\mu-1)}\int\limits_{k_1}^{x}(x-t)^{-\mu-1} z_{(t)}\,dt
\]
\noindent hervor durch Addition von
\[
\frac{1}{\varPi(-\mu-1)}\int\limits_{k_1}^{k}(x-t)^{-\mu-1} z_{(t)}\,dt = \sum_{n=0}^{n=\infty}\frac{x^{-\mu-1-n}}{\varPi(-\mu-1-n)}\int\limits_{k_1}^{k}\frac{(-t)^{n}}{\varPi(n)}\, z_{(t)}\,dt;
\]
\noindent da nun \(z\) zwischen \(x\) und \(k_1\) und also auch zwischen \(k\) und \(k_1\) continuirlich ist, so sind alle jene Integrale endliche und zwar nach \(x\) constante Grössen. Man wird demnach durch das angewandte Verfahren stets auf dasselbe System von Werthen gelangen; beschränken wir also den Begriff der Ableitungen auf dies System von Werthen, so haben wir die Bestimmung derselben auf bekannte Werthe zurückgeführt und werden mittels dieser Definition die Eigenschaften derselben und ihre Werthe für bestimmte Functionen ableiten können.

Es ist demnach
\[
\partial_x^{\nu} z = \frac{1}{\varPi(-\nu-1)}\int\limits_{k}^{x}(x-t)^{-\nu-1} z_{(t)}\,dt + \sum_{n=\infty}^{n=1} K_n \frac{x^{-\nu-n}}{\varPi(-n-\nu)}, \tag*{1.}
\]
\noindent wenn \(K_n\) endliche willkürliche Constanten sind\WMark{*)}\PrintNote{R-0379-1}{363}{\WMark{*)}\, Alle diese willkürlichen Functionen wollen wir durch \(\varphi_{\nu}\) bezeichnen; wir machen zugleich darauf aufmerksam, dass (wenn \(n\) positiv und ganz) jede Function \(\varphi_{\nu}\) auch eine Function \(\varphi_{\nu-n}\) ist.}, \(\nu\) negativ, und \(z\) zwischen den Grenzen \(x\) und \(k\) continuirlich ist; für einen Werth von \(\nu\) aber, der \(>0\) ist, bezeichnet \(\partial_x^{\nu} z\) dasjenige, was aus \(\partial_x^{\nu-m} z\) (wo \(m>\nu\)) durch \(m\)malige Differentiation nach \(x\) hervorgeht\WMark{**)}\PrintNote{R-0379-2}{363}{\WMark{**)}\, Die Definition
\[
\partial_x^{\nu} z = \sum_{n=0}^{n=\infty}\Bigl(\frac{d^{n} z_{(x)}}{dx^{n}}\Bigr)_{k}\frac{(x-k)^{n-\nu}}{\varPi(n-\nu)} + \varphi_{\nu},
\]
welche mit der gegebenen identisch ist, würde zwar für alle Werthe von \(\nu\) gelten; wir haben ihr aber die gewählte ihrer grösseren Geschmeidigkeit wegen vorgezogen.}, ein Werth, welcher stets auch der Gleichung%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0380}{XIX}{364}\WHead{L}{364}{XIX. Versuch einer allgemeinen Auffassung}}%
\Folio{R-0380}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0380}{364}}%
\[ z_{(x+h)}=\sum_{n=\infty}^{n=1}\frac{h^{\nu-n}}{\varPi(\nu-n)}\int^{(n)}\partial_x^{\nu}z\,dx^n+\frac{h^{\nu}}{\varPi(n)}\Sic{77}\,\partial_x^{\nu}z+\sum_{n=1}^{n=\infty}\frac{h^{\nu+n}}{\varPi(\nu+n)}\,\frac{d^n\partial_x^{\nu}z}{dx^n} \tag*{2.} \]
genügen muss\WMark{*)}\PrintNote{R-0380-1}{364}{\WMark{*)}\, Ob die obige Formel 1. alle Werthe enthält, die dieser Gleichung genügen, hängt offenbar davon ab, ob die Functionen \(\varphi_{\nu}\) die einzigen sind, welche, statt \(\partial_x^{\nu}z\) substituirt, die Reihe 2. zu Null machen. Nun lässt sich zwar ohne Schwierigkeit zeigen, dass keine algebraische Function von \(x\), die nicht in \(\varphi_{\nu}\) enthalten ist, dies leistet; ob aber überhaupt keine Function dieser Bedingung genügt, darüber konnte ich bis jetzt zu keinem Resultat gelangen.}. Hieraus folgt
\[ \partial_x^{-m}z=\int_k^{x\,(m)}z_{(t)}\,dt^m+\sum_{n=m}^{n=1}K_n\,\frac{x^{-n+m}}{\varPi(-n+m)} \tag*{3.} \]
und
\[ \partial_x^{0}z=z \tag*{4.} \]
\[ \partial_x^{m}z=\frac{d^m z}{dx^m}, \tag*{5.} \]
ferner
\[ \partial_x^{\mu}\partial_x^{\nu}z=\partial_x^{\nu+\mu}z+\varphi_{\mu}. \tag*{6.} \]
Jeder Werth von \(\partial_x^{\nu+\mu}z\) ist also auch ein Werth von \(\partial_x^{\mu}\partial_x^{\nu}z\).

Das Umgekehrte findet aber nur statt, wenn \(\mu\) eine ganze positive oder \(\nu\) eine ganze negative Zahl ist. In diesem Falle sind also beide Ausdrücke identisch. Aus der Definition folgt noch (wenn \(c\) eine Constante bedeutet)
\[ \partial_x^{\nu}(p+q)=\partial_x^{\nu}p+\partial_x^{\nu}q \tag*{7.} \]
\[ \partial_x^{\nu}(cp)=c\,\partial_x^{\nu}p \tag*{8.} \]
\[ \partial_{x+c}^{\nu}z=\partial_x^{\nu}z \tag*{9.} \]
\[ \partial_{cx}^{\nu}z=\partial_x^{\nu}z\,c^{-\nu}. \tag*{10.} \]
Zwei Werthe von \(\partial_x^{\nu}z\) und \(\partial_x^{\mu}z\), in denen die Constanten \(K\), \(K_1\), etc. sämmtlich einander gleich sind, sollen correspondirende Werthe heissen. Alle derselben Entwicklung von \(z_{(x+h)}\) angehörigen Werthe sind correspondirende.

Wir wollen nun zu der Bestimmung der Ableitungen bestimmter Functionen von \(x\) übergehen. Dabei kann es natürlich nur darauf ankommen, einen Werth \textls{Einer} Ableitung zu finden, da sich aus diesem ihr allgemeiner Werth durch Addition der Function \(\varphi\) sofort ergiebt, und zwar wird dieser Werth, wenn die Umformung des Ausdrucks 1. überhaupt etwas nützen soll, ein einfacherer, als dieser Ausdruck, also eine explicite Function von \(x\) in endlicher Form sein%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0381}{XIX}{365}\WHead{R}{365}{der Integration und Differentiation.}}%
\Folio{R-0381}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0381}{365}}%
müssen. Diese Umformung wird also im Allgemeinen darin bestehen, dass man das \(x\) aus dem Integralzeichen herauszuschaffen sucht.

Betrachten wir nun zuerst die Function \(x^{\mu}\).

Ist \(\mu\) positiv, so ist \(x^{\mu}\) für alle Werthe von \(x\) continuirlich; es wird also
\[ \frac{1}{\varPi(-\nu-1)}\int_0^x(x-t)^{-\nu-1}\,t^{\mu}\,dt \]
immer ein Werth von \(\partial_x^{\nu}(x^{\mu})\) sein; dies Integral ist aber
\[ =\frac{1}{\varPi(-\nu-1)}\int_0^1 x^{\mu-\nu}(1-y)^{-\nu-1}\,y^{\mu}\,dy=\frac{\varPi(\mu)}{\varPi(\mu-\varrho)}\Sic{78}\,x^{\mu-\nu}. \]
Da das \(m\)te Differential hiervon \(\frac{\varPi(\mu)}{\varPi(\mu-\nu-m)}\,x^{\mu-\nu-m}=\partial_x^{\nu+m}(x^{\mu})\) ist, (4), so ist für jeden Werth von \(\nu\)
\[ \partial_x^{\nu}(x^{\mu})=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\,x^{\mu-\nu}+\varphi_{\nu}. \]
Ist \(\mu\) negativ, so ist \(x^{\mu}\) für \(x=0\) discontinuirlich, für alle andern Werthe aber continuirlich; in dem Ausdrucke 1. müssen also \(x\) und \(k\) stets gleiches Zeichen haben. Nun erhält man aber durch \(m\)malige partielle Integration
\begin{gather*}
\frac{1}{\varPi(-\nu-1)}\int_k^x(x-t)^{-\nu-1}\,t^{\mu}\,dt\\
=\frac{\varPi(\mu)}{\varPi(-\nu-1-m)\,\varPi(\mu+m)}\int_k^x(x-t)^{-\nu-1-m}\,t^{\mu+m}\,dt+\varphi_{\nu},
\end{gather*}
so lange \(-\nu-m>0\) ist, wodurch sich also, wenn \(-\nu>-\mu\) ist, diejenigen Integrale, worin \(\mu<-1\) ist, auf solche zurückführen lassen, in denen der Exponent von \(t\mathrel{\overset{=}{>}}-1\) ist; ist er \(>-1\), so gehört
\[ \int_0^k(x-t)^{-\nu-1-m}\,t^{\mu+m}\,dt \]
zu den Functionen \(\varphi_{\nu}\), und es ist also
\[ \frac{\varPi(\mu)}{\varPi(-\nu-1-m)\,\varPi(\mu+m)}\int_0^x(x-t)^{-\nu-1-m}\,t^{\mu+m}\,dt=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\,x^{\mu-\nu} \]
ein Werth von \(\partial_x^{\nu}(x^{\mu})\), wenn \(-\nu>-\mu\), welches Resultat nach dem Gesetze \(\partial_x^{\nu+1}z=\frac{d\,\partial_x^{\nu}z}{dx}\) für jedes \(\nu\) gelten muss.

Ist aber \(\mu+m=-1\), so ist%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0382}{XIX}{366}\WHead{L}{366}{XIX. Versuch einer allgemeinen Auffassung etc.}}%
\Folio{R-0382}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0382}{366}}%
\begin{align*}
\int_k^x(x-t)^{-\nu-1-m}t^{\mu+m}\,dt&=\log x\,x^{\mu-\nu}-\log k\,x^{\mu-\nu}+\int_k^x\frac{(x-t)^{\mu-\nu}-x^{\mu-\nu}}{t}\,dt\\
&=\log x\,x^{\mu-\nu}+\int_0^x\frac{(x-t)^{\mu-\nu}-x^{\mu-\nu}}{t}\,dt+\varphi_{\nu}\\
&=\log x\,x^{\mu-\nu}+x^{\mu-\nu}\int_0^1\frac{y^{\mu-\nu}-y}{1-y}\,dt\Sic{79}\\
&=\log x\,x^{\mu-\nu}-(\varPsi(\mu-\nu)-\varPsi(0))\,x^{\mu-\nu}.
\end{align*}
Verallgemeinert man auch das hieraus erhaltene Resultat durch Differentiation, so hat man folgende Werthe für \(\partial_x^{\nu}(x^{\mu})\),
\[ \partial_x^{\nu}(x^{\mu})=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\,x^{\mu-\nu}, \tag*{11.} \]
wenn \(\mu\) nicht eine negative ganze Zahl ist;
\[ \partial_x^{\nu}(x^{\mu})=\frac{\varPi(\mu)}{\varPi(-1)}\,\frac{1}{\varPi(\mu-\nu)}\Bigl[\log x\,x^{\mu-\nu}-(\varPsi(\mu-\nu)-\varPsi(0))\,x^{\mu-\nu}\Bigr], \tag*{12.} \]
wennn\Sic{80} \(\mu\) eine ganze negative Zahl ist.

Es ist zu bemerken, dass aus der Formel 12. die Formel 11. hervorgeht, sobald man nur die Constanten, die für diesen Fall \(\frac{\infty}{\infty}\) werden, einer geeigneten Behandlung unterwirft, was auch in dem Fall geschehen muss, wo \((\mu-\nu)\) und \(\mu\) beide ganze negative Zahlen sind. Man übersieht leicht, dass die aus diesen Formeln für verschiedene Werthe von \(\nu\) hervorgehenden Werthe correspondirende sind; dies ist auch der Grund, warum wir in 12. nicht, wie wir es für den Fall \(\mu=\) einer negativen ganzen Zahl konnten, den blos \(x^{\mu-\nu}\) enthaltenden Theil in die Function \(\varphi_{\nu}\) einschlossen.

Wendet man ein ähnliches Verfahren auf \(e^x\) an, so erhält man
\[ \partial_x^{\nu}(e^x)=\frac{1}{\varPi(-\nu-1)}\int_{-\infty}^x e^t(x-t)^{-\nu-1}dt=\frac{1}{\varPi(-\nu-1)}\,e^x\int_0^{\infty}e^{-y}y^{-\nu-1}dy=e^x. \tag*{13.} \]

Die Ableitungen von \(\log x\) ergeben sich durch dieselbe Methode, noch leichter aber und zwar sogleich für alle Werthe von \(\nu\) aus 6. und 12.
\[ \partial_x^{\nu}(\log x)=\partial_x^{\nu}\partial_x^{-1}x^{-1}=\frac{1}{\varPi(-\nu)}\Bigl(\log x\,x^{-\nu}-[\varPsi(-\nu)-\varPsi(0)]\,x^{-\nu}\Bigr). \tag*{14.} \]

Durch Anwendung der Regeln 7 bis 10 findet man aus 13. und 14. mit der grössten Leichtigkeit auch die Ableitungen von \(\sin x\), \(\cos x\), \(\mathrm{tg}\,x\) und \(\mathrm{arc}\,(\mathrm{tg}=x)\).

Schliesslich bemerken wir noch, dass sich die aufgestellte Theorie mit derselben Sicherheit auch auf den Fall ausdehnen lässt, wo man den in Rede stehenden Grössen imaginäre Werthe beilegt.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0383,level=1]{XX. Residual charge in electrical condensers}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0383}{XX}{367}\WHead{N}{}{}}%
\Folio{R-0383}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0383}{367}}%
\begin{center}
XX.

Neue Theorie des Rückstandes in electrischen Bindungsapparaten.\WMark{*)}\PrintNote{R-0383-1}{367}{\WMark{*)}\, Die hier mitgetheilte Abhandlung stammt aus dem Jahre 1854; ihre Veröffentlichung unterblieb wahrscheinlich, weil der Verfasser nicht gern auf eine ihm angerathene Abänderung derselben eingehen wollte.}

1.

\textbf{Vorbemerkung.}
\end{center}

Herrn Professor \textls{Kohlrausch} ist es gelungen, die Bildung des Rückstandes in electrischen Bindungsapparaten scharfen Messungen zu unterwerfen und darauf eine den Beobachtungen genügende Theorie dieser Erscheinung zu gründen, welche in \textls{Poggendorff}'s Annalen\WMark{**)}\PrintNote{R-0383-2}{367}{\WMark{**)}\, Bd. 91. pag. 56.} veröffentlicht worden ist. Die Genauigkeit dieser Messungen reizte mich, ein aus andern Gründen wahrscheinliches Gesetz für die Bewegungen der Electricität an denselben zu prüfen; in der Form, welche ihm für diesen Zweck gegeben wurde, ist es auf die Bewegungen der Electricität in allen ponderabeln Körpern anwendbar, jedoch nur unter der Voraussetzung, dass die in Betracht kommenden ponderabeln Körper gegen einander ruhen und keine merklichen thermischen und magnetischen (oder voltainductorischen) Wirkungen und Einflüsse stattfinden. Behufs unbeschränkter Anwendbarkeit bedarf es noch einer Umarbeit und Ergänzung, mit welcher ich mich an einem andern Orte beschäftigen werde.

Im folgenden Aufsatze, welcher einem Schreiben an Herrn Professor \textls{Kohlrausch} entnommen ist, ist diese neue Theorie des electrischen Rückstandes indess nicht selbstständig, sondern im Anschlusse an seine Theorie entwickelt worden; ich war bestrebt, jene Theorie, nicht geradeswegs die Erscheinungen auf sie zurückzuführen. Ich habe daher die von Herrn Professor \textls{Kohlrausch} in seiner Abhandlung gebrauchten%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0384}{XX}{368}\WHead{L}{368}{XX. Neue Theorie des Rückstandes}}%
\Folio{R-0384}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0384}{368}}%
Begriffe: electrisches Moment der isolirenden Wand, Spannung, Gesammtladung, disponible Ladung, Rückstand, überall durch die hier zu Grunde gelegten Begriffe ausgedrückt und auch sonst in mancher Hinsicht die dortige Betrachtungsweise berücksichtigt.

\begin{center}
2.

\textbf{Das der Rechnung zu Grunde gelegte Gesetz.}
\end{center}

Es bezeichne \(t\) die Zeit, \(x\), \(y\), \(z\) rechtwinklige Coordinaten, \(\varrho\) die Dichtigkeit der Spannungselectricität zur Zeit \(t\) im Punkte \((x,\ y,\ z)\), \(u\) den \(4\pi\)ten Theil des (\textls{Gauss}'schen) Potentials aller wirkenden electrischen Massen im Punkte \((x,\ y,\ z)\) zur Zeit \(t\), also die Grösse
\[
\frac{1}{4\,\pi}\int\frac{\varrho'\,dx'\,dy'\,dz'}{\sqrt{(x-x')^2+(y-y')^2+(z-z')^2}},
\]
wenn \(\varrho'\,dx'\,dy'\,dz'\) die Spannungselectricität des Elements \(dx'\,dy'\,dz'\) zur Zeit \(t\) bedeutet. Man hat dann
\[
\frac{\partial^2 u}{\partial x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{d z^2}\Sic{81}=-\,\varrho.
\]

Die hier anzuwendenden Gesetze für die Bewegungen der Electricität im Innern eines homogenen ponderabeln Körpers unter den erwähnten Umständen sind nun folgende:

I. Die electromotorische Kraft im Punkte \((x,\ y,\ z)\) zur Zeit \(t\) setzt sich zusammen aus zwei Bestandtheilen, aus einem dem \textls{Coulomb}schen Gesetz gemässen, dessen Componenten proportional
\[
-\frac{\partial\,u}{\partial\,x},\ -\frac{\partial\,u}{\partial\,y},\ -\frac{\partial\,u}{\partial\,z}
\]
sind, und einem andern, dessen Componenten proportional sind
\[
-\frac{\partial\,\varrho}{\partial\,x},\ -\frac{\partial\,\varrho}{\partial\,y},\ -\frac{\partial\,\varrho}{\partial\,z},
\]
so dass ihre Componenten gleichgesetzt werden können
\[
-\frac{\partial\,u}{\partial\,x}-\beta\beta\frac{\partial\varrho}{\partial\,x},\ -\frac{\partial u}{\partial\,y}-\beta\beta\frac{\partial\varrho}{\partial y},\ -\frac{\partial u}{\partial z}-\beta\beta\frac{\partial\varrho}{\partial z},
\]
wo \(\beta\beta\) nur von der Natur des ponderabeln Körpers abhängt.

II. Die Stromintensität ist der electromotorischen Kraft proportional, also
\[
-\frac{\partial u}{\partial x}-\beta\beta\frac{\partial\varrho}{\partial x}=\alpha\xi,\ -\frac{\partial u}{\partial y}-\beta\beta\frac{\partial\varrho}{\partial y}=\alpha\eta,\ -\frac{\partial u}{\partial z}-\beta\beta\frac{\partial\varrho}{\partial z}=\alpha\zeta,
\]
wenn \(\alpha\) eine von der Natur des ponderabeln Körpers abhängige Constante und \(\xi\), \(\eta\), \(\zeta\) die Componenten der Stromintensität sind.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0385}{XX}{369}\WHead{R}{369}{in electrischen Bindungsapparaten.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{24}}%
\Folio{R-0385}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0385}{369}}%
Mit Zuziehung der phoronomischen Gleichung
\[
\frac{\partial\,\varrho}{\partial\,t}+\frac{\partial\,\xi}{\partial\,x}+\frac{\partial\,\eta}{\partial\,y}+\frac{\partial\,\zeta}{\partial\,z}=0
\]
erhält man daher für \(u\) die Gleichungen
\[
\frac{\partial^2 u}{\partial\,x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial\,z^2}=-\,\varrho
\]
und
\[
\alpha\frac{\partial\,\varrho}{\partial\,t}+\varrho-\beta\beta\left(\frac{\partial^2\varrho}{\partial\,x^2}+\frac{\partial^2\varrho}{\partial\,y^2}+\frac{\partial^2\varrho}{\partial\,z^2}\right)=0\WMark{*)}
\]\PrintNote{R-0385-1}{369}{\WMark{*)}\, Hiernach sind die Gleichungen für das Gleichgewicht (in einem electrisirten isolirten Leiter)
\[
-\frac{\partial\,u}{\partial\,x}-\beta\beta\frac{\partial\,\varrho}{\partial\,x}=0,\ -\frac{\partial u}{\partial y}-\beta\beta\frac{\partial\varrho}{\partial y}=0,\ -\frac{\partial\,u}{\partial z}-\beta\beta\frac{\partial\varrho}{\partial z}=0,
\]
oder
\[
u-\beta\beta\left(\frac{\partial^2 u}{\partial x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial z^2}\right)=\text{const.},
\]
für die Stromausgleichung oder das bewegliche Gleichgewicht im Schliessungsbogen constanter Ketten
\[
\frac{\partial\varrho}{\partial t}=0
\]
oder
\[
\varrho-\beta\beta\left(\frac{\partial^2\varrho}{\partial x^2}+\frac{\partial^2\varrho}{\partial y^2}+\frac{\partial^2\varrho}{\partial z^2}\right)=0.
\]
Wenn die Länge \(\beta\) gegen die Dimensionen des Körpers sehr klein ist, so nimmt \(u-\mathrm{const.}\) im ersteren Falle, und \(\varrho\) im zweiten von der Oberfläche ab sehr schnell ab und ist im Innern allenthalben sehr klein, und zwar ändern sich die Grössen mit dem Abstande \(p\) von der Oberfläche, so lange deren Krümmungshalbmesser gegen \(\beta\) sehr gross bleibt, nahe wie \(e^{-\frac{p}{\beta}}\). Dieser Fall wird bei den metallischen Leitern angenommen werden müssen.}
oder, wenn man die Länge \(\beta\) und die Zeit \(\alpha\) zur Einheit nimmt,
\[
\frac{\partial\varrho}{\partial t}+\varrho-\left(\frac{\partial^2\varrho}{\partial x^2}+\frac{\partial^2\varrho}{\partial y^2}+\frac{\partial^2\varrho}{\partial\,z^2}\right)=0.
\]

Dies giebt für \(u\) eine partielle Differentialgleichung, welche in Bezug auf \(t\) vom ersten, in Bezug auf die Raumcoordinaten vom vierten Grade ist, und um von einem bestimmten Zeitpunkte an \(u\) allenthalben im Innern des ponderabeln Körpers zu bestimmen, werden ausser dieser Gleichung noch eine Bedingung in jedem Punkte desselben für die Anfangszeit und für die Folge in jedem Oberflächenpunkte zwei Bedingungen erforderlich sein.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0386}{XX}{370}\WHead{L}{370}{XX. Neue Theorie des Rückstandes}}%
\Folio{R-0386}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0386}{370}}%
\begin{center}
3.

\textbf{Plausible Auffassung dieses Gesetzes.}
\end{center}

\begingroup\small\setlength{\leftskip}{1.5em}
Das Bewegungsgesetz der Electricität ist unter voriger Nummer durch Begriffe, welche jetzt in der Lehre von der Electricität gebräuchlich sind, ausgedrückt worden. Diese Auffassung desselben ist jedoch einer Umarbeitung fähig, durch welche, wie es scheint, ein etwas treueres und vollständigeres Bild des wirklichen Zusammenhangs gewonnen wird.

Statt eine Ursache anzunehmen, welche im Punkte \((x,\ y,\ z)\) die positive Electricität in den Richtungen der drei Axen mit den Kräften
\[
-\,\beta\beta\frac{\partial\varrho}{\partial\,x},\ -\,\beta\beta\frac{\partial\varrho}{\partial y},\ -\,\beta\beta\frac{\partial\varrho}{\partial z}
\]
und die negative mit den entgegengesetzten treibt, kann man auch eine Ursache annehmen, welche im Punkte \((x,\ y,\ z)\) die positive Electricität mit der Intensität \(\beta\beta\,\varrho\) zu vermindern und die negative zu vermehren strebt, und diese Ursache kann man in einem Widerstreben des Ponderabile gegen das Enthalten von Spannungselectricität oder den electrischen Zustand suchen.

Ebenso kann man auch die electromotorische Kraft, deren Componenten
\[
-\frac{\partial\,u}{\partial\,x},\ -\frac{\partial\,u}{\partial\,y},\ -\frac{\partial\,u}{\partial\,z}
\]
sind, durch eine Ursache von der Intensität \(u\) im Punkte \((x,\ y,\ z)\) ersetzen, welche die Dichtigkeit der Electricität gleichen Zeichens zu vermindern und die der entgegengesetzten zu vermehren strebt.

Es ist aber dann, um der Grösse \(\varrho\) eine reelle Bedeutung zu geben, nicht nöthig zweierlei Electricitäten anzunehmen und \(\varrho\,dx\,dy\,dz\) als den Ueberschuss der positiven Electricität des Elements \(dx\,dy\,dz\) über die negative zu betrachten, sondern man kann im Wesentlichen zu der \textls{Franklin}'schen Auffassung der electrischen Erscheinungen zurückkehren, am einfachsten wohl durch folgende Annahme:

Das Ponderabile, welches Sitz der Electricität ist, erfüllt den Raum stetig\WMark{*)}\PrintNote{R-0386-1}{370}{\WMark{*)}\, Auf einem andern Blatt findet sich hierzu folgende Bemerkung: Insofern dies Ponderabile (Kupfer, Glas) als Sitz der Electricität betrachtet und ihm eine bestimmte electrische Capacität und ein bestimmter Leitungswiderstand beigelegt wird, muss als von ihm eingenommener Raum der ganze Raum, in welchem sich die specifische Eigenthümlichkeit desselben geltend macht, nicht etwa der Ort von Kupfer- oder Glasmoleculen angesehen werden.} und mit gleichmässiger electrischer Capacität, welche seinem Leitungswiderstande umgekehrt proportional ist, und von welcher die Dichtigkeit der wirklich in ihm enthaltenen Electricität immer nur um einen unmerklich kleinen Bruchtheil abweicht. Bei überschüssiger oder fehlender Electricität (positiver oder negativer Spannungselectricität) geräth das Ponderabile in einen positiv oder negativ electrischen Zustand, vermöge dessen es die Dichtigkeit der in ihm enthaltenen Electricität zu vermindern oder zu vermehren strebt und zwar mit einem Drucke, welcher gleich ist der Dichtigkeit seiner Spannungselectricität, \(\varrho\), multiplicirt in einen von der Natur des Ponderabile abhängigen Factor (seine antelectrische Kraft). Ihrerseits geräth bei auftretender Spannungselectricität
\par\endgroup%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0387}{XX}{371}\WHead{R}{371}{in electrischen Bindungsapparaten.}\WSig{}{24*}}%
\Folio{R-0387}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0387}{371}}%
\noindent die Electricität in einen Zustand, Spannung, vermöge dessen sie ihre Dichtigkeit zu vermindern (oder bei negativer Spannung zu vermehren) strebt und dessen Grösse \(u\) in jedem Augenblicke abhängt von sämmtlichen Massen Spannungselectricität nach der Formel
\[
u=\frac{1}{4\pi}\int\frac{\varrho'\,dx'\,dy'\,dz'}{\sqrt{(x-x')^2+(y-y')^2+(z-z')^2}}
\]
oder auch vermittelst des Gesetzes
\[
\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}+\frac{\partial^2u}{\partial z^2}=-\varrho
\]
und der Bedingung, dass \(u\) in unendlicher Entfernung von Spannungselectricität unendlich klein bleibt. Die Electricität bewegt sich gegen die ponderabeln Körper mit einer Geschwindigkeit, welche in jedem Augenblicke der aus diesen Ursachen hervorgehenden electromotorischen Kraft gleich ist.

Uebrigens müssen diese Bewegungsgesetze der Electricität, wenn deren Verhältniss zu Wärme und Magnetismus in Rechnung gezogen werden soll, vorbemerktermassen selbst noch abgeändert und umgeformt werden, und dann wird eine veränderte Auffassung dieser Erscheinungen nöthig.\WMark{*)}\PrintNote{R-0387-1}{371}{\WMark{*)}\, Dieser ganze Artikel ist im Manuscript durchgestrichen, wahrscheinlich nur aus dem Grunde, weil der Verfasser durch die Eigenthümlichkeit der hier vorgetragenen Auffassung, welche auf das Innigste mit seinen naturphilosophischen Principien zusammenhängt, bei den Physikern damals Anstoss zu erregen befürchtete.}

\begin{center}
4.
\end{center}

\begin{center}
\textbf{Behandlung des Problems der Rückstandsbildung. Ausdruck der zu bestimmenden Grössen durch das Potential.}
\end{center}

Indem ich mich nun zur Untersuchung der Rückstandsbildung wende, beschäftige ich mich zunächst damit, die zu bestimmenden Grössen durch das Potential, oder vielmehr, was die Rechnung vereinfacht, durch die ihm proportionale Function \(u\) auszudrücken. Zu grösserer Bequemlichkeit für die an abstracte Grössenbetrachtung minder gewöhnten Physiker habe ich das Potential als das Maass einer Ursache, Spannung, betrachtet, welche die Dichtigkeit der Electricität im Punkte \((x, y, z)\) zu vermindern strebt, und diese im Punkte \((x, y, z)=u\), also die Componenten der durch sie bewirkten electromotorischen Kraft
\[
=-\frac{\partial u}{\partial x},\ -\frac{\partial u}{\partial y},\ -\frac{\partial u}{\partial z}
\]
gesetzt. Man muss dann als Spannungseinheit die im Innern einer Kugel vom Radius 1 durch auf der Oberfläche vertheilte Electricität von der Dichtigkeit 1 entstehende Spannung annehmen oder als Einheit der electromotorischen Kräfte die von der Masse \(4\pi\) in der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0388}{XX}{372}\WHead{L}{372}{XX. Neue Theorie des Rückstandes}}%
\Folio{R-0388}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0388}{372}}%
Entfernungseinheit erzeugte. Zur Vereinfachung der Rechnung ist ferner als Zeiteinheit \(\alpha\), als Längeneinheit \(\beta\) eingeführt worden; macht man die Einheit der electromotorischen Kräfte auf die hier angenommene Weise von der electrischen Masseneinheit abhängig, so sind \(\alpha\) und \(\beta\beta\) die Maasse für den Leitungswiderstand \(\left(=\dfrac{\text{electromotorische Kraft}}{\text{Stromintensität}}\right)\) und die antelectrische Kraft \(\left(=\dfrac{\text{Druck des Ponderabile}}{\text{Dichtigkeit der Spannungselectricität}}\right)\) des ponderabeln Sitzes.

Zur Discussion der vorliegenden Beobachtungen genügt die Lösung der Aufgabe: die Aenderungen der Spannungselectricität im Innern einer überall gleich dicken homogenen Wand zu bestimmen, wenn die Oberflächen mit vollkommenen Leitern belegt sind, gleiche Mengen entgegengesetzter Electricität empfangen und keine electromotorische Kraft besitzen (keine Contactwirkung in ihnen stattfindet), und ihre Dimensionen gegen die Dicke der Wand als unendlich gross betrachtet werden dürfen (d. h. der Einfluss des Randes und der Krümmung vernachlässigt werden darf).

Legt man den Anfangspunkt der Coordinaten in die Mitte der Wand, die \(x\)-Axe auf ihre Oberflächen senkrecht und bezeichnet ihre halbe Dicke durch \(a\), so wird der Ausdruck für die Wand \(a>x>-a\), \(u\) eine blosse Function von \(x\) und
\[
\varrho=-\frac{\partial^2u}{\partial x^2},
\]
folglich
\[
\int\limits_{x'}^{x''}\varrho\,\partial x=\left(\frac{\partial u}{\partial x}\right)_{x'}-\left(\frac{\partial u}{\partial x}\right)_{x''}.
\]
Die zwischen zwei Werthen von \(x\) über der Flächeneinheit enthaltene Electricitätsmenge ist also, geometrisch ausgedrückt, gleich der Differenz zwischen den Tangenten der Neigungen der Spannungscurve, d. h. der Curve, deren Ordinate für die Abscisse \(x\) gleich \(u\) ist; diese Curve ist gerade, wo keine Spannungselectricität vorhanden ist, nach oben (oder für Orte mit grösseren Ordinaten) convex, wo positive, nach unten, wo negative stetig vertheilt ist, und gebrochen für einen Werth von \(x\), bei welchem eine endliche Menge angehäuft ist.

Die durch eine Ladung erzeugte oder durch eine Entladung vernichtete Spannung wird daher stets dargestellt durch eine Curve von der Form \(A\), d. h. ist sie in den Belegungen \(u_a\), \(u_{-a}\) und folglich in der Mitte
\[
\frac{u_a+u_{-a}}{2}=u_0,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0389}{XX}{373}\WHead{R}{373}{in electrischen Bindungsapparaten.}}%
\Folio{R-0389}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0389}{373}}%
\noindent so ist sie im Innern
\[
=u_0+\frac{x}{a}(u_a-u_0).
\]
Durch das Eindringen der Electricität ins Innere erhält die Spannungscurve die Form \(B\). Für die Flächeneinheit ist die Gesammtmenge der geschiedenen Electricitäten gleich der Tangente ihrer Neigung in der Mitte
\[
\left(\frac{\partial u}{\partial x}\right)_0,
\]
das electrische Moment
\[
\int\limits_{-a}^{+a}\varrho x\,\partial x=u_a-u_{-a}-a\left(\left(\frac{\partial u}{\partial x}\right)_a+\left(\frac{\partial u}{\partial x}\right)_{-a}\right)=u_a-u_{-a},
\]
also gleich der Spannungsdifferenz der Oberflächen.

Durch eine Entladung wird die Spannung in den Belegungen aufgehoben. Die vernichtete Spannung ist daher in den Belegungen \(=u_a\), \(u_{-\alpha}\)\Sic{82}, im Innern
\[
=u_0+\frac{x}{a}(u_a-u_0),
\]
die disponible Ladung für die Flächeneinheit
\[
=\frac{1}{a}(u_a-u_0),
\]
die bleibende Spannung im Innern
\[
=u-u_0-\frac{x}{a}(u_a-u_0),
\]
und für die Flächeneinheit der verborgene Rückstand
\[
=\left(\frac{\partial u}{\partial x}\right)_0-\frac{1}{a}(u_a-u_0),
\]
die der Oberfläche \((x=a)\) durch die Entladung mitgetheilte Electricitätsmenge
\[
=-\frac{1}{a}(u_a-u_0).
\]

\begin{center}
\setlength{\unitlength}{2pt}
\begin{picture}(158,58)(0,0)
\put(13.2,54){\makebox(0,0){$A$}}
\put(57.6,54){\makebox(0,0){$B$}}
\put(101.8,54){\makebox(0,0){$C$}}
\put(143.8,54){\makebox(0,0){$D$}}
\linethickness{1.2pt}
\put(2,2){\line(0,1){46}}
\put(28,2){\line(0,1){46}}
\put(44.5,2){\line(0,1){46}}
\put(71.2,2){\line(0,1){46}}
\put(87.2,2){\line(0,1){46}}
\put(113.7,2){\line(0,1){46}}
\put(130.2,2){\line(0,1){46}}
\put(156.5,2){\line(0,1){46}}
\linethickness{.4pt}
\put(5.7,2){\line(0,1){46}}
\put(24.3,2){\line(0,1){46}}
\put(48.5,2){\line(0,1){46}}
\put(67.5,2){\line(0,1){46}}
\put(91,2){\line(0,1){46}}
\put(110,2){\line(0,1){46}}
\put(134.3,2){\line(0,1){46}}
\put(152.5,2){\line(0,1){46}}
\Line(91,14.7)(110,35.3)
\multiput(91,4.2)(1.792,3.755){11}{\Line(0,0)(1.075,2.253)}
\multiput(91,25)(1.2,0){16}{\line(1,0){0.6}}
\multiput(134.3,25)(1.2,0){15}{\line(1,0){0.6}}
\put(110,40){\vector(0,-1){2.5}}
\linethickness{.7pt}
\Line(2,7.5)(5.7,7.5)
\Line(5.7,7.5)(24.3,42.7)
\Line(24.3,42.7)(28,42.7)
\Line(44.5,13.4)(48.5,13.4)
\qbezier(48.5,13.4)(55.5,13.4)(58,25)
\qbezier(58,25)(60.5,36.6)(67.5,36.6)
\Line(67.5,36.6)(71.2,36.6)
\Line(87.2,14.7)(91,14.7)
\qbezier(91,14.7)(97,14.7)(100.5,25)
\qbezier(100.5,25)(104,35.3)(110,35.3)
\Line(110,35.3)(113.7,35.3)
\Line(130.2,25)(134.3,25)
\qbezier(134.3,25)(139,22)(143.5,25)
\qbezier(143.5,25)(148,29.4)(152.5,25)
\Line(152.5,25)(156.5,25)
\put(110.7,44.5){\makebox(0,0)[l]{$\scriptstyle c$}}
\put(110.7,37){\makebox(0,0)[l]{$\scriptstyle b$}}
\put(110.7,25){\makebox(0,0)[l]{$\scriptstyle a$}}
\put(107.8,37){\makebox(0,0){\tiny 1}}
\put(106.5,29.5){\makebox(0,0){\tiny 2}}
\put(146.5,28.8){\makebox(0,0){\tiny 3}}
\end{picture}
\end{center}

\begin{center}
\begin{tabular}{@{}l@{\ }c@{\ }l@{}}
1) & Spannungscurve & der Gesammtladung\\
2) & „ & der disponiblen Ladung\\
3) & „ & des Rückstandes.\\
\multicolumn{3}{@{}l@{}}{Gesammtladung: = \(ac\), disponible Ladung: \(ab\), Rückstand: = \(bc\).}
\end{tabular}
\end{center}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0390}{XX}{374}\WHead{L}{374}{XX. Neue Theorie des Rückstandes}}%
\Folio{R-0390}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0390}{374}}%
\begin{center}
5.
\end{center}

\begin{center}
\textbf{Lösung der Aufgabe im einfachsten Falle, wo kein Ab- und Zufluss durch die Oberflächen stattfindet.}
\end{center}

Nach dieser Uebersicht und geometrischen Darstellung der gesuchten Grössen gehe ich zu ihrer Bestimmung durch Rechnung nach dem angegebenen Gesetze über. Ich behandle zunächst den Fall, wo anfangs im Innern keine freie Electricität vorhanden ist, und den Oberflächen auf der Flächeneinheit die Masseneinheit mitgetheilt wird, später aber kein Ab- und Zufluss durch die Oberflächen stattfindet.

Die Bedingungen zur Bestimmung von \(u\) sind:
\[
\begin{array}{@{}l@{\ }l@{\qquad}l@{}}
\text{für} & t>0,\ a>x>-a & \dfrac{\partial^2u}{\partial x^2}=-\varrho,\ \ \dfrac{\partial\varrho}{\partial t}+\varrho-\dfrac{\partial^2\varrho}{\partial x^2}=0\\[3ex]
 & t=0,\ a>x>-a & \dfrac{\partial u}{\partial x}=1\\[3ex]
 & t>0,\ x=\pm a & \dfrac{\partial u}{\partial x}=0,\ \ \dfrac{\partial u}{\partial x}+\dfrac{\partial\varrho}{\partial x}=0,
\end{array}
\]
welche letzteren ausdrücken, dass in den Oberflächen sowohl die Electricitätsmengen, als der Durchfluss, und folglich die electromotorische Kraft \(=0\) sein soll.

Diesen Bedingungen genügen zwei Ausdrücke, der eine für kleine, der andere für grosse Werthe von \(t\) brauchbar.

Setzt man zur Abkürzung
\[
\int\limits_{\lambda}^{\infty}e^{-\lambda\lambda}\,d\lambda=\varphi(\lambda)
\]
und
\[
\int\limits_{\lambda}^{\infty}\varphi(\lambda)\,d\lambda=\tfrac{1}{2}\,e^{-\lambda\lambda}-\lambda\varphi(\lambda)=\psi(\lambda),
\]
so genügt \textls{erstens}
\[
u-u_0=e^{-t}\left[x+\frac{4\sqrt{t}}{\sqrt{\pi}}\sum_{1,\infty}^{n}(-1)^n\left(\psi\left(\frac{a(2n-1)-x}{2\sqrt{t}}\right)-\psi\left(\frac{a(2n-1)+x}{2\sqrt{t}}\right)\right)\right],
\]
\textls{zweitens}
\[
u-u_0=e^{-t}\sum\frac{(-1)^{n-1}\,2a}{\pi\pi(n-\frac{1}{2})^2}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t}\sin(n-\tfrac{1}{2})\frac{x\pi}{a}.
\]

Die hieraus sich ergebenden Bestimmungen sind:

\noindent für die Vertheilung der Electricität\WMark{*)}\PrintNote{R-0390-1}{374}{\WMark{*)}\, Vergl. \textls{Jacobi}. Fundamenta nova theoriae functionum ellipticarum. §§. 61,63.}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0391}{XX}{375}\WHead{R}{375}{in electrischen Bindungsapparaten.}}%
\Folio{R-0391}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0391}{375}}%
\begin{align*}
\varrho = -\frac{\partial^2 u}{\partial x^2} &= \frac{e^{-t}}{\sqrt{\pi t}}\sum(-1)^{n-1}\left(e^{-\frac{(a(2n-1)-x)^2}{4t}} - e^{-\frac{(a(2n-1)+x)^2}{4t}}\right)\\
&= \frac{2e^{-t}}{a}\sum(-1)^{n-1}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t}\sin(n-\tfrac{1}{2})\frac{x\pi}{a},
\end{align*}
\noindent für die Gesammtladung
\begin{align*}
Q_t^* = \left(\frac{\partial u}{\partial x}\right)_0 &= e^{-t}\left(1 + \frac{4}{\sqrt{\pi}}\sum(-1)^n\varphi\left(\frac{(n-\frac{1}{2})a}{\sqrt{t}}\right)\right)\\
&= e^{-t}\sum\frac{(-1)^{n-1}2}{(n-\frac{1}{2})\pi}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t},
\end{align*}
\noindent für die disponible Ladung
\begin{align*}
L_t^* = \frac{u_a - u_{-a}}{2a} &= e^{-t}\left\{1 - \frac{2\sqrt{t}}{a\sqrt{\pi}}\left(1 + 4\sum(-1)^n\psi\left(\frac{an}{\sqrt{t}}\right)\right)\right\}\\
&= e^{-t}\sum\frac{2}{\pi\pi(n-\frac{1}{2})^2}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t},
\end{align*}
\noindent für den Rückstand
\begin{gather*}
r_t^* = \left(\frac{\partial u}{\partial x}\right)_0 - \frac{u_a - u_{-a}}{2a}\\
\begin{aligned}
&= \frac{2\sqrt{t}\,e^{-t}}{a\sqrt{\pi}}\left\{1 + 4\sum(-1)^n\left(\psi\left(\frac{an}{\sqrt{t}}\right) + \frac{a}{2\sqrt{t}}\varphi\left(\frac{(n-\frac{1}{2})a}{\sqrt{t}}\right)\right)\right\}\\
&= e^{-t}\sum\frac{2}{\pi(n-\frac{1}{2})}\left((-1)^{n-1} - \frac{1}{\pi(n-\frac{1}{2})}\right)e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t}.
\end{aligned}
\end{gather*}

\begin{center}
6.

\textbf{Zurückführung der allgemeinen Aufgabe auf diesen einfachsten Fall.}
\end{center}

Um auf diesen einfachsten Fall den Fall zurückzuführen, wo Ab- und Zufluss durch die Oberflächen stattfindet, bezeichne \(\chi(t)\) den Ausdruck für die Spannungsdifferenz \(u - u_0\) zur Zeit \(t\) in diesem einfachsten Falle; für negative Werthe von \(t\) sei \(\chi(t) = 0\).

Soll nun die Spannung bestimmt werden, welche entsteht, wenn den Oberflächen \((x = \pm a)\) zur Zeit 0 die Mengen \(\pm\mu\), darauf zur Zeit \(t'\) die Mengen \(\pm\mu'\), zur Zeit \(t''\) die Mengen \(\pm\mu''\), \Wdots{3} mitgetheilt werden, so hat man
\[
u - u_0 = \mu\chi(t) + \mu'\chi(t-t') + \mu''\chi(t-t'') + \Wcdots{3};
\]
\noindent denn dieser Werth genügt sämmtlichen zu seiner Bestimmung gegebenen Bedingungen.

Findet ein stetiger Ab- und Zufluss von Electricität statt, so wird
\[
u - u_0 = \int\limits_0^t\chi(t-\tau)\frac{d\mu}{d\tau}d\tau,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0392}{XX}{376}\WHead{L}{376}{XX. Neue Theorie des Rückstandes}}%
\Folio{R-0392}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0392}{376}}%
\noindent wenn \(\pm\frac{d\mu}{d\tau}\Sic{83}\) die im Zeitelement \(d\tau\) durch die Oberfläche \((x = \pm a)\) nach Innen strömende Electricitätsmenge bezeichnet.

Beide Ausdrücke kann man zusammenfassen in dem Ausdruck
\[
u - u_0 = \int\limits_0^t\chi(t-\tau)\,d\mu,
\]
\noindent wenn man durch \(\pm d\mu\) die im Zeitelement \(d\tau\) auf der Oberfläche \((x = \pm a)\) hinzukommende Electricitätsmenge bezeichnet, wo diese dann einen endlichen Werth hat oder \(d\tau\) proportional ist, je nachdem eine plötzliche Ladung oder Entladung, oder ein stetiger Ab- oder Zufluss stattfindet.

Aus diesem Ausdrucke für die Spannung folgt
\[
Q_t = \int\limits_0^t Q^*_{t-\tau}d\mu,\quad L_t = \int\limits_0^t L^*_{t-\tau}d\mu,\quad r_t = \int\limits_0^t r^*_{t-\tau}d\mu.
\]

In diesen Formeln sind die Zeiten in Theilen von \(\alpha\), die Längen in Theilen von \(\beta\) ausgedrückt; um bekannte Maasse einzuführen, hat man nur \(a\) und \(x\) durch \(\frac{a}{\beta}\), \(\frac{x}{\beta}\); \(t\) und \(\tau\) durch \(\frac{t}{\alpha}\), \(\frac{\tau}{\alpha}\) zu ersetzen.

\begin{center}
7.

\textbf{Vergleichung der Rechnung mit den Beobachtungen.}
\end{center}

Um nun die erhaltenen Formeln mit dem wirklichen Verlaufe der Rückstandsbildung zu vergleichen, wie er durch die in \textls{Poggendorff}'s Annalen veröffentlichten Messungen des Herrn Professor \textls{Kohlrausch} mit so grosser Genauigkeit festgestellt worden ist, geht man wohl am zweckmässigsten von der Thatsache aus, dass die Ladungscurve einer Parabel nahe kommt mit allmählich abnehmendem Parameter, d. h. dass die Grösse \(\frac{L_0 - L_t}{\sqrt{t}}\) langsam abnimmt.

Zufolge der für \(L_t\) abgeleiteten Formel ist \(L_0 - L_t\) für sehr kleine Werthe von \(t\) proportional \(\sqrt{t}\) und zwar
\[
\frac{L_0 - L_t}{\sqrt{t}} = L_0\frac{2}{\sqrt{\pi}}\sqrt{\frac{\beta\beta}{aa\alpha}}.
\]
\noindent Zufolge der Messungen muss man annehmen, dass diese Proportionalität näherungsweise noch während der Beobachtungen stattfindet.

Man wird daher die Zeit \(\frac{aa}{\beta\beta}\alpha\) in roher Annäherung aus den Beobachtungen bestimmen können, und dann ist in der That
\begin{gather*}
\frac{L_0^* - e^{\frac{t}{\alpha}}L_t^*}{\sqrt{t}} =\\
L_0^*\frac{2}{\sqrt{\pi}}\sqrt{\frac{\beta\beta}{aa\alpha}}\left(1 - 4\psi\left(\sqrt{\frac{aa\alpha}{\beta\beta t}}\right) + 4\psi\left(2\sqrt{\frac{aa\alpha}{\beta\beta t}}\right) - 4\psi\left(3\sqrt{\frac{aa\alpha}{\beta\beta t}}\right) + \Wcdots{3}\right)
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0393}{XX}{377}\WHead{R}{377}{in electrischen Bindungsapparaten.}}%
\Folio{R-0393}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0393}{377}}%
\noindent eine Function, welche mit wachsendem \(t\) langsam abnimmt. Nichtsdestoweniger würde \(\frac{L_0 - L_t}{\sqrt{t}}\) mit wachsendem \(t\) zunehmen, wenn man \(\frac{1}{\alpha}\) einen merklichen Werth beilegte. Dasselbe scheint sich auch zu ergeben, wenn man einen beträchtlichen Verlust durch die Luft annimmt, wenigstens wenn man dafür das \textls{Coulomb}'sche Gesetz zu Grunde legt.

Man wird daher für die erste Bearbeitung der Beobachtungen die Zeit \(\alpha\) (d. h. den Leitungswiderstand des Glases für die dem \textls{Coulomb}-schen Gesetz gemässen electromotorischen Kräfte) unendlich gross annehmen, den Verlust durch die Luft vernachlässigen und sich zunächst darauf beschränken müssen, zu untersuchen, in wie weit sich durch gehörige Bestimmung von \(\frac{aa}{\beta\beta}\alpha\) den Beobachtungen genügen lässt.

Sobald man sich überzeugt hat, dass die Voraussetzungen der Rechnung näherungsweise richtig sind, ist eine schärfere Vergleichung der Rechnung mit den Beobachtungen verlorene Arbeit, wenn man nicht die Gelegenheit hat, die Quellen der Differenzen zwischen Rechnung und Beobachtung an der Hand der Erfahrung aufzusuchen, um die wegen der Abweichungen von den Voraussetzungen der Rechnung nöthigen Correctionen anzubringen. Da mir nun zu einem experimentellen Studium des Gegenstandes die Mittel fehlen, so musste ich von einer weiteren Verfolgung desselben vorläufig abstehen.

\begin{center}
8.

\textbf{Verhältniss dieses Problems zur Electrometrie und zur Theorie\\
verwandter Erscheinungen.}
\end{center}

Die Grösse \(\frac{\beta\beta}{aa\alpha}\), bei der Flasche \(b\) etwa \(\frac{1}{2000}\), giebt den Quotienten \(\dfrac{\text{antelectrische Kraft}}{\text{Leitungswiderstand}}\) des Glases der Flasche in \textls{absolutem} Maass, wenn als Längeneinheit die Flaschendicke, als Zeiteinheit die Secunde angenommen wird. Für diese Bestimmung ist es gleichgültig, wie man die Einheit der electromotorischen Kräfte von der Einheit der electrischen Massen abhängig macht; die Constanten \(\alpha\) und \(\beta\beta\) würden aber den Leitungswiderstand und die antelectrische Kraft in einem andern Maasse als dem \textls{Weber}'schen geben, wo die Einheit der electromotorischen Kräfte durch die dem \textls{Ampère}'schen Gesetz gemässen Wirkungen der Masseneinheit festgesetzt wird.

Zur Vergleichung des hier untersuchten Falles mit den Erscheinungen an guten Leitern kann die Betrachtung des Beharrungszustandes%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0394}{XX}{378}\WHead{L}{378}{XX. Neue Theorie des Rückstandes in electrischen Bindungsapparaten.}}%
\Folio{R-0394}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0394}{378}}%
bei constant erhaltener Spannungsdifferenz der Oberflächen (oder constantem Zufluss) dienen. Für diesen ist

die Dichtigkeit im Innern: \(\varrho = -\dfrac{\partial^2 u}{\partial x^2} = e^x - e^{-x}\),

die Spannung: \(u = u_0 - e^x + e^{-x} + x(e^a + e^{-a})\),

die Spannungsdifferenz der Oberflächen:
\[
u_a - u_{-a} = 2\bigl(a(e^a + e^{-a}) - (e^a - e^{-a})\bigr),
\]

die Gesammtladung: \(\left(\dfrac{\partial u}{\partial x}\right)_0 = e^a + e^{-a} - 2\),

der Rückstand: \(\left(\dfrac{\partial u}{\partial x}\right)_0 - \dfrac{u_a - u_{-a}}{2a} = \dfrac{e^a - e^{-a}}{a} - 2\),

die in der Zeiteinheit durchfliessende Menge:
\[
=\Sic{84} \left(\frac{\partial u}{\partial x} + \frac{\partial\varrho}{\partial x}\right) = -(e^a + e^{-a}),
\]
\noindent oder gleich proportionalen Grössen, wobei zur Vereinfachung, wie oben, als Zeiteinheit \(\alpha\), als Längeneinheit \(\beta\), als Spannungseinheit die Spannung im Innern einer Kugel vom Radius 1 bei auf der Oberfläche vertheilter Electricität von der Dichtigkeit 1 angenommen ist.

Besonders wichtig scheint mir die Prüfung des vermutheten Gesetzes und eventualiter die Bestimmung der Constanten \(\alpha\) und \(\beta\) bei den Gasen zu sein. Die Beobachtungen von \textls{Riess}\WMark{*)}\PrintNote{R-0394-1}{378}{\WMark{*)}\, Pogg. Ann. Bd. 71. pag. 359.} und \textls{Kohlrausch}\WMark{**)}\PrintNote{R-0394-2}{378}{\WMark{**)}\, Pogg. Ann. Bd. 72. pag. 374.}, nach welchen für den Electricitätsverlust an die Luft in einem geschlossenen Raume das Gesetz \textls{Coulomb}'s nicht gilt, können vielleicht als Ausgangspunkt für diese Untersuchung dienen und es wäre für dieselben wohl zunächst ein System von Messungen über den Electricitätsverlust im Innern eines einigermassen regelmässigen geschlossenen Raumes zu wünschen.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0395,level=1]{XXI. Linear differential equations with algebraic coefficients}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0395}{XXI}{379}\WHead{N}{}{}}%
\Folio{R-0395}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0395}{379}}%
\begin{center}
{\Large XXI.}

\medskip
{\large Zwei allgemeine Sätze über lineare Differentialgleichungen\\
mit algebraischen Coefficienten.}

\smallskip
{\small\textbf{(20. Febr. 1857.)}}
\end{center}

Bekanntlich lässt sich jede Lösung einer linearen homogenen Differentialgleichung \(n\)ter Ordnung in \(n\) von einander unabhängige particulare Lösungen linear mit constanten Coefficienten ausdrücken. Sind die Coefficienten der Differentialgleichung rationale Functionen der unabhängigen Veränderlichen \(x\), so wird jeder Zweig der, allgemein zu reden, vielwerthigen Functionen, welche ihr genügen, sich linear mit constanten Coefficienten in \(n\) für jeden Werth von \(x\) eindeutig bestimmte Functionen ausdrücken lassen, welche freilich dann längs eines gewissen Liniensystems unstetig sein müssen. Sind die Coefficienten aber algebraische Functionen von \(x\), welche sich rational in \(x\) und eine \(\mu\)-werthige algebraische Function von \(x\) ausdrücken lassen, so gehört zu jedem Zweig dieser \(\mu\)-werthigen Function eine Gruppe von \(n\) von einander unabhängigen particularen Lösungen, so dass in diesem Falle jeder Zweig einer Lösung der Differentialgleichung als ein linearer Ausdruck von höchstens \(\mu n\) eindeutigen Functionen sich darstellen lässt, welcher aber von ihnen immer nur \(n\) einer Gruppe angehörige enthalten wird. Aus diesen Vorbemerkungen wird man, da sich jede nicht homogene lineare Differentialgleichung leicht in eine homogene von der nächst höhern Ordnung verwandeln lässt, ersehen, dass die folgenden Sätze alle linearen Differentialgleichungen mit algebraischen Coefficienten umfassen.

Es seien \(y_1, y_2, \Wdots{3}, y_n\) Functionen von \(x\), welche für alle complexen Werthe dieser Grösse einändrig und endlich sind, ausser für \(a, b, c, \Wdots{3}, g\), und welche durch einen Umlauf des \(x\) um einen dieser Verzweigungswerthe in lineare Functionen mit constanten Coefficienten von ihren früheren Werthen übergehen.

Zu ihrer näheren Bestimmung scheide man die Gesammtheit der complexen Werthe in zwei Gebiete durch eine in sich zurücklaufende%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0396}{XXI}{380}\WHead{L}{380}{XXI. Zwei allgemeine Sätze über lineare Differentialgleichungen}}%
\Folio{R-0396}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0396}{380}}%
Linie, die der Reihe nach durch sämmtliche Verzweigungswerthe \((g, \Wdots{3}, c, b, a)\) geht, so dass in jedem dieser Gebiete die Functionen völlig gesondert und stetig verlaufen, und betrachte die Werthe der Functionen in dem auf der positiven Seite dieser Linie liegenden Gebiete als gegeben. Durch einen positiven Umlauf des \(x\) um \(a\) gehe nun \(y_1\) in \(\Wsum\limits_{i=1}^{i=n} A_i^{(1)} y_i\); \(y_2\) in \(\Wsum A_i^{(2)} y_i, \Wdots{3}\); \(y_n\) in \(\Wsum A_i^{(n)} y_i\) über und ähnlich durch einen positiven Umlauf um \(b\) \(y_\nu\) in \(\Wsum B_i^{(\nu)} y_i\), etc., durch einen positiven Umlauf um \(g\) \(y_\nu\) in \(\Wsum G_i^{(\nu)} y_i\).

Bezeichnet man nun zur Abkürzung das System der \(n\) Werthe \((y_1, y_2, \Wdots{3}, y_n)\) durch \((y)\), das System der \(nn\) Coefficienten
\[
\begin{array}{llll}
A_1^{(1)} & A_2^{(1)} & \Wdots{3} & A_n^{(1)}\\
A_1^{(2)} & A_2^{(2)} & \Wdots{3} & A_n^{(2)}\\
\multicolumn{4}{c}{\Wrowdots{6}{9em}}\\
A_1^{(n)} & A_2^{(n)} & \Wdots{3} & A_n^{(n)}
\end{array}
\]
\noindent durch \((A)\), das System der \(B\) durch \((B)\), \(\Wdots{3}\), der \(G\) durch \((G)\), und die aus \((y)\) mittelst des Coefficientensystems \((A)\) gebildeten Werthe \(\Wsum A_i^{(1)} y_i, \Wsum A_i^{(2)} y_i, \Wdots{3}, \Wsum A_i^{(n)} y_i\) durch \((A)(y_1, y_2, \Wdots{2}, y_n) = (A)(y)\), so findet zwischen diesen Coefficientensystemen die Gleichung
\[
(G)(F)\Wdots{3}(B)(A) = (0) \tag*{(1)}
\]
\noindent statt, wenn man durch \((0)\) ein Coefficientensystem bezeichnet, das nichts ändert, oder in welchem die Coefficienten der abwärts nach rechts gehenden Diagonale \(= 1\) und alle übrigen \(= 0\) sind. In der That, durchläuft \(x\) die ganze Grenzlinie so, dass es sich von einem Verzweigungswerth zum folgenden auf der positiven Seite bewegt, dann aber jedesmal um diesen Verzweigungswerth positiv herum, so gehen die Functionen \((y)\) nach und nach in \((G)(y)\), \((G)(F)(y)\), schliesslich in \((G)(F)\Wdots{2}(B)(A)(y)\) über. Es hat aber denselben Erfolg, wenn \(x\) die negative Seite der Grenzlinie oder die ganze Begrenzung des negativerseits liegenden Gebiets durchläuft, wobei \((y_1, y_2, \Wdots{2}, y_n)\) ihre früheren Werthe wieder annehmen müssen, da sie in diesem Gebiet allenthalben einändrig sind.

Ein System von \(n\) Functionen, welches die eben angegebenen Eigenschaften hat, werde durch
\[
Q\left(\begin{array}{@{}c@{\;}c@{\;}c@{}} a & b & c\\ A & B & C \end{array}\Wcdots{3}\begin{array}{@{}c@{}} g\\ G \end{array}\,x\right)
\]
\noindent bezeichnet.

Man betrachte nun als zu einer Klasse gehörig sämmtliche Systeme, für welche die Verzweigungswerthe und die um sie stattfindenden%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0397}{XXI}{381}\WHead{R}{381}{mit algebraischen Coefficienten.}}%
\Folio{R-0397}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0397}{381}}%
Substitutionen gegebene der Gleichung (1) genügende Werthe haben, was, wie sich bald ergeben wird, für unendlich viele Systeme der Fall ist. Nach einem leicht zu beweisenden, von \textls{Jacobi} vielfach angewandten Satze lässt sich jede Substitution, allgemein zu reden, in drei Substitutionen zerlegen, von denen die letzte die inverse der ersten ist, und in der mittleren die Coefficienten ausser der Diagonale sämmtlich \(= 0\) sind, so dass durch sie jede von den Grössen, auf welche sie angewandt wird, nur einen Factor erhält. Es lässt sich also z. B.
\[
(A) = (\alpha)\left\{\begin{array}{llll}
\lambda_1, & 0 & \Wdots{2} & 0\\
0, & \lambda_2 & \Wdots{2} & 0\\
. & . & . & .\\
0, & 0 & \Wdots{2} & \lambda_n
\end{array}\right\}(\alpha)^{-1}
\]
\noindent setzen, wenn \((\alpha)^{-1}\) die inverse Substitution von \((\alpha)\) bezeichnet. Die Grössen \(\lambda\) werden dabei die \(n\) Wurzeln einer durch \((A)\) völlig bestimmten Gleichung \(n\)ten Grades. Für den Fall, dass diese Gleichung gleiche Wurzeln hätte, müsste man der mittleren Substitution eine etwas abgeänderte Form geben; wir wollen aber zur Vereinfachung diesen Fall vorläufig ausschliessen und annehmen, dass er bei der Zerlegung der Substitutionen \((A)\), \((B)\), \(\Wdots{3}\), \((G)\) nicht eintritt. Die Substitution \((\alpha)\) kann in
\[
(\alpha)\left\{\begin{array}{llll}
l_1, & 0, & \Wdots{2} & 0\\
0, & l_2, & \Wdots{2} & 0\\
. & . & . & .\\
0, & 0, & \Wdots{2} & l_n
\end{array}\right\}
\]
\noindent durch Hinzufügung einer nur multiplicirenden Substitution verwandelt werden; in dieser Form aber sind, wie die Gleichungen, durch welche sie bestimmt wird, zeigen, alle möglichen Werthe derselben enthalten.

Durch einen positiven Umlauf des \(x\) um \(a\) gehen die Werthe der Functionen \(y\) aus \((p_1, p_2, \Wdots{2}, p_n)\) in \((A)(p)\) über. Die Werthe der durch die Substitution \((\alpha)^{-1}\) aus \((y)\) gebildeten Functionen
\[
(z_1, z_2, \Wdots{2}, z_n) = (\alpha)^{-1}(y)
\]
\noindent gehen daher aus \((\alpha)^{-1}(p)\) in
\[
(\alpha)^{-1}(A)(p) = \left\{\begin{array}{llll}
\lambda_1, & 0, & \Wdots{2} & 0\\
0, & \lambda_2, & \Wdots{2} & 0\\
. & . & . & .\\
0, & 0, & \Wdots{2} & \lambda_n
\end{array}\right\}(\alpha)^{-1}(p)
\]
\noindent über, oder \((z_1, z_2, \Wdots{2}, z_n)\) in \((\lambda_1 z_1, \lambda_2 z_2, \Wdots{2}, \lambda_n z_n)\).

Wenn eine Function \(z\) durch einen positiven Umlauf des \(x\) um \(a\) den constanten Factor \(\lambda\) erhält, so kann sie durch Multiplication mit einer Potenz von \((x - a)\) in eine Function verwandelt werden, die in der Umgebung von \(a\) einändrig ist. In der That erhält \((x - a)^\mu\) durch%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0398}{XXI}{382}\WHead{L}{382}{XXI. Zwei allgemeine Sätze über lineare Differentialgleichungen}}%
\Folio{R-0398}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0398}{382}}%
einen positiven Umlauf des \(x\) um \(a\) den Factor \(e^{\mu 2\pi i}\); bestimmt man also \(\mu\) so, dass \(e^{\mu 2\pi i} = \lambda\), oder setzt man \(\mu = \frac{\log\lambda}{2\pi i}\), so wird \(z(x - a)^{-\mu}\) eine für \(x = a\) einändrige Function. Diese Function lässt sich also nach ganzen Potenzen von \((x - a)\) entwickeln, und \(z\) selbst nach Potenzen, die sich von \(\mu\) um ganze Zahlen unterscheiden.

Demnach sind \(z_1, z_2, \Wdots{2}, z_n\) nach Potenzen von \(x - a\) entwickelbar, deren Exponenten in der Form
\[
\frac{\log\lambda_1}{2\pi i} + m,\quad \frac{\log\lambda_2}{2\pi i} + m, \Wdots{3},\quad \frac{\log\lambda_n}{2\pi i} + m
\]
\noindent enthalten sind, wenn \(m\) eine ganze Zahl bedeutet. Wir wollen nun annehmen, dass die Functionen \(y\) nirgends unendlich von unendlich grosser Ordnung werden, so dass diese Reihen auf der Seite der fallenden Potenzen abbrechen müssen, und bezeichnen durch \(\mu_1, \mu_2, \Wdots{2}, \mu_n\) die niedrigsten Potenzen in diesen Reihen, so dass
\[
z_1(x - a)^{-\mu_1}, \Wdots{3}, z_n(x - a)^{-\mu_n}
\]
\noindent endliche von 0 verschiedene Werthe haben. Offenbar kann die Differenz zweier von den Grössen \(\mu_1, \mu_2, \Wdots{2}, \mu_n\) nie eine ganze Zahl sein, da die Werthe der Grössen \(\lambda_1, \lambda_2, \Wdots{2}, \lambda_n\) sämmtlich von einander verschieden sind; dagegen werden die Werthe der entsprechenden Exponenten bei zwei zu derselben Klasse gehörigen Systemen sich nur um ganze Zahlen unterscheiden können, da die Grössen \(\lambda_1, \lambda_2, \Wdots{2}, \lambda_n\) durch \((A)\) völlig bestimmt sind. Diese Exponenten können dazu dienen, die verschiedenen Functionensysteme derselben Klasse von einander zu unterscheiden, oder doch sie zu gruppiren, und es genügt, wenn sie bekannt sind, statt \((A)\) die Substitution \((\alpha)\) anzugeben, da die Grössen \(\lambda_1, \lambda_2, \Wdots{2}, \lambda_n\) schon durch sie bestimmt sind: wir werden uns daher zur genaueren Charakteristik des Systems \((y_1, y_2, \Wdots{2}, y_n)\) des Ausdrucks
\[
Q\left\{\begin{array}{ccccc}
a & b & \Wdots{3} & g & \\
(\alpha) & (\beta) & \Wdots{3} & (\vartheta) & \\
\mu_1 & \nu_1 & \Wdots{3} & \varrho_1 & x\\
\multicolumn{4}{c}{\Wrowdots{5}{8em}} & \\
\mu_n & \nu_n & \Wdots{3} & \varrho_n &
\end{array}\right\}
\]
\noindent bedienen, in welchem die Grössen der übrigen Verticalreihen für die Verzweigungswerthe \(b, \Wdots{2}, g\) die analoge Bedeutung haben sollen, wie die der ersten für \(a\). Es liegt dabei auf der Hand, dass jedes System als ein specieller Fall eines andern betrachtet werden kann, in welchem die entsprechenden Exponenten zum Theil oder sämmtlich niedriger sind.

Es ist nun nicht schwer zu beweisen, dass zwischen je \(n + 1\) Systemen, die derselben Klasse angehören, eine lineare homogene%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0399}{XXI}{383}\WHead{R}{383}{mit algebraischen Coefficienten.}}%
\Folio{R-0399}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0399}{383}}%
Gleichung mit ganzen Functionen von \(x\) als Coefficienten stattfindet. Wir unterscheiden die entsprechenden Grössen in diesen \(n+1\) Systemen durch obere Indices. Nehmen wir an, dass zwischen ihnen die \(n\) Gleichungen stattfinden:
\[
\begin{array}{l}
a_0y_1+a_1y_1^{(1)}+\Wcdots{2}+a_ny_1^{(n)}=0\\
a_0y_2+a_1y_2^{(1)}+\Wcdots{2}+a_ny_2^{(n)}=0\\
\Wrowdots{10}{15em}\\
a_0y_n+a_1y_n^{(1)}+\Wcdots{2}+a_ny_n^{(n)}=0,
\end{array}
\tag*{(2)}
\]
\noindent so müssen die Grössen \(a_0\), \(a_1\), \Wdots{2}, \(a_n\) proportional sein den Determinanten der Systeme, welche man erhält, wenn man in dem Systeme der \(n(n+1)\) Grössen \(y\) der Reihe nach die 1\,te, 2\,te, \Wdots{2}, (\(n+1\)\,te) Verticalreihe weglässt. Eine solche Determinante \(\Wsum\pm y_1^{(1)}y_2^{(2)}\Wdots{2}y_n^{(n)}\) erhält durch einen positiven Umlauf des \(x\) um \(a\) den Factor Det.\ (\(A\)) und kann für \(x=a\) nicht unendlich von unendlich grosser Ordnung werden; sie lässt sich also nach um 1 steigenden Potenzen von \(x-a\) entwickeln. Um den niedrigsten Exponenten in dieser Entwicklung zu bestimmen, kann diese Determinante in die Form gesetzt werden
\[
\mathrm{Det.}\,(\alpha)\,\Wsum\pm z_1^{(1)}z_2^{(2)}\Wdots{2}z_n^{(n)}\,.
\]
\noindent In letzterer Determinante ist das erste Glied
\[
z_1^{(1)}z_2^{(2)}\Wdots{2}z_n^{(n)}=(x-a)^{\mu_1^{(1)}+\mu_2^{(2)}+\Wcdots{2}+\mu_n^{(n)}}
\]
\noindent multiplicirt in eine Function, die für \(x=a\) einen endlichen und von 0 verschiedenen Werth hat. Der niedrigste Exponent in der Entwicklung dieses Gliedes nach Potenzen von \((x-a)\) ist daher
\[
=\mu_1^{(1)}+\mu_2^{(2)}+\Wcdots{2}+\mu_n^{(n)}
\]
\noindent und hieraus erhält man durch Permutation der oberen Indices die niedrigsten Exponenten in den Entwicklungen der übrigen Glieder. Offenbar ist der gesuchte Exponent, allgemein zu reden, gleich dem kleinsten von diesen Werthen und jedenfalls nicht kleiner. Bezeichnen wir den kleinsten dieser Werthe durch \(\bar\mu\), den ähnlichen Werth für den zweiten Verzweigungswerth durch \(\bar\nu\), \Wdots{3}, für den letzten durch \(\bar\varrho\), so ist
\[
\Wsum\pm y_1^{(1)}y_2^{(2)}\Wdots{2}y_n^{(n)}\,(x-a)^{-\bar\mu}\,(x-b)^{-\bar\nu}\Wdots{2}(x-g)^{-\varrho}\Sic{85}
\]
\noindent eine Function von \(x\), welche für alle endlichen complexen Werthe einändrig und endlich bleibt und für \(x=\infty\) unendlich gross höchstens von der Ordnung \(-(\bar\mu+\bar\nu+\Wcdots{2}+\bar\varrho)\) wird, folglich eine ganze Function höchstens vom Grade \(-(\bar\mu+\bar\nu+\Wcdots{2}+\bar\varrho)\). Diese Grösse muss daher,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0400}{XXI}{384}\WHead{L}{384}{XXI. Zwei allgemeine Sätze über lineare Differentialgleichungen}}%
\Folio{R-0400}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0400}{384}}%
wenn die Function nicht identisch verschwindet, eine ganze, nicht negative Zahl sein.

Die partiellen Determinanten, welchen die Grössen \(a_0\), \(a_1\), \Wdots{2}, \(a_n\) proportional sind, verhalten sich demnach wie ganze Functionen, multiplicirt mit Potenzen von \(x-a\), \(x-b\), \Wdots{2}, \(x-g\), deren Exponenten in den verschiedenen Determinanten sich um ganze Zahlen unterscheiden. Die Grössen \(a_0\), \(a_1\), \Wdots{2}, \(a_n\) verhalten sich daher selbst wie ganze Functionen und können in den Gleichungen (2) durch diese ersetzt werden, wodurch man den zu beweisenden Satz erhält.

Die Derivirten der Functionen \(y_1\), \(y_2\), \Wdots{2}, \(y_n\) nach \(x\) bilden offenbar ein derselben Klasse angehöriges System, denn die Differentialquotienten der Functionen \((A)\,(y_1, y_2, \Wdots{2}, y_n)\), in welche \((y_1, y_2, \Wdots{2}\,y_n)\) durch einen positiven Umlauf des \(x\) um \(a\) übergehen, sind
\[
=(A)\left(\frac{dy_1}{dx},\,\frac{dy_2}{dx},\,\Wdots{2},\,\frac{dy_n}{dx}\right),
\]
\noindent da die Coefficienten in \((A)\) constant sind. Durch diese Bemerkung erhält man aus dem eben bewiesenen Satz die beiden Corollare:

„\textit{Die Functionen \(y\) eines Systems genügen einer Differentialgleichung \(n\)ter Ordnung, deren Coefficienten ganze Functionen von \(x\) sind.}“

\noindent und:

„\textit{Jedes derselben Klasse angehörige System lässt sich in diese Functionen und ihre \(n-1\) ersten Differentialquotienten linear mit rationalen Coefficienten ausdrücken.}“

Mit Hülfe des letzteren lässt sich ein allgemeiner Ausdruck für sämmtliche Systeme einer Klasse bilden, aus welchem man sofort sehen würde, dass die Anzahl sämmtlicher Systeme, wie oben behauptet, unendlich ist; es soll indess hier nur angewandt werden zur Aufsuchung aller Systeme, in welchen nicht bloss die Substitutionen, sondern auch die Exponenten dieselben sind. Für ein beliebiges System \(Y_1\), \(Y_2\), \Wdots{3}, \(Y_n\) mit denselben Substitutionen und denselben Exponenten wie \(y_1\), \(y_2\), \Wdots{2}, \(y_n\) hat man nach demselben, wenn man die Derivirten nach \textls{Lagrange} bezeichnet, \(n\) lineäre Gleichungen von der Form:
\[
\begin{array}{r@{}l}
c_0Y_1&{}=b_0y_1+b_1y_1'+\Wcdots{2}+b_{n-1}y_1^{(n-1)}\\
c_0Y_2&{}=b_0y_2+b_1y_2'+\Wcdots{2}+b_{n-1}y_2^{(n-1)}\\
\multicolumn{2}{l}{\Wrowdots{13}{20em}}\\
c_0Y_n&{}=b_0y_n+b_1y_n'+\Wcdots{2}+b_{n-1}y_n^{(n-1)},
\end{array}
\]
\noindent wobei die Coefficienten ganze Functionen von \(x\) sind. Die Function \(c_0\) hängt nur von den Functionen \(y\) ab, und für den Grad der Functionen \(b\) ergiebt sich ein endliches Maximum, so dass sie nur eine endliche Anzahl von Coefficienten haben. Damit umgekehrt die aus%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0401}{XXI}{385}\WHead{R}{385}{mit algebraischen Coefficienten.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{25}}%
\Folio{R-0401}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0401}{385}}%
diesen Gleichungen sich ergebenden Functionen \(Y_1\), \(Y_2\), \Wdots{2}, \(Y_n\) die verlangten Eigenschaften haben, müssen diese Coefficienten so beschaffen sein, dass für die Verzweigungswerthe ihre Exponenten nicht niedriger sind als die der Functionen \(y\) und dass sie für alle anderen Werthe von \(x\) endlich bleiben. Diese Bedingungen liefern für die Coefficienten der Potenzen von \(x\) in den Functionen \(b\) ein System linearer homogener Gleichungen. Die Auflösung dieser Gleichungen ergiebt, wenn sie zur Bestimmung der Coefficienten hinreichen, als allgemeinsten Werth der Functionen \((Y)\) den Werth const.\,\((y)\), wenn dies nicht der Fall ist aber einen Ausdruck von der Form:
\[
\begin{array}{r@{}l}
Y_1&{}=ky_1+k_1Y_1^{(1)}+\Wcdots{2}+k_mY_1^{(m)}\\
\multicolumn{2}{l}{\Wrowdots{12}{18em}}\\
Y_n&{}=ky_n+k_1Y_n^{(1)}+\Wcdots{1}\quad+k_mY_n^{(m)}
\end{array}
\]
\noindent mit den willkürlichen Constanten \(k\), \(k_1\), \Wdots{3}, \(k_m\). Von diesen willkürlichen Constanten kann man eine nach der andern als Function der übrigen so bestimmen, dass das Anfangsglied in der Entwicklung einer der Functionen \((\alpha)^{-1}(Y)\), \((\beta)^{-1}(Y),\Wdots{3},(\vartheta)^{-1}(Y)\) Null wird, wodurch die Exponentensumme jedesmal wenigstens um eine Einheit erhöht wird, so dass schliesslich die Exponentensumme wenigstens um \(m\) erhöht und die Anzahl der willkürlichen Constanten um ebenso viel vermindert ist. Auf diese Weise kann man aus jedem Systeme von \(n\) Functionen ein anderes mit höheren Exponenten ableiten, welches durch die Substitutionen und die Exponenten in seiner Charakteristik bis auf einen allen Functionen gemeinschaftlichen constanten Factor völlig bestimmt ist. Es werde nun auch dieser Factor dadurch bestimmt, dass man den Coefficienten der niedrigsten Potenz von \(x-a\) in der Entwicklung der ersten von den Functionen \((\alpha)^{-1}\,(y)\) gleich 1 setzt, so dass die Functionen \(y\) eindeutig bestimmt sind.\WMark{*)}\PrintNote{R-0401-1}{385}{\WMark{*)}\, Bis hierher reicht ein vollständig ausgearbeitetes Manuscript \textls{Riemann}'s. Da wo die kleingedruckten Worte beginnen, steht am Rande die Bemerkung „von hier an nicht richtig“. Ich glaubte aber trotzdem nicht, diese Stelle ganz unterdrücken zu dürfen, weil sie doch die Keime zu einer Weiterentwicklung der darin angedeuteten wichtigen Theorie enthält. --- Auf einigen Blättern, welche Entwürfe zu der vorstehenden Abhandlung enthalten, finden sich die Grundzüge zu einer Weiterführung der vorstehenden Untersuchungen, die ich im Nachfolgenden in möglichst unveränderter Form mittheile.\hfill W.}

{\small Man hat dann nur nöthig scharf aufzufassen, wie sich der Verlauf dieser Functionen mit der Lage eines der Verzweigungswerthe, z.\,B. \(a\) ändert, um zu dem Satz zu gelangen, dass die Grössen \(y\) ein ähnliches System von Functionen wie von \(x\) auch von \(a\) bilden mit den Verzweigungswerthen \(b\), \(c\), \(d\), \Wdots{3}, \(g\), \(x\) und Substitutionen, die aus \((A),(B),\Wdots{3},(F)\) zusammengesetzt sind. Für den Fall, dass es unmöglich ist, die Functionen mit \(a\) so zu än-\par}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0402}{XXI}{386}\WHead{L}{386}{XXI. Zwei allgemeine Sätze über lineäre Differentialgleichungen}}%
\Folio{R-0402}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0402}{386}}%
{\small\noindent dern, dass sämmtliche Substitutionen constant bleiben, --- weil die Anzahl der in ihnen enthaltenen willkürlichen Constanten geringer ist als die Anzahl der hierfür zu erfüllenden Bedingungen ---, kann man das System als einen besonderen Fall eines Systems mit niedrigeren Exponenten betrachten, in welchem für diese speciellen Werthe von \(a\), \(b\), \Wdots{3}, \(g\) die Coefficienten einiger Anfangsglieder in den Reihen für \((\alpha)^{-1}(y)\), \((\beta)^{-1}(y)\), \Wdots{3}, \((\vartheta)^{-1}(y)\) verschwinden.

In Folge dieses Satzes bilden die Grössen \(y_1\), \(y_2\), \Wdots{3}, \(y_n\) Functionen von \(p\) Veränderlichen \(a\), \(b\), \Wdots{3}, \(g\), \(x\), welche, wenn sämmtliche veränderliche Grössen wieder ihre früheren Werthe annehmen, entweder die früheren Werthe wieder erhalten, oder in lineare Ausdrücke ihrer früheren Werthe übergehen, mit einem constanten Coefficientensystem, das aus den \(p-2\) beliebig gegebenen Systemen \((A)\), \((B)\), \((C)\), \Wdots{3}, \((F)\) irgendwie zusammengesetzt ist.

Auf eine weitere Untersuchung dieser Functionen von mehreren Veränderlichen und der Hülfsmittel, welche der letzte Satz für die Integration linearer Differentialgleichungen bietet, muss ich für jetzt verzichten und bemerke nur noch, dass ein Integral einer algebraischen Function als ein specieller Fall der hier behandelten Functionen betrachtet werden kann, und dass man durch Anwendung dieser Principien auf ein solches Integral auf Functionen geführt wird, welche die allgemeinen \(\vartheta\)-Reihen mit beliebigen Periodicitätsmoduln darstellen.\par}

\begin{center}
\textbf{Bestimmung der Form der Differentialgleichung.}
\end{center}

Es wird die nächste Aufgabe der auf diese Principien zu gründenden Theorie der linearen Differentialgleichungen sein, die einfachsten Systeme jeder Klasse aufzusuchen, und zu diesem Ende zunächst die Form der Differentialgleichung näher zu bestimmen. Verstehen wir unter den obigen Functionen \(y^{(1)}\), \(y^{(2)},\Wdots{3}, y^{(n)}\) jetzt, wie \textls{Lagrange}, die successiven Derivirten der Function \(y\), so werden die Gleichungen (2) die Differentialgleichung, welcher sie genügen, darstellen. Der Grad der ganzen Functionen, welche für die Coefficienten gesetzt werden können, bestimmt sich folgendermassen: durch jede Differentiation nach \(x\) werden sämmtliche Exponenten der Charakteristik, vorausgesetzt dass keiner eine ganze Zahl ist, um die Einheit erniedrigt. Es bleibt daher:
\[
\sum\pm\,(y_1y_2^{(1)}\Wdots{3}y_n^{(n-1)})\,(x-a)^{-\bar\mu}\,(x-b)^{-\bar\nu}\Wdots{3}(x-g)^{-\bar\varrho}=X_0
\]
\noindent allenthalben endlich und einändrig, wenn man
\[
\bar\mu=\Wsum\nolimits_i\mu_i-\frac{n\pdot n-1}{2}\,;\;\bar\nu=\Wsum\nolimits_i\nu_i-\frac{n\pdot n-1}{2}\,;\Wdots{2};\bar\varrho=\Wsum\nolimits_i\varrho_i-\frac{n\pdot n-1}{2}
\]
\noindent setzt. Für \(x=\infty\) wird, da die Functionen \(y\) endlich und einändrig bleiben, \(\Wsum\pm y_1y_2^{(1)}\Wdots{2}y_n^{(n-1)}\) unendlich klein von der Ordnung: \(n\,(n-1)\). Der Grad der ganzen Function \(X_0\) ist daher
\[
r=(m-2)\,\frac{n\pdot n-1}{2}-s,
\]
\noindent wenn \(m\) die Anzahl der Verzweigungswerthe und \(s\) die Summe der Exponenten in der Charakteristik bezeichnet.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0403}{XXI}{387}\WHead{R}{387}{mit algebraischen Coefficienten.}\WSig{}{25*}}%
\Folio{R-0403}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0403}{387}}%
Wenn in dem System der \(n\pdot n+1\) Grössen \(y\) statt der letzten Verticalreihe die \((n+1-t)\)te weggelassen wird, so muss die aus ihnen gebildete Determinante allgemein zu reden mit um \(t\) höheren Potenzen von \(x-a\), \(x-b,\Wdots{3}, x-g\) multiplicirt werden und wird dadurch eine ganze Function vom Grade \(r+(m-1)t\) [nur für \(t=n\) ist dieser Grad \(r+(m-2)n\)].

Die Differentialgleichung lässt sich daher, wenn man das Product \((x-a)\,(x-b)\Wdots{3}(x-g)\) durch \(\omega\) bezeichnet in die Form:
\[X_ny+\omega X_{n-1}y'+\Wcdots{3}\Sic{86}\omega^n X_0y^{(n)}=0\]
setzen, so dass die Grössen \(X_t\) ganze rationale Functionen vom Grade \(r+(m-1)t\) sind. [\(X_n\) vom Grade \(r+(m-2)n\).]

Man untersuche jetzt, welchen Bedingungen die Coefficienten dieser Functionen genügen müssen, damit nur für die Werthe \(a, b,\Wdots{3}, g\) eine Verzweigung eintritt und die Unstetigkeitsexponenten für sie die gegebenen Werthe haben. Eine Verzweigung findet so lange und nur so lange nicht statt, als sich alle Lösungen der Differentialgleichung nach ganzen Potenzen der Aenderung von \(x\) entwickeln lassen, oder so lange die Entwicklung von \(y\) nach dem \textls{Mac-Laurin}'schen Satz \(n\) willkürliche Constanten enthält. Dies ist immer der Fall, wenn \(a_n\) von 0 verschieden ist. Man hat daher nur den Fall \(a_n=0\) zu untersuchen. Setzt man die Differentialgleichung in die Form:
\[b_0y+b_1\,(x-a)\,y'+b_2(x-a)^2y''+\Wcdots{3}+b_n\,(x-a)^ny^{(n)}=0,\]
so müssen, damit um \(x=a\) die Function \(y\) den vorgeschriebenen Charakter hat, \(\mu_1, \mu_2,\Wdots{2}, \mu_n\) sämmtlich Wurzeln der Gleichung
\[b_0+b_1\,\mu+\Wcdots{3}+b_n\mu\,(\mu-1)\Wdots{3}(\mu-n+1)=0\]
sein. Dieses liefert \(n\) Bedingungen für die Functionen \(X\) und erfordert überdies, da alle Grössen \(\mu\) endlich und unter einander ungleich sind, dass \(b_n\) für \(x=a\) nicht 0 sei. Aehnliches gilt für die übrigen Wurzeln \(b, c,\Wdots{3}, g\) von \(\omega=0\). Es kann sonach \(X_0=0\) mit \(\omega=0\) keine Wurzel gemeinschaftlich haben.

Ist nun (für eine Wurzel von \(X_0=0\)) \(a_n=0\), \(a_{n-1}\) aber von 0 verschieden, so können (für diese) \(y, y',\Wdots{3}, y^{(n-2)}\) willkürlich angenommen werden, dann aber ist \(y^{(n-1)}\) durch die Differentialgleichung
\[a_n\,y^{(n)}+a_{n-1}\,y^{(n-1)}+\Wcdots{3}+a_0\,y=0\]
bestimmt, so dass \(n-1\) willkürliche Constanten in den \(n-1\) ersten Gliedern der \textls{Mac-Laurin}'schen Reihe auftreten, die letzte Constante aber frühestens im \((n+1)\)ten. Man nehme an, dass sie zuerst im \((n+h)\)ten erscheine.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0404}{XXI}{388}\WHead{L}{388}{XXI. Zwei allgemeine Sätze über lineäre Differentialgleichungen}}%
\Folio{R-0404}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0404}{388}}%
Eliminirt man dann aber in der \(h\)ten Derivirten der Differentialgleichung:
\[a_ny^{(n+h)}+(ha_n'+a_{n-1})y^{(n+h-1)}+\Wcdots{3}=0\]
die Grössen \(y^{(n+h-2)},\Wdots{4}, y^{(n-1)}\) mittelst der vorhergehenden Derivirten und der Differentialgleichung selbst, so müssen die Coefficienten von \(y^{(n+h-1)}\), \(y^{(n-2)}\), \(y^{(n-3)},\Wdots{2}, y\) sämmtlich verschwinden, da diese Grössen von einander unabhängig sind. Man erhält also
\[ha_n'+a_{n-1}=0,\]
also \(a_n'\) von 0 verschieden und ausserdem noch \(n-1\) Gleichungen, und es ergeben sich \(n\) Bedingungsgleichungen für die Coefficienten der Functionen \(X\).

Man setze nun zweitens voraus, dass \(a_n\) und \(a_{n-1}\) gleichzeitig verschwinden, \(a_{n-2}\) aber endlich bleibt, so dass die \(n-2\) ersten Glieder der \textls{Mac-Laurin}'schen Reihe \(n-2\) willkürliche Constanten enthalten, und nehme an, dass die folgende im \((n+h-1)\)ten, die letzte im \((n+h'-1)\)ten zuerst auftrete. Alsdann ergeben sich, damit \(y^{(n+h-2)}\) und \(y^{(n+h'-2)}\) von den Werthen der niedrigeren Differentialquotienten unabhängig werden, die Gleichungen:
\[
\begin{aligned}
a_n'=0,\quad &\frac{h\pdot h-1}{2}\,a_n''+ha_{n-1}'+a_{n-2}=0,\\
&\frac{h'\pdot h'-1}{2}\,a_n''+h'a_{n-1}'+a_{n-2}=0,
\end{aligned}
\]
also \(a_n''\) und \(a_{n-1}'\) von Null verschieden, und ausserdem \(2n-3\) Gleichungen. Es werden also zwei Linearfactoren von \(a_n=0\) und man erhält \(2n\) Bedingungen für die Functionen \(X\).

Auf ähnliche Art findet man für den Fall wenn \(a_n\), \(a_{n-1}\), \(a_{n-2}\) gleichzeitig verschwinden, \(a_{n-3}\) aber endlich bleibt, und die drei letzten willkürlichen Constanten zuerst im \((n+h-2)\)ten, \((n+h'-2)\)ten, \((n+h''-2)\)ten Gliede auftreten, die Bedingungen:
\[
\begin{gathered}
a_n'=0,\quad a_n''=0,\ a_{n-1}'=0,\\
\frac{h\pdot h-1\pdot h-2}{1\pdot 2\pdot 3}\,a_n'''+\frac{h\pdot h-1}{1\pdot 2}\,a_{n-1}''+ha_{n-2}'+a_{n-3}=0
\end{gathered}
\]
für \(h, h', h''\) und ausserdem noch \(3n-6\) Gleichungen, so dass \(a_n\) drei und nur drei gleiche Wurzeln hat, und \(3n\) Bedingungen erfüllt werden müssen. Durch Verallgemeinerung dieser Schlüsse ergiebt sich offenbar, dass jeder Linearfactor von \(X_0\) \(n\) Bedingungen zwischen den Functionen \(X\) zur Folge hat\WMark{*)}\PrintNote{R-0404-1}{388}{\WMark{*)}\, Ueber das Verhalten der Differentialgleichung für unendliche Werthe von \(x\) findet sich im \textls{Riemann}'schen Manuscript nichts; die Abzählung der Constanten ist nur angedeutet; das Folgende ist daher so gut als möglich vom Herausgeber ergänzt. Es ist bereits in der ersten Auflage bemerkt, dass es eine wesentliche Vereinfachung zur Folge hat, wenn man einen der Unstetigkeitspunkte ins Unendliche verlegt. Bei dieser Vereinfachung, die hier durchgeführt ist, wird zugleich ein Irrthum vermieden, der bei der Constantenzählung in der ersten Auflage enthalten war, auf den mich Herr Dr. Hilbert aufmerksam gemacht hat.\quad W.}.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0405}{XXI}{389}\WHead{R}{389}{mit algebraischen Coefficienten.}}%
\Folio{R-0405}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0405}{389}}%
Wir wollen nun annehmen, dass einer der singulären Punkte, etwa \(g\) im Unendlichen liegt und mit \(\omega\) die Function \((m-1)\)ten Grades
\[\omega=(x-a)\,(x-b)\Wcdots{3}\]
bezeichnen.

Die aus der Matrix
\[
\begin{array}{c}
y_1,\ y_1'\Wcdots{3}y_1^{(n)}\\[2pt]
y_2,\ y_2\Sic{87}\Wcdots{3}y_2^{(n)}\\[2pt]
\Wrowdots{5}{5.5em}\\[2pt]
y_n,\ y_n'\Wcdots{3}y_n^{(n)}
\end{array}
\]
gebildeten \(n\)-reihigen Determinanten sollen mit \(\Delta_0, \Delta_1,\Wdots{3}, \Delta_n\) bezeichnet sein, so dass \(y_1, y_2,\Wdots{3}, y_n\) particulare Lösungen der Differentialgleichung
\[y\Delta_0+y'\Delta_1+y''\Delta_2+\Wdots{3}+y^{(n)}\Delta_n=0\]
sind. Die Function
\[\Delta_k\,(x-a)^{-\Wsum\mu}\;(x-b)^{-\Wsum\nu}\Wdots{3}\omega^{-k+\frac{n\pdot n+1}{2}}=X_{n-k}\]
ist dann, wie schon oben bemerkt, eine ganze rationale Function von \(x\), deren Grad sich aus der Betrachtung des singulären Punktes \(x=\infty\) ergiebt, nämlich, wenn mit \(r_t\) der Grad von \(X_t\) bezeichnet wird,
\[r_t=r+(m-2)t,\]
worin
\[r=(m-2)\,\frac{n\pdot n-1}{2}-s\]
der Grad von \(X_0\) und
\[s=\Wsum\mu+\Wsum\nu+\Wcdots{2}+\Wsum\varrho\]
eine ganze Zahl ist.

Die Differentialgleichung für \(y\) lässt sich nun in die Form setzen
\[\omega^n X_0\,y^{(n)}+\omega^{n-1}X_1y^{(n-1)}+\Wdots{3}+\omega\,X_{n-1}\,y'+X_n\,y=0\]
und wegen der \(r\) Nullpunkte von \(X_0\), die nicht zu den singulären gehören sollen, müssen nach dem Obigen \(rn\) Bedingungen zwischen den in dieser Differentialgleichung enthaltenen Constanten stattfinden.

Es bleiben sonach in der Differentialgleichung an verfügbaren Constanten (da ein Coefficient \(=1\) gesetzt werden darf)
\[\sum(r_t+1)-1-rn=r+n+(m-2)\,\frac{n\pdot n+1}{2}\]
oder für \(r\) seinen Werth gesetzt%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0406}{XXI}{390}\WHead{L}{390}{XX. Zwei allgemeine Sätze über lineäre Differentialgleichungen etc.}}%
\Folio{R-0406}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0406}{390}}%
\[-s+(m-2)\,n^2+n\]
und in einem beliebigen System von \(n\) particularen Integralen \(y_1, y_2\Wcdots{3}y_n\), wobei noch \(n^2\) Integrationsconstanten hinzutreten,
\[-s+(m-1)n^2+n\]
unbestimmte Constanten.

Die Zahl der Coefficienten in den Substitutionen \((A)\), \((B)\Wdots{3}(G)\) beträgt \(mn^2\) und so viele Bedingungen würden also erfüllt werden müssen, wenn diese Substitutionen beliebig vorgeschrieben sind. Nun sind aber diese Substitutionen an die Bedingung (1) gebunden, so dass \(n^2\) von den erwähnten Bedingungen eine identische Folge der übrigen sind. Es bleiben daher \((m-1)n^2\) Bedingungen übrig und die Anzahl der nun noch verfügbaren Constanten beträgt \(n-s\). Diese Zahl muss mindestens \(=1\) sein, da ein gemeinschaftlicher Factor bei allen \(y\) willkürlich bleiben muss und daraus folgt
\[s\mathrel{\overset{=}{<}}n-1.\]
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0407,level=1]{XXII. On families of isothermal curves}%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0407}{XXII}{391}\WHead{N}{}{}}%
\Folio{R-0407}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0407}{391}}%
\begin{center}
{\Large XXII.}

\bigskip
{\large Commentatio mathematica, qua respondere tentatur quaestioni\\
ab Ill\textsuperscript{ma} Academia Parisiensi propositae:}
\end{center}

„Trouver quel doit être l'état calorifique d'un corps solide homogène indéfini pour qu'un système de courbes isothermes, à un instant donné, restent isothermes après un temps quelconque, de telle sorte que la température d'un point puisse s'exprimer en fonction du temps et de deux autres variables indépendantes.“\WMark{*)}\PrintNote{R-0407-1}{391}{\WMark{*)}\, Diese Beantwortung der von der Pariser Akademie im Jahre 1858 gestellten und 1868 zurückgezogenen Preisaufgabe wurde von \textls{Riemann} am 1. Juli 1861 der Akademie eingereicht. Der Preis wurde derselben nicht zuerkannt, weil die Wege, auf denen die Resultate gefunden wurden, nicht vollständig angegeben sind. Von der Ausführung einer beabsichtigten ausführlicheren Bearbeitung des Gegenstandes wurde \textls{Riemann} durch seinen Gesundheitszustand abgehalten.}

\begin{flushright}
\small\textbf{Et his principiis via sternitur ad majora.}
\end{flushright}

\begin{center}
1.
\end{center}

Quaestionem ab ill\textsuperscript{ma} Academia propositam ita tractabimus, ut primum quaestionem generaliorem solvamus:

{\setlength{\leftskip}{2.5em}\noindent quales esse debeant proprietates corporis motum caloris determinantes et distributio caloris, ut detur systema linearum quae semper isothermae maneant,\par}

\noindent deinde

{\setlength{\leftskip}{2.5em}\noindent ex solutione generali hujus problematis eos casus seligamus, in quibus proprietates illae evadant ubique eaedem, sive corpus sit homogeneum.\par}

\begin{center}
\textbf{Pars prima.}
\end{center}

\begin{center}
2.
\end{center}

Priorem quaestionem ut aggrediamur, considerandus est motus caloris in corpore qualicunque. Si \(u\) denotat temperaturam tempore%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0408}{XXII}{392}\WHead{L}{392}{XXII. Commentatio mathematica, qua respondere tentatur}}%
\Folio{R-0408}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0408}{392}}%
\(t\) in puncto \((x_1, x_2, x_3)\) aequationem generalem, secundum quam haec functio \(u\) variatur, hujus esse formae constat,
\[
\begin{aligned}
&\frac{\partial\left(a_{1,1}\frac{\partial u}{\partial x_1}+a_{1,2}\frac{\partial u}{\partial x_2}+a_{1,3}\frac{\partial u}{\partial x_3}\right)}{\partial x_1}\\
+&\frac{\partial\left(a_{2,1}\frac{\partial u}{\partial x_1}+a_{2,2}\frac{\partial u}{\partial x_2}+a_{2,3}\frac{\partial u}{\partial x_3}\right)}{\partial x_2}\\
+&\frac{\partial\left(a_{3,1}\frac{\partial u}{\partial x_1}+a_{3,2}\frac{\partial u}{\partial x_2}+a_{3,3}\frac{\partial u}{\partial x_3}\right)}{\partial x_3}=h\frac{\partial u}{\partial t}.
\end{aligned}
\tag*{(I)}
\]
\noindent Qua in aequatione quantitates \(a\) conductibilitates resultantes, \(h\) calorem specificum pro unitate voluminis, sive productum ex calore specifico in densitatem designant et tanquam functiones pro lubitu datae ipsarum \(x_1\), \(x_2\), \(x_3\) spectantur. Disquisitionem nostram ad eum casum restringimus, in quo conductibilitas eadem est in binis directionibus oppositis ideoque inter quantitates \(a\) relatio
\[
a_{\iota,\iota'}=a_{\iota',\iota}
\]
\noindent intercedit. Praeterea quum calor a loco calidiore in frigidiorem migret necesse est, ut forma secundi gradus
\[
\begin{pmatrix}
a_{1,1},\; a_{2,2},\; a_{3,3}\\
a_{2,3},\; a_{3,1},\; a_{1,2}
\end{pmatrix}
\]
\noindent sit positiva.

\begin{center}
3.
\end{center}

Iam in aequatione (I) in locos coordinatarum rectangularium \(x_1, x_2, x_3\) tres variabiles independentes quaslibet novas \(s_1\), \(s_2\), \(s_3\) introducamus.

Haec transformatio aequationis (I) facillime inde peti potest, quod haec aequatio conditio est necessaria et sufficiens, ut, designante \(\delta u\) variationem quamcunque infinite parvam ipsius \(u\), integrale
\[
\delta\int\int\int\sum_{\iota,\iota'}a_{\iota,\iota'}\frac{\partial u}{\partial x_\iota}\frac{\partial u}{\partial x_{\iota'}}dx_1\,dx_2\,dx_3+\int\int\int 2h\frac{\partial u}{\partial t}\delta u dx_1 dx_2 dx_3
\tag*{(\textit{A})}
\]
\noindent per corpus extensum, solum a valore variationis \(\delta u\) in superficie pendeat. Introductis novis variabilibus haec expressio (\(A\)) transibit in
\[
\delta\int\int\int\sum_{\iota,\iota'}b_{\iota,\iota'}\frac{\partial u}{\partial s_\iota}\frac{\partial u}{\partial s_{\iota'}}ds_1\,ds_2\,ds_3+\int\int\int 2k\frac{\partial u}{\partial t}\delta u\,ds_1\,ds_2\,ds_3
\tag*{(\textit{B})}
\]
\noindent posito brevitatis causa
\[
\frac{\displaystyle\sum_{\iota,\iota'}a_{\iota,\iota'}\tfrac{\partial s_\mu}{\partial x_\iota}\tfrac{\partial s_\nu}{\partial x_{\iota'}}}{\displaystyle\sum\pm\tfrac{\partial s_1}{\partial x_1}\tfrac{\partial s_2}{\partial x_2}\tfrac{\partial s_3}{\partial x_3}}=b_{\mu,\nu},\qquad
\frac{h}{\displaystyle\sum\pm\tfrac{\partial s_1}{\partial x_1}\tfrac{\partial s_2}{\partial x_2}\tfrac{\partial s_3}{\partial x_3}}=k.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0409}{XXII}{393}\WHead{R}{393}{quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae.}}%
\Folio{R-0409}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0409}{393}}%
Quodsi formarum secundi gradus
\[
\text{(1)}\quad\begin{pmatrix}
a_{1,1},\; a_{2,2},\; a_{3,3}\\
a_{2,3},\; a_{3,1},\; a_{1,2}
\end{pmatrix}\qquad
\text{(2)}\quad\begin{pmatrix}
b_{1,1},\; b_{2,2},\; b_{3,3}\\
b_{2,3},\; b_{3,1},\; b_{1,2}
\end{pmatrix}
\]
\noindent determinantes sunt \(A\), \(B\) et formae adjunctae
\[
\text{(3)}\quad\begin{pmatrix}
\alpha_{1,1},\; \alpha_{2,2},\; \alpha_{3,3}\\
\alpha_{2,3},\; \alpha_{3,1},\; \alpha_{1,2}
\end{pmatrix}\qquad
\text{(4)}\quad\begin{pmatrix}
\beta_{1,1},\; \beta_{2,2},\; \beta_{3,3}\\
\beta_{2,3},\; \beta_{3,1},\; \beta_{1,2}
\end{pmatrix}
\]
\noindent invenietur
\[
A=B\sum\pm\frac{\partial s_1}{\partial x_1}\frac{\partial s_2}{\partial x_2}\frac{\partial s_3}{\partial x_3}
\]
\noindent et
\[
\beta_{\mu,\nu}=\sum_{\iota,\iota'}\alpha_{\iota,\iota'}\frac{\partial x_\iota}{\partial s_\mu}\frac{\partial x_{\iota'}}{\partial s_\nu}
\]
\noindent ideoque
\[
\sum_{\iota,\iota'}\alpha_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}=\sum_{\iota,\iota'}\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}
\]
\noindent et
\[
\frac{h}{A}=\frac{k}{B}.
\]

Unde facile perspicitur transformationem aequationis (I) reduci posse ad transformationem expressionis \(\Wsum\limits_{\iota,\iota'}\alpha_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\).

Quae quum ita sint, problema nostrum generale hoc modo solvere possumus, ut primum quaeramus, quales esse debeant functiones \(b_{\iota,\iota'}\) et \(k\) ipsarum \(s_1\), \(s_2\), \(s_3\), ut \(u\) ab una harum quantitatum non pendere possit. Qua quaestione soluta expressio \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) formari poterit. Tum ut, datis valoribus quantitatum \(a_{\iota,\iota'}\) et quantitatis \(h\), inveniamus, num \(u\) functio temporis et duarum tantum variabilium fieri possit et quibusnam in casibus, quaerendum est, an expressio illa \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in formam datam transformari possit; et hanc quaestionem infra videbimus eadem fere methodo tractari posse, qua \textls{Gauss} in theoria superficierum curvarum usus est.

\begin{center}
4.
\end{center}

Primum igitur quaeramus, quales esse debeant functiones \(b_{\iota,\iota'}\) et \(k\) ipsarum \(s_1\), \(s_2\), \(s_3\), ut \(u\) ab una harum quantitatum non pendere possit. Ut denotationem simpliciorem reddamus, quantitates \(s_1, s_2, s_3\) per \(\alpha\), \(\beta\), \(\gamma\) designemus et formam (2) per
\[
\begin{pmatrix}
a,\; b,\; c\\
a',\; b',\; c'
\end{pmatrix}
\]
\noindent si \(u\) a \(\gamma\) non pendet, aequatio differerentialis\Sic{88} erit formae
\[
a\frac{\partial^2u}{\partial\alpha^2}+2c'\frac{\partial^2u}{\partial\alpha\,\partial\beta}+b\frac{\partial^2u}{\partial\beta^2}+e\frac{\partial u}{\partial\alpha}+f\frac{\partial u}{\partial\beta}-k\frac{\partial u}{\partial t}=F=0
\tag*{(II)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0410}{XXII}{394}\WHead{L}{394}{XXII. Commentatio mathematica, qua respondere tentatur}}%
\Folio{R-0410}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0410}{394}}%
\noindent posito
\[
\frac{\partial a}{\partial\alpha}+\frac{\partial c'}{\partial\beta}+\frac{\partial b'}{\partial\gamma}=e,\quad
\frac{\partial b}{\partial\beta}+\frac{\partial c'}{\partial\alpha}+\frac{\partial a'}{\partial\gamma}=f.
\]

Tribuendo ipsi \(\gamma\) valores determinatos diversos ex aequatione (II) inter sex quotientes differentiales ipsius \(u\) obtinebuntur aequationes diversae, quarum coefficientes a \(\gamma\) non pendent. Quodsi ex his aequationibus \(m\) sunt a se independentes
\[
F_1=0,\ F_2=0,\Wdots{3},\ F_m=0,
\]
\noindent ita ut caeterae omnes ex iis sequantur, aequatio \(F=0\) necesse est pro quovis ipsius \(\gamma\) valore ex his \(m\) aequationibus fluat, unde \(F\) formae esse debet
\[
c_1F_1+c_2F_2+\Wcdots{3}+c_mF_m,
\]
\noindent qua in expressione solae quantitates \(c\) a \(\gamma\) pendent.

Iam casus singulos, quando \(m\) est \(1, 2, 3, 4\) paulo accuratius examinemus simulque aequationes a \(\gamma\) independentes, in quas aequatio \(F=0\) dissolvitur, in formas simpliciores redigere curemus.

Casus primus, \(m=1\).

Si \(m=1\), in aequatione (II) rationes coefficientium a \(\gamma\) non pendebunt. At introducendo in locum ipsius \(\gamma\) novam variabilem \(\int k\,d\gamma\) semper effici potest, ut \(k\) fiat \(=1\), quo pacto coefficientes omnes a \(\gamma\) evadent independentes. Porro introducendo in locos ipsarum \(\alpha\), \(\beta\) novas variabiles semper effici potest, ut \(a\) et \(b\) evanescant. Hoc enim eveniet, si expressio \(b\,d\alpha^2+\Sic{89}2c'\,d\alpha\,d\beta+a\,d\beta^2\) (quae quadratum expressionis differentialis linearis esse nequit, si (2) est forma positiva) in formam \(m\,d\alpha'\,d\beta'\) redigitur et quantitates \(\alpha'\), \(\beta'\) tanquam variabiles independentes sumuntur.

Aequatio igitur differentialis (II) hoc in casu in formam
\[
2c'\frac{\partial^2u}{\partial\alpha\,\partial\beta}+e\frac{\partial u}{\partial\alpha}+f\frac{\partial u}{\partial\beta}=\frac{\partial u}{\partial t}
\]
\noindent redigi potest et in forma (2) \(a\), \(b\) tum erunt \(=0\), \(a'\) et \(b'\) functiones lineares ipsius \(\gamma\), et \(c'\) a \(\gamma\) independens. Caeterum patet temperaturam in hoc casu semper a \(\gamma\) independentem manere, si temperatura initialis sit functio quaelibet solarum \(\alpha\) et \(\beta\).

Casus secundus, \(m=2\).

Si aequatio (II) in duas aequationes a \(\gamma\) independentes discinditur, ope alterius \(\frac{\partial u}{\partial t}\) ex altera ejici potest. Brevitatis causa haec ita exhibeatur
\[
\varDelta u=0,
\tag*{(1)}
\]
\noindent illa%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0411}{XXII}{395}\WHead{R}{395}{quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae.}}%
\Folio{R-0411}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0411}{395}}%
\[
\varLambda u=\frac{\partial u}{\partial t},
\tag*{(2)}
\]

\noindent denotantibus \(\varDelta\) et \(\varLambda\) expressiones characteristicas ex \(\partial_\alpha\) et \(\partial_\beta\) conflatas.

Aequationem priorem facile perspicitur mutatis variabilibus independentibus ita transformari posse ut sit \(\varDelta\)
\[
\begin{array}{l}
\text{vel}=\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\\[4pt]
\text{vel}=\partial_\alpha^2+e\partial_\alpha+f\partial_\beta\\[4pt]
\text{vel}=\partial_\alpha,
\end{array}
\]

\noindent valoribus \(e=0\), \(f=0\) non exclusis.

Quoniam sit
\[
0=\partial_t\varDelta u=\varDelta\partial_t u=\varDelta\varLambda u,
\]

\noindent ex his duabus aequationibus (1) et (2) sequitur
\[
\varDelta\varLambda u=0.
\tag*{(3)}
\]

Iam duo distinguendi sunt casus, prout haec aequatio (3) vel ex aequatione (1) fluat, (\(\alpha\)), sive sit
\[
\varDelta\varLambda=\varTheta\varDelta
\]

\noindent denotante \(\varTheta\) novam expressionem characteristicam, vel non fluat, (\(\beta\)), novamque aequationem a \(\varDelta u\) independentem sistat.

Casum priorem (\(\alpha\)) ut saltem pro una forma ipsius \(\varDelta\) perscrutemur, supponamus
\[
\varDelta=\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta.
\]

\noindent Tum \(\varDelta\varLambda u\) ope aequationis \(\varDelta u=0\) ad expressionem reduci potest, quae solas derivationes secundum alteram utram variabilem contineat et coefficientes omnes cifrae aequales habere debeat. Ponamus, quum terminus \(\partial_\alpha\partial_\beta\) continens ope aequationis \(\varDelta u=0\) ejici possit,
\[
\varLambda=a\partial_\alpha^2+b\partial_\beta^2+c\partial_\alpha+d\partial_\beta
\]

\noindent formemusque expressionem
\[
\varDelta\varLambda-\varLambda\varDelta.
\]

\noindent In hac expressione quum coefficientes ipsarum \(\partial_\alpha^3\), \(\partial_\beta^3\) evanescere debeant, invenitur \(\dfrac{\partial a}{\partial\beta}=0\), \(\dfrac{\partial b}{\partial\alpha}=0\), unde si casus speciales \(a=0\), \(b=0\) excluduntur, mutatis variabilibus independentibus effici potest, ut sit \(a=b=1\). Tum autem invenitur ponendo coefficientes ipsarum \(\partial_{\alpha}^2\), \(\partial_\beta^2\) in expressione reducta \(\varDelta\varLambda\) cifrae aequales
\[
\frac{\partial c}{\partial\beta}=2\frac{\partial e}{\partial\alpha},\quad\frac{\partial d}{\partial\alpha}=2\frac{\partial f}{\partial\beta},
\]

\noindent unde poni potest%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0412}{XXII}{396}\WHead{L}{396}{XXII. Commentatio mathematica, qua respondere tentatur}}%
\Folio{R-0412}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0412}{396}}%
\[
\begin{aligned}
\varDelta&=\partial_\alpha\partial_\beta+\frac{\partial m}{\partial\beta}\partial_\alpha+\frac{\partial n}{\partial\alpha}\partial_\beta\\
\varLambda&=\partial_\alpha^2+\partial_\beta^2+2\frac{\partial m}{\partial\alpha}\partial_\alpha+2\frac{\partial n}{\partial\beta}\partial_\beta
\end{aligned}
\]

\noindent denotantibus \(m\), \(n\) functiones ipsarum \(\alpha\), \(\beta\), quae jam duabus aequationibus differentialibus sufficere debent, ut coefficientes ipsarum \(\partial_\alpha\), \(\partial_\beta\) in expressione reducta \(\varDelta\varLambda\) evanescant.

Prorsus simili modo in reliquis casibus specialibus formae simplicissimae ipsarum \(\varDelta\) et \(\varLambda\) inveniuntur conditioni
\[
\varDelta\varLambda=\varTheta\varDelta
\]

\noindent satisfacientes. Sed huic disquisitioni prolixiori quam difficiliori hic non immoramur.

Caeterum patet in hoc casu temperaturam semper a \(\gamma\) independentem manere, si temperatura initialis est functio quaelibet ipsarum \(\alpha\) et \(\beta\) aequationi \(\varDelta u=0\) satisfaciens; sequitur enim ex aequationibus
\[
\begin{gathered}
\varDelta u=0\\
\varLambda u=\frac{\partial u}{\partial t}
\end{gathered}
\]

\noindent \(0=\varTheta\varDelta u=\varDelta\varLambda u=\varDelta\partial_t u=\dfrac{\partial\varDelta u}{\partial t}\) et proin aequatio \(\varDelta u=0\) subsistere pergit, si initio valet et functio \(u\) secundum aequationem \(\varLambda u=\dfrac{\partial u}{\partial t}\) variatur. Tum autem satisfit legi motus caloris sive aequationi \(F=0\).

\begin{center}
5.
\end{center}

Restat casus specialis alter (\(\beta\)) quando \(\varDelta\varLambda u=0\) a \(\varDelta u=0\) est independens. Ut simul et casus sequentes \(m=3\), \(m=4\) amplectemur, suppositionem generaliorem examinemus, praeter aequationem \(\varDelta u=0\) haberi aequationem differentialem quamlibet linearem \(\varTheta u=0\), ipsum \(\dfrac{\partial u}{\partial t}\) non continentem et a \(\varDelta u=0\) independentem.

Si \(\varDelta\) est formae \(\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\), ope aequationis \(\varDelta u=0\) expressio \(\varTheta\) a derivationibus secundum ambas variabiles liberari potest.

Iam duo distinguendi sunt casus.

Si ex expressione \(\varTheta\) omnes quotientes differentiales secundum alteram utram variabilem ex.\ gr.\ secundum \(\beta\) simul excidunt, obtinetur aequatio differentialis solos quotientes differentiales secundum \(\alpha\) continens formae
\[
\sum_\nu a_\nu\frac{\partial^\nu u}{\partial\alpha^\nu}=0,
\tag*{(1)}
\]

\noindent sin minus, semper elici poterit aequatio differentialis formae%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0413}{XXII}{397}\WHead{R}{397}{quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae.}}%
\Folio{R-0413}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0413}{397}}%
\[
\sum_\nu a_\nu\frac{\partial^\nu u}{\partial t^\nu}=0
\tag*{(2)}
\]

\noindent sive solos quotientes differentiales secundum \(t\) continens.

Nam in hoc casu expressiones \(\varLambda u\), \(\varLambda^2u\), \(\varLambda^3u\), \Wdots{2}, quibus quotientes differentiales ipsius \(u\) secundum \(t\) aequales sunt, ope aequationum \(\varDelta u=0\), \(\varTheta u=0\) semper ita transformari possunt, ut solos quotientes differentiales secundum alteram utram variabilem contineant eosque non altiores quam \(\varTheta u\). Quorum numerus quum sit finitus, eliminando aequationem formae (2) obtineri posse manifestum est. Coefficientes \(a_\nu\) utriusque aequationis sunt functiones ipsarum \(\alpha\), \(\beta\).

Observare conveniet, alteram utram harum aequationum semper valere etiamsi \(\varDelta\) non sit formae \(\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\). Casus specialis, quando \(\varDelta=\partial_\alpha^2+e\partial_\alpha+f\partial_\beta\) ad utrumque casum referri potest, quum ope aequationis \(\varDelta u=0\) tum ex \(\varTheta u\), tum ex \(\varLambda u\) omnes derivationes secundum \(\beta\) ejici possint, quo facto aequatio utriusque formae facile obtinetur. Si \(f=0\), hic casus sicuti casus \(\varDelta=\partial_\alpha\) ad casum priorem referendus est.

Iam casum posteriorem accuratius perscrutemur.

Solutionem generalem aequationis
\[
\sum_\nu a_\nu\frac{\partial^\nu u}{\partial t^\nu}=0
\]

\noindent e terminis formae \(f(t)e^{\lambda t}\) conflatam esse constat, denotante \(f(t)\) functionem integram ipsius \(t\) et \(\lambda\) quantitatem a \(t\) non pendentem, facileque perspicitur hos terminos singulos aequationi (I) satisfacere debere. Iam demonstrabimus fieri non posse, ut sit \(\lambda\) functio ipsarum \(x_1\), \(x_2\), \(x_3\).

Sit \(kt^n\) terminus summus functionis \(f(t)\) distinguanturque duo casus.

1\textsuperscript{0}. Quando \(\lambda\) aut realis est aut formae \(\mu+\nu i\) et \(\mu\), \(\nu\) functiones unius variabilis realis \(\alpha\) ipsarum \(x_1\), \(x_2\), \(x_3\), substituendo \(u=f(t)e^{\lambda t}\) in parte laeva aequationis (I) coefficiens ipsius \(t^{n+2}e^{\lambda t}\) invenitur
\[
=k\left(\frac{\partial\lambda}{\partial\alpha}\right)^2\sum_{\iota,\iota'}a_{\iota,\iota'}\frac{\partial\alpha}{\partial x_\iota}\frac{\partial\alpha}{\partial x_{\iota'}}.
\]

Sed haec quantitas evanescere nequit, nisi
\[
\frac{\partial\alpha}{\partial x_1}=\frac{\partial\alpha}{\partial x_2}=\frac{\partial\alpha}{\partial x_3}=0
\]

\noindent sive \(\alpha=\mathrm{const.}\), quum forma
\[
\begin{pmatrix}
a_{1,1}, & a_{2,2}, & a_{3,3}\\
a_{2,3}, & a_{3,1}, & a_{1,2}
\end{pmatrix}
\]

\noindent ut supra monuimus, sit forma positiva.%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0414}{XXII}{398}\WHead{L}{398}{XXII. Commentatio mathematica, qua respondere tentatur}}%
\Folio{R-0414}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0414}{398}}%
2\textsuperscript{0}. Quando \(\lambda\) est formae \(\mu+\nu i\) et \(\mu\), \(\nu\) sunt functiones independentes ipsarum \(x_1\), \(x_2\), \(x_3\), quantitates \(\mu+\nu i\) et \(\mu-\nu i\) pro variabilibus independentibus \(\alpha\) et \(\beta\) sumi poterunt continebitque ipsum \(u\) praeter terminum \(f(t)e^{\alpha t}\) etiam terminum complexum conjugatum \(\varphi(t)e^{\beta t}\). Quodsi
\[
\varDelta u=a\frac{\partial^2u}{\partial\alpha^2}+b\frac{\partial^2u}{\partial\alpha\partial\beta}+c\frac{\partial^2u}{\partial\beta^2}+e\frac{\partial u}{\partial\alpha}+f\frac{\partial u}{\partial\beta}
\]

\noindent est, ex aequatione \(\varDelta u=0\) substituendo \(u=f(t)e^{\alpha t}\) et aequando coefficientem ipsius \(t^{n+2}e^{\alpha t}\) cifrae, obtinetur \(a=0\) et perinde \(c=0\) substituendo \(u=\varphi(t)e^{\beta t}\). Unde ope aequationis \(\varDelta u=0\) aequatio \(\varLambda u=\dfrac{\partial u}{\partial t}\) ita transformari potest, ut solos quotientes differentiales secundum alteram utram variabilem contineat. Sed substituendo
\[
u=f(t)e^{\alpha t},\quad u=\varphi(t)e^{\beta t}
\]

\noindent coefficiens summi cujusque horum quotientium differentialium invenitur \(=0\), unde et hi quotientes differentiales ex aequatione \(\varLambda u=\dfrac{\partial u}{\partial t}\) omnes excidere debent, q.\ e.\ a., quum \(u\) ex hyp.\ non sit constans.

In casu igitur posteriori functio \(u\) componitur e numero finito terminorum formae \(f(t)e^{\lambda t}\), in quibus \(\lambda\) est constans et \(f(t)\) functio integra ipsius \(t\).

In casu priori quando habetur aequatio formae
\[
\sum a_\nu\frac{\partial^\nu u}{\partial\alpha^\nu}=0,
\tag*{(1)}
\]

\noindent functio \(u\) erit formae
\[
u=\sum_\nu q_\nu p_\nu,
\]

\noindent denotantibus \(p_1\), \(p_2\), \Wdots{3} solutiones particulares aequationis (1) et \(q_1\), \(q_2\), \Wdots{2} constantes arbitrarias sive functiones solarum \(\beta\) et \(t\). Quodsi haec expressio in aequatione
\[
\varLambda u=\frac{\partial u}{\partial t}
\]

\noindent substituitur, obtinetur aequatio formae
\[
\sum PQ=0,
\]

\noindent in qua quantitates \(Q\) sunt quotientes differentiales ipsarum \(q\) ideoque functiones solarum \(\beta\) et \(t\), quantitates \(P\) autem functiones solarum \(\alpha\) et \(\beta\). At tali aequationi supra vidimus, si ex \(n\) terminis componatur, subjacere \(\mu\) aequationes lineares inter functiones \(Q\) et \(n-\mu\) aequationes inter functiones \(P\), quarum coefficientes sint functiones solius \(\beta\), denotante \(\mu\) quempiam numerorum 0, 1, 2, \Wdots{2}, \(n\). Obtinebuntur%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0415}{XXII}{399}\WHead{R}{399}{quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae.}}%
\Folio{R-0415}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0415}{399}}%
igitur expressiones ipsarum \(\frac{\partial q}{\partial t}\) per quotientes differentiales ipsarum \(q\) secundum \(\beta\) ab ipsa \(\alpha\) liberae.

Iam casus singulos problematis nostri ad hunc casum pertinentes perlustremus.

Quando \(m=2\) et \(\varDelta\) est formae \(\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\), aequatio reducta \(\varDelta\varLambda u=0\), si a quotientibus differentialibus secundum \(\beta\) libera evadit, formam induet:
\[\frac{\partial^3u}{\partial\alpha^3}+r\frac{\partial^2u}{\partial\alpha^2}+s\frac{\partial u}{\partial\alpha}=0,\]
unde \(u\) erit formae
\[ap+bq+c,\]
denotantibus \(a\), \(b\), \(c\) functiones solarum \(\beta\) et \(t\), \(p\) et \(q\) autem functiones solarum \(\alpha\) et \(\beta\). Iam in locum ipsius \(\alpha\) variabilis independens \(q\) introduci potest. Quo pacto obtinetur
\[u=ap+b\alpha+c,\]
ubi jam sola \(p\) est functio ambarum variabilium \(\alpha\) et \(\beta\). Substituendo hanc expressionem in aequationibus
\[\varDelta u=0,\qquad\varLambda u=\frac{\partial u}{\partial t}\]
coefficientium formae facile eruuntur.

Restat casus quando jam una aequationum, in quas aequatio \(F=0\) discinditur, formam (1) habet, ideoque formam
\[r\frac{\partial^2u}{\partial\alpha^2}+s\frac{\partial u}{\partial\alpha}=0.\]
Tum erit \(u=ap+b\), denotantibus \(a\) et \(b\) functiones solarum \(\beta\) et \(t\) et \(p\) functionem solarum \(\alpha\) et \(\beta\). Si in locum ipsius \(\alpha\) variabilis independens \(p\) introducitur, prodibit
\[u=a\,\alpha+b,\qquad\frac{\partial^2u}{\partial\alpha^2}=0.\]

Invenimus igitur, si \(m\) sit \(=2\) sive aequatio \(F=0\) in duas aequationes
\[\begin{aligned}\varDelta u&=0\\ \varLambda u&=\frac{\partial u}{\partial t}\end{aligned}\]
dissolvatur, esse aut \(\varDelta\varLambda=\varTheta\varDelta\), aut functionem \(u\) compositam esse e numero finito terminorum formae \(f(t)e^{\lambda t}\), in quibus \(\lambda\) constans et \(f(t)\) functio integra ipsius \(t\) est, aut formam induere
\[\varphi(\beta,t)\,\chi(\alpha,\beta)+\alpha\varphi_1(\beta,t)+\varphi_2(\beta,t),\]
si \(m=3\), functionem \(u\) aut esse e numero finito terminorum \(f(t)e^{\lambda t}\) conflatam aut formae
\[\varphi(\beta,t)\alpha+\varphi_1(\beta,t).\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0416}{XXII}{400}\WHead{L}{400}{XXII. Commentatio mathematica, qua respondere tentatur}}%
\Folio{R-0416}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0416}{400}}%
Casus denique \(m=4\) nullo negotio penitus absolvi potest.

Si enim praeter aequationem \(\varLambda u=\frac{\partial u}{\partial t}\) habentur tres aequationes inter
\[\frac{\partial^2u}{\partial\alpha^2},\quad\frac{\partial^2u}{\partial\alpha\,\partial\beta},\quad\frac{\partial^2u}{\partial\beta^2},\quad\frac{\partial u}{\partial\alpha},\;\;\frac{\partial u}{\partial\beta},\]
aut prodibit aequatio formae
\[r\frac{\partial u}{\partial\alpha}+s\frac{\partial u}{\partial\beta}=0\]
et proin variabiles independentes ita eligere licebit, ut \(u\) fiat functio unius tantum variabilis, aut
\[\frac{\partial^2u}{\partial\alpha^2},\quad\frac{\partial^2u}{\partial\alpha\,\partial\beta},\quad\frac{\partial^2u}{\partial\beta^2},\]
ideoque etiam \(\varLambda u\), \(\varLambda^2u\), \(\varLambda^3u\) per \(\frac{\partial u}{\partial\alpha}\), \(\frac{\partial u}{\partial\beta}\) exprimi poterunt. Tum autem emerget aequatio formae
\[a\frac{\partial^3u}{\partial t^3}+b\frac{\partial^2u}{\partial t^2}+c\frac{\partial u}{\partial t}=0,\]
unde \(u\) habebit formam
\[pe^{\lambda t}+qe^{\mu t}+r\ \text{vel}\ (p+qt)e^{\lambda t}+r\]
constatque per praecedentia \(\lambda\) et \(\mu\) esse constantes.

Iam sumta \(p\) pro variabili independente \(\alpha\) et substitutis his expressionibus in aequatione \(\varLambda u=\frac{\partial u}{\partial t}\) invenitur fieri non posse, ut \(q\) sit functio ipsius \(\alpha\), siquidem \(\lambda\) et \(\mu\) sint inaequales. Ergo \(p\) et \(q\) vice variabilium independentium fungi possunt. Praeterea ex aequatione \(\varLambda u=\frac{\partial u}{\partial t}\) invenitur \(r=\text{const.}\)

In hoc igitur casu \(u\) aut est functio ipsius \(t\) et unius tantum variabilis, aut alteram utram formarum
\[\alpha e^{\lambda t}+\beta e^{\mu t}+\text{const.},\quad(\alpha+\beta t)e^{\lambda t}+\text{const.}\]
induet, valore \(\mu=0\) non excluso.

Postquam formae quas functio \(u\) induere potest inventae sunt, aequationes \(F_\nu=0\), quas brevitati consulentes perscribere noluimus, facillimae sunt formatu. Unde in singulis quibusque casibus et forma
\[\begin{pmatrix}b_{1,1}, & b_{2,2}, & b_{3,3}\\ b_{2,3}, & b_{3,1}, & b_{1,2}\end{pmatrix}\]
et forma adjuncta
\[\begin{pmatrix}\beta_{1,1}, & \beta_{2,2}, & \beta_{3,3}\\ \beta_{2,3}, & \beta_{3,1}, & \beta_{1,2}\end{pmatrix}\]
innotescet. Si jam in expressionibus \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in locos quantitatum \(s_1\), \(s_2\), \(s_3\) functiones quaelibet ipsarum \(x_1\), \(x_2\), \(x_3\) substituuntur,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0417}{XXII}{401}\WHead{R}{401}{quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{26}}%
\Folio{R-0417}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0417}{401}}%
manifesto obtinebuntur casus omnes, in quibus \(u\) functio temporis et duarum tantum variabilium fieri possit. Unde quaestio prior soluta erit.

Superest ut quaeramus, quando expressio \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in formam datam \(\Wsum\alpha_{\iota,\iota'}\,dx\Sic{90}\,dx_{\iota'}\) transformari possit.

\begin{center}
\textbf{Pars secunda.}
\end{center}

\begin{center}
\textls{De transformatione expressionis} \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) \textls{in formam datam} \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\).
\end{center}

Quum quaestio ab Ill\textsuperscript{ma} Academia ad corpora homogenea restricta sit, in quibus conductibilitates resultantes sint constantes, evolvamus primum conditiones, ut expressio \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\), aequando quantitates \(s\) functionibus ipsarum \(x\), in formam \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\), constantibus coefficientibus \(a_{\iota,\iota'}\) affectam transformari possit. Deinde de transformatione in formam quamlibet datam pauca adjiciemus.

Expressionem \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\), si est, id quod supponimus, forma positiva ipsarum \(dx\), semper in formam \(\sum\limits_\iota dx_\iota^2\) redigi posse constat. Unde si \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in formam \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\) transformari potest, redigi etiam potest in formam \(\Wsum\limits_\iota dx_\iota^2\) et vice versa. Quaeramus igitur, quando in formam \(\Wsum\limits_\iota dx_\iota^2\) transformari possit.

Sit determinans \(\Wsum\pm b_{1,1}\,b_{2,2}\Wdots{3}b_{n,n}=B\) et determinantes partiales \(=\beta_{\iota,\iota'}\); quo pacto erit \(\sum\limits_\iota\beta_{\iota,\iota'}\,b_{\iota,\iota'}=B\) et \(\Wsum\limits_\iota\beta_{\iota,\iota'}\,b_{\iota,\iota''}=0\), si \(\iota'\gtrless\iota''\).

Si \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}=\Wsum\limits_\iota dx_\iota^2\) pro valoribus quibuslibet ipsarum \(dx\), substituendo \(d+\delta\) pro \(d\) invenitur etiam \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}=\Wsum dx_\iota\,\delta x_\iota\) pro valoribus quibuslibet ipsarum \(dx\) et \(\delta x\).

Hinc si quantitates \(ds_\iota\) per \(dx_\iota\) et quantitates \(\delta x_\iota\) per quantitates \(\delta s_\iota\) exprimuntur, sequitur
\[\frac{\partial x_{\nu'}}{\partial s_\nu}=\sum_\iota b_{\nu,\iota}\frac{\partial s_\iota}{\partial x_{\nu'}}\tag*{(1)}\]
et proinde
\[\frac{\partial s_\iota}{\partial x_{\nu'}}=\sum_\nu\frac{\beta_{\nu,\iota}}{B}\,\frac{\partial x_{\nu'}}{\partial s_\nu}.\tag*{(2)}\]
Unde porro deducitur, quoniam sit
\[\sum_\nu\frac{\partial s_\iota}{\partial x_\nu}\,\frac{\partial x_\nu}{\partial s_\iota}=1\ \text{ et }\sum_\nu\frac{\partial s_\iota}{\partial x_\nu}\,\frac{\partial x_\nu}{\partial s_{\iota'}}=0,\ \text{ si }\iota\gtrless\iota',\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0418}{XXII}{402}\WHead{L}{402}{XXII. Commentatio mathematica, qua respondere tentatur}}%
\Folio{R-0418}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0418}{402}}%
\[
\sum_{\nu}\frac{\partial x_\nu}{\partial s_\iota}\frac{\partial x_\nu}{\partial s_{\iota'}}=b_{\iota,\iota'},\qquad\text{(4)}\quad\sum_{\nu}\frac{\partial s_\iota}{\partial x_\nu}\frac{\partial s_{\iota'}}{\partial x_\nu}=\frac{\beta_{\iota,\iota'}}{B}
\tag*{(3)}
\]
\noindent et differentiando formulam (3)
\[
\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_\iota\,\partial s_{\iota''}}\frac{\partial x_\nu}{\partial s_{\iota'}}+\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}\frac{\partial x_\nu}{\partial s_\iota}=\frac{\partial b_{\iota,\iota}}{\partial s_{\iota''}}\Sic{91}.
\tag*{(4)}
\]

Iam ex his ipsarum
\[
\frac{\partial b_{\iota,\iota'}}{\partial s_{\iota''}},\quad\frac{\partial b_{\iota,\iota''}}{\partial s_{\iota'}},\quad\frac{\partial b_{\iota',\iota''}}{\partial s_\iota}
\]
\noindent expressionibus eruitur
\[
2\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}\frac{\partial x_\nu}{\partial s_\iota}=\frac{\partial b_{\iota,\iota'}}{\partial s_{\iota''}}+\frac{\partial b_{\iota,\iota''}}{\partial s_{\iota'}}-\frac{\partial b_{\iota',\iota''}}{\partial s_\iota}
\tag*{(5)}
\]
\noindent et si haec quantitas per \(p_{\iota,\iota',\iota''}\) designatur
\[
2\,\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}=\sum_{\iota}\frac{\partial s_\iota}{\partial x_\nu}\,p_{\iota,\iota',\iota''}.
\tag*{(6)}
\]
\noindent Quantitatibus \(p_{\iota,\iota',\iota''}\) iterum differentiatis obtinetur
\[
\frac{\partial p_{\iota,\iota',\iota''}}{\partial s_{\iota'''}}-\frac{\partial p_{\iota,\iota',\iota'''}}{\partial s_{\iota''}}=2\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}\,\frac{\partial^2 x_\nu}{\partial s_\iota\,\partial s_{\iota'''}}-2\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota'''}}\,\frac{\partial^2 x_\nu}{\partial s_\iota\,\partial s_{\iota''}},
\]
\noindent unde tandem prodit, substitutis valoribus modo inventis (6) et (4)
\[
\begin{split}
&\frac{\partial^2 b_{\iota,\iota''}}{\partial s_{\iota'}\,\partial s_{\iota'''}}+\frac{\partial^2 b_{\iota',\iota'''}}{\partial s_\iota\,\partial s_{\iota''}}-\frac{\partial^2 b_{\iota,\iota'''}}{\partial s_{\iota'}\,\partial s_{\iota''}}-\frac{\partial^2 b_{\iota',\iota''}}{\partial s_\iota\,\partial s_{\iota'''}}\\
&+\tfrac{1}{2}\sum_{\nu,\nu'}\bigl(p_{\nu,\iota',\iota'''}\,p_{\nu',\iota,\iota''}-p_{\nu,\iota,\iota'''}\,p_{\nu',\iota',\iota''}\bigr)\,\frac{\beta_{\nu,\nu'}}{B}=0.
\end{split}
\tag*{(I)}
\]

Hujus modi igitur aequationibus functiones \(b\) satisfaciant necesse est, quando \(\Wsum\limits_{\iota,\iota'} b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in formam \(\Wsum\limits_{\iota} dx_\iota^2\) transformari potest: partes laevas harum aequationum designabimus per
\[
(\iota\,\iota',\ \iota''\,\iota''').
\]

Ut indoles harum aequationum melius perspiciatur, formetur expressio
\[
\delta\delta\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}-2d\delta\sum b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}+dd\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta s_{\iota'}
\]
\noindent determinatis variationibus secundi ordinis \(d^2\), \(d\delta\), \(\delta^2\) ita, ut sit
\begin{gather*}
\delta'\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\Sic{92}-\delta\sum b_{\iota,\iota'}\,ds_\iota\,\delta's_{\iota'}-d\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta's_{\iota'}=0\\
\delta'\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}-2d\sum b_{\iota,\iota'}\,ds_\iota\,\delta's_{\iota'}=0\\
\delta'\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta s_{\iota'}-2\delta\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta's_{\iota'}=0,
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0419}{XXII}{403}\WHead{R}{403}{quaestioni ab Ill\textsuperscript{ma} Academia Parisiensi propositae.}\WSig{}{26*}}%
\Folio{R-0419}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0419}{403}}%
\noindent denotante \(\delta'\) variationem quamcunque. Quo pacto haec expressio invenietur
\[
=\sum(\iota\,\iota',\ \iota''\,\iota''')\,(ds_\iota\,\delta s_{\iota'}-ds_{\iota'}\,\delta s_\iota)\,(ds_{\iota''}\,\delta s_{\iota'''}-ds_{\iota'''}\,\delta s_{\iota''}).
\tag*{(II)}
\]

Iam ex hac formatione hujus expressionis sponte patet, mutatis variabilibus independentibus transmutari eam in expressionem a nova forma ipsius \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) eadem lege dependentem. At si quantitates \(b\) sunt constantes, omnes coefficientes expressionis (II) cifrae aequales evadunt. Unde si \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in expressionem similem constantibus coefficientibus affectam transformari potest, expressio (II) identice evanescat necesse est.

Perinde patet, si expressio (II) non evanescat, expressionem
\[
-\tfrac{1}{2}\,\frac{\displaystyle\sum(\iota\,\iota',\ \iota''\,\iota''')\,(ds_\iota\,\delta s_{\iota'}-ds_{\iota'}\,\delta s_\iota)\,(ds_{\iota''}\,\delta s_{\iota'''}-ds_{\iota'''}\,\delta s_{\iota''})}{\displaystyle\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta s_{\iota'}-\Bigl(\sum b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}\Bigr)^2}
\tag*{(III)}
\]
\noindent mutatis variabilibus independentibus non mutari, insuperque immutatam manere, si in locos variationum \(ds_\iota\), \(\delta s_\iota\) expressiones ipsarum lineares quaelibet independentes \(\alpha ds_\iota+\beta\delta s_\iota\), \(\gamma ds_\iota+\delta\delta s_\iota\) substituantur. Valores autem maximi et minimi hujus functionis (III) ipsarum \(ds_\iota\), \(\delta s^\iota\)\Sic{93} neque a forma expressionis \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) neque a valoribus variationum \(ds_\iota\), \(\delta s_\iota\) pendebunt, unde ex his valoribus dignosci poterit, an duae hujusmodi expressiones in se transformari possint.

Disquisitiones haece interpretatione quadam geometrica illustrari possunt, quae quamquam conceptibus inusitatis nitatur, tamen obiter eam addigitavisse juvabit.

Expressio \(\sqrt{\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}}\) spectari potest tanquam elementum lineare in spatio generaliore \(n\) dimensionum nostrum intuitum transcendente. Quodsi in hoc spatio a puncto \((s_1,\ s_2,\ \Wdots{2}\ s_n)\) ducantur omnes lineae brevissimae, in quarum elementis initialibus variationes ipsarum \(s\) sunt ut \(\alpha ds_1+\beta\delta s_1:\alpha ds_2+\beta\delta s_2:\Wdots{3}:\alpha ds_n+\beta\delta s_n\), denotantibus \(\alpha\) et \(\beta\) quantitates quaslibet, hae lineae superficiem constituent, quam in spatium vulgare nostro intuitui subjectum evolvere licet. Quo pacto expressio (III) erit mensura curvaturae hujus superficiei in puncto \((s_1,\ s_2,\ \Wdots{2},\ s_n)\) \WMark{(\textsuperscript{1})}.

Si jam ad casum \(n=3\) redimus, expressio (II) est forma secundi gradus ipsarum
\[
ds_2\,\delta s_3-ds_3\,\delta s_2,\quad ds_3\,\delta s_1-ds_1\,\delta s_3,\quad ds_1\,\delta s_2-ds_2\,\delta s_1,
\]
\noindent unde in hoc casu sex obtinemus aequationes, quibus functiones \(b\) satisfacere debent, ut \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) in formam constantibus%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0420}{XXII}{404}\WHead{L}{404}{XXII. Commentatio mathematica, qua respondere tentatur etc.}}%
\Folio{R-0420}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0420}{404}}%
coefficientibus gaudentem transformari possit. Nec difficile, ope notionum modo traditarum, est demonstratu, has sex conditiones, ut hoc fieri possit, sufficere. Observandum tamen est ternas tantum esse a se independentes.
\WRule

Iam ut quaestionem ab Ill\textsuperscript{ma} Academia propositam persolvamus, in his sex aequationibus formae functionum \(b\), methodo supra exposita inventae, sunt substituendae, quo pacto omnes casus invenientur, in quibus temperatura \(u\) in corporibus homogeneis functio temporis et duarum tantum variabilium fieri possit.

Sed angustia temporis non permisit hos calculos perscribere. Contenti igitur esse debemus, postquam methodos quibus usi sumus exposuimus, solutiones singulas quaestionis propositae enumerasse.

Si brevitatis causa casum simplicissimum, quando temperatura \(u\) secundum legem
\[
\frac{\partial^2 u}{\partial x_1^2}+\frac{\partial^2 u}{\partial x_2^2}+\frac{\partial^2 u}{\partial x_3^2}=aa\,\frac{\partial u}{\partial t}
\tag*{(I)}
\]
\noindent variatur, solum respicimus, ad quem casus reliquos facile reduci posse constat: casus \(m=1\) tum tantum evenire potest, quando \(u\) est constans aut in lineis rectis parallelis, aut in circulis helicibusve, ita ut coordinatis rectangularibus \(z\), \(r\cos\varphi\), \(r\sin\varphi\) rite electis, poni possit \(\alpha=r\), \(\beta=z+\varphi\pdot\mathrm{const.}\)

Casus \(m=2\) locum inveniet si \(u=f(\alpha)+\varphi(\beta)\), casus \(m=3\) si \(u=\alpha e^{\lambda t}+f(\beta)\), denotante \(\lambda\) constantem realem, casus denique \(m=4\), ut jam supra invenimus, si \(u\) est aut \(=\alpha e^{\lambda t}+\beta e^{\mu t}+\mathrm{const.}\), aut \(=(\alpha+\beta t)e^{\lambda t}+\mathrm{const.}\), aut \(=f(\alpha)\).

Iam ut formae functionis \(u\) penitus innotescant, annotari tantum opus est, temperaturam \(u\), nisi sit formae \(\alpha e^{\lambda t}\), tum tantum functionem temporis et unius variabilis esse posse, quando sit constans aut in planis parallelis, aut in cylindris eadem axi gaudentibus, aut in sphaeris concentricis. Si \(u\) est formae \(\alpha e^{\lambda t}\), ex aequatione differentiali (I) sequitur
\[
\frac{\partial^2\alpha}{\partial x_1^2}+\frac{\partial^2\alpha}{\partial x_2^2}+\frac{\partial^2\alpha}{\partial x_3^2}=\lambda aa\alpha
\]
\noindent et perinde in casu quarto substituendo valores ipsius \(u\) in aequatione differentiali (I), functiones \(\alpha\) et \(\beta\) facile determinantur, dummodo animadvertas, in hoc casu \(\alpha e^{\lambda t}\) et \(\beta e^{\mu t}\) esse posse quantitates complexas conjugatas. \WMark{(\textsuperscript{2})}
\WRule%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0421,level=1]{Notes to XXII}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0421}{XXII-Notes}{405}\WHead{N}{}{}}%
\Folio{R-0421}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0421}{405}}%
{\centering\large\textls{Anmerkungen.}\par}

(1) (Zu Seite 403.) Diese Untersuchungen enthalten die analytischen Ausführungen zu den in der Abhandlung „Ueber die Hypothesen, welche der Geometrie zu Grunde liegen“ (S. 272) angedeuteten Resultaten. Die Frage ist die nach den Bedingungen der Transformirbarkeit eines Differentialausdrucks zweiter Ordnung in einen andern, insbesondere einen mit constanten Coefficienten. Diese Frage ist seit dem ersten Erscheinen der genannten Riemann'schen Abhandlung eingehend von Christoffel und Lipschitz untersucht worden, die auf verschiedenen Wegen zu den gleichen Resultaten wie Riemann gelangen (Crelle's Journal Bd. 70, 71, 72, 82). Später hat auch R. Beez sich mit dem Gegenstande beschäftigt (Schlömilch's Zeitschrift Bd. 20, 21, 24). Gegen die Bemerkungen, die in der ersten Auflage dieser Ausgabe auf Grund einer älteren (ungedruckten) Untersuchung von R. Dedekind von mir lediglich in der Absicht beigefügt waren, dem Leser die Ausführung der von Riemann gegebenen Rechnungsvorschrift zu erleichtern, sind in der letztgenannten Arbeit Bedenken vorgebracht, die wohl nur in der etwas zu kurzen Ausdrucksweise dieser Bemerkungen ihren Grund haben können. Sie sollen daher hier mit etwas grösserer Ausführlichkeit wiederholt werden.

Es sei das Quadrat des Linienelements im Raume von \(n\) Dimensionen
\[
ds^2 = \sum_{\iota,\iota'} b_{\iota,\iota'}\, ds_\iota\, ds_{\iota'}.
\]

Dann ergeben sich zur Bestimmung der kürzesten Linien die Differentialgleichungen
\[
d\sum_{\iota} b_{\iota,\mu}\frac{ds_\iota}{dr} = \tfrac{1}{2}\, dr\sum_{\iota,\iota'}\frac{\partial b_{\iota,\iota'}}{\partial s_\mu}\,\frac{ds_\iota}{dr}\,\frac{ds_{\iota'}}{dr} \tag*{(1)}
\]
\noindent und
\[
\sum_{\iota,\iota'} b_{\iota,\iota'}\,\frac{ds_\iota}{dr}\,\frac{ds_{\iota'}}{dr} = 1,
\]
\noindent wenn
\[
r = \int\sqrt{\Wsum\limits_{\iota,\iota'} b_{\iota,\iota'}\, ds_\iota\, ds_{\iota'}}
\]
\noindent die Länge der kürzesten Linie selbst von einem willkürlichen festen Punkt 0 bis zu einem variablen Punkt bedeutet.

Der Punkt 0 sei der, in dessen Nachbarschaft das Verhalten des Raumes von \(n\) Dimensionen untersucht werden soll. Man denke sich von ihm aus in allen Richtungen kürzeste Linien gezogen und führe nun ein System neuer Variablen ein vermittelst der Substitution
\[
x_1 = rc_1,\quad x_2 = rc_2,\ \Wdots{3},\quad x_n = rc_n,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0422}{XXII-Notes}{406}\WHead{L}{406}{Anmerkungen.}}%
\Folio{R-0422}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0422}{406}}%
\noindent worin die Grössen \(c_\iota\) die Bedeutung haben:
\[
c_\iota = \left(\frac{ds_\iota}{dr}\right)_0,
\]
\noindent so dass zwischen ihnen die Relation besteht:
\[
\sum_{\iota,\iota'} b^{(0)}_{\iota,\iota'} c_\iota c_{\iota'} = 1,
\]
\noindent und dass sie längs einer jeden, vom Punkt 0 auslaufenden kürzesten Linie constant sind. Die \(c_\iota\) treten als Integrationsconstanten der Differentialgleichungen (1) auf, und um die Variabeln \(x_\iota\) als Functionen der ursprünglichen Variabeln \(s_\iota\) darzustellen, muss natürlich die vollständige Integration dieser Differentialgleichungen vorausgesetzt werden.

Das Charakteristische dieser neuen Variabeln, die man „Centralcoordinaten eines veränderlichen Punktes \(m\) in Bezug auf den Punkt 0“ nennen kann, besteht darin, dass sie im Punkt 0 verschwinden, und dass ihre Werthe beim Fortschreiten längs einer kürzesten Linie der Länge \(r\) dieser kürzesten Linie proportional wachsen. Diese Eigenschaften bleiben erhalten, wenn statt \(x_1, x_2, \Wdots{2}, x_n\) ein System von \(n\) von einander unabhängigen linearen homogenen Functionen mit constanten Coefficienten von diesen Variabeln eingeführt wird. Dadurch kann man erreichen, dass, wie Riemann, in der Abhandlung Hypothesen der Geometrie II, 2, S. 279, verlangt, \(r^2 = \Wsum x_\iota^2\) wird. Dies ist aber ganz unwesentlich und soll hier nicht weiter berücksichtigt werden.

Ist nun, in den neuen Variabeln ausgedrückt, das Quadrat des Linienelements
\[
ds^2 = \sum_{\iota,\iota'} a_{\iota,\iota'} dx_\iota dx_{\iota'},
\]
\noindent so folgt leicht, indem man längs einer von 0 auslaufenden kürzesten Linie fortschreitet, also \(ds^2 = dr^2\) setzt,
\[
\sum_{\iota,\iota'} a_{\iota,\iota'} c_\iota c_{\iota'} = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'} c_\iota c_{\iota'} = 1. \tag*{(2)}
\]
\noindent Drückt man die Differentialgleichungen der kürzesten Linien in den neuen Variabeln aus, so ergiebt sich für die vom Punkt 0 auslaufenden kürzesten Linien
\[
d\sum_{\iota} a_{\mu,\iota} c_\iota = \tfrac{1}{2}\, dr\sum_{\iota,\iota'}\frac{\partial a_{\iota,\iota'}}{\partial x_\mu}\, c_\iota c_{\iota'},
\]
\noindent woraus folgt
\[
\sum_{\iota,\iota'} p_{\mu,\iota,\iota'} x_\iota x_{\iota'} = 0, \tag*{(3)}
\]
\noindent wenn zur Abkürzung gesetzt ist (S. 402)
\[
p_{\mu,\iota,\iota'} = \frac{\partial a_{\iota,\mu}}{\partial x_{\iota'}} + \frac{\partial a_{\iota',\mu}}{\partial x_\iota} - \frac{\partial a_{\iota,\iota'}}{\partial x_\mu}.
\]
\noindent Die Gleichung (3) lässt sich auch so schreiben:
\[
\sum_{\iota,\iota'}\frac{\partial a_{\iota,\iota'}}{\partial x_\mu}\, x_\iota x_{\iota'} = 2\sum_{\iota,\iota'}\frac{\partial a_{\iota,\mu}}{\partial x_{\iota'}}\, x_\iota x_{\iota'}. \tag*{(3$'$)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0423}{XXII-Notes}{407}\WHead{R}{407}{Anmerkungen.}}%
\Folio{R-0423}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0423}{407}}%
\noindent Setzen wir nun zur Abkürzung
\[
\omega_\mu = \sum_{\iota} a_{\mu,\iota} x_\iota;\ \frac{\partial\omega_\mu}{\partial x_\nu} = a_{\mu,\nu} + \sum_{\iota}\frac{\partial a_{\mu,\iota}}{\partial x_\nu}\, x_\iota,
\]
\noindent so lässt sich die Gleichung (3\('\)) schreiben:
\[
\omega_\mu + \sum_{\iota}\frac{\partial\omega_\iota}{\partial x_\mu}\, x_\iota = 2\sum_{\iota}\frac{\partial\omega_\mu}{\partial x_\iota}\, x_\iota.
\]
\noindent Setzt man ferner
\[
2\omega = \sum_{\iota}\omega_\iota x_\iota;\quad 2\,\frac{\partial\omega}{\partial x_\mu} = \omega_\mu + \sum_{\iota}\frac{\partial\omega_\iota}{\partial x_\mu}\, x_\iota,
\]
\noindent so folgt hieraus:
\[
\frac{\partial\omega}{\partial x_\mu} = \sum_{\iota}\frac{\partial\omega_\mu}{\partial x_\iota}\, x_\iota;\quad \frac{\partial^2\omega}{\partial x_\mu\,\partial x_\nu} = \frac{\partial\omega_\mu}{\partial x_\nu} + \sum_{\iota}\frac{\partial^2\omega_\mu}{\partial x_\iota\,\partial x_\nu}\, x_\iota,
\]
\noindent und hieraus:
\[
\frac{\partial\omega_\mu}{\partial x_\nu} - \frac{\partial\omega_\nu}{\partial x_\mu} + \sum_{\iota}\frac{\partial}{\partial x_\iota}\left(\frac{\partial\omega_\mu}{\partial x_\nu} - \frac{\partial\omega_\nu}{\partial x_\mu}\right) x_\iota = 0,
\]
\noindent woraus hervorgeht, dass die \(\dfrac{\partial\omega_\mu}{\partial x_\nu} - \dfrac{\partial\omega_\nu}{\partial x_\mu}\) homogene Functionen der \((-1)\)ten Ordnung sind. Bezeichnen wir eine solche Function mit \(f(x_1, x_2, \Wdots{2}\, x_n)\), so hat man
\[
f(tx_1, tx_2, \Wdots{2}\, tx_n) = t^{-1} f(x_1, x_2, \Wdots{2}\, x_n).
\]
\noindent Setzt man daher voraus, dass die Coefficienten \(a_{\iota,\iota'}\) und ihre Ableitungen im Punkte 0 bestimmte endliche Werthe haben, so folgt, wenn man \(t = 0\) setzt, dass die Function \(f\) identisch verschwinden muss, dass also \(\dfrac{\partial\omega_\mu}{\partial x_\nu} = \dfrac{\partial\omega_\nu}{\partial x_\mu}\) ist. Es ist also auch
\[
\sum_{\iota}\frac{\partial a_{\mu,\iota}}{\partial x_\nu}\, x_\iota = \sum_{\iota}\frac{\partial a_{\nu,\iota}}{\partial x_\mu}\, x_\iota,
\]
\noindent und daraus ergiebt sich mit Hülfe von (3\('\)):
\[
\sum_{\iota,\iota'}\frac{\partial a_{\mu,\iota}}{\partial x_{\iota'}}\, x_\iota x_{\iota'} = \sum_{\iota,\iota'}\frac{\partial a_{\iota,\iota'}}{\partial x_\mu}\, x_\iota x_{\iota'} = 0,
\]
\noindent und durch Integration der Differentialgleichungen der kürzesten Linie:
\[
\sum_{\iota} a_{\mu,\iota} c_\iota = \sum_{\iota} a^{(0)}_{\mu,\iota} c_\iota, \tag*{(4)}
\]
\noindent oder nach Multiplication mit \(r\)
\[
\sum_{\iota} a_{\mu,\iota} x_\iota = \sum_{\iota} a^{(0)}_{\mu,\iota} x_\iota.
\]
\noindent Dies alles sind identische Gleichungen, d. h. sie gelten für jedes Werthsystem der unabhängigen Variabeln \(x_\iota\).

Bedeuten nun \(t_{\iota,\iota'} = t_{\iota',\iota}\) irgend welche Functionen von \(x_1, x_2, \Wdots{2}, x_n\), welche mit ihren Ableitungen bis zur dritten Ordnung einschliesslich im Punkt 0 bestimmte endliche Werthe haben, und besteht die identische Gleichung%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0424}{XXII-Notes}{408}\WHead{L}{408}{Anmerkungen.}}%
\Folio{R-0424}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0424}{408}}%
\[
\sum_{\iota,\iota'} t_{\iota,\iota'} x_\iota x_{\iota'} = 0,
\]
\noindent so folgen daraus, wenn man dreimal differentiirt, und nach der Differentiation \(x_\iota = 0\) setzt, die für den Punkt 0 gültigen Gleichungen:
\[
t_{\iota,\iota'} = 0;\qquad \frac{\partial t_{\iota,\iota'}}{\partial x_{\iota''}} + \frac{\partial t_{\iota',\iota''}}{\partial x_\iota} + \frac{\partial t_{\iota,\iota''}}{\partial x_{\iota'}} = 0.
\]

Setzt man hierin \(t_{\iota,\iota'} = p_{\mu,\iota,\iota'}\), so ergiebt sich für den Punkt 0
\[
p_{\iota,\iota',\iota''} = 0;\quad \frac{\partial p_{\iota,\iota',\iota''}}{\partial x_{\iota'''}} + \frac{\partial p_{\iota,\iota'',\iota'''}}{\partial x_{\iota'}} + \frac{\partial p_{\iota,\iota',\iota'''}}{\partial x_{\iota''}} = 0.
\]
\noindent Aus der ersten derselben erhält man durch Addition von \(p_{\iota',\iota,\iota''} = 0\)
\[
\frac{\partial a_{\iota,\iota'}}{\partial x_{\iota''}} = 0,\quad \text{im Punkt }0, \tag*{(5)}
\]
\noindent aus der zweiten
\[
2\left(\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}} + \frac{\partial^2 a_{\iota,\iota''}}{\partial x_{\iota'''}\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota,\iota'''}}{\partial x_{\iota'}\,\partial x_{\iota''}}\right) = \frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota''',\iota'}}{\partial x_\iota\,\partial x_{\iota''}} + \frac{\partial^2 a_{\iota',\iota''}}{\partial x_\iota\,\partial x_{\iota'''}}.
\]
\noindent Vertauscht man hierin \(\iota\) und \(\iota'\), addirt und bezeichnet mit \(S\) die Summe der sechs Derivirten von der Form \(\dfrac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\), so folgt
\[
S = 3\left(\frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} - \frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\right),
\]
\noindent und da \(S\) sich nicht ändert, wenn man \(\iota'', \iota'''\) mit \(\iota, \iota'\) vertauscht:
\[
\frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} = \frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}, \tag*{(6)}
\]
\begin{gather*}
\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}} + \frac{\partial^2 a_{\iota,\iota''}}{\partial x_{\iota'''}\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota,\iota'''}}{\partial x_{\iota'}\,\partial x_{\iota''}} = \frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota''',\iota'}}{\partial x_\iota\,\partial x_{\iota''}} + \frac{\partial^2 a_{\iota',\iota''}}{\partial x_\iota\,\partial x_{\iota'''}} = 0, \tag*{(7)}\\
\text{im Punkt 0.}
\end{gather*}

Wir verstehen nun unter \(a_{\iota,\iota'}\), \(\dfrac{\partial a_{\iota,\iota'}}{\partial x_{\iota''}}\), \(\dfrac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\) die Werthe dieser Grössen im Punkt 0. Unter dieser Voraussetzung haben wir für ein vom Punkt 0 auslaufendes Linienelement \(ds_0\)
\[
ds_0^2 = \sum_{\iota,\iota'} a_{\iota,\iota'}\, dx_\iota\, dx_{\iota'}
\]
\noindent und für ein von einem unendlich benachbarten Punkt mit den (unendlich kleinen) Coordinaten \(x_1, x_2, \Wdots{2}, x_n\) auslaufendes Linienelement \(ds\) bis zu den Gliedern zweiter Ordnung einschliesslich:
\begin{align*}
ds^2 = {} & \sum_{\iota,\iota'} a_{\iota,\iota'}\, dx_\iota\, dx_{\iota'} + \sum_{\iota,\iota',\iota''}\frac{\partial a_{\iota,\iota'}}{\partial x_{\iota''}}\, x_{\iota''}\, dx_\iota\, dx_{\iota'}\\
& + \tfrac{1}{2}\sum_{\iota,\iota',\iota'',\iota'''}\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\, x_{\iota''}\, x_{\iota'''}\, dx_\iota\, dx_{\iota'}.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0425}{XXII-Notes}{409}\WHead{R}{409}{Anmerkungen.}}%
\Folio{R-0425}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0425}{409}}%
\noindent Hierin verschwindet nach (5) das zweite Glied und das dritte
\[
\varTheta=\tfrac{1}{2}\sum_{\iota,\iota',\iota'',\iota'''}\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota''}x_{\iota'''}\,dx_\iota\,dx_{\iota'}
\]
\noindent ist der Ausdruck für die Abweichung des vorliegenden Raumes von \(n\) Dimensionen von der Ebenheit in der der\Sic{94} durch \(x_\iota\), \(dx_\iota\) bestimmten Flächenrichtung; denn mit Hilfe von (6) und (7) kann man diesem eine Form geben, aus der ersichtlich ist, dass er nur von den Verbindungen \(x_\iota\,dx_{\iota'}-x_{\iota'}\,dx_\iota\) abhängt. Man schreibe nämlich durch Vertauschung der Indices \(\varTheta\) in folgenden vier Formen
\begin{align*}
\varTheta&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota''}\,x_{\iota'''}\,dx_\iota\,dx_{\iota'}\\
&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota',\iota''}}{\partial x_{\iota}\,\partial x_{\iota'''}}\,x_{\iota}\,x_{\iota'''}\,dx_{\iota'}\,dx_{\iota''}\\
&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'''}}{\partial x_{\iota'}\,\partial x_{\iota''}}\,x_{\iota'}\,x_{\iota''}\,dx_\iota\,dx_{\iota'''}\\
&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota'',\iota'''}}{\partial x_{\iota}\,\partial x_{\iota'}}\,x_{\iota}\,x_{\iota'}\,dx_{\iota''}\,dx_{\iota'''}.
\end{align*}
\noindent Auf den vierten dieser Ausdrücke wenden wir (6) an und auf den zweiten und dritten (6) und (7), wodurch sich nach einer nochmaligen Vertauschung der Indices ergiebt
\begin{align*}
\varTheta&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota''}\,x_{\iota'''}\,dx_\iota\,dx_{\iota'}\\
\tfrac{1}{2}\varTheta&=-\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota}\,x_{\iota'''}\,dx_{\iota'}\,dx_{\iota''}\\
\tfrac{1}{2}\varTheta&=-\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota'}\,x_{\iota''}\,dx_\iota\,dx_{\iota'''}\\
\varTheta&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota}\,x_{\iota'}\,dx_{\iota''}\,dx_{\iota'''}.
\end{align*}
\noindent Addirt man diese vier Gleichungen, so folgt
\[
\varTheta=\tfrac{1}{6}\sum_{\iota,\iota'';\,\iota',\iota'''}\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,(x_\iota\,dx_{\iota''}-x_{\iota''}\,dx_\iota)\,(x_{\iota'}\,dx_{\iota'''}-x_{\iota'''}\,dx_{\iota'}). \tag*{(8)}
\]
\noindent Dieser Ausdruck für \(\varTheta\) ist aber nur unter der Voraussetzung abgeleitet, dass die Variabeln \(x_\iota\) die besondere Bedeutung der Centralcoordinaten haben. Es ist nun noch die Aufgabe, ihn auf beliebige Coordinaten zu transformiren. Dies geschieht nach Riemann's Vorschrift dadurch, dass man ihn in eine Form bringt, deren Unabhängigkeit von den benutzten Variabeln in die Augen fällt.

Wir setzen zunächst unter Beibehaltung der Centralcoordinaten an Stelle der unendlich kleinen Coordinaten \(x_1,\ x_2,\ \Wdots{3},\ x_n\) die ihnen proportionalen Differentiale \(\delta x_1,\ \delta x_2,\ \Wdots{3},\ \delta x_n\), also%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0426}{XXII-Notes}{410}\WHead{L}{410}{Anmerkungen.}}%
\Folio{R-0426}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0426}{410}}%
\[
\varTheta=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,dx_\iota\,dx_{\iota'}\,\delta x_{\iota''}\,\delta x_{\iota'''}. \tag*{(9)}
\]
\noindent Wir wählen die sonst ganz willkürlichen Differentiale \(dx_\iota\), \(\delta x_\iota\) so dass
\[
dd x_\iota=0,\quad d\delta x_\iota=0,\quad \delta d x_\iota=0,\quad \delta\delta x_\iota=0, \tag*{(10)}
\]
\noindent was z. B. durch constante \(dx_\iota\), \(\delta x_\iota\) erreicht wird, und was zur Folge hat, dass \(d\) und \(\delta\) vertauschbar sind, d. h. dass für jede beliebige Ortsfunction \(\varphi\)
\[
d\delta\varphi=\delta d\varphi. \tag*{(I)}
\]
\noindent Unter dieser Voraussetzung kann man aus (5), (6), (7) die Formel ableiten
\[
dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}=\delta\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}=-2\,d\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}
\]
\noindent und mit ihrer Hilfe
\begin{align*}
\varTheta&=\tfrac{1}{2}\,dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}\tag*{(II)}\\
&=\tfrac{1}{6}\biggl\{dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2\,d\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}+\delta\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\biggr\}.
\end{align*}
\noindent Bedeutet \(\delta'\) eine willkürliche, nur mit \(d\) und \(\delta\) vertauschbare Variation, so ergeben sich aus (5) und (10) die Gleichungen
\begin{align*}
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}&=\sum_{\iota,\iota'}a_{\iota,\iota'}\,d\delta'x_\iota\,\delta x_{\iota'}+\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta\delta'x_{\iota'},\\
d\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta'x_\iota\,\delta x_{\iota'}&=\sum_{\iota,\iota'}a_{\iota,\iota'}\,d\delta'x_\iota\,\delta x_{\iota'},\\
\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta'x_{\iota'}&=\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta\delta'x_{\iota'},
\end{align*}
\noindent woraus folgt:
\[
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}-d\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta'x_\iota\,\delta x_{\iota'}-\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta'x_{\iota'}=0, \tag*{(III)}
\]
\noindent und wenn man \(d=\delta\) setzt:
\begin{align*}
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}-2d\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta'x_{\iota'}&=0\tag*{(IV)}\\
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta'x_{\iota'}&=0.\tag*{(V)}
\end{align*}
\noindent Wenn nun an Stelle der Variabeln \(x_\iota\) andere Variabeln \(s_\iota\), die Functionen von ihnen sind, eingeführt werden, so ergiebt sich für ganz beliebige Differentiale \(d\), \(\delta\) eine Umformung
\[
\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}=\sum_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}
\]
\noindent und man erhält also den umgeformten Ausdruck von \(\varTheta\), indem man in (II) \(b_{\iota,\iota'}\), \(s_\iota\) an Stelle von \(a_{\iota,\iota'}\), \(x_\iota\) setzt, oder mit andern Worten, indem man in (II) unter den \(x_\iota\) nicht mehr die Centralcoordinaten, sondern beliebige Coordinaten versteht. Freilich werden die Bedingungen (5), (6), (7), (10) dann nicht mehr%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0427}{XXII-Notes}{411}\WHead{R}{411}{Anmerkungen.}}%
\Folio{R-0427}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0427}{411}}%
gültig sein, wohl aber werden die Bedingungen (I), (III), (IV), (V) für alle Systeme von Coordinaten befriedigt sein, wenn sie es für eines, z. B. das der Centralcoordinaten, sind. Wenn wir also bei der weiteren Umformung von (II) von keinen andern als den Relationen (I), (III), (IV), (V) Gebrauch machen, so werden die Resultate für beliebige Variabeln gültig sein. Die Rechnung ist nun, wenn auch etwas lang, doch ganz ohne Schwierigkeiten. Berechnet man die rechte Seite von (II), so heben sich allein schon durch die Vertauschbarkeit der Differentiale die Differentiale dritter Ordnung fort. Die Differentiale zweiter Ordnung kann man mit Hilfe der aus (III), (IV), (V) folgenden Gleichungen
\begin{align*}
2\sum_{\iota}a_{\iota,\iota'}\Sic{95}\,dd x_\iota&=-\sum_{\iota,\iota'}p_{\nu,\iota,\iota'}\,dx_\iota\,dx_{\iota'},\\
2\sum_{\iota}a_{\iota,\iota'}\Sic{96}\,d\delta x_\iota&=-\sum_{\iota,\iota'}p_{\nu,\iota,\iota'}\,dx_\iota\,\delta x_{\iota'},\\
2\sum_{\iota}a_{\iota,\iota'}\Sic{97}\,\delta\delta x_\iota&=-\sum_{\iota,\iota'}p_{\nu,\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'},
\end{align*}
\noindent worin \(p_{\nu,\iota,\iota'}\) wie auf Seite 402 die Bedeutung
\[
p_{\nu,\iota,\iota'}=\frac{\partial a_{\nu,\iota}}{\partial x_{\iota'}}+\frac{\partial a_{\nu,\iota'}}{\partial x_\iota}-\frac{\partial a_{\iota,\iota'}}{\partial x_\nu}
\]
\noindent hat, herausschaffen, und so erhält man den Ausdruck
\begin{align*}
&dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2d\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}+\delta\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\\
&=\sum_{\iota\iota',\iota''\iota'''}(\iota\iota',\iota''\iota''')\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''}),
\end{align*}
\noindent wenn \((\iota\iota',\ \iota''\iota''')\) dieselbe Bedeutung hat, wie im \textls{Riemann}'schen Text (S. 402), und die Summe so zu nehmen ist, dass von zwei Paaren von Indices \(\iota\), \(\iota'\) und \(\iota'\), \(\iota\) und ebenso von zwei Paaren \(\iota''\), \(\iota'''\) und \(\iota'''\), \(\iota''\) nur je das eine beizuhalten ist.

Aus diesem Ausdruck erhalten wir nun das Krümmungsmaass unseres allgemeinen Raumes. Es seien nämlich
\[
ds=\sqrt{\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}},\qquad \delta s=\sqrt{\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}}
\]
\noindent zwei Linienelemente in demselben, und
\[
\frac{\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}}{ds\,\delta s}=\cos\vartheta
\]
\noindent der Cosinus des Winkels, den sie einschliessen.

Der Flächeninhalt des von ihnen gebildeten unendlich kleinen Dreiecks ist dann
\[
\Delta=\tfrac{1}{2}\,ds\,\delta s\sin\vartheta
\]
\noindent und es ergiebt sich
\begin{gather*}
4\,\Delta^2=\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-\biggl(\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}\biggr)^2\\
=\sum_{\iota\iota',\iota''\iota'''}(a_{\iota,\iota''}\,a_{\iota',\iota'''}-a_{\iota',\iota''}\,a_{\iota,\iota'''})\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''}),
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0428}{XXII-Notes}{412}\WHead{L}{412}{Anmerkungen.}}%
\Folio{R-0428}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0428}{412}}%
\noindent
\begin{gather*}
-\tfrac{3}{8}\,\frac{dd\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota}{}^{\prime}}{\Delta^2}\Sic{98}\\
=-\tfrac{1}{2}\,\frac{dd\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2d\delta\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}+\delta\delta\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}}{\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-\biggl(\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}\biggr)^2}\\
=-\tfrac{1}{2}\,\frac{\sum\limits_{\iota\iota',\iota''\iota'''}(\iota\iota',\iota''\iota''')\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''})}{\sum\limits_{\iota\iota',\iota''\iota'''}(a_{\iota,\iota''}\,a_{\iota',\iota'''}-a_{\iota,\iota'''}\,a_{\iota',\iota''})\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''})}.
\end{gather*}

Es ist nun noch nachzuweisen, dass dieser Ausdruck mit dem übereinstimmt, den \textls{Gauss} für das Krümmungsmaass einer Fläche aufstellt, wenn wir eine Fläche betrachten, welche von solchen kürzesten Linien gebildet wird, in deren Anfangselementen die Variationen der \(x\) sich verhalten wie
\[
\alpha\,dx_1+\beta\,\delta x_1:\alpha\,dx_2+\beta\,\delta x_2:\Wdots{3}:\alpha\,dx_n+\beta\,\delta x_n,
\]
\noindent wenn \(\alpha\) und \(\beta\) beliebige Grössen bedeuten.

Wir setzen wie oben \(x_\iota=r\,c_\iota\), so dass die \(c_\iota\) in jeder vom Punkt 0 auslaufenden kürzesten Linie constant sind, und \(r\) die Länge dieser kürzesten Linie bis zu einem unbestimmten Punkt bedeutet. Dann ist, wie oben gezeigt,
\[
\sum_{\iota,\iota'}a_{\iota,\iota'}\,c_\iota\,c_{\iota'}=\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,c_{\iota'}=1.
\]
\noindent Legen wir nun zwei feste Systeme der Grössen \(c_\iota\) zu Grunde, \(c^{(0)}_\iota\) und \(c'_{i}\)\Sic{99} und betrachten ein veränderliches System
\[
c_\iota=\alpha\,c^{(0)}_\iota+\beta\,c'_\iota, \tag*{(11)}
\]
\noindent so haben wir hiernach:
\[
\alpha^2+2\alpha\beta\cos(r^{(0)},r')+\beta^2=1,
\]
\noindent wodurch die Grössen \(c_\iota\) in Functionen einer einzigen Variabeln übergehen, für welche wir den Winkel \(\varphi\) nehmen können, den das Anfangselement von \(r\) mit dem Anfangselement von \(r^{(0)}\) bildet, und der sich aus dem Ausdruck ergiebt
\[
\cos\varphi=\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,c^{(0)}_{\iota'}.
\]

Wenn sich nun die Grössen \(r\), \(c_\iota\) um die unendlich kleinen Grössen \(dr\), \(dc_\iota\) ändern, welche der Bedingung genügen:
\[
\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,dc_{\iota'}=0,
\]
\noindent so ergiebt sich mit Hülfe der Gleichungen (4)
\[
\sum_{\iota,\iota'}a_{\iota,\iota'}\,c_\iota\,dc_{\iota'}=\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,dc_{\iota'}=0. \tag*{(12)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0429}{XXII-Notes}{413}\WHead{R}{413}{Anmerkungen.}}%
\Folio{R-0429}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0429}{413}}%
\noindent Ferner haben wir
\[ dx_\iota = r\,dc_\iota + c_\iota\,dr, \]
also:
\[ ds^2 = \sum_{\iota,\iota'} a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'} = dr^2 + r^2 \sum_{\iota,\iota'} a_{\iota,\iota'}\,dc_\iota\,dc_{\iota'} = dr^2 + r^2\mu\,d\varphi^2, \]
wenn zur Abkürzung
\[ \sum_{\iota,\iota'} a_{\iota,\iota'}\,dc_\iota\,dc_{\iota'} = \mu\,d\varphi^2 \]
gesetzt wird.

Nun haben wir aber:
\[ \cos\varphi = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,c_\iota\,c^{(0)}_{\iota'},\quad -\sin\varphi\,d\varphi = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,c^{(0)}_\iota\,dc_{\iota'}, \tag*{(13)} \]
und aus (11) folgt ein Ausdruck von der Form
\[ dc_\iota = a c^{(0)}_\iota + b c_\iota;\quad a = \beta\,d\alpha - \alpha\,d\beta,\quad b = d\beta, \]
also aus (12) und (13)
\[ \begin{aligned} -\sin\varphi\,d\varphi &= a + b\cos\varphi,\\ 0 &= a\cos\varphi + b. \end{aligned} \]
Hieraus durch Elimination von \(a\) und \(b\):
\[ \sin\varphi\,dc_\iota = d\varphi\left(c_\iota\cos\varphi - c^{(0)}_\iota\right)\cdot \]
Daraus folgt weiter
\[ d\varphi^2 = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,dc_\iota\,dc_{\iota'} \]
und mithin
\[ \mu = \frac{\displaystyle\sum_{\iota,\iota'} a_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}}{\displaystyle\sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}}\cdot \tag*{(14)} \]
\noindent Bezeichnen wir diesen Ausdruck durch \(\frac{m^2}{r^2}\), so erhalten wir die Form, welche \textls{Gauss} dem Linienelement auf einer beliebigen Fläche gegeben hat, nämlich:
\[ ds^2 = dr^2 + m^2\,d\varphi^2 \]
(Disquisitiones generales circa superficies curvas art. 19) und für das Krümmungsmaass ergiebt sich
\[ k = -\frac{1}{m}\frac{\partial^2 m}{\partial r^2}\cdot \]

Ist nun die Oberfläche im Punkt \(r = 0\) stetig gekrümmt, so ist in diesem Punkt
\[ m = 0,\quad \frac{\partial m}{\partial r} = 1,\quad \frac{\partial^2 m}{\partial r^2} = 0, \]
und daher in diesem Punkt
\[ k = -\frac{\partial^3 m}{\partial r^3}\cdot \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0430}{XXII-Notes}{414}\WHead{L}{414}{Anmerkungen.}}%
\Folio{R-0430}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0430}{414}}%
\noindent Für die Function \(\mu\) ergiebt sich hieraus für denselben Punkt
\[ \mu = 1,\quad \frac{\partial\mu}{\partial r} = 0,\quad k = -\tfrac{3}{2}\frac{\partial^2\mu}{\partial r^2}\cdot \]
Die beiden ersten dieser Gleichungen sind in Folge von (14), (5) befriedigt; aus der dritten ergiebt sich
\[ k = -\tfrac{3}{2}\,\frac{\displaystyle\sum_{\iota\iota',\iota''\iota'''}\left(\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\right)_0 c_{\iota''}\,c_{\iota'''}\,dc_\iota\,dc_{\iota'}}{\displaystyle\sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}}, \]
was mit dem oben gefundenen Ausdruck übereinstimmt.

Construirt man die vom Punkt 0 auslaufenden kürzesten Linien, deren Anfangsrichtung\Sic{100} durch die Gleichungen (11) bestimmt sind, so erhält man eine Fläche im transcendenten Raume. Die Coordinaten eines Punktes dieser Fläche lassen sich durch zwei unabhängige Variabeln ausdrücken, und wenn diese mit \(p\), \(q\) bezeichnet werden, so ergiebt sich für das Quadrat des Linienelementes auf dieser Fläche ein Ausdruck der Form
\[ ds\Sic{101} = E\,dp^2 + 2F\,dp\,dq + G\,dq^2, \]
worin \(E\), \(F\), \(G\) Functionen von \(p\) und \(q\) sind. Nimmt man für \(x\), \(y\), \(z\) ein System particularer Lösungen der simultanen partiellen Differentialgleichungen
\[ \begin{aligned} \left(\frac{\partial x}{\partial p}\right)^2 + \left(\frac{\partial y}{\partial p}\right)^2 + \left(\frac{\partial z}{\partial p}\right)^2 &= E\\ \frac{\partial x}{\partial p}\frac{\partial x}{\partial q} + \frac{\partial y}{\partial p}\frac{\partial y}{\partial q} + \frac{\partial z}{\partial p}\frac{\partial z}{\partial q} &= F\\ \left(\frac{\partial x}{\partial q}\right)^2 + \left(\frac{\partial y}{\partial q}\right)^2 + \left(\frac{\partial z}{\partial q}\right)^2 &= G, \end{aligned} \]
so wird
\[ ds^2 = dx^2 + dy^2 + dz^2, \]
und wenn man \(x\), \(y\), \(z\) als Coordinaten eines Punktes in unserem Raume auffasst, so erhält man eine Fläche, auf die nach Riemann's Ausdruck die Fläche im transcendenten Raume abgewickelt d. h. ohne Aenderung des Linienelementes Punkt für Punkt bezogen werden kann.

Man kann aus diesen Formeln leicht den Ausdruck für das Linienelement unter Voraussetzung eines constanten Krümmungsmaasses ableiten, der auf Seite 282 angegeben ist. Wenn nämlich \(k\) den constanten Werth \(\alpha\) hat, so ergiebt sich
\[ m = \frac{\sin\sqrt{\alpha}\,r}{\sqrt{\alpha}}, \]
und wenn man für die \(c_\iota\) solche lineare Verbindungen von ihnen eingeführt annimmt, dass
\[ \Wsum c_\iota^2 = 1 \]
wird, also
\[ d\varphi^2 = \Wsum dc_\iota^2, \]
so ergiebt sich für \(ds^2\)
\[ ds^2 = dr^2 + \frac{\sin^2\sqrt{\alpha}\,r}{\alpha}\Wsum dc_\iota^2. \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0431}{XXII-Notes}{415}\WHead{R}{415}{Anmerkungen.}}%
\Folio{R-0431}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0431}{415}}%
\noindent Setzt man also (was als Specialfall die stereographische Projection der Kugelfläche auf die Ebene enthält)
\[ x_\iota = \frac{2c_\iota}{\sqrt{\alpha}}\,\mathrm{tang}\,\frac{\sqrt{\alpha}\,r}{2},\qquad \sum x_\iota^2 = \frac{4}{\alpha}\,\mathrm{tg}^2\,\frac{\sqrt{\alpha}}{2}\,r, \]
so folgt
\[ \sum dx_\iota^2 = \frac{dr^2}{\cos^4\frac{\sqrt{\alpha}}{2}\,r} + \frac{4}{\alpha}\,\mathrm{tg}^2\,\frac{\sqrt{\alpha}}{2}\,r\pdot\sum dc_\iota^2 \]
und
\[ \begin{aligned} ds &= \cos^2\frac{\sqrt{\alpha}}{2}\,r\,\sqrt{\sum dx_\iota^2}\\ &= \frac{1}{1 + \frac{\alpha}{4}\sum x_\iota^2}\sqrt{\sum dx_\iota^2}. \end{aligned} \]

(2) (Zu Seite 404). Die vollständige Verification der hier aufgestellten Schlussresultate scheint noch verwickelte Rechnungen zu erfordern, die ich aus den sehr unvollständigen vorhandenen Bruchstücken nur zum Theil herstellen konnte. Was sich daraus entziffern liess, theile ich hier mit in der Hoffnung, dass es bei einem erneuten Versuch, die Resultate vollständig herzuleiten, als Grundlage dienen könne.

Wir beantworten zunächst die Frage, in welchen Fällen die Temperatur ausser von der Zeit nur von Einer Veränderlichen abhängt. In diesen Fällen hat die Differentialgleichung, nach welcher die Bewegung der Wärme geschieht, die Form
\[ a\frac{\partial^2 u}{\partial\alpha^2} + b\frac{\partial u}{\partial\alpha} = \frac{\partial u}{\partial t}\cdot \tag*{(1)} \]

Wenn nun die Coefficienten \(a\), \(b\) nicht Functionen der einzigen Variabeln \(\alpha\) sind, so zerfällt diese Differentialgleichung in die beiden folgenden:
\[ a'\frac{\partial^2 u}{\partial\alpha^2} + b'\frac{\partial u}{\partial\alpha} = \frac{\partial u}{\partial t},\quad a''\frac{\partial^2 u}{\partial\alpha^2} + b''\frac{\partial u}{\partial\alpha} = 0, \]
worin \(a'\), \(b'\), \(a''\), \(b''\) nur von \(\alpha\) abhängen.

Durch Einführung einer neuen Variablen an Stelle von \(\alpha\) lässt sich die zweite dieser Gleichungen in die Form \(\frac{\partial^2 u}{\partial\alpha^2} = 0\) bringen, so dass \(u\) die Form erhält \(u_1\alpha + u_2\), wenn \(u_1\), \(u_2\) Functionen der Zeit allein sind. Die erste der obigen Gleichungen nimmt dann die Gestalt an
\[ (c\alpha + c_1)\frac{\partial u}{\partial\alpha} = \frac{\partial u}{\partial t}, \]
worin \(c\), \(c_1\) Constanten sind. Daraus folgt nun weiter
\[ cu_1 = \frac{\partial u_1}{\partial t},\qquad 0 = \frac{\partial u_2}{\partial t}, \]
also hat \(u\) die Form \(\alpha e^{\lambda t} + \mathrm{const}\).

Wenn aber in der Differentialgleichung (1) die Coefficienten \(a\), \(b\) schon Functionen von \(\alpha\) allein sind, so können wir unbeschadet der Allgemeinheit \(b = 0\) annehmen (durch Einführung einer neuen Variablen für \(\alpha\)), und da die Differentialgleichung (1) durch Transformation aus der Gleichung
\[ \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2} = \frac{\partial u}{\partial t} \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0432}{XXII-Notes}{416}\WHead{L}{416}{Anmerkungen.}}%
\Folio{R-0432}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0432}{416}}%
\noindent hervorgegangen sein muss, so kommt unsere Aufgabe auf die folgende zurück:

Es sollen alle Functionen \(\alpha\) der Coordinaten \(x\), \(y\), \(z\) gefunden werden, die den beiden Differentialgleichungen
\[ \Delta = \frac{\partial^2\alpha}{\partial x^2} + \frac{\partial^2\alpha}{\partial y^2} + \frac{\partial^2\alpha}{\partial z^2} = 0,\quad D = \left(\frac{\partial\alpha}{\partial x}\right)^2 + \left(\frac{\partial\alpha}{\partial y}\right)^2 + \left(\frac{\partial\alpha}{\partial z}\right)^2 = f(\alpha) \]
zugleich genügen.

Wir setzen zur Abkürzung:
\[ \frac{\partial\alpha}{\partial x} = p,\quad \frac{\partial\alpha}{\partial y} = q,\quad \frac{\partial\alpha}{\partial z} = r,\quad p^2 + q^2 + r^2 = m, \]
und haben nun vier Fälle zu unterscheiden:

1. Wenn \(p\), \(q\), \(r\) von einander unabhängige Functionen der Coordinaten \(x\), \(y\), \(z\) sind, so ist \(\alpha\) eine Function von \(m\), \(\varphi(m)\), und wir können \(p\), \(q\), \(r\) als unabhängige Variable an Stelle von \(x\), \(y\), \(z\) einführen. Setzen wir
\[ s = \alpha - px - qy - rz,\quad ds = -x\,dp - y\,dq - z\,dr, \]
so folgt:
\[ \begin{gathered} x = -\frac{\partial s}{\partial p},\quad y = -\frac{\partial s}{\partial q},\quad z = -\frac{\partial s}{\partial r},\\ \alpha = s - p\frac{\partial s}{\partial p} - q\frac{\partial s}{\partial q} - r\frac{\partial s}{\partial r} = \varphi(m). \end{gathered} \]

Setzt man
\[ s = \psi(m) + t \]
und bestimmt die Function \(\psi(m)\) aus der Differentialgleichung
\[ \psi(m) - 2m\psi'(m) = \varphi(m), \]
so ergiebt sich für \(t\) die partielle Differentialgleichung erster Ordnung
\[ t - p\frac{\partial t}{\partial p} - q\frac{\partial t}{\partial q} - r\frac{\partial t}{\partial r} = 0, \]
deren allgemeine Lösung ist:
\[ t = p\chi\left(\frac{q}{p},\ \frac{r}{p}\right) = p\chi(\beta,\gamma), \]
wenn \(\chi\) eine willkürliche Function bedeutet und zur Abkürzung
\[ \beta = \frac{q}{p},\quad \gamma = \frac{r}{p} \]
gesetzt wird.

Wir haben also
\[ \begin{aligned} -x &= \frac{\partial s}{\partial p} = 2p\psi'(m) + \chi - \beta\chi'(\beta) - \gamma\chi'(\gamma)\\ -y &= \frac{\partial s}{\partial q} = 2q\psi'(m) + \chi'(\beta)\\ -z &= \frac{\partial s}{\partial r} = 2r\psi'(m) + \chi'(\gamma). \end{aligned} \tag*{(2)} \]

Nun folgt aus der Gleichung
\[ \Delta = \frac{\partial p}{\partial x} + \frac{\partial q}{\partial y} + \frac{\partial r}{\partial z} = 0 \]
durch Einführung von \(p\), \(q\), \(r\) als unabhängige Variable
\[ \frac{\partial y}{\partial q}\frac{\partial z}{\partial r} - \frac{\partial z}{\partial q}\frac{\partial y}{\partial r} + \frac{\partial z}{\partial r}\frac{\partial x}{\partial p} - \frac{\partial x}{\partial r}\frac{\partial z}{\partial p} + \frac{\partial x}{\partial p}\frac{\partial y}{\partial q} - \frac{\partial y}{\partial p}\frac{\partial x}{\partial q} = 0, \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0433}{XXII-Notes}{417}\WHead{R}{417}{Anmerkungen.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{27}}%
\Folio{R-0433}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0433}{417}}%
\noindent oder durch Substitution von (2)
\begin{gather*}
m\left(12\,\psi'(m)^2+16\,m\,\psi'(m)\,\psi''(m)\right)\\
+\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)\sqrt{1+\beta^2+\gamma^2}\;\left\{(\beta^2+1)\frac{\partial^2\chi}{\partial\beta^2}+2\,\beta\gamma\,\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}+(\gamma^2+1)\frac{\partial^2\chi}{\partial\gamma^2}\right\}\\
+(1+\beta^2+\gamma^2)^2\left(\frac{\partial^2\chi}{\partial\beta^2}\,\frac{\partial^2\chi}{\partial\gamma^2}-\left(\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}\right)^2\right)=0,
\end{gather*}

\noindent und da \(m\), \(\beta\), \(\gamma\) von einander unabhängige Variable sind, so spaltet sich diese Gleichung in die drei folgenden:
\begin{gather*}
\frac{\partial^2\chi}{\partial\beta^2}\,\frac{\partial^2\chi}{\partial\gamma^2}-\left(\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}\right)^2=\frac{k}{(1+\beta^2+\gamma^2)^2}, \tag*{(3)}\\
(\beta^2+1)\frac{\partial^2\chi}{\partial\beta^2}+2\,\beta\gamma\,\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}+(\gamma^2+1)\frac{\partial^2\chi}{\partial\gamma^2}=\frac{k_1}{\sqrt{1+\beta^2+\gamma^2}}, \tag*{(4)}\\
m\left(12\,\psi'(m)^2+16\,m\,\psi'(m)\,\psi''(m)\right)+k_1\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)+k=0, \tag*{(5)}
\end{gather*}

\noindent worin \(k\), \(k_1\) unbestimmte Constanten bedeuten. Führt man an Stelle der Function \(\chi\) eine neue Function \(\chi_1\) ein durch die Gleichung
\[
\chi=\tfrac{1}{2}\,k_1\sqrt{1+\beta^2+\gamma^2}+\chi_1,
\]

\noindent so gehen die Gleichungen (3), (4) in folgende über:
\begin{gather*}
\frac{\partial^2\chi_1}{\partial\beta^2}\,\frac{\partial^2\chi_1}{\partial\gamma^2}-\left(\frac{\partial^2\chi_1}{\partial\beta\,\partial\gamma}\right)^2=\frac{k'}{(1+\beta^2+\gamma^2)^2}, \tag*{(6)}\\
(\beta^2+1)\frac{\partial^2\chi_1}{\partial\beta^2}+2\,\beta\gamma\,\frac{\partial^2\chi_1}{\partial\beta\,\partial\gamma}+(\gamma^2+1)\frac{\partial^2\chi_1}{\partial\gamma^2}=0. \tag*{(7)}
\end{gather*}

\noindent Diese Gleichungen können aber nur dann zusammen bestehen, wenn \(\chi_1\) eine lineare Function von \(\beta\), \(\gamma\), und folglich \(k'=0\) ist; denn betrachten wir
\[
\chi_1-\beta\,\frac{\partial\chi_1}{\partial\beta}-\gamma\,\frac{\partial\chi_1}{\partial\gamma},\ \ \frac{\partial\chi_1}{\partial\beta},\ \ \frac{\partial\chi_1}{\partial\gamma}
\]

\noindent als rechtwinklige Coordinaten, so ist (6) die Differentialgleichung einer Fläche mit constantem Krümmungsmaass, (7) die einer Minimalfläche, zwei Eigenschaften, die bekanntlich nur bei der Ebene zusammentreffen.

Hieraus ergiebt sich, wenn \(a\), \(b\), \(c\) Constanten bedeuten, für \(\chi\) ein Ausdruck von der Form:
\[
\chi=a+b\beta+c\gamma+\tfrac{1}{2}\,k_1\sqrt{1+\beta^2+\gamma^2},
\]

\noindent und die Gleichungen (2) gehen in folgende über:
\begin{gather*}
x+a=-\frac{\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)}{\sqrt{1+\beta^2+\gamma^2}},\\
y+b=-\frac{\left(\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)\right)\beta}{\sqrt{1+\beta^2+\gamma^2}},\\
z+c=-\frac{\left(\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)\right)\gamma}{\sqrt{1+\beta^2+\gamma^2}},\\
(x+a)^2+(y+b)^2+(z+c)^2=\left(\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)\right)^2,
\end{gather*}

\noindent woraus folgt, dass die Flächen \(\alpha=\text{const.}\) oder \(m=\text{const.}\) concentrische Kugeln sind.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0434}{XXII-Notes}{418}\WHead{L}{418}{Anmerkungen.}}%
\Folio{R-0434}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0434}{418}}%
2. Wenn zwischen den Variablen \(p, q, r\) eine von den Coordinaten \(x, y, z\) freie Gleichung besteht, so kann \(r\) als Function von \(p\), \(q\) angesehen werden, und wir haben
\[
dr=a\,dp+b\,dq,
\]

\noindent wenn
\[
a=\frac{\partial r}{\partial p},\quad b=\frac{\partial r}{\partial q},\quad \frac{\partial a}{\partial q}=\frac{\partial b}{\partial p}
\]

\noindent gesetzt wird. Hieraus folgt:
\[
\frac{\partial p}{\partial z}=a\,\frac{\partial p}{\partial x}+b\,\frac{\partial p}{\partial y},\quad \frac{\partial q}{\partial z}=a\,\frac{\partial q}{\partial x}+b\,\frac{\partial q}{\partial y},\quad \frac{\partial r}{\partial z}=a\,\frac{\partial r}{\partial x}+b\,\frac{\partial r}{\partial y}.
\]

\noindent Wenn nun nicht
\[
p^2+q^2+r^2=\text{const.} \tag*{(8)}
\]

\noindent ist, so wird \(\alpha\) von denselben beiden Variablen abhängen wie \(p, q, r\), und daraus geht hervor:
\[
r=ap+bq,
\]

\noindent und durch Differentiation:
\begin{gather*}
p\,\frac{\partial a}{\partial p}+q\,\frac{\partial b}{\partial p}=0;\quad p\,\frac{\partial a}{\partial q}+q\,\frac{\partial b}{\partial q}=0,\\
\frac{\partial a}{\partial p}\,\frac{\partial b}{\partial q}-\frac{\partial a}{\partial q}\,\frac{\partial b}{\partial p}=0. \tag*{(9)}
\end{gather*}

Setzen wir nun, wie vorhin, auch in dem Fall, wo die Gleichung (8) besteht,
\begin{gather*}
s=\alpha-xp-yq-zr,\\
ds=-x\,dp-y\,dq-z\,dr=-(x+az)\,dp-(y+bz)\,dq,
\end{gather*}

\noindent so folgt, dass auch \(s\) nur von \(p\), \(q\) abhängt, und es ergiebt sich
\[
\frac{\partial s}{\partial p}=-(x+az),\quad \frac{\partial s}{\partial q}=-(y+bz). \tag*{(10)}
\]

\noindent Führt man nun in der Gleichung
\[
\frac{\partial p}{\partial x}+\frac{\partial q}{\partial y}+\frac{\partial r}{\partial z}=0
\]

\noindent \(p\), \(q\), \(z\) als unabhängige Variable ein, so folgt
\[
\frac{\partial x}{\partial p}+\frac{\partial y}{\partial q}-a\left(\frac{\partial y}{\partial q}\,\frac{\partial x}{\partial z}-\frac{\partial x}{\partial q}\,\frac{\partial y}{\partial z}\right)-b\left(\frac{\partial x}{\partial p}\,\frac{\partial y}{\partial z}-\frac{\partial y}{\partial p}\,\frac{\partial x}{\partial z}\right)=0,
\]

\noindent und daraus mit Hülfe von (10)
\begin{gather*}
z\left\{\frac{\partial a}{\partial p}(1+b^2)-ab\left(\frac{\partial a}{\partial q}+\frac{\partial b}{\partial p}\right)+\frac{\partial b}{\partial q}(1+a^2)\right\}\\
+\frac{\partial^2 s}{\partial p^2}(1+b^2)-2ab\,\frac{\partial^2 s}{\partial p\,\partial q}+\frac{\partial^2 s}{\partial q^2}(1+a^2)=0.
\end{gather*}

\noindent Da nun \(a\), \(b\), \(s\) von \(z\) unabhängig sind, so zerfällt diese Gleichung in die beiden folgenden:
\begin{gather*}
\frac{\partial^2 s}{\partial p^2}(1+b^2)-2ab\,\frac{\partial^2 s}{\partial p\,\partial q}+\frac{\partial^2 s}{\partial q^2}(1+a^2)=0 \tag*{(11)}\\
\frac{\partial a}{\partial p}(1+b^2)-ab\left(\frac{\partial a}{\partial q}+\frac{\partial b}{\partial p}\right)+\frac{\partial b}{\partial q}(1+a^2)=0. \tag*{(12)}
\end{gather*}

\noindent Betrachten wir nun \(p\), \(q\), \(r\) als rechtwinklige Coordinaten, so ist (12) die Differentialgleichung einer Minimalfläche, welche nach (8) oder (9) zugleich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0435}{XXII-Notes}{419}\WHead{R}{419}{Anmerkungen.}\WSig{}{27*}}%
\Folio{R-0435}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0435}{419}}%
eine Kugel oder eine in die Ebene abwickelbare Fläche sein müsste. Dies kann nur vereinigt sein, wenn die Fläche eine Ebene ist, und daher \(a\), \(b\) Constanten sind, die man bei passender Bestimmung der Richtung der \(z\)-Axe gleich Null annehmen kann. Demnach ergiebt sich aus (11)
\[
\frac{\partial^2 s}{\partial p^2}+\frac{\partial^2 s}{\partial q^2}=0, \tag*{(13)}
\]

\noindent und ferner wie im ersten Fall
\begin{gather*}
s=\psi(m)+p\,\chi\left(\frac{q}{p}\right),\\
m=p^2+q^2,\ \ r=0,\\
-x=\frac{\partial s}{\partial p}=\psi'(m)\,2p+\chi(\beta)-\beta\,\chi'(\beta),\\
-y=\frac{\partial s}{\partial q}=\psi'(m)\,2q+\chi'(\beta),
\end{gather*}

\noindent wenn \(\beta=\dfrac{q}{p}\) gesetzt wird.

Aus (13) folgt daher
\[
\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)+(1+\beta^2)^{\frac{3}{2}}\chi''(\beta)=0,
\]

\noindent eine Gleichung, die in die beiden folgenden zerfällt:
\begin{gather*}
\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)=-k,\\
\chi''(\beta)=\frac{k}{\sqrt{1+\beta^2}^{\,3}},
\end{gather*}

\noindent worin \(k\) constant ist. Die Integration dieser letzteren Gleichung ergiebt, wenn \(a\), \(b\) willkürliche Constanten sind,
\[
\chi(\beta)=k\sqrt{1+\beta^2}+a+b\beta.
\]

\noindent Demnach haben wir
\begin{gather*}
x+a=-\frac{2\,\psi'(m)\sqrt{m}+k}{\sqrt{1+\beta^2}},\\
y+b=-\frac{\left(2\,\psi'(m)\sqrt{m}+k\right)\beta}{\sqrt{1+\beta^2}},\\
(x+a)^2+(y+b)^2=\left(2\,\psi'(m)\sqrt{m}+k\right)^2.
\end{gather*}

\noindent Die isothermen Flächen sind daher in diesem Fall Cylinder mit kreisförmigem Querschnitt und gemeinschaftlicher Axe.

Der dritte Fall, in dem \(p\), \(q\), \(r\) Functionen einer und derselben Variablen sind, kann nicht vorkommen. Ist nämlich
\[
p=\psi_1(\mu),\quad q=\psi_2(\mu),\quad r=\psi_3(\mu),
\]

\noindent so folgt aus den Gleichungen
\begin{gather*}
\frac{\partial q}{\partial z}=\frac{\partial r}{\partial y},\ \ \frac{\partial r}{\partial x}=\frac{\partial p}{\partial z},\ \ \frac{\partial p}{\partial y}=\frac{\partial q}{\partial x}:\\
\psi_1{}'(\mu):\psi_2{}'(\mu):\psi_3{}'(\mu)=\frac{\partial\mu}{\partial x}:\frac{\partial\mu}{\partial y}:\frac{\partial\mu}{\partial z}
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0436}{XXII-Notes}{420}\WHead{L}{420}{Anmerkungen.}}%
\Folio{R-0436}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0436}{420}}%
\noindent und die Gleichung \(\Delta=0\) liefert
\[
\psi_1{}'(\mu)\,\frac{\partial\mu}{\partial x}+\psi_2{}'(\mu)\,\frac{\partial\mu}{\partial y}+\psi_3{}'(\mu)\,\frac{\partial\mu}{\partial z}=0,
\]

\noindent was sich offenbar widerspricht.

Es bleibt also nur der vierte Fall, in dem \(p\), \(q\), \(r\) constant sind, und daher die Schaar der isothermen Flächen aus parallelen Ebenen besteht.

\WRule

Von der allgemeineren Frage, wann die Temperatur ausser von der Zeit nur von zwei Variablen abhängig ist, lässt sich der erste Fall, der im Text durch \(m=1\) charakterisirt ist, in folgender Weise beantworten.

Wir haben in diesem Fall die quadratische Form
\[
\begin{pmatrix}0, & 0, & c\\ a', & b', & c'\end{pmatrix}
\]

\noindent in der \(a'\), \(b'\) lineare Functionen von \(\gamma\) sind, während \(c'\) von \(\gamma\) unabhängig ist. Ferner ist die Determinante
\[
\begin{vmatrix}0, & c', & b'\\ c', & 0, & a'\\ b', & a', & c\end{vmatrix}=2a'b'c'-c\,c'c'
\]

\noindent constant. Die adjungirte Form zu dieser ist
\[
-(a'\,d\alpha+b'\,d\beta-c'\,d\gamma)^2+2(2a'b'-cc')\,d\alpha\,d\beta,
\]

\noindent in der \(2a'b'-cc'\) von \(\gamma\) unabhängig ist.

Nun können wir durch Einführung einer neuen Variablen an Stelle von \(\gamma\), welche eine lineare Function von \(\gamma\) ist, diese Form in die einfachere transformiren:
\[
(a\,d\alpha+c\,d\gamma)^2+2m\,d\alpha\,d\beta,
\]

\noindent in der \(a\) eine lineare Function von \(\gamma\), \(c\) und \(m\) von \(\gamma\) unabhängig sind. Es sind nun die Fälle aufzufinden, in welchen diese Form in eine andere mit constanten Coefficienten, oder speciell in die Form \(dx^2+dy^2+dz^2\) transformirbar ist.

Zu dem Ende bilden wir die Gleichungen \((\iota\iota',\iota''\iota''')=0\) (S. 402), welche in diesem Fall die Gestalt annehmen:
\begin{gather*}
m\,\frac{\partial^2 c}{\partial\beta^2}-\frac{\partial c}{\partial\beta}\,\frac{\partial m}{\partial\beta}=0, \tag*{(1,1)}\\
mc\left(\frac{\partial^2 c}{\partial\alpha^2}-\frac{\partial^2 a}{\partial\alpha\,\partial\gamma}\right)+\left(\frac{\partial a}{\partial\gamma}-\frac{\partial c}{\partial\alpha}\right)\left(c\,\frac{\partial m}{\partial\alpha}+m\,\frac{\partial a}{\partial\gamma}\right)=0, \tag*{(2,2)}\\
2mc\left(\frac{\partial^2 a^2}{\partial\beta^2}-2\,\frac{\partial^2 m}{\partial\alpha\,\partial\beta}\right)+4c\,\frac{\partial m}{\partial\beta}\left(\frac{\partial m}{\partial\alpha}-a\,\frac{\partial a}{\partial\beta}\right)-\frac{m}{c}\left(\frac{\partial ac}{\partial\beta}\right)^2=0, \tag*{(3,3)}\\
2mc\left(\frac{\partial^2 a^2}{\partial\beta\,\partial\gamma}-\frac{\partial^2 ac}{\partial\alpha\,\partial\beta}\right)+4m\,\frac{\partial c}{\partial\beta}\left(a\,\frac{\partial c}{\partial\alpha}-a\,\frac{\partial a}{\partial\gamma}+c\,\frac{\partial a}{\partial\alpha}\right)\\
+2c\left(c\,\frac{\partial a}{\partial\beta}-a\,\frac{\partial c}{\partial\beta}\right)\left(\frac{\partial m}{\partial\alpha}-a\,\frac{\partial a}{\partial\beta}\right)-2m\,\frac{\partial c}{\partial\alpha}\,\frac{\partial ac}{\partial\beta} \tag*{(2, 3)}\\
+a\,\frac{\partial ac}{\partial\beta}\left(c\,\frac{\partial a}{\partial\beta}-a\,\frac{\partial c}{\partial\beta}\right)=0,
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0437}{XXII-Notes}{421}\WHead{R}{421}{Anmerkungen.}}%
\Folio{R-0437}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0437}{421}}%
\[2mc\frac{\partial^2 ac}{\partial\beta^2} - 2c\frac{\partial ac}{\partial\beta}\,\frac{\partial m}{\partial\beta} - 2m\frac{\partial c}{\partial\beta}\,\frac{\partial ac}{\partial\beta} = 0, \tag*{(3,1)}\]
\[2m\left(2c\frac{\partial^2 c}{\partial\alpha\,\partial\beta} - \frac{\partial^2 ac}{\partial\beta\,\partial\gamma}\right) + \left(c\frac{\partial a}{\partial\beta} - a\frac{\partial c}{\partial\beta}\right)^2 = 0. \tag*{(1,2)}\]

\noindent Aus (1,2) folgt, dass \(c\frac{\partial a}{\partial\beta} - a\frac{\partial c}{\partial\beta}\), also auch \(\frac{\partial\frac{a}{c}}{\partial\beta}\) von \(\gamma\) unabhängig ist; setzt man daher \(a = a_1 + \gamma a_2\), so folgt, dass \(a_2\) von der Form ist \(cf(\alpha)\), und \(f(\alpha)\) von \(\beta\) unabhängig.

Wir haben daher
\[(a\,d\alpha + c\,d\gamma)^2 + 2m\,d\alpha\,d\beta = \bigl(a_1\,d\alpha + c\,(f(\alpha)\,d\alpha + d\gamma)\bigr)^2 + 2m\,d\alpha\,d\beta;\]
\noindent führt man also statt \(\gamma\) eine neue Variable \(\gamma + \int f(\alpha)\,d\alpha\) ein, so geht die quadratische Form in eine andere von derselben Gestalt über, in der nur \(a\) von \(\gamma\) unabhängig ist. Bei dieser Annahme erhält die Gleichung (2,2) die Form
\[m\frac{\partial^2 c}{\partial\alpha^2} - \frac{\partial c}{\partial\alpha}\,\frac{\partial m}{\partial\alpha} = 0,\]
\noindent woraus in Verbindung mit (1,1) hervorgeht:
\[\frac{\partial\log\frac{\partial c}{\partial\alpha}}{\partial\alpha} = \frac{\partial\log m}{\partial\alpha}, \quad \frac{\partial\log\frac{\partial c}{\partial\beta}}{\partial\beta} = \frac{\partial\log m}{\partial\beta},\]
\noindent und daraus
\[\frac{\partial c}{\partial\alpha} = m\varphi(\beta), \quad \frac{\partial c}{\partial\beta} = m\psi(\alpha).\]

Es sind nun drei Fälle zu unterscheiden.

1) wenn \(\varphi(\beta) = \psi(\alpha) = 0\) ist, so ist \(c = \text{const.}\) und aus (1,2) folgt \(\frac{\partial a}{\partial\beta} = 0\). Führt man also an Stelle von \(\gamma\) eine neue Variable \(c\gamma + \int a\,d\alpha\) ein, so erreicht man, dass in der quadratischen Form \(a = 0\), \(c = 1\) wird, und aus (3,3) folgt dann
\[\frac{\partial^2\log m}{\partial\alpha\,\partial\beta} = 0, \qquad 2m = \chi(\alpha)\,\vartheta(\beta).\]
\noindent Führt man daher an Stelle von \(\alpha\), \(\beta\) die Variablen \(\int\chi(\alpha)\,d\alpha\), \(\int\vartheta(\beta)\,d\beta\) ein, so erhält man die quadratische Form
\[d\gamma^2 + d\alpha\,d\beta,\]
\noindent welche durch die Substitution \(\alpha = x + iy\), \(\beta = x - iy\), \(\gamma = z\) übergeht in
\[dx^2 + dy^2 + dz^2.\]
\noindent Die isothermen Curven \(\alpha = \text{const.}\), \(\beta = \text{const.}\) sind also in diesem Fall parallele gerade Linien.

2) Wenn \(\varphi(\beta) = 0\), \(\psi(\alpha)\) nicht \(= 0\) ist, so ist \(c\) von \(\alpha\) unabhängig, und aus (1,2) folgt, dass \(\frac{a}{c}\) von \(\beta\) unabhängig ist. Auf ähnliche Weise, wie oben erreicht man nun, dass \(a\) verschwindet, und ferner ergiebt sich
\[\frac{1}{\psi(\alpha)}\,\frac{\partial c}{\partial\beta} = m,\]
\noindent wodurch die Gleichungen (1,1)\,\Wdots{3}\,(1,2) sämmtlich befriedigt sind. Führt man%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0438}{XXII-Notes}{422}\WHead{L}{422}{Anmerkungen.}}%
\Folio{R-0438}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0438}{422}}%
\(\int\frac{2\,d\alpha}{\psi(\alpha)}\), \(c\) als neue Variable an Stelle von \(\alpha\), \(\beta\) ein, so erhält man die quadratische Form \(\beta^2 d\gamma^2 + d\alpha\,d\beta\), welche in \(dx^2 + dy^2 + dz^2\) übergeht durch die Substitution
\[x + iy = \beta, \quad x - iy = \alpha - \beta\gamma^2, \quad z = \beta\gamma.\]
\noindent Hieraus kann man aber mittelst der Gleichungen \(\alpha = \text{const.}\), \(\beta = \text{const.}\) keine reellen Curven erhalten. Der Fall \(\psi(\alpha) = 0\), \(\varphi(\beta)\) nicht \(= 0\) ist von diesem nicht wesentlich verschieden.

3) Wenn weder \(\psi(\alpha)\) noch \(\varphi(\beta)\) verschwindet, so führe man für \(\alpha\), \(\beta\) die neuen Variablen \(\int\frac{d\alpha}{\psi(\alpha)}\), \(\int\frac{d\beta}{\varphi(\beta)}\) ein, wodurch man erreicht, dass
\[\frac{\partial c}{\partial\alpha} = m, \quad \frac{\partial c}{\partial\beta} = m, \quad \frac{\partial c}{\partial\alpha} - \frac{\partial c}{\partial\beta} = 0,\]
\noindent also \(c = f(\alpha + \beta)\), \(m = f'(\alpha + \beta)\) wird.

Nun folgt aus (1, 3)
\[\frac{\partial\log\frac{\partial ac}{\partial\beta}}{\partial\beta} = \frac{\partial\log cm}{\partial\beta},\]
\noindent und daraus durch Integration
\[ac = f^2\varphi(\alpha) + \psi(\alpha);\]
\noindent durch Einführung der Variabeln \(\gamma + \int\varphi(\alpha)d\alpha\) statt \(\gamma\) erreicht man, dass \(\varphi(\alpha) = 0\) und mithin \(ac = \psi(\alpha)\) wird. Dann folgt aus (1,2):
\[\frac{f^3 f''}{f'} = -\psi(\alpha)^2.\]

Da nun die eine Seite dieser Gleichung nur von \(\alpha\), die andere nur von \(\alpha + \beta\) abhängt, so muss jede derselben einer Constanten \(k^2\) gleich sein, woraus sich für die Function \(f\) die Differentialgleichung zweiter Ordnung ergiebt:
\[f'' - \frac{k^2 f'}{f^3} = 0,\]
\noindent wonach die Gleichungen (1,1)\,\Wdots{2}\,(1,2) alle befriedigt sind. Die einmalige Integration dieser Gleichung ergiebt, wenn \(k_1\) eine neue Constante bedeutet:
\[2f' = k_1^2 - \frac{k^2}{f^2}.\]

Setzen wir nun \(\alpha = x + iy\), \(\beta = x - iy\), und führen für \(\gamma\) eine neue Variable \(\gamma - ik\int\frac{dx}{f^2}\) ein, so erhalten wir
\[\begin{aligned}
(c\,d\gamma + a\,d\alpha)^2 + 2m\,d\alpha\,d\beta &= \left(f\,d\gamma + \frac{k}{f}\,dy\right)^2 + 2f'(dx^2 + dy^2)\\
&= f^2 d\gamma^2 + 2k\,d\gamma\,dy + 2f'\,dx^2 + k_1^2\,dy^2.
\end{aligned}\]
\noindent Setzen wir ferner
\[2f'\,dx^2 = \frac{df^2}{2f'} = \frac{f^2\,df^2}{k_1^2 f^2 - k^2} = d\xi^2,\]
\noindent woraus folgt
\[\xi = \frac{1}{k_1^2}\sqrt{k_1^2 f^2 - k^2}, \qquad f^2 = k_1^2\xi^2 + \frac{k^2}{k_1^2},\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0439}{XXII-Notes}{423}\WHead{R}{423}{Anmerkungen.}}%
\Folio{R-0439}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0439}{423}}%
\noindent so geht unsere quadratische Form über in
\[\left(\frac{k}{k_1}\,d\gamma + k_1\,dy\right)^2 + k_1^2\xi^2 d\gamma^2 + d\xi^2.\]
\noindent Beziehen wir dieselbe auf Polarcoordinaten, indem wir setzen:
\[\xi = r, \quad k_1\gamma = \varphi, \quad k_1 y + \frac{k}{k_1}\gamma = z,\]
\noindent so nimmt sie die Form an:
\[dr^2 + r^2 d\varphi^2 + dz^2.\]

Die Curven \(\alpha = \text{const.}\), \(\beta = \text{const.}\) werden daher
\[r = \text{const.}, \qquad z - \frac{k}{k_1^2}\varphi = \text{const.},\]
\noindent worin \(k\) auch \(= 0\) sein kann, also Schraubenlinien oder Kreise.

In dem Specialfall \(k_1 = 0\) erhalten wir \(\xi = \frac{if^2}{2k}\) und die quadratische Form wird
\[-2ki\,\xi\,d\gamma^2 + 2k\,d\gamma\,dy + d\xi^2,\]
\noindent oder indem wir an Stelle von \(\xi\), \(\frac{2ky}{\sqrt{-2ki}}\), \(\sqrt{-2ki}\,\gamma\) wieder \(\alpha\), \(\beta\), \(\gamma\) schreiben:
\[\alpha\,d\gamma^2 + d\beta\,d\gamma + d\alpha^2,\]
\noindent welche in die Form \(dx^2 + dy^2 + dz^2\) übergeht durch die Substitution
\[\begin{aligned}
x + iy &= \beta + \alpha\gamma - \tfrac{1}{12}\gamma^3,\\
x - iy &= \gamma,\\
z &= \alpha - \tfrac{1}{4}\gamma^2;
\end{aligned}\]
\noindent aber den hieraus sich ergebenden Gleichungen
\[\begin{gathered}
z + \tfrac{1}{4}(x - iy)^2 = \alpha = \text{const.},\\
(x + iy) - \alpha(x - iy) + \tfrac{1}{12}(x - iy)^3 = \beta = \text{const.}
\end{gathered}\]
\noindent entsprechen keine reellen Curven.

In den übrigen Fällen ist es mir nicht gelungen, die Rechnung vollständig durchzuführen.\hfill W.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0440,level=1]{XXIII. A continued fraction for a quotient of hypergeometric series}%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0440}{XXIII}{424}\WHead{N}{}{}}%
\Folio{R-0440}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0440}{424}}%
\begin{center}
{\Large XXIII.}

{\large Sullo svolgimento del quoziente di due serie ipergeometriche in frazione continua infinita.\WMark{*)}\PrintNote{R-0440-1}{424}{\WMark{*)}\, Die Bearbeitung dieses Fragments, dessen Entstehung in den October 1863 fällt, rührt von H. A. \textls{Schwarz} her.}}

I.
\end{center}

Avendo una frazione continua infinita della forma
\[
a + \cfrac{b_1 x}{1 + \cfrac{b_2 x}{1 + \cfrac{b_3 x}{1 + \Wcdots{3}}}},
\]
\noindent che per valori di \(x\) abbastanza piccoli converge e rappresenta la funzione \(f(x)\), si vede facilmente, che la ridotta \(m^{\text{esima}}\) è uguale al quoziente \(\frac{p_m}{q_m}\) di due funzioni intere \(p_m\) e \(q_m\), i cui gradi sono ambedue \(n\), se \(m = 2n + 1\), e \(n\) e \(n - 1\), se \(m = 2n\). La differenza tra la ridotta e la funzione \(f(x)\), se \(x\) è infinitesimo, è infinitesima dell' ordine \(m^{\text{esimo}}\). Ma affinchè questo avvenga, debbono essere sodisfatte tante condizioni, quante sono le quantità arbitrarie contenute nella funzione fratta uguale alla ridotta.

Dunque la ridotta \(m^{\text{esima}}\) può determinarsi mediante la condizione di coincidere nei primi \(m\) termini dello svolgimento secondo le potenze di \(x\) colla funzione da svolgere e mediante i gradi del numeratore e del denominatore, che sono per \(m = 2n + 1\) ambedue \(n\), e \(n\) e \(n - 1\) per \(m = 2n\).

\begin{center}
II.
\end{center}

Questo modo di determinare la ridotta conduce immediatamente all' espressione della ridotta, quando si tratta di svolgere il quoziente delle serie ipergeometriche
\[
P^{\alpha}\left(\begin{matrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = P\ \text{e}\ P^{\alpha}\left(\begin{matrix}\alpha & \beta + 1 & \gamma\\ \alpha' - 1 & \beta' & \gamma'\end{matrix}\; x\right) = Q,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0441}{XXIII}{425}\WHead{R}{425}{XXIII. Sullo svolgimento del quoziente di due serie etc.}}%
\Folio{R-0441}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0441}{425}}%
\noindent ove si faccia uso delle proprietà caratteristiche esposte nella memoria [Beiträge zur Theorie der durch die \textls{Gauss}'sche Reihe \(F(\alpha, \beta, \gamma, x)\) darstellbaren Functionen].

Infatti, poichè per \(x\) infinitesimo \(\frac{P}{Q} - \frac{p_m}{q_m}\) divieni\Sic{102} infinitesimo dell' ordine \(m\) e \(Q q_m\) dell' ordine \(\alpha\), l'espressione \(q_m P - p_m Q\) diviene infinitesima dell' ordine \(m + \alpha\), e si dimostra facilmente, che questa espressione ha tutte le proprietà caratteristiche di una funzione sviluppabile in serie ipergeometrica in modo che si abbia
\[
\begin{gathered}
q_{2n+1} P - p_{2n+1} Q\\
{}= P\left(\begin{array}{@{}lll@{}}\alpha + 2n + 1 & \beta - n & \gamma\\ \alpha' - 1 & \beta' - n & \gamma'\end{array},\, x\right) = x^n P\left(\begin{array}{@{}lll@{}}\alpha + n + 1 & \beta & \gamma\\ \alpha' - n - 1 & \beta' & \gamma'\end{array},\, x\right) = x^n P_{n+1}\\
q_{2n} P - p_{2n} Q = P\left(\begin{array}{@{}lll@{}}\alpha + 2n & \beta + 1 - n & \gamma\\ \alpha' - 1 & \beta' - n & \gamma'\end{array},\, x\right) = x^n Q_n
\end{gathered}
\tag*{(1)}
\]
\noindent dove \(P_n\), \(Q_n\) denotano ciò che divengono \(P\), \(Q\), quando si mutano \(\alpha\), \(\alpha'\) in \(\alpha + n\), \(\alpha' - n\). Ora, se facciamo variare continuamente \(x\) e le funzioni di \(x\), in modo che l'indice del valore complesso \(x\) percorra un giro intorno l'indice di 1, \(q_m\), \(p_m\) riprendono gli stessi valori, mentre \(P\), \(Q\), \(P_n\), \(Q_n\) si convertono in altri rami di queste funzioni.

Dunque: se designiamo con \(P'\), \(Q'\), \(P'_n\), \(Q'_n\) altri rami corrispondenti di queste funzioni, abbiamo anche
\[
\begin{array}{@{}l@{}l}
q_{2n+1} P' - p_{2n+1} Q' & {}= x^n P'_{n+1}\\
q_{2n} P' - p_{2n} Q' & {}= x^n Q'_n.
\end{array}
\tag*{(2)}
\]

Dalle equazioni (1) e (2) s'ottiene:
\[
\frac{p_{2n+1}}{q_{2n+1}} = \frac{P P'_{n+1} - P' P_{n+1}}{Q P'_{n+1} - Q' P_{n+1}},\quad \frac{p_{2n}}{q_{2n}} = \frac{P Q'_n - P' Q_n}{Q Q'_n - Q' Q_n}.
\]
\noindent Dunque, per trovare per quali valori di \(x\), \(\frac{p_{2n}}{q_{2n}}\) e \(\frac{p_{2n+1}}{q_{2n+1}}\) convergano verso \(\frac{P}{Q}\), basta ricercare quando \(\frac{P_n}{P'_n}\) e \(\frac{Q_n}{Q'_n}\) col crescere indefinito di \(n\) convergano verso zero.

\begin{center}
[III.]
\end{center}

A questo scopo conviene introdurre l'espressioni di \(P_n\) e \(Q_n\) per integrali definiti. Ponendo
\[
\begin{aligned}
{}[-\alpha' - \beta' - \gamma' &= a\\
-\alpha' - \beta - \gamma &= b\\
-\alpha - \beta' - \gamma &= c]
\end{aligned}
\]
\noindent può esprimersi%
\par\endgroup%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0442}{XXIII}{426}\WHead{L}{426}{XXIII. Sullo svolgimento del quoziente di due serie.}}%
\Folio{R-0442}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0442}{426}}%
\[
P_n\ \text{per}\ \left[x^{\alpha+n}(1 - x)^{\gamma}\int\limits_0^1 s^{a+n}(1 - s)^{b+n}(1 - xs)^{c-n}\,ds\right]
\]
\noindent e
\[
Q_n\ \text{per}\ \left[x^{\alpha+n}(1 - x)^{\gamma}\int\limits_0^1 s^{a+1+n}(1 - s)^{b+n}(1 - xs)^{c-n}\,ds\right].
\]

Per avere il valore generale delle funzioni \(P_n\), \(Q_n\) bisognerebbe moltiplicare gli integrali per fattori costanti, ma possiamo sostituire nelle equazioni (1) gli integrali comprendendo i fattori costanti nelle funzioni intere \(p_m\), \(q_m\). Quanto ai valori delle funzioni sotto il segno integrale, è indifferente qualunque valore si prenda, purchè si prendano per \(s^a\), \((1 - s)^b\), \((1 - xs)^c\) gli stessi valori in ogni integrale.

[Nun bleiben die Ausdrücke für \(\frac{p_m}{q_m}\) auch unverändert, wenn für \(P'\), \(Q'\), \(P'_n\), \(Q'_n\) dieselben linearen Verbindungen dieser Grössen und der Grössen \(P\), \(Q\), \(P_n\), \(Q_n : AP + BP'\), \(AQ + BQ'\), \(AP_n + BP'_n\), \(AQ_n + BQ'_n\) gesetzt werden, wo \(A\) und \(B\) zwei Constanten bezeichnen, von welchen \(B\) nicht gleich Null ist. Solche correspondirende Functionen ergeben sich, wenn die obigen Integrale anstatt von 0 bis 1 von irgend einem der vier Werthe 0, 1, \(\frac{1}{x}\), \(\infty\) zu irgend einem dieser vier Werthe und zwar alle auf demselben Wege erstreckt werden.]

Dunque si possono prendere per \(P'_n\), \(Q'_n\) gli stessi integrali estesi da uno ad uno intorno di \(\frac{1}{x}\).

Gli integrali [durch welche der letzten Annahme zufolge \(P_n\), \(Q_n\), \(P'_n\), \(Q'_n\) ausgedrückt sind, ändern bei einer continuirlichen Variation des Weges der Integration zwischen den angegebenen Grenzen ihren Werth nicht] purchè il cammino d'integrazione non oltrepassi l'indice di \(\frac{1}{x}\), e possiamo disporre del cammino dell' integrazione in modo che si possa più facilmente trovare il limite verso il quale converge il valore dell' integrale col crescere di \(n\).

A questo scopo \(\frac{s(1 - s)}{1 - xs}\;\Wcdots{3}\)

\noindent [Hier bricht der Text ab. Es lassen sich aber aus einigen Handzeichnungen und Formeln die Schlüsse, deren \textls{Riemann} sich bedient hat, etwa in folgender Weise herstellen.

Man setze:]
\[
\frac{s(1 - s)}{1 - xs} = e^{f(s)}
\]
\noindent [und betrachte in der Ebene der complexen Grösse \(s\) die Curven, längs denen der Modul von \(e^{f(s)}\) einen constanten Werth hat. Für%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0443}{XXIII}{427}\WHead{R}{427}{ipergeometriche in frazione continua infinita.}}%
\Folio{R-0443}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0443}{427}}%
sehr kleine Werthe dieses Moduls umgeben diese Curven die Punkte 0 und 1 nahezu wie concentrische Kreise mit kleinen Radien. Für sehr grosse Werthe des Moduls umgeben diese Curven den Punkt \(s = \frac{1}{x}\) und den Punkt \(s = \infty\). In beiden Fällen bestehen die Curven also aus zwei getrennten Theilen. Lässt man den Modul von kleinen Werthen an wachsen, so werden die getrennten Theile, welche die Punkte 0 und 1 umgeben und demselben Werthe des Moduls entsprechen, einander immer näher rücken, bis sie nur eine Curve bilden, welche einen Doppelpunkt hat. Für diesen Doppelpunkt muss \(f'(s)\) gleich Null sein. Eine ähnliche Betrachtung findet statt, wenn man den erwähnten Modul von sehr grossen Werthen an abnehmen lässt.

Es ergeben sich folgende Gleichungen:]
\begin{gather*}
f(s) = \log(1 - s) - \log\left(\frac{1}{s} - x\right),\\
f'(s) = -\frac{1}{1 - s} + \frac{1}{\frac{1}{s} - x}\,\frac{1}{ss} = \frac{1 - 2s + xs^2}{s(1 - s)(1 - xs)}.
\end{gather*}
\noindent [Für \(f'(s) = 0\) ist also]
\begin{gather*}
1 - 2s + xs^2 = 0,\ s(1 - xs) = 1 - s,\ 1 - 2s + s^2 = (1 - x)s^2 = (1 - s)^2\\
\frac{1}{s} - 1 = \sqrt{1 - x} = 1 - xs\\
\frac{1 - s}{1 - xs} = s.
\end{gather*}
\noindent [Es werde nun mit \(\sqrt{1 - x}\) derjenige Werth der Quadratwurzel bezeichnet, dessen reeller Bestandtheil \textls{positiv} ist, wobei der Fall, dass \(x\) reell und \(\geqq 1\) ist, von der Betrachtung ausgeschlossen wird. Ferner mögen \(\sigma\), \(\sigma'\) die beiden Wurzeln der quadratischen Gleichung
\begin{gather*}
1 - 2s + xs^2 = 0,\\
\sigma = \frac{1}{1 + \sqrt{1 - x}},\quad \sigma' = \frac{1}{1 - \sqrt{1 - x}}
\end{gather*}
\noindent bezeichnen, so dass der Modul von \(\sigma\) \textls{kleiner} ist als der Modul von \(\sigma'\).

Dann ist
\[
e^{f(\sigma)} = \sigma^2 = \left(\frac{1}{1 + \sqrt{1 - x}}\right)^2,\qquad e^{f(\sigma')} = \sigma'^2 = \left(\frac{1}{1 - \sqrt{1 - x}}\right)^2.
\]

Man denke sich nun den Punkt \(s = 0\) mit dem Punkte \(s = 1\) so durch eine Linie verbunden, dass dieselbe den Punkt \(s = \sigma\) enthält und dass bei dem Fortschreiten auf dieser Linie der Modul von \(e^{f(s)}\) auf dem Wege von \(s = 0\) bis \(s = \sigma\) beständig im Zunehmen, auf dem%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0444}{XXIII}{428}\WHead{L}{428}{XXIII. Sullo svolgimento del quoziente di due serie}}%
\Folio{R-0444}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0444}{428}}%
Wege von \(s=\sigma\) bis \(s=1\) aber beständig im Abnehmen begriffen ist. Eine solche Linie kann als Integrationsweg für die von \(s=0\) bis \(s=1\) zu erstreckenden Integrale dienen, durch welche die Functionen \(P_n\), \(Q_n\) ausgedrückt werden.

Für diejenigen Integrale hingegen, welche an die Stelle der Functionen \(P'_n\), \(Q'_n\) gesetzt werden, kann ein Integrationsweg dienen, welcher vom Punkte \(s=1\) zunächst nach dem Punkte \(s=\sigma'\) führt, von dort nach dem Punkte \(s=1\) zurückführt und hierbei den Punkt \(s=\frac{1}{x}\) umschliesst. Dieser Integrationsweg kann so gewählt werden, dass der Modul von \(e^{f(s)}\) sein Maximum auf dieser Linie nur im Punkte \(s=\sigma'\) erreicht.

In den nachstehenden Figuren, zu denen sich Entwürfe von \textls{Riemann's} Hand vorgefunden haben, sind die Integrationswege durch punktirte Linien angedeutet.

\begin{center}
\setlength{\unitlength}{0.000535\linewidth}
\begin{picture}(1870,610)
\cbezier(466,285)(370,390)(120,490)(125,285)
\cbezier(466,285)(370,185)(120,85)(125,285)
\cbezier(466,285)(520,340)(602,345)(600,285)
\cbezier(466,285)(520,235)(602,230)(600,285)
\put(253,285){\line(1,0){307}}
\put(253,285){\circle*{7}}
\put(560,285){\circle*{7}}
\put(228,285){\makebox(0,0){\small\textbf{0}}}
\put(584,285){\makebox(0,0){\small\textbf{1}}}
\put(466,253){\makebox(0,0){$\sigma$}}
\cbezier(876,285)(790,370)(630,365)(632,285)
\cbezier(876,285)(790,190)(630,180)(632,285)
\qbezier(876,285)(992,400)(1005,590)
\qbezier(876,285)(985,175)(1000,8)
\put(671,283){\circle*{7}}
\put(702,283){\makebox(0,0){$\frac{\mathbf{1}}{\mathbf{x}}$}}
\put(912,285){\makebox(0,0){$\sigma'$}}
\qbezier[10](873,285)(873,350)(827,396)
\qbezier[10](827,396)(781,442)(716,442)
\qbezier[10](716,442)(651,442)(605,396)
\qbezier[10](605,396)(559,350)(559,285)
\qbezier[10](559,285)(559,220)(605,174)
\qbezier[10](605,174)(651,128)(716,128)
\qbezier[10](716,128)(781,128)(827,174)
\qbezier[10](827,174)(873,220)(873,285)
\qbezier(1150,595)(1400,595)(1468,438)
\qbezier(1468,438)(1560,520)(1740,465)
\cbezier(1468,438)(1510,340)(1520,215)(1445,215)
\cbezier(1468,438)(1400,360)(1370,215)(1445,215)
\put(1452,275){\circle*{7}}
\put(1420,265){\makebox(0,0){$\frac{\mathbf{1}}{\mathbf{x}}$}}
\put(1485,472){\makebox(0,0){$\sigma'$}}
\qbezier[14](1555,132)(1600,210)(1590,300)
\qbezier[14](1590,300)(1580,420)(1468,438)
\qbezier[16](1468,438)(1310,440)(1305,300)
\qbezier[16](1305,300)(1300,170)(1440,140)
\qbezier[10](1440,140)(1500,130)(1555,132)
\cbezier(1412,68)(1330,160)(1120,310)(1118,130)
\cbezier(1412,68)(1330,0)(1120,-40)(1118,130)
\cbezier(1412,68)(1480,150)(1640,310)(1645,131)
\cbezier(1412,68)(1480,0)(1650,-10)(1645,131)
\put(1238,128){\circle*{7}}
\put(1555,132){\circle*{7}}
\put(1238,98){\makebox(0,0){\small\textbf{0}}}
\put(1558,101){\makebox(0,0){\small\textbf{1}}}
\put(1412,32){\makebox(0,0){$\sigma$}}
\qbezier[12](1238,128)(1290,60)(1412,68)
\qbezier[12](1412,68)(1520,75)(1555,132)
\end{picture}
\end{center}

Es handelt sich nun darum, einen Ausdruck zu finden, welcher den Werth des Integrals
\[
\int\limits_0^1 s^{a+n}\,(1-s)^{b+n}\,(1-xs)^{c-n}\,ds
\]
\noindent für unendlich grosse Werthe von \(n\) asymptotisch darstellt.

Man setze
\[
s^a(1-s)^b\,(1-xs)^c=\varphi\,(s)\,,
\]
\noindent so ist zu berechnen \(\int\limits_0^1 e^{nf(s)}\,\varphi\,(s)\,ds\) für \(n=\infty\).

Diejenigen Theile des Integrationsweges, welche nicht in der Nähe des singulären Werthes \(s=\sigma\) liegen, ergeben zu dem Werthe des Integrales einen Beitrag, welcher für unendlich grosse Werthe von \(n\) nicht allein unendlich klein wird, sondern auch --- weil der reelle Bestandtheil von \(n\,(f(\sigma)-f(s))\) unter den angegebenen Voraussetzungen über jedes Maass hinaus wächst --- unendlich klein wird im Verhältniss%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0445}{XXIII}{429}\WHead{R}{429}{ipergeometriche in frazione continua infinita.}}%
\Folio{R-0445}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0445}{429}}%
zu dem Theile des Integrals, welches sich auf einen in der Nähe des Werthes \(s=\sigma\) liegenden Theil des Integrationsweges bezieht. Aus diesem Grunde genügt es zur Auffindung eines für \(\lim n=\infty\) geltenden asymptotischen Ausdruckes für das erwähnte Integral, die Summation auf einen in der Nähe des Werthes \(s=\sigma\) liegenden Theil des Integrationsweges zu beschränken. Man setze daher, mit \(h\) eine Grösse bezeichnend, deren Modul nur kleine Werthe annehmen soll:]
\begin{gather*}
s=\sigma+h\\
f(s)=f(\sigma)+\tfrac{1}{2}f''(\sigma)\,h^2+(h^3)\\
nf(s)=nf(\sigma)+n\,\frac{f''(\sigma)}{2}\,h^2+n\,(h^3)\\
-n\,\frac{f''(\sigma)}{2}\,h^2=z^2\\
dh=\frac{dz}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\\
e^{nf(s)}=e^{nf(\sigma)}\,e^{-z^2+\left(\frac{z^3}{\sqrt{n}}\right)}\\
e^{nf(s)}\,\varphi\,(s)\,ds=e^{nf(\sigma)}\,\varphi\left(\sigma+\frac{z}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\right)e^{-z^2}\,\frac{dz}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\,.
\end{gather*}
\noindent [Wird nun der in der Nähe des Punktes \(s=\sigma\) liegende Theil des Integrationsweges geradlinig angenommen und zwar so, dass der von den beiden Tangenten der Curve
\[
\mathrm{mod}\,e^{f(s)}=\mathrm{mod}\,e^{f(\sigma)}
\]
\noindent im Punkte \(s=\sigma\) gebildete rechte Winkel durch denselben halbirt wird, so convergiren für \(\lim n=\infty\) die Grenzen der auf die Variable \(z\) sich beziehenden Integration beziehlich gegen die Werthe \(-\infty\) und \(+\infty\), und es ist daher der Beitrag, den die in der Nähe des Werthes \(s=\sigma\) liegenden Elemente des betrachteten Integrales für sehr grosse Werthe von \(n\) zu dem Werthe des Integrals ergeben, asymptotisch gleich
\[
\frac{e^{nf(\sigma)}\,\varphi\,(\sigma)}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\int\limits_{-\infty}^{+\infty}e^{-z^2}\,dz=\sqrt{\frac{\pi}{-\frac{f''(\sigma)}{2}}}\,\frac{e^{nf(\sigma)}}{\sqrt{n}}\,\varphi\,(\sigma)\,.
\]
\noindent Nun ist
\begin{gather*}
e^{nf(\sigma)}=\sigma^{2n}=\left(\frac{1}{1+\sqrt{1-x}}\right)^{2n}\\
-\frac{f''(\sigma)}{2}=\frac{1}{\sigma\,(1-\sigma)}=\frac{1}{\sigma^2\sqrt{1-x}}\\
\varphi\,(\sigma)=\sigma^{a+b}\,(1-x)^{\frac{b+c}{2}}\,.
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{italian}%
\PrintInfo{\WPage{R}{0446}{XXIII}{430}\WHead{L}{430}{XXIII. Sullo svolgimento del quoziente di due serie etc.}}%
\Folio{R-0446}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0446}{430}}%
\noindent Es ist demnach der asymptotische Werth von \(\int\limits_0^1 e^{nf(s)}\,\varphi\,(s)\,ds\) gleich
\[
\frac{\sqrt{\pi}}{\sqrt{n}}\left(\frac{1}{1+\sqrt{1-x}}\right)^{2n+a+b+1}(1-x)^{\frac{b+c}{2}+\frac{1}{4}}\,.
\]
\noindent Durch analoge Schlüsse wird der asymptotische Werth von \(\int\limits_1^1 e^{nf(s)}\,\varphi\,(s)\,ds\) als
\[
\frac{\sqrt{\pi}}{\sqrt{n}}\left(\frac{1}{1-\sqrt{1-x}}\right)^{2n+a+b+1}(1-x)^{\frac{b+c}{2}+\frac{1}{4}}
\]
\noindent gefunden.

Unter den angegebenen Voraussetzungen ergiebt sich also für den Quotienten \(P_n:P'_n\) der asymptotische Werth:]
\[
\left(\frac{1-\sqrt{1-x}}{1+\sqrt{1-x}}\right)^{2n+a+b+1}.
\]
\noindent [Für alle Werthe von \(x\), mit Ausnahme derjenigen, welche reell und grösser als 1 sind, sowie mit Ausnahme des Werthes \(x=1\), convergirt daher der Quotient \(P_n:P'_n\) mit unendlich zunehmendem \(n\) gegen Null.

Dasselbe gilt, wenn \(a\) in \(a+1\) verwandelt wird, von dem Quotienten \(Q_n:Q'_n\).

Hiermit ist bewiesen, dass die Näherungswerthe des Kettenbruches von der in I. angegebenen Form, in welchen der Quotient
\[
\frac{P^{\alpha}\left(\begin{smallmatrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{smallmatrix}\;x\right)}{P^{\alpha}\left(\begin{smallmatrix}\alpha & \beta+1 & \gamma\\ \alpha'-1 & \beta' & \gamma'\end{smallmatrix}\;x\right)}
\]
\noindent entwickelt werden kann, für alle Werthe von \(x\), welche nicht reell und \(\geqq 1\) sind, mit wachsendem Index gegen den Werth dieses Quotienten convergiren.]

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0447,level=1]{XXIV. The potential of a ring}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0447}{XXIV}{431}\WHead{N}{}{}}%
\Folio{R-0447}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0447}{431}}%
\begin{center}
XXIV.

\medskip
Ueber das Potential eines Ringes.
\end{center}

Um die Wirkung eines beliebigen Körpers, dessen Theile eine Anziehung oder Abstossung umgekehrt proportional dem Quadrate der Entfernung ausüben, für jeden Punkt ausserhalb dieses Körpers zu bestimmen, hat man bekanntlich eine Function \(V\) der rechtwinkligen Coordinaten \(x\), \(y\), \(z\) dieses Punktes zu suchen, welche den Namen des Potentials oder der Potentialfunction der wirkenden Massen führt und deren Differentialquotienten \(\frac{\partial V}{\partial x}\), \(\frac{\partial V}{\partial y}\), \(\frac{\partial V}{\partial z}\) den Componenten der beschleunigenden Kraft im Punkte \(x\), \(y\), \(z\) gleich oder entgegengesetzt sind, je nachdem die Masseneinheit eine gleiche um die Längeneinheit entfernte Masse mit der Einheit der Kraft anzieht oder abstösst. Zur Bestimmung dieser Function, welche der Bedingung
\[
\frac{\partial^2 V}{\partial x^2}+\frac{\partial^2 V}{\partial y^2}+\frac{\partial^2 V}{\partial z^2}=0 \tag*{(1)}
\]
genügen muss, ist es hinreichend, wenn in jedem Punkte der Oberfläche des Körpers noch eine Bedingung gegeben ist, und es bietet sich die Aufgabe häufig in der Form dar, dass nicht die Vertheilung der Massen im Körper, sondern gewisse Bedingungen, denen ihre Wirkung in der Oberfläche genügen soll, gegeben sind, z. B. dass \(V\) einer willkürlich gegebenen Function gleich werden soll, also in jedem Punkte der Oberfläche die ihr parallele Componente gegeben ist, oder dass in jedem Punkte in Einer gegebenen Richtung die Componente einen gegebenen Werth erhalten soll. Das Verfahren, um diese Aufgabe zu lösen, besteht bekanntlich darin, dass man aus particularen Lösungen der Differentialgleichung (1)
\[
Q_1,\ Q_2,\ \Wdots{3},\ Q_n,\ \Wdots{3}
\]
einen allgemeinen Ausdruck
\[
a_1 Q_1+a_2 Q_2+\Wcdots{3}+a_n Q_n+\Wcdots{3}=R
\]
mit den willkürlichen Constanten \(a_1\), \(a_2\), \(\Wdots{3}\), \(a_n\), \(\Wdots{3}\) zusammensetzt, welcher ebenfalls der Differentialgleichung (1) genügt, und dann diese%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0448}{XXIV}{432}\WHead{L}{432}{XXIV. Ueber das Potential eines Ringes.}}%
\Folio{R-0448}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0448}{432}}%
Constanten so bestimmt, dass die Grenzbedingungen erfüllt werden. Die Ausdrücke \(R\) convergiren im Allgemeinen nur für gewisse Werthe der Coordinaten \(x\), \(y\), \(z\), so dass für jeden bestimmten Ausdruck der ganze unendliche Raum durch eine Fläche \(s\) in zwei Theile zerfällt, in deren einem dieser Ausdruck convergirt, während er in dem andern, allgemein zu reden, (d. h. von einzelnen Punkten und Linien abgesehen) divergirt. So z. B. wird der Ausdruck
\[
\sum a_n e^{z\sqrt{\alpha_n^2+\beta_n^2}}\cos\alpha_n x\cos\beta_n y
\]
für eine bestimmte auf der \(z\)-Axe senkrechte Ebene zu convergiren aufhören. Führt man statt \(x\), \(y\), \(z\) Polarcoordinaten ein und entwickelt \(V\) nach Potenzen des Radiusvectors, wo dann bekanntlich die Coefficienten der \(n\)ten Potenz sich aus den Kugelfunctionen \(n\)ter Ordnung, multiplicirt mit willkürlichen Constanten, zusammensetzen, so erhält man eine Reihe, welche für eine bestimmte Kugelfläche, die den Pol zum Mittelpunkt hat, zu convergiren aufhört. Es ist nun beachtenswerth, dass einer bestimmten Form der Entwicklung \(R\) schon eine bestimmte Schaar von Grenzflächen der Convergenz entspricht (im ersteren Falle eine Schaar paralleler Ebenen, im zweiten eine Schaar concentrischer Kugelflächen), während es von den Werthen der Coefficienten abhängt, für welche Fläche dieser Schaar die Divergenz eintritt.

Offenbar muss nun der Ausdruck \(R\) für das ganze Gebiet, wo die Function \(V\) bestimmt werden soll, convergiren, weil man nur dann diesen Ausdruck in die Grenzbedingungen einsetzen kann, um die willkürlichen Constanten in ihm zu bestimmen. Andererseits aber lässt sich leicht zeigen, dass ein Ausdruck, welcher der Differentialgleichung (1) genügt, nur da, wo er zu convergiren aufhört, eine willkürlich gegebene Function darstellen kann. Folglich muss die Form des Ausdrucks \(R\) so bestimmt werden, dass die Oberfläche des Körpers eine der ihm angehörenden Grenzflächen der Convergenz ist.

Es soll zunächst für einen Ring mit kreisförmigem Querschnitte diese Aufgabe gelöst werden, was für manche physikalische Untersuchungen nicht unerwünscht sein dürfte.

\begin{center}
1.
\end{center}

Legt man die \(z\)-Axe in die Axe des Ringes und den Anfangspunkt der Coordinaten in den Mittelpunkt des Ringes, so erhält die Gleichung der Ringoberfläche die Form
\[
(\sqrt{x^2+y^2}\pm a)^2+z^2=c^2.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0449}{XXIV}{433}\WHead{R}{433}{XXIV. Ueber das Potential eines Ringes.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{28}}%
\Folio{R-0449}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0449}{433}}%
Ich suche zunächst statt \(x\), \(y\), \(z\) solche Variabeln einzuführen, dass eine derselben in der Oberfläche des Ringes einen constanten Werth erhält und zugleich die Differentialgleichung (1) eine möglichst einfache Form behält.

Führt man in der \((x, y)\)-Ebene Polarcoordinaten ein, indem man
\[
x=r\cos\varphi,\quad y=r\sin\varphi
\]
setzt, so wird die Differentialgleichung (1)
\[
\frac{\partial^2 V}{\partial r^2}+\frac{\partial V}{r\partial r}+\frac{\partial^2 V}{rr\partial\varphi^2}+\frac{\partial^2 V}{\partial z^2}=0, \tag*{(I)}
\]
die Grenzgleichung von \(\varphi\) unabhängig, nämlich
\[
(r+a)^2+z^2=c^2
\]
und
\[
(r-a)^2+z^2=c^2,
\]
also in der \((r, z)\)-Ebene die Grenze durch zwei mit dem Radius \(c\) um die Punkte \((-a, 0)\) und \((a, 0)\) beschriebenen Kreise gebildet.

Ich führe nun statt \(r\) und \(z\) zwei neue Veränderliche \(\varrho\) und \(\psi\) ein, indem ich für \(r+zi\) eine Function einer complexen Grösse \(\varrho e^{\psi i}\) setze,
\[
r+zi=f(\varrho e^{\psi i}),
\]
und die Grösse \(\varrho e^{\psi i}\) als Function von \(r+zi\) so bestimme, dass ihr Modul \(\varrho\) in jedem der beiden Grenzkreise einen constanten Werth erhält und sie ausserhalb der beiden Kreise allenthalben stetig und endlich bleibt.

Diesen Bedingungen wird genügt, wenn man
\[
r+zi=\frac{\beta+\gamma\varrho e^{\psi i}}{1+\varrho e^{\psi i}}
\]
und
\[
\beta=-\gamma=\sqrt{aa-cc}
\]
setzt; denn es wird dann
\[
a+r+zi=\frac{(a+\beta)+(a+\gamma)\varrho e^{\psi i}}{1+\varrho\varepsilon^{\psi i}}\Sic{103}
\]
\[
(a+r+zi)(a+r-zi)=\frac{\dfrac{a+\beta}{(a+\gamma)\varrho}+e^{\psi i}}{1+\varrho e^{\psi i}}\;\frac{\dfrac{a+\beta}{(a+\gamma)\varrho}+e^{-\psi i}}{1+\varrho e^{-\psi i}}\,(a+\gamma)^2\varrho^2.
\]
Diese Grösse wird von \(\psi\) unabhängig, wenn
\[
\frac{a+\beta}{(a+\gamma)\varrho}=\varrho,
\]
und zwar
\[
=(a+\gamma)^2\varrho^2=(a+\beta)(a+\gamma).
\]
Ebenso wird die Grösse
\[
(-a+r+zi)(-a+r-zi)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0450}{XXIV}{434}\WHead{L}{434}{XXIV. Ueber das Potential eines Ringes.}}%
\Folio{R-0450}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0450}{434}}%
\noindent von \(\psi\) unabhängig und zwar
\[
=(-a+\beta)(-a+\gamma),
\]
\noindent wenn
\[
\varrho\varrho=\frac{-a+\beta}{-a+\gamma}.
\]
\noindent Es entsprechen also den Werthen
\[
\varrho\varrho=\frac{a+\beta}{a+\gamma},\quad \varrho\varrho=\frac{-a+\beta}{-a+\gamma}
\]
\noindent zwei um die Punkte \((-a,\ 0)\), \((a,\ 0)\) mit den Radien
\[
\sqrt{(a+\beta)(a+\gamma)},\quad \sqrt{(-a+\beta)(-a+\gamma)}
\]
\noindent beschriebene Kreise. Sollen beide Radien \(=c\) werden, so muss
\[
(a+\beta)(a+\gamma)-(-a+\beta)(-a+\gamma)=2a(\beta+\gamma)=0,
\]
\noindent also \(\gamma=-\beta\), \(aa-\beta\beta=cc\), also \(\beta=\sqrt{aa-cc}\) sein.

\begin{center}
2.
\end{center}

Die Umformung der Differentialgleichung (1) kann dadurch erleichtert werden, dass man \(V=r^{\mu}U\) setzt, wodurch
\begin{align*}
\frac{\partial^2 V}{\partial r^2}+\frac{\partial V}{r\partial r}&=r^{\mu}\frac{\partial^2 U}{\partial r^2}+2\mu r^{\mu-1}\frac{\partial U}{\partial r}+\mu(\mu-1)r^{\mu-2}U\\
&\qquad+r^{\mu-1}\frac{\partial U}{\partial r}+\mu r^{\mu-2}U\\
&=r^{\mu}\frac{\partial^2 U}{\partial r^2}+(2\mu+1)r^{\mu-1}\frac{\partial U}{\partial r}+\mu\mu r^{\mu-2}U,
\end{align*}
\noindent und \(\mu\) so annimmt, dass das zweite Glied wegfällt, also \(\mu=-\frac{1}{2}\). Die Differentialgleichung (I) wird dann
\[
rr\left(\frac{\partial^2 U}{\partial r^2}+\frac{\partial^2 U}{\partial z^2}\right)+\frac{\partial^2 U}{\partial\varphi^2}+\tfrac{1}{4}U=0.
\]

Bezeichnet man nun der Kürze wegen die complexen Grössen \(r+zi\) durch \(y\) und \(\varrho e^{\psi i}\) durch \(\eta\) und die conjugirten Grössen durch \(y'\) und \(\eta'\), so erhält man
\begin{gather*}
r=\frac{y+y'}{2},\quad zi=\frac{y-y'}{2},\\
\frac{\partial U}{\partial y}=\tfrac{1}{2}\left(\frac{\partial U}{\partial r}-\frac{\partial U}{\partial z}\,i\right),\quad \frac{\partial^2 U}{\partial y\,\partial y'}=\tfrac{1}{4}\left(\frac{\partial^2 U}{\partial r^2}+\frac{\partial^2 U}{\partial z^2}\right),
\end{gather*}
\noindent folglich
\[
rr\left(\frac{\partial^2 U}{\partial r^2}+\frac{\partial^2 U}{\partial z^2}\right)=(y+y')^2\frac{\partial^2 U}{\partial y\,\partial y'};
\]
\noindent ferner
\begin{gather*}
y=\beta\frac{1-\eta}{1+\eta},\quad y'=\beta\frac{1-\eta'}{1+\eta'},\quad y+y'=2\beta\frac{1-\eta\eta'}{(1+\eta)(1+\eta')},\\
y=\beta\left(-1+\frac{2}{1+\eta}\right),\quad dy=-2\beta\frac{d\eta}{(1+\eta)^2},\quad dy'=-2\beta\frac{d\eta'}{(1+\eta')^2},
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0451}{XXIV}{435}\WHead{R}{435}{XXIV. Ueber das Potential eines Ringes.}\WSig{}{28*}}%
\Folio{R-0451}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0451}{435}}%
\[
(y+y')^2\frac{\partial^2 U}{\partial y\,\partial y'}=(1-\eta\eta')^2\frac{\partial^2 U}{\partial\eta\,\partial\eta'}=\frac{(1-\eta\eta')^2}{\eta\eta'}\,\frac{\partial^2 U}{\partial\log\eta\,\partial\log\eta'},
\]
\noindent oder (da \(\eta\eta'=\varrho^2\), \(\log\eta=\log\varrho+\psi i\), \(\log\eta'=\log\varrho-\psi i\))
\[
=\frac{(1-\varrho^2)^2}{\varrho^2}\,\tfrac{1}{4}\left(\frac{\partial^2 U}{\partial\log\varrho^2}+\frac{\partial^2 U}{\partial\psi^2}\right).
\]
\noindent Die partielle Differentialgleichung wird also
\[
\left(\frac{\varrho-\frac{1}{\varrho}}{2}\right)^2\left(\frac{\partial^2 U}{\partial\log\varrho^2}+\frac{\partial^2 U}{\partial\psi^2}\right)+\frac{\partial^2 U}{\partial\varphi^2}+\tfrac{1}{4}U=0.
\]

\begin{center}
3.
\end{center}

Es ist jetzt leicht, \(U\) in eine Reihe von particularen Integralen dieser Differentialgleichung zu entwickeln, welche gleichzeitig für alle Werthe von \(\varphi\) und \(\psi\) convergirt oder divergirt. Zu dem Ende hat man nur diesen particularen Integralen die Form zu geben
\[
\genfrac{}{}{0pt}{1}{\cos}{\sin}m\psi\genfrac{}{}{0pt}{1}{\cos}{\sin}n\varphi,
\]
\noindent multiplicirt in eine Function \(P\) von \(\varrho\), welche der Differentialgleichung
\[
\left(\frac{\varrho-\frac{1}{\varrho}}{2}\right)^2\left(\frac{d^2P}{d\log\varrho^2}-mmP\right)-(nn-\tfrac{1}{4})P=0\tag*{(II)}
\]
\noindent genügt. Die Bestimmung der willkürlichen Constanten ergiebt sich dann durch die \textls{Fourier}'sche Reihe.

Setzt man
\[
\frac{\varrho-\frac{1}{\varrho}}{2}=t,
\]
\noindent so wird
\begin{gather*}
\frac{dP}{d\log\varrho}=\frac{dP}{dt}\,\frac{\varrho+\frac{1}{\varrho}}{2},\\
\frac{d^2P}{d\log\varrho^2}=\left(\frac{\varrho+\frac{1}{\varrho}}{2}\right)^2\frac{d^2P}{dt^2}+\frac{\varrho-\frac{1}{\varrho}}{2}\,\frac{dP}{dt}=(tt+1)\frac{d^2P}{dt^2}+t\frac{dP}{dt},
\end{gather*}
\noindent und die Differentialgleichung (II) geht über in
\[
tt(tt+1)\frac{d^2P}{dt^2}+t^3\frac{dP}{dt}-(mm\,tt+nn-\tfrac{1}{4})P=0.
\]

Diese Differentialgleichung enthält nur Glieder von zwei verschiedenen Dimensionen in Bezug auf \(t\) und lässt sich folglich nach dem seit \textls{Euler} bekannten Verfahren durch hypergeometrische Reihen integriren. Die Lösung lässt sich auf sehr mannigfaltige Art durch andere hypergeometrische Reihen ausdrücken, nämlich durch solche,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0452}{XXIV}{436}\WHead{L}{436}{XXIV. Ueber das Potential eines Ringes.}}%
\Folio{R-0452}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0452}{436}}%
deren viertes Element den Werth oder den reciproken Werth folgender neun Grössen hat,
\begin{gather*}
-\left(\frac{\varrho+\frac{1}{\varrho}}{2}\right)^2\Sic{104},\ \left(\frac{\varrho+\frac{1}{\varrho}}{2}\right)^2,\ \left(\frac{1-\varrho\varrho}{1+\varrho\varrho}\right)^2;\quad \varrho\varrho,\ 1-\varrho\varrho,\ 1-\frac{1}{\varrho\varrho};\\
\left(\frac{1-\varrho}{1+\varrho}\right)^2,\quad -\frac{(1-\varrho)^2}{4\varrho},\quad \frac{(1+\varrho)^2}{4\varrho},
\end{gather*}
\noindent und zwar giebt es nach jeder dieser achtzehn Grössen vier verschiedene Entwicklungen, welche der Differentialgleichung genügen, von denen indess je zwei dieselbe particulare Lösung darstellen. Im Allgemeinen wird man nach der kleinsten dieser Grössen entwickeln. Entwickelt man nach einer solchen, welche für \(\varrho=1\) verschwindet, so zeigt sich, dass von den beiden particularen Lösungen die eine für \(\varrho=1\) unendlich wird. Da \(V\) endlich bleiben soll, so muss in dem Werth von \(P\) der Coefficient dieser particularen Lösung verschwinden und \(P\) der für \(\varrho=1\) endlich bleibenden proportional sein. Von den verschiedenen Ausdrücken derselben will ich Einen anzuführen mich begnügen und durch \(P^{n,m}\) bezeichnen, nämlich
\[
P^{n,m}=(1-\varrho\varrho)^{n+\frac{1}{2}}\varrho^{\pm m}F(n\pm m+\tfrac{1}{2},\ n+\tfrac{1}{2},\ 2n+1,\ 1-\varrho\varrho).
\]
\noindent Da sich in den Werthen der \(P^{n,m}\) die ersten drei Elemente der hypergeometrischen Reihen nur durch ganze Zahlen unterscheiden, so lassen sich alle \(P^{n,m}\) linear in zwei derselben \(P^{0,0}\), \(P^{0,1}\) ausdrücken (Comm. Gott. rec. Vol. II\WMark{*)}\PrintNote{R-0452-1}{436}{\WMark{*)}\, \textls{Gauss}' Werke Bd. III. S. 131.\hfill W.},) welche ganze elliptische Integrale erster und zweiter Gattung sind\WMark{**)}\PrintNote{R-0452-2}{436}{\WMark{**)}\, Sämmtliche \(P^{n,m}\) lassen sich durch ganze elliptische Integrale im weitern Sinne ausdrücken.} und vielleicht am bequemsten nach dem Princip des arithmetisch-geometrischen Mittels, d. h. durch wiederholte Transformationen zweiter Ordnung, gefunden werden.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0453,level=1]{XXV. The propagation of heat in an ellipsoid}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0453}{XXV}{437}\WHead{N}{}{}}%
\Folio{R-0453}{Works\enspace / \enspace XXV}{rie-rest}{\PrintNumber{R-0453}{437}}%
\begin{center}
{\Large XXV.}\\[1.5ex]
{\large Verbreitung der Wärme im Ellipsoid.}
\end{center}

Bei dem Problem der Wärmebewegung in einem homogenen isotropen Körper handelt es sich nach der Theorie von \textls{Fourier} um die Integration der partiellen Differentialgleichung
\[
\frac{\partial u}{\partial t} = a^2\Bigl(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\Bigr), \tag*{(1)}
\]
worin \(a^2\) eine positive Constante ist (das Verhältniss der Leitungsfähigkeit zu dem Product aus der Dichtigkeit und der specifischen Wärme). Es ist die Function \(u\) so zu bestimmen, dass sie im Innern eines gegebenen Körpers der Differentialgleichung (1) genügt, dass sie für \(t = 0\) stetig in eine gegebene Function der Coordinaten (den Anfangszustand) übergeht, und dass sie ausserdem an der Oberfläche noch einer Bedingung genügt, z.\,B. in eine gegebene Function übergeht.

Handelt es sich um einen von einem Ellipsoid mit den Halbaxen \(\sqrt{\alpha}\), \(\sqrt{\beta}\), \(\sqrt{\gamma}\) begrenzten Körper, so kann man elliptische Coordinate\Sic{105} einführen, indem man unter \(\lambda\), \(\mu\), \(\nu\) die drei Wurzeln der cubischen Gleichung
\[
\frac{x^2}{\alpha-\lambda} + \frac{y^2}{\beta-\lambda} + \frac{z^2}{\gamma-\lambda} - 1 \equiv f(\lambda) = 0 \tag*{(2)}
\]
versteht, mit der Grenzbestimmung
\[
-\infty < \lambda < \gamma < \mu < \beta < \nu < \alpha,
\]
so dass an der Oberfläche des gegebenen Ellipsoids \(\lambda = 0\) ist.

Die Transformation der Gleichung (1) wird am leichtesten nach der Methode von \textls{Jacobi} ausgeführt. Man erhält durch Differentiation von (2)
\[
\begin{aligned}
 \frac{2x}{\alpha-\lambda}+f'(\lambda)\,\frac{\partial\lambda}{\partial x}&=0\\
 \frac{2y}{\beta-\lambda}+f'(\lambda)\,\frac{\partial\lambda}{\partial y}&=0\\
 \frac{2z}{\gamma-\lambda}+f'(\lambda)\,\frac{\partial\lambda}{\partial z}&=0
\end{aligned} \tag*{(3)}
\]
\[
 f'(\lambda)=\frac{x^2}{(\alpha-\lambda)^2}+\frac{y^2}{(\beta-\lambda)^2}+\frac{z^2}{(\gamma-\lambda)^2}
 =\frac{(\lambda-\mu)(\lambda-\nu)}{\theta(\lambda)}, \tag*{(4)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0454}{XXV}{438}\WHead{L}{438}{XXV. Verbreitung der Wärme im Ellipsoid.}}%
\Folio{R-0454}{Works\enspace / \enspace XXV}{rie-rest}{\PrintNumber{R-0454}{438}}%
\noindent wenn zur Abkürzung
\[
(\alpha-\lambda)(\beta-\lambda)(\gamma-\lambda) = \theta(\lambda) \tag*{(5)}
\]
gesetzt ist. Ferner aus (3) und (4)
\[
\Bigl(\frac{\partial\lambda}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial\lambda}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial\lambda}{\partial z}\Bigr)^2 = \frac{4}{f'(\lambda)}. \tag*{(6)}
\]
Darnach erhält man für das Volumelement \(d\tau\) in den neuen Coordinaten den Ausdruck
\[
d\tau = \frac{1}{8}\sqrt{f'(\lambda)\,f'(\mu)\,f'(\nu)}\;d\lambda\,d\mu\,d\nu,
\]
und die Umformung des über einen beliebigen Raum erstreckten Integrals
\begin{gather*}
\int\int\int\Bigl(\Bigl(\frac{\partial u}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial u}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial u}{\partial z}\Bigr)^2\Bigr)\,dx\,dy\,dz\\
=\int\int\int\Bigl(\Bigl(\frac{\partial u}{\partial\lambda}\Bigr)^2\frac{1}{f'(\lambda)} + \Bigl(\frac{\partial u}{\partial\mu}\Bigr)^2\frac{1}{f'(\mu)} + \Bigl(\frac{\partial u}{\partial\nu}\Bigr)^2\frac{1}{f'(\nu)}\Bigr)\frac{1}{2}\sqrt{f'(\lambda)\,f'(\mu)\,f'(\nu)}\,d\lambda\,d\mu\,d\nu.
\end{gather*}
Indem man von diesem Integral in beiden Formen die erste Variation bildet, erhält man die gesuchte Umformung
\begin{gather*}
\Bigl(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\Bigr)\frac{1}{4}\sqrt{f'(\lambda)\,f'(\mu)\,f'(\nu)}\\
= \frac{\partial}{\partial\lambda}\sqrt{\frac{f'(\mu)\,f'(\nu)}{f'(\lambda)}}\,\frac{\partial u}{\partial\lambda} + \frac{\partial}{\partial\mu}\sqrt{\frac{f'(\nu)\,f'(\lambda)}{f'(\mu)}}\,\frac{\partial u}{\partial\mu} + \frac{\partial}{\partial\nu}\sqrt{\frac{f'(\lambda)\,f'(\mu)}{f'(\nu)}}\,\frac{\partial\mu}{\partial\nu}\Sic{106},
\end{gather*}
und durch Einführung der Bezeichnung (4), (5) geht die Differentialgleichung (1) in folgende über
\begin{gather*}
-(\mu-\nu)(\nu-\lambda)(\lambda-\mu)\,\frac{\partial u}{\partial t} \tag*{(7)}\\
= 4a^2\biggl\{(\mu-\nu)\sqrt{\theta(\lambda)}\,\frac{\partial\sqrt{\theta(\lambda)}\,\frac{\partial u}{\partial\lambda}}{\partial\lambda} + (\nu-\lambda)\sqrt{\theta(\mu)}\,\frac{\partial\sqrt{\theta(\mu)}\,\frac{\partial u}{\partial\mu}}{\partial\mu}\\
+ (\lambda-\mu)\sqrt{\theta(\nu)}\,\frac{\partial\sqrt{\theta(\nu)}\,\frac{\partial u}{\partial\nu}}{\partial\nu}\biggr\}.
\end{gather*}
Um particulare Lösungen dieser Gleichung aufzusuchen, setze man
\[
u = e^{-4a^2g^2t}\,u_\lambda\,u_\mu\,u_\nu, \tag*{(8)}
\]
worin \(g\) eine willkürliche Constante ist, und nehme \(u_\lambda\) nur von \(\lambda\), \(u_\mu\) nur von \(\mu\) und \(u_\nu\) nur von \(\nu\) abhängig an. So ergiebt sich, wenn
\[
U_\lambda = \frac{\sqrt{\theta(\lambda)}}{u_\lambda}\,\frac{d\sqrt{\theta(\lambda)}\,\frac{du_\lambda}{d\lambda}}{d\lambda} \tag*{(9)}
\]
gesetzt wird, so dass \(U_\lambda\) nur von \(\lambda\) abhängig ist, und \(U_\mu\), \(U_\nu\) die entsprechende Bedeutung haben
\[
g^2(\mu-\nu)(\nu-\lambda)(\lambda-\mu) = (\mu-\nu)\,U_\lambda + (\nu-\lambda)\,U_\mu + (\lambda-\mu)\,U_\nu. \tag*{(10)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0455}{XXV}{439}\WHead{R}{439}{XXV. Verbreitung der Wärme im Ellipsoid.}}%
\Folio{R-0455}{Works\enspace / \enspace XXV}{rie-rest}{\PrintNumber{R-0455}{439}}%
\noindent Wenn man diese Gleichung zweimal nach \(\lambda\) differentiirt, so folgt
\[
-2g^2 = \frac{d^2U_\lambda}{d\lambda^2}
\]
oder
\[
U_\lambda = -g^2\lambda^2 - h\lambda - k
\]
und ebenso
\begin{align*}
U_\nu &= -g^2\nu^2 - h\nu - k\\
U_\mu &= -g^2\mu^2 - h\mu - k,
\end{align*}
wenn \(h\) und \(k\) willkürliche Constanten sind, die, damit (10) erfüllt sei, in allen drei Formeln die gleichen sein müssen. Es ergiebt sich also aus (9) für \(u_\lambda\) eine lineare Differentialgleichung zweiter Ordnung
\[
\sqrt{\theta(\lambda)}\,\frac{d\sqrt{\theta(\lambda)}\,\frac{du}{d\lambda}}{d\lambda} + (g^2\lambda^2 + h\lambda + k)\,u = 0
\]
oder in rationaler Form
\[
\theta(\lambda)\,\frac{d^2u}{d\lambda^2} + \frac{1}{2}\,\theta'(\lambda)\,\frac{du}{d\lambda} + (g^2\lambda^2 + h\lambda + k)\,u = 0 \tag*{(11)}
\]
und die gleiche Differentialgleichung ergiebt sich auch für \(u_\mu\), \(u_\nu\), nur dass die Variable \(\lambda\) durch \(\mu\) oder \(\nu\) zu ersetzen ist.\,\WMark{*)}\PrintNote{R-0455-1}{439}{\WMark{*)}\, Dieser Untersuchung liegt ein Blatt aus Riemann's Nachlass zu Grunde, das die Zeitbestimmung Ostern bis Pfingsten 1856 trägt. Die Differentialgleichung (11), auf die hier das Problem zurückgeführt ist, geht in die sogenannte Lamé'sche über, wenn \(g = 0\) gesetzt wird. Wir haben hier ein Beispiel einer Differentialgleichung, deren Integral in dem singulären Punkt \(\lambda = \infty\) sich, um uns eines neuerdings gebräuchlichen Ausdrucks zu bedienen, nicht regulär verhält. \hfill W.}
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0456,level=1]{XXVI. Electricity on cylinders and conformal mapping}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0456}{XXVI}{440}\WHead{N}{}{}}%
\Folio{R-0456}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0456}{440}}%
\begin{center}
{\Large XXVI.}

\medskip
{\large Gleichgewicht der Electricität auf Cylindern mit kreisförmigem\\ Querschnitt und parallelen Axen.}

\medskip
{\large Conforme Abbildung von durch Kreise begrenzten Figuren.\WMark{*)}\PrintNote{R-0456-1}{440}{\WMark{*)}\, Von dieser und den folgenden Abhandlungen liegen ausgeführte Manuscripte von \textls{Riemann} nicht vor. Sie sind aus Blättern zusammengestellt, welche ausser wenigen Andeutungen nur Formeln enthalten.\par Der zweite Theil der Ueberschrift bezeichnet wohl besser die allgemeine Bedeutung des Fragmentes, als die in der ersten Auflage allein genannte specielle Anwendung.\hfill W.}}
\end{center}

Das Problem, die Vertheilung der statischen Electricität oder der Temperatur im stationären Zustand in unendlichen cylindrischen Leitern mit parallelen Erzeugenden zu bestimmen, vorausgesetzt, dass im ersteren Fall die vertheilenden Kräfte, im letzteren die Temperaturen der Oberflächen constant sind längs geraden Linien, die zu den Erzeugenden parallel sind, ist gelöst, sobald eine Lösung der folgenden mathematischen Aufgabe gefunden ist:

In einer ebenen, zusammenhängenden, einfach ausgebreiteten, aber von beliebigen Curven begrenzten Fläche \(S\) eine Function \(u\) der rechtwinkligen Coordinaten \(x\), \(y\) so zu bestimmen, dass sie im Innern der Fläche \(S\) der Differentialgleichung genügt:
\[
\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0
\]
und an den Grenzen beliebige vorgeschriebene Werthe annimmt.

Diese Aufgabe lässt sich zunächst auf eine einfachere zurückführen:

Man bestimme eine Function \(\zeta=\xi+\eta i\) des complexen Arguments \(z=x+yi\), welche an sämmtlichen Grenzcurven von \(S\) nur reell ist, in je einem Punkt einer jeden dieser Grenzcurven unendlich von der ersten Ordnung wird, übrigens aber in der ganzen Fläche \(S\) endlich und stetig bleibt. Es lässt sich von dieser Function leicht zeigen,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0457}{XXVI}{441}\WHead{R}{441}{XXVI. Gleichgewicht der Electricität auf Cylindern etc.}}%
\Folio{R-0457}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0457}{441}}%
dass sie jeden beliebigen reellen Werth auf jeder der Grenzcurven ein und nur einmal annimmt, und dass sie im Innern der Fläche \(S\) jeden complexen Werth mit positiv imaginärem Theil \(n\)mal annimmt, wenn \(n\) die Anzahl der Grenzcurven von \(S\) ist, vorausgesetzt, dass bei einem positiven Umgang um eine der Grenzcurven \(\zeta\) von \(-\infty\) bis \(+\infty\) geht. Durch diese Function erhält man auf der obern Hälfte der Ebene, welche die complexe Variable \(\zeta\) repräsentirt, eine \(n\)fach ausgebreitete Fläche \(T\), welche ein conformes Abbild der Fläche \(S\) liefert, und welche durch die Linien begrenzt ist, die in den \(n\) Blättern mit der reellen Axe zusammenfallen. Da die Flächen \(S\) und \(F\)\Sic{107} gleich vielfach zusammenhängend sein müssen, nämlich \(n\)-fach, so hat \(T\) in seinem Innern \(2n-2\) einfache Verzweigungspunkte (vgl. Theorie der \textls{Abel}schen Functionen, Art. 7. S. 113) und unsere Aufgabe ist zurückgeführt auf die folgende:

Eine wie \(T\) verzweigte Function des complexen Arguments \(\zeta\) zu finden, deren reeller Theil \(u\) im Innern von \(T\) stetig ist und an den \(n\) Begrenzungslinien beliebige vorgeschriebene Werthe hat.

Kennt man nun eine wie \(T\) verzweigte Function \(\varpi=h+ig\) von \(\zeta\), welche in einem beliebigen Punkt \(\varepsilon\) im Innern von \(T\) logarithmisch unendlich ist, deren imaginärer Theil \(ig\) ausser in \(\varepsilon\) in \(T\) stetig ist und an der Grenze von \(T\) verschwindet, so hat man nach dem \textls{Green}schen Satze (Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse Art. 10. S. 18 f.):
\[
u_\varepsilon=-\frac{1}{2\pi}\int u\,\frac{\partial g}{\partial\eta}\,d\xi,
\]
wo die Integration über die \(n\) Begrenzungslinien von \(T\) erstreckt ist.

Die Function \(g\) aber lässt sich auf folgende Art bestimmen. Man setze die Fläche \(T\) über die ganze Ebene \(\zeta\) fort, indem man auf der unteren Hälfte (wo \(\zeta\) einen negativ imaginären Theil besitzt) das Spiegelbild der oberen Hälfte hinzufügt. Dadurch erhält man eine die ganze Ebene \(\zeta\) \(n\)fach bedeckende Fläche, welche \(4n-4\) einfache Verzweigungspunkte besitzt und welche sonach zu einer Klasse algebraischer Functionen gehört, für welche die Zahl \(p=n-1\) ist. (Theorie der \textls{Abel}'schen Functionen Art. 7 und 12, S. 113, 119.)

Die Function \(ig\) ist nun der imaginäre Theil eines Integrals dritter Gattung, dessen Unstetigkeitspunkte in dem Punkt \(\varepsilon\) und in dem dazu conjugirten \(\varepsilon'\) liegen, und dessen Periodicitätsmoduln sämmtlich reell sind. Eine solche Function ist bis auf eine additive Constante völlig bestimmt und unsere Aufgabe ist somit gelöst, sobald es gelungen ist, die Function \(\zeta\) von \(z\) zu finden.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0458}{XXVI}{442}\WHead{L}{442}{XXVI. Gleichgewicht der Electricität auf Cylindern}}%
\Folio{R-0458}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0458}{442}}%
Wir werden diese letztere Aufgabe unter der Voraussetzung weiter behandeln, dass die Begrenzung von \(S\) aus \(n\) Kreisen gebildet ist. Es können dabei entweder sämmtliche Kreise ausser einander liegen, so dass sich die Fläche \(S\) ins Unendliche erstreckt, oder es kann ein Kreis alle übrigen einschliessen, wobei \(S\) endlich bleibt. Der eine Fall kann durch Abbildung mittelst reciproker Radien leicht auf den andern zurückgeführt werden.

Ist die Function \(\zeta\) von \(z\) in \(S\) bestimmt, so lässt sich dieselbe über die Begrenzung von \(S\) stetig fortsetzen, dadurch dass man zu jedem Punkt von \(S\) in Bezug auf jeden der Grenzkreise den harmonischen Pol nimmt und in diesem der Function \(\zeta\) den conjugirt imaginären Werth ertheilt. Dadurch wird das Gebiet \(S\) für die Function \(\zeta\) erweitert, seine Begrenzung besteht aber wieder aus Kreisen, mit denen man ebenso verfahren kann, und diese Operation lässt sich ins Unendliche fortsetzen, wodurch das Gebiet der Function \(\zeta\) mehr und mehr über die ganze \(z\)-Ebene ausgedehnt wird.

Im Folgenden bedienen wir uns, um auszudrücken, dass zwei Grössen \(a\), \(a'\) conjugirt imaginär sind, des Zeichens:
\[
a\Wconj a',
\]
die dadurch ausgedrückte Verknüpfung zweier Grössen bleibt bestehen, wenn beiderseits conjugirt imaginäre Grössen addirt werden, oder wenn mit solchen multiplicirt oder dividirt wird; auch kann beiderseits die Wurzel gezogen werden, wenn dieselbe richtig erklärt wird.

Ist nun \(\zeta\Wconj\zeta'\) und entsprechen den Werthen \(\zeta\), \(\zeta'\) die Werthe \(z\), \(z'\), so ist, wenn \(r\) der Radius eines der Grenzkreise von \(S\) ist, und \(z\) im Mittelpunkt desselben den Werth \(p\) hat:
\[
\frac{z-p}{r}\Wconj\frac{r}{z'-p},
\]
woraus sich ergiebt:
\[
z\Wconj\frac{az'+b}{cz'+\partial},
\]
wenn \(a\), \(b\), \(c\), \(\partial\) Constanten bedeuten. Hieraus:
\begin{gather*}
\frac{dz}{d\zeta}\Wconj\frac{a\partial-bc}{(cz'+\partial)^2}\,\frac{dz'}{d\zeta'}\\
\frac{1}{\sqrt{\frac{dz}{d\zeta}}}\Wconj\frac{1}{\sqrt{a\partial-bc}}\,\frac{cz'+\partial}{\sqrt{\frac{dz'}{d\zeta'}}}\\
\frac{z}{\sqrt{\frac{dz}{d\zeta}}}\Wconj\frac{1}{\sqrt{a\partial-bc}}\,\frac{az'+b}{\sqrt{\frac{dz'}{d\zeta'}}}.
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0459}{XXVI}{443}\WHead{R}{443}{mit kreisförmigem Querschnitt und parallelen Axen.}}%
\Folio{R-0459}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0459}{443}}%
\noindent Setzt man also:
\[
\frac{1}{\sqrt{\frac{dz}{d\zeta}}}=y,\quad\frac{z}{\sqrt{\frac{dz}{d\zeta}}}=y_1
\]
und bezeichnet die Werthe, welche \(y\), \(y_1\) für \(\zeta'\) annehmen, mit \(y'\), \(y'_1\), so ergiebt sich:
\[
\begin{gathered}
y\Wconj\frac{cy'_1+\partial y'}{\sqrt{a\partial-bc}}\\
y_1\Wconj\frac{ay'_1+by'}{\sqrt{a\partial-bc}},
\end{gathered}
\tag*{(1)}
\]
woraus:
\[
\begin{gathered}
\frac{d^2y}{d\zeta^2}\Wconj\frac{c\,\frac{d^2y'_1}{d\zeta'^2}+\partial\,\frac{d^2y'}{d\zeta'^2}}{\sqrt{a\partial-bc}}\\
\frac{d^2y_1}{d\zeta^2}\Wconj\frac{a\,\frac{d^2y'_1}{d\zeta'^2}+b\,\frac{d^2y'}{d\zeta'^2}}{\sqrt{a\partial-bc}}.
\end{gathered}
\tag*{(2)}
\]
Nun folgt aus
\[
z=\frac{y_1}{y}
\tag*{(3)}
\]
durch Differentiation:
\begin{gather*}
y\,\frac{dy_1}{d\zeta}-y_1\,\frac{dy}{d\zeta}=1\\
y\,\frac{d^2y_1}{d\zeta^2}-y_1\,\frac{d^2y}{d\zeta^2}=0
\end{gather*}
oder
\[
\frac{1}{y}\,\frac{d^2y}{d\zeta^2}=\frac{1}{y_1}\,\frac{d^2y_1}{d\zeta^2}
\tag*{(4)}
\]
und ebenso:
\[
\frac{1}{y'}\,\frac{d^2y'}{d\zeta'^2}=\frac{1}{y'_1}\,\frac{d^2y'_1}{d\zeta'^2}.
\tag*{(5)}
\]

Hieraus und aus (1), (2) folgt weiter:
\[
\frac{1}{y}\,\frac{d^{2}y}{d\zeta^2}=\frac{1}{y_1}\,\frac{d^2y_1}{d\zeta^2}\Wconj\frac{1}{y'}\,\frac{d^2y'}{d\zeta'^2}=\frac{1}{y'_1}\,\frac{d^2y'_1}{d\zeta'_1{}^2}\Sic{108}.
\tag*{(6)}
\]
Setzen wir also
\[
\frac{d^2y}{d\zeta^2}=sy,
\tag*{(7)}
\]
so ist \(s\) eine Function von \(\zeta\), die für conjugirt imaginäre Werthe von \(\zeta\) selbst conjugirt imaginäre Werthe erhält, und die sich also nicht ändert, wenn man in der Fläche \(T\) und ihrer symmetrischen Fortsetzung%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0460}{XXVI}{444}\WHead{L}{444}{XXVI. Gleichgewicht der Electricität auf Cylindern etc.}}%
\Folio{R-0460}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0460}{444}}%
auf beliebigem Weg zum Ausgangspunkt zurückkehrt. Mithin ist \(s\) eine wie \(T\) verzweigte algebraische Function von \(\zeta\); \(y\) und \(y_1\) sind particuläre Lösungen der linearen Differentialgleichung (7) und \(z\) ist das Verhältniss derselben. Nimmt man umgekehrt die algebraische Function \(s\) in \(T\) beliebig an, jedoch so, dass sie in conjugirten Punkten conjugirt imaginäre Werthe erhält und mithin für reelle Werthe von \(\zeta\) reell wird, und nimmt irgend zwei particuläre Lösungen von (7), so liefert die Function \(z=\frac{y_1}{y}\) ein conformes Abbild der Fläche \(T\), welches durch Kreise begrenzt wird. Die dabei auftretenden unbestimmten Constanten hat man dadurch zu bestimmen, dass dieses Abbild in seinem Innern von singulären Punkten frei und mithin in der \(z\)-Ebene einfach ausgebreitet ist, und dass die Grenzkreise gegebene Lagen erhalten.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0461,level=1]{XXVII. Surfaces of least area}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0461}{XXVII}{445}\WHead{N}{}{}}%
\Folio{R-0461}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0461}{445}}%
\begin{center}
{\large XXVII.}

\medskip
{\large Beispiele von Flächen kleinsten Inhalts bei gegebener Begrenzung.\WMark{*)}\PrintNote{R-0461-1}{445}{\WMark{*)}\, Für das erste dieser Beispiele findet sich auf einem einzelnen Blatt in \textls{Riemann's} Nachlass das Resultat kurz aber vollständig angegeben. Bezüglich des zweiten liegt nur eine Bemerkung vor, in der nicht mehr als die Möglichkeit der Lösung ausgesprochen ist. Für die Ausführung ist daher der Herausgeber verantwortlich. Einige besondere Fälle des letzteren Problems sind von H. A. \textls{Schwarz} behandelt. (Bestimmung einer speciellen Minimalfläche. Berlin 1871.)}}

\medskip
I.
\end{center}

Es soll die Fläche vom kleinsten Inhalt bestimmt werden, welche begrenzt ist von drei Geraden, die sich in zwei Punkten schneiden, so dass die Fläche zwei Ecken in ihrer Begrenzung und einen ins Unendliche verlaufenden Sector besitzt.

Die Winkel, welche die drei geraden Linien mit einander bilden, seien \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\). Auf der Kugel wird die gesuchte Fläche abgebildet durch ein sphärisches Dreieck, dessen Winkel \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) sind, so dass \(\alpha + \beta + \gamma > 1\) ist.

Es mögen mit \(a\), \(b\), \(c\) die Punkte bezeichnet werden, welche in der Ebene der complexen Variablen \(t\) den beiden Ecken und dem ins Unendliche verlaufenden Sector entsprechen. (Ueber die Fläche vom kleinsten Inhalt, Art. 13, S. 314.) Dann hat man:
\[
u = \int\frac{\text{const.}\,dt}{(t-c)\sqrt{(t-a)\,(t-b)}}
\]
\noindent oder
\[
u = \text{const.}\,\log\frac{\sqrt{\dfrac{t-a}{c-a}} - \sqrt{\dfrac{t-b}{c-b}}}{\sqrt{\dfrac{t-a}{c-a}} + \sqrt{\dfrac{t-b}{c-b}}}\,.
\]
\noindent Nimmt man, was freisteht, \(a=0\), \(b=\infty\), \(c=1\) an, so folgt hieraus:
\[
du = \text{const.}\,\frac{dt}{(1-t)\sqrt{t}}\,;\quad u = \text{const.}\,\log\frac{1-\sqrt{t}}{1+\sqrt{t}}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0462}{XXVII}{446}\WHead{L}{446}{XXVII. Beispiele von Flächen kleinsten Inhalts}}%
\Folio{R-0462}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0462}{446}}%
\noindent und die letztere Constante hat den Werth \(\sqrt{\frac{\gamma C}{2\pi}}\), wenn \(C\) den kürzesten Abstand der beiden einander nicht schneidenden Linien bedeutet.

Setzt man nun nach Art. 14 der genannten Abhandlung (S. 316)
\[
k_1 = \sqrt{\frac{du}{d\eta}}\,, \qquad k_2 = \eta\sqrt{\frac{du}{d\eta}}\,,
\]
\noindent so sind diese Functionen in allen Punkten der \(t\)-Ebene, ausser \(0\), \(\infty\), \(1\) endlich und einändrig, und wenn man das Verhalten dieser Functionen in der Umgebung der singulären Punkte nach der an erwähnter Stelle (S. 317) angegebenen Methode untersucht, so erkennt man, dass \(k_1\), \(k_2\) zwei Zweige der Function
\[
P\left\{\begin{matrix}
\frac{1}{4} - \frac{\alpha}{2} & \frac{1}{4} - \frac{\beta}{2} & -\frac{\gamma}{2}\\[4pt]
\frac{1}{4} + \frac{\alpha}{2} & \frac{1}{4} + \frac{\beta}{2} & +\frac{\gamma}{2}
\end{matrix}\quad t\right\}
\]
\noindent sind, und für \(\eta\) hat man den Quotienten zweier Zweige dieser Function zu setzen.

\begin{center}
II.
\end{center}

Die gesuchte Fläche vom kleinsten Inhalt sei begrenzt von zwei in parallelen Ebenen gelegenen geradlinigen Polygonen ohne einspringende Ecken und mit je einem Umlauf. In diesem Falle wird die Fläche zweifach zusammenhängend sein, und kann erst durch einen Querschnitt in eine einfach zusammenhängende verwandelt werden.

Die Abbildung der Minimalfläche auf der Kugel wird begrenzt sein durch zwei Systeme von Bögen grösster Kreise, deren Ebenen senkrecht stehen auf den Ebenen der Grenzpolygone, und welche demnach in zwei diametral entgegengesetzten Punkten der Kugelfläche zusammenlaufen. Jeder dieser beiden Punkte entspricht den sämmtlichen Ecken der beiden Grenzpolygone. An jeder Polygonseite findet sich Ein Umkehrpunkt der Normale, welcher dem Endpunkt des betreffenden Kreisbogens entspricht. Das Bild der Minimalfläche wird also die Kugelfläche vollständig und einfach bedecken.

Projiciren wir die Kugelfläche auf ihre Tangentialebene in einem der Punkte, in welchem die Begrenzungsbögen zusammenlaufen, so erhalten wir als Bild der Minimalfläche ein Flächenstück \(H\), welches die Ebene der complexen Variablen \(\eta\) völlig ausfüllt, und begrenzt ist einerseits durch ein System geradliniger Strecken, welche sternförmig vom Nullpunkt auslaufen, bis zu gewissen Punkten \(C_1\), \(C_2\), \(\Wdots{3}\), \(C_n\), andererseits von einem zweiten System geradliniger Strecken, die von gewissen anderen Punkten \(C'_1\), \(C'_2\), \(\Wdots{2}\), \(C'_m\) nach dem unendlichen\Sic{109} fernen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0463}{XXVII}{447}\WHead{R}{447}{bei gegebener Begrenzung.}}%
\Folio{R-0463}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0463}{447}}%
Punkt verlaufen, und deren Verlängerungen daher im 0-Punkt zusammentreffen (wenn \(n\) und \(m\) die Anzahlen der Ecken der beiden gegebenen Polygone bedeuten).

Diese zweifach zusammenhängende Fläche soll nun in der Ebene einer complexen Variablen \(t\) auf eine die obere Halbebene \textls{doppelt} bedeckende Fläche \(T_1\) abgebildet werden, so dass den beiden Begrenzungen die reellen Werthe von \(t\) entsprechen. Diese Fläche muss, damit sie zweifach zusammenhängend sei, zwei Verzweigungspunkte enthalten. Fügen wir zur Fläche \(T_1\) ihr Spiegelbild in Bezug auf die reelle Axe hinzu, so erhalten wir eine die ganze \(t\)-Ebene doppelt bedeckende Fläche \(T\), deren vier Verzweigungspunkte conjugirt imaginären Werthen von \(t\) entsprechen. Durch Einführung einer neuen Variablen \(t'\) an Stelle von \(t\), die mit \(t\) durch eine in Bezug auf beide Variable quadratische Gleichung zusammenhängt, lässt sich erreichen, dass die Verzweigungspunkte den Werthen \(t' = \pm i\), \(\pm\frac{i}{k}\) entsprechen, worin \(k\) reell und \(<1\) ist, und dass ausserdem einem beliebigen reellen Werth von \(t\) ein gegebener reeller Werth von \(t'\) in einem der beiden Blätter entspricht.

Wir haben also \(t\) als Function der complexen Variablen \(\eta\) so zu bestimmen, dass sie in jedem Punkt der Fläche \(H\) einen bestimmten, stetig mit dem Ort veränderlichen, Werth hat, in den beiden Begrenzungen von \(H\) reell ist, und in je einem Punkt der beiden Begrenzungslinien unendlich von der ersten Ordnung wird. Setzen wir diese Function über die Begrenzung hinaus dadurch stetig fort, dass wir derselben an symmetrisch zu beiden Seiten einer jeden Begrenzungsstrecke gelegenen Punkten conjugirt imaginäre Werthe ertheilen, so hat, wie man leicht erkennt, die Function \(\frac{d\log\eta}{dt}\) für conjugirt imaginäre Werthe von \(t\) selbst conjugirt imaginäre Werthe. Sie ist also in der ganzen Fläche \(T\) einwerthig und, einzelne Punkte ausgenommen, stetig, muss mithin eine rationale Function von \(t\) und
\[
\varDelta(t) = \sqrt{(1+t^2)\,(1+k^2t^2)}
\]
\noindent sein.

Bezeichnen wir die reellen Werthe von \(t\), welche den Punkten \(C_1, C_2, \Wdots{3}, C_n, C'_1, C'_2, \Wdots{3}, C'_m\) entsprechen, mit \(c_1\), \(c_2\), \(\Wdots{2}\), \(c_n\), \(c'_1\), \(c'_2\), \(\Wdots{2}\), \(c'_m\), die gleichfalls reellen Werthe, welche den mit dem Nullpunkte, bezw. unendlich fernen Punkte zusammenfallenden Ecken der Fläche \(H\) entsprechen, mit \(b_1\), \(b_2\), \(\Wdots{2}\), \(b_n\), \(b'_1\), \(b'_2\), \(\Wdots{2}\), \(b'_m\), so muss \(\frac{d\log\eta}{dt}\) unendlich klein in der ersten Ordnung werden für
\[
t = c_1,\ c_2,\ \Wdots{2},\ c_n,\ c'_1,\ c'_2,\ \Wdots{2},\ c'_m,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0464}{XXVII}{448}\WHead{L}{448}{XXVII. Beispiele von Flächen kleinsten Inhalts}}%
\Folio{R-0464}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0464}{448}}%
\noindent unendlich gross in der ersten Ordnung für
\[
t = b_1,\ b_2,\ \Wdots{2},\ b_n,\ b'_1,\ b'_2,\ \Wdots{2},\ b'_m
\]
\noindent und in den Verzweigungspunkten
\[
t = \pm i,\quad \pm\frac{i}{k}\,.
\]

Wir können demnach setzen:
\[
\frac{d\log\eta}{dt} = \frac{\varphi(t,\ \varDelta(t))}{\sqrt{(1+t^2)\,(1+k^2t^2)}}\,,
\]
\noindent worin \(\varphi\) eine rationale Function von \(t\) und \(\varDelta(t)\) bedeutet, welche unendlich klein wird in den Punkten \(c\), \(c'\), unendlich gross in den Punkten \(b\), \(b'\), und welche dadurch bis auf einen constanten reellen Factor bestimmt ist. Damit übrigens eine solche Function \(\varphi\) existire, muss eine Bedingungsgleichung zwischen den Punkten \(c\), \(c'\), \(b\), \(b'\) bestehen, vermöge deren einer dieser Punkte durch die übrigen bestimmt ist. (Theorie der \textls{Abel}'schen Functionen Art. 8, S. 114.) Ueberdies kann nach dem oben Bemerkten von den Punkten \(c\), \(c'\), \(b\), \(b'\) einer beliebig angenommen werden. Die zu \(\log\eta\) hinzutretende additive Constante ist bestimmt, wenn der zu einem der Punkte \(c\) gehörige Werth von \(\eta\), \(\eta_0\) gegeben ist, wonach sich ergiebt:
\[
\log\eta - \log\eta_0 = \int_c^{t}\frac{\varphi(t,\ \varDelta(t))\,dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}}\,.
\]

In diesem Ausdruck bleiben, nachdem \(\eta_0\) und \(c\) festgesetzt sind, noch \(2n + 2m\) unbestimmte Constanten, nämlich \(2n + 2m - 2\) von den Werthen \(c\), \(c'\), \(b\), \(b'\), der Modul \(k\) und ein reeller constanter Factor in \(\varphi\).

Für diese Constanten ergeben sich zunächst zwei Bedingungen, welche besagen, dass der reelle Theil des Integrals
\[
\int\frac{\varphi(t,\ \varDelta(t))\,dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}}
\]
\noindent über eine geschlossene, beide Verzweigungspunkte \(i\), \(\frac{i}{k}\) einschliessende Linie verschwinden soll und dass der imaginäre Theil desselben Integrals den Werth \(2\pi i\) haben soll. Für die \(2n + 2m - 2\) übrig bleibenden Constanten erhält man eine ebenso grosse Zahl von Bedingungen aus der Forderung, dass den Punkten \(c\), \(c'\) die gegebenen Punkte \(C\), \(C'\) in der \(\eta\)-Ebene entsprechen sollen.

Wir denken uns nun die \(x\)-Axe senkrecht gegen die Ebenen der beiden Grenzpolygone gelegt, und untersuchen die Abbildung der Minimalfläche in der Ebene der complexen Variablen \(X\), nachdem dieselbe durch einen von einer Begrenzung zur andern gelegten Schnitt%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0465}{XXVII}{449}\WHead{R}{449}{bei gegebener Begrenzung.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{29}}%
\Folio{R-0465}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0465}{449}}%
in eine einfach zusammenhängende verwandelt ist. Der reelle Theil von \(X\) ist dann in den beiden Begrenzungen und in jedem zu denselben parallelen Schnitt der Fläche constant. Der imaginäre Theil wächst, während man auf einem solchen Schnitt herumgeht, beständig, und zwar im Ganzen um eine constante Grösse. Daraus folgt, dass das Bild unserer Fläche in der \(X\)-Ebene von einem Parallelogramm begrenzt ist, welches die Ebene einfach bedeckt, von dem zwei Seiten, welche der Begrenzung der Fläche entsprechen, der imaginären Axe parallel sind. Die beiden andern Seiten, die den Rändern des Querschnitts entsprechen, können zwar krummlinig sein, kommen aber durch eine Verschiebung parallel der imaginären Axe mit einander zur Deckung.

Dieses Parallelogramm muss sich auf die obere Hälfte \(T_1\) der Fläche \(T\) so abbilden lassen, dass die beiden der imaginären Axe parallelen Seiten desselben den beiden Rändern von \(T_1\), die beiden anderen Seiten den beiden Ufern eines Querschnitts von \(T_1\) entsprechen. Eine solche Abbildung wird daher vermittelt durch die Function
\[
X = iC\int\frac{dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}} + C',
\]
worin die Constante \(C\) reell ist, \(C'\) beliebig angenommen werden kann, wenn über die Lage des Anfangspunkts auf der \(x\)-Axe verfügt wird. Ist \(h\) der senkrechte Abstand der beiden parallelen Grenzebenen, so ergiebt sich:
\[
h = 4C\int\limits_0^i\frac{i\,dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}},
\]
wodurch die Constante \(C\) bestimmt ist.

Hiernach ist die Aufgabe, abgesehen von der Bestimmung der Constanten, gelöst, denn man hat nach den Formeln S. 310
\[
\begin{aligned}
Y &= \tfrac{1}{2}\int dX\Bigl(\eta - \tfrac{1}{\eta}\Bigr)\\
Z &= -\,\tfrac{i}{2}\int dX\Bigl(\eta + \tfrac{1}{\eta}\Bigr),
\end{aligned}
\]
wodurch die Coordinaten \(x\), \(y\), \(z\) der Minimalfläche als Functionen zweier unabhängiger Variablen dargestellt sind.

Für die in \(\eta\) vorkommenden Constanten ergeben sich noch zwei Bedingungen, welche besagen, dass die reellen Theile der Integrale, durch welche \(Y\) und \(Z\) ausgedrückt sind, über eine den Nullpunkt einschliessende geschlossene Curve in der \(\eta\)-Ebene erstreckt, den Werth 0 haben müssen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0466}{XXVII}{450}\WHead{L}{450}{XXVII. Beispiele von Flächen kleinsten Inhalts}}%
\Folio{R-0466}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0466}{450}}%
Nimmt man \(h\) und die Richtungen der begrenzenden Geraden als gegeben an, so hängen unsere Ausdrücke, abgesehen von den additiven Constanten in \(X\), \(Y\), \(Z\), von \(n+m-2\) unbestimmten Constanten ab, für welche man die Entfernungen der Punkte \(C\), \(C'\) vom Nullpunkt in der \(\eta\)-Ebene annehmen kann, zwischen denen nach dem soeben Bemerkten zwei Relationen bestehen müssen. Ebenso gross ist aber auch die Anzahl der Constanten, welche die gegenseitige Lage der Grenzpolygone bestimmen. Man kann nämlich, indem man zwei Polygonseiten zur Fixirung des Coordinaten-Anfangspunkts festhält, jeder der \(n+m-2\) übrigen noch eine Parallelverschiebung in ihrer Ebene ertheilen.

\WRule[.16\linewidth]

Einfachere Gestalten nehmen die Resultate an, wenn wir gewisse Symmetrieen in den Verhältnissen der begrenzenden Vielecke voraussetzen. Es möge im Folgenden der Fall betrachtet werden, dass die beiden Vielecke regulär seien und die beiden Endflächen einer gerade abgestumpften geraden Pyramide mit regulär-vieleckiger Basis bilden.

Die Umkehrpunkte der Normalen liegen in diesem Fall sämmtlich in den Mittelpunkten der begrenzenden Geraden, und fallen daher paarweise in dieselbe durch die Axe der Pyramide gehende Ebene.

Legen wir die \(y\)-Axe senkrecht gegen eine der begrenzenden Geraden, so wird in der \(\eta\)-Ebene ein Punkt \(C\) und ein Punkt \(C'\) in der reellen Axe liegen, auf welcher sie die Abstände \(\eta_0\), \(\eta_0'\) vom Nullpunkt haben mögen. Die Punkte \(C\), bezw. \(C'\) liegen auf zwei concentrischen Kreisen, auf welchen sie die Ecken je eines regulären Polygons bilden, und zwar so, dass immer ein Punkt \(C\) und ein Punkt \(C'\) auf demselben Radius-Vector liegt.

Da nun in der Begrenzung der Fläche \(T\) ein Punkt beliebig angenommen werden kann, so mag festgesetzt sein, dass dem auf der reellen Axe gelegenen Punkt \(C\) der Punkt \(t=0\) in einem der beiden Blätter von \(T\) entspreche. Es folgt dann aus der Symmetrie, dass das zwischen \(C\) und \(C'\) liegende Stück der reellen Axe in der \(\eta\)-Ebene in der Fläche \(T\) einer Linie entspricht, welche vom Punkte \(t=0\) im ersten Blatt nach dem Verzweigungspunkt \(t=i\), und von da zurück zum Punkte \(t=0\) im zweiten Blatt längs der imaginären Axe verläuft. Demnach hat die Function \(\varphi(t,\, \varDelta(t))\) für rein imaginäre Werthe von \(t\) selbst rein imaginäre Werthe, und dem Punkte \(C'\) entspricht der Werth \(t=0\) im zweiten Blatt.

Nun wird die Fläche \(H\) durch die Substitution \(\eta\eta' = \eta_0\eta_0'\) auf eine mit \(H\) congruente Fläche \(H'\) abgebildet in der Weise, dass die Punkte \(C\) in die Punkte \(C'\) übergehen und umgekehrt (nur in vertauschter Ordnung).%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0467}{XXVII}{451}\WHead{R}{451}{bei gegebener Begrenzung.}\WSig{}{29*}}%
\Folio{R-0467}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0467}{451}}%
Hieraus ergiebt sich, dass den beiden in der Fläche \(H\) gelegenen Punkten \(\eta\) und \(\eta' = \frac{\eta_0\eta_0'}{\eta}\) über einander liegende Punkte in beiden Blättern der Fläche \(T\) entsprechen. Und da \(d\log\eta + d\log\eta' = 0\) ist, so muss \(\varphi(t,\, \varDelta(t))\) in übereinander liegenden Punkten beider Blätter denselben Werth haben, ist also rational in \(t\) ausdrückbar und hat zufolge der oben gemachten Bemerkung die Form \(t\psi(t^2)\), wenn \(\psi\) eine rationale Function bedeutet.

Dies veranlasst uns, die Fläche \(T\) auf eine Fläche \(S\) abzubilden durch die Substitution:
\[
\frac{1+t^2}{1+k^2t^2} = s^2,
\]
wonach der oberen Hälfte der Fläche \(T\) ein die \(s\)-Ebene einfach bedeckendes Blatt entspricht, welches längs der reellen Axe zwischen den Punkten \(s=1\) und \(s=\frac{1}{k}\) und zwischen den Punkten \(s=-1\), \(s=-\frac{1}{k}\) aufgeschlitzt ist. Die Ränder dieser beiden Schlitze entsprechen den Grenzen der Fläche \(H\). Für \(X\) ergiebt sich hiernach der Ausdruck
\[
X = \frac{h}{4K}\int\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}},
\]
wenn
\[
K = \int\limits_0^1\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}
\]
ist, während sich \(\eta\) als algebraische Function von \(s\) darstellen lässt.

Für eine Begrenzung durch Quadrate findet man
\[
\eta = c\sqrt{\frac{(1-ms)\,(1-m's)}{(1+ms)\,(1+m's)}},
\]
den Ecken des Quadrats in der einen Begrenzung entsprechen die Punkte \(s=\frac{1}{m}\), \(s=\frac{1}{m'}\) an beiden Rändern des Schlitzes, den Umkehrpunkten der Normalen die Punkte \(s=1\), \(s=\frac{1}{k}\) und ein an beiden Rändern des Schlitzes gelegener Punkt \(s=\frac{1}{n}\), der aus der Gleichung \(\frac{d\log\eta}{ds}=0\) zu bestimmen ist, und man hat:
\[
1 > m > n > m' > k.\WMark{*)}
\]\PrintNote{R-0467-1}{451}{\WMark{*)}\, Es lässt sich die vorstehende Betrachtung auf viele Fälle ausdehnen, in denen die beiden Polygone nicht regulär sind. So behält der obige Ausdruck für \(\eta\) seine Gültigkeit für die Begrenzung durch zwei Rechtecke, deren Mittelpunkte in einer zu ihrer Ebene senkrechten Linie liegen, vorausgesetzt, dass der Modul von \(\eta\eta'\) für die Umkehrpunkte der Normalen denselben Werth hat. Dies findet z. B. statt, wenn beide Rechtecke congruent sind.}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0468}{XXVII}{452}\WHead{L}{452}{XXVII. Beispiele von Flächen kleinsten Inhalts}}%
\Folio{R-0468}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0468}{452}}%
Für die Begrenzung durch gleichseitige Dreiecke ergiebt sich:
\[ \eta = c\left(\frac{1-ms}{1+ms}\right)^{\frac{2}{3}}\;\left(\frac{1-ks}{1+ks}\right)^{\frac{1}{3}}. \]

Um für diesen letzteren Fall die Möglichkeit der Constantenbestimmung zu untersuchen, setze man zunächst \(s = \pm 1\), wodurch sich ergiebt:
\[ \eta_0 = c\left(\frac{1-m}{1+m}\right)^{\frac{2}{3}}\;\left(\frac{1-k}{1+k}\right)^{\frac{1}{3}};\quad \eta_0' = c\left(\frac{1+m}{1-m}\right)^{\frac{2}{3}}\;\left(\frac{1+k}{1-k}\right)^{\frac{1}{3}}, \]
also:
\[ c = \sqrt{\eta_0\eta_0'},\quad \sqrt{\frac{\eta_0}{\eta_0'}} = \left(\frac{1-m}{1+m}\right)^{\frac{2}{3}}\;\left(\frac{1-k}{1+k}\right)^{\frac{1}{3}} \]
und für den besonderen Fall, dass beide Dreiecke congruent sind,
\[ \eta_0\eta_0' = 1,\quad c = 1. \]

Den Ecken des Dreiecks in der einen Begrenzung entsprechen die Punkte \(s = \frac{1}{m}\) an beiden Rändern des Schlitzes und der Punkt \(\frac{1}{k}\), so dass \(k < m < 1\) sein muss. Der erste Umkehrpunkt der Normalen findet statt für \(s = 1\), die beiden andern entsprechen einem Punkte \(s = \frac{1}{n}\) an beiden Rändern des Schlitzes, so dass
\[ k < n < m \]
sein muss. Für \(n\) erhält man zunächst aus der Gleichung \(\frac{d\log\eta}{ds} = 0\) die Bestimmung:
\[ n^2 = \frac{km(m+2k)}{2m+k}, \]
woraus für jedes Werthsystem von \(k\), \(m\), welches der Bedingung
\[ 0 < k < m < 1 \]
genügt, ein Werth von \(n\) hervorgeht, welcher zwischen \(k\) und \(m\) liegt.

Man erhält aber zwischen \(m\), \(n\), \(k\) noch eine zweite Gleichung, welche ausdrückt, dass für \(s = \frac{1}{n}\) \(\eta^3 = \eta_0^3\) werden soll. Diese Gleichung ist:
\[ \left(\frac{1-m}{1+m}\right)^2\;\frac{1-k}{1+k} = \left(\frac{n-m}{n+m}\right)^2\;\frac{n-k}{n+k}, \]
und wenn man aus diesen beiden Gleichungen \(n\) eliminirt, so erhält man folgende Relation zwischen \(k\) und \(m\):
\[ k\left(\frac{1+m^2+2mk}{k(1+m^2)+2m}\right)^2 = m\left(\frac{2k+m}{k+2m}\right)^3, \]
aus welcher \(k\) durch \(m\) zu bestimmen ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0469}{XXVII}{453}\WHead{R}{453}{bei gegebener Begrenzung.}}%
\Folio{R-0469}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0469}{453}}%
Für \(k = 0\) ist die linke Seite dieser Gleichung Null, die rechte \(\frac{m}{8}\), für \(k = m\) ist der Unterschied zwischen linker und rechter Seite
\[ \frac{(1-m^2)^3}{m(3+m^2)^2} \]
also positiv für \(m < 1\). Es existirt daher zu jedem Werth von \(m\), der kleiner als 1 ist, eine ungerade Anzahl von Werthen von \(k < m\). Da sich nun ferner leicht ergiebt, dass die Function
\[ \log k\,\frac{(1+m^2+2mk)^2(k+2m)^3}{(k(1+m^2)+2m)^2(2k+m)^3} \]
zwischen \(k = 0\) und \(k = m\) nur Ein Maximum hat, so folgt, dass für jedes \(m < 1\) Ein und nur Ein unseren Bedingungen genügender Werth von \(k\) gefunden werden kann, und darnach ergiebt sich auch nur Ein zugehöriger Werth von \(n\). Für die beiden Grenzen \(m = 0\) und \(m = 1\) erhält man \(k = n = m\).

Für die Functionen \(X\), \(Y\), \(Z\) finden sich hiernach, wenn man über die additiven Constanten verfügt, die Ausdrücke:
\[ X = \frac{h}{4K}\int\limits_{1}^{s}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}} \]
\[ Y = \frac{h}{8K}\int\limits_{1}^{s}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta-\frac{1}{\eta}\right) \]
\[ Z = -\frac{ih}{8K}\int\limits_{1}^{s}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta+\frac{1}{\eta}\right). \]

Die beiden noch übrigen Constanten \(m\) und \(\sqrt{\eta_0\eta_0'}\) bestimmt man aus den gegebenen Längen der Dreieckseiten. Bezeichnen wir diese mit \(a\) und \(b\), so ergiebt sich:
\[ a = \frac{ih}{2K}\int\limits_{1}^{\frac{1}{m}}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta+\frac{1}{\eta}\right) \]
\[ b = \frac{ih}{2K}\int\limits_{1}^{\frac{1}{m}}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\frac{\eta}{\eta_0\eta_0'}+\frac{\eta_0\eta_0'}{\eta}\right). \]

In dem besonderen Fall \(a = b\) ist \(\eta_0\eta_0' = 1\) und es bleibt zur Bestimmung der Constanten \(m\) die eine transcendente Gleichung
\[ \frac{a}{h} = \frac{i}{2K}\int\limits_{1}^{\frac{1}{m}}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta+\frac{1}{\eta}\right). \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0470}{XXVII}{454}\WHead{L}{454}{XXVII. Beispiele von Flächen kleinsten Inhalts etc.}}%
\Folio{R-0470}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0470}{454}}%
\noindent Lässt man in dem Ausdruck zur Rechten \(m\) von 0 bis 1 gehen, so behält derselbe positive Werthe, wird aber an beiden Grenzen unendlich gross. Er muss also für einen zwischenliegenden Werth von \(m\) ein Minimum haben. Daraus folgt, dass es für das Verhältniss \(\frac{a}{h}\) eine untere Grenze giebt, jenseits der die Aufgabe keine Lösung mehr hat, während für jeden Werth von \(\frac{a}{h}\), der über dieser Grenze liegt, zwei Werthe von \(m\), also zwei Lösungen der Aufgabe existiren. Es ist anzunehmen, dass nur der kleinere der beiden Werthe von \(m\) einem wirklichen Minimum des Flächeninhalts entspricht.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0471,level=1]{XXVIII. Limiting cases of elliptic modular functions}%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0471}{XXVIII}{455}\WHead{N}{}{}}%
\Folio{R-0471}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0471}{455}}%
\begin{center}
{\Large XXVIII.\par}
\medskip
{\Large Fragmente über die Grenzfälle der elliptischen Modulfunctionen.\par}
\medskip
{\large I.\par}
\medskip
\textbf{Additamentum ad §\textsuperscript{um} 40.}\par
\Wadd{Jacobi, Fundamenta nova theoriae functionum ellipticarum.}\par
\end{center}

Formulae in hoc §\textsuperscript{o} propositae in eo casu, ubi modulus ipsius \(q\) unitatem aequat, consideratione satis dignae videntur, quippe quae functiones unius variabilis pro quovis argumenti valore discontinuas praebeant.

Series quidem propositae magna ex parte pro modulo ipsius \(q\) unitati aequali non convergunt, sed integrando series convergentes inde derivari possunt; itaque primo integralia formularum 1--7 proponamus
\[
\begin{aligned}[t]
\int\limits_{0}(\log k-\log 4\sqrt{q})\frac{dq}{q}&=-4\log(1+q)+\frac{4}{4}\log(1+q^{2})\\
&\qquad-\frac{4}{9}\log(1+q^{3})+\frac{4}{16}\log(1+q^{4})-\cdots
\end{aligned}
\tag*{(48)}
\]
\[
\int\limits_{0}-\log k'\frac{dq}{q}=4\log\frac{1+q}{1-q}+\frac{4}{9}\log\frac{1+q^{3}}{1-q^{3}}+\frac{4}{25}\log\frac{1+q^{5}}{1-q^{5}}+\cdots
\tag*{(49)}
\]
\[
\int\limits_{0}\log\frac{2K}{\pi}\frac{dq}{q}=4\log(1+q)+\frac{4}{9}\log(1+q^{3})+\frac{4}{25}\log(1+q^{5})+\cdots
\tag*{(50)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2K}{\pi}-1\right)\frac{dq}{q}&=-4\log(1-q)+\frac{4}{3}\log(1-q^{3})-\frac{4}{5}\log(1-q^{5})+\cdots\\
&=+2i\log\frac{1-qi}{1+qi}+\frac{2i}{2}\log\frac{1-q^{2}i}{1+q^{2}i}+\frac{2i}{3}\log\frac{1-q^{3}i}{1+q^{3}i}+\cdots
\end{aligned}
\tag*{(51)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}\frac{2kK}{\pi}\frac{dq}{q}&=4\log\frac{1+\sqrt{q}}{1-\sqrt{q}}-\frac{4}{3}\log\frac{1+\sqrt{q^{3}}}{1-\sqrt{q^{3}}}+\frac{4}{5}\log\frac{1+\sqrt{q^{5}}}{1-\sqrt{q^{5}}}+\cdots\\
&=4i\log\frac{1-\sqrt{q}i}{1+\sqrt{q}i}+\frac{4i}{3}\log\frac{1-\sqrt{q^{3}}i}{1+\sqrt{q^{3}}i}+\frac{4i}{5}\log\frac{1-\sqrt{q^{5}}i}{1+\sqrt{q^{5}}i}+\cdots
\end{aligned}
\tag*{(52)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2k'K}{\pi}-1\right)\frac{dq}{q}&=-4\log(1+q)+\frac{4}{3}\log(1+q^{3})-\frac{4}{5}\log(1+q^{5})+\cdots\\
&=-2i\log\frac{1-qi}{1+qi}+\frac{2i}{2}\log\frac{1-q^{2}i}{1+q^{2}i}-\frac{2i}{3}\log\frac{1-q^{3}i}{1+q^{3}i}+\cdots
\end{aligned}
\tag*{(53)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0472}{XXVIII}{456}\WHead{L}{456}{XXVIII. Fragmente über die Grenzfälle}}%
\Folio{R-0472}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0472}{456}}%
\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2\sqrt{k'}K}{\pi}-1\right)\frac{dq}{q}&=-\frac{4}{2}\log(1+q^{2})+\frac{4}{6}\log(1+q^{6})\\
&\qquad-\frac{4}{10}\log(1+q^{10})+\frac{4}{14}\log(1+q^{14})-\cdots\\
&=-\frac{2i}{2}\log\frac{1-q^{2}i}{1+q^{2}i}+\frac{2i}{4}\log\frac{1-q^{4}i}{1+q^{4}i}\\
&\qquad-\frac{2i}{6}\log\frac{1-q^{6}i}{1+q^{6}i}+\frac{2i}{8}\log\frac{1-q^{8}i}{1+q^{8}i}-\cdots,
\end{aligned}
\tag*{(54)}
\]
\noindent ubi logarithmos ita sumendos esse manifestum est, ut evanescant posito \(q=0\).

Functiones eaedem ad dignitates ipsius \(q\) evolutae adhibitis Cl\textsuperscript{i} Jacobi denotationibus hoc modo repraesentantur
\[
\begin{aligned}[t]
\int\limits_{0}(\log k-\log 4\sqrt{q})\frac{dq}{q}&=-4\sum\frac{\varphi(p)}{p^{2}}\Bigl(q^{p}-\frac{3}{4}q^{2p}-\frac{3}{16}q^{4p}\\
&\qquad\qquad-\frac{3}{64}q^{8p}-\frac{3}{256}q^{16p}-\cdots\Bigr)
\end{aligned}
\tag*{(55)}
\]
\[
\int\limits_{0}-\log k'\frac{dq}{q}=8\sum\frac{\varphi(p)}{p^{2}}q^{p}
\tag*{(56)}
\]
\[
\int\limits_{0}\log\frac{2K}{\pi}\frac{dq}{q}=4\sum\frac{\varphi(p)}{p^{2}}\left(q^{p}-\frac{1}{2}q^{2p}-\frac{1}{4}q^{4p}-\frac{1}{8}q^{8p}-\frac{1}{16}q^{16p}-\cdots\right)
\tag*{(57)}
\]
\[
\int\limits_{0}\left(\frac{2K}{\pi}-1\right)\frac{dq}{q}=4\sum\frac{\psi(n)q^{2^{l}(4m-1)^{2}n}}{2^{l}(4m-1)^{2}n}
\tag*{(58)}
\]
\[
\int\limits_{0}\frac{2kK}{\pi}\frac{dq}{q}=8\sum\frac{\psi(n)q^{\frac{(4m-1)^{2}n}{2}}}{(4m-1)^{2}n}
\tag*{(59)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2k'K}{\pi}-1\right)\frac{dq}{q}&=-4\sum\frac{\psi(n)q^{(4m-1)^{2}n}}{(4m-1)^{2}n}\\
&\qquad+4\sum\frac{\psi(n)q^{2^{l+1}(4m-1)^{2}n}}{2^{l+1}(4m-1)^{2}n}
\end{aligned}
\tag*{(60)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2\sqrt{k'}K}{\pi}-1\right)\frac{dq}{q}&=-4\sum\frac{\psi(n)q^{2(4m-1)^{2}n}}{2(4m-1)^{2}n}\\
&\qquad+4\sum\frac{\psi(n)q^{2^{l+2}(4m-1)^{2}n}}{2^{l+2}(4m-1)^{2}n}.
\end{aligned}
\tag*{(61)}
\]

Accuratiori functionum propositarum disquisitioni tanquam lemma antemittimus theorema sequens generale.

Si series
\[
a_{0}+a_{1}+a_{2}+\cdots
\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0473}{XXVIII}{457}\WHead{R}{457}{der elliptischen Modulfunctionen.}}%
\Folio{R-0473}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0473}{457}}%
\noindent eo quo scripsimus ordine summata summam habet convergentem, functio ipsius \(r\) hac serie
\[
a_{0}+a_{1}r+a_{2}r^{2}+\cdots
\]
\noindent expressa, convergente \(r\) versus limitem 1, convergit versus valorem eundem.

Hinc facile deducitur.

Si functio \(f(q)\) complexae quantitatis \(q\) pro modulis ipsius \(q\) unitate minoribus exhibeatur per seriem
\[
a_{0}+a_{1}q+a_{2}q^{2}+\cdots
\]
\noindent hanc seriem pro valore \(q_{0}\) cujus modulus sit unitas, si habeat summam, exprimere valorem eum, quem functio \(f(q)\) nanciscatur convergente \(q\) versus \(q_{0}\) ita, ut modulus tantum mutetur, i.\ e.\ secundum notam repraesentationem geometricam, appropinquante puncto, per quod quantitas \(q\) repraesentatur, in linea ad limitem spatii, pro quo functio est data, normali.

Quamobrem hos tantum valores functionum propositarum hic respicimus, etiamsi evolutiones 48--54 latius pateant.

Sit brevitatis gratia \((x)\) aut absolute minima quantitatum a quantitate \(x\) numero integro distantium, aut, si \(x\) ex numero integro et fractione \(\frac{1}{2}\) composita est, \(=0\), porro \(E(x)\) numerus integer maximus non major quam \(x\): obtinemus e 48, attribuendo ipsi \(q\) valorem \(q_{0}=e^{xi}\)
\[
\begin{aligned}[t]
&\int\limits_{0}^{e^{xi}}(\log k-\log 4\sqrt{q})\frac{dq}{q}\\
&\qquad=-2\log 4\cos\frac{x^{2}}{2}\OldSquare{}+\frac{2}{4}\log 4\cos\frac{2x^{2}}{2}-\frac{2}{9}\log 4\cos\frac{3x^{2}}{2}\\
&\qquad\qquad\qquad+\frac{2}{16}\log 4\cos\frac{4x^{2}}{2}-\cdots\\
&\qquad\quad-4\pi i\left(\frac{x}{2\pi}\right)+\frac{4\pi i}{4}\left(\frac{2x}{2\pi}\right)-\frac{4\pi i}{9}\left(\frac{3x}{2\pi}\right)+\frac{4\pi i}{16}\left(\frac{4x}{2\pi}\right)-\cdots\\
&\qquad=2\sum\frac{(-1)^{n}\log 4\cos\frac{nx^{2}}{2}}{nn}\left[+4\pi i\sum\frac{(-1)^{n}}{nn}\left(\frac{nx}{2\pi}\right)\right].
\end{aligned}
\tag*{(62)}
\]

Pars imaginaria hujus seriei convergit, quicumque est valor ipsius \(x\), pars realis, si \(\frac{x}{2\pi}\) est numerus surdus, non convergit, sin minus, denotando literis \(m\), \(n\) numeros integros inter se primos, et ponendo \(\frac{x}{2\pi}=\frac{m}{n}\) ita exhiberi potest:%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0474}{XXVIII}{458}\WHead{L}{458}{XXVIII. Fragmente über die Grenzfälle}}%
\Folio{R-0474}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0474}{458}}%
1\textsuperscript{0} si \(n\) impar, aequalis fit,
\[
\frac{\pi^{2}}{n^{2}}\sum_{1,n-1}^{s}\frac{(-1)^{s}\cos\frac{\pi s}{n}}{\sin\frac{\pi s^{2}}{n}\OldSquare{}}\log 4\cos\frac{sm\pi^{2}}{n}-\frac{\pi^{2}}{6n^{2}}\log 4,
\]

2\textsuperscript{0} si \(n\) est par, designante \(p\) numerum imparem
\[
\begin{gathered}
=\frac{\pi^{2}}{n^{2}}\sum_{1,\frac{n}{2}-1}^{s}\frac{2(-1)^{s}\log 4\cos\frac{sm\pi^{2}}{n}}{\sin\pi\frac{s^{2}}{n}}+\frac{\pi^{2}}{3n^{2}}\log 4\\[1ex]
+\frac{2\pi^{2}}{n^{2}}(-1)^{\frac{n}{2}}\left(\log\frac{q_{0}-q}{q_{0}+q}+\log n+\frac{8}{\pi^{2}}\sum\frac{\log p}{p^{2}}\right),
\end{gathered}
\]
\noindent quae formula manifesto ita est intelligenda, functionem propositam, subtracta functione
\[
\frac{2\pi^{2}}{n^{2}}(-1)^{\frac{n}{2}}\log\frac{q_{0}-q}{q_{0}+q},
\]
\noindent si convergat \(q\) modo supra stabilito versus limitem \(q_{0}\), convergere versus limitem finitum, ejusque valorem assignat.

Perinde obtinetur
\[
\begin{aligned}[t]
\int\limits_{0}^{e^{xi}}-\log k'\frac{dq}{q}&=-2\log\operatorname{tg}\frac{x^{2}}{2}-\frac{2}{9}\operatorname{tg}\frac{3x^{2}}{2}\Sic{110}-\frac{2}{25}\log\operatorname{tg}\frac{5x^{2}}{2}-\cdots\\
&\quad+4\pi i\left(\left(\frac{x}{2\pi}\right)-\left(\frac{x}{2\pi}+\frac{1}{2}\right)\right)+\frac{4\pi i}{9}\left(\left(\frac{3x}{2\pi}\right)-\left(\frac{3x}{2\pi}+\frac{1}{2}\right)\right)\\
&\qquad\qquad+\frac{4\pi i}{25}\left(\left(\frac{5x}{2\pi}\right)-\left(\frac{5x}{2\pi}+\frac{1}{2}\right)\right)+\cdots\\
&\quad=-\sum_{-\infty,\infty}\frac{\log\operatorname{tg}\frac{px^{2}}{2}}{p^{2}}+\quad\left[4\pi i\sum_{1,\infty}\frac{1}{p^{2}}\left(\left(\frac{px}{2\pi}\right)-\left(\frac{px}{2\pi}+\frac{1}{2}\right)\right)\right]
\end{aligned}
\tag*{(63)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}^{e^{xi}}\log\frac{2K}{\pi}\frac{dq}{q}&=2\log 4\cos\frac{x^{2}}{2}+\frac{2}{9}\log 4\cos\frac{3x^{2}}{2}+\cdots\\
&\quad+4\pi i\left(\frac{x}{2\pi}\right)+\frac{4\pi i}{9}\left(\frac{3x}{2\pi}\right)+\frac{4\pi i}{25}\left(\frac{5x}{2\pi}\right)+\cdots\\
&\quad=\sum_{-\infty,\infty}\frac{\log 4\cos\frac{px^{2}}{2}}{p^{2}}\left[+4\pi i\sum_{1,\infty}\frac{1}{p^{2}}\left(\frac{px}{2\pi}\right)\right]
\end{aligned}
\tag*{(64)}
\]
\[
\begin{aligned}[t]
\int\limits_{0}^{e^{xi}}\left(\frac{2K}{\pi}-1\right)\frac{dq}{q}&=-2\log 4\sin\frac{x^{2}}{2}+\frac{2}{3}\log 4\sin\frac{3x^{2}}{2}\\
&\qquad\qquad-\frac{2}{5}\log 4\sin\frac{5x^{2}}{2}+\cdots
\end{aligned}
\tag*{(65)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0475}{XXVIII}{459}\WHead{R}{459}{der elliptischen Modulfunctionen.}}%
\Folio{R-0475}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0475}{459}}%
\begin{align*}
&\quad-4\pi i\Big(\frac{x}{2\pi}+\frac{1}{2}\Big)+\frac{4\pi i}{3}\Big(\frac{3x}{2\pi}+\frac{1}{2}\Big)-\cdots\\
&=i\log\mathrm{tg}\Big(\frac{2x+\pi}{4}\Big)^2+\frac{i}{2}\log\mathrm{tg}\Big(\frac{4x+\pi}{4}\Big)^2+\frac{i}{3}\log\mathrm{tg}\Big(\frac{6x+\pi}{4}\Big)^2+\cdots\\
&+2\pi\Big(\Big(\frac{x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{2\pi}+\frac{3}{4}\Big)\Big)+\frac{2\pi}{2}\Big(\Big(\frac{2x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{2x}{2\pi}+\frac{3}{4}\Big)\Big)\\
&\qquad\qquad\qquad\qquad+\frac{2\pi}{3}\Big(\Big(\frac{3x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{3x}{2\pi}+\frac{3}{4}\Big)\Big)+\cdots
\end{align*}
\begin{align*}
\int\limits_0^{e^{xi}}\frac{2kK}{\pi}\frac{dq}{q}&=-2\log\mathrm{tg}\frac{x^2}{4}\OldSquare{}+\frac{2}{3}\log\mathrm{tg}\frac{3x^2}{4}-\frac{2}{5}\log\mathrm{tg}\frac{5x^2}{4}+\cdots\tag*{(66)}\\
&\qquad+4\pi i\Big(\Big(\frac{x}{4\pi}\Big)-\Big(\frac{x}{4\pi}+\frac{1}{2}\Big)\Big)-\frac{4\pi i}{3}\Big(\Big(\frac{3x}{4\pi}\Big)-\Big(\frac{3x}{4\pi}+\frac{1}{2}\Big)\Big)+\cdots\\
&=2i\log\mathrm{tg}\Big(\frac{x+\pi}{4}\Big)^2+\frac{2i}{3}\log\mathrm{tg}\Big(\frac{3x+\pi}{4}\Big)^2\\
&\qquad\qquad\qquad+\frac{2i}{5}\log\mathrm{tg}\Big(\frac{5x+\pi}{4}\Big)^2+\cdots\\
&\quad+4\pi\Big(\Big(\frac{x}{4\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{4\pi}+\frac{3}{4}\Big)\Big)+\frac{4\pi}{3}\Big(\Big(\frac{3x}{4\pi}+\frac{1}{4}\Big)-\Big(\frac{3x}{4\pi}+\frac{3}{4}\Big)\Big)+\cdots
\end{align*}
\begin{align*}
\int\limits_0^{e^{xi}}\Big(\frac{2k'K}{\pi}-1\Big)\frac{dq}{q}&=-2\log 4\cos\frac{x^2}{2}+\frac{2}{3}\log 4\cos\frac{3x^2}{2}\tag*{(67)}\\
&\qquad\qquad\qquad-\frac{2}{5}\log 4\cos\frac{5x^2}{2}+\cdots\\
&\qquad-4\pi i\Big(\frac{x}{2\pi}\Big)+\frac{4\pi i}{3}\Big(\frac{3x}{2\pi}\Big)-\frac{4\pi i}{5}\Big(\frac{5x}{2\pi}\Big)+\cdots\\
&=-i\log\mathrm{tg}\Big(\frac{2x+\pi}{4}\Big)^2+\frac{i}{2}\log\mathrm{tg}\Big(\frac{4x+\pi}{4}\Big)^2\\
&\qquad\qquad\qquad\qquad-\frac{i}{3}\log\mathrm{tg}\Big(\frac{6x+\pi}{4}\Big)^2+\cdots\\
&\qquad-2\pi\Big(\Big(\frac{x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{2\pi}+\frac{3}{4}\Big)\Big)\\
&\qquad\qquad\qquad+\frac{2\pi}{2}\Big(\Big(\frac{2x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{2x}{2\pi}+\frac{3}{4}\Big)\Big)-\cdots
\end{align*}
\begin{align*}
\int\limits_0^{e^{xi}}\Big(\frac{2\sqrt{k'}\,K}{\pi}-1\Big)\frac{dq}{q}&=-\log 4\cos x^2+\frac{1}{3}\log 4\cos 3x^2\tag*{(68)}\\
&\qquad\qquad\qquad-\frac{1}{5}\log 4\cos 5x^2+\cdots\\
&\qquad-2\pi i\Big(\frac{x}{\pi}\Big)+\frac{2\pi i}{3}\Big(\frac{3x}{\pi}\Big)-\frac{2\pi i}{5}\Big(\frac{5x}{\pi}\Big)+\cdots\\
&=-\frac{i}{2}\log\mathrm{tg}\Big(x+\frac{\pi}{4}\Big)^2+\frac{i}{4}\log\mathrm{tg}\Big(2x+\frac{\pi}{4}\Big)^2\\
&\qquad\qquad\qquad\qquad-\frac{i}{6}\log\mathrm{tg}\Big(3x+\frac{\pi}{4}\Big)^2+\cdots
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0476}{XXVIII}{460}\WHead{L}{460}{XXVIII. Fragmente über die Grenzfälle}}%
\Folio{R-0476}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0476}{460}}%
\begin{align*}
&-\pi\Big(\Big(\frac{x}{\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{\pi}+\frac{3}{4}\Big)\Big)+\frac{\pi}{2}\Big(\Big(\frac{2x}{\pi}+\frac{1}{4}\Big)-\Big(\frac{2x}{\pi}+\frac{3}{4}\Big)\Big)\\
&\qquad\qquad\qquad-\frac{\pi}{3}\Big(\Big(\frac{3x}{\pi}+\frac{1}{4}\Big)-\Big(\frac{3x}{\pi}+\frac{3}{4}\Big)\Big)+\cdots
\end{align*}

Posito \(x=\frac{m}{n}2\pi\) fit pars imaginaria formulae 65

1\textsuperscript{0} si \(n\) est numerus par
\[
=\sum\limits_{0,\infty}^{s}-4\pi i\sum\limits_{1,n-1}^{p}\frac{(-1)^{\frac{p-1}{2}}}{p+ns}\Big(\frac{pm}{n}+\frac{1}{2}\Big)(-1)^{\frac{ns}{2}},
\]

2\textsuperscript{0} si \(n\) est numerus impar
\[
=\sum\limits_{0,\infty}^{s}-4\pi i\sum\limits_{1,2n-1}^{p}(-1)^{\frac{p-1}{2}}\frac{1}{p+2ns}\Big(\frac{pm}{n}+\frac{1}{2}\Big)(-1)^{s},
\]
\noindent quam patet habere valorem finitum, nisi \(n\) est \(\equiv 0\) mod 4.

\WRule

Convergentia summae
\[
a_0+a_1+a_2+a_3\Wdots{5}
\]
\noindent postulat, ut data quantitate quamvis parva \(\varepsilon\) assignari possit terminus \(a_n\), a quo summa usque ad terminum quemvis \(a_m\) extensa nanciscatur valorem absolutum ipso \(\varepsilon\) minorem. Iam posito brevitatis gratia
\[
\begin{array}{l}
\varepsilon_{n+1}=a_{n+1}\\
\varepsilon_{n+2}=a_{n+1}+a_{n+2}\\
\varepsilon_{n+3}=a_{n+1}+a_{n+2}+a_{n+3}\\
\text{\Wrowdots{12}{.44\linewidth}}
\end{array}
\]
\noindent functio
\[
f(r)=a_0+a_1r+a_2r^2+\cdots
\]
\noindent facile sub hac forma exhibetur
\begin{align*}
&=a_0+a_1r+a_2r^2+\cdots+a_nr^n+\varepsilon_{n+1}r^{n+1}+(\varepsilon_{n+2}-\varepsilon_{n+1})r^{n+2}\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad+(\varepsilon_{n+3}-\varepsilon_{n+2})r^{n+3}+\cdots\\
&=a_0+a_1r+a_2r^2+\cdots+a_nr^n+\varepsilon_{n+1}\,(r^{n+1}-r^{n+2})\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad+\varepsilon_{n+2}\,(r^{n+2}-r^{n+3})+\cdots
\end{align*}

Unde patet convergente \(r\) versus limitem 1 functionem \(f(r)\) tandem quavis quantitate minus a valore seriei
\[
a_0+a_1+a_2\Wdots{3}
\]
\noindent distare. Summa terminorum altioris gradus quam \(n\), quum sint \(\varepsilon_{n+1}\), \(\varepsilon_{n+2}\),\Wdots{2} ex hyp. omnes omisso signo \(<\varepsilon\), differentiaeque \(r^{n+1}-r^{n+2}\)\Wdots{2} omnes positivae, manifesto evadit quantitate absoluta
\begin{align*}
&<\varepsilon\,(r^{n+1}-r^{n+2})+\varepsilon\,(r^{n+2}-r^{n+3})+\cdots\\
&<\varepsilon r^{n+1},
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0477}{XXVIII}{461}\WHead{R}{461}{der elliptischen Modulfunctionen.}}%
\Folio{R-0477}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0477}{461}}%
\noindent summa autem terminorum non altioris gradus quam \(n\) est functio algebraica ipsius \(r\), quam constat appropinquando \(r\) unitati summae
\[
a_0+a_1+a_2+\cdots+a_n
\]
\noindent quantumvis appropinquari posse; unde patet appropinquando \(r\) unitati differentiam functionis \(f(r)\) a valore seriei
\[
a_0+a_1+\cdots
\]
\noindent infra quantitatem quamvis datam descendere.

Ex hoc theoremate, quod Cl\textsuperscript{o} \textls{Abel} tribuendum esse Cl\textsuperscript{us} \textls{Dirichlet} modo (1852 Sept. 14) quum antecedentia jam essent scripta monuit, facile deducitur \linebreak[1]\Wrowdots{20}{.49\linewidth}

\begin{center}
II.
\end{center}
\[
\log k=\log 4\sqrt{q}+\sum(-1)^n\frac{4}{n}\frac{q^n}{1+q^n},\ \ q=e^{xi}.
\]

1) \(x=\frac{2m}{n}\pi\), \(n\) ungerade.
\begin{align*}
\log k&=i\Big(\frac{x}{2}+\sum(-1)^s\frac{2}{s}\mathrm{tg}\,s\frac{x}{2}\Big)\\
&=i\Big(\frac{x}{2}+\sum\limits_{0,\infty}^{t}\sum\limits_{1,2n}^{s}(-1)^s\frac{2}{2nt+s}\mathrm{tg}\frac{sm}{n}\pi\Big)\\
&=i\frac{x}{2}+2i\int\limits_0^1\sum\limits_{1,2n}^{s}(-1)^s\mathrm{tg}\frac{sm}{n}\pi\frac{x^{s-1}dx}{1-x^{2n}}\\
&=i\frac{x}{2}+2\int\limits_0^1\sum\limits_{1,2n}^{s}(-1)^s\frac{\alpha^{2sm}-1}{\alpha^{2sm}+1}\frac{1}{2n}\sum\limits_{1,2n}^{t}\frac{\alpha^{-ts}\alpha^t dx}{1-\alpha^t x},\quad\alpha=e^{\frac{2\pi i}{2n}},\\
&=i\frac{x}{2}+\frac{1}{2n}\int\limits_0^1\sum\limits_{1,2n}^{t}\frac{\alpha^t dx}{1-\alpha^t x}2\sum\limits_{1,n-1}^{\sigma}\sum\limits_{1,2n}^{s}(-1)^{s+\sigma-1}\alpha^{s(2m\sigma-t)},\\
&\qquad\frac{1}{1+r\alpha^{2sm}}=\sum\frac{(-1)^\sigma\alpha^{2s\sigma m}r^\sigma}{1-r^{2n}}=-\frac{1}{2n}\sum\limits_{0,2n-1}(-1)^\sigma\sigma\alpha^{2s\sigma m}\\
&\qquad\qquad\qquad\qquad=\frac{1}{2}\sum\limits_{0,n-1}(-1)^\sigma\alpha^{2s\sigma m},\\
&=i\frac{x}{2}+2\sum\limits_{1,n-1}\log(1-\alpha^{n+2m\sigma})(-1)^\sigma\\
&=i\frac{x}{2}+\sum\limits_{1,n-1}\log\alpha^{2m\sigma}(-1)^\sigma\\
&=i\frac{x}{2}+2\pi i\Big(\sum\limits_{1,n-1}\frac{2m\sigma}{2n}(-1)^\sigma-\sum\limits_{1,n-1}(-1)^\sigma E\Big(\frac{2m\sigma}{2n}+\frac{1}{2}\Big)\Big)
\end{align*}
\WRule[\linewidth]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0478}{XXVIII}{462}\WHead{L}{462}{XXVIII. Fragmente über die Grenzfälle}}%
\Folio{R-0478}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0478}{462}}%
2) \(x=\frac{m}{n}\pi\), \(m\), \(n\) ungerade.
\begin{align*}
\log k&=-\frac{q+q_0}{q-q_0}\frac{3}{2n^2}\sum\limits_{1,\infty}\frac{1}{s^2}-\frac{1}{n}\log\frac{1+q^n}{1-q^n}\qquad\qquad\qquad\alpha=e^{\frac{2\pi i}{4n}}\\
&\qquad\qquad\qquad\qquad+\frac{x}{2}i+2\int\limits_0^1\sum\limits_{1,4n-1}^{s}(-1)^s\frac{x^{s-1}dx}{1-x^{4n}}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}\\
&=A+\frac{x}{2}i+\\
&2\int\limits_0^1\sum\limits_{1,4n}^{t}\frac{\alpha^t dx}{1-\alpha^t x}\frac{1}{4n}\cdot-\frac{1}{2n}\sum\limits_{1,4n-1}^{s}\sum\limits_{0,2n-1}^{\sigma}(-1)^{s+\sigma}\sigma\alpha^{2s\sigma m}(\alpha^{2ms}-1)\alpha^{-st}\\
&=A+\frac{x}{2}i+2\pdot 2\pi i\sum\limits_{1,n-1}\frac{s}{n}(-1)^s\Big(\frac{ms-n}{2n}-E\Big(\frac{ms}{2n}\Big)\Big),m\mu\equiv 1\,\mathrm{mod.}\,2n,\\
&=A+\pi i\Big(\frac{m-\mu}{2}+\frac{\mu}{2n}+2\sum\limits_{1,n-1}E\Big(\frac{\mu s}{2n}\Big)(-1)^s-2\sum\limits_{1,n-1}E\Big(\frac{ms}{2n}\Big)(-1)^s\Big)
\end{align*}
\WRule[\linewidth]

3) \(x=\frac{m}{2n}\pi\), \(m\) ungerade.
\begin{align*}
\log k&=\frac{q+q_0}{q-q_0}\frac{3}{8n^2}\sum\frac{1}{s^2}+\frac{1}{2n}\log\Big(\frac{1+q^{2n}}{1-q^{2n}}\Big)\\
&\qquad\qquad+\frac{x}{2}i+i\sum\limits^{t}\sum\limits_{1,8n-1}^{s}(-1)^s\frac{2}{8nt+s}\mathrm{tg}\,s\frac{m}{4n}\pi\\
&=A+\frac{x}{2}i+2\int\limits_0^1\sum\limits_{1,8n-1}^{s}\frac{x^{s-1}dx}{1-x^{8n}}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}(-1)^s\qquad\qquad\qquad\alpha=e^{\frac{2\pi i}{8n}}\\
&=A+\frac{x}{2}i+\\
&2\int\limits_0^1\sum\limits_{1,8n}^{t}\frac{\alpha^t dx}{1-\alpha^t x}\frac{1}{8n}\cdot-\frac{1}{4n}\sum\limits_{1,8n-1}^{s}\sum\limits_{0,4n-1}^{\sigma}(-1)^{s+\sigma}\sigma\alpha^{2s\sigma m}(\alpha^{2ms}-1)\alpha^{-st}\\
&\qquad\qquad\qquad\qquad\qquad\qquad t\equiv 2rm+4n\ \ \mathrm{mod.}\ 8n\\
&=A+\frac{x}{2}i+2\sum\limits_{1,4n-1}^{r}\log(1-\alpha^{4n+2rm})\frac{1}{8n}\cdot\\
&\qquad\qquad\cdot\frac{1}{4n}\Big(8n\big((-1)^{r-1}(r-1)-(-1)^r r\big)+8n(-1)^r(4n-1)\Big)\\
&=A+\frac{x}{2}i+2\sum\limits_{-2n+1,2n-1}^{s}\log(1-\alpha^{2sm})\frac{-s}{2n}(-1)^s
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0479}{XXVIII}{463}\WHead{R}{463}{der elliptischen Modulfunctionen.}}%
\Folio{R-0479}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0479}{463}}%
\begin{align*}
&= A + \frac{x}{2}\,i - 4\sum_{0,2n-1}^{s}\log(-\alpha^{2sm})\,\frac{s}{4n}\,(-1)^{s}\\
&= A + \frac{x}{2}\,i - 4\sum_{0,2n-1}^{s}\left(\frac{sm}{4n}+\frac{1}{2}\right)\left(\frac{s}{4n}\right)(-1)^{s}\,2\pi i
\end{align*}
\[ (x) = \text{absolut kleinster Rest von } x. \]

\WRule[\linewidth]

\[ -\log k' = 8\sum\frac{1}{t}\,\frac{q^{t}}{1-q^{2t}} = 4i\sum\frac{1}{t\sin tx},\ q = e^{xi}. \]

1) \(x = \frac{m}{2n}\pi\), \(m\) ungerade.
\begin{align*}
-\log k' &= 4i\sum_{0,\infty}^{t}\sum_{1,4n-1}^{s}\frac{1}{4nt+s}\,\frac{1}{\sin\frac{sm\pi}{2n}}\\
&= 8\int_{0}^{1}\sum^{s}\frac{x^{s-1}\,dx}{1-x^{4n}}\,\frac{\alpha^{sm}}{1-\alpha^{2ms}} \qquad\qquad \alpha = e^{\frac{2\pi i}{4n}}\\
&= 8\int_{0}^{1}\sum_{1,4n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\cdot-\frac{1}{2n}\sum_{1,4n-1}^{s}\sum_{0,2n-1}^{\sigma}\sigma\,\alpha^{ms(2\sigma+1)}\alpha^{-ts}
\end{align*}
\[ \frac{1}{1-r\alpha^{2ms}} = \sum_{0,2n-1}^{\sigma}\frac{r^{\sigma}\alpha^{2ms\sigma}}{1-r^{2n}} \]
\[ \frac{1}{1-\alpha^{2ms}} = -\frac{1}{2n}\sum_{0,2n-1}^{\sigma}\sigma\,\alpha^{2ms\sigma} = \frac{1}{2}\sum_{0,n-1}^{\sigma}\alpha^{2ms\sigma} \]
\begin{align*}
&= \Sic{111}\sum_{0,n-1}[\log(1+\alpha^{m(2r+1)}) - \log(1+\alpha^{-m(2r+1)})]\\
&= -\pi i\left((m-2)n - 4\sum_{0,n-1}^{s}E\left(\frac{m(2s+1}{4n}\right)\Sic{112}\right)
\end{align*}

\WRule[\linewidth]

2) \(x = \frac{m\pi}{n}\), \(n\) ungerade.\hfill\(\alpha = e^{\frac{2\pi i}{2n}}\)
\begin{align*}
-\log k' &= -\frac{q+q_0}{q-q_0}\,\frac{\pi^{2}}{4n^{2}}\,q_0^{-n} + 8\int_{0}^{1}\sum_{1,2n-1}^{s}\frac{x^{s-1}\,dx}{1-x^{2n}}\,\frac{\alpha^{ms}}{1-\alpha^{2ms}}\\
&= A+{}
\end{align*}
\[ 8\int_{0}^{1}\sum_{1,2n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\cdot-\frac{1}{2n}\sum_{1,2n-1}^{s}\sum_{0,n-1}^{\sigma}\left(\frac{\sigma-\left(\frac{n-1}{2}\right)}{n}\right)\alpha^{ms(2\sigma+1)}\alpha^{-ts} \]
\[ \begin{array}{l} \text{1) } t\equiv m(2r+1)\\ \text{2) } t\equiv m(2r+1)+n \end{array}\ \mathrm{mod.}\,2n \]%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0480}{XXVIII}{464}\WHead{L}{464}{XXVIII. Fragmente über die Grenzfälle}}%
\Folio{R-0480}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0480}{464}}%
\begin{align*}
&= A + 8\sum_{0,n-1}\log(1-\alpha^{m(2r+1)})\,\frac{1}{2n}\left(\frac{r-\frac{n-1}{2}}{n}\right)n\\
&\qquad - 8\sum\log(1-\alpha^{m(2r+1)+n})\,\frac{1}{2n}\left(\frac{r-\frac{n-1}{2}}{n}\right)n\\
&= A + 8\sum_{1,\frac{n-1}{2}}\frac{1}{2}\left(\frac{s}{n}\right)\left(\log(1-\alpha^{2ms+mn})-\log(1-\alpha^{-2ms+mn})\right)\\
&\qquad - 4\sum\left(\frac{s}{n}\right)\left(\log(1-\alpha^{2ms+(m+1)n})-\log(1-\alpha^{-2ms+(m+1)n})\right)\\
&= A + 8\pi i\sum_{1,\frac{n-1}{2}}\left(\frac{s}{n}\right)\left(\left(\frac{2ms+(m+1)n}{2n}\right)-\left(\frac{2ms+mn}{2n}\right)\right)\\
&= A + 4\pi i\sum\left(\frac{s}{n}\right)(\Wcdots{6})
\end{align*}
\begin{multline*}
{}= A + 4\pi i\sum\left(\frac{\mu s}{n}\right)\left(\left(\frac{2s+(m+1)n}{2n}\right)-\left(\frac{2s+mn}{2n}\right)\right),\\
m\mu\equiv 1\ \mathrm{mod.}\,n
\end{multline*}
\begin{align*}
&= A + 4\pi i(-1)^{m+1}\sum_{1,\frac{n-1}{2}}\left(\frac{\mu s}{n}\right)\\
&= (-1)^{m+1}\left[\frac{\pi^{2}}{4n^{2}}\,\frac{q+q_0}{q-q_0} + \pi i\left(\frac{n^{2}-1}{2n}\,\mu - 4\sum_{1,\frac{n-1}{2}}E\left(\frac{\mu s}{n}+\frac{1}{2}\right)\right)\right]
\end{align*}

\WRule[\linewidth]

\begin{align*}
\log\frac{2K}{\pi} &= 4\sum\frac{q^{t}}{t(1+q^{t})} = \log\left(\frac{q_0+q}{q_0-q}\right) + 4\sum\frac{1}{t}\left(\frac{q^{t}}{1+q^{t}}-\frac{1}{2}\,\frac{q^{t}}{q_0^{t}}\right)\\
&= \log\frac{q_0+q}{q_0-q} + 2i\sum\frac{1}{t}\,\mathrm{tg}\,t\,\frac{x}{2}
\end{align*}

1) \(x = \frac{2m}{n}\pi\), \(n\) ungerade.
\[ \alpha = e^{\frac{2\pi}{2n}i},\ \frac{1}{1+r\alpha^{2sm}} = \sum_{0,n-1}\frac{(-1)^{\sigma}r^{\sigma}\alpha^{2s\sigma m}}{1+r^{n}} \]
\begin{align*}
\log\frac{2K}{\pi} &= \log\frac{q_0+q}{q_0-q} + 2\sum\sum_{1,2n-1}^{s}\frac{1}{2nt+s}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}\\
&= \log\frac{q_0+q}{q_0-q} + 2\int_{0}^{1}\sum_{1,2n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\cdot-\frac{1}{2n}\sum^{s}\alpha^{-ts}\sum_{1,n-1}^{\sigma}(-1)^{\sigma}\alpha^{2s\sigma m}\\
&= \log\frac{q_0+q}{q_0-q} + 2\sum_{1,n-1}\log(1-\alpha^{2rm})\,(-1)^{r}\,\frac{1}{2n}\,n\\
&\qquad - 2\sum_{1,n-1}\log(1-\alpha^{2rm+n})\,(-1)^{r}\,\frac{1}{2n}\,n
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{latin}%
\PrintInfo{\WPage{R}{0481}{XXVIII}{465}\WHead{R}{465}{der elliptischen Modulfunctionen.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{30}}%
\Folio{R-0481}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0481}{465}}%
\begin{align*}
&= A + \frac{1}{2}\sum\left(\frac{rm}{n}+\frac{1}{2}\right)(-1)^{r}\,2\pi i - \frac{1}{2}\sum\left(\frac{rm}{n}\right)(-1)^{r}\,2\pi i\\
&= \log\frac{q_0+q}{q_0-q} + 2\pi i\sum_{1,\frac{n-1}{2}}^{s}\left(\left(s\,\frac{2m}{n}+\frac{1}{2}\right)-\left(s\,\frac{2m}{n}\right)\right)
\end{align*}

\WRule[\linewidth]

\noindent 2)\quad \(x = \frac{m}{n}\pi\), \(n\) ungerade, \(m\) ungerade, \(\alpha = e^{\frac{2\pi i}{4n}}\).
\begin{align*}
\log\frac{2K}{\pi} &= \frac{q+q_0}{q-q_0}\,\frac{\pi^{2}}{4n^{2}} + \log\frac{q_0+q}{q_0-q} + 2\sum\sum_{1,4n-1}^{s}\frac{1}{4nt+s}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}\\
&= A+{}
\end{align*}
\[ 2\int_{0}^{1}\sum_{1,4n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\cdot-\frac{1}{2n}\sum_{1,4n-1}^{s}\sum_{0,2n-1}^{\sigma}(-1)^{\sigma}\sigma\,\alpha^{2s\sigma m}(\alpha^{2ms}-1)\alpha^{-ts} \]
\begin{align*}
&= A + 2\int_{0}^{1}\sum_{1,4n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\,2\sum_{1,4n-1}^{s}\sum_{1,2n-1}^{\sigma}(-1)^{\sigma}\left(\frac{\sigma-n}{2n}\right)\alpha^{2ms\sigma}\alpha^{-ts}
\end{align*}
\[ \begin{array}{l} \text{1) } t\equiv 2mr\\ \text{2) } t\equiv 2mr+2n \end{array}\ \mathrm{mod.}\,4n \]
\begin{align*}
&= A - 2\sum_{1,2n-1}\log(1-\alpha^{2mr})\,\frac{1}{4n}(-1)^{r}\left(\frac{r-n}{2n}\right)4n\\
&\qquad + 2\sum\log(1-\alpha^{2mr+2n})\,(-1)^{r}\left(\frac{r-n}{2n}\right)\\
&= A - 2\pi i\sum_{1,2n-1}(-1)^{r}\left(\left(\frac{mr+n}{2n}\right)-\left(\frac{mr}{2n}\right)\right)\left(\frac{r-n}{2n}\right)\\
&= A - 2\pi i\sum_{1,2n-1}(-1)^{r}\left(\left(\frac{r+n}{2n}\right)-\left(\frac{r}{2n}\right)\right)\left(\frac{\mu r-n}{2n}\right),
\end{align*}
\[ m\mu\equiv 1\ \ \mathrm{mod.}\,2n \]
\begin{align*}
&= A + 2\pi i\sum_{1,n-1}(-1)^{r}\left(\frac{\mu r-n}{2n}\right)
\end{align*}

\WRule[\linewidth]

\noindent 3)\quad \(x = \frac{m}{2n}\pi\), \(m\) ungerade.
\begin{align*}
\log\frac{2K}{\pi} &= \log\frac{q_0+q}{q_0-q} + 2\sum\sum_{1,4n-1}^{s}\frac{1}{4nt+s}\,\frac{\alpha^{ms}-1}{\alpha^{ms}+1} \qquad\qquad \alpha = e^{\frac{2\pi i}{4n}}\\
&= A + 2\int_{0}^{1}\sum_{1,2n}^{t}\Sic{113}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\,2\sum_{1,4n-1}^{s}\sum_{1,4n-1}^{\sigma}(-1)^{\sigma}\left(\frac{\sigma-2n}{4n}\right)\alpha^{ms\sigma}\alpha^{-ts}\\
&= A + 2\pi i\sum_{1,2n-1}(-1)^{r}\left(\frac{\mu r-2n}{4n}\right),\ m\mu\equiv 1\ \ \mathrm{mod.}\,4n.
\end{align*}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0482,level=1]{Richard Dedekind on the preceding fragments}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0482}{XXVIII-D}{466}\WHead{N}{}{}}%
\Folio{R-0482}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0482}{466}}%
\begin{center}
{\large Erläuterungen zu den Fragmenten XXVIII.}\par\medskip
{\small Von R. \textls{Dedekind}.}
\end{center}

Die Entstehungszeit (September 1852) des ersten der beiden Fragmente macht es wahrscheinlich, dass \textls{Riemann} darauf ausging, für die Abhandlung über die trigonometrischen Reihen (XII) Beispiele von Functionen zu finden, die unendlich oft in jedem Intervall unstetig werden, und vielleicht sollte die zweite Untersuchung, welche sich auf einem kaum leserlichen Blatte findet, demselben Zwecke dienen. Die hier von \textls{Riemann} benutzte Methode zur Bestimmung des Verhaltens der in der Theorie der elliptischen Functionen auftretenden Modulfunctionen für den Fall, dass das complexe Periodenverhältniss
\[
\omega = \frac{K'i}{K} = \frac{\log q}{\pi i}
\tag*{(1)}
\]
\noindent sich einem rationalen Werthe nähert, gestattet aber zugleich eine sehr interessante Anwendung auf die sogenannte Theorie der unendlich vielen Formen der \(\vartheta\)-Functionen, nämlich auf die Bestimmung der bei der Transformation erster Ordnung auftretenden Constanten, welche bekanntlich von \textls{Jacobi} und \textls{Hermite} auf die \textls{Gauss}'schen Summen, also auf die Theorie der quadratischen Reste zurückgeführt ist. Die Darstellung dieses Zusammenhangs bildet den Gegenstand der folgenden Erläuterungen.

Den Mittelpunkt der Theorie dieser Modulfunctionen, welche man auch ganz unabhängig von der der elliptischen Functionen aufstellen kann, und welche seit dem Erscheinen der ersten Auflage von \textls{Riemann's} Werken der Gegenstand zahlreicher Untersuchungen geworden ist, bildet in gewissem Sinne die Function
\[
\eta(\omega) = 1^{\frac{\omega}{24}}\,\Wprod(1-1^{\omega\nu}) = q^{\frac{1}{12}}\,\Wprod(1-q^{2\nu}),
\tag*{(2)}
\]
\noindent wo zur Abkürzung
\[
e^{2\pi iz} = 1^{z}, \quad \text{also}\ \ q = 1^{\frac{\omega}{2}}
\tag*{(3)}
\]
\noindent gesetzt ist, und wo das Productzeichen sich auf alle natürlichen Zahlen \(\nu\) erstreckt. Da diese Function der complexen Variablen \(\omega = x + yi\), deren Ordinate \(y\) stets positiv ist, im Innern des%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0483}{XXVIII-D}{467}\WHead{R}{467}{Erläuterungen zu den Fragmenten XXVIII.}\WSig{}{30*}}%
\Folio{R-0483}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0483}{467}}%
hierdurch begrenzten, einfach zusammenhängenden Gebietes nirgends Null oder unendlich gross wird, so sind auch alle Potenzen von \(\eta(\omega)\) mit beliebigen Exponenten, und ebenso \(\log\eta(\omega)\) durchaus einwerthige Functionen von \(\omega\), sobald ihr Werth an einer bestimmten Stelle festgesetzt ist. Die Function \(\log\eta(\omega)\) soll dadurch definirt werden, dass, wenn \(y\) über alle Grenzen wächst, also \(q\) verschwindet, die Grösse
\[
\log\eta(\omega) - \frac{\omega\pi i}{12} = 0
\tag*{(4)}
\]
\noindent wird; dann ist \(\log\eta(\omega)\) conjugirt mit \(\log\eta(-\omega')\), wo \(\omega'\), wie immer im Folgenden, die mit \(\omega\) conjugirte Grösse bedeutet. Nun ist bekanntlich (Fundam. nova §. 36)
\begin{align*}
&\eta(2\omega)\,\eta\left(\frac{\omega}{2}\right)\eta\left(\frac{1+\omega}{2}\right) = 1^{\frac{1}{48}}\,\eta(\omega)^{3},\\
&\sqrt[4]{k} = 1^{\frac{1}{48}}\sqrt{2}\,\frac{\eta(2\omega)}{\eta\left(\frac{1+\omega}{2}\right)},\\
&\sqrt[4]{k'} = 1^{\frac{1}{48}}\,\frac{\eta\left(\frac{\omega}{2}\right)}{\eta\left(\frac{1+\omega}{2}\right)},\\
&\sqrt{\frac{2K}{\pi}} = 1^{-\frac{1}{24}}\,\frac{\eta\left(\frac{1+\omega}{2}\right)^{2}}{\eta(\omega)},
\end{align*}
\noindent also nach der obigen Festsetzung:
\[
\begin{aligned}
&\log\eta(2\omega) + \log\eta\left(\frac{\omega}{2}\right) + \log\eta\left(\frac{1+\omega}{2}\right) = \frac{\pi i}{24} + 3\log\eta(\omega)\\
&\log k = \log 4 + \frac{\pi i}{6} + 4\log\eta(2\omega) - 4\log\eta\left(\frac{1+\omega}{2}\right)\\
&\log k' = \frac{\pi i}{6} + 4\log\eta\left(\frac{\omega}{2}\right) - 4\log\eta\left(\frac{1+\omega}{2}\right)\\
&\log\frac{2K}{\pi} = -\frac{\pi i}{6} + 4\log\eta\left(\frac{1+\omega}{2}\right) - 2\log\eta(\omega),
\end{aligned}
\tag*{(5)}
\]
\noindent wo die Logarithmen linker Hand (wie in den Fund. nova §. 40) als einwerthige Functionen von \(\omega\) so definirt sind, dass die drei Grössen
\begin{gather*}
\log k - \log 4 - \frac{\omega\pi i}{2} = \log k - \log 4\sqrt{q},\\
\log k' \quad\text{und}\quad \log\frac{2K}{\pi}
\end{gather*}
\noindent mit \(q\) unendlich klein werden.

Aus diesem Verhalten der Functionen ergiebt sich nun mit Hülfe der Transformation erster Ordnung der \(\vartheta\)-Functionen das von \textls{Riemann} untersuchte Verhalten bei Annäherung von \(\omega\) an einen reellen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0484}{XXVIII-D}{468}\WHead{L}{468}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0484}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0484}{468}}%
rationalen Werth, wobei \(q\) sich zugleich einer bestimmten Einheitswurzel \(q_0\) nähert. Setzt man
\begin{align*}
\vartheta_1(z,\omega) &= \sum 1^{(s+\frac{1}{2})^2\frac{\omega}{2}+(s+\frac{1}{2})(z-\frac{1}{2})}\\
&= 2\eta(\omega)\,1^{\frac{\omega}{12}}\sin z\pi\,\Wprod(1-1^{\omega\nu+z})(1-1^{\omega\nu-z}),
\end{align*}
\noindent wo die Summation auf alle ganzen Zahlen \(s\) auszudehnen ist, so wird, wenn man die nach \(z\) genommene Derivirte durch einen Accent bezeichnet,
\[
\vartheta'_1(0,\omega) = 2\pi\eta(\omega)^{3}.
\]

Sind nun \(\alpha, \beta, \gamma, \delta\) vier der Bedingung
\[
\alpha\delta - \beta\gamma = 1
\tag*{(6)}
\]
\noindent genügende ganze Zahlen, so ist bekanntlich
\[
\vartheta_1\left(z,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = c\sqrt{\alpha+\beta\omega}\;1^{\frac{1}{2}\beta(\alpha+\beta\omega)z^{2}}\,\vartheta_1\bigl((\alpha+\beta\omega)z,\omega\bigr),
\]
\noindent wo \(c\) eine von \(\alpha, \beta, \gamma, \delta\) und der Wahl der Quadratwurzel abhängige achte Einheitswurzel bedeutet, deren Bestimmung von \textls{Hermite} auf die \textls{Gauss}'schen Summen zurückgeführt ist (\textls{Liouville's} Journal, Serie II. T. III. 1858). Für \(z = 0\) ergiebt sich hieraus
\[
\vartheta'_1\left(0,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = c(\alpha+\beta\omega)^{\frac{3}{2}}\,\vartheta'_1(0,\omega),
\]
\noindent also
\[
\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = c^{\frac{1}{3}}(\alpha+\beta\omega)^{\frac{1}{2}}\,\eta(\omega),
\tag*{(7)}
\]
\noindent und aus dieser Transformation von \(\eta(\omega)\) ist diejenige von \(\log\eta(\omega)\) abzuleiten.

Der Fall \(\beta = 0\) erledigt sich unmittelbar durch die Definitionen (2) und (4) von \(\eta(\omega)\), \(\log\eta(\omega)\) und giebt
\[
\log\eta(1+\omega) = \log\eta(\omega) + \frac{\pi i}{12},
\tag*{(8)}
\]
\noindent oder allgemeiner, wenn \(n\) irgend eine ganze Zahl ist,
\[
\log\eta(n+\omega) = \log\eta(\omega) + \frac{n\pi i}{12}.
\tag*{(9)}
\]

Ist aber \(\beta\) von Null verschieden, so wird die Grösse \(\mu = -(\alpha+\beta\omega)^{2}\) nirgends negativ, und man kann folglich \(\log\mu\) eindeutig so definiren, dass der imaginäre Bestandtheil stets zwischen \(\pm\pi i\) bleibt, und folglich conjugirten Werthen von \(\mu\) auch conjugirte Werthe von \(\log\mu\) entsprechen; dann wird zufolge (7)
\[
\log\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \log\eta(\omega) + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega)^{2}\Bigr\} + (\alpha, \beta, \gamma, \delta)\,\frac{\pi i}{12},
\tag*{(10)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0485}{XXVIII-D}{469}\WHead{R}{469}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0485}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0485}{469}}%
\noindent wo \((\alpha, \beta, \gamma, \delta)\) eine durch \(\alpha, \beta, \gamma, \delta\) vollständig bestimmte \textls{ganze} Zahl bedeutet, welche dieselbe bleibt, wenn diese vier Zahlen mit \((-1)\) multiplicirt werden. Die vollständige Bestimmung dieser Zahl leistet offenbar noch sehr viel mehr, als die der obigen Einheitswurzel \(c\), und bildet den eigentlichen Gegenstand der folgenden Untersuchung.

Zunächst lässt sich \((\alpha, \beta, \gamma, \delta)\) auf eine nur von \(\alpha, \beta\) abhängige Zahl zurückführen. Genügen nämlich die Zahlen \(\gamma', \delta'\) ebenfalls der Bedingung \(\alpha\delta' - \beta\gamma' = 1\), so ist bekanntlich \(\gamma' = \gamma + n\alpha\), \(\delta' = \delta + n\beta\), wo \(n\) jede ganze Zahl bedeutet; mithin wird nach (9)
\[
\log\eta\left(\frac{\gamma'+\delta'\omega}{\alpha+\beta\omega}\right) = \log\eta\left(n+\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \log\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) + \frac{n\pi i}{12},
\]
\noindent und hieraus folgt nach (10), dass
\[
(\alpha, \beta, \gamma', \delta') - \frac{\delta'}{\beta} = (\alpha, \beta, \gamma, \delta) - \frac{\delta}{\beta}
\]
\noindent nur von den beiden Zahlen \(\alpha, \beta\) abhängt; man kann daher
\[
\beta(\alpha, \beta, \gamma, \delta) = \alpha + \delta - 2(\alpha, \beta),
\tag*{(11)}
\]
\noindent also
\[
\log\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \log\eta(\omega) + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega)^{2}\Bigr\} + \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i
\tag*{(12)}
\]
\noindent setzen, wo \(2(\alpha, \beta)\) und, wie sich später ergiebt, auch \((\alpha, \beta)\) selbst eine \textls{ganze}, lediglich von den beiden relativen Primzahlen \(\alpha, \beta\) abhängende Zahl bedeutet; zugleich ergiebt sich
\[
(-\alpha, -\beta) = -(\alpha, \beta).
\tag*{(13)}
\]
\noindent Ersetzt man ferner alle Glieder der Gleichung (12) durch die zugehörigen conjugirten Grössen, so erhält man nach den obigen Bemerkungen
\[
\log\eta\left(-\frac{\gamma+\delta\omega'}{\alpha+\beta\omega'}\right) = \log\eta(-\omega') + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega')^{2}\Bigr\} - \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i,
\]
\noindent und da die linke Seite nach (12) auch in der Form
\[
\log\eta\left(\frac{-\gamma+\delta(-\omega')}{\alpha-\beta(-\omega')}\right) = \log\eta(-\omega') + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega')^{2}\Bigr\} + \frac{\alpha+\delta-2(\alpha,-\beta)}{12(-\beta)}\,\pi i
\]
\noindent dargestellt werden kann, so ergiebt sich
\[
(\alpha, -\beta) = (\alpha, \beta)
\tag*{(14)}
\]
\noindent und zufolge (13) auch
\[
(-\alpha, \beta) = -(\alpha, \beta).
\tag*{(15)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0486}{XXVIII-D}{470}\WHead{L}{470}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0486}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0486}{470}}%
Soll ferner der Satz (12) auch noch für den Fall \(\beta = 0\), \(\alpha = \delta = \pm 1\) gelten, so ist die Definition des Symbols \((\alpha, \beta)\) durch die Festsetzung
\[
(\pm 1, 0) = \pm 1
\tag*{(16)}
\]
\noindent zu vervollständigen, welche auch mit (13), (14), (15) harmonirt.

Aus (15) folgt \((0, \pm 1) = 0\); setzt man daher \(\alpha = 0\), \(\beta = 1\), \(\gamma = -1\), \(\delta = 0\), so geht der Satz (12) über in den speciellen Fall der complementären Transformation
\[
\log\eta\left(\frac{-1}{\omega}\right) = \log\eta(\omega) + \frac{1}{4}\log(-\omega^{2}).
\tag*{(17)}
\]
\noindent Ersetzt man nun in dem Satze (12) die Grösse \(\omega\) durch \(1 + \omega\) und durch \(\frac{-1}{\omega}\), und drückt die Grössen
\[
\log\eta\left(\frac{\gamma+\delta+\delta\omega}{\alpha+\beta+\beta\omega}\right) \quad\text{und}\quad \log\eta\left(\frac{\delta-\gamma\omega}{\beta-\alpha\omega}\right)
\]
\noindent wieder nach dem Satze (12) durch \(\log\eta(\omega)\) aus, so erhält man mit Rücksicht auf (8) und (17) leicht die beiden folgenden, für \textls{jedes} Paar von relativen Primzahlen \(\alpha, \beta\) geltenden Sätze
\begin{gather*}
(\alpha+\beta, \beta) = (\alpha, \beta) \tag*{(18)}\\
2\alpha(\alpha, \beta) + 2\beta(\beta, \alpha) = 1 + \alpha^{2} + \beta^{2} - 3(\alpha\beta), \tag*{(19)}
\end{gather*}
\noindent wo \((\alpha\beta)\) den absoluten Werth von \(\alpha\beta\) bedeutet. Mit Zuziehung des letzteren Satzes, welcher in naher Beziehung zu dem Reciprocitätssatze in der Theorie der quadratischen Reste steht, kann man der Gleichung (11) auch die Form
\[
(\alpha, \beta, \gamma, \delta) = 2\gamma(\alpha, \beta) + 2\delta(\beta, \alpha) - (\alpha\gamma + \beta\delta) \pm 3\alpha\delta
\tag*{(20)}
\]
\noindent geben, wo das Vorzeichen \(\pm\) so zu wählen ist, dass \(\pm\alpha\beta\) der absolute Werth von \(\alpha\beta\) wird; hierdurch erscheint die zuerst in (10) auftretende Zahl \((\alpha, \beta, \gamma, \delta)\) wieder in Form einer ganzen Zahl.

Es leuchtet nun ein, dass die beiden Sätze (18) und (19) nicht nur die früheren Eigenschaften (13) bis (16) in sich schliessen, sondern auch ausreichen, um in jedem Falle den Werth des Symbols \((\alpha, \beta)\) durch eine Kettenbruch-Entwicklung vollständig und zwar als \textls{ganze} Zahl zu bestimmen. Dies geht schon aus dem Satze
\[
(\alpha, \alpha+\beta) = (\alpha, \beta) - (\beta, \alpha) + \beta - \alpha, \quad \text{wenn}\ \alpha\beta \geqq 0,
\tag*{(21)}
\]
\noindent hervor, welcher leicht aus (18) und (19) abgeleitet wird; und umgekehrt leuchtet ein, dass dieser Satz (21) in Verbindung mit (18), d. h. mit dem Satze
\[
(\alpha', \beta) = (\alpha, \beta), \quad \text{wenn}\ \alpha' \equiv \alpha\Wmod{\beta},
\tag*{(22)}
\]
\noindent ebenfalls die vollständige Bestimmung des Symbols \((\alpha, \beta)\) enthält und%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0487}{XXVIII-D}{471}\WHead{R}{471}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0487}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0487}{471}}%
eine sehr bequeme Berechnung einer Tabelle liefert. Es ist endlich sehr zweckmässig, dem Symbol \((\alpha, \beta)\) auch dann eine bestimmte Bedeutung beizulegen, wenn die ganzen Zahlen \(\alpha, \beta\) nicht relative Primzahlen sind, sondern einen beliebigen (positiven) grössten gemeinsamen Theiler \(p\) haben; in diesem Falle setzen wir
\[ (\alpha, \beta) = p\left(\frac{\alpha}{p},\ \frac{\beta}{p}\right), \tag*{(23)} \]
weil dann offenbar die beiden Sätze (21), (22) ungeändert bestehen bleiben, während freilich das erste Glied 1 auf der rechten Seite des Satzes (19) durch \(p^2\) zu ersetzen ist; aber in den beiden Sätzen (21), (22) ist jetzt auch ohne Zuziehung von (23) die vollständige Bestimmung von \((\alpha, \beta)\) enthalten, und sie gelten sogar für den Fall \(\alpha = \beta = 0\), wenn
\[ (0, 0) = 0 \tag*{(24)} \]
gesetzt wird. Durch diese Erweiterung des Symbols \((\alpha, \beta)\) gelingt es oft, solche Sätze, die sonst in verschiedene Fälle zerfallen würden, in einem einzigen Ausspruch zu vereinigen (vergl. die in (28), (34) enthaltenen Sätze).

Obgleich nun das Symbol \((\alpha, \beta)\) durch die Eigenschaften (21), (22) für jedes Paar von ganzen rationalen Zahlen \(\alpha, \beta\) vollständig bestimmt ist, so würde es doch schwer sein, aus ihnen einen allgemeinen Ausdruck für dasselbe abzuleiten. Mit Hülfe der von \textls{Riemann} in dem zweiten Fragmente angewandten Methode gelingt es aber, einen solchen Ausdruck in Form einer endlichen Summe aufzustellen. Diese Methode besteht in der Untersuchung des Verhaltens der Modulfunctionen, wenn \(\omega = x + yi\) sich einem rationalen, in den kleinsten Zahlen ausgedrückten Bruche \(\dfrac{-\alpha}{\beta}\) annähert. Geschieht diese Annäherung in der Weise, dass \(\alpha + \beta x\) unendlich klein von höherer Ordnung wird als \(\sqrt{y}\), so wird die Ordinate der in dem Satze (12) auftretenden Grösse
\[ \omega_1 = \frac{\gamma + \delta\omega}{\alpha + \beta\omega} = \frac{\delta}{\beta} - \frac{1}{\beta(\alpha + \beta\omega)} \]
positiv unendlich gross, mithin nach (4)
\[ \log\eta(\omega_1) - \frac{\omega_1\pi i}{12} = 0, \]
also
\[ \log\eta(\omega) + \frac{\pi i}{12\beta(\alpha + \beta\omega)} + \frac{1}{4}\log\left\{-(\alpha + \beta\omega)^2\right\} = \frac{2(\alpha, \beta) - \alpha}{12\beta}\pi i; \]
ersetzt man, um sich der Bezeichnung von \textls{Riemann} zu nähern, \(\alpha, \beta\) durch \(-m, n\), so kann man diesen Satz so aussprechen: nähert sich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0488}{XXVIII-D}{472}\WHead{L}{472}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0488}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0488}{472}}%
die Variable \(\omega = x + yi\) dem \textls{irreducibelen} Bruche \(m:n\) so an, dass \(nx - m\) von höherer Ordnung unendlich klein wird als \(\sqrt{y}\), so wird zuletzt
\[ \log\eta(\omega) + \frac{\pi i}{12n(n\omega - m)} + \frac{1}{4}\log\left\{-(n\omega - m)^2\right\} = \frac{m - 2(m, n)}{12n}\pi i\,. \tag*{(25)} \]
Unterwirft man aber die Annäherung der schärferen Bedingung, dass \(nx - m\) von höherer Ordnung unendlich klein wird als \(y^2\), so verschwinden gleichzeitig die imaginären Bestandtheile des zweiten und dritten Gliedes links, und folglich ergiebt sich durch Subtraction der conjugirten Grössen der Annäherungssatz
\[ \log\eta(\omega) - \log\eta(-\omega') = \frac{m - 2(m, n)}{6n}\pi i, \tag*{(26)} \]
welcher zufolge der obigen Erweiterung des Symbols \((m, n)\) auch dann gilt, wenn die ganzen Zahlen \(m, n\) irgend welchen \textls{gemeinsamen Theiler} haben.

Bevor wir denselben benutzen, um unsere Aufgabe zu lösen, bemerken wir noch Folgendes. Sind \(a, \partial\) positive ganze Zahlen und \(c\) eine beliebige ganze Zahl, und genügt die Annäherung von \(\omega\) an ihren rationalen Grenzwerth der letzten, schärferen Bedingung, so gilt dasselbe offenbar auch für die Annäherung der Grösse
\[ \frac{c + \partial\omega}{a} \text{ an den Werth } \frac{cn + \partial m}{an}, \]
und folglich wird gleichzeitig mit (26) auch die Annäherung
\[ \log\eta\left(\frac{c + \partial\omega}{a}\right) - \log\eta\left(-\frac{c + \partial\omega'}{a}\right) = \frac{cn + \partial m - 2(cn + \partial m, an)}{6an}\pi i \]
eintreten. Nun besteht, wenn \(p\) eine \textls{Primzahl} ist, der aus der Transformation \(p\)ter Ordnung oder aus (2) leicht abzuleitende Satz
\[ \log\eta(p\omega) + \sum\log\eta\left(\frac{s + \omega}{p}\right) = \frac{(p - 1)\pi i}{24} + (p + 1)\log\eta(\omega), \tag*{(27)} \]
wo \(s\) in der Summe die \(p\) Zahlen \(0, 1, 2 \Wdots{3} (p - 1)\) zu durchlaufen hat; zieht man hiervon die durch den Uebergang zu den conjugirten Grössen entstehende Gleichung ab, so ergiebt sich durch die Grenzannäherung der Satz
\[ p(pm, n) + \sum(m + ns, np) = p(p + 1)(m, n), \tag*{(28)} \]
wo \(s\) ein beliebiges vollständiges Restsystem \(\Wmod{p}\) durchlaufen muss. Aus dem Satze (27) lassen sich auf verschiedene Weise allgemeinere Sätze ableiten, die für beliebige zusammengesetzte Zahlen \(p\) gelten, und aus jedem dieser Sätze entspringt wieder ein ähnlicher Satz über%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0489}{XXVIII-D}{473}\WHead{R}{473}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0489}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0489}{473}}%
das Symbol \((m, n)\); doch dürfen wir auf diese, an sich sehr interessanten Eigenschaften der Function \(\log\eta(\omega)\) und des Symbols \((m, n)\) hier nicht eingehen.

Indem wir uns nun unserer Aufgabe zuwenden, benutzen wir die aus (2) und (4) folgende Darstellung
\[ \log\eta(\omega) = \frac{\omega\pi i}{12} + \sum\log(1 - 1^{\omega\nu}), \tag*{(29)} \]
wo \(\nu\) alle natürlichen Zahlen durchläuft, und die Logarithmen rechts zugleich mit \(1^{\omega}\) verschwinden; es wird daher
\[ \log(1 - 1^{\omega\nu}) = -\sum\frac{1^{\omega\nu\mu}}{\mu}, \]
wo auch \(\mu\) alle natürlichen Zahlen durchläuft, und wenn man die Summation nach \(\nu\) ausführt, so erhält man die Umformung von Jacobi (Fund.\ nova §.\ 39)
\[ \log\eta(\omega) = \frac{\omega\pi i}{12} - \sum\frac{1}{\mu}\cdot\frac{1^{\omega\mu}}{1 - 1^{\omega\mu}}, \tag*{(30)} \]
mithin
\[ \log\eta(\omega) - \log\eta(-\omega') = \frac{(\omega + \omega')\pi i}{12} - \sum\frac{a_\mu}{\mu}, \]
wo zur Abkürzung
\[ a_\mu = \frac{1}{1 - 1^{\omega\mu}} - \frac{1}{1 - 1^{-\omega'\mu}} \]
gesetzt ist.

Jetzt lassen wir die positive Ordinate \(y\) der Grösse \(\omega = x + yi\) unendlich klein werden, während die Abscisse \(x\) von vornherein den \textls{constanten rationalen} Werth \(m:n\) besitzen soll, wodurch die obige, schärfere Bedingung offenbar erfüllt ist. Die ganzen Zahlen \(m, n\) dürfen im Folgenden einen beliebigen gemeinsamen Theiler haben, doch nehmen wir den Nenner \(n\) als \textls{positiv} an. Setzen wir zur Abkürzung
\[ 1^x = 1^{\frac{m}{n}} = e^{\frac{2m\pi i}{n}} = \theta;\quad 1^{yi} = e^{-2\pi y} = r, \]
so genügt die Constante \(\theta\) der Bedingung \(\theta^n = 1\), und \(r\) bedeutet einen variablen positiven echten Bruch, der wachsend sich dem Werthe 1 annähert; zugleich ist
\[ a_\mu = \frac{1}{1 - \theta^\mu r^\mu} - \frac{1}{1 - \theta^{-\mu} r^\mu}, \]
und es handelt sich um die Bestimmung des Grenzwerthes von
\[ \log\eta(\omega) - \log\eta(-\omega') = \frac{m\pi i}{6n} - \sum\frac{a_\mu}{\mu}. \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0490}{XXVIII-D}{474}\WHead{L}{474}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0490}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0490}{474}}%
Durch Vereinigung von je zwei Zählern \(a_\mu\), welche den Zahlen \(\mu = sn + \nu\) und \(\mu = (s + 1)n - \nu\) entsprechen, wo \(0 < \nu < \frac{1}{2}n\), ergiebt sich nun leicht, dass der absolute Betrag der Summe
\[ A_\mu = a_1 + a_2 + \Wcdots{3} + a_\mu \]
für alle Werthe von \(r\) einschliesslich \(r = 1\) unterhalb einer von \(r\) und \(\mu\) unabhängigen, endlichen Constanten bleibt, und hieraus folgt nach einem allgemeinen Satze\WMark{*)}\PrintNote{R-0490-1}{474}{\WMark{*)}\, Dirichlet, Vorlesungen über Zahlentheorie, Aufl.\ 2. §.\ 143.}, dass die Reihe
\[ \sum\frac{a_\mu}{\mu} = \sum A_\mu\left(\frac{1}{\mu} - \frac{1}{\mu + 1}\right), \]
\textls{wenn ihre Glieder nach wachsenden} \(\mu\) \textls{geordnet werden}, auch noch für \(r = 1\) convergirt und an dieser Stelle stetig ist; mit Rücksicht auf den Satz (26) ergiebt sich daher
\[ \frac{(m, n)\pi i}{3n} = \sum\frac{b_\mu}{\mu}, \]
wo
\[ b_\mu = \lim a_\mu = 0 \text{ oder } = \frac{1}{1 - \theta^\mu} - \frac{1}{1 - \theta^{-\mu}}, \]
je nachdem \(\theta^\mu = 1\) ist oder nicht; durch Anwendung der Transformation
\[ \frac{1}{1 - \theta^\mu} = -\frac{1}{n}\sum\sigma\theta^{\mu\sigma}, \]
wo \(\sigma\) die Werthe \(1, 2 \Wdots{3} (n - 1)\) durchläuft, erhält man aber die für \textls{alle} \(\mu\) geltende Darstellung
\[ b_\mu = \frac{1}{n}\sum\sigma(\theta^{-\mu\sigma} - \theta^{\mu\sigma}), \]
aus welcher sich die Summe unserer unendlichen Reihe auch ohne Benutzung bestimmter Integrale sehr leicht ergiebt.

Ist \(z\) irgend ein reeller Werth, so wollen wir den von \(z\) um eine ganze Zahl abstehenden, zwischen \(\pm\frac{1}{2}\) liegenden Werth der Deutlichkeit halber nicht mit \((z)\), sondern mit \((\!(z)\!)\) bezeichnen; für solche Werthe von \(z\) aber, welche in der Mitte zwischen zwei ganzen Zahlen liegen, soll nach \textls{Riemann} (S.~242 und 457) die hier unstetige periodische Function \((\!(z)\!) = 0\), also gleich dem arithmetischen Mittel aus den beiden unendlich nahe benachbarten Werthen \((\!(z + 0)\!) = -\frac{1}{2}\) und \((\!(z - 0)\!) = +\frac{1}{2}\) gesetzt werden. Nach einem sehr bekannten%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0491}{XXVIII-D}{475}\WHead{R}{475}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0491}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0491}{475}}%
Satze aus der Theorie der trigonometrischen Reihen, der sich auch unmittelbar aus der Logarithmen-Reihe ergiebt, gilt dann stets die Darstellung
\[
2\pi i(\!(z)\!)=\sum\frac{(-1)^{\mu}\,(1^{-z\mu}-1^{z\mu})}{\mu}\,,
\]
wo \(\mu\) die natürlichen Zahlen wachsend durchläuft, also auch
\[
2\pi i\left(\!\!\left(z-\frac{1}{2}\right)\!\!\right)=\sum\frac{1^{-z\mu}-1^{z\mu}}{\mu}\pdot \tag*{(31)}
\]
Hieraus folgt
\[
\sum\frac{\theta^{-\mu\sigma}-\theta^{\mu\sigma}}{\mu}=2\pi i\left(\!\!\left(\frac{\sigma m}{n}-\frac{1}{2}\right)\!\!\right),
\]
mithin
\[
\frac{(m,n)}{6n}=\sum\frac{\sigma}{n}\left(\!\!\left(\frac{\sigma m}{n}-\frac{1}{2}\right)\!\!\right);
\]
da aber, wie sich durch Verwandlung von \(\sigma\) in \(n-\sigma\) ergiebt,
\[
\frac{1}{2}\sum\left(\!\!\left(\frac{\sigma m}{n}-\frac{1}{2}\right)\!\!\right)=0
\]
ist, so erhält man hieraus leicht durch Subtraction den folgenden Ausdruck
\[
(m,n)=6n\sum\left(\!\!\left(\frac{s}{n}-\frac{1}{2}\right)\!\!\right)\left(\!\!\left(\frac{ms}{n}-\frac{1}{2}\right)\!\!\right), \tag*{(32)}
\]
wo \(n\) positiv angenommen ist, und \(s\) ein beliebiges vollständiges Restsystem\(\Wmod{n}\) durchläuft. Dieser Ausdruck für das Symbol \((m,n)\) in Form einer endlichen Summe gestattet noch manche Umformungen und Vereinfachungen, auf welche wir unten noch näher eingehen wollen. Dass derselbe auch dann gilt, wenn die Zahlen \(m\), \(n\) einen beliebigen (positiven) gemeinschaftlichen Theiler \(p\) haben, lässt sich mit Rücksicht auf (23) nachträglich mit Hülfe des auch sonst wichtigen Satzes
\[
\sum\left(\!\!\left(\frac{x+p'}{p}-\frac{1}{2}\right)\!\!\right)=\left(\!\!\left(x-\frac{1}{2}\right)\!\!\right) \tag*{(33)}
\]
leicht bestätigen, in welchem \(x\) eine beliebige reelle Zahl bedeutet und \(p'\) ein vollständiges Restsystem\(\Wmod{p}\) durchläuft.

Machen wir jetzt die Voraussetzung, dass \(m\), \(n\) \textls{relative Primzahlen} sind, und setzen wir zur Abkürzung
\[
\begin{aligned}
&B=\frac{\pi i}{24\,n\,(n\omega-m)},\quad C=\frac{1}{4}\log\Bigl\{-(n\omega-m)^{2}\Bigr\},\\
&\mu=\frac{1-(-1)^{m}}{2},\quad \nu=\frac{1-(-1)^{n}}{2},
\end{aligned}
\]
so ist \((1-\mu)(1-\nu)=0\), \(m\equiv\mu\), \(n\equiv\nu\Wmod{2}\), und aus dem Annäherungs-Satze (25)
\[
\log\eta\,(\omega)=\frac{m-2\,(m,n)}{12\,n}\,\pi i-2B-C
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0492}{XXVIII-D}{476}\WHead{L}{476}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0492}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0492}{476}}%
\noindent folgt gleichzeitig
\[
\begin{aligned}
&\log\eta\,(2\omega)=\frac{m-(2m,n)}{6n}\,\pi i-(4-3\nu)\,B-C+\frac{\nu}{2}\log 2\\
&\log\eta\left(\frac{\omega}{2}\right)=\frac{m-2\,(m,2n)}{24n}\,\pi i-(4-3\mu)\,B-C+\frac{1-\mu}{2}\log 2\\
&\log\eta\left(\frac{1+\omega}{2}\right)=\frac{m+n-2\,(m+n,2n)}{24n}\pi i+(2-3\mu-3\nu)B-C+\frac{\mu+\nu-1}{2}\log 2\,;
\end{aligned}
\]
die hier auftretenden Symbole sind zufolge (28) durch die stets geltende Relation
\[
2\,(2m,n)+(m,2n)+(m+n,2n)=6\,(m,n) \tag*{(34)}
\]
mit einander verbunden. Gleichzeitig ergeben sich hieraus zufolge (5) die Annäherungen
\[
\begin{aligned}
\log k\;\; &=\frac{3m+2\,(m+n,2n)-4\,(2m,n)}{6n}\pi i+(\mu+2\nu-2)(12B-2\log 2)\\
\log k'\;\; &=\frac{(m+n,2n)-(m,2n)}{3n}\,\pi i+(2\mu+\nu-2)\,(12B-2\log 2)\\
\log\frac{2K}{\pi} &=\frac{(m,n)-(m+n,2n)}{3n}\,\pi i+(1-\mu-\nu)(12B-2\log 2)-2C.
\end{aligned} \tag*{(35)}
\]

Die Vergleichung dieser Sätze mit den acht Formeln des zweiten Fragmentes ergiebt, dass \textls{Riemann} auf die Bestimmung der unendlich grossen \textls{reellen} Bestandtheile, welche in den Gliedern mit \(B\), \(C\) enthalten sind, weniger Werth gelegt hat; sie sind zum Theil ungenau dargestellt, zum Theil ganz weggelassen. Auch in den \textls{imaginären} Bestandtheilen fanden sich (bei der dritten, vierten und fünften Formel) einige kleine Versehen, die sich aber ohne Zwang schon in der ersten Auflage berichtigen liessen, während die reellen Theile auch jetzt ungeändert abgedruckt werden. Dass die \textls{Riemann}'schen Formeln in den imaginären Bestandtheilen mit den vorstehenden Sätzen (35) übereinstimmen, ist nicht überall auf den ersten Blick zu erkennen, und es würde zu weit führen, diese Uebereinstimmung hier vollständig nachzuweisen; doch wollen wir, weil der Gegenstand wichtig genug ist, zur Erleichterung noch folgende Bemerkungen hinzufügen.

Unter dem Nenner einer rationalen Zahl \(x\) verstehen wir immer die kleinste positive ganze Zahl \(n\), für welche das Product \(nx\) ebenfalls eine ganze Zahl \(m\) wird, und diese nennen wir den Zähler von \(x\). Es giebt dann immer unendlich viele Zahlen \(x'\), welche denselben Nenner \(n\) haben, und deren Zähler \(m'\) der Congruenz \(mm'\equiv 1\Wmod{n}\) genügen, und jede solche Zahl \(x'\) soll ein Gefährte (socius) von \(x\) heissen (vergl. Art. 77 der Disqu. Arithm.). Nennt man zwei Zahlen \(x\), \(y\) schlechthin congruent, wenn ihre Differenz eine ganze Zahl ist,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0493}{XXVIII-D}{477}\WHead{R}{477}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0493}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0493}{477}}%
und bezeichnet dies durch \(x\equiv y\), so entspricht jeder Classe von congruenten Zahlen \(x\) eine und nur eine Classe von Zahlen \(x'\), und wenn \(p\) eine ganze Zahl und zwar relative Primzahl zu \(n\) bedeutet, so ist \(p\,(px')'\equiv x\). Setzen wir nun zur Abkürzung
\[
D(x)=\frac{(m,n)}{u}\Sic{114}=6\sum\left(\!\!\left(\frac{s}{n}-\frac{1}{2}\right)\!\!\right)\left(\!\!\left(\frac{ms}{n}-\frac{1}{2}\right)\!\!\right), \tag*{(36)}
\]
so hat diese Function, wie sich aus dem vorstehenden Ausdrucke, oder auch aus (18), (15), (12), (34) leicht ergiebt, die Eigenschaften
\[
\begin{aligned}
&D\,(x)=D\,(x+1)=-D\,(-x)=D\,(x')\,,\\
&D\,(2x)+D\left(\frac{x}{2}\right)+D\left(\frac{x+1}{2}\right)=3D\,(x)\,.
\end{aligned} \tag*{(37)}
\]

Ersetzt man die in den \textls{Riemann}'schen Formeln bisweilen benutzte Function \(E(x)\), welche die grösste in \(x\) enthaltene ganze Zahl bedeutet, durch den Ausdruck
\[
E\,(x)=x-\frac{1}{2}-\left(\!\!\left(x-\frac{1}{2}\right)\!\!\right), \tag*{(38)}
\]
in welchem nur, wenn \(x\) selbst eine ganze Zahl ist, statt \(E\,(x)\) wieder das arithmetische Mittel \(x-\frac{1}{2}\) aus \(E\,(x+0)\) und \(E\,(x-0)\) zu nehmen ist, so treten in den meisten dieser Formeln zuletzt nur noch Functionen von der Form
\[
R\,(x)=\sum(\!(\nu x)\!),\quad S(x)=\sum\left(\!\!\left(\nu x-\frac{1}{2}\right)\!\!\right) \tag*{(39)}
\]
auf, wo die Summationen sich auf alle diejenigen, nicht negativen ganzen Zahlen \(\nu\) beziehen, welche kleiner als der halbe Nenner von \(x\) sind; diese Functionen haben die Eigenschaften
\[
\begin{aligned}
&R\,(x)=R\,(x+1)=-\,R\,(-x)\\
&S\,(x)=S\,(x+1)=-\,S\,(-x)\\
&R\,(x)-\,S\,(x)=R\,(x')-S\,(x')=\frac{1}{2}\,h\,,
\end{aligned} \tag*{(40)}
\]
wo \(h\) den Ueberschuss der Anzahl der positiven Glieder \((\!(\nu x)\!)\) über die der negativen bedeutet, und stehen in folgenden Beziehungen zu der Function \(D\,(x)\). Allgemein ist nach (36)
\[
6\,S\,(x')=D\,(2x)-2\,D\,(x)\,. \tag*{(41)}
\]

Hat die Zahl \(x\) einen \textls{geraden} Nenner \(n\), so ist
\[
\begin{aligned}
&R\,(x)=-\,S\,(x)=\frac{1}{4}\,h=\frac{1}{3}\,D\,(x)-\frac{1}{6}\,D\,(2\,x)\,,\\
&R\left(\frac{x}{2}\right)+R\left(\frac{x+1}{2}\right)=2\,R\,(x)\,.
\end{aligned} \tag*{(42)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0494}{XXVIII-D}{478}\WHead{L}{478}{Erläuterungen zu den Fragmenten XXVIII.}}%
\Folio{R-0494}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0494}{478}}%
Hat aber die Zahl \(x\) einen \textls{ungeraden} Nenner \(n\), so zerfallen die Zahlen \(y\), welche der Bedingung \(2y\equiv x\) genügen, also \(\equiv\frac{1}{2}\,x\) oder \(\equiv\frac{1}{2}\,(x+1)\) sind, in zwei Classen von Zahlen, von denen diejenigen, welche denselben Nenner \(n\) haben, mit \(x_1\), die übrigen mit \(x_2\) bezeichnet werden sollen; die letzteren haben den Nenner \(2n\). Dann ist
\[
R\,(x_2)=R\,(x)-S\,(x)=2R\,(x)-S\,(2x) \tag*{(43)}
\]
und
\[
\begin{aligned}
D\,(x)\;\; &=6R\,(x_2)-4R\,(x)-4R\,(x')\\
D\,(2x) &=6R\,(x_2)-8R\,(x)-2R\,(x')\\
D\,(x_1)\; &=6R\,(x_2)-2R\,(x)-8R\,(x')\\
D\,(x_2) &=6R\,(x_2)-2R\,(x)-2R\,(x')\,,
\end{aligned} \tag*{(44)}
\]
wodurch wieder die obige Bedingung
\[
D\,(2x)+D\,(x_1)+D\,(x_2)=3D\,(x) \tag*{(45)}
\]
erfüllt wird. Die Uebereinstimmung der drei ersten Darstellungen in (44) ergiebt sich aus den früheren Eigenschaften von \(R\,(x)\) mit Rücksicht auf die Beziehungen
\[
x_1\equiv x_2+\frac{1}{2}\equiv(2x')'\,;\quad \left(x+\frac{1}{2}\right)'\equiv(4x)'+\frac{1}{2}\,;\quad (x_2)'\equiv(x')_2\,;
\]
und umgekehrt ist
\[
\begin{aligned}
6R\,(x) &=3D\,(x)-2D\,(2x)-D\,(x_1) &&=\;\;D\,(x_2)-D\,(2x)\\
6R\,(x') &=3D\,(x)-D\,(2x)\;\,-2D\,(x_1) &&=\;\;D\,(x_2)-D\,(x_1)\\
6R\,(x_2) &=5D\,(x)-2D\,(2x)-2D\,(x_1) &&=2D\,(x_2)-D\,(x)\,.
\end{aligned} \tag*{(46)}
\]
Die Herleitung dieser und zahlreicher anderer Relationen, welche alle in naher Beziehung zu der Theorie der quadratischen Reste stehen, müssen wir uns aber für eine andere Gelegenheit versparen.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0495,level=1]{XXIX. A fragment on analysis situs}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0495}{XXIX}{479}\WHead{N}{}{}}%
\Folio{R-0495}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0495}{479}}%
\begin{center}
{\Large XXIX.}
\end{center}
\begin{center}
{\large Fragment aus der Analysis Situs.}
\end{center}

Zwei Einstrecke werden derselben oder verschiedenen Gruppen zugerechnet, je nachdem das eine stetig in das andere übergehen kann oder nicht.

Je zwei Einstrecke, welche durch dasselbe Punktepaar begrenzt werden, bilden zusammen ein zusammenhängendes unbegrenztes Einstreck und zwar kann dies die ganze Begrenzung eines Zweistrecks bilden oder nicht, je nachdem sie derselben oder verschiedenen Gruppen angehören.

Ein inneres, zusammenhängendes, unbegrenztes Einstreck kann, einmal genommen, entweder zur ganzen Begrenzung eines innern Zweistrecks ausreichen oder nicht.

\WRule

Es seien \(a_1, a_2, \Wdots{2}, a_m\) \(m\) innere zusammenhängende unbegrenzte \(n\)-Strecke, welche, einmal genommen, weder einzeln noch in Verbindung ein inneres \((n+1)\)-Streck vollständig begrenzen können, und \(b_1, b_2, \Wdots{2}, b_m\) \(m\) ebenso beschaffene \(n\)-Strecke, deren jedes mit einem oder einigen der \(a\) zusammengenommen ein inneres \((n+1)\)-Streck vollständig begrenzen kann, so kann jedes innere zusammenhängende \(n\)-Streck, welches mit den \(a\) die ganze Begrenzung eines inneren \((n+1)\)-Strecks bilden kann, dies auch mit den \(b\) und umgekehrt.

Bildet irgend ein unbegrenztes inneres \(n\)-Streck mit den \(a\) zusammengenommen die ganze Begrenzung eines inneren \((n+1)\)-Strecks, so können in Folge der Voraussetzungen die \(a\) nach und nach eliminirt und durch die \(b\) ersetzt werden.

Ein \(n\)-Streck \(A\) heisst in ein anderes \(B\) veränderlich, wenn durch \(A\) und durch Stücke von \(B\) ein inneres \((n+1)\)-Streck vollständig begrenzt werden kann.

Wenn im Innern einer stetig ausgedehnten Mannigfaltigkeit mit Hülfe von \(m\) festen, für sich nicht begrenzenden, \(n\)-Streckstücken jedes unbegrenzte \(n\)-Streck begrenzend ist, so hat diese Mannigfaltigkeit einen \((m+1)\)-fachen Zusammenhang \(n\)ter Dimension.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0496}{XXIX}{480}\WHead{L}{480}{XXIX. Fragment ans der Analysis Situs.}}%
\Folio{R-0496}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0496}{480}}%
Eine stetig ausgedehnte zusammenhängende Mannigfaltigkeit heisst einfach zusammenhängend, wenn der Zusammenhang jeder Dimension einfach ist.

Ein Querschnitt einer begrenzten stetig ausgedehnten Mannigfaltigkeit \(A\) heisst jede im Innern derselben verlaufende zusammenhängende Mannigfaltigkeit \(B\) von weniger Dimensionen, deren Begrenzung ganz in die Begrenzung von \(A\) fällt.

Der Zusammenhang eines \(n\)-Strecks wird durch jeden einfach zusammenhängenden \((n-m)\)-streckigen Querschnitt entweder in der \(m\)ten Dimension um 1 erniedrigt oder in der \((m-1)\)ten Dimension um 1 erhöht.

Der Zusammenhang \(\mu\)ter Dimension kann nur geändert werden, indem entweder unbegrenzte nicht begrenzende \(\mu\)-Strecke in begrenzte oder begrenzende in nicht begrenzende verwandelt werden, ersteres in sofern zur Begrenzung eines \(\mu\)-Strecks, letzteres in sofern zur Begrenzung eines \((\mu+1)\)-Strecks neue Theile hinzukommen.

\bigskip

\noindent\textbf{Abhängigkeit des Zusammenhangs der Begrenzung \(B\) einer stetig ausgedehnten Mannigfaltigkeit \(A\) von dem Zusammenhang derselben.}

Die unbegrenzten innerhalb \(B\) nicht begrenzenden Vielstrecke zerfallen in solche, welche innerhalb \(A\) nicht begrenzen, und solche, welche innerhalb \(A\) begrenzen. Untersuchen wir zunächst, wie der Zusammenhang von \(B\) durch einen einfach zusammenhängenden Querschnitt von \(A\) geändert wird.

\(A\) sei von der \(n\)ten, der Querschnitt \(q\) von der \(m\)ten Dimension, \(a\) eine Hülle eines Punktes von \(q\) von der \((n-1-m)\)ten Dimension, welche \(q\) nicht schneidet, \(p\) die Begrenzung von \(q\).

Der Zusammenhang von \(A\) wird in der \((n-1-m)\)ten Dimension um 1 vermehrt, wenn \(a\) innerhalb \(A'\) nicht begrenzt, in der \((n-m)\)ten Dimension um 1 vermindert, wenn \(a\) innerhalb \(A'\) begrenzt,
\begin{align*}
A'-A &= \begin{pmatrix} m+1\\ +1\end{pmatrix} \text{ wenn } a \text{ innerhalb } A' \text{ nicht begrenzt}\WRight{(\(\alpha\))}\\
&= \begin{pmatrix} m\\ -1\end{pmatrix} \text{ wenn } a \text{ innerhalb } A' \text{ begrenzt}\WRight{(\(\beta\))}
\end{align*}
\noindent\hspace*{.2\linewidth}\Wrowdots{17}{.6\linewidth}\WMark{*)}\PrintNote{R-0496-1}{480}{\WMark{*)}\, Es finden sich im Manuscript hier noch einige Zeichen, deren Bedeutung und Zusammenhang ich nicht entziffern konnte.}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0497}{XXIX}{481}\WHead{R}{481}{XXIX. Fragment aus der Analysis Situs.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{31}}%
\Folio{R-0497}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0497}{481}}%
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{@{}lcc@{}}
&\multicolumn{2}{c}{\text{Aenderung}}\\
&\text{von } A &\text{von } B\\
\begin{aligned}&\text{I.}\ a\ \text{innerhalb}\ A'\text{ nicht begrenzend}\\&\phantom{\text{I.}}\ a\ \text{innerhalb}\ B'\text{ nicht begrenzend}\\&\phantom{\text{I.}}\ \text{folglich }p\ \text{innerhalb}\ B\text{ begrenzend}.\end{aligned} & \begin{pmatrix}m+1\\+1\end{pmatrix} & \begin{pmatrix}n-m-1&m\\+1&+1\end{pmatrix}\\[3pt]
\begin{aligned}&\text{II.}\ a\ \text{innerhalb}\ A'\text{ begrenzend}\\&\phantom{\text{II.}}\ a\ \text{innerhalb}\ B'\text{ nicht begrenzend}\\&\phantom{\text{II.}}\ \text{folglich }p\ \text{innerhalb}\ B\text{ begrenzend}.\end{aligned} & \begin{pmatrix}m\\-1\end{pmatrix} & \begin{pmatrix}n-m-1&m\\+1&+1\end{pmatrix}\\[3pt]
\begin{aligned}&\text{III.}\ a\ \text{innerhalb}\ A'\text{ begrenzend}\\&\phantom{\text{III.}}\ a\ \text{innerhalb}\ B'\text{ begrenzend}\\&\phantom{\text{III.}}\ \text{folglich }p\ \text{innerhalb}\ B\text{ nicht begrenzend}.\end{aligned} & \begin{pmatrix}m\\-1\end{pmatrix} & \begin{pmatrix}n-m&m-1\\-1&-1\end{pmatrix}
\end{array}
\]
}

\WRule

Zwei Vielstreckstheile (Raumtheile) heissen zusammenhängend oder einem Stück gehörig, wenn sich von einem inneren Punkt des einen durch das Innere des Vielstrecks (Raumes) eine Linie nach einem inneren Punkt des andern ziehen lässt.

\bigskip

\begin{center}
\textbf{Lehrsätze aus der Theoria Situs.}
\end{center}

(1.) Ein Vielstreck von weniger als \(n-1\) Dimensionen kann nicht Theile eines \(n\)-Strecks von einander scheiden. Ein zusammenhängendes \(n\)-Streck hat entweder die Eigenschaft, durch jeden \((n-1)\)-streckigen Querschnitt in Stücke zu zerfallen oder nicht. Den Inbegriff der ersteren bezeichnen wir durch \(a\).

Wird ein unter \(a\) gehöriges \(n\)-Streck durch einen \((n-2)\)-streckigen Querschnitt in ein anderes verwandelt, so ist dies zusammenhängend und gehört entweder zu \(a\) oder nicht.

Diejenigen \(n\)-Strecke \(a\), welche durch jeden \((n-2)\)-streckigen Querschnitt unter die Nicht-\(a\) versetzt werden, bezeichnen wir durch \(a_1\).

(2.) Wird ein Vielstreck \(A\) durch einen \(\mu\)-streckigen Querschnitt in ein anderes \(A'\) verwandelt, so bildet jeder Querschnitt von mehr als \(\mu+1\) Dimensionen von \(A\) einen Querschnitt von \(A'\) und umgekehrt.

Wird eins der \(n\)-Strecke \(a_1\) durch einen \((n-3)\)-streckigen Querschnitt in ein anderes verwandelt, so gehört dies zu den \(a\,(2)\), kann aber entweder zu den \(a_1\) gehören oder nicht.

Diejenigen unter den \(a_1\), welche durch jeden \((n-3)\)-streckigen Querschnitt unter die Nicht-\(a_1\) versetzt werden, bezeichnen wir durch \(a_2\).

Fährt man auf diese Weise fort, so erhält man zuletzt eine Kategorie \(a_{n-2}\) von \(n\)-Strecken, welche diejenigen der \(a_{n-3}\) umfasst, die durch jeden einstreckigen (linearen) Querschnitt unter die Nicht-\(a_{n-3}\) versetzt werden. Diese \(n\)-Strecke \(a_{n-2}\) nennen wir einfach%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0498}{XXIX}{482}\WHead{L}{482}{XXIX. Fragment aus der Analysis Situs.}}%
\Folio{R-0498}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0498}{482}}%
zusammenhängend. Die \(n\)-Strecke \(a_\mu\) sind also einfach zusammenhängend, in sofern von Querschnitten von \(n-\mu-2\) oder weniger Dimensionen abgesehen wird und sollen bis zur \((n-\mu-2)\)ten Dimension einfach zusammenhängend genannt werden\WMark{*)}\PrintNote{R-0498-1}{482}{\WMark{*)}\, In Uebereinstimmung mit dem Folgenden sollten wohl die \(n\)-Strecke \(a_\mu\) als zusammenhängend bis zur \((n-\mu-1)\)ten Dimension bezeichnet sein.}.

Ein \(n\)-Streck, welches nicht bis zur \((n-1)\)ten Dimension einfach zusammenhängend ist, kann durch einen \((n-1)\)-streckigen Querschnitt zerlegt werden, ohne in Stücke zu zerfallen. Das entstandene \(n\)-Streck kann, wenn es nicht bis zur \((n-1)\)ten Dimension einfach zusammenhängend ist, durch einen ähnlichen Querschnitt weiter zerlegt werden, und offenbar lässt sich dies Verfahren fortsetzen, so lange man nicht zu einem bis zur \((n-1)\)ten Dimension einfach zusammenhängenden gelangt ist. Die Anzahl der Querschnitte, durch welche eine solche Zerlegung des \(n\)-Strecks in ein bis zur ersten Dimension einfach zusammenhängendes bewerkstelligt wird, kann zwar nach der Wahl derselben verschieden ausfallen, offenbar aber muss sie für eine Gattung von Zerlegungen am kleinsten werden\WMark{**)}\PrintNote{R-0498-2}{482}{\WMark{**)}\, Zu erwähnen ist zu diesem Fragmente in\Sic{115} Aufsatz von Betti (Sopra gli spazi di un numero qualunque di dimensioni, Annali di Matematica ser. 2, vol. IV, 1871) der mir zur Zeit des Erscheinens der ersten Auflage von Riemann's Werken noch nicht bekannt war, und der verwandte Gedanken und Ausführungen enthält.\par \hfill W.\hspace*{.06\linewidth}}.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0499,level=1]{XXX. Convergence of the multiple theta series}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0499}{XXX}{483}\WHead{N}{}{}\WSig{}{31*}}%
\Folio{R-0499}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0499}{483}}%
\begin{center}
{\Large XXX.}\par\medskip
{\large Convergenz der \(p\)-fach unendlichen Theta-Reihe.\WMark{*)}\PrintNote{R-0499-1}{483}{\WMark{*)}\, Diese und die folgende Abhandlung sind einer Vorlesung entnommen, welche \textls{Riemann} in den Jahren 1861 und 1862 gehalten hat. Der Bearbeitung liegt ein von G. \textls{Roch} geführtes Heft zu Grunde.}}
\end{center}

Es kann die Untersuchung der Convergenz einer unendlichen Reihe mit positiven Gliedern immer reducirt werden auf die Untersuchung eines bestimmten Integrals nach folgendem Satz:

Es sei
\[ a_1 + a_2 + a_3 + \cdots \]
\noindent eine Reihe mit positiven abnehmenden Gliedern, ferner \(f(x)\) eine mit wachsendem \(x\) abnehmende Function, so ist:
\[ f(\alpha) > \int\limits_{\alpha}^{\alpha+1} f(x)\,dx > f(\alpha+1) \]
\noindent und mithin:
\[ f(0)+f(1)+\cdots+f(n) > \int\limits_{0}^{n+1} f(x)\,dx > f(1)+f(2)+\cdots+f(n+1) \]
\noindent Die Reihe
\[ f(0)+f(1)+f(2)+\cdots \]
\noindent convergirt und divergirt daher gleichzeitig mit dem Integral
\[ \int\limits_{0}^{\infty} f(x)\,dx. \]
\noindent Ist nun \(f(n)\) positiv und \(a_n < f(n)\), so wird die Reihe:
\[ a_1 + a_2 + a_3 + \cdots \]
\noindent ebenfalls convergiren, sobald jenes Integral convergirt. Daraus folgt der Satz:

Ist \(a_n < f(x)\), sobald \(n \geqq x\) ist, so convergirt die Reihe \(\Wsum a_n\), sobald das Integral \(\int\limits_{0}^{\infty} f(x)\,dx\) convergirt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0500}{XXX}{484}\WHead{L}{484}{XXX. Convergenz der \(p\)-fach unendlichen Theta-Reihe.}}%
\Folio{R-0500}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0500}{484}}%
Setzt man nun \(x = \varphi(y)\), \(f(x) = f(\varphi(y)) = F(y)\), so erhält man
\[ \int\limits_{0}^{\infty} f(x)\,dx = \int F(y)\,\varphi'(y)\,dy. \]

Wenn nun die beiden Variablen \(x, y\) gleichzeitig ab- und zunehmen (und zwar bis unendlich), so wird nach den gemachten Voraussetzungen mit wachsendem \(y\) \(F(y)\) abnehmen, \(\varphi(y)\) wachsen. Darnach gehen die oben gefundenen Bedingungen der Convergenz in folgende über:

Die Reihe \(\Wsum a_n\) convergirt, wenn für \(n \geqq \varphi(y)\) \(a_n < F(y)\), oder, was dasselbe ist, wenn für \(a_n \geqq F(y)\) \(n < \varphi(y)\) ist und das Integral
\[ \int\limits_{b}^{\infty} F(y)\,\varphi'(y)\,dy \]
\noindent convergirt.

Ist nun \(a_n > F(y)\), so sind es auch \(a_1, a_2, \Wdots{2}, a_{n-1}\). Ist also \(a_{n+1} < F(y)\), so ist \(n\) die Anzahl der Reihenglieder, welche grösser als \(F(y)\) sind. Daher lässt sich der Satz auch so ausdrücken:

Sind \(F(y), \varphi(y)\) zwei Functionen, von denen die erste mit wachsendem \(y\) abnimmt, die zweite (ins Unendliche) zunimmt, und ist die Anzahl der Glieder einer Reihe mit positiven Gliedern, die gleich oder grösser als \(F(y)\) sind, kleiner als \(\varphi(y)\), so convergirt die Reihe, wenn das Integral \(\int\limits_{b}^{\infty} F(y)\,\varphi'(y)\,dy\) convergirt.

Es sollen nun solche Functionen für die \(p\)-fach unendliche \(\vartheta\)-Reihe
\[ \left(\sum_{-\infty}^{\infty}{}_{m}\right)^{p} e^{\Wsum\limits_{1}^{p}{}^{\iota}\,\Wsum\limits_{1}^{p}{}^{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} + 2\Wsum\limits_{1}^{p}{}^{\iota} m_\iota\, v_\iota} \]
\noindent aufgesucht werden, in der wir, ohne die Allgemeinheit zu beeinträchtigen, zunächst voraussetzen können, die Grössen \(a_{\iota,\iota'}\) und \(v_\iota\) seien reell.

Das allgemeine Glied dieser Reihe:
\[ e^{\Wsum\limits_{1}^{p}{}^{\iota}\,\Wsum\limits_{1}^{p}{}^{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} + 2\Wsum\limits_{1}^{p}{}^{\iota} m_\iota\, v_\iota} \]
\noindent ist grösser als \(e^{-h^2}\), wenn
\[ -\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} - 2\sum_{1}^{p}{}^{\iota} m_\iota\, v_\iota < h^2. \]
\noindent Für unsern Zweck kommt es also darauf an, festzustellen, wie viele Combinationen der ganzen Zahlen \(m_1, m_2, \Wdots{2}, m_p\) dieser Ungleichung genügen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0501}{XXX}{485}\WHead{R}{485}{XXX. Convergenz der \(p\)-fach unendlichen Theta-Reihe.}}%
\Folio{R-0501}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0501}{485}}%
Zu dem Ende betrachten wir zunächst das mehrfache bestimmte Integral
\[ A = \int\int\cdots\int dx_1\,dx_2\Wdots{2}dx_p, \]
\noindent dessen Begrenzung gegeben ist durch die Ungleichung
\[ -\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota}\Sic{116} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} < 1. \]
\noindent Das Integral wird immer, und nur dann einen endlichen Werth haben, wenn die homogene Function zweiten Grades
\[ -\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota}\Sic{117} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} \]
\noindent in eine Summe von \(p\) positiven Quadraten zerlegt werden kann. Denn ist
\[ -\sum\sum a_{\iota,\iota'}\,x_\iota\, x_{\iota'} = t_1^2 + t_2^2 + \cdots + t_p^2, \]
\noindent so ist die Begrenzung des Integrals bestimmt durch die Ungleichung
\[ t_1^2 + t_2^2 + \cdots + t_p^2 < 1 \]
\noindent und das Integral \(A\) wird:
\[ A = \int\int\cdots\int\Bigl(\sum\pm\frac{\partial x_1}{\partial t_1}\,\frac{\partial x_2}{\partial t_2}\cdots\frac{\partial x_p}{\partial t_p}\Bigr)dt_1\,dt_2\Wdots{3}dt_p. \]
\noindent Die Functionaldeterminante ist eine endliche Constante und von den Variablen \(t\) kann keine absolut grösser als 1 werden.

Wären andererseits die \(t^2\) nicht alle positiv, oder würden einige in der transformirten Form fehlen, so würden im Integral \(A\) auch unendliche Werthe von \(t\) vorkommen und somit \(A\) selbst unendlich werden.

Dieses Ergebniss wird in Nichts geändert, wenn wir statt der oben angenommenen Begrenzung des Integrals \(A\) die folgende nehmen:
\[ -\sum_{\iota}\sum_{\iota'} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} - 2\sum_{\iota}\alpha_\iota\, x_\iota < 1, \]
\noindent wenn die \(\alpha_\iota\) beliebige reelle Grössen sind. Betrachten wir nun die Ungleichung
\[ -\sum_{\iota}\sum_{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} - 2\sum_{\iota} v_\iota\, m_\iota < h^2, \]
\noindent oder, indem wir \(\frac{m_\iota}{h} = x_\iota\) setzen,
\[ -\sum_{\iota}\sum_{\iota'} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} - 2\sum_{\iota}\frac{v_\iota}{h}\,x_\iota < 1, \]
\noindent so folgt zunächst, dass für jedes endliche \(h\) nur eine endliche Anzahl von Combinationen der ganzen Zahlen \(m_1, m_2, \Wdots{2}, m_p\) dieser Ungleichung genügt, denn die \(x_\iota\) müssen alle innerhalb gewisser endlicher Grenzen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0502}{XXX}{486}\WHead{L}{486}{XXX. Convergenz der \(p\)-fach unendlichen Theta-Reihe.}}%
\Folio{R-0502}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0502}{486}}%
bleiben, und innerhalb solcher Grenzen giebt es nur eine endliche Anzahl rationaler Zahlen mit gegebenem Nenner \(h\).

Es sei also \(\mathfrak{Z}_h\) die Anzahl der zulässigen Combinationen der Zahlen \(m\).

Betrachtet man nun die über alle diese Combinationen erstreckte Summe
\[ \sum_{m_1,\, m_2,\, \Wdots{2},\, m_p}\;\int\limits_{\frac{m_1}{h}}^{\frac{m_1+1}{h}}dx_1\;\int\limits_{\frac{m_2}{h}}^{\frac{m_2+1}{h}}dx_2\Wdots{3}\int\limits_{\frac{m_p}{h}}^{\frac{m_p+1}{h}}dx_p = \frac{\mathfrak{Z}_h}{h^p}, \]
\noindent so ist dieselbe für jedes endliche \(h\) endlich und nähert sich mit unendlich wachsendem \(h\) der Grenze \(A\), von der wir nachgewiesen haben, dass sie gleichfalls endlich ist, falls die Function \(-\Wsum\limits_{\iota}\Wsum\limits_{\iota'}a_{\iota,\iota'}\,x_\iota\, x_{\iota'}\) durch \(p\) positive Quadrate darstellbar ist. Setzt man diese Summe daher gleich \(A+k\), so ist \(k\) eine endliche Grösse, die mit unendlich wachsendem \(h\) gegen 0 convergirt. Es ist also
\[ \mathfrak{Z}_h = (A+k)\,h^p, \]
\noindent und dies ist die Anzahl \(n\) der Glieder der Theta-Reihe, welche \(> e^{-h^2}\) sind. Es ist sonach
\[ n < (A+K)\,h^p, \]
\noindent worin \(K\) eine Constante ist, der man, wenn man nur das \(h\), von dem man ausgeht, gross genug annimmt, einen beliebig kleinen Werth ertheilen kann. Die Functionen \(F(y), \varphi(y)\) können also folgendermassen angenommen werden
\[ F(y) = e^{-y^2},\quad \varphi(y) = (A+K)\,y^p \]
\noindent und da das Integral
\[ \int\limits_{b}^{\infty} e^{-y^2}(A+K)\,py^{p-1}\,dy \]
\noindent convergirt, so gilt das gleiche von der \(\vartheta\)-Reihe unter der angegebenen Voraussetzung. Hieraus schliesst man: \textls{Die} \(p\)\textls{-fach unendliche Theta-Reihe convergirt für alle Werthe der Variablen} \(v_1, v_2, \Wdots{2}, v_p\), \textls{falls der reelle Theil der quadratischen Form im Exponenten wesentlich negativ ist.}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0503,level=1]{XXXI. On the theory of Abelian functions}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0503}{XXXI}{487}\WHead{N}{}{}}%
\Folio{R-0503}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0503}{487}}%
\begin{center}
{\Large XXXI.}

{\large Zur Theorie der \textls{Abel}'schen Functionen.}
\end{center}

Es sei \((e_1, e_2, \Wdots{2}, e_p)\) ein Grössensystem, welches die Eigenschaft hat, dass
\[
\vartheta(e_1, e_2, \Wdots{2}, e_p) = 0
\]
\noindent ist. Nach Art. 23 der Abhandlung über die Theorie der \textls{Abel}'schen Functionen (S. 134) lässt sich unter dieser Voraussetzung die Congruenz befriedigen
\[
(e_1, e_2, \Wdots{2}, e_p) \equiv \left(\sum_{1}^{p-1} \alpha_1^{(\nu)}, \Wdots{3}, \sum_{1}^{p-1} \alpha_p^{(\nu)}\right) \equiv \left(-\sum_{p}^{2p-2} \alpha_1^{(\nu)}, \Wdots{2}, -\sum_{p}^{2p-2} \alpha_p^{(\nu)}\right)
\]
\noindent durch gewisse Punkte \(\eta_1, \eta_2, \Wdots{2}, \eta_{2p-2}\), welche durch eine Gleichung \(\varphi = 0\) verknüpft sind. Sind daher \(u_\mu\) und \(u'_\mu\) die Werthe, welche die Integrale erster Gattung \(u_\mu\) für zwei unbestimmte Werthsysteme \(s, z\) und \(s_1, z_1\) annehmen, so verschwindet die Function
\[
\vartheta(u_1 - u'_1 - e_1, \Wdots{3}, u_p - u'_p - e_p)
\]
\noindent als Function von \(s, z\) betrachtet für \((s, z) = (s_1, z_1)\) und in den \(p - 1\) Punkten \(\eta_1, \eta_2, \Wdots{2}, \eta_{p-1}\), als Function von \(s_1, z_1\) betrachtet für \((s_1, z_1) = (s, z)\) und in den Punkten \(\eta_p, \Wdots{2}, \eta_{2p-2}\). Ist also \((f_1, f_2, \Wdots{2}, f_p)\) ein Grössensystem von denselben Eigenschaften wie \((e_1, e_2, \Wdots{2}, e_p)\), so wird die Function
\[
\frac{\vartheta(u_1 - u'_1 - e_1, \Wdots{2})\,\vartheta(u_1 - u'_1 + e_1, \Wdots{2})}{\vartheta(u_1 - u'_1 - f_1, \Wdots{2})\,\vartheta(u_1 - u'_1 + f_1, \Wdots{2})}, \tag*{(1)}
\]
\noindent die sowohl in Bezug auf \(s, z\) als in Bezug auf \(s_1, z_1\) rational ist, in je einem durch eine Gleichung \(\varphi = 0\) verknüpften Punktsystem unendlich gross und unendlich klein von der ersten Ordnung werden, und wird daher darstellbar sein in der Form
\[
\frac{\displaystyle\sum_{1}^{p} c_\nu\,\varphi_\nu(s, z)\quad\sum_{1}^{p} c_\nu\,\varphi_\nu(s_1, z_1)}{\displaystyle\sum_{1}^{p} b_\nu\,\varphi_\nu(s, z)\quad\sum_{1}^{p} b_\nu\,\varphi_\nu(s_1, z_1)}, \tag*{(2)}
\]
worin die Coefficienten \(b, c\) von \(s, z\) und \(s_1, z_1\) unabhängig sind.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0504}{XXXI}{488}\WHead{L}{488}{XXXI. Zur Theorie der Abel'schen Functionen.}}%
\Folio{R-0504}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0504}{488}}%
Wenn nun die Grössensysteme \(e, f\) die Eigenschaft haben, dass
\[
\begin{aligned}
(e_1, e_2, \Wdots{2}, e_p) &\equiv (-e_1, -e_2, \Wdots{2}, -e_p)\\
(f_1, f_2, \Wdots{2}, f_p) &\equiv (-f_1, -f_2, \Wdots{2}, -f_p)
\end{aligned} \tag*{(3)}
\]
\noindent ist, so fallen die Punkte, in denen die Function (1) oder (2) Null resp. unendlich wird, paarweise zusammen und wir erhalten eine Function, welche nur in \(p - 1\) Punkten unendlich gross und unendlich klein von der zweiten Ordnung wird. Hiernach ist die Function
\[
\sqrt{\frac{\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)\qquad\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s_1, z_1)}{\sum\limits_{1}^{p} b_\nu\,\varphi_\nu(s, z)\qquad\sum\limits_{1}^{p} b_\nu\,\varphi_\nu(s_1, z_1)}}
\]
\noindent wie die Fläche \(T'\) verzweigt und nimmt beim Ueberschreiten der Querschnitte Factoren an, welche \(= \pm 1\) sind. Die auf diese Weise bestimmten Functionen
\[
\sqrt{\textstyle\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)},
\]
\noindent welche in \(p - 1\) Punkten unendlich klein in der ersten Ordnung werden, heissen \textls{Abel'sche Functionen}. Sie entstehen aus den Functionen \(\varphi\) durch paarweises Zusammenfallen der 0-Punkte und Wurzelziehen. Die Anzahl dieser Functionen ist im Allgemeinen eine endliche.

Es verlangt nämlich die Congruenz (3), dass die Grössensysteme \(e, f\) von der Form seien
\[
\left(\varepsilon'_1\frac{\pi i}{2} + \tfrac{1}{2}\,\varepsilon_1 a_{1,1} + \Wcdots{2} + \tfrac{1}{2}\,\varepsilon_p a_{p,1}, \Wdots{4}, \varepsilon'_p\frac{\pi i}{2} + \tfrac{1}{2}\,\varepsilon_1 a_{1,p} + \Wcdots{2} + \tfrac{1}{2}\,\varepsilon_p a_{p,p}\right),
\]
\noindent worin die \(\varepsilon, \varepsilon'\) ganze Zahlen bedeuten, welche auf ihre kleinsten Reste (modulo 2) reducirt werden können. Die Bedingung \(\vartheta(e_1, e_2, \Wdots{2}, e_p) = 0\) wird durch ein solches Grössensystem im Allgemeinen nur erfüllt, wenn
\[
\varepsilon_1\varepsilon'_1 + \varepsilon_2\varepsilon'_2 + \Wcdots{2} + \varepsilon_p\varepsilon'_p \equiv 1\quad\Wmod{2} \tag*{(4)}
\]
\noindent ist. Solcher Zahlensysteme \(\varepsilon, \varepsilon'\) existiren aber \(2^{p-1}(2^p - 1)\), und so gross ist daher auch im Allgemeinen die Zahl der \textls{Abel}'schen Functionen. Der Zahlencomplex
\[
\left(\begin{array}{@{}l@{}}
\varepsilon_1, \varepsilon_2, \Wdots{2}, \varepsilon_p\\
\varepsilon'_1, \varepsilon'_2, \Wdots{2}, \varepsilon'_p
\end{array}\right)
\]
\noindent heisst die \textls{Charakteristik} der Function
\[
\sqrt{\textstyle\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)}
\]
\noindent und wird mit
\[
\left(\sqrt{\textstyle\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)}\right)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0505}{XXXI}{489}\WHead{R}{489}{XXXI. Zur Theorie der Abel'schen Functionen.}}%
\Folio{R-0505}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0505}{489}}%
\noindent bezeichnet. Man nennt die Charakteristik ungerade, wenn die Congruenz (4) erfüllt ist, sonst gerade. Die Anzahl der geraden Charakteristiken beträgt \(2^{p-1}(2^p + 1)\) und diesen entsprechen im Allgemeinen keine \textls{Abel}'schen Functionen.

Unter der Summe zweier Charakteristiken versteht man die Charakteristik, welche durch Addition entsprechender Elemente entsteht, wonach die Elemente immer auf 0 oder 1 reducirt werden können. Summe und Differenz zweier Charakteristiken sind daher identisch.

\WRule[.16\linewidth]

Es soll nun zunächst die Gleichung \(F(s, z) = 0\) durch Einführung neuer Variablen in eine symmetrische Form gebracht werden. Ist \(p \mathrel{\overset{=}{>}} 3\), so existiren mindestens drei von einander linear unabhängige Functionen \(\varphi\), und man kann daher die Gleichung \(F(s, z) = 0\) umformen durch Einführung der Variablen
\[
\xi = \tfrac{\varphi_1}{\varphi_3},\quad \eta = \tfrac{\varphi_2}{\varphi_3}
\]
\noindent (falls zwischen diesen keine identische Gleichung besteht, was im Allgemeinen nicht der Fall ist).

Genügen die Functionen \(\varphi_1, \varphi_2, \varphi_3\) nicht besonderen Bedingungen, so gehören zu jedem Werth von \(\xi\) \(2p - 2\) Werthe von \(\eta\) und umgekehrt, da jede der beiden Functionen
\[
\varphi_1 - \xi\varphi_3,\ \varphi_2 - \eta\varphi_3
\]
\noindent für ein constantes \(\xi\), resp. \(\eta\) in \(2p - 2\) Punkten verschwindet. Die resultirende Gleichung \(F(\xi, \eta) = 0\) ist also in Bezug auf jede der Variablen vom Grade \(2p - 2\). Da ausserdem dieser Grad erhalten bleiben muss, wenn für \(\xi, \eta\) irgend eine lineare Substitution gemacht wird, so kann in dieser Gleichung kein Glied in Bezug auf \(\xi, \eta\) zusammengenommen die \((2p - 2)\)te Dimension übersteigen. Die übrigen Functionen \(\varphi\) werden, durch \(\xi, \eta\) ausgedrückt, in Functionen übergehen, in denen kein Glied die \((2p - 5)\)te Dimension überschreiten kann, wie man daraus erkennt, dass \(\displaystyle\int\frac{\varphi}{\frac{\partial F}{\partial \xi}}\,d\eta\) endlich bleiben muss für unendliche Werthe von \(\xi\) und \(\eta\).

Die Anzahl der Constanten, die in einer solchen Function \((2p - 5)\)ten Grades vorkommen, ist \(= (p - 2)\,(2p - 3)\). Bestimmt man \(r\) von ihnen so, dass die Functionen \(\varphi\) für die \(r\) Werthepaare \((\gamma, \delta)\), wo \(\frac{\partial F}{\partial \xi}, \frac{\partial F}{\partial \eta}\) zugleich verschwinden, ebenfalls 0 werden, so müssen \(p\) Constanten übrig bleiben, da es \(p\) linear unabhängige Integrale erster Gattung giebt. Es ist demnach%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0506}{XXXI}{490}\WHead{L}{490}{XXXI. Zur Theorie der Abel'schen Functionen.}}%
\Folio{R-0506}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0506}{490}}%
\[
(p - 2)\,(2p - 3) = p + r
\]
\noindent und folglich:
\[
r = 2(p - 1)\,(p - 3).
\]

Zu demselben Ergebniss gelangt man auf folgendem Wege: Die Function \(\frac{\partial F}{\partial \xi}\) wird in \((2p - 2)\,(2p - 3)\) Punkten unendlich klein von der ersten Ordnung, und diese Zahl ist \(= \mathrm{w} + 2r\), wenn \(\mathrm{w}\) die Anzahl der einfachen Verzweigungspunkte ist. Andererseits ist (Theorie der \textls{Abel}'schen Functionen Art. 7, S. 113)
\[
\begin{aligned}
\mathrm{w} &= 2(n + p - 1),\quad n = 2p - 2,\\
\mathrm{w} &= 2(3p - 3),
\end{aligned}
\]
\noindent mithin:
\[
r = (p - 1)\,(2p - 3) - \tfrac{1}{2}\,\mathrm{w} = 2(p - 1)\,(p - 3).
\]

Werden nun sämmtliche Functionen \(\varphi\) durch \(\xi, \eta\) ausgedrückt, so müssen die beiden Gleichungen:
\[
\xi = \tfrac{\varphi_1}{\varphi_3},\quad \eta = \tfrac{\varphi_2}{\varphi_3}
\]
\noindent identisch werden, also:
\[
\varphi_1 = \xi\varphi_3,\quad \varphi_2 = \eta\varphi_3.
\]
\noindent Es muss mithin eine Function \(\varphi_3\) geben, die in Bezug auf \(\xi, \eta\) nur von der \((2p - 6)\)ten Dimension ist. Diese Function \(\varphi\) wird also für \((2p - 2)\,(2p - 6) = 2r\) der Gleichung \(F = 0\) genügende Werthepaare von \(\xi, \eta\) verschwinden und wird demnach nur in den \(r\) Punktpaaren \((\gamma, \delta)\) gleich Null werden können.

Endlich geht durch Einführung der neuen Variablen \(\xi = \frac{x}{z}\), \(\eta = \frac{y}{z}\) und Multiplication mit \(z^{2p-2}\) die Gleichung \(F = 0\) in eine homogene Gleichung vom Grade \(2p - 2\) für die drei Veränderlichen \(x, y, z\) über:
\[
F\overset{2p-2}{(x, y, z)} = 0.
\]

\WRule[.16\linewidth]

Wie wir gesehen haben, ist unter den Functionen \(\varphi\) eine von der \((2p - 6)\)ten Ordnung in Bezug auf \(\xi, \eta\); bezeichnen wir diese mit \(\psi\), so ist \(\frac{\varphi}{\psi}\) eine für endliche \(\xi, \eta\) immer endliche Function, die für unendliche \(\xi\) und \(\eta\) unendlich von der ersten Ordnung wird. Umgekehrt kann jede Function, die diese Eigenschaften hat, in der Form \(\frac{\varphi}{\psi}\) dargestellt werden. (Theorie der Abel'schen Functionen Art. 10, S. 118.)

Functionen, die für endliche Werthe von \(\xi, \eta\) endlich bleiben und%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0507}{XXXI}{491}\WHead{R}{491}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0507}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0507}{491}}%
für unendliche \(\xi, \eta\) unendlich in der zweiten Ordnung werden, sind in der Form darstellbar
\[
\frac{f(\xi,\eta)}{\psi},
\]
wo \(f(\xi, \eta)\) eine ganze Function von der \((2p-4)\)ten Dimension in \(\xi, \eta\) ist, die für die \(r\) Werthepaare \(\gamma, \delta\) verschwinden muss. Die Function \(f(\xi, \eta)\) enthält
\[
(p-1)(2p-3)-r=3p-3
\]
Constanten und kann daher (Abel’sche Functionen Art. 5, S. 107) jede Function von diesen Eigenschaften darstellen. Die Function \(f(\xi, \eta)\) wird, ausser in den \(r\) Werthepaaren \(\gamma, \delta\), in \(4p-4\) Punkten unendlich klein in der ersten Ordnung.

Zu diesen Functionen gehört jede Function zweiten Grades von den \(p-1\) Variablen \(\frac{\varphi}{\psi}\); eine solche enthält \(\frac{p\cdot p+1}{2}\) Constanten. Da aber die allgemeine Function \(\frac{f}{\psi}\) nur \(3p-3\) Constanten enthält, so müssen zwischen den \(p-1\) Variablen \(\frac{\varphi}{\psi}\)
\[
\frac{p\cdot p+1}{2}-3p+3=\frac{p-2\pdot p-3}{2}
\]
Gleichungen zweiten Grades bestehen, oder, was dasselbe ist, zwischen den \(p\) Functionen \(\varphi\) müssen \(\frac{p-2\pdot p-3}{2}\) \textls{homogene} Gleichungen zweiten Grades bestehen.\WMark{*)}\PrintNote{R-0507-1}{491}{\WMark{*)}\, Dieser Abschnitt ist erst in der neuen Auflage hinzugekommen.}

\WRule

Für den Fall \(p=3\) ist die Gleichung \(F(\xi,\eta)=0\) oder \(F(x,y,z)=0\) vom vierten Grad; es ist \(r=0\) und die Function \(\psi\) reducirt sich auf eine Constante. Keine der Functionen \(\varphi\) kann den ersten Grad übersteigen und der allgemeine Ausdruck dieser Functionen ist
\[
\varphi=c\xi+c'\eta+c'',
\]
oder, wo es nur auf die Verhältnisse solcher Functionen ankommt,
\[
\varphi=cx+c'y+c''z,
\]
worin \(c, c', c''\) Constanten sind. Jede Function \(\varphi\) wird in vier Punkten unendlich klein von der ersten Ordnung und es giebt 28 solcher Functionen, deren Nullpunkte paarweise zusammenfallen. Die Quadratwurzeln aus diesen sind die \textls{Abel}’schen Functionen und wir haben zu untersuchen, wie sich die Charakteristiken diesen 28 Functionen zuordnen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0508}{XXXI}{492}\WHead{L}{492}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0508}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0508}{492}}%
Führen wir als Variable \(x, y, z\) drei solche Functionen \(\varphi\) ein, welche zweimal unendlich klein in der zweiten Ordnung werden, so dass \(\sqrt{x}, \sqrt{y}, \sqrt{z}\) \textls{Abel}’sche Functionen sind, so hat die daraus hervorgehende Gleichung \(F(x,y,z)=0\) die Eigenschaft, in ein vollständiges Quadrat überzugehen, wenn \(x\) oder \(y\) oder \(z=0\) gesetzt werden. Es sei daher
\[
\begin{array}{l}
\text{für } x=0\,:\,F=(y-\alpha z)^2(y-\alpha'z)^2\\
\text{für } y=0\,:\,F=(z-\beta x)^2(z-\beta'x)^2\\
\text{für } z=0\,:\,F=(x-\gamma y)^2(x-\gamma'y)^2.
\end{array}
\]
Sind nun \(a, b, c\) die Coefficienten von \(x^4, y^4, z^4\) in \(F(x, y, z)\), so ist:
\[
\alpha\alpha'=\pm\sqrt{\frac{c}{b}},\quad \beta\beta'=\pm\sqrt{\frac{a}{c}},\quad \gamma\gamma'=\pm\sqrt{\frac{b}{a}}
\]
und folglich:
\[
\alpha\alpha'\beta\beta'\gamma\gamma'=\pm1. \tag*{(5)}
\]

Kennt man daher die Grössen \(\alpha, \alpha', \beta, \beta', \gamma, \gamma'\), so kann man alle Glieder der Function \(F(x, y, z)\) bilden, welche nicht das Product \(xyz\) enthalten, und \(F\) enthält ausserdem nur noch ein Glied \(xyzt\), worin \(t\) eine lineare homogene Function von \(x,y,z\) ist.

Wenn nun in der Gleichung (5) das obere Zeichen gilt, so kann man den ersteren Theil von \(F\) immer darstellen als das Quadrat einer homogenen Function zweiten Grades \(f\) von \(x, y, z\). Denn setzen wir
\[
f=a_{1,1}x^2+a_{2,2}y^2+a_{3,3}z^2+2a_{2,3}yz+2a_{3,1}zx+2a_{1,2}xy,
\]
so ergeben sich zur Bestimmung der Coefficienten \(a_{i,k}\) die Gleichungen:
\[
\begin{array}{r@{}l@{\qquad}r@{}l}
\alpha\alpha' & {}=\dfrac{a_{3,3}}{a_{2,2}}, & \alpha+\alpha' & {}=-2\,\dfrac{a_{2,3}}{a_{2,2}},\\[2ex]
\beta\beta' & {}=\dfrac{a_{1,1}}{a_{3,3}}, & \beta+\beta' & {}=-2\,\dfrac{a_{3,1}}{a_{3,3}},\\[2ex]
\gamma\gamma' & {}=\dfrac{a_{2,2}}{a_{1,1}}, & \gamma+\gamma' & {}=-2\,\dfrac{a_{1,2}}{a_{1,1}},
\end{array}
\]
welche immer befriedigt werden können, wenn \(\alpha\alpha'\beta\beta'\gamma\gamma'=1\) ist. Unter dieser Voraussetzung geht also \(F=0\) über in
\[
f^2-xyzt=0. \tag*{(6)}
\]
Setzt man \(t=0\), so erhält man aus \(f^2=0\) wieder zwei Paare einander gleicher Wurzeln und demnach ist auch \(\sqrt{t}\) eine \textls{Abel}’sche Function und zwar eine solche, dass \(\sqrt{xyzt}\) eine rationale Function von \(x,y,z\) ist. Sind daher \((a)\) \((b)\) \((c)\) \((d)\) die Charakteristiken von \(\sqrt{x}, \sqrt{y}, \sqrt{z}, \sqrt{t}\), so muss
\[
(a+b+c+d)=\left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&0&0\\0&0&0\end{array}\right)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0509}{XXXI}{493}\WHead{R}{493}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0509}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0509}{493}}%
\noindent oder
\[
(d)=(a+b+c)
\]
sein. Es muss also die Summe der Charakteristiken der drei Functionen \(\sqrt{x}, \sqrt{y}, \sqrt{z}\) eine ungerade Charakteristik sein.

Ist umgekehrt diese Voraussetzung erfüllt, und ist \(\sqrt{t}\) diejenige \textls{Abel}’sche Function, die zu der Charakteristik \((a+b+c)\) gehört, so ist \(\sqrt{xyzt}\) eine Function, die beim Ueberschreiten der Querschnitte sich stetig ändert und mithin rational durch \(x, y, z\) darstellbar ist, diese Function kann aber den zweiten Grad nicht übersteigen, und daher ergiebt sich auch immer unter dieser Voraussetzung eine Gleichung von der Form (6). Diese Gleichung kann nicht identisch sein, wenn \(\sqrt{x}, \sqrt{y}, \sqrt{z}, \sqrt{t}\) verschiedene \textls{Abel}’sche Functionen sind.

Da es 28 \textls{Abel}’sche Functionen giebt, so kann die Gleichung \(F=0\) auf mehrere Arten in die Form (6) gebracht werden. Wir wollen zunächst untersuchen, ob das Paar \textls{Abel}’scher Functionen \(\sqrt{z}, \sqrt{t}\) durch ein anderes Paar \(\sqrt{p}, \sqrt{q}\) ersetzt werden kann.

Es möge also \(F=0\) durch Einführung von \(x, y, p, q\) in die Form gebracht werden:
\[
\psi^2-xypq=0;
\]
dann muss, wenn ein constanter Factor passend bestimmt wird, die identische Gleichung bestehen:
\[
f^2-xyzt=\psi^2-xypq
\]
oder:
\[
(f-\psi)(f+\psi)=xy(zt-pq).
\]

Es muss demnach \(f-\psi\) oder \(f+\psi\) durch \(xy\) theilbar sein und kann sich, da beide vom zweiten Grade sind, nur um einen constanten Factor davon unterscheiden. Sei demnach
\[
\begin{gathered}
\psi-f=\alpha xy,\\
\alpha(\psi+f)=-zt+pq,
\end{gathered}
\tag*{(7)}
\]
woraus:
\[
\begin{gathered}
\psi=\alpha xy+f,\\
2\alpha f+\alpha^2xy+zt=pq.
\end{gathered}
\tag*{(8)}
\]

Die linke Seite dieser letzteren Gleichung muss also in zwei lineare Factoren zerfallen; denken wir uns diese Function entwickelt in der Form
\[
a_{1,1}x^2+a_{2,2}y^2+a_{3,3}z^2+2a_{2,3}yz+2a_{3,1}zx+2a_{1,2}xy,
\]
so sind die Coefficienten \(a_{i,k}\) Functionen zweiten Grades von \(\alpha\); da aber die Determinante
\[
\sum\pm a_{1,1}a_{2,2}a_{3,3}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0510}{XXXI}{494}\WHead{L}{494}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0510}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0510}{494}}%
\noindent verschwinden muss, so erhält man eine Gleichung 6ten Grades für \(\alpha\), von der leicht einzusehen ist, dass sie die Wurzeln \(\alpha=0\) und \(\alpha=\infty\) hat, entsprechend den beiden Zerlegungen \(zt\) und \(xy\).

Es bleibt also eine Gleichung vierten Grades übrig, deren Wurzeln vier Functionenpaare \(p, q\) liefern, welche die verlangte Eigenschaft haben.

Aus der zweiten Gleichung (8) folgt noch mit Hülfe von (6)
\[
pqzt=z^2t^2+2\alpha fzt+\alpha^2f^2=(zt+\alpha f)^2,
\]
so dass man die gewünschte Form der Gleichung \(F=0\) auch durch die Functionen \(p, q, z, t\) herstellen kann. Gehen wir demnach von zwei beliebigen \textls{Abel}’schen Functionen \(\sqrt{x}, \sqrt{y}\) aus, so erhalten wir 6 Paare solcher Functionen:
\[
\sqrt{xy},\ \sqrt{zt},\ \sqrt{p_1q_1},\ \sqrt{p_2q_2},\ \sqrt{p_3q_3},\ \sqrt{p_4q_4},
\]
welche die Eigenschaft haben, dass durch je zwei derselben die Gleichung \(F=0\) auf die Form gebracht wird:
\[
f^2-xyzt=0.
\]
Diese 6 Functionen müssen beim Ueberschreiten der Querschnitte dieselben Factoren annehmen, da sonst nicht das Product von zweien derselben rational sein könnte. Solche 6 Producte von je zwei \textls{Abel}schen Functionen nennen wir \textls{zu einer Gruppe gehörig}. Da die Factorensysteme an den Querschnitten für Producte von \textls{Abel}’schen Functionen durch die Summen der Charakteristiken bestimmt sind, so folgt, dass die Charakteristiken aller Paare einer Gruppe dieselbe Summe ergeben müssen, welche die \textls{Gruppencharakteristik} heisst.

Aus den Gleichungen (8) und (6) ergiebt sich noch
\[
2f=\frac{pq-zt}{\alpha}-\alpha xy=2\sqrt{xy}\,\sqrt{zt},
\]
woraus:
\[
pq=\alpha^2xy+2\alpha\sqrt{xy}\sqrt{zt}+zt
\]
oder:
\[
\sqrt{pq}=\sqrt{zt}+\alpha\sqrt{xy}, \tag*{(9)}
\]
woraus man den Schluss zieht, dass jedes Product einer Gruppe linear durch zwei Producte derselben Gruppe ausgedrückt werden kann.

Ordnet man sämmtliche 28 \textls{Abel}’sche Functionen zu Paaren, so erhält man \(\frac{28\pdot 27}{2}=6\pdot 63\) Paare, welche zu 6 und 6 in 63 Gruppen zerfallen. Jede der von \(\left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&0&0\\0&0&0\end{array}\right)\) verschiedenen 63 Charakteristiken kann Gruppencharakteristik sein.

Um die Charakteristiken der 6 Paare einer Gruppe zu erhalten, hat man daher die betreffende Gruppencharakteristik auf 6 Arten in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0511}{XXXI}{495}\WHead{R}{495}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0511}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0511}{495}}%
zwei ungerade Charakteristiken zu zerlegen. Als Beispiel hierfür diene die Gruppe mit der Gruppencharakteristik \(\binom{0\,0\,1}{0\,0\,0}\):
\begin{multline*}
\binom{0\,0\,1}{0\,0\,0}=\binom{1\,0\,1}{1\,0\,0}+\binom{1\,0\,0}{1\,0\,0}=\binom{0\,1\,1}{0\,1\,0}+\binom{0\,1\,0}{0\,1\,0}=\binom{1\,1\,1}{1\,0\,0}+\binom{1\,1\,0}{1\,0\,0}\\
=\binom{1\,1\,1}{0\,1\,0}+\binom{1\,1\,0}{0\,1\,0}=\binom{0\,1\,1}{1\,1\,0}+\binom{0\,1\,0}{1\,1\,0}=\binom{1\,0\,1}{1\,1\,0}+\binom{1\,0\,0}{1\,1\,0}.
\end{multline*}

Wenn drei Paare \textls{Abel}’scher Functionen bekannt sind, so erhält man die übrigen Paare derselben Gruppe durch Auflösung einer cubischen Gleichung, und man kann mit ihrer Hülfe sämmtliche übrigen \textls{Abel}’schen Functionen mit ihren Charakteristiken bestimmen.

Um dies durchzuführen, nehmen wir an, es seien \(\sqrt{x\xi}\), \(\sqrt{y\eta}\), \(\sqrt{z\zeta}\) drei Paare einer Gruppe, so dass \(\xi\), \(\eta\), \(\zeta\) als lineare homogene Functionen von \(x\), \(y\), \(z\) gegeben sind.

Durch passende Bestimmung constanter Factoren kann die Gleichung (9) in der Form angenommen werden:
\[
\sqrt{x\xi}+\sqrt{y\eta}+\sqrt{z\zeta}=0, \tag*{(10)}
\]
woraus sich ergiebt:
\[
z\zeta=x\xi+y\eta+2\sqrt{x\xi y\eta}
\]
oder
\[
4x\xi y\eta=(z\zeta-x\xi-y\eta)^2, \tag*{(11)}
\]
so dass
\[
f=z\zeta-x\xi-y\eta \tag*{(12)}
\]
wird.

Um alle in die Gruppe \(\sqrt{x\xi}\), \(\sqrt{y\eta}\) gehörigen Paare zu finden, hat man nach dem Obigen eine biquadratische Gleichung zu lösen, von der aber eine Wurzel, dem Paare \(\sqrt{z\zeta}\) entsprechend, bereits bekannt ist. Die Rechnung wird daher symmetrischer, wenn man zunächst die Paare der Gruppe \(\sqrt{x\eta}\), in welche auch das Paar \(\sqrt{y\xi}\) gehört, aufsucht.

Ist \(\sqrt{pq}\) ein weiteres unbekanntes Paar dieser Gruppe, so hat man neben der Gleichung (11) eine mit ihr identische:
\[
4y\xi pq=\varphi^2, \tag*{(13)}
\]
wenn (nach 8)
\[
\varphi=\Sic{118}f+2\lambda y\xi,
\]
worin \(\lambda\) eine noch unbekannte Constante bedeutet. Hieraus erhält man mittelst (11) und (12)
\[
\varphi^2=4\lambda y\xi\Bigl(x\xi+y\eta-z\zeta+\frac{x\eta}{\lambda}+\lambda y\xi\Bigr),
\]
und demnach ist (von dem Factor \(\lambda\) abgesehen)
\begin{align*}
pq&=x\xi+y\eta-z\zeta+\frac{x\eta}{\lambda}+\lambda y\xi\\
&=\Bigl(\xi+\frac{\eta}{\lambda}\Bigr)(x+\lambda y)-z\zeta;
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0512}{XXXI}{496}\WHead{L}{496}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0512}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0512}{496}}%
\noindent für \(x+\lambda y=0\) und \(z=0\) muss eine der beiden Functionen \(p\), \(q\), etwa \(p\) verschwinden, woraus, wenn \(\mu\) einen weiteren unbekannten Coefficienten bedeutet, folgt:
\begin{align*}
p&=x+\lambda y+\mu z, \tag*{(14)}\\
pq&=p\Bigl(\xi+\frac{\eta}{\lambda}\Bigr)-\mu z\Bigl(\xi+\frac{\eta}{\lambda}+\frac{\zeta}{\mu}\Bigr),
\end{align*}
und hieraus weiter, da \(p\) und \(z\) nicht identisch sind,
\[
\xi+\frac{\eta}{\lambda}+\frac{\zeta}{\mu}=-a^2p, \tag*{(15)}
\]
also mit Hülfe von (13):
\[
ax+a\lambda y+a\mu z+\frac{\xi}{a}+\frac{\eta}{\lambda a}+\frac{\zeta}{\mu a}=0,
\]
oder indem man \(\lambda a\), \(\mu a\) durch \(b\), \(c\) ersetzt:
\[
ax+by+cz+\frac{\xi}{a}+\frac{\eta}{b}+\frac{\zeta}{c}=0, \tag*{(16)}
\]
wonach man, da es auf einen constanten Factor bei \(p\) und \(q\) nicht ankommt, erhält:
\begin{align*}
p&=ax+by+cz=-\Bigl(\frac{\xi}{a}+\frac{\eta}{b}+\frac{\zeta}{c}\Bigr),\\
q&=\frac{\xi}{a}+\frac{\eta}{b}+cz=-\Bigl(ax+by+\frac{\zeta}{c}\Bigr).
\end{align*}
Da es vier Paare \(p\), \(q\) giebt, so müssen sich vier Systeme \(a\), \(b\), \(c\) bestimmen lassen.

Um hierzu zu gelangen berücksichtige man, dass zwischen den 6 Functionen \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\) drei homogene lineare Gleichungen bestehen, die wir durch \(u_1=0\), \(u_2=0\), \(u_3=0\) bezeichnen. Wir leiten hieraus mit den unbestimmten Coefficienten \(l_1\), \(l_2\), \(l_3\) eine lineare Combination her:
\[
l_1u_1+l_2u_2+l_3u_3=\alpha x+\beta y+\gamma z+\alpha'\xi+\beta'\eta+\gamma'\zeta=0,
\]
worin \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) lineare homogene Ausdrücke in \(l_1\), \(l_2\), \(l_3\) sind. Diese Relation wird die Form (16) haben, wenn die Bedingungen erfüllt sind:
\[
\alpha\alpha'=\beta\beta'=\gamma\gamma',
\]
woraus man vier Werthsysteme für die Verhältnisse \(l_1:l_2:l_3\) erhält.

Man gelangt am elegantesten zum Ziel, wenn man sich die Functionen \(\xi\), \(\eta\), \(\zeta\) durch drei Gleichungen von der Form gegeben denkt:
\begin{align*}
x+y+z+\xi+\eta+\zeta&=0,\\
\alpha x+\beta y+\gamma z+\frac{\xi}{\alpha}+\frac{\eta}{\beta}+\frac{\zeta}{\gamma}&=0, \tag*{(17)}\\
\alpha'x+\beta'y+\gamma'z+\frac{\xi}{\alpha'}+\frac{\eta}{\beta'}+\frac{\zeta}{\gamma'}&=0.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0513}{XXXI}{497}\WHead{R}{497}{XXXI. Zur Theorie der Abel’schen Functionen.}\WSig{\textsc{Riemann}’s gesammelte mathematische Werke.}{32}}%
\Folio{R-0513}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0513}{497}}%
\noindent Dass die Coefficienten in den ersten dieser Gleichungen die Werthe 1 haben, kann man durch Hinzufügung constanter Factoren zu \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\) bewirken, wobei zugleich die Gleichung (10) ihre Form nicht ändert.

Aus den Gleichungen (17) muss als identische Folge eine vierte von der gleichen Form sich ergeben:
\[
\alpha''x+\beta''y+\gamma''z+\frac{\xi}{\alpha''}+\frac{\eta}{\beta''}+\frac{\zeta}{\gamma''}=0. \tag*{(18)}
\]
Um also \(\alpha''\), \(\beta''\), \(\gamma''\) zu erhalten, hat man die Coefficienten \(\lambda\), \(\lambda'\), \(\lambda''\) aus folgenden Gleichungen zu bestimmen:
\begin{align*}
\lambda''\alpha''&=\lambda'\alpha'+\lambda\alpha+1, & \frac{\lambda''}{\alpha''}&=\frac{\lambda'}{\alpha'}+\frac{\lambda}{\alpha}+1,\\
\lambda''\beta''&=\lambda'\beta'+\lambda\beta+1, & \frac{\lambda''}{\beta''}&=\frac{\lambda'}{\beta'}+\frac{\lambda}{\beta}+1, \tag*{(19)}\\
\lambda''\gamma''&=\lambda'\gamma'+\lambda\gamma+1, & \frac{\lambda''}{\gamma''}&=\frac{\lambda'}{\gamma'}+\frac{\lambda}{\gamma}+1.
\end{align*}
Durch Multiplication zweier entsprechender von diesen Gleichungen ergiebt sich
\begin{align*}
\lambda''^2&=\lambda'^2+\lambda^2+\lambda\lambda'\Bigl(\frac{\alpha}{\alpha'}+\frac{\alpha'}{\alpha}\Bigr)+\lambda\Bigl(\alpha+\frac{1}{\alpha}\Bigr)+\lambda'\Bigl(\alpha'+\frac{1}{\alpha'}\Bigr)+1,\\
\lambda''^2&=\lambda'^2+\lambda^2+\lambda\lambda'\Bigl(\frac{\beta}{\beta'}+\frac{\beta'}{\beta}\Bigr)+\lambda\Bigl(\beta+\frac{1}{\beta}\Bigr)+\lambda'\Bigl(\beta'+\frac{1}{\beta'}\Bigr)+1, \tag*{(20)}\\
\lambda''^2&=\lambda'^2+\lambda^2+\lambda\lambda'\Bigl(\frac{\gamma}{\gamma'}+\frac{\gamma'}{\gamma}\Bigr)+\lambda\Bigl(\gamma+\frac{1}{\gamma}\Bigr)+\lambda'\Bigl(\gamma'+\frac{1}{\gamma'}\Bigr)+1.
\end{align*}
Eliminirt man aus je zweien derselben \(\lambda''\), so ergeben sich für \(\frac{1}{\lambda}\), \(\frac{1}{\lambda'}\) die folgenden beiden linearen Gleichungen:
\begin{align*}
0&=\frac{1}{\lambda'}\Bigl(\alpha+\frac{1}{\alpha}-\beta-\frac{1}{\beta}\Bigr)+\frac{1}{\lambda}\Bigl(\alpha'+\frac{1}{\alpha'}-\beta'-\frac{1}{\beta'}\Bigr)\\
&\qquad\qquad\qquad\qquad+\Bigl(\frac{\alpha'}{\alpha}+\frac{\alpha}{\alpha'}-\frac{\beta'}{\beta}-\frac{\beta}{\beta'}\Bigr),\\
0&=\frac{1}{\lambda'}\Bigl(\alpha+\frac{1}{\alpha}-\gamma-\frac{1}{\gamma}\Bigr)+\frac{1}{\lambda}\Bigl(\alpha'+\frac{1}{\alpha'}-\gamma'-\frac{1}{\gamma'}\Bigr)\\
&\qquad\qquad\qquad\qquad+\Bigl(\frac{\alpha'}{\alpha}+\frac{\alpha}{\alpha'}-\frac{\gamma'}{\gamma}-\frac{\gamma}{\gamma'}\Bigr),
\end{align*}
woraus \(\lambda\), \(\lambda'\) eindeutig berechnet werden können.

Aus einer der Gleichungen (20) erhält man \(\lambda''\) abgesehen vom Vorzeichen und aus (19) endlich \(\alpha''\), \(\beta''\), \(\gamma''\) ebenfalls bis auf das allen gemeinschaftliche Vorzeichen, welches der Natur der Sache nach unbestimmt bleibt\WMark{*)}\PrintNote{R-0513-1}{497}{\WMark{*)}\, Setzt man zur Abkürzung:
\[
\begin{vmatrix}1, & 1, & 1\\ \alpha, & \beta, & \gamma\\ \alpha', & \beta', & \gamma'\end{vmatrix}=(\alpha,\ \beta,\ \gamma),\qquad
\begin{vmatrix}1, & 1, & 1\\[2pt] \frac{1}{\alpha}, & \beta, & \gamma\\[2pt] \frac{1}{\alpha'}, & \beta', & \gamma'\end{vmatrix}=\Bigl(\frac{1}{\alpha},\ \beta,\ \gamma\Bigr)\ \text{etc.},
\] so kann man \(\alpha''\), \(\beta''\), \(\gamma''\) aus den Gleichungen
\begin{align*}
\alpha\alpha'\alpha''\pdot\beta\beta'\beta''&=(\alpha,\ \beta,\ \gamma)\Bigl(\alpha,\ \beta,\ \frac{1}{\gamma}\Bigr):\Bigl(\frac{1}{\alpha},\ \frac{1}{\beta},\ \gamma\Bigr)\Bigl(\frac{1}{\alpha},\ \frac{1}{\beta},\ \frac{1}{\gamma}\Bigr)\\
\alpha\alpha'\alpha'':\beta\beta'\beta''&=\Bigl(\alpha,\ \frac{1}{\beta},\ \gamma\Bigr)\Bigl(\alpha,\ \frac{1}{\beta},\ \frac{1}{\gamma}\Bigr):\Bigl(\frac{1}{\alpha},\ \beta,\ \gamma\Bigr)\Bigl(\frac{1}{\alpha},\ \beta,\ \frac{1}{\gamma}\Bigr)
\end{align*}
und den analogen Gleichungen bestimmen.}.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0514}{XXXI}{498}\WHead{L}{498}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0514}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0514}{498}}%
Hat man auf diese Weise \(\alpha''\), \(\beta''\), \(\gamma''\), so erhält man in der Gruppe \(\sqrt{x\eta}\), \(\sqrt{y\xi}\) die folgenden vier Paare \textls{Abel}’scher Functionen:
\[
\begin{array}{ll}
\sqrt{x+y+z}, & \sqrt{\xi+\eta+z}\\[6pt]
\sqrt{\alpha x+\beta y+\gamma z}, & \sqrt{\frac{\xi}{\alpha}+\frac{\eta}{\beta}+\gamma z}\\[6pt]
\sqrt{\alpha'x+\beta'y+\gamma'z}, & \sqrt{\frac{\xi}{\alpha'}+\frac{\eta}{\beta'}+\gamma'z}\\[6pt]
\sqrt{\alpha''x+\beta''y+\gamma''z}, & \sqrt{\frac{\xi}{\alpha''}+\frac{\eta}{\beta''}+\gamma''z}.
\end{array}
\]
Auf die gleiche Weise ergeben sich in der Gruppe \(\sqrt{x\zeta}\), \(\sqrt{z\xi}\) die Paare:
\[
\begin{array}{ll}
\sqrt{x+y+z}, & \sqrt{\xi+y+\zeta}\\[6pt]
\sqrt{\alpha x+\beta y+\gamma z}, & \sqrt{\frac{\xi}{\alpha}+\beta y+\frac{\zeta}{\gamma}}\\[6pt]
\sqrt{\alpha'x+\beta'y+\gamma'z}, & \sqrt{\frac{\xi}{\alpha'}+\beta'y+\frac{\zeta}{\gamma'}}\\[6pt]
\sqrt{\alpha''x+\beta''y+\gamma''z}, & \sqrt{\frac{\xi}{\alpha''}+\beta''y+\frac{\zeta}{\gamma''}}
\end{array}
\]
und in der Gruppe \(\sqrt{y\zeta}\), \(\sqrt{z\eta}\) die Paare:
\[
\begin{array}{ll}
\sqrt{x+y+z}, & \sqrt{x+\eta+\zeta}\\[6pt]
\sqrt{\alpha x+\beta y+\gamma z}, & \sqrt{\alpha x+\frac{\eta}{\beta}+\frac{\zeta}{\gamma}}\\[6pt]
\sqrt{\alpha'x+\beta'y+\gamma'z}, & \sqrt{\alpha'x+\frac{\eta}{\beta'}+\frac{\zeta}{\gamma'}}\\[6pt]
\sqrt{\alpha''x+\beta''y+\gamma''z}, & \sqrt{\alpha''x+\frac{\eta}{\beta''}+\frac{\zeta}{\gamma''}},
\end{array}
\]
so dass ausser den gegebenen 6 \textls{Abel}’schen Functionen 16 weitere bestimmt sind. Um die Charakteristiken derselben zu erhalten, hat man nur zu beachten, dass die drei hier betrachteten Gruppen vier \textls{Abel}’sche Functionen gemeinschaftlich enthalten. Bildet man also die entsprechenden Gruppen der Charakteristiken, so müssen diese vier Charakteristiken gemeinschaftlich haben und diese hat man den Functionen
\[
\sqrt{x+y+z},\ \sqrt{\alpha x+\beta y+\gamma z},\ \sqrt{\alpha'x+\beta'y+\gamma'z},\ \sqrt{\alpha''x+\beta''y+\gamma''z}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0515}{XXXI}{499}\WHead{R}{499}{XXXI. Zur Theorie der Abel’schen Functionen.}\WSig{}{32*}}%
\Folio{R-0515}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0515}{499}}%
\noindent in einer beliebigen Weise zuzuordnen. Die Charakteristiken der übrigen \textls{Abel}’schen Functionen sind dadurch vollständig bestimmt, weil sie mit diesen in den drei Gruppen in derselben Weise gepaart auftreten müssen, wie die entsprechenden \textls{Abel}’schen Functionen. Diese Charakteristiken lassen sich in folgender Weise symmetrisch darstellen.

Es seien die Charakteristiken der Gruppen \(\sqrt{y\zeta}\), \(\sqrt{z\xi}\), \(\sqrt{x\eta}\) resp. mit \((p)\), \((q)\), \((r)\) bezeichnet, ferner mit \((d)\), \((e)\), \((f)\), \((g)\) die Charakteristiken der vier Functionen
\[
\sqrt{x+y+z},\ \sqrt{\alpha x+\beta y+\gamma z},\ \sqrt{\alpha' x+\beta' y+\gamma' z},\ \sqrt{\alpha'' x+\beta'' y+\gamma'' z}
\]
\noindent und mit \((n+p)\) die von \(\sqrt{x}\). Hiernach erhält man folgende Ausdrücke für die Charakteristiken:
\[
\begin{array}{@{}l@{}}
\begin{array}{@{}l@{\;}l@{\;}l@{}}
(\sqrt{x}) = (n+p), \qquad & (\sqrt{y}) = (n+q), \qquad & (\sqrt{z}) = (n+r)\\
(\sqrt{\xi}) = (n+q+r), & (\sqrt{\eta}) = (n+r+p), & (\sqrt{\zeta}) = (n+p+q)
\end{array}\\[1.5ex]
\quad\begin{array}{@{}l@{\;}l@{\qquad}l@{\;}l@{}}
(\sqrt{x+y+z}) & {}= (d), & (\sqrt{x+\eta+\zeta}) & {}= (p+d),\\[1.5ex]
(\sqrt{\alpha x+\beta y+\gamma z}) & {}= (e), & \left(\sqrt{\alpha x+\frac{\eta}{\beta}+\frac{\zeta}{\gamma}}\right) & {}= (p+e)\\[1.5ex]
(\sqrt{\alpha' x+\beta' y+\gamma' z}) & {}= (f), & \left(\sqrt{\alpha' x+\frac{\eta}{\beta'}+\frac{\zeta}{\gamma'}}\right) & {}= (p+f),\\[1.5ex]
(\sqrt{\alpha'' x+\beta'' y+\gamma'' z}) & {}= (g), & \left(\sqrt{\alpha'' x+\frac{\eta}{\beta''}+\frac{\zeta}{\gamma''}}\right) & {}= (p+g),
\end{array}\\[3ex]
\quad\begin{array}{@{}l@{\;}l@{\;}l@{\;}l@{}}
(\sqrt{\xi+y+\zeta}) & {}= (q+d), & (\sqrt{\xi+\eta+z}) & {}= (r+d),\\[1ex]
\left(\sqrt{\frac{\xi}{\alpha}+\beta y+\frac{\zeta}{\gamma}}\right) & {}= (q+e), & \left(\sqrt{\frac{\xi}{\alpha}+\frac{\eta}{\beta}+\gamma z}\right) & {}= (r+e),\\[1ex]
\left(\sqrt{\frac{\xi}{\alpha'}+\beta' y+\frac{\zeta}{\gamma'}}\right) & {}= (q+f), & \left(\sqrt{\frac{\xi}{\alpha'}+\frac{\eta}{\beta'}+\gamma' z}\right) & {}= (r+f),\\[1ex]
\left(\sqrt{\frac{\xi}{\alpha''}+\beta'' y+\frac{\zeta}{\gamma''}}\right) & {}= (q+g), & \left(\sqrt{\frac{\xi}{\alpha''}+\frac{\eta}{\beta''}+\gamma'' z}\right) & {}= (r+g).
\end{array}
\end{array}
\tag*{(21)}
\]

Nehmen wir beispielsweise an:
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
(\sqrt{x}) = \begin{pmatrix}1\,0\,1\\1\,0\,0\end{pmatrix}, & (\sqrt{y}) = \begin{pmatrix}1\,1\,1\\1\,0\,0\end{pmatrix}, & (\sqrt{z}) = \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix},\\[2ex]
(\sqrt{\xi}) = \begin{pmatrix}1\,0\,0\\1\,0\,0\end{pmatrix}, & (\sqrt{\eta}) = \begin{pmatrix}1\,1\,0\\1\,0\,0\end{pmatrix}, & (\sqrt{\zeta}) = \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix},
\end{array}
\]
\noindent was statthaft ist, weil hiernach \(\sqrt{x\xi}\), \(\sqrt{y\eta}\), \(\sqrt{z\zeta}\) in dieselbe Gruppe \(\left(\begin{smallmatrix}0\,0\,1\\0\,0\,0\end{smallmatrix}\right)\) gehören, so folgt:
\[
(p) = \begin{pmatrix}0\,1\,1\\0\,1\,0\end{pmatrix},\quad (q) = \begin{pmatrix}0\,0\,1\\0\,1\,0\end{pmatrix},\quad (r) = \begin{pmatrix}0\,1\,1\\0\,0\,0\end{pmatrix},\quad (n) = \begin{pmatrix}1\,1\,0\\1\,1\,0\end{pmatrix}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0516}{XXXI}{500}\WHead{L}{500}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0516}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0516}{500}}%
Die vollständigen Gruppen \((p)\), \((q)\) sind
\[
\begin{aligned}
\begin{pmatrix}0\,1\,1\\0\,1\,0\end{pmatrix} &= \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,1\,1\\1\,0\,0\end{pmatrix} = \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,1\,0\\1\,0\,0\end{pmatrix} = \begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}0\,0\,1\\0\,0\,1\end{pmatrix}\\
&= \begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}1\,0\,1\\0\,0\,1\end{pmatrix} = \begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix} + \begin{pmatrix}1\,0\,0\\1\,0\,1\end{pmatrix} = \begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix} + \begin{pmatrix}0\,0\,1\\1\,0\,1\end{pmatrix},\\
\begin{pmatrix}0\,0\,1\\0\,1\,0\end{pmatrix} &= \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,0\,1\\1\,0\,0\end{pmatrix} = \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,0\,0\\1\,0\,0\end{pmatrix} = \begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}0\,1\,1\\0\,0\,1\end{pmatrix}\\
&= \begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}1\,1\,1\\0\,0\,1\end{pmatrix} = \begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix} + \begin{pmatrix}1\,1\,0\\1\,0\,1\end{pmatrix} = \begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix} + \begin{pmatrix}0\,1\,1\\1\,0\,1\end{pmatrix},
\end{aligned}
\]
\noindent woraus man erhält:
\[
(d) = \begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix},\quad (e) = \begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix},\quad (f) = \begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix},\quad (g) = \begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix},
\]
\noindent und die Charakteristiken der in (21) zusammengestellten Functionen sind, in der gleichen Reihenfolge geschrieben:
\[
\begin{gathered}
\begin{pmatrix}1\,0\,1\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,1\,1\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix},\\[1ex]
\begin{pmatrix}1\,0\,0\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,1\,0\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix},\\[1ex]
\begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}0\,1\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\0\,1\,1\end{pmatrix},\\[1ex]
\begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix}, \begin{pmatrix}1\,0\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}1\,1\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}1\,0\,1\\0\,1\,1\end{pmatrix},\\[1ex]
\begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix}, \begin{pmatrix}1\,0\,0\\1\,0\,1\end{pmatrix}, \begin{pmatrix}1\,1\,0\\1\,0\,1\end{pmatrix}, \begin{pmatrix}1\,0\,0\\1\,1\,1\end{pmatrix},\\[1ex]
\begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\1\,0\,1\end{pmatrix}, \begin{pmatrix}0\,1\,1\\1\,0\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\1\,1\,1\end{pmatrix}.
\end{gathered}
\]

Es gilt nun von drei \textls{Abel}’schen Functionen einer Gruppe, von denen keine zwei einem Paare angehören, der Satz, dass die Summe ihrer Charakteristiken immer eine gerade Charakteristik ist; denn betrachten wir z.~B. die drei Functionen \(\sqrt{x}\), \(\sqrt{y}\), \(\sqrt{z}\) und drücken \(\xi\), \(\eta\), \(\zeta\) linear durch \(x\), \(y\), \(z\) aus, so kann die Gleichung (10) in der Form angenommen werden:
\[
\sqrt{x(ax+by+cz)}+\sqrt{y(a' x+b' y+c' z)}+\sqrt{z(a'' x+b'' y+c'' z)} = 0.
\]
\noindent Setzen wir hierin der Reihe nach \(x = 0\), \(y = 0\), \(z = 0\), so erhalten wir für die Producte der Wurzeln der quadratischen Gleichungen, die sich für das Verhältniss der beiden andern Variablen ergeben, die Werthe:
\[
-\frac{c''}{b'},\quad -\frac{a}{c''},\quad -\frac{b'}{a},
\]
\noindent deren Product \(= - 1\) ist. Dies aber ist nach S.\,492, 493 das Kriterium dafür, dass die Summe der Charakteristiken der Functionen \(\sqrt{x}\), \(\sqrt{y}\), \(\sqrt{z}\) eine gerade Charakteristik sei.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0517}{XXXI}{501}\WHead{R}{501}{XXXI. Zur Theorie der Abel’schen Functionen.}}%
\Folio{R-0517}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0517}{501}}%
Gestützt auf diesen Satz kann man beweisen, dass die 16 \textls{Abel}schen Functionen, die wir oben bestimmt haben, verschieden sind von den 12 in der Gruppe \(\sqrt{x\xi}\) vorkommenden Functionen. Denn ist \(\sqrt{pq}\) ein in die Gruppe \(\sqrt{x\xi}\) gehöriges Paar, so sind die Charakteristiken
\[
(\sqrt{x})+(\sqrt{\xi})+(\sqrt{p}),\quad (\sqrt{y})+(\sqrt{\eta})+(\sqrt{p}),\quad (\sqrt{z})+(\sqrt{\zeta})+(\sqrt{p})
\]
\noindent ungerade und es kann nach dem soeben bewiesenen Satze \(\sqrt{p}\) in keiner der drei Gruppen
\[
(\sqrt{x\eta}) = (\sqrt{y\xi}),\qquad (\sqrt{x\zeta}) = (\sqrt{z\xi}),\qquad (\sqrt{y\zeta}) = (\sqrt{z\eta})
\]
\noindent vorkommen.

Die 16 oben bestimmten Functionen liefern daher alle \textls{Abel}’schen Functionen, die nicht in der Gruppe \(\sqrt{x\xi}\) enthalten sind, und wenn wir die noch fehlenden 6 Functionen dieser Gruppe aufsuchen, so sind damit sämmtliche 28 \textls{Abel}’sche Functionen bestimmt.

Um diese zu erhalten setzen wir
\[
t = x+y+z,\ \ u = \xi+\eta+z,
\]
\noindent und gehen aus von der Gleichung:
\[
\sqrt{tu} = \sqrt{x\eta}+\sqrt{y\xi},
\tag*{(22)}
\]
\noindent welche sich leicht aus (10) und (17) ergiebt. Wir setzen die Functionen
\[
t,\ x,\ y,\ u,\ \eta,\ \xi
\]
\noindent an Stelle von
\[
x,\ y,\ z,\ \xi,\ \eta,\ \zeta
\]
\noindent in der vorigen Betrachtung, und erhalten zunächst zwischen diesen Variablen die Gleichung:
\[
t-x-y-u+\eta+\xi = 0,
\tag*{(23)}
\]
\noindent neben welcher noch drei andere bestehen müssen von der Form
\[
at+bx+cy+a' u+b'\eta+c'\xi = 0
\tag*{(24)}
\]
\noindent mit der Bedingung
\[
aa' = bb' = cc'.
\]
\noindent An Stelle der Gruppen \((p+q+r)\), \((p)\), \((q)\), \((r)\) treten jetzt die folgenden:
\[
\begin{alignedat}{3}
(\sqrt{tu}) &= (\sqrt{x\eta}) &&= (\sqrt{y\xi}) &&= (r),\\
(\sqrt{x\xi}) &= (\sqrt{y\eta}) &&= (\sqrt{z\zeta}) &&= (p+q+r),\\
(\sqrt{t\xi}) &= (\sqrt{uy}) && &&= (n+d+q+r),\\
(\sqrt{t\eta}) &= (\sqrt{ux}) && &&= (n+d+p+r).
\end{alignedat}
\tag*{(25)}
\]

In der ersten dieser Gruppen, in \((r)\), kommen folgende Paare von Charakteristiken vor:
\[
\begin{aligned}
&(r) = (n+p)+(n+r+p) = (n+q)+(n+r+q)\\
&\qquad = (d)+(r+d) = (e)+(r+e) = (f)+(r+f) = (g)+(r+g),
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0518}{XXXI}{502}\WHead{L}{502}{XXXI. Zur Theorie der Abel'schen Functionen.}}%
\Folio{R-0518}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0518}{502}}%
\noindent und aus der Gleichung (23) erhalten wir folgende \textls{Abel}'sche Functionen:
\[
\begin{gathered}
\sqrt{t - x - y} = \sqrt{z},\quad \sqrt{t + \eta + \xi} = \sqrt{-\zeta},\\
\sqrt{-u - x + \xi} = \sqrt{\xi + y + \zeta},\ \sqrt{-u + \eta - y} = \sqrt{x + \eta + \zeta},
\end{gathered}
\]
deren Charakteristiken sind:
\[
(n + r),\quad (n + p + q),\quad (q + d),\quad (p + d),
\]
die sich in folgender Weise in die drei letzten Gruppen (25) vertheilen:
\[
\begin{aligned}
(p + q + r) &= (n + r) + (n + p + q),\\
(n + d + q + r) &= (n + r) + (q + d),\\
(n + d + p + r) &= (n + r) + (p + d).
\end{aligned}
\]
Die Charakteristiken der noch nicht bestimmten \textls{Abel}'schen Functionen müssen nun, wie oben bewiesen, in der Gruppe \((p + q + r)\) enthalten sein. Bezeichnen wir daher diese Charakteristiken mit \((k_1)\), \((k_1')\), \((k_1'')\), \((k_2)\), \((k_2')\), \((k_2'')\), so muss sich ergeben:
\[
(p + q + r) = (k_1 + k_2) = (k_1' + k_2') = (k_1'' + k_2'')
\]
und diese Charakteristiken kommen nicht in der Gruppe \((r)\) vor.

Die Vergleichung der Gruppen (25) mit den Gruppen \((p + q + r)\), \((p)\), \((q)\), \((r)\) lehrt nun aber, dass in denselben sämmtliche ungerade Charakteristiken überhaupt vorkommen müssen, und ferner, dass die drei noch übrigen Paare der Gruppen \((p + q + r)\), \((n + d + q + r)\), \((n + d + p + r)\) je eine Charakteristik gemein haben müssen.

Nun kommt die Charakteristik \((q + e)\) weder in der Gruppe \((r)\) noch in \((p + q + r)\) vor, und daraus folgt, dass man \((k_1)\) so auswählen kann, dass entweder\par
\noindent\makebox[0pt][l]{oder}\hfill\(\begin{aligned}
(k_1 + q + e) &= (n + d + q + r)\\
(k_1 + q + e) &= (n + d + p + r).
\end{aligned}\)\hfill\null\par
\noindent Aus ersterer Annahme würde folgen:
\[
(k_1) = (n + r + d + e).
\]

Dies aber ist nicht möglich, denn wir haben in der Gruppe \((p)\) die Paare:
\[
\begin{gathered}
(n + r),\ (n + r + p)\\
(d),\ (d + p)\\
(e),\ (e + p)
\end{gathered}
\]
und daher ist nach dem oben (S. 500) bewiesenen Satz
\[
(n + r + d + e)
\]
gerade. Demnach ergiebt sich
\[
(k_1) = (n + d + e + p + q + r),
\]
und hieraus:
\[
k_2 = (n + d + e).
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0519}{XXXI}{503}\WHead{R}{503}{XXXI. Zur Theorie der Abel'schen Functionen.}}%
\Folio{R-0519}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0519}{503}}%
\noindent Ebenso schliesst man:
\[
\begin{aligned}
(k_1') &= (n + d + f + p + q + r), &\quad (k_2') &= (n + d + f),\\
(k_1'') &= (n + d + g + p + q + r), & (k_2'') &= (n + d + g),
\end{aligned}
\]
und es enthält die Gruppe \((n + d + p + r)\) die Paare:
\[
(k_1), (q + e);\quad (k_1'), (q + f);\quad (k_1''), (q + g),
\]
woraus für die Gruppe \((n + d + q + r)\) die Paare folgen:
\[
(k_1), (p + e);\quad (k_1'), (p + f);\quad (k_1''), (p + g).
\]

Nach den Resultaten der früheren Betrachtung ergeben sich aus einer Gleichung von der Form (24) die vier \textls{Abel}'schen Functionen:
\[
\begin{aligned}
\sqrt{at + bx + cy} &= \sqrt{-(a'u + b'\eta + c'\xi)},\\
\sqrt{a'u + bx + cy} &= \sqrt{-(at + b'\eta + c'\xi)},\\
\sqrt{at + b'\eta + cy} &= \sqrt{-(a'u + bx + c'\xi)},\\
\sqrt{at + bx + c'\xi} &= \sqrt{-(a'u + b'\eta + cy)},
\end{aligned}
\]
deren Charakteristiken resp.\ sind:
\[
(k_1),\ (k_2),\ (p + e),\ (q + e),
\]
und unsere Aufgabe ist daher gelöst, wenn es gelungen ist, die Coefficienten \(a\), \(b\), \(c\), \(a'\), \(b'\), \(c'\) zu bestimmen.

Nun ist aber die Function, deren Charakteristik \((p + e)\) ist, oben bereits bestimmt; sie ist:
\[
\sqrt{\alpha x + \frac{\eta}{\beta} + \frac{\zeta}{\gamma}}
\]
und wenn wir
\[
v = \alpha x + \frac{\eta}{\beta} + \frac{\zeta}{\gamma} = -\left(\frac{\xi}{\alpha} + \beta y + \gamma z\right)
\]
setzen, so können wir die Coefficienten \(a\), \(b\), \(c\), \(a'\), \(b'\), \(c'\) dadurch bestimmen, dass wir \(v\) in folgender zweifachen Form darstellen:
\[
v = at + b'\eta + cy = -a'u - bx - c'\xi.
\]
Dies erreichen wir auf folgende Weise: mittelst
\[
u = \xi + \eta + z = -x - y - \zeta
\]
eliminiren wir aus den beiden Ausdrücken von \(v\) die Variablen \(z\) und \(\zeta\), wodurch sich ergiebt:
\[
\begin{aligned}
v + \frac{u}{\gamma} &= x\left(\alpha - \frac{1}{\gamma}\right) + \frac{\eta}{\beta} - \frac{y}{\gamma}\\
v + \gamma u &= -\xi\left(\frac{1}{\alpha} - \gamma\right) + \gamma\eta - \beta y.
\end{aligned}
\]
Indem man hieraus \(\eta\) und \(y\) eliminirt, folgt:
\[
v = u\,\frac{\beta - \gamma}{1 - \beta\gamma} + x\,\frac{\beta(1 - \alpha\gamma)}{1 - \beta\gamma} - \frac{\xi}{\alpha}\,\frac{1 - \alpha\gamma}{1 - \beta\gamma},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0520}{XXXI}{504}\WHead{L}{504}{XXXI. Zur Theorie der Abel'schen Functionen.}}%
\Folio{R-0520}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0520}{504}}%
\noindent und auf die gleiche Weise:
\[
v = t\,\frac{1 - \alpha\gamma}{\alpha - \gamma} + \frac{\eta}{\beta}\,\frac{\beta - \gamma}{\alpha - \gamma} - y\,\frac{\alpha(\beta - \gamma)}{\alpha - \gamma}
\]
woraus sich ergiebt:
\[
\begin{array}{r@{\;}c@{\;}r@{\,}l@{\qquad}r@{\;}c@{\;}r@{\,}l}
a & = & & \dfrac{1 - \alpha\gamma}{\alpha - \gamma}, & a' & = & {-} & \dfrac{\beta - \gamma}{1 - \beta\gamma},\\[1.5ex]
b & = & {-} & \dfrac{\beta(1 - \alpha\gamma)}{1 - \beta\gamma}, & b' & = & & \dfrac{1}{\beta}\,\dfrac{\beta - \gamma}{\alpha - \gamma},\\[1.5ex]
c & = & {-} & \dfrac{\alpha(\beta - \gamma)}{\alpha - \gamma}, & c' & = & & \dfrac{1}{\alpha}\,\dfrac{1 - \alpha\gamma}{1 - \beta\gamma}.
\end{array}
\]
Hiernach lassen sich die beiden \textls{Abel}'schen Functionen
\[
\sqrt{at + bx + cy},\quad \sqrt{a'u + bx + cy}
\]
bilden. Ersetzt man darin \(t\) und \(u\) durch ihre Ausdrücke in \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\), so ergeben sich nach Unterdrückung constanter Factoren für die Function, die zur Charakteristik \((k_1)\) gehört, die beiden Ausdrücke:
\[
\sqrt{\frac{x}{1 - \beta\gamma} + \frac{y}{1 - \gamma\alpha} + \frac{z}{1 - \alpha\beta}},\qquad \sqrt{\frac{\xi}{\alpha(\gamma - \beta)} + \frac{\eta}{\beta(\gamma - \alpha)} + \frac{z}{1 - \alpha\beta}},
\]
und für die zur Charakteristik \((k_2)\) gehörige Function:
\[
\sqrt{\frac{\xi}{\alpha(1 - \beta\gamma)} + \frac{y}{\beta(1 - \gamma\alpha)}\Sic{119} + \frac{\zeta}{\gamma(1 - \alpha\beta)}},\qquad \sqrt{\frac{x}{\gamma - \beta} + \frac{y}{\gamma - \alpha} + \frac{\zeta}{\gamma(1 - \alpha\beta)}}.
\]
Die zu den Charakteristiken \((k_1')\), \((k_2')\); \((k_1'')\), \((k_2'')\) gehörigen Functionen ergeben sich hieraus sofort dadurch, dass man \(\alpha\), \(\beta\), \(\gamma\) durch \(\alpha'\), \(\beta'\), \(\gamma'\) resp.\ \(\alpha''\), \(\beta''\), \(\gamma''\) ersetzt, womit sämmtliche \textls{Abel}'sche Functionen nebst ihren Charakteristiken bestimmt sind. Die Charakteristiken \((k_1)\), \((k_2)\), \((k_1')\), \((k_2')\), \((k_1'')\), \((k_2'')\) würden sich bei dem oben gewählten Beispiel folgendermaassen gestalten:
\[
\begin{aligned}
(k_1) &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&1\\1&1&0\end{array}\right), &\qquad (k_1') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&0\\0&1&0\end{array}\right), &\qquad (k_1'') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}1&1&1\\0&1&0\end{array}\right),\\[1ex]
(k_2) &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&0\\1&1&0\end{array}\right), & (k_2') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&1\\0&1&0\end{array}\right), & (k_2'') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}1&1&0\\0&1&0\end{array}\right).
\end{aligned}
\]

Da nun, wie oben gezeigt, \(\alpha''\), \(\beta''\), \(\gamma''\) durch \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) ausgedrückt werden können, so sind hiernach sämmtliche \textls{Abel}'sche Functionen mit allen ihren algebraischen Beziehungen ausgedrückt durch \(3p - 3 = 6\) Constanten, welche man als die \textls{Moduln der Classe} für den Fall \(p = 3\) ansehen kann.
\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0521,level=1]{Philosophical fragments}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0521}{App}{505}\WHead{N}{}{}}%
\PrintInfo{\WPage{R}{0522}{App}{506}\WHead{N}{}{}}%
\Folio{R-0521}{Works\enspace / \enspace Appendix}{rie-rest}{\PrintNumber{R-0521}{505}--\PrintNumber{R-0522}{506}}%
\begin{center}
{\LARGE Anhang.}
\end{center}
\WRule[.1\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0523}{App}{507}\WHead{N}{}{}}%
\Folio{R-0523}{Works\enspace / \enspace Appendix}{rie-rest}{\PrintNumber{R-0523}{507}}%
\begin{center}\large\textbf{Fragmente philosophischen Inhalts.}\end{center}

Die philosophischen Speculationen, deren Ergebnisse, so weit sie sich aus dem Nachlass zusammenstellen lassen, hier mitgetheilt sind, haben \textls{Riemann} einen grossen Theil seines Lebens hindurch begleitet. Ueber die Zeit der Entstehung der einzelnen Bruchstücke lässt sich schwer etwas Sicheres feststellen. Die vorhandenen Entwürfe sind weit entfernt von einer zusammenhängenden, zur Publication bereiten Ausarbeitung, wenn auch manche Stellen darauf deuten, dass \textls{Riemann} zu gewissen Zeiten eine solche beabsichtigt hat; sie genügen allenfalls, um den Standpunkt \textls{Riemann}'s zu den psychologischen und naturphilosophischen Fragen im Allgemeinen zu charakterisiren, und den Gang anzudeuten, den seine Untersuchungen genommen haben, leider aber fehlt fast jede Ausführung ins Einzelne. Welchen Werth \textls{Riemann} selbst diesen Arbeiten beigelegt hat, ergiebt sich aus folgender Notiz:

„Die Arbeiten, welche mich jetzt vorzüglich beschäftigen, sind

1. In ähnlicher Weise wie dies bereits bei den algebraischen Functionen, den Exponential- oder Kreisfunctionen, den elliptischen und \textls{Abel}'schen Functionen mit so grossem Erfolge geschehen ist, das Imaginäre in die Theorie anderer transcendenter Functionen einzuführen; ich habe dazu in meiner Inauguraldissertation die nothwendigsten allgemeinen Vorarbeiten geliefert. (Vgl. diese Dissertation Art. 20.)

2. In Verbindung damit stehen neue Methoden zur Integration partieller Differentialgleichungen, welche ich bereits auf mehrere physikalische Gegenstände mit Erfolg angewandt habe.

3. Meine Hauptarbeit betrifft eine neue Auffassung der bekannten Naturgesetze --- Ausdruck derselben mittelst anderer Grundbegriffe --- wodurch die Benutzung der experimentellen Data über die Wechselwirkung zwischen Wärme, Licht, Magnetismus und Electricität zur Erforschung ihres Zusammenhangs möglich wurde. Ich wurde dazu hauptsächlich durch das Studium der Werke \textls{Newton}'s, \textls{Euler}'s und --- andererseits --- \textls{Herbart}'s geführt. Was letzteren betrifft, so konnte ich mich den frühesten Untersuchungen \textls{Herbart}'s, deren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0524}{App}{508}\WHead{L}{508}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0524}{Works\enspace / \enspace Appendix}{rie-rest}{\PrintNumber{R-0524}{508}}%
Resultate in seinen Promotions- und Habilitationsthesen (vom 22. u. 23. October 1802) ausgesprochen sind, fast völlig anschliessen, musste aber von dem späteren Gange seiner Speculation in einem wesentlichen Punkte abweichen, wodurch eine Verschiedenheit in Bezug auf seine Naturphilosophie und diejenigen Sätze der Psychologie, welche deren Verbindung mit der Naturphilosophie betreffen, bedingt ist.“

Ferner an einer andern Stelle zu genauerer Bezeichnung des Standpunktes:

„Der Verfasser ist Herbartianer in Psychologie und Erkenntnisstheorie (Methodologie und Eidolologie), \textls{Herbart}'s Naturphilosophie und den darauf bezüglichen metaphysischen Disciplinen (Ontologie und Synechologie) kann er meistens nicht sich anschliessen.“

Die drei unter dem gemeinsamen Titel „III. Naturphilosophie“ vereinigten Fragmente haben in dieser zweiten Auflage eine Umstellung erfahren. Die Nummer 2 der ersten Auflage ist mit Nr. 3 vertauscht worden. Nach einer durch innere Gründe gut unterstützten Vermuthung des Herrn Dr. \textls{Isenkrahe} in Bonn ist es nämlich der mit der Ueberschrift „Gravitation und Licht“ bezeichnete Aufsatz, auf den sich die im Lebenslauf mitgetheilte Stelle eines Briefes von \textls{Riemann} vom 28. Dec. 1853 bezieht, wonach \textls{Riemann} eine Veröffentlichung dieser Untersuchungen im Auge hat. Der in ganz anderen Gedankenkreisen sich bewegende Aufsatz „Neue mathematische Principien der Naturphilosophie“, mit der Bemerkung „gefunden am 1. März 1853“ ist demnach früheren Ursprungs, und die darin ausgesprochene kühne Hypothe\Sic{120} des Verschwindens der Materie später von \textls{Riemann} nicht weiter verfolgt worden.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0525,level=1]{Psychology and metaphysics}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0525}{AppI}{509}\WHead{N}{}{}}%
\Folio{R-0525}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0525}{509}}%
\begin{flushright}
\small
\begin{tabular}{@{}l@{}}
Nec mea dona tibi studio disperta fideli\\
Intellecta prius quam sint, contemta relinquas.\\
\multicolumn{1}{@{}r@{}}{\textls{Lucretius}.}
\end{tabular}
\end{flushright}

\begin{center}
\Large I.\ Zur Psychologie und Metaphysik.
\end{center}

Mit jedem einfachen Denkact tritt etwas Bleibendes, Substantielles in unsere Seele ein. Dieses Substantielle erscheint uns zwar als eine Einheit, scheint aber (in sofern es der Ausdruck eines räumlich und zeitlich ausgedehnten ist) eine innere Mannigfaltigkeit zu enthalten; ich nenne es daher „\textls{Geistesmasse}“. --- Alles Denken ist hiernach Bildung neuer Geistesmassen.

Die in die Seele eintretenden Geistesmassen erscheinen uns als Vorstellungen; ihr verschiedener innerer Zustand bedingt die verschiedene Qualität derselben.

Die sich bildenden Geistesmassen verschmelzen, verbinden oder compliciren sich in bestimmtem Grade, theils unter einander, theils mit älteren Geistesmassen. Die Art und Stärke dieser Verbindungen hängt von Bedingungen ab, die von \textls{Herbart} nur zum Theil erkannt sind und die ich in der Folge ergänzen werde. Sie beruht hauptsächlich auf der inneren Verwandtschaft der Geistesmassen.

Die Seele ist eine compacte, aufs Engste und auf die mannigfaltigste Weise in sich verbundene Geistesmasse. Sie wächst beständig durch eintretende Geistesmassen, und hierauf beruht ihre Fortbildung.

Die einmal gebildeten Geistesmassen sind unvergänglich, ihre Verbindungen unauflöslich; nur die relative Stärke dieser Verbindungen ändert sich durch das Hinzukommen neuer Geistesmassen.

Die Geistesmassen bedürfen zum Fortbestehen keines materiellen Trägers und üben auf die Erscheinungswelt keine dauernde Wirkung aus. Sie stehen daher in keiner Beziehung zu irgend einem Theile der Materie und haben daher keinen Sitz im Raume.

Dagegen bedarf alles Eintreten, Entstehen, alle Bildung neuer Geistesmassen und alle Vereinigung derselben eines materiellen Trägers. Alles Denken geschieht daher an einem bestimmten Ort.

(Nicht das Behalten unserer Erfahrung, nur das Denken strengt an, und der Kraftaufwand ist, soweit wir dies schätzen können, der geistigen Thätigkeit proportional.)%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0526}{AppI}{510}\WHead{L}{510}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0526}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0526}{510}}%
Jede eintretende Geistesmasse regt alle mit ihr verwandten Geistesmassen an und zwar desto stärker, je geringer die Verschiedenheit ihres inneren Zustandes (Qualität) ist.

Diese Anregung beschränkt sich aber nicht blos auf die verwandten Geistesmassen, sondern erstreckt sich mittelbar auch auf die mit ihnen zusammenhängenden (d. h. in früheren Denkprocessen mit ihnen verbundenen). Wenn also unter den verwandten Geistesmassen ein Theil unter sich zusammenhängt, so werden diese nicht blos unmittelbar, sondern auch mittelbar angeregt und daher verhältnissmässig stärker als die übrigen.

Die Wechselwirkung zweier gleichzeitig sich bildenden Geistesmassen wird bedingt durch einen materiellen Vorgang zwischen den Orten, wo beide gebildet werden. Ebenso treten aus materiellen Ursachen alle sich bildenden Geistesmassen mit unmittelbar vorher gebildeten in unmittelbare Wechselwirkung; mittelbar aber werden alle mit diesen zusammenhängenden älteren Geistesmassen zur Wirksamkeit angeregt, und zwar desto schwächer, je entfernter sie mit ihnen und je weniger sie unter sich zusammenhängen.

Die allgemeinste und einfachste Aeusserung der Wirksamkeit älterer Geistesmassen ist die Reproduction, welche darin besteht, dass die wirkende Geistesmasse eine ihr ähnliche zu erzeugen strebt.

Die Bildung neuer Geistesmassen beruht auf der gemeinschaftlichen Wirkung theils älterer Geistesmassen, theils materieller Ursachen, und zwar hemmt oder begünstigt sich alles gemeinschaftlich Wirkende nach der inneren Ungleichartigkeit oder Gleichartigkeit der Geistesmassen, welche es zu erzeugen strebt.

\WRule

Die Form der sich bildenden Geistesmasse (oder die Qualität der ihre Bildung begleitenden Vorstellung) hängt ab von der relativen Bewegungsform der Materie, in welcher sie gebildet wird, so dass gleiche Bewegungsform der Materie eine gleiche Form der in ihr gebildeten Geistesmasse bedingt, und umgekehrt gleiche Form der Geistesmasse eine gleiche Bewegungsform der Materie, in welcher sie gebildet ist, voraussetzt.

Sämmtliche gleichzeitig (in unserem Cerebrospinalsystem) sich bildenden Geistesmassen verbinden sich in Folge eines physischen (chemisch-electrischen) Processes zwischen den Orten, wo sie sich bilden.

Jede Geistesmasse strebt eine gleichgeformte Geistesmasse zu erzeugen. Sie strebt also diejenige Bewegungsform der Materie herzustellen, bei welcher sie gebildet ist.

\WRule%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0527}{AppI}{511}\WHead{R}{511}{I. Zur Psychologie und Metaphysik.}}%
\Folio{R-0527}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0527}{511}}%
Die Annahme einer Seele als eines einheitlichen Trägers des Bleibenden, welches in den einzelnen Acten des Seelenlebens erzeugt wird (der Vorstellungen), stützt sich

1. auf den engen Zusammenhang und die gegenseitige Durchdringung aller Vorstellungen. Um aber die Verbindung einer bestimmten neuen Vorstellung mit anderen zu erklären, ist die Annahme eines einheitlichen Trägers allein \textls{nicht ausreichend}; vielmehr muss die Ursache, weshalb sie gerade diese bestimmten Verbindungen in dieser bestimmten Stärke eingeht, in den Vorstellungen, mit welchen sie sich verbindet, gesucht werden. \textls{Neben} diesen Ursachen aber ist die Annahme eines einheitlichen Trägers aller Vorstellungen überflüssig \Wdots{4}

\WRule

Wenden wir nun diese Gesetze geistiger Vorgänge, auf welche die Erklärung unserer eigenen inneren Wahrnehmung führt, zur Erklärung der auf der Erde wahrgenommenen Zweckmässigkeit, d. h. zur Erklärung des Daseins und der geschichtlichen Entwicklung an.

Zur Erklärung unseres Seelenlebens mussten wir annehmen, dass die in unseren Nervenprocessen erzeugten Geistesmassen als Theile unserer Seele fortdauern, dass ihr innerer Zusammenhang ungeändert fortbesteht, und sie nur in sofern einer Veränderung unterworfen sind, als sie mit anderen Geistesmassen in Verbindung treten.

Eine unmittelbare Consequenz dieser Erklärungsprincipien ist es dass die Seelen der organischen Wesen, d. h. die während ihres Lebens entstandenen compacten Geistesmassen, auch nach dem Tode fortbestehen. (Ihr isolirtes Fortbestehen genügt nicht.) Um aber die planmässige Entwicklung der organischen Natur, bei welcher offenbar die früher gesammelten Erfahrungen den späteren Schöpfungen zur Grundlage dienten, zu erklären, müssen wir annehmen, dass diese Geistesmassen in eine grössere compacte Geistesmasse, die Erdseele, eintreten und dort nach denselben Gesetzen einem höheren Seelenleben dienen, wie die in unseren Nervenprocessen erzeugten Geistesmassen unserem eigenen Seelenleben·

Wie also z. B. bei dem Sehen einer rothen Fläche die in einer Menge einzelner Primitivfasern erzeugten Geistesmassen zu einer einzigen compacten Geistesmasse sich verbinden, welche gleichzeitig in unserem Denken auftritt, so werden auch die in den verschiedenen Individuen eines Pflanzengeschlechts erzeugten Geistesmassen, welche aus einer klimatisch wenig verschiedenen Gegend der Erdoberfläche in die Erdseele eintreten, zu einem Gesammteindruck sich verbinden. Wie die verschiedenen Sinneswahrnehmungen von demselben Gegenstande sich in unserer Seele zu einem Bilde desselben vereinigen, so%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0528}{AppI}{512}\WHead{L}{512}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0528}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0528}{512}}%
werden sämmtliche Pflanzen eines Theils der Erdoberfläche der Erdseele ein bis ins Feinste ausgearbeitetes Bild von dem klimatischen und chemischen Zustande desselben geben. Auf diese Weise erklärt sich, wie aus dem früheren Leben der Erde sich der Plan zu späteren Schöpfungen entwickelt.

Aber nach unseren Erklärungsprincipien bedarf zwar das Fortbestehen vorhandener Geistesmassen keines materiellen Trägers, aber alle Verbindung derselben, wenigstens alle Verbindung verschiedenartiger Geistesmassen kann nur mittelst neuer in einem gemeinschaftlichen Nervenprocesse erzeugter Geistesmassen geschehen.

Aus Gründen, die später entwickelt werden sollen, können wir das Substrat einer geistigen Thätigkeit nur in der ponderablen Materie suchen.

Nun ist es eine Thatsache, dass die starre Erdrinde und alles Ponderable über ihr nicht einem gemeinschaftlichen geistigen Processe dient, sondern die Bewegungen dieser ponderablen Massen aus andern Ursachen erklärt werden müssen.

Hiernach bleibt nur die Annahme übrig, dass die ponderablen Massen innerhalb der erstarrten Erdrinde Träger des Seelenlebens der Erde sind.

Sind diese dazu geeignet? Welches sind die äusseren Bedingungen für die Möglichkeit des Lebensprocesses? Die allgemeinen Erfahrungen über die unserer Beobachtung zugänglichen Lebensprocesse müssen dabei die Grundlage bilden; aber nur in soweit es uns gelingt, sie zu erklären, können wir daraus Schlüsse ziehen, welche auch auf andere Erscheinungskreise anwendbar sind.

Die allgemeinen Erfahrungen über die äusseren Bedingungen des Lebensprocesses in dem uns zugänglichen Erscheinungskreise sind:

1. Je höher und vollständiger entwickelt der Lebensprocess, desto mehr bedürfen die Träger desselben des Schutzes gegen äussere Bewegungsursachen, welche die relative Lage der Theile zu verändern streben.

2. Die uns bekannten physikalischen Processe (Stoffwechsel), welche dem Denkprocesse als Mittel dienen:

\textit{a}) Absorption von elastischen durch liquide Flüssigkeiten.

\textit{b}) Endosmose.

\textit{c}) Bildung und Zersetzung von chemischen Verbindungen.

\textit{d}) galvanische Ströme.

3. Die Stoffe in den Organismen haben keine erkennbare krystallinische Structur, sie sind theils fest (sehr wenig spröde), theils%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0529}{AppI}{513}\WHead{R}{513}{I. Zur Psychologie und Metaphysik.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{33}}%
\Folio{R-0529}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0529}{513}}%
gelatinös, theils liquide oder elastische Flüssigkeiten, immer aber porös, d. h. von elastischen Flüssigkeiten merklich durchdringbar.

4. Unter allen chemischen Elementen sind nur die vier sogenannten organischen allgemeine Träger des Lebensprocesses, und von diesen sind wieder ganz bestimmte Verbindungen, die sogenannten organisirenden, Bestandtheile der organischen Körper (Proteinstoffe, Cellulose etc.).

5. Die organischen Verbindungen bestehen nur bis zu einer bestimmten oberen Temperaturgrenze, und nur bis zu einer bestimmten unteren können sie Träger des Lebensprocesses sein.

ad. 1. Veränderungen in der relativen Lage der Theile werden in stufenweise geringerem Grade bewirkt durch mechanische Kräfte, durch Temperaturänderungen, durch Lichtstrahlen; hiernach können wir die Thatsachen, deren allgemeiner Ausdruck unser Satz ist, folgendermassen ordnen:

1. Die Fortpflanzbarkeit der niederen Organismen durch Theilung. Die bei den höheren Thierorganismen allmählich abnehmende Reproductionsfähigkeit.

2. Die Theile der Pflanze sind gegen Temperaturänderungen desto empfindlicher, je intensiver und je höher entwickelt der Lebensprocess in ihnen ist. In den höheren Thierorganismen herrscht, und zwar in den wichtigsten Theilen am vollkommensten, eine fast constante Wärme.

3. Die Theile des Nervensystems, welche selbständiger Denkthätigkeit dienen, sind gegen alle diese Einflüsse möglichst geschützt.

Die zuerst aufgeführte Thatsache hat ihren Grund offenbar darin, dass die relative Lage der Theile desto eher von Vorgängen im Innern der Materie bestimmt werden kann, je weniger sie von äusseren Bewegungsursachen bestimmt wird. Diese Unabhängigkeit von äusseren Bewegungsursachen findet aber innerhalb der Erdrinde in einem weit höheren Grade statt, als es sich durch organische Einrichtungen ausserhalb der Erdrinde irgend erreichen liess.

Unter den folgenden Thatsachen, welche wir im Zusammenhang betrachten, sind die unter 4. und 5. zusammengestellten anscheinend unserer Annahme entgegen; in der That würden sie es sein, wenn diesen von uns wahrgenommenen Bedingungen für die Möglichkeit eines Lebensprocesses eine absolute Gültigkeit beizulegen wäre und nicht bloss eine relative für unsern Erfahrungskreis. Gegen ersteres aber sprechen folgende Gründe:

1. Man müsste alsdann die ganze Natur, mit Ausnahme der Erdoberfläche für todt halten, denn auf allen andern Himmelskörpern%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0530}{AppI}{514}\WHead{L}{514}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0530}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0530}{514}}%
herrschen Wärme- und Druckverhältnisse, unter welchen die organischen Verbindungen nicht bestehen können.

2. Es ist ungereimt, anzunehmen, dass auf der erstarrten Erdrinde Organisches aus Unorganischem entstanden sei. Um das Entstehen der niedersten Organismen auf der Erdrinde zu erklären, muss man schon ein organisirendes Princip, also einen Denkprocess unter Bedingungen annehmen, unter welchen die organischen Verbindungen nicht bestehen konnten.

Wir müssen daher annehmen, dass diese Bedingungen nur für den Lebensprocess unter den jetzigen Verhältnissen auf der Oberfläche der Erde gültig sind, und nur in soweit es uns gelingt, sie zu erklären, können wir daraus die Möglichkeit des Lebensprocesses unter anderen Verhältnissen beurtheilen.

Weshalb also sind nur die vier organischen Elemente allgemeine Träger des Lebensprocesses? Der Grund kann nur in Eigenschaften gesucht werden, durch welche sich diese vier Elemente von allen übrigen unterscheiden.

1. Eine solche allgemeine Eigenschaft dieser vier Elemente findet sich nun darin, dass sie und ihre Verbindungen von allen Stoffen am schwersten und zum Theil bis jetzt gar nicht condensirt werden können.

2. Eine andere gemeinsame Eigenschaft derselben ist die grosse Mannigfaltigkeit ihrer Verbindungen und deren leichte Zersetzbarkeit. Diese Eigenschaft könnte aber ebenso wohl Folge, als Grund ihrer Verwendung zu Lebensprocessen sein.

Dass aber die erstere Eigenschaft, schwer condensirt werden zu können, diese vier Elemente vorzugsweise geeignet macht, Lebensprocessen zu dienen, wird einigermassen schon unmittelbar aus den unter 2. und 3. zusammengestellten thatsächlichen Bedingungen des Lebensprocesses erklärlich, noch mehr aber wenn man die Erscheinungen bei der Condensation der Gase zu liquiden Flüssigkeiten und festen Körpern auf Ursachen zurück zu führen sucht\Wdots{3}

\WRule[.15\linewidth]

Zend-Avesta in der That ein lebendig machendes Wort\WMark{*)}\PrintNote{R-0530-1}{514}{\WMark{*)}\, Vgl. \textls{Fechner}, Zend-Avesta, I, Vorrede S. V.}, neues Leben schaffend unserem Geiste im Wissen wie im Glauben; denn wie mancher Gedanke, welcher, einst zwar im Entwicklungsgang der Menschheit mächtig wirkend, nur durch Ueberlieferung in uns fortdauerte, ersteht jetzt auf einmal aus seinem Scheintode in reinerer Form zu neuem Leben, neues Leben enthüllend in der Natur. Denn wie unermesslich erweitert sich vor unserm Blick das Leben der Natur,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0531}{AppI}{515}\WHead{R}{515}{I. Zur Psychologie und Metaphysik.}\WSig{}{33*}}%
\Folio{R-0531}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0531}{515}}%
welches bisher nur auf der Oberfläche der Erde sich ihm kund that, wie unaussprechlich erhabener erscheint es als bisher. Was wir als den Sitz sinn- und bewusstlos wirkender Kräfte betrachteten, das erscheint jetzt als die Werkstatt der höchsten geistigen Thätigkeit. In wunderbarer Weise erfüllt sich, was unser grosser Dichter als das Ziel, welches dem Geist des Forschers vorschwebte, in vorschauender Begeisterung geschildert hat.

Wie \textls{Fechner} in seiner Nanna die Beseeltheit der Pflanzen darzuthun sucht, so ist der Ausgangspunkt seiner Betrachtungen im Zend-Avesta die Lehre von der Beseeltheit der Gestirne. Die Methode, deren er sich bedient, ist nicht die Abstraction allgemeiner Gesetze durch die Induction und die Anwendung und Prüfung derselben in der Naturerklärung, sondern die Analogie. Er vergleicht die Erde mit unserem eigenen Organismus, von welchem wir wissen, dass er beseelt ist. Er sucht dabei nicht blos einseitig die Aehnlichkeiten auf, sondern lässt auch ebenso sehr den Unähnlichkeiten ihr Recht angedeihen, und kommt so zu dem Resultat, dass alle Aehnlichkeiten darauf hinweisen, dass die Erde ein beseeltes Wesen, alle Unähnlichkeiten aber darauf, dass sie ein weit höher stehendes beseeltes Wesen, als wir, sei. Die überzeugende Kraft dieser Darstellung liegt in ihrer allseitigen Durchführung im Einzelnen. Der Gesammteindruck des vor uns aufgerollten Bildes von dem Leben der Erde muss der Ansicht Evidenz geben und ersetzen, was den einzelnen Schlüssen an Strenge fehlt. Diese Evidenz beruht wesentlich auf der Anschaulichkeit des Bildes, auf seiner grösstmöglichen Ausführung ins Einzelne. Ich würde daher der \textls{Fechner}'schen Ansicht zu schaden glauben, wenn ich hier den Gang, welchen er in seinem Werke nimmt, im Auszug darzulegen versuchte. Bei der folgenden Besprechung der \textls{Fechner}schen Ansichten werde ich also von der Form, in welcher sie vorgetragen sind, absehen und nur das Substantielle derselben ins Auge fassen, und mich dabei auf die erstere Methode, die Abstraction allgemeiner Gesetze durch Induction und ihre Bewährung in der Naturerklärung stützen.

Fragen wir zunächst: woraus schliessen wir die Beseeltheit eines Dinges (das Stattfinden eines fortdauernden einheitlichen Denkprocesses in ihm)? Unserer eigenen Beseeltheit sind wir unmittelbar gewiss, bei Anderen (Menschen und Thieren) schliessen wir sie aus individuellen zweckmässigen Bewegungen.

Ueberall, wo wir wohlgeordnete Zweckmässigkeit auf eine Ursache zurückführen, suchen wir diese Ursache in einem Denkprocesse; eine andere Erklärung haben wir nicht. Das Denken selbst aber kann ich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0532}{AppI}{516}\WHead{L}{516}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0532}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0532}{516}}%
wenigstens nur für einen Vorgang im Innern der ponderablen Materie halten. Die Unmöglichkeit, das Denken aus räumlichen Bewegungen der Materie zu erklären, wird bei einer unbefangenen Zergliederung der inneren Wahrnehmung wohl Jedermann einleuchten; doch mag die abstracte Möglichkeit einer solchen Erklärung hier zugegeben werden.

Dass auf der Erde Zweckmässigkeit wahrgenommen werde, wird Niemand läugnen. Es fragt sich also: wohin haben wir den Denkprocess, welcher die Ursache dieser Zweckmässigkeit ist, zu verlegen?

Es ist hier nur von bedingten (in begrenzten Zeiten und Räumen stattfindenden) Zwecken die Rede; unbedingte Zwecke finden ihre Erklärung in einem ewigen (nicht in einem Denkprocess erzeugten) Wollen. Die einzige Zweckmässigkeit, deren Ursache wir wahrnehmen, ist die Zweckmässigkeit unserer eigenen Handlungen. Sie entspringt aus dem Wollen der Zwecke und dem Nachdenken über die Mittel.

Finden wir nun einen aus ponderabler Materie bestehenden Körper, in welchem ein System von fortlaufenden Zweck- und Wirkungsbezügen vollkommen zum Abschluss kommt, so können wir zur Erklärung dieser Zweckmässigkeit einen fortwährenden einheitlichen Denkprocess in demselben annehmen; und diese Hypothese wird die wahrscheinlichste sein, wenn 1) die Zweckmässigkeiten nicht schon in Theilen des Körpers zum Abschluss kommen, und 2) kein Grund vorhanden ist, die Ursache derselben in einem grösseren Ganzen, welchem der Körper angehört, zu suchen.

Wenden wir dies auf die in Menschen, Thieren und Pflanzen wahrgenommene Zweckmässigkeit an, so ergiebt sich, dass ein Theil dieser Zweckmässigkeiten aus einem Denkprocess im Innern dieser Körper zu erklären ist, ein anderer Theil, die Zweckmässigkeit des Organismus, aber aus einem Denkprocess in einem grösseren Ganzen.

Die Gründe hierfür sind:

1. Die Zweckmässigkeit der organischen Einrichtungen findet nicht in den einzelnen Organismen ihren Abschluss. Die Gründe für die Einrichtung des menschlichen Organismus sind offenbar in der Beschaffenheit der ganzen Erdoberfläche, die organische Natur mit eingerechnet, zu suchen.

2. Die organischen Bewegungen wiederholen sich unzählbar, theils in verschiedenen Individuen neben einander, theils in dem Leben eines Individuums oder eines Geschlechts nach einander. Für die Zweckmässigkeit, welche in ihnen für sich schon liegt, ist also nicht in jedem Fall eine besondere, sondern eine gemeinsame Ursache anzunehmen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0533}{AppI}{517}\WHead{R}{517}{I. Zur Psychologie und Metaphysik.}}%
\Folio{R-0533}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0533}{517}}%
3. Die organischen Einrichtungen erhalten theils (bei Menschen und Thieren) im Leben der einzelnen Individuen, theils (bei Pflanzen und Embryonen) im Leben der einzelnen Geschlechter keine Fortbildung. Die Ursache ihrer \textls{Zweckmässigkeit} ist also nicht in einem gleichzeitig fortlaufenden Denkprocess zu suchen.

Nach Abzug dieser (organischen) Zweckmässigkeiten bleibt nun bei Menschen und Thieren anerkannter Maassen, bei Pflanzen nach \textls{Fechner's} Ansicht, noch ein abgeschlossenes System in einander greifender veränderlicher Zweck- und Wirkungsbezüge übrig; und diese Zweckmässigkeit ist aus einem einheitlichen Denkprocesse in ihnen zu erklären.

Diese Folgerungen aus unseren Principien werden durch unsere innere Wahrnehmung bestätigt.

Nach denselben Principien aber müssen wir die Ursache der in den Organismen wahrgenommenen Zweckmässigkeiten in einem einheitlichen Denkprocesse in der Erde suchen aus folgenden Gründen:

\textit{a}) Die Zweck- und Wirkungsbezüge in dem organischen Leben auf der Erde zerfallen nicht in einzelne Systeme, sondern es greift Alles in einander. Sie können daher nicht aus mehreren besonderen Denkprocessen in Theilen der Erde erklärt werden.

\textit{b}) Es ist, so weit unsere Erfahrung reicht, kein Grund vorhanden, die Ursachen dieser Zweckmässigkeiten in einem grösseren Ganzen zu suchen. Alle Organismen sind nur zum Leben auf der Erde bestimmt. Der Zustand der Erdrinde enthält daher sämmtliche (äussere) Gründe ihrer Einrichtung.

\textit{c}) Sie sind individuell. Nach Allem, was die Erfahrung darüber lehrt, müssen wir annehmen, dass sie sich auf andern Himmelskörpern nicht wiederholen.

\textit{d}) Sie bleiben nicht während des Lebens der Erde. Es treten vielmehr im Lauf desselben immer neue, vollkommenere Organismen auf. Wir müssen also die Ursache in einem gleichzeitig zu höheren Stufen fortschreitenden Denkprocesse suchen.

Vom Standpunkt der exacten Naturwissenschaft, der Natur-Erklärung aus Ursachen ist also die Annahme einer Erdseele eine Hypothese zur Erklärung des Daseins und der geschichtlichen Entwicklung der organischen Welt.

\WRule[.05\linewidth]

„Wenn der Leib der niederen Seele stirbt“, sagt \textls{Fechner}, „nimmt die obere Seele sie aus ihrem Anschauungsleben in ihr Erinnerungsleben%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0534}{AppI}{518}\WHead{L}{518}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0534}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0534}{518}}%
auf.“ Die Seelen der gestorbenen Geschöpfe sollen also die Elemente bilden für das Seelenleben der Erde.

Die verschiedenen Denkprocesse scheinen sich hauptsächlich zu unterscheiden durch ihren zeitlichen Rhythmus. Wenn die Pflanzen beseelt sind, so müssen Stunden und Tage für sie sein, was für uns Secunden sind; der entsprechende Zeitraum für die Erdseele, wenigstens für ihre Thätigkeit nach aussen, umfasst vielleicht viele Jahrtausende. Soweit die geschichtliche Erinnerung der Menschheit reicht, sind alle Bewegungen der unorganischen Erdrinde wohl noch aus mechanischen Gesetzen zu erklären.

\WRule[.15\linewidth]

\begin{center}
\textbf{Antinomien.}
\end{center}

\noindent\begin{tabular}{@{}p{.47\linewidth}@{\hspace{.06\linewidth}}p{.47\linewidth}@{}}
\multicolumn{1}{@{}c}{\small\textls{Thesis.}} & \multicolumn{1}{c@{}}{\small\textls{Antithesis.}}\\
\hspace*{1.5em}Endliches, Vorstellbares. & \hspace*{1.5em}Unendliches, Begriffssysteme, die an der Grenze des Vorstellbaren liegen.\\[1ex]
\multicolumn{2}{c}{I.}\\
\hspace*{1.5em}Endliche Zeit- und Raumelemente. & \hspace*{1.5em}Stetiges.\\[1ex]
\multicolumn{2}{c}{II.}\\
\hspace*{1.5em}Freiheit, d. h. nicht das Vermögen, absolut anzufangen, sondern zwischen zwei oder mehreren gegebenen Möglichkeiten zu entscheiden. & \hspace*{1.5em}Determinismus.\\
\hspace*{1.5em}Damit trotz völlig bestimmter Gesetze des Wirkens der Vorstellungen Entscheidung durch Willkür möglich sei, muss man annehmen, dass der psychische Mechanismus selbst die Eigenthümlichkeit hat oder wenigstens in seiner Entwicklung annimmt, die Nothwendigkeit derselben herbeizuführen. & \hspace*{1.5em}Niemand kann beim Handeln die Ueberzeugung aufgeben, dass die Zukunft durch sein Handeln mitbestimmt wird.\\[1ex]
\multicolumn{2}{c}{III.}\\
\hspace*{1.5em}Ein zeitlich wirkender Gott (Weltregierung). & \hspace*{1.5em}Ein zeitloser, persönlicher, allwissender, allmächtiger, allgütiger Gott (Vorsehung).
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0535}{AppI}{519}\WHead{R}{519}{I. Zur Psychologie und Metaphysik.}}%
\Folio{R-0535}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0535}{519}}%
\noindent\begin{tabular}{@{}p{.47\linewidth}@{\hspace{.06\linewidth}}p{.47\linewidth}@{}}
\multicolumn{2}{c}{IV.}\\
\multicolumn{1}{@{}c}{\small\textls{Thesis.}} & \multicolumn{1}{c@{}}{\small\textls{Antithesis.}}\\
\hspace*{1.5em}Unsterblichkeit. & \hspace*{1.5em}Ein unserer zeitlichen Erscheinung zu Grunde liegendes Ding an sich mit transcendentaler Freiheit, radicalem Bösen, intelligiblem Charakter ausgestattet.\\[1ex]
\hspace*{1.5em}Freiheit ist sehr wohl vereinbar mit strenger Gesetzmässigkeit des Naturlaufs. Aber der Begriff eines zeitlosen Gottes ist daneben nicht haltbar. Es muss vielmehr die Beschränkung, welche Allmacht und Allwissenheit durch die Freiheit der Geschöpfe in der oben festgestellten Bedeutung erleiden, aufgehoben werden durch die Annahme eines zeitlich wirkenden Gottes, eines Lenkers der Herzen und Geschicke der Menschen, der Begriff der Vorsehung muss ergänzt und zum Theil ersetzt werden durch den Begriff der Weltregierung. &
\end{tabular}

\begin{center}
\textbf{Allgemeines Verhältniss der Begriffssysteme der Thesis und Antithesis.}
\end{center}

Die Methode, welche \textls{Newton} zur Begründung der Infinitesimalrechnung anwandte, und welche seit Anfang dieses Jahrhunderts von den besten Mathematikern als die einzige anerkannt worden ist, welche sichere Resultate liefert, ist die Grenzmethode. Die Methode besteht darin, dass man statt eines stetigen Uebergangs von einem Werth einer Grösse zu einem andern, von einem Orte zu einem andern, oder überhaupt von einer Bestimmungsweise eines Begriffs zu einer andern zunächst einen Uebergang durch eine endliche Anzahl von Zwischenstufen betrachtet und dann die Anzahl dieser Zwischenstufen so wachsen lässt, dass die Abstände zweier aufeinanderfolgender Zwischenstufen sämmtlich ins Unendliche abnehmen.

Die Begriffssysteme der Antithesis sind zwar durch negative Prädicate fest bestimmte Begriffe, aber nicht positiv vorstellbar.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0536}{AppI}{520}\WHead{L}{520}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0536}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0536}{520}}%
Eben deshalb, weil ein genaues und vollständiges Vorstellen dieser Begriffssysteme unmöglich ist, sind sie der directen Untersuchung und Bearbeitung durch unser Nachdenken unzugänglich. Sie können aber als an der Grenze des Vorstellbaren liegend betrachtet werden, d. h. man kann ein innerhalb des Vorstellbaren liegendes Begriffssystem bilden, welches durch blosse Aenderung der Grössenverhältnisse in das gegebene Begriffssystem übergeht. Von den Grössenverhältnissen abgesehen, bleibt das Begriffssystem bei dem Uebergang zur Grenze ungeändert. In dem Grenzfall selbst aber verlieren einige von den Correlativbegriffen des Systems ihre Vorstellbarkeit, und zwar solche, welche die Beziehung zwischen andern Begriffen vermitteln.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0537,level=1]{Theory of knowledge}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0537}{AppII}{521}\WHead{N}{}{}}%
\Folio{R-0537}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0537}{521}}%
\begin{center}{\Large II.\quad Erkenntnisstheoretisches.}\par\medskip
\textbf{Versuch einer Lehre von den Grundbegriffen der Mathematik und Physik als Grundlage für die Naturerklärung.}
\end{center}

\textls{Naturwissenschaft} ist der Versuch, die Natur durch genaue \textls{Begriffe} aufzufassen.

Nach den Begriffen, durch welche wir die Natur auffassen, werden nicht bloss in jedem Augenblick die Wahrnehmungen ergänzt, sondern auch künftige Wahrnehmungen als nothwendig, oder, insofern das Begriffssystem dazu nicht vollständig genug ist, als wahrscheinlich vorher bestimmt; es bestimmt sich nach ihnen, was „möglich“ ist (also auch was „nothwendig“ oder wessen Gegentheil unmöglich ist) und es kann der Grad der Möglichkeit (der „Wahrscheinlichkeit“) jedes einzelnen nach ihnen möglichen Ereignisses, wenn sie genau genug sind, mathematisch bestimmt werden.

Tritt dasjenige ein, was nach diesen Begriffen nothwendig oder wahrscheinlich ist, so werden sie dadurch bestätigt, und auf dieser Bestätigung durch die Erfahrung beruht das Zutrauen, welches wir ihnen schenken. Geschieht aber Etwas, was nach ihnen nicht erwartet wird, also nach ihnen unmöglich oder unwahrscheinlich ist, so entsteht die Aufgabe, sie so zu ergänzen oder, wenn nöthig, umzuarbeiten, dass nach dem vervollständigten oder verbesserten Begriffssystem das Wahrgenommene aufhört, unmöglich oder unwahrscheinlich zu sein. Die Ergänzung oder Verbesserung des Begriffssystems bildet die „Erklärung“ der unerwarteten Wahrnehmung. Durch diesen Process wird unsere Auffassung der Natur allmählich immer vollständiger und richtiger, geht aber zugleich immer mehr hinter die Oberfläche der Erscheinungen zurück.

Die Geschichte der erklärenden Naturwissenschaften, soweit wir sie rückwärts verfolgen können, zeigt, dass dieses in der That der Weg ist, auf welchem unsere Naturerkenntniss fortschreitet. Die Begriffssysteme, welche ihnen jetzt zu Grunde liegen, sind durch allmähliche Umwandlung älterer Begriffssysteme entstanden, und die Gründe, welche zu neuen Erklärungsweisen trieben, lassen sich stets auf Widersprüche oder Unwahrscheinlichkeiten, die sich in den älteren Erklärungsweisen herausstellten, zurückführen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0538}{AppII}{522}\WHead{L}{522}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0538}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0538}{522}}%
Die Bildung neuer Begriffe, soweit sie der Beobachtung zugänglich ist, geschieht also durch jenen Process.

Es ist nun von \textls{Herbart} der Nachweis geliefert worden, dass auch \textls{die} zur Weltauffassung dienenden Begriffe, deren Entstehung wir weder in der Geschichte, noch in unserer eigenen Entwicklung verfolgen können, weil sie uns unvermerkt mit der Sprache überliefert werden, sämmtlich, in soweit sie mehr sind als blosse Formen der Verbindung der einfachen sinnlichen Vorstellungen, aus dieser Quelle abgeleitet werden können und daher nicht (wie nach \textls{Kant} die Kategorien) aus einer besonderen aller Erfahrung voraufgehenden Beschaffenheit der menschlichen Seele hergeleitet zu werden brauchen.

Dieser Nachweis ihres Ursprungs in der Auffassung des durch die sinnliche Wahrnehmung Gegebenen ist für uns deshalb wichtig, \textls{weil nur dadurch ihre Bedeutung in einer für die Naturwissenschaft genügenden Weise festgestellt werden kann}\Wdots{4}

\WRule

Nachdem der Begriff für sich bestehender Dinge gebildet worden ist, entsteht nun beim Nachdenken über die Veränderung, welche dem Begriffe des für sich Bestehens widerspricht, die Aufgabe, diesen schon bewährten Begriff so weit als möglich aufrecht zu erhalten. Hieraus entspringen gleichzeitig der Begriff der stetigen Veränderung, und der Begriff der Causalität.

Beobachtet wird nur ein Uebergang eines Dinges aus einem Zustand in einen anderen, oder, allgemeiner zu reden, aus einer Bestimmungsweise in eine andere, ohne dass dabei ein Sprung wahrgenommen wird. Bei der Ergänzung der Wahrnehmungen kann man nun entweder annehmen, dass der Uebergang durch eine sehr grosse aber endliche Anzahl für unsere Sinne unmerklicher Sprünge geschieht, oder dass das Ding durch alle Zwischenstufen aus dem einen Zustand in den andern übergeht. Der stärkste Grund für die letztere Auffassung liegt in der Forderung, den schon bewährten Begriff des für sich Bestehens der Dinge soweit als möglich aufrecht zu erhalten. Freilich ist es nicht möglich, sich einen Uebergang durch \textls{alle} Zwischenstufen wirklich vorzustellen, was aber, wie bemerkt, genau genommen von allen Begriffen gilt.

Zugleich aber wird nach dem früher gebildeten und in der Erfahrung bewährten Begriffe des für sich Bestehens der Dinge geschlossen, das Ding würde bleiben, was es ist, wenn nichts Anderes hinzukäme. Hierin liegt der Antrieb, zu jeder Veränderung eine Ursache zu suchen.

\WRule%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0539}{AppII}{523}\WHead{R}{523}{II. Erkenntnisstheoretisches.}}%
\Folio{R-0539}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0539}{523}}%
I. Wann ist unsere Auffassung der Welt wahr?

„Wenn der Zusammenhang unserer Vorstellungen dem Zusammenhange der Dinge entspricht.“

Die Elemente unseres Bildes von der Welt sind von den entsprechenden Elementen des abgebildeten Realen gänzlich verschieden. Sie sind etwas in uns; die Elemente des Realen etwas ausser uns. Aber die Verbindungen zwischen den Elementen im Bilde und im Abgebildeten müssen übereinstimmen, wenn das Bild wahr sein soll. Die Wahrheit des Bildes ist unabhängig von dem Grade der Feinheit des Bildes; sie hängt nicht davon ab, ob die Elemente des Bildes grössere oder kleinere Mengen des Realen repräsentiren. Aber die Verbindungen müssen einander entsprechen; es darf nicht im Bilde eine unmittelbare Wirkung zweier Elemente auf einander angenommen werden, wo in der Wirklichkeit nur eine mittelbare stattfindet. In diesem Falle würde das Bild falsch sein und der Berichtigung bedürfen; wird dagegen ein Element des Bildes durch eine Gruppe von feineren Elementen ersetzt, so dass seine Eigenschaften theils aus einfacheren Eigenschaften der feineren Elemente, theils aber aus ihrer Verbindung sich ergeben und also zum Theil begreiflich werden, so wächst dadurch zwar unsere Einsicht in den Zusammenhang der Dinge, aber ohne dass die frühere Auffassung für falsch erklärt werden müsste.

II. Woraus soll der Zusammenhang der Dinge gefunden werden?

„Aus dem Zusammenhange der Erscheinungen.“

Die Vorstellung von Sinnendingen in bestimmten räumlichen und zeitlichen Verhältnissen ist dasjenige, was beim absichtlichen Nachdenken über die Natur vorgefunden wird oder für dasselbe \textls{gegeben} ist. Es ist jedoch bekanntlich die \textls{Qualität} der Merkmale der Sinnendinge, Farbe, Klang, Ton, Geruch, Geschmack, Wärme oder Kälte, etwas lediglich unserer Empfindung Entnommenes, ausser uns nicht Existirendes.

Dasjenige, woraus der Zusammenhang der Dinge erkannt werden muss, sind also \textls{quantitative} Verhältnisse, die räumlichen und zeitlichen Verhältnisse der Sinnendinge und die Intensitätsverhältnisse der Merkmale und ihrer Qualitätsunterschiede.

Aus dem Nachdenken über den beobachteten Zusammenhang dieser Grössenverhältnisse muss sich die Erkenntniss des Zusammenhangs der Dinge ergeben.

\WRule%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0540}{AppII}{524}\WHead{L}{524}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0540}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0540}{524}}%
\begin{center}
\textbf{\textls{Causalität.}}
\end{center}

I. Was ein Agens zu bewirken strebt, muss durch den Begriff des Agens bestimmt sein; seine Action kann von nichts Anderem als von seinem eigenen Wesen abhängen.

II. Dieser Forderung wird genügt, wenn das Agens \textls{sich selbst} zu erhalten oder herzustellen strebt.

III. Eine solche Action ist aber nicht denkbar, wenn das Agens ein Ding, ein Seiendes ist, sondern nur, wenn es ein Zustand oder ein Verhältniss ist. Findet ein \textls{Streben}, etwas zu erhalten oder herzustellen Statt, so müssen auch Abweichungen, und zwar in verschiedenen Graden, von diesem Etwas möglich sein; und es wird in der That, in sofern dieser Bestrebung andere Betrebungen\Sic{121} widerstreiten, nur möglichst nahe erhalten oder hergestellt werden. Es giebt aber keine Grade des Seins, eine gradweise Verschiedenheit ist nur von Zuständen oder Verhältnissen denkbar. Wenn also ein Agens \textls{sich selbst} zu erhalten oder herzustellen strebt, so muss es ein Zustand oder ein Verhältniss sein.

IV. Eine solche Action eines Zustandes kann selbstredend nur auf solche Dinge stattfinden, die eines gleichen Zustandes fähig sind. Auf welche von diesen Dingen sie aber stattfindet und ob sie überhaupt stattfindet, kann aus dem Begriff des Agens nicht geschlossen werden.\WMark{*)}\PrintNote{R-0540-1}{524}{\WMark{*)}\, Diese Sätze gelten nur, wenn einem einfachen Realgrund das Wirken zugeschrieben werden soll.\par Wenn zwei Dinge \(a\) und \(b\) durch einen äusseren Grund in Verbindung treten, so kann entweder an die Verbindung, das Verbundensein, selbst, oder auch an die Veränderung ihres Grades, eine Folge \(c\) geknüpft sein. Die einfachste Annahme ist, dass die Folge \(c\) an das Verbundensein geknüpft ist.\par Es ist unnöthig, diese Betrachtungen weiter fortzuführen. Ihr Princip besteht darin, dass man den Satz festhält: „Was ein Agens zu bewirken strebt, muss durch den Begriff des Agens bestimmt sein“, diesen Satz aber nicht, wie \textls{Leibnitz} oder \textls{Spinoza} auf Wesen mit einer Mannigfaltigkeit von Bestimmungen, sondern auf Realgründe von möglichst grösster Einfachheit anwendet.\par \WRule Man pflegt im Deutschen sowohl actio als effectus durch Wirkung zu übersetzen. Da das Wort in der letzteren Bedeutung viel häufiger vorkommt, so entsteht leicht eine Undeutlichkeit, wenn man es für actio braucht, wie z. B. bei der gebräuchlichen Uebersetzung von „actio aequalis est reactioni“, „principium actionis minimae“. \textls{Kant} sucht sich dadurch zu helfen, dass er neben Wirkung, Wechselwirkung, den lateinischen Ausdruck actio, actio mutua in Klammern hinzufügt. Man könnte vielleicht sagen: „die Kraft ist gleich der Gegenkraft“, „Satz vom kleinsten Kraftaufwande“. Da aber in der That uns ein einfacher Ausdruck für agere, ein auf etwas Anderes gerichtetes Streben, fehlt, so möge mir der Gebrauch des Fremdworts gestattet sein.}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0541}{AppII}{525}\WHead{R}{525}{II. Erkenntnisstheoretisches.}}%
\Folio{R-0541}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0541}{525}}%
Sehr richtig bemerkt \textls{Kant}, dass durch die Zergliederung des Begriffs von einem Dinge weder gefunden werden könne, dass es sei, noch dass es die Ursache von etwas Anderem sei, dass also die Begriffe des Seins und der Causalität nicht analytisch seien und nur aus der \textls{Erfahrung} entnommen werden können. Wenn er aber später sich zu der Annahme genöthigt glaubt, dass der Causalbegriff aus einer aller Erfahrung vorausgehenden Beschaffenheit des erkennenden Subjects stamme, und ihn deshalb zu einer blossen Regel der Zeitfolge stempelt, durch welche in der Erfahrung mit jeder Wahrnehmung als Ursache \textls{jede beliebige andere} als Wirkung verknüpft werden könnte, so heisst dies das Kind mit dem Bade ausschütten. (Freilich müssen wir die Causalitätsverhältnisse aus der Erfahrung entnehmen; aber wir dürfen nicht darauf verzichten, unsere Auffassung dieser Erfahrungsthatsachen durch Nachdenken zu berichtigen und zu ergänzen.)

\WRule

Das Wort Hypothese hat jetzt eine etwas andere Bedeutung als bei \textls{Newton}. Man pflegt jetzt unter Hypothese Alles zu den Erscheinungen Hinzugedachte zu verstehen.

\textls{Newton} war weit entfernt von dem ungereimten Gedanken, als könne die Erklärung der Erscheinungen durch Abstraction gewonnen werden.

\textls{Newton}: Et haec de deo; de quo utique ex phaenomenis disserere ad philosophiam experimentalem pertinet. Rationem vero harum Gravitatis proprietatum ex phaenomenis nondum potui deducere, et Hypotheses non fingo. Quicquid enim ex Phaenomenis non deducitur, Hypothesis vocanda est.

\textls{Arago}, Oeuvres complètes T. 3. 505:

Une fois, une seule fois \textls{Laplace} s'élança dans la region\Sic{122} des conjectures. Sa conception ne fut alors rien moins qu'une cosmogonie.

\textls{Laplace} auf \textls{Napoleon's} Frage, weshalb in seiner Méc. cél. der Name Gottes nicht vorkomme: Sire, je n'avais pas besoin de cette hypothèse.

\WRule

Die Unterscheidung, welche \textls{Newton} zwischen Bewegungsgesetzen oder Axiomen und Hypothesen macht, scheint mir nicht haltbar. Das Trägheitsgesetz ist die Hypothese: Wenn ein materieller Punkt allein in der Welt vorhanden wäre und sich im Raum mit einer bestimmten Geschwindigkeit bewegte, so würde er diese Geschwindigkeit beständig behalten.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0542,level=1]{Natural philosophy}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0542}{AppIII}{526}\WHead{N}{}{}}%
\Folio{R-0542}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0542}{526}}%
\begin{center}\large III. Naturphilosophie.\end{center}

\begin{center}\textbf{I.\quad\textls{Molecularmechanik}.}\end{center}

Die freie Bewegung eines Systems materieller Punkte \(m_1,\, m_2 \Wdots{3}\) mit den rechtwinkligen Coordinaten \(x_1, y_1, z_1; x_2, y_2, z_2; \Wdots{3},\) auf welche parallel den drei Axen die Kräfte \(X_1, Y_1, Z_1; X_2, Y_2, Z_2; \Wdots{3}\) wirken, geschieht den Gleichungen gemäss:
\[ m_\iota\frac{d^2 x_\iota}{dt^2} = X_\iota, \quad m_\iota\frac{d^2 y_\iota}{dt^2} = Y_\iota, \quad m_\iota\frac{d^2 z_\iota}{dt^2} = Z_\iota. \tag*{(1)} \]
Dies Gesetz kann auch so ausgesprochen werden: die Beschleunigungen bestimmen sich so, dass
\[ \sum m_\iota\left(\left(\frac{d^2 x_\iota}{dt^2} - \frac{X_\iota}{m_\iota}\right)^2 + \left(\frac{d^2 y_\iota}{dt^2} - \frac{Y_\iota}{m_\iota}\right)^2 + \left(\frac{d^2 z_\iota}{dt^2} - \frac{Z_\iota}{m_\iota}\right)^2\right) \]
ein Minimum wird; denn diese Function der Beschleunigungen nimmt ihren kleinsten Werth 0 an, wenn die Beschleunigungen sämmtlich den Gleichungen (1) gemäss bestimmt werden, d. h. die Grössen \(\frac{d^2 x_\iota}{dt^2} - \frac{X_\iota}{m_\iota} \Wcdots{3}\) sämmtlich \(= 0\) sind, und sie nimmt auch nur dann einen Minimumwerth an; denn wäre eine dieser Grössen, z. B. \(\frac{d^2 x_\iota}{dt^2} - \frac{X_\iota}{m_\iota}\) nicht gleich Null, so könnte man \(\frac{d^2 x_\iota}{dt^2}\) immer stetig so ändern, dass der absolute Werth dieser Grösse und folglich ihr Quadrat abnähme. Die Function würde also dann kleiner werden, wenn man zugleich alle übrigen Beschleunigungen ungeändert liesse.

Diese Function der Beschleunigungen unterscheidet sich von
\begin{gather*}
\sum m_\iota\left(\left(\frac{d^2 x_\iota}{dt^2}\right)^2 + \left(\frac{d^2 y_\iota}{dt^2}\right)^2 + \left(\frac{d^2 z_\iota}{dt^2}\right)\Sic{123}\right)\\
-2\sum\left(X_\iota\frac{d^2 x_\iota}{dt^2} + Y_\iota\frac{d^2 y_\iota}{dt^2} + Z_\iota\frac{d^2 z_\iota}{dt^2}\right)
\end{gather*}
nur um eine Constante, d. h. eine von den Beschleunigungen unabhängige Grösse.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0543}{AppIII}{527}\WHead{R}{527}{III. Naturphilosophie.}}%
\Folio{R-0543}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0543}{527}}%
Wenn die Kräfte nur von Anziehungen und Abstossungen zwischen den Punkten herrühren, welche Functionen der Entfernung sind, und der \(\iota\)te Punkt und der \(\iota'\)te Punkt sich in der Entfernung \(r\) mit der Kraft \(f_{\iota,\iota'}(r)\) abstossen oder mit der Kraft \(-f_{\iota,\iota'}(r)\) anziehen, lassen sich bekanntlich die Componenten der Kräfte ausdrücken durch die partiellen Derivirten einer Function von den Coordinaten sämmtlicher Punkte
\[ P = \sum_{\iota,\iota'} F_{\iota,\iota'}(r_{\iota,\iota'}), \]
worin \(F_{\iota,\iota'}(r)\) eine Function bedeutet, deren Derivirte \(f_{\iota,\iota'}(r)\), und für \(\iota\) und \(\iota'\) je zwei verschiedene Indices zu setzen sind.

Substituirt man diese Werthe der Componenten
\[ X_\iota = \frac{\partial P}{\partial x_\iota}, \qquad Y_\iota = \frac{\partial P}{\partial y_\iota}, \qquad Z_\iota = \frac{\partial P}{\partial z_\iota} \]
in obiger Function der Beschleunigungen und multiplicirt dieselbe mit \(\frac{dt^2}{4}\), wodurch die Lage ihrer Maxima und Minima nicht geändert wird, so erhält man einen Ausdruck, der sich von
\[ \tfrac{1}{4}\sum\Sic{124}\left(\left(d\,\frac{dx_\iota}{dt}\right)^2 + \left(d\,\frac{dy_\iota}{dt}\right)^2 + \left(d\,\frac{dz_\iota}{dt}\right)^2\right) - P_{(t+dt)} \]
nur um eine von den Beschleunigungen unabhängige Grösse unterscheidet. Wenn die Lage und die Geschwindigkeiten der Punkte zur Zeit \(t\) gegeben sind, so bestimmt sich diese Lage zur Zeit \(t + dt\) so, dass diese Grösse möglichst klein wird. Es findet demnach ein Streben statt, diese Grösse möglichst klein zu machen.

Dieses Gesetz kann man nun aus Actionen erklären, welche die einzelnen Glieder dieses Ausdrucks möglichst klein zu machen streben, wenn man annimmt, \textls{dass einander widerstreitende Bestrebungen sich so ausgleichen, dass die Summe der Grössen, welche die einzelnen Actionen möglichst klein zu erhalten streben, ein Minimum wird}.

Nimmt man an, dass die Massen der Punkte \(m_1, m_2, \Wdots{3}, m_n\) sich verhalten wie die ganzen Zahlen \(k_1, k_2, \Wdots{3}, k_n\), so dass \(m_\iota = k_\iota\mu\), so besteht der Ausdruck, welcher möglichst klein wird, aus der Summe der Grössen
\[ \tfrac{\mu}{4}\left(\left(d\,\frac{dx_\iota}{dt}\right)^2 + \left(d\,\frac{dy_\iota}{dt}\right)^2 + \left(d\,\frac{dz_\iota}{dt}\right)^2\right) \]
für sämmtliche Massentheilchen \(\mu\) und der Grösse \(-P_{t+dt}\). Wenn man also mit \textls{Gauss} die Grösse
\[ \left(d\,\frac{dx_\iota}{dt}\right)^2 + \left(d\,\frac{dy_\iota}{dt}\right)^2 + \left(d\,\frac{dz_\iota}{dt}\right)^2 \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0544}{AppIII}{528}\WHead{L}{528}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0544}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0544}{528}}%
\noindent als Maass der Abweichung des Bewegungszustandes der Masse \(\mu\) zur Zeit \(t + dt\) von ihrem Bewegungszustand zur Zeit \(t\) betrachtet, so ergiebt die Zerlegung der Gesammtaction in Bezug auf jede Masse eine Action, welche die Abweichung ihres Bewegungszustandes zur Zeit \(t + dt\) von ihrem Bewegungszustande zur Zeit \(t\) möglichst klein zu machen strebt, oder ein Streben ihres Bewegungszustandes, sich zu erhalten, und ausserdem eine Action, welche die Grösse \(-P\) möglichst klein zu erhalten strebt.

Diese letztere Action lässt sich zerlegen in Bestrebungen, die einzelnen Glieder der Summe \(\Wsum\limits_{\iota,\iota'} F_{\iota,\iota'}(r_{\iota,\iota'})\) möglichst klein zu erhalten, d. h. in Anziehungen und Abstossungen zwischen je zwei Punkten, und dies würde zu der gewöhnlichen Erklärung der Bewegungsgesetze aus dem Gesetz der Trägheit und Anziehungen und Abstossungen zurückführen; sie lässt sich aber bei allen uns bekannten Naturkräften auch auf Kräfte, welche zwischen benachbarten Raumelementen thätig sind, zurückführen, wie im folgenden Artikel an der Gravitation erläutert werden soll.

\WRule

\begin{center}\textbf{2.\ Neue mathematische Principien der Naturphilosophie.}\WMark{*)}\PrintNote{R-0544-1}{528}{\WMark{*)}\, Gefunden am 1. März 1853.}\end{center}

Obgleich die Ueberschrift dieses Aufsatzes bei den meisten Lesern schwerlich ein günstiges Vorurtheil erwecken wird, so schien sie mir doch die Tendenz desselben am besten auszudrücken. Sein Zweck ist, jenseits der von \textls{Galiläi} und \textls{Newton} gelegten Grundlagen der Astronomie und Physik ins Innere der Natur zu dringen. Für die Astronomie kann diese Speculation freilich unmittelbar keinen praktischen Nutzen haben, aber ich hoffe, dass dieser Umstand auch in den Augen der Leser dieses Blattes dem Interesse keinen Eintrag thun wird.\,\Wdots{4}

Der Grund der allgemeinen Bewegungsgesetze für Ponderabilien, welche sich im Eingange zu \textls{Newton}'s Principien zusammengestellt finden, liegt in dem inneren Zustande derselben. Versuchen wir aus unserer eigenen inneren Wahrnehmung nach der Analogie auf denselben zu schliessen. Es treten in uns fortwährend neue Vorstellungsmassen auf, welche sehr rasch aus unserm Bewusstsein wieder verschwinden. Wir beobachten eine stetige Thätigkeit unserer Seele. Jedem Act derselben liegt etwas Bleibendes zu Grunde, welches sich bei besonderen Anlässen (durch die Erinnerung) als solches kundgiebt, ohne einen dauernden Einfluss auf die Erscheinungen auszuüben. Es tritt also fortwährend (mit jedem Denkact) etwas Bleibendes in unsere Seele ein, welches aber auf die Erscheinungswelt keinen dauernden%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0545}{AppIII}{529}\WHead{R}{529}{III. Naturphilosophie.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{34}}%
\Folio{R-0545}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0545}{529}}%
Einfluss ausübt. Jedem Act unserer Seele liegt also etwas Bleibendes zu Grunde, welches mit diesem Act in unsere Seele eintritt, aber in demselben Augenblick aus der Erscheinungswelt völlig verschwindet.

Von dieser Thatsache geleitet, mache ich die Hypothese, dass der Weltraum mit einem Stoff erfüllt ist, welcher fortwährend in die ponderablen Atome strömt und dort aus der Erscheinungswelt (Körperwelt) verschwindet.

Beide Hypothesen lassen sich durch die Eine ersetzen, dass in allen ponderablen Atomen beständig Stoff aus der Körperwelt in die Geisteswelt eintritt. Die Ursache, weshalb der Stoff dort verschwindet, ist zu suchen in der unmittelbar vorher dort gebildeten Geistessubstanz, und die ponderablen Körper sind hiernach der Ort, wo die Geisteswelt in die Körperwelt eingreift\WMark{*)}\PrintNote{R-0545-1}{529}{\WMark{*)}\, In jedes ponderable Atom tritt in jedem Augenblick eine bestimmte, der Gravitationskraft proportionale Stoffmenge ein und verschwindet dort.\par Es ist die Consequenz der auf \textls{Herbart}'schem Boden stehenden Psychologie, dass nicht der Seele, sondern jeder einzelnen in uns gebildeten Vorstellung Substantialität zukomme.}.

Die Wirkung der allgemeinen Gravitation, welche nun zunächst aus dieser Hypothese erklärt werden soll, ist bekanntlich in jedem Theil des Raumes völlig bestimmt, wenn die Potentialfunction \(P\) sämmtlicher ponderablen Massen für diesen Theil des Raumes gegeben ist, oder was dasselbe ist, eine solche Function \(P\) des Ortes, dass die im Innern einer geschlossenen Fläche \(S\) enthaltenen ponderablen Massen \(\frac{1}{4\pi}\int\frac{\partial P}{\partial p}\,dS\) sind.

Nimmt man nun an, dass der raumerfüllende Stoff eine incompressible homogene Flüssigkeit ohne Trägheit sei, und dass in jedes ponderable Atom in gleichen Zeiten stets gleiche, seiner Masse proportionale Mengen einströmen, so wird offenbar der Druck, den das ponderable Atom erfährt, (der Geschwindigkeit der Stoffbewegung an dem Orte des Atoms proportional sein(?))

Es kann also die Wirkung der allgemeinen Gravitation auf ein ponderables Atom durch den Druck des raumerfüllenden Stoffes in der unmittelbaren Umgebung desselben ausgedrückt und von demselben abhängig gedacht werden.

Aus unserer Hypothese folgt nothwendig, dass der raumerfüllende Stoff die Schwingungen fortpflanzen muss, welche wir als Licht und Wärme wahrnehmen.

Betrachten wir einen einfach polarisirten Strahl, bezeichnen durch \(x\) die Entfernung eines unbestimmten Punktes desselben von einem%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0546}{AppIII}{530}\WHead{L}{530}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0546}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0546}{530}}%
festen Anfangspunkte, durch \(y\) dessen Elongation zur Zeit \(t\), so muss, weil die Fortpflanzungsgeschwindigkeit der Schwingungen im von Ponderabilien freien Raum unter allen Umständen sehr nahe constant (gleich \(\alpha\)) ist, die Gleichung:
\[ y = f(x + \alpha t) + \varphi(x - \alpha t) \]
wenigstens sehr nahe erfüllt werden.

Wäre sie streng erfüllt, so müsste
\[ \frac{\partial y}{\partial t} = \alpha\alpha\int^{t}\frac{\partial^2 y}{\partial x^2}\,d\tau \]
sein; offenbar kann aber unserer Erfahrung auch durch die Gleichung:
\[ \frac{\partial y}{\partial t} = \alpha\alpha\int^{t}\frac{\partial^2 y}{\partial x^2}\,\varphi(t - \tau)\,d\tau \]
genügt werden, wenn auch \(\varphi(t - \tau)\) nicht für alle positiven Werthe von \(t - \tau\) gleich 1 ist (mit wachsendem \(t - \tau\) ins Unendliche abnimmt), wofern es nur für einen hinreichend grossen Zeitraum sehr wenig von 1 verschieden bleibt.\,\Wdots{4}

Man drücke die Lage der Stoffpunkte zu einer bestimmten Zeit \(t\) durch ein rechtwinkliges Coordinatensystem aus, und es seien die Coordinaten eines unbestimmten Punktes \(O\) \(x, y, z\). Aehnlicher Weise seien, ebenfalls in Bezug auf ein rechtwinkliges Coordinatensystem, die Coordinaten des Punktes \(O'\) \(x', y', z'\). Es sind dann \(x', y', z'\) Functionen von \(x, y, z\) und \(ds'^2 = dx'^2 + dy'^2 + dz'^2\) wird gleich einem homogenen Ausdruck zweiten Grades von \(dx, dy, dz\). Nach einem bekannten Theorem lassen sich nun die linearen Ausdrücke von \(dx, dy, dz\)
\begin{gather*}
\alpha_1\,dx + \beta_1\,dy + \gamma_1\,dz = ds_1\\
\alpha_2\,dx + \beta_2\,dy + \gamma_2\,dz = ds_2\\
\alpha_3\,dx + \beta_3\,dy + \gamma_3\,dz = ds_3
\end{gather*}
stets und nur auf Eine Weise so bestimmen, dass
\[ dx'^2 + dy'^2 + dz'^2 = G_1^2\,ds_1^2 + G_2^2\,ds_2^2 + G_3^2\,ds_3^2 \]
wird, während
\[ ds^2 = dx^2 + dy^2 + dz^2 = ds_1^2 + ds_2^2 + ds_3^2. \]
Die Grössen \(G_1 - 1\), \(G_2 - 1\), \(G_3 - 1\) heissen dann die Hauptdilatationen des Stofftheilchens in \(O\) beim Uebergange von der ersteren Form zur letzteren; ich bezeichne sie durch \(\lambda_1\), \(\lambda_2\), \(\lambda_3\).

Ich nehme nun an, dass aus der Verschiedenheit der früheren Formen des Stofftheilchens von seiner Form zur Zeit \(t\) eine Kraft resultirt, welche diese zu verändern strebt, dass der Einfluss einer früheren Form (caeteris paribus) desto geringer wird, je länger vor \(t\) sie%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0547}{AppIII}{531}\WHead{R}{531}{III. Naturphilosophie.}\WSig{}{34*}}%
\Folio{R-0547}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0547}{531}}%
stattfand, und zwar so, dass von einer gewissen Grenze an alle früheren vernachlässigt werden können. Ich nehme ferner an, dass diejenigen Zustände, welche noch einen merklichen Einfluss äussern, so wenig von demjenigen zur Zeit \(t\) verschieden sind, dass die Dilatationen als unendlich klein betrachtet werden können. Die Kräfte, welche \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) zu verkleinern streben, können dann als lineare Functionen von \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) angesehen werden; und zwar erhält man wegen der Homogeneität des Aethers für das Gesammtmoment dieser Kräfte (die Kraft, welche \(\lambda_1\) zu verkleinern strebt, muss eine Function von \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) sein, welche unverändert bleibt, wenn man \(\lambda_2\) mit \(\lambda_3\) vertauscht, und die übrigen Kräfte müssen aus ihr hervorgehen, wenn \(\lambda_2\) mit \(\lambda_1\), \(\lambda_3\) mit \(\lambda_1\) vertauscht wird) folgenden Ausdruck:
\[
\delta\lambda_1\,(a\lambda_1+b\lambda_2+b\lambda_3)+\delta\lambda_2\,(b\lambda_1+a\lambda_2+b\lambda_3)+\delta\lambda_3\,(b\lambda_1+b\lambda_2+a\lambda_3)
\]
\noindent oder mit etwas veränderter Bedeutung der Constanten
\begin{align*}
\delta\lambda_1\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)+b\lambda_1\bigr)&+\delta\lambda_2\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)+b\lambda_2\bigr)\\
&+\delta\lambda_3\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)+b\lambda_3\bigr)\\
=\tfrac{1}{2}\,\delta\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)^2&+b(\lambda_1^2+\lambda_2^2+\lambda_3^2)\bigr).
\end{align*}

Man kann nun das Kraftmoment, welches die Form des unendlich kleinen Stofftheilchens in \(O\) zu verändern strebt, als resultirend betrachten aus Kräften, welche die Länge der in \(O\) endenden Linienelemente zu verändern streben. Man gelangt dann zu folgendem Wirkungsgesetz: Bezeichnet \(dV\) das Volumen eines unendlich kleinen Stofftheilchens in \(O\) zur Zeit \(t\), \(dV'\) das Volumen desselben Stofftheilchens zur Zeit \(t'\), so wird die aus der Verschiedenheit beider Stoffzustände herrührende Kraft, welche \(ds\) zu verlängern strebt, durch
\[
a\,\frac{dV-dV'}{dV}+b\,\frac{ds-ds'}{ds}
\]
\noindent ausgedrückt.

Der erste Theil dieses Ausdrucks rührt von der Kraft her, mit welcher ein Stofftheilchen einer Volumänderung ohne Formänderung, der zweite von der Kraft, mit welcher ein physisches Linienelement einer Längenänderung widerstrebt.

Es ist nun kein Grund vorhanden, anzunehmen, dass die Wirkungen beider Ursachen nach demselben Gesetz mit der Zeit sich änderten; fassen wir also die Wirkungen sämmtlicher früheren Formen eines Stofftheilchens auf die Aenderung des Linienelements \(ds\) zur Zeit \(t\) zusammen, so wird der Werth von \(\frac{\delta ds}{dt}\), welchen sie zu bewirken streben,
\[
=\int\limits_{-\infty}^{t}\frac{dV'-dV}{dV}\,\psi(t-t')\,\delta t'+\int\limits_{-\infty}^{t}\frac{ds'-ds}{ds}\,\varphi(t-t')\,\delta t'.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0548}{AppIII}{532}\WHead{L}{532}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0548}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0548}{532}}%
\noindent Wie müssen nun die Functionen \(\psi\) und \(\varphi\) beschaffen sein, damit Gravitation, Licht und strahlende Wärme durch den Raumstoff vermittelt werde?
\WRule

Die Wirkungen ponderabler Materie auf ponderable Materie sind:

\noindent\hangindent=2.5em\hspace*{1.2em}1) Anziehungs- und Abstossungskräfte umgekehrt proportional dem Quadrat der Entfernung.

\noindent\hangindent=2.5em\hspace*{1.2em}2) Licht und strahlende Wärme.

Beide Classen von Erscheinungen lassen sich erklären, wenn man annimmt, dass den ganzen unendlichen Raum ein gleichartiger Stoff erfüllt, und jedes Stofftheilchen unmittelbar nur auf seine Umgebung einwirkt.

Das mathematische Gesetz, nach welchem dies geschieht, kann zerfällt gedacht werden

\noindent\hangindent=2.5em\hspace*{1.2em}1) in den Widerstand, mit welchem ein Stofftheilchen einer Volumänderung, und

\noindent\hangindent=2.5em\hspace*{1.2em}2) in den Widerstand, mit welchem ein physisches Linienelement einer Längenänderung widerstrebt.

Auf dem ersten Theil beruht die Gravitation und die electrostatische Anziehung und Abstossung, auf dem zweiten die Fortpflanzung des Lichts und der Wärme und die electrodynamische oder magnetische Anziehung und Abstossung.
\WRule

\begin{center}
\textbf{3. Gravitation und Licht.}
\end{center}

Die \textls{Newton}'sche Erklärung der Fallbewegungen und der Bewegungen der Himmelskörper besteht in der Annahme folgender Ursachen:

1. Es existirt ein unendlicher Raum mit den Eigenschaften, welche die Geometrie ihm beilegt, und ponderable Körper, welche in ihm ihren Ort nur stetig verändern.

2. In jedem ponderablen Punkte existirt in jedem Augenblicke eine nach Grösse und Richtung bestimmte Ursache, vermöge der er eine bestimmte Bewegung hat (Materie in bestimmtem Bewegungszustande). Das Maass dieser Ursache ist die Geschwindigkeit\WMark{*)}\PrintNote{R-0548-1}{532}{\WMark{*)}\, Jeder materielle Körper würde, wenn er sich im Raum allein befände, entweder seinen Ort in demselben nicht verändern oder mit unveränderlicher Geschwindigkeit in gerader Linie durch denselben sich bewegen.\par Dieses Bewegungsgesetz kann nicht aus dem Princip des zureichenden Grundes erklärt werden. Dass der Körper seine Bewegung fortsetzt, muss eine Ursache haben, welche nur in dem inneren Zustand der Materie gesucht werden kann.}.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0549}{AppIII}{533}\WHead{R}{533}{III. Naturphilosophie.}}%
\Folio{R-0549}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0549}{533}}%
Die hier zu erklärenden Erscheinungen führen noch nicht auf die Annahme verschiedener Massen der ponderablen Körper.

3. In jedem Punkt des Raumes existirt in jedem Augenblicke eine nach Grösse und Richtung bestimmte Ursache (beschleunigende Kraft), welche jedem dort befindlichen ponderablen Punkte eine bestimmte, und zwar allen dieselbe Bewegung mittheilt, die sich mit der Bewegung, die er schon hat, geometrisch zusammensetzt.

4. In jedem ponderablen Punkt existirt eine der Grösse nach bestimmte Ursache (absolute Schwerkraft), vermöge welcher in jedem Punkte des Raumes eine dem Quadrat der Entfernung von diesem ponderablen Punkte umgekehrt und seiner Schwerkraft direct proportionale beschleunigende Kraft stattfindet, die sich mit allen andern dort stattfindenden beschleunigenden Kräften geometrisch zusammensetzt\WMark{*)}\PrintNote{R-0549-1}{533}{\WMark{*)}\, Derselbe ponderable Punkt würde an zwei verschiedenen Orten Bewegungsänderungen erleiden, deren Richtung mit der Richtung der Kräfte zusammenfällt, und deren Grössen sich verhalten wie die Kräfte.\par Die Kraft, dividirt durch die Bewegungsänderung, giebt daher bei demselben ponderablen Punkt stets denselben Quotienten. Dieser Quotient ist bei verschiedenen ponderablen Punkten verschieden und heisst ihre Masse.}.

Die nach Grösse und Richtung bestimmte Ursache (beschleunigende Schwerkraft), welche nach 3. in jedem Punkte des Raumes stattfindet, suche ich in der Bewegungsform eines durch den ganzen unendlichen Raum stetig verbreiteten Stoffes, und zwar nehme ich an, dass die Richtung der Bewegung der Richtung der aus ihr zu erklärenden Kraft gleich, und ihre Geschwindigkeit der Grösse der Kraft proportional sei. Dieser Stoff kann also vorgestellt werden als ein physischer Raum, dessen Punkte sich in dem geometrischen bewegen.

Nach dieser Annahme müssen alle von ponderablen Körpern durch den leeren Raum auf ponderable Körper ausgeübte Wirkungen durch diesen Stoff fortgepflanzt werden. Es müssen also auch die Bewegungsformen, in denen das Licht und die Wärme besteht, welche die Himmelskörper einander zusenden, Bewegungsformen dieses Stoffes sein. Diese beiden Erscheinungen, Gravitation und Lichtbewegung durch den leeren Raum, aber sind die einzigen, welche \textls{bloss} aus Bewegungen dieses Stoffes erklärt werden müssten.

Ich nehme nun an, dass die wirkliche Bewegung des Stoffes im leeren Raum zusammengesetzt ist aus der Bewegung, welche zur Erklärung der Gravitation, und aus der, welche zur Erklärung des Lichtes angenommen werden muss.

Die weitere Entwicklung dieser Hypothese zerfällt in zwei Theile, insofern aufzusuchen sind%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0550}{AppIII}{534}\WHead{L}{534}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0550}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0550}{534}}%
1. Die Gesetze der Stoffbewegungen, welche zur Erklärung der Erscheinungen angenommen werden müssen.

2. Die Ursachen, aus welchen diese Bewegungen erklärt werden können.

Das erste Geschäft ist ein mathematisches, das zweite ein metaphysisches. In Bezug auf letzteres bemerke ich im Voraus, dass als Ziel desselben nicht die Erklärung aus Ursachen, welche die Entfernung zweier Stoffpunkte zu verändern streben, zu betrachten sein wird. Diese Erklärungsmethode durch Anziehungs- und Abstossungskräfte verdankt ihre allgemeine Anwendung in der Physik nicht einer unmittelbaren Evidenz (besonderen Vernunftgemässheit), noch, von Electricität und Schwere abgesehen, ihrer besonderen Leichtigkeit, sondern vielmehr dem Umstande, dass das \textls{Newton}'sche Anziehungsgesetz gegen die Meinung des Entdeckers so lange für ein nicht weiter zu erklärendes gegolten hat\WMark{*)}\PrintNote{R-0550-1}{534}{\WMark{*)}\, \textls{Newton} says: „That gravity should be innate, inherent, and essential to matter, so that one body may act upon another at a distance through a vacuum, without the mediation of anything else, by and through which their action and force may be conveyed from one to another, is to me so great an absurdity, that I believe no man who has in philosophical matters a competent faculty of thinking can ever fall into it.“ See the third letter to \textls{Bentley}.}.

{\hangindent=1.5em\hangafter=1\noindent I. \textls{Gesetze der Stoffbewegung, welche nach unserer Annahme die Gravitations- und Lichterscheinungen verursacht.}\par}

Indem ich die Lage eines Raumpunktes durch rechtwinklige Coordinaten \(x_1\), \(x_2\), \(x_3\) ausdrücke, bezeichne ich die dort parallel denselben zur Zeit \(t\) stattfindenden Geschwindigkeitscomponenten der Bewegung, welche die Gravitationserscheinungen verursacht, durch \(u_1, u_2, u_3\), der Bewegung, welche die Lichterscheinungen verursacht, durch \(w_1, w_2, w_3\), der wirklichen Bewegung durch \(v_1\), \(v_2\), \(v_3\), so dass \(v=u+w\). Wie sich aus den Bewegungsgesetzen selbst ergeben wird, behält der Stoff, wenn er in Einem Zeitpunkte überall gleich dicht ist, stets allenthalben dieselbe Dichtigkeit, ich werde diese daher zur Zeit \(t\) überall \(=1\) annehmen.

\begin{center}
\textbf{a. Bewegung, welche nur Gravitationserscheinungen verursacht.}
\end{center}

Die Schwerkraft ist in jedem Punkte durch die Potentialfunction \(V\) bestimmt, deren partielle Differentialquotienten \(\frac{\partial V}{\partial x_1}, \frac{\partial V}{\partial x_2}, \frac{\partial V}{\partial x_3}\) die Componenten der Schwerkraft sind, und dieses \(V\) ist wieder bestimmt durch folgende Bedingungen (abgesehen von einer hinzufügbaren Constanten):%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0551}{AppIII}{535}\WHead{R}{535}{III. Naturphilosophie.}}%
\Folio{R-0551}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0551}{535}}%
1. \(dx_1\,dx_2\,dx_3\left(\frac{\partial^2 V}{\partial x_1^2}+\frac{\partial^2 V}{\partial x_2^2}+\frac{\partial^2 V}{\partial x_3^2}\right)\) ist ausserhalb der anziehenden Körper \(=0\) und hat für jedes ponderable Körperelement einen unveränderlichen Werth. Dieser ist das Product aus \(-4\pi\) in die absolute Grösse der Anziehungskraft, welche nach der Attractionstheorie demselben beigelegt werden muss, und durch \(dm\) bezeichnet werden soll.

2. Wenn alle anziehenden Körper sich innerhalb eines endlichen Raumes befinden, sind in unendlicher Entfernung \(r\) von einem Punkt dieses Raumes \(r\frac{\partial V}{\partial x_1},\ r\frac{\partial V}{\partial x_2},\ r\frac{\partial V}{\partial x_3}\) unendlich klein.

Nach unserer Hypothese ist nun \(\frac{\partial V}{\partial x}=u\) und folglich
\[dV=u_1\,dx_1+u_2\,dx_2+u_3\,dx_3.\]
\noindent Dieses schliesst die Bedingungen ein:
\[\frac{\partial u_2}{\partial x_3}-\frac{\partial u_3}{\partial x_2}=0,\quad\frac{\partial u_3}{\partial x_1}-\frac{\partial u_1}{\partial x_3}=0,\quad\frac{\partial u_1}{\partial x_2}-\frac{\partial u_2}{\partial x_1}=0,\tag*{(1)}\]
\[\left(\frac{\partial u_1}{\partial x_1}+\frac{\partial u_2}{\partial x_2}+\frac{\partial u_3}{\partial x_3}\right)dx_1\,dx_2\,dx_3=-4\pi dm,\tag*{(2)}\]
\[ru_1=0,\quad ru_2=0,\quad ru_3=0,\quad\text{für }r=\infty.\tag*{(3)}\]

Umgekehrt sind auch die Grössen \(u\), wenn sie diesen Bedingungen genügen, den Componenten der Schwerkraft gleich. Denn die Bedingungen (1) enthalten die Möglichkeit einer Function \(U\), von welcher das Differential \(dU=u_1\,dx_1+u_2\,dx_2+u_3\,dx_3\) und also die Differentialquotienten \(\frac{\partial U}{\partial x}=u\), und die übrigen ergeben dann \(U=V+\mathrm{const.}\)\WMark{*)}\PrintNote{R-0551-1}{535}{\WMark{*)}\, Diese Function \(U\) ist also durch die Erfahrung (aus den relativen Bewegungen) mittelst der allgemeinen Bewegungsgesetze gegeben, aber nur abgesehen von einer linearen Function der Coordinaten, weil wir nur relative Bewegungen beobachten können.

Die Bestimmung dieser Function gründet sich auf folgenden mathematischen Satz: Eine Function \(V\) des Ortes ist innerhalb eines endlichen Raumes bestimmt (abgesehen von einer Constanten), wenn sie nicht längs einer Fläche unstetig sein soll und für alle Elemente desselben \(\left(\frac{\partial^2 V}{\partial x_1^2}+\frac{\partial^2 V}{\partial x_2^2}+\frac{\partial^2 V}{\partial x_3^2}\right)dx_1\,dx_2\,dx_3\), an der Grenze entweder \(V\) oder deren Differentialquotient für eine Ortsänderung nach Innen senkrecht auf die Begrenzung gegeben ist. Wobei zu bemerken:

1. Wird dieser Differentalquotient\Sic{125} im Begrenzungselement \(ds\) durch \(\frac{\partial V}{\partial p}\) bezeichnet, so muss in letzterem Falle \(\displaystyle\int\sum\frac{\partial^2 V}{\partial x^2}\,dx_1\,dx_2\,dx_3\) durch den ganzen Raum \(\displaystyle=-\int\frac{\partial V}{\partial p}\,ds\) durch dessen Begrenzung sein; übrigens aber können in beiden Fällen sämmtliche Bestimmungsstücke willkürlich angenommen werden und sind daher zur Bestimmung nothwendig.\par \indent 2. Für ein Raumelement, wo \(\displaystyle\sum\frac{\partial^2 V}{\partial x^2}\) unendlich gross wird, ist das Product beider durch \(\displaystyle-\int\frac{\partial V}{\partial p}\,ds\) in Bezug auf die Begrenzung dieses Elements zu ersetzen.

3. Wenn nur innerhalb eines endlichen Raumes \(\displaystyle\sum\frac{\partial^2 V}{\partial x^2}\) einen von 0 verschiedenen Werth hat, so kann die Grenzbedingung dadurch ersetzt werden, dass in unendlicher Entfernung \(R\) von einem Punkte dieses Raumes \(R\frac{\partial V}{\partial x}\) unendlich klein sein soll.}.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0552}{AppIII}{536}\WHead{L}{536}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0552}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0552}{536}}%
\begin{center}\textbf{b. Bewegung, welche nur Lichterscheinungen verursacht.}\end{center}

Die Bewegung, welche im leeren Raum zur Erklärung der Lichterscheinungen angenommen werden muss, kann betrachtet werden (zufolge eines Theorems) als zusammengesetzt aus ebenen Wellen, d.~h. aus solchen Bewegungen, wo längs jeder Ebene einer Schaar paralleler Ebenen (Wellenebenen) die Bewegungsform constant ist. Jedes dieser Wellensysteme besteht dann (der Erfahrung nach) aus Bewegungen parallel der Wellenebene, die sich mit einer für alle Bewegungsformen (Arten des Lichts) gleichen constanten Geschwindigkeit \(c\) senkrecht zur Wellenebene fortpflanzen.

Sind für ein solches Wellensystem \(\xi_1, \xi_2, \xi_3\) rechtwinklige Coordinaten eines Raumpunktes, die erste senkrecht, die andern parallel zur Wellenebene, \(\omega_1, \omega_2, \omega_3\) die ihnen parallelen Geschwindigkeitscomponenten in diesem Punkte zur Zeit \(t\), so hat man:
\[\frac{\partial\omega}{\partial\xi_2}=0,\quad\frac{\partial\omega}{\partial\xi_3}=0.\]
\noindent Der Erfahrung nach ist erstlich:
\[\omega_1=0,\]
\noindent zweitens ist die Bewegung zusammengesetzt aus einer nach der positiven und einer nach der negativen Seite der Wellenebene mit der Geschwindigkeit \(c\) fortschreitenden Bewegung. Sind \(\omega'\) die Geschwindigkeitscomponenten der ersteren, \(\omega''\) die der letzteren, so bleiben die \(\omega'\) ungeändert, wenn \(t\) um \(dt\) und \(\xi_1\) um \(cdt\) wächst, die \(\omega''\), wenn \(t\) um \(dt\) und \(\xi_1\) um \(-cdt\) wächst, und man hat \(\omega=\omega'+\omega''\). Hieraus folgt:
\[\left(\frac{\partial\omega'}{\partial t}+c\frac{\partial\omega'}{\partial\xi_1}\right)dt=0,\qquad\left(\frac{\partial\omega''}{\partial t}-c\frac{\partial\omega''}{\partial\xi_1}\right)dt=0,\]
\[\frac{\partial^2\omega'}{\partial t^2}=-c\frac{\partial^2\omega'}{\partial\xi_1\,\partial t}=cc\frac{\partial^2\omega'}{\partial\xi_1^2},\qquad\frac{\partial^2\omega''}{\partial t^2}=c\frac{\partial^2\omega''}{\partial\xi_1\,\partial t}=cc\frac{\partial^2\omega''}{\partial\xi_1^2}\]
\noindent also
\[\frac{\partial^2\omega}{\partial t^2}=cc\frac{\partial^2\omega}{\partial\xi_1^2}\cdot\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0553}{AppIII}{537}\WHead{R}{537}{III. Naturphilosophie.}}%
\Folio{R-0553}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0553}{537}}%
\noindent Diese Gleichungen geben folgende symmetrische:
\begin{gather*}
\frac{\partial\omega_1}{\partial\xi_1}+\frac{\partial\omega_2}{\partial\xi_2}+\frac{\partial\omega_3}{\partial\xi_3}=0,\\
\frac{\partial^2\omega}{\partial t^2}=cc\left(\frac{\partial^2\omega}{\partial\xi_1^2}+\frac{\partial^2\omega}{\partial\xi_2^2}+\frac{\partial^2\omega}{\partial\xi_3^2}\right),
\end{gather*}
\noindent welche, ausgedrückt durch das ursprüngliche Coordinatensystem, in Gleichungen von derselben Form übergehen, d.~h. in
\[\frac{\partial w_1}{\partial x_1}+\frac{\partial w_2}{\partial x_2}+\frac{\partial w_3}{\partial x_3}=0,\tag*{(1)}\]
\[\frac{\partial^2 w}{\partial t^2}=cc\left(\frac{\partial^2 w}{\partial x_1^2}+\frac{\partial^2 w}{\partial x_2^2}+\frac{\partial^2 w}{\partial x_3^2}\right)\cdot\tag*{(2)}\]
\noindent Diese Gleichungen gelten für jede den Punkt \((x_1, x_2, x_3)\) zur Zeit \(t\) durchschreitende ebene Welle und folglich auch für die aus allen zusammengesetzte Bewegung.

\begin{center}\textbf{c. Bewegung, welche beiderlei Erscheinungen verursacht.}\end{center}

Aus den gefundenen Bedingungen für \(u\) und \(w\) fliessen folgende Bedingungen für \(v\) oder Gesetze der Stoffbewegung im leeren Raume:
\[\frac{\partial v_1}{\partial x_1}+\frac{\partial v_2}{\partial x_2}+\frac{\partial v_3}{\partial x_3}=0,\tag*{(I)}\]
\[\begin{gathered}
\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\left(\frac{\partial v_2}{\partial x_3}-\frac{\partial v_3}{\partial x_2}\right)=0\\
\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^{2}+\partial_{x_3}^2)\Bigr)\left(\frac{\partial v_3}{\partial x_1}-\frac{\partial v_1}{\partial x_3}\right)=0\\
\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\left(\frac{\partial v_1}{\partial x_2}-\frac{\partial v_2}{\partial x_1}\right)=0,
\end{gathered}\tag*{(II)}\]
\noindent wie sich leicht ergiebt, wenn man die Operationen ausführt.

Diese Gleichungen zeigen, dass die Bewegung eines Stoffpunktes nur abhängt von den Bewegungen in den angrenzenden Raum- und Zeittheilen, und ihre (vollständigen) Ursachen in den Einwirkungen der Umgebung gesucht werden können.

Die Gleichung (I) beweist unsere frühere Behauptung, dass bei der Stoffbewegung die Dichtigkeit ungeändert bleibe; denn
\[\left(\frac{\partial v_1}{\partial x_1}+\frac{\partial v_2}{\partial x_2}+\frac{\partial v_3}{\partial x_3}\right)dx_1\,dx_2\,dx_3\,dt,\]
\noindent welches zufolge dieser Gleichung \(=0\) ist, drückt die in das Raumelement \(dx_1\,dx_2\,dx_3\) im Zeitelement \(dt\) einströmende Stoffmenge aus, und die in ihm enthaltene Stoffmenge bleibt daher constant.

Die Bedingungen (II) sind identisch mit der Bedingung, dass
\[\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,(v_1\,dx_1+v_2\,dx_2+v_3\,dx_3)\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0554}{AppIII}{538}\WHead{L}{538}{Fragmente philosophischen Inhalts.}}%
\Folio{R-0554}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0554}{538}}%
\noindent gleich einem vollständigen Differential \(dW\) sei. Nun ist:
\[\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,(w_1\,dx_1+w_2\,dx_2+w_3\,dx_3)=0\]
\noindent und folglich
\[\begin{aligned}dW&=\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,(u_1\,dx_1+u_2\,dx_2+u_3\,dx_3)\\&=\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,dV\end{aligned}\]
\noindent oder, da \((\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\,dV=0\),
\[=d\frac{\partial^{2}V}{\partial t^2}\cdot\]
\begin{center}\Wrowdots{11}{.39\linewidth}\end{center}

\begin{center}\textbf{d. Gemeinschaftlicher Ausdruck für die Gesetze der Stoffbewegung und der Einwirkung der Schwerkraft auf die Bewegung der ponderablen Körper.}\end{center}

Die Gesetze dieser Erscheinungen lassen sich zusammenfassen in der Bedingung, dass die Variation des Integrals
\[\begin{aligned}&\tfrac{1}{2}\int\Bigl[\sum\Bigl(\frac{\partial\eta_\iota}{\partial t}\Bigr)^2-cc\Bigl[\Bigl(\frac{\partial\eta_2}{\partial x_3}-\frac{\partial\eta_3}{\partial x_2}\Bigr)^2+\Bigl(\frac{\partial\eta_3}{\partial x_1}-\frac{\partial\eta_1}{\partial x_3}\Bigr)^2+\Bigl(\frac{\partial\eta_1}{\partial x_2}-\frac{\partial\eta_2}{\partial x_1}\Bigr)^2\Bigr]\Sic{126}dx_1\,dx_2\,dx_3\,dt\\&\qquad+\int V\Bigl(\sum\frac{\partial^2\eta_\iota}{\partial x_\iota\,\partial t}dx_1\,dx_2\,dx_3+4\pi dm\Bigr)dt+2\pi\int dm\sum\Bigl(\frac{\partial x_\iota}{\partial t}\Bigr)^2dt\end{aligned}\]
\noindent unter geeigneten Grenzbedingungen 0 werde.

In diesem Ausdrucke sind die beiden ersten Integrale über den ganzen geometrischen Raum, die letzteren über alle ponderablen Körperelemente auszudehnen, die Coordinaten jedes ponderablen Körperelements aber als Functionen der Zeit, und \(\eta_1, \eta_2, \eta_3\), \(V\) als Functionen von \(x_1, x_2, x_3\) und \(t\) so zu bestimmen, dass eine den Grenzbedingungen genügende Variation derselben nur eine Variation zweiter Ordnung des Integrals hervorbringt.

Alsdann sind die Grössen \(\frac{\partial\eta}{\partial t}(=v)\) gleich den Geschwindigkeitscomponenten der Stoffbewegung, und \(V\) gleich dem Potential zur Zeit \(t\) im Punkte \((x_1, x_2, x_3)\).

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-R-0555,level=1]{The life of Bernhard Riemann, by Richard Dedekind}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0555}{Life}{539}\WHead{N}{}{}}%
\PrintInfo{\WPage{R}{0556}{Life}{540}\WHead{N}{}{}}%
\Folio{R-0555}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0555}{539}--\PrintNumber{R-0556}{540}}%
\begin{center}\Large Bernhard Riemann's Lebenslauf.\end{center}
\WRule[.12\linewidth]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0557}{Life}{541}\WHead{N}{}{}}%
\Folio{R-0557}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0557}{541}}%
\linespread{1.015}\normalsize\parskip=0pt%
Die nachfolgende Darstellung von Riemann's Lebenslauf bezweckt keineswegs, die Bedeutung seiner wissenschaftlichen Leistungen und deren Verhältniss zu dem früheren und gegenwärtigen Zustande der Mathematik in's Licht zu stellen, sie ist vielmehr nur für solche Leser bestimmt, welche einige Nachrichten über den Bildungsgang, den Charakter und die äusserlichen Schicksale des grossen Mathematikers zu erhalten wünschen, dessen Werke jetzt zum ersten Male vollständig gesammelt erscheinen.

Georg Friedrich Bernhard Riemann ist am 17. September 1826 in Breselenz, einem Dorfe im Königreich Hannover bei Dannenberg nahe der Elbe, geboren. Sein Vater Friedrich Bernhard Riemann, geboren in Boitzenburg an der Elbe in Mecklenburg, der als Lieutenant unter Wallmoden an den Befreiungskriegen Theil genommen, war dort Prediger und mit Charlotte, der Tochter des Hofrath Ebell aus Hannover verheirathet; er siedelte später mit seiner Familie nach der etwa drei Stunden entfernten Pfarre Quickborn über. Bernhard war das zweite von sechs Kindern. Schon früh wurde seine Lernbegierde durch den Vater geweckt, der ihn bis zum Abgange auf das Gymnasium fast allein unterrichtete. Als Knabe von fünf Jahren interessirte er sich sehr für Geschichte, für Züge aus dem Alterthum, und ganz besonders für das unglückliche Schicksal Polens, welches sein Vater ihm immer von Neuem erzählen musste. Sehr bald aber trat dies in den Hintergrund, und sein entschiedenes Talent für das Rechnen brach sich Bahn; er kannte kein grösseres Vergnügen, als selbst schwierige Exempel zu erfinden und dann seinen Geschwistern aufgeben. Später, vom zehnten Jahre Bernhard's an, liess sich der Vater bei dem Unterrichte der Kinder von dem Lehrer Schulz unterstützen; dieser gab guten Unterricht im Rechnen und in der Geometrie, musste sich jedoch bald sehr anstrengen, seines Schülers rascher, oft besserer Lösung einer Aufgabe zu folgen.

Im Alter von dreizehn und einem halben Jahr wurde Bernhard von dem Vater confirmirt und verliess darauf das elterliche Haus, in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0558}{Life}{542}\WHead{L}{542}{B. Riemann's Lebenslauf.}}%
\Folio{R-0558}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0558}{542}}%
\linespread{1.015}\normalsize\parskip=0pt%
welchem ein ernster, frommer Sinn und häuslich angeregtes Leben herrschte. Die Eltern sahen ihre Hauptaufgabe in der Erziehung ihrer Kinder; die innigste Liebe verband Riemann mit seiner Familie und hat sich durch sein ganzes ferneres Leben erhalten; sie spricht sich in seinen Briefen aus, die er an die entfernten Lieben richtet, wo er an Allem, was das Elternhaus betrifft, auch an den kleinsten Vorgängen das lebhafteste Interesse zeigt, und auch sie treulich alle seine Freuden und Leiden theilen lässt.

Zu Ostern 1840 kam Riemann nach Hannover, wo seine Grossmutter lebte, und wo er zwei Jahre --- bis zum Tode derselben --- die Tertia des Lyceums besuchte. Anfangs hatte er, wie es nach seiner bisherigen Erziehung zu erwarten war, mancherlei Schwierigkeiten zu überwinden, doch werden bald seine Fortschritte in den einzelnen Unterrichtsgegenständen gelobt, und immer ist er ein fleissiger und folgsamer Schüler. Namentlich aus dieser Zeit sind zahlreiche Briefe Riemann's an die geliebten Eltern und Geschwister erhalten, in welchen er, oft mit glücklichem Humor, von den Schulereignissen berichtet. Vorwiegend ist aber die Sehnsucht nach dem Elternhause; wenn die Ferien herannahen, so bittet er inständig um die Erlaubniss, dieselben in Quickborn zubringen zu dürfen, und lange vorher sinnt er auf Mittel, die Reise mit möglichst wenigen Kosten bewerkstelligen zu können; zu den Geburtstagen der Eltern und Geschwister macht er kleine Einkäufe und ist eifrig darauf bedacht, sie damit wirklich zu überraschen. Er lebt in Gedanken noch ganz in dem häuslichen Kreise. Bisweilen klingt aber auch eine wehmüthige Klage durch, wie schwer es ihm werde, mit fremden Menschen zu verkehren, und die Schüchternheit, welche, eine natürliche Folge seines früheren abgeschlossenen Lebens, ihn zu seinem Kummer auch den Lehrern bisweilen in falschem Lichte erscheinen lässt, hat ihn auch später nie gänzlich verlassen und oft angetrieben, sich der Einsamkeit und seiner Gedankenwelt zu überlassen, in welcher er die grösste Kühnheit und Vorurtheilslosigkeit entfaltet hat.

Nach dem Tode der Grossmutter wurde Riemann, wie es scheint auf seinen eignen Wunsch, Ostern 1842 von dem Vater auf das Johanneum zu Lüneburg gebracht, wo er zwei Jahre in Secunda und zwei Jahre in Prima bis zu seinem Abgange nach der Universität blieb. Gleich in die erste Zeit seines dortigen Aufenthaltes fiel der grosse Brand von Hamburg, der tiefen Eindruck auf ihn machte, und über den er ausführlich an seine Eltern berichtete. Die grössere Nähe bei seiner Heimath und die Möglichkeit, die Ferien in Quickborn in seiner Familie zu verleben, trug dazu bei, die fernere Schulzeit zu einer%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0559}{Life}{543}\WHead{R}{543}{B. Riemann's Lebenslauf.}}%
\Folio{R-0559}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0559}{543}}%
\linespread{1.015}\normalsize\parskip=0pt%
glücklichen für ihn zu machen. Freilich war die Hin- und Herreise, die zum grössten Theil zu Fuss gemacht wurde, mit Anstrengungen verbunden, denen sein Körper nicht immer gewachsen war; schon in dieser Zeit spricht sich in den schönen Briefen seiner Mutter , die er leider bald verlieren sollte, ängstliche Sorge um seine Gesundheit aus, und oft wiederholen sich ihre herzlichen Ermahnungen, zu grosse körperliche Anstrengungen zu vermeiden. Er wohnte später bei dem Gymnasiallehrer Seffer, der sich lebhaft für ihn interessirte, und an dem er, wie aus seinen Briefen hervorgeht, einen väterlichen Freund und Beschützer gefunden hat. Er bekam gute Zeugnisse auch in anderen Fächern, in Mathematik aber immer glänzende, beim Abgange die Eins. Seine grosse Begabung für diese Wissenschaft wurde von dem trefflichen Director Schmalfuss erkannt; dieser lieh ihm mathematische Werke zum Privatstudium und wurde oft überrascht und in Erstaunen gesetzt, wenn Riemann dieselben schon nach wenigen Tagen zurückbrachte und dann in der Unterhaltung zeigte, dass er sie durchgearbeitet und vollständig aufgefasst hatte. Diese neben seinen Schularbeiten betriebenen Studien müssen ihn weit über die Grenzen des Gymnasial-Unterrichtes hinaus in das Gebiet der höheren Mathematik geführt haben; die Bekanntschaft mit der höheren Analysis hat er, soviel bekannt ist, durch das Studium der Euler'schen Werke erworben; auch Legendre's Théorie des Nombres soll er in dieser Zeit gelesen haben.

Im Alter von neunzehn und einem halben Jahr bezog Riemann Ostern 1846 die Universität Göttingen. Der seinem geistlichen Berufe von Herzen ergebene Vater hegte den natürlichen Wunsch, er möge sich der Theologie widmen, und wirklich liess Riemann sich am 25. April als Studiosus der Philologie und Theologie immatriculiren; zu diesem mit seiner deutlich hervorgetretenen Neigung und Begabung für die Mathematik nicht im Einklange stehenden Entschlusse wird vor Allem die Rücksicht auf die Mittellosigkeit der kinderreichen Familie und die Hoffnung beigetragen haben, früher eine Anstellung zu finden und dadurch seinem Vater eine Erleichterung zu gewähren. Neben den philologischen und theologischen Vorlesungen hörte er aber auch mathematische, und zwar gleich im Sommersemester über die numerische Auflösung der Gleichungen bei Stern, und über Erdmagnetismus bei Goldschmidt, sodann im Wintersemester 1846---1847 über die Methode der kleinsten Quadrate bei Gauss, und über bestimmte Integrale bei Stern. Er sah bei dieser fortgesetzten Beschäftigung mit der Mathematik bald ein, dass die Neigung zu derselben zu mächtig in ihm war, und erwirkte von seinem Vater die Erlaubniss, sich ganz seinem Lieblingsstudium widmen zu dürfen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0560}{Life}{544}\WHead{L}{544}{B. Riemanns Lebenslauf.}}%
\Folio{R-0560}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0560}{544}}%
\linespread{1.015}\normalsize\parskip=0pt%
Obgleich nun Gauss seit fast einem halben Jahrhundert unbestritten den Rang des grössten lebenden Mathematikers einnahm, so beschränkte sich seine zwar sehr anregende Lehrthätigkeit doch nur auf ein kleines Feld, welches mehr der angewandten Mathematik angehörte, und für Riemann war bei dem vorgeschrittenen Standpunkte seines Wissens eine wesentliche Bereicherung desselben und eine Befruchtung mit neuen Ideen damals in Göttingen nicht mehr zu erwarten. Er bezog daher Ostern 1847 die Universität Berlin, wo Jacobi, Lejeune Dirichlet und Steiner durch den Glanz ihrer Entdeckungen, welche sie zum Gegenstande ihrer Vorlesungen machten, zahlreiche Schüler um sich versammelten. Er blieb dort zwei Jahre, bis Ostern 1849, und hörte unter Anderem bei Dirichlet Zahlentheorie, Theorie der bestimmten Integrale und der partiellen Differentialgleichungen, bei Jacobi analytische Mechanik und höhere Algebra. Leider sind nur sehr wenige Briefe aus dieser Zeit erhalten; in einem derselben (vom 29. Nov. 1847) spricht er seine grosse Freude darüber aus, dass Jacobi sich gegen seine anfängliche Absicht noch entschlossen habe, Mechanik vorzutragen. In einen näheren Verkehr mit ihm trat Eisenstein, bei dem er in dem ersten Jahre Theorie der elliptischen Functionen hörte. Riemann hat später erzählt, dass sie auch über die Einführung der complexen Grössen in die Theorie der Functionen mit einander verhandelt haben, aber gänzlich verschiedener Meinung über die hierbei zu Grunde zu legenden Principien gewesen seien; Eisenstein sei bei der formellen Rechnung stehen geblieben, während er selbst in der partiellen Differentialgleichung die wesentliche Definition einer Function von einer complexen Veränderlichen erkannt habe. Wahrscheinlich sind diese, für seine ganze spätere Laufbahn maassgebenden Ideen zuerst in den Herbstferien 1847 gründlich von ihm verarbeitet.

Von dem übrigen Leben Riemann's während seines zweijährigen Aufenthaltes in Berlin ist nur wenig aus den Briefen zu ersehen. Die grossen politischen Ereignisse des Jahres 1848 ergriffen auch ihn mächtig; er war Augenzeuge der März-Revolution und hatte als Mitglied des von den Studenten gebildeten Corps die Wache im königlichen Schlosse vom 24. März Morgens 9 Uhr bis zum folgenden Tage Mittags 1 Uhr.

Ostern 1849 kehrte Riemann, nachdem er noch die Ankunft der Frankfurter Kaiser-Deputation in Berlin erlebt hatte, nach Göttingen zurück. Er besuchte in den drei folgenden Semestern noch einige naturwissenschaftliche und philosophische Vorlesungen, unter anderen mit grösstem Interesse die genialen Vorlesungen über Experimental-Physik von Wilhelm Weber, an welchen er sich später eng anschloss, und der ihm%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0561}{Life}{545}\WHead{R}{545}{B. Riemann's Lebenslauf.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.}{35}}%
\Folio{R-0561}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0561}{545}}%
\linespread{1.015}\normalsize\parskip=0pt%
bis zu seinem Tode ein treuer Freund und Rathgeber gewesen ist. In dieser Zeit müssen bei gleichzeitiger Beschäftigung mit philosophischen Studien, welche sich namentlich auf Herbart richteten, die ersten Keime seiner naturphilosophischen Ideen sich entwickelt haben; dies scheint wenigstens, soweit es sich nur um das Streben nach einer einheitlichen Naturauffassung handelt, aus einer Stelle eines Aufsatzes „Ueber Umfang, Anordnung und Methode des naturwissenschaftlichen Unterrichts auf Gymnasien“ hervorzugehen, den er im November 1850 als Mitglied des pädagogischen Seminars verfasste, und in welchem er sagt: „So z. B. lässt sich eine vollkommen in sich abgeschlossene mathematische Theorie zusammenstellen, welche von den für die einzelnen Punkte geltenden Elementargesetzen bis zu den Vorgängen in dem uns wirklich gegebenen continuirlich erfüllten Raume fortschreitet, ohne zu scheiden, ob es sich um die Schwerkraft, oder die Electricität, oder den Magnetismus, oder das Gleichgewicht der Wärme handelt.“ Im Herbst 1850 trat er auch in das kurz vorher gegründete mathematisch-physikalische Seminar ein, welches von den Professoren Weber, Ulrich, Stern und Listing geleitet wurde, und betheiligte sich namentlich an den physikalischen experimentellen Uebungen, obgleich er dadurch von seiner Hauptaufgabe, der Ausarbeitung der Doctordissertation, oft abgezogen wurde. Theils diesem Umstande, theils aber auch der fast ängstlichen Sorgfalt, welche Riemann auf die Ausarbeitung seiner für den Druck bestimmten Schriften verwendete, und die ihn auch später bei der Veröffentlichung seiner Arbeiten wesentlich gehemmt hat, wird es zuzuschreiben sein, dass er seine Abhandlung „Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse“ erst im November des folgenden Jahres 1851 der philosophischen Facultät einreichen konnte. Dieselbe fand eine sehr anerkennende Beurtheilung von Gauss, welcher Riemann bei dessen Besuch mittheilte, dass er seit Jahren eine Schrift vorbereite, welche denselben Gegenstand behandele, sich aber freilich nicht darauf beschränke. Das Examen war am Mittwoch den 3. December, die öffentliche Disputation und Doctor-Promotion am Dienstag den 16. December. An seinen Vater schreibt er: „Durch meine jetzt vollendete Dissertation glaube ich meine Aussichten bedeutend verbessert zu haben; auch hoffe ich, dass ich mit der Zeit fliessender und rascher schreiben lerne, namentlich wenn ich mehr Umgang suche und auch erst Gelegenheit habe, Vorträge zu halten; ich habe daher jetzt guten Muth.“ Zugleich entschuldigt er sich in Rücksicht auf die Kosten, die er dem Vater verursacht, dass er sich nicht eifriger um die durch Goldschmidt's Tod erledigte Observatorstelle an der Sternwarte bemüht%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0562}{Life}{546}\WHead{L}{546}{B. Riemann's Lebenslauf.}}%
\Folio{R-0562}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0562}{546}}%
\linespread{1.015}\normalsize\parskip=0pt%
habe\WMark{*)}\PrintNote{R-0562-1}{546}{\WMark{*)}\, Einer Mittheilung von W. Weber zufolge wünschte Gauss selbst nicht, dass Riemann diese Stellung übernähme; er zweifelte zwar nicht an seiner theoretischen und praktischen Befähigung für dieselbe, aber er hatte schon damals eine so hohe Meinung von Riemann's wissenschaftlicher Bedeutung, dass er befürchtete, derselbe möchte durch die mit dieser Stellung verbundenen zeitraubenden und zum Theil untergeordneten Dienstgeschäfte von seinem eigentlichen Arbeitsfelde gar zu sehr abgelenkt werden.}, und theilt mit, dass seiner Habilitation als Privatdocent nichts im Wege stehe, sobald er die Habilitationsschrift fertig habe. Es scheint schon früh seine Absicht gewesen zu sein, zum Gegenstande derselben die Theorie der trigonometrischen Reihen zu wählen, allein es vergehen bis zu seiner Habilitation doch wieder zwei und ein halbes Jahr.

In den Herbstferien 1852 hielt sich Lejeune Dirichlet, dem er noch von Berlin her wohl bekannt war, eine Zeit lang in Göttingen auf, und Riemann, der eben von Quickborn dorthin zurückgekehrt war, hatte das Glück, ihn fast täglich zu sehen. Gleich bei seinem ersten Besuche in der Krone, wo Dirichlet wohnte, und am folgenden Tage in einer Mittagsgesellschaft bei Sartorius von Waltershausen, in welcher auch die Professoren Dove aus Berlin und Listing gegenwärtig waren, fragte er Dirichlet, den er nächst Gauss als den grössten damals lebenden Mathematiker anerkannte, um Rath wegen seiner Arbeit. „Am andern Morgen --- schreibt Riemann an seinen Vater --- war Dirichlet etwa zwei Stunden bei mir; er gab mir die Notizen, die ich zu meiner Habilitationschrift bedurfte, so vollständig, dass mir die Arbeit dadurch wesentlich erleichtert ist; ich hätte sonst auf der Bibliothek nach manchen Sachen lange suchen können. Auch meine Dissertation ging er mit mir durch und war überhaupt äusserst freundlich gegen mich, wie ich es bei dem grossen Abstande zwischen mir und ihm kaum erwarten durfte. Ich hoffe, er wird mich auch später nicht vergessen.“ Einige Tage darauf traf auch Wilhelm Weber von der Wiesbadener Naturforscher-Versammlung wieder in Göttingen ein; es wurde in grösserer Gesellschaft ein sehr lohnender Ausflug nach dem einige Stunden entfernten Hohen Hagen gemacht, und am folgenden Tage trafen Dirichlet und Riemann abermals im Weber'schen Hause zusammen. Solche persönliche Anregung war im höchsten Grade wohlthuend für Riemann, und er schreibt selbst hierüber an seinen Vater: „Du siehst, dass ich hier im Ganzen noch nicht sehr häuslich gelebt habe; aber ich bin dafür des Morgens desto fleissiger bei der Arbeit gewesen, und finde, dass ich so weiter gekommen bin, als wenn ich den ganzen Tag hinter meinen Büchern sitze.“%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0563}{Life}{547}\WHead{R}{547}{B. Riemann's Lebenslauf.}\WSig{}{35*}}%
\Folio{R-0563}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0563}{547}}%
\linespread{1.015}\normalsize\parskip=0pt%
In jenen Tagen schreibt er auch von seiner Habilitation und von dem Anfange seiner Vorlesungen, wie von unmittelbar bevorstehenden Dingen, und er würde gewiss auch viel rascher in seiner äusserlichen Laufbahn fortgeschritten sein, wenn ihm öfter eine solche treibende Anregung zu Theil geworden wäre. Offenbar fällt in den Anfang des Jahres 1853 eine fast ausschliessliche Beschäftigung mit Naturphilosophie; seine neuen Gedanken gewinnen eine feste Gestalt, auf die er nach allen Unterbrechungen stets wieder zurückgekommen ist. Endlich ist auch die Habilitationsschrift fertig, und er schreibt an seinen jüngeren Bruder Wilhelm am 28. December 1853: „Mit meinen Arbeiten steht es jetzt so ziemlich; ich habe Anfangs December meine Habilitationsschrift\WMark{*)}\PrintNote{R-0563-1}{547}{\WMark{*)}\, Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe.} abgeliefert und musste dabei drei Themata zur Probevorlesung vorschlagen, von denen dann die Facultät eines wählt. Die beiden ersten hatte ich fertig und hoffte, dass man eins davon nehmen würde; Gauss aber hatte das dritte\WMark{**)}\PrintNote{R-0563-2}{547}{\WMark{**)}\, Ueber die Hypothesen, welche der Geometrie zu Grunde liegen.} gewählt, und so bin ich nun wieder etwas in der Klemme, da ich dies noch ausarbeiten muss. Meine andere Untersuchung über den Zusammenhang zwischen Electricität, Galvanismus, Licht und Schwere hatte ich gleich nach Beendigung meiner Habilitationsschrift wieder aufgenommen und bin mit ihr so weit gekommen, dass ich sie in dieser Form unbedenklich veröffentlichen kann. Es ist mir dabei aber zugleich immer gewisser geworden, dass Gauss seit mehreren Jahren auch daran arbeitet, und einigen Freunden, u. A. Weber, die Sache unter dem Siegel der Verschwiegenheit mitgetheilt hat, --- Dir kann ich dies wohl schreiben, ohne dass es mir als Anmaassung ausgelegt wird --- ich hoffe, dass es nun für mich noch nicht zu spät ist und es anerkannt werden wird, dass ich die Sachen vollkommen selbständig gefunden habe.“

Um diese Zeit wurde Riemann im mathematisch-physikalischen Seminar Assistent von W. Weber und hatte als solcher die Uebungen der Neueintretenden zu leiten, auch einige Vorträge zu halten. Ueber den weiteren Fortgang seiner Arbeiten schreibt er am 26. Juni 1854 aus Quickborn seinem Bruder: „Um Weihnachten habe ich Dir von Göttingen aus, wie ich glaube, geschrieben, dass ich meine Habilitationsschrift Anfang December vollendet und an den Decan abgegeben hätte, sowie auch, dass ich bald darauf mich wieder mit meiner Untersuchung über den Zusammenhang der physikalischen Grundgesetze beschäftigte und mich so darin vertiefte, dass ich, als mir das Thema zur Probevorlesung beim Colloquium gestellt war, nicht gleich wieder davon%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0564}{Life}{548}\WHead{L}{548}{B. Riemann's Lebenslauf.}}%
\Folio{R-0564}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0564}{548}}%
\linespread{1.015}\normalsize\parskip=0pt%
loskommen konnte. Ich ward nun bald darauf krank, theils wohl in Folge zu vielen Grübelns, theils in Folge des vielen Stubensitzens bei dem schlechten Wetter; es stellte sich mein altes Uebel wieder mit grosser Hartnäckigkeit ein und ich kam dabei mit meinen Arbeiten nicht vom Fleck. Erst nach mehreren Wochen, als das Wetter besser wurde und ich wieder mehr Umgang suchte, ging es mit meiner Gesundheit besser. Für den Sommer habe ich nun eine Gartenwohnung gemiethet und habe seitdem gottlob über meine Gesundheit nicht zu klagen gehabt. Nachdem ich etwa vierzehn Tage nach Ostern mit einer andern Arbeit, die ich nicht gut vermeiden konnte, fertig geworden war, ging ich nun eifrig an die Ausarbeitung meiner Probevorlesung und wurde um Pfingsten damit fertig. Ich erreichte es indess nur mit vieler Mühe, dass ich mein Colloquium gleich machen konnte und nicht noch wieder unverrichteter Sache nach Quickborn abreisen musste. Gauss's Gesundheitszustand ist nämlich in der letzten Zeit so schlimm geworden, dass man noch in diesem Jahre seinen Tod fürchtet und er sich zu schwach fühlte, mich zu examiniren. Er wünschte nun, dass ich, weil ich doch erst im nächsten Semester lesen könnte, wenigstens noch bis zum August auf seine Besserung warten möchte. Ich hatte mich schon in das Unvermeidliche gefügt. Da entschloss er sich plötzlich auf mein wiederholtes Bitten, „um die Sache vom Halse los zu werden“, am Freitag nach Pfingsten Mittag das Colloquium auf den andern Tag um halb elf anzusetzen und so war ich am Sonnabend um eins glücklich damit fertig. --- Lass Dir nun noch in aller Eile erzählen, was es mit der andern Arbeit, die mich um Ostern beschäftigte, für eine Bewandtniss hat. In den Osterferien war Kohlrausch --- ein Sohn vom Oberschulrath und Vetter und Schwager von Schmalfuss --- der jetzt Professor in Marburg ist, auf vierzehn Tage bei Weber zum Besuch, um mit ihm gemeinschaftlich eine experimentelle Untersuchung über Electricität zu machen, da Weber zu dem einen Theil dieser Untersuchung, Kohlrausch zu dem anderen Theil derselben die Vorarbeiten gemacht und die Apparate erdacht und construirt hatte. Ich nahm an ihren Experimenten Theil und lernte bei dieser Gelegenheit Kohlrausch kennen. Kohlrausch hatte nun einige Zeit vorher sehr genaue Messungen über eine bis dahin unerforschte Erscheinung (den electrischen Rückstand in der Leidener Flasche) gemacht und veröffentlicht und ich hatte durch meine allgemeinen Untersuchungen über den Zusammenhang zwischen Electricität, Licht und Magnetismus die Erklärung davon gefunden. Ich sprach nun mit K. darüber und dies war die Veranlassung, dass ich die Theorie dieser Erscheinung für ihn ausarbeitete und ihm zuschickte. Kohlrausch hat%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0565}{Life}{549}\WHead{R}{549}{B. Riemann's Lebenslauf.}}%
\Folio{R-0565}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0565}{549}}%
\linespread{1.015}\normalsize\parskip=0pt%
mir nun jetzt sehr freundlich geantwortet, mir angeboten, meine Arbeit an Poggendorff, den Herausgeber der Annalen der Physik und Chemie, in Berlin zum Druck zu schicken, und mich eingeladen, ihn in diesen Herbstferien zu besuchen, um die Sache weiter zu verfolgen. Mir ist diese Sache deshalb wichtig, weil es das erste Mal ist, wo ich meine Arbeiten auf eine vorher noch nicht bekannte Erscheinung anwenden konnte, und ich hoffe, dass die Veröffentlichung dieser Arbeit dazu beitragen wird, meiner grösseren Arbeit eine günstige Aufnahme zu verschaffen. Hier in Quickborn werde ich mich nun wohl theils mit dem Druck dieser Arbeit, da mir die Correcturbogen wahrscheinlich zugeschickt werden, theils mit der Ausarbeitung einer Vorlesung für nächstes Semester beschäftigen müssen.“

Zu dem ersten Theile des Briefes ist noch zu bemerken, dass Riemann die Ausarbeitung seiner Probevorlesung über die Hypothesen der Geometrie sich durch sein Streben, allen, auch den nicht mathematisch gebildeten Mitgliedern der Facultät möglichst verständlich zu bleiben, wesentlich erschwert hat; die Abhandlung ist aber hierdurch in der That zu einem bewunderungswürdigen Meisterstück auch in der Darstellung geworden, indem sie ohne Mittheilung der analytischen Untersuchung den Gang derselben so genau angiebt, dass sie nach diesen Vorschriften vollständig hergestellt werden kann. Gauss hatte gegen das übliche Herkommen von den drei vorgeschlagenen Thematen nicht das erste, sondern das dritte gewählt, weil er begierig war zu hören, wie ein so schwieriger Gegenstand von einem so jungen Manne behandelt werden würde; nun setzte ihn die Vorlesung, welche alle seine Erwartungen übertraf, in das grösste Erstaunen, und auf dem Rückwege aus der Facultäts-Sitzung sprach er sich gegen Wilhelm Weber mit höchster Anerkennung und mit einer bei ihm seltenen Erregung über die Tiefe der von Riemann vorgetragenen Gedanken aus.

Nach einem längeren Aufenthalte in Quickborn kehrte Riemann im September nach Göttingen zurück, um an der Naturforscher-Versammlung Theil zu nehmen; auf Weber's und Stern's Aufforderung entschloss er sich, in der mathematisch-physikalisch-astronomischen Section einen Vortrag über die Verbreitung der Electricität in Nichtleitern zu halten. Er schreibt darüber an seinen Vater: „Mein Vortrag kam am Donnerstag an die Reihe, und da für diese Sitzung unserer Section kein anderer angekündigt war, so arbeitete ich die Sache noch den Abend vorher etwas weiter aus, um die gewöhnliche Zeit der Sitzungen einigermaassen auszufüllen. Ich hatte anfangs nur das Gesetz, welches ich mittheilen wollte, kurz angeben wollen, wandte es aber nun noch auf mehrere Erscheinungen an und zeigte die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0566}{Life}{550}\WHead{L}{550}{B. Riemann's Lebenslauf.}}%
\Folio{R-0566}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0566}{550}}%
\linespread{1.015}\normalsize\parskip=0pt%
Uebereinstimmung mit der Erfahrung. Mein Vortrag war nun freilich in diesem letzten Theile weniger fliessend, aber ich glaube doch, dass der Eindruck des Ganzen durch Hinzufügung desselben gewonnen hat; ich sprach ungefähr \({}^{5}\!/_{4}\) Stunden. --- Dass ich bei der Versammlung einmal öffentlich gesprochen habe, hat mir wieder etwas mehr Muth zu meiner Vorlesung gemacht; doch habe ich zugleich gesehen, wie gross der Unterschied ist, ob man schon längere Zeit vorher mit seinen Gedanken ins Reine gekommen ist, oder noch unmittelbar vorher daran gearbeitet hat. Ich hoffe in einem halben Jahre schon mit mehr Ruhe an meine Vorlesungen zu denken, und mir nicht wieder meinen Aufenthalt in Quickborn und mein Zusammensein mit Euch so dadurch verleiden zu lassen, wie das letzte Mal.“ Auch mit Kohlrausch war er in Göttingen wieder zusammengetroffen; nach einem weiteren Briefwechsel entschloss sich aber Riemann, auf die Veröffentlichung seines Aufsatzes über den Rückstand in der Leidener Flasche zu verzichten, vermuthlich weil er nicht gern auf eine ihm angerathene Abänderung desselben eingehen wollte. Statt dessen erschien in Poggendorff's Annalen der Aufsatz über die Theorie der Nobili'schen Farbenringe, über welchen er an seine ältere Schwester Ida schreibt: „Es ist dieser Gegenstand deshalb wichtig, weil sich hiernach sehr genaue Messungen anstellen und die Gesetze, nach denen die Electricität sich bewegt, sehr genau daran prüfen lassen.“

In demselben Briefe vom 9. October 1854 schreibt er mit grosser Freude von dem Zustandekommen seiner ersten Vorlesung, zu welcher über sein Erwarten viele Zuhörer, etwa acht, sich gemeldet hatten. Der Gegenstand derselben war die Theorie der partiellen Differentialgleichungen mit Anwendung auf physikalische Probleme; als Vorbild dienten ihm der Hauptsache nach die Vorlesungen, welche Dirichlet unter gleichem Titel in Berlin gehalten hatte. Ueber seinen Vortrag schreibt er am 18. November 1854 seinem Vater: „Mein Leben hat hier jetzt nach und nach eine ziemlich regelmässige und einförmige Gestalt angenommen. Meine Collegia habe ich bis jetzt regelmässig halten können, meine anfängliche Befangenheit hat sich schon ziemlich gelegt und ich gewöhne mich daran, mehr an die Zuhörer, als an mich dabei zu denken, und in ihren Mienen zu lesen, ob ich vorwärts gehen oder die Sache noch weiter auseinander setzen muss.“ Es ist indessen keinem Zweifel unterworfen, dass der mündliche Vortrag ihm in den ersten Jahren seiner akademischen Lehrthätigkeit grosse Schwierigkeiten verursachte. Seine glänzende Denkkraft und vorahnende Phantasie liess ihn meist, was besonders bei zufälligen mündlichen Unterhaltungen über wissenschaftliche Gegenstände zum%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0567}{Life}{551}\WHead{R}{551}{B. Riemann's Lebenslauf.}}%
\Folio{R-0567}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0567}{551}}%
\linespread{1.015}\normalsize\parskip=0pt%
Vorschein kam, sehr grosse Schritte nehmen, denen man nicht so leicht folgen konnte, und wenn man ihn zu einer näheren Erörterung einiger Zwischenglieder seiner Schlüsse aufforderte, so konnte er stutzig werden und es verursachte ihm einige Mühe, sich in den langsameren Gedankengang des Anderen zu fügen und dessen Zweifel rasch zu beseitigen. So hat ihn auch bei seinen Vorlesungen die Beobachtung der Mienen seiner Zuhörer, von der er oben schreibt, oft empfindlich gestört, wenn er, bisweilen ganz gegen sein Erwarten, sich genöthigt glaubte, einen für ihn fast selbstverständlichen Punkt noch besonders zu beweisen. Dies hat sich aber nach längerer Uebung verloren, und die verhältnissmässig grosse Zahl seiner Schüler ist nicht blos der Anziehungskraft seines durch die tiefsinnigsten Werke berühmt gewordenen Namens, sondern auch seinem Vortrage zuzuschreiben, auf den er sich stets sehr sorgfältig vorbereitete, und durch welchen es ihm gelang, seine Zuhörer über die grossen Schwierigkeiten hinwegzuführen, die sich dem Eindringen in die von ihm geschaffenen neuen Principien entgegenstellen.

Am 23. Februar 1855 starb Gauss, und bald darauf wurde Lejeune Dirichlet von Berlin nach Göttingen berufen. Bei dieser Gelegenheit wurde von mehreren Seiten, aber vergeblich dahin gewirkt, dass Riemann zum ausserordentlichen Professor ernannt werden möchte; erreicht wurde nur, dass ihm eine Remuneration von jährlich 200 Thaler von der Regierung ausgesetzt wurde; so gering diese Summe war, eine so wichtige Erleichterung gewährte sie Riemann, der in dieser und der nächsten Zeit wohl oft mit düsterem Blick in die Zukunft schaute. Es begann eine Reihe von traurigen Jahren, in denen ihn ein schmerzlicher Schlag nach dem anderen traf. Noch im Jahre 1855 verlor er seinen Vater und eine Schwester, Clara; die alte, so innig geliebte Heimath in Quickborn wurde verlassen, seine drei Schwestern zogen zu dem Bruder Wilhelm nach Bremen, der dort Postsecretair war und von jetzt an die Sorge für die Erhaltung der Familie übernahm.

Riemann wandte sich jetzt mit erneutem Eifer wieder seinen schon in den Jahren 1851 und 1852 begonnenen Untersuchungen über die Theorie der Abel'schen Functionen zu und machte dieselbe zum ersten Male von Michaelis 1855 bis Michaelis 1856 zum Gegenstande seiner Vorlesungen, an denen drei Zuhörer, Schering, Bjerknes und sein College Dedekind Theil nahmen. Im Sommer 1856 wurde er zum Assessor der mathematischen Classe der Göttinger Gesellschaft der Wissenschaften ernannt; als solcher überreichte er am 2. November seine Abhandlung über die Gauss'sche Reihe und schrieb an demselben%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0568}{Life}{552}\WHead{L}{552}{B. Riemann's Lebenslauf.}}%
\Folio{R-0568}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0568}{552}}%
\linespread{1.015}\normalsize\parskip=0pt%
Tage seinem Bruder: „Auch hoffe ich, dass meine Arbeiten mir Früchte tragen sollen. Meine Abhandlung ist, wie ich Dir schon schrieb, jetzt zum Druck fertig, und vielleicht wird sie die Societät in ihren Schriften drucken lassen, allerdings eine grosse Ehre, da diese in den letzten 50 Jahren nur mathematische Abhandlungen von Gauss enthalten haben. Die mathematische Section der Societät, bestehend aus Weber, Ulrich und Dirichlet wird wenigstens nach Weber's Aeusserungen wohl auf den Druck meiner Abhandlung antragen. --- Mit meinen Vorlesungen, d. h. mit dem Besuch derselben, bin ich ziemlich zufrieden, besonders bei der geringen Zahl der neu angekommenen Studenten. Es sind gar keine Mathematiker unter diesen und das ist auch wohl der Grund, dass Dedekind und Westphal ihre Privatvorlesungen nicht zu Stande bekommen haben. Die Anzahl meiner Zuhörer betrug nun an den vier Tagen, an denen ich gelesen habe, erst drei, dann vier und die letzten beiden Male fünf; doch war hierunter wohl ein Hospitant. Sehr lieb ist es mir, dass ich diesmal auch einige Zuhörer aus den ersten Semestern habe, nicht wie sonst bloss aus dem sechsten und späteren Semestern, weil ich dies als ein Zeichen betrachte, dass meine Vorlesungen leichter verständlich werden. Bei alledem kann ich noch nicht behaupten, dass meine Vorlesungen zu Stande gekommen sind; denn es hat sich noch Niemand bei mir gemeldet und ist also immer noch möglich, dass meine Herren Zuhörer mich im Stiche lassen. --- Meine freie Zeit werde ich von jetzt an ganz auf die Arbeit über die Abel'schen Functionen, von der ich Dir erzählt habe, verwenden. Kurz vor meiner Wiederankunft hier in Göttingen ist auch der Hauptredacteur des mathematischen Journals, der Dr. Borchardt aus Berlin, hier gewesen und hat mir durch Dirichlet und Dedekind die Aufforderung zugehen lassen, ihm doch so bald wie möglich eine Darstellung meiner Untersuchungen über die Abel'schen Functionen, sie sei so roh wie sie wolle, zu schicken. Weierstrass ist jetzt stark im Publiciren, doch enthält das jetzt veröffentlichte Heft, von dem Scherk mir erzählte, nur die ersten Vorbereitungen zu seiner Theorie.“

In der That widmete er sich nun mit allen Kräften der Ausarbeitung dieses Werkes, so dass er die ersten drei kleineren Abhandlungen am 18. Mai, die vierte grössere am 2. Juli 1857 im Manuscript nach Berlin abschicken konnte; allein durch die übermässige Anstrengung hatte seine Gesundheit sehr gelitten, und er befand sich am Ende des Sommersemesters in einem Zustande geistiger Abspannung, der seine Stimmung im höchsten Grade verdüsterte. Zur Erfrischung und Stärkung seiner Gesundheit nahm er für einige Wochen seinen Aufenthalt in Harzburg, wohin ihn sein Freund Ritter (damals Lehrer%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0569}{Life}{553}\WHead{R}{553}{B. Riemann’s Lebenslauf.}}%
\Folio{R-0569}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0569}{553}}%
\linespread{1.015}\normalsize\parskip=0pt%
an dem Polytechnicum zu Hannover, jetzt Professor in Aachen) auf einige Tage begleitete, und wohin ihm später sein College Dedekind folgte, mit dem er viele Spaziergänge und auch grössere Ausflüge in den Harz machte. Auf solchen Spaziergängen erheiterte sich seine Stimmung, sein Zutrauen zu Anderen und zu sich selbst wuchs; sein harmloser Scherz und seine rückhaltlose Unterhaltung über wissenschaftliche Gegenstände machten ihn zu dem liebenswürdigsten und anregendsten Gesellschafter. In dieser Zeit wandten sich seine Gedanken wieder der Naturphilosophie zu, und eines Abends nach der Rückkehr von einer anstrengenden Wanderung griff er zu Brewster’s Life of Newton, und sprach lange mit Bewunderung über den Brief an Bentley, in welchem Newton selbst die Unmöglichkeit unmittelbarer Fernwirkung behauptet.

Bald nach seiner Rückkehr nach Göttingen wurde er am 9. November 1857 zum ausserordentlichen Professor in der philosophischen Facultät ernannt, und seine Remuneration von 200 Thaler auf 300 Thaler erhöht. Aber fast gleichzeitig erschütterte ihn auf das Tiefste der Tod seines innig geliebten Bruders Wilhelm; er übernimmt nun ganz die Sorge für seine drei noch lebenden Schwestern und dringt inständig darauf, dass sie noch im Laufe des Winters zu ihm nach Göttingen übersiedeln; dies geschah auch im Anfang März 1858, aber erst nachdem ihnen die jüngste Schwester, Marie, noch durch den Tod entrissen war. Nach so vielen Schicksalsschlägen trug das Zusammenleben mit den Schwestern wesentlich zur Besserung seiner tief niedergedrückten Gemüthsstimmung bei, und die Anerkennung, welche von nun an, wenn auch langsam, seinen Werken auch in weiteren Kreisen zu Theil wurde, hob allmählich sein gesunkenes Selbstvertrauen und liess ihn frischen Muth zu neuen Arbeiten finden. Schon vorher hatte er den später viel besprochenen Aufsatz „Ein Beitrag zur Electrodynamik“ verfasst, über welchen er seiner Schwester Ida schreibt: „Meine Entdeckung über den Zusammenhang zwischen Electricität und Licht habe ich hier der Königl. Societät übergeben. Nach manchen Aeusserungen, die ich darüber vernommen, muss ich schliessen, dass Gauss eine andere von der meinigen verschiedene Theorie dieses Zusammenhangs aufgestellt und seinen nächsten Bekannten mitgetheilt hat. Ich bin aber völlig überzeugt, dass die meinige die richtige ist und in ein paar Jahren allgemein als solche anerkannt werden wird.“ Er hat bekanntlich diese Arbeit bald wieder zurückgezogen und auch später nicht veröffentlicht, wahrscheinlich weil er selbst mit der in ihr enthaltenen Ableitung nicht mehr zufrieden war.

In den Herbstferien 1858 machte er die Bekanntschaft der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0570}{Life}{554}\WHead{L}{554}{B. Riemann’s Lebenslauf.}}%
\Folio{R-0570}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0570}{554}}%
\linespread{1.015}\normalsize\parskip=0pt%
italienischen Mathematiker Brioschi, Betti und Casorati, welche damals eine Reise durch Deutschland machten und auch einige Tage in Göttingen verweilten; diese Verbindung sollte später in Italien wieder angeknüpft werden.

In diese Zeit fiel die Erkrankung Dirichlet’s, welcher seinen langen Leiden am 5. Mai 1859 erlag. Er hatte von Anfang an das lebhafteste persönliche Interesse für Riemann empfunden und bei allen Gelegenheiten bethätigt, wo er auf eine Verbesserung der äusserlichen Verhältnisse Riemann’s hinwirken konnte. Inzwischen war des Letzteren wissenschaftliche Bedeutung so allgemein anerkannt, dass die Regierung nach Dirichlet’s Tode von der Berufung eines auswärtigen Mathematikers absah; Ostern 1859 wurde für Riemann eine Wohnung in der Sternwarte eingeräumt, am 30. Juli wurde er zum ordentlichen Professor ernannt und im December einstimmig zum ordentlichen Mitgliede der Gesellschaft der Wissenschaften erwählt. Schon vorher, am 11. August, hatte die Berliner Akademie der Wissenschaften ihn zum correspondirenden Mitgliede in der physikalisch-mathematischen Classe ernannt, und dies veranlasste ihn, im September in Dedekind’s Gesellschaft nach Berlin zu reisen, wo er von den dortigen Gelehrten, Kummer, Borchardt, Kronecker, Weierstrass mit Auszeichnung und grosser Herzlichkeit aufgenommen wurde. Eine Folge seiner Ernennung, welcher später, im März 1866, die Wahl zum auswärtigen Mitgliede gefolgt ist,\WMark{*)}\PrintNote{R-0570-1}{554}{\WMark{*)}\, Bezüglich der äusserlichen Auszeichnungen, deren Riemann theilhaftig geworden ist, mag hier noch bemerkt werden, dass die Bayerische Akademie der Wissenschaften ihn am 28. November 1859 zum correspondirenden, am 28. November 1863 zum ordentlichen Mitgliede, ferner dass die Pariser Akademie ihn am 19. März 1866 zu ihrem correspondirenden Mitgliede ernannte; ebenso wurde er am 14. Juni 1866, kurz vor seinem Tode, von der Londoner Royal Society zu deren auswärtigem Mitgliede erwählt.} und dieses Besuchs war es, dass er im October seine Abhandlung über die Häufigkeit der Primzahlen der Berliner Akademie einreichte und einen, nach seinem Tode veröffentlichten Brief über die vielfach periodischen Functionen an Weierstrass richtete.

Einen Monat später übergab er der Göttinger Gesellschaft der Wissenschaften seine Abhandlung über die Fortpflanzung ebener Luftwellen von endlicher Schwingungsweite.

In den Osterferien 1860 machte er eine Reise nach Paris, wo er sich vom 26. März ab einen Monat aufhielt; leider war das Wetter sehr rauh und unfreundlich, noch in der letzten Woche gab es mehrere Tage hinter einander Schnee und Hagel, so dass die Besichtigung von Merkwürdigkeiten oft geradezu unmöglich war. Dagegen war er sehr%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0571}{Life}{555}\WHead{R}{555}{B. Riemann’s Lebenslauf.}}%
\Folio{R-0571}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0571}{555}}%
\linespread{1.015}\normalsize\parskip=0pt%
zufrieden mit der freundlichen Aufnahme von Seiten der Pariser Gelehrten Serret, Bertrand, Hermite, Puiseux und Briot, bei welchem er einen Tag auf dem Lande in Chatenay mit Bouquet sehr angenehm verlebte.

In demselben Jahre vollendete er seine Abhandlung über die Bewegung eines flüssigen Ellipsoides und wendete sich der Bearbeitung der von der Pariser Akademie gestellten Preisaufgabe über die Theorie der Wärmeleitung zu, für welche er durch seine Untersuchungen über die Hypothesen der Geometrie schon früher die Grundlagen gewonnen hatte. Im Juni 1861 sandte er seine in lateinischer Sprache abgefasste Lösung unter dem Motto „Et his principiis via sternitur ad majora“ ein; dieselbe errang indessen den Preis nicht, weil es ihm an Zeit gefehlt hatte, die zur Durchführung nöthige Rechnung vollständig mitzutheilen.

Das in den letzten Jahren ungetrübte, glückliche Leben, dessen Riemann sich erfreuen durfte, erreichte seinen Höhepunkt, als er sich am 3. Juni 1862 mit Fräulein Elise Koch aus Körchow in Mecklenburg-Schwerin, einer Freundin seiner Schwestern verheirathete; es war ihr beschieden, die bevorstehenden Jahre des Leidens mit ihm zu theilen und durch unermüdliche Liebe zu verschönern. Schon im Juli desselben Jahres befiel ihn eine Brustfellentzündung, von welcher er scheinbar zwar sich rasch erholte, welche aber doch den Keim zu einer Lungenkrankheit zurückliess, die sein frühes Ende herbeiführen sollte. Als ihm von den Aerzten ein längerer Aufenthalt im Süden zur Heilung angerathen war, gelang es der dringenden Verwendung von Wilhelm Weber und Sartorius von Waltershausen, von der Regierung nicht nur den erforderlichen Urlaub, sondern auch eine ausreichende Unterstützung zu einer Reise nach Italien für ihn auszuwirken, welche er im November 1862 antrat. Durch Sartorius von Waltershausen auf das Wärmste empfohlen, fand er das freundlichste Entgegenkommen in der Familie des Consuls Jäger in Messina, auf deren Villa in der Vorstadt Gazzi er den Winter verlebte. Sein Befinden besserte sich rasch, und er konnte Ausflüge nach Taormina, Catania und Syracus unternehmen. Auf der Rückreise, welche er am 19. März 1863 antrat, besuchte er Palermo, Neapel, Rom, Livorno, Pisa, Florenz, Bologna, Mailand; bei längerem Aufenthalte in diesen Städten, deren Kunstschätze und Alterthümer sein grösstes Interesse erweckten, machte er zugleich Bekanntschaft mit den bedeutendsten Gelehrten Italiens, und namentlich schloss er sich mit inniger Freundschaft an Professor Enrico Betti in Pisa an, den er schon im Jahre 1858 in Göttingen kennen gelernt hatte. Ueberhaupt bildet der mehrjährige Aufenthalt Riemann’s in Italien, so traurig die nächste Veranlassung desselben auch war,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0572}{Life}{556}\WHead{L}{556}{B. Riemann's Lebenslauf.}}%
\Folio{R-0572}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0572}{556}}%
\linespread{1.015}\normalsize\parskip=0pt%
einen wahren Lichtpunkt in seinem Leben; nicht allein, dass ihn das Schauen aller Herrlichkeit dieses entzückenden Landes, von Natur und Kunst, unendlich beglückte, er fühlte sich dort auch als freier Mensch dem Menschen gegenüber, ohne alle die hemmenden Rücksichten, die er in Göttingen auf Schritt und Tritt nehmen zu müssen meinte; dies Alles und der wohlthätige Einfluss des herrlichen Klimas auf seine Gesundheit stimmte ihn oft recht froh und heiter und liess ihn dort viele glückliche Tage verleben.

Mit den besten Hoffnungen verliess er das ihm so lieb gewordene Italien, allein er zog sich auf dem Uebergange über den Splügen, wo er unvorsichtiger Weise eine Strecke lang zu Fuss durch den Schnee ging, eine heftige Erkältung zu, und nach der Ankunft in Göttingen, welche am 17. Juni erfolgte, war sein Befinden fortwährend so schlecht, dass er sich sehr bald zu einer zweiten Reise nach Italien entschliessen musste, welche er am 21. August 1863 antrat. Er wandte sich zunächst nach Meran, Venedig, Florenz, dann nach Pisa, wo ihm am 22. December 1863 eine Tochter geboren wurde, welche nach seiner älteren Schwester den Namen Ida erhielt. Unglücklicher Weise war der Winter so kalt, dass der Arno zufror. Im Mai 1864 bezog er eine Villa vor Pisa; hier verlor er Ende August seine jüngere Schwester, Helene; er selbst wurde von der Gelbsucht befallen, welche auch eine Verschlimmerung seines Brustleidens zur Folge hatte. Eine Berufung nach Pisa an Stelle von Professor Mosotti, welche schon im Jahre 1863 durch Vermittlung von Betti an ihn ergangen war, hatte er theils auf den Rath seiner Göttinger Freunde, hauptsächlich aber wohl aus dem Grunde abgelehnt, weil er die mit der ihm angetragenen Stellung verbundenen Pflichten bei seinem angegriffenen Gesundheitszustande nicht vollständig erfüllen zu können befürchtete und deshalb sich ausser Stande fühlte, die Annahme des Rufes vor sich zu verantworten. Dasselbe Pflichtgefühl erweckte den dringenden Wunsch in ihm, nach Göttingen zurückzukehren und sich wieder seinem Lehramte zu widmen, und nur auf die ernsten Vorstellungen der Aerzte und seiner Freunde entschloss er sich dazu, auch den folgenden Winter in Italien zuzubringen, welchen er zu Pisa in angenehmem geselligen und wissenschaftlichen Verkehr mit den dortigen Gelehrten Betti, Felici, Novi, Villari, Tassinari, Beltrami verlebte; in jener Zeit arbeitete er auch an seiner Abhandlung über das Verschwinden der Theta-Functionen. Den Mai und Juni 1865 brachte er bei schlechtem Befinden in Livorno, den Juli und August am Lago Maggiore, den September in Pegli bei Genua zu, wo durch ein gastrisches Fieber eine bedeutende Verschlimmerung seines Zustandes eintrat.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0573}{Life}{557}\WHead{R}{557}{B. Riemann's Lebenslauf.}}%
\Folio{R-0573}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0573}{557}}%
\linespread{1.015}\normalsize\parskip=0pt%
Unter diesen Umständen konnte Riemann seinem immer lebhafteren Wunsche, nach Göttingen zurückzukehren, nicht länger widerstehen; er langte am 3. October an und verlebte daselbst den Winter bei erträglich gutem Befinden, welches ihm meistens gestattete, einige Stunden täglich zu arbeiten. Er vollendete die Abhandlung über das Verschwinden der Theta-Functionen und übertrug seinem früheren Schüler Hattendorff die Ausarbeitung der Abhandlung über die Minimalflächen; er sprach auch öfter den Wunsch aus, vor seinem Ende noch über einige seiner unvollendeten Arbeiten mit Dedekind zu sprechen, fühlte sich aber stets zu schwach und angegriffen, um denselben zu einem Besuche in Göttingen zu veranlassen. In den letzten Monaten beschäftigte er sich mit der Ausarbeitung einer Abhandlung über die Mechanik des Ohres, welche leider nicht vollendet und nur als Fragment nach seinem Tode von Henle und Schering herausgegeben ist.

Die Vollendung dieser Abhandlung sowie einiger anderen Arbeiten lag ihm sehr am Herzen, und er hoffte durch einen Aufenthalt von einigen Monaten am Lago Maggiore, wohin ihn ausserdem grosse Sehnsucht nach dem ihm so lieb gewordenen Lande trieb, die dazu erforderlichen Kräfte noch sammeln zu können. So entschloss er sich am 15. Juni 1866, in den ersten Kriegstagen, zu seiner dritten Reise nach Italien; dieselbe wurde schon in Cassel unterbrochen, weil die Eisenbahn zerstört war, doch gelangte er mit Fuhrwerk glücklich bis Giessen, von wo die Weiterreise keine ferneren Hindernisse fand. Am 28. Juni traf er am Lago Maggiore ein, wo er in der Villa Pisoni in Selasca bei Intra wohnte. Rasch nahmen seine Kräfte ab, und er selbst fühlte mit voller Klarheit sein Ende herannahen; aber noch am Tage vor seinem Tode arbeitete er, unter einem Feigenbaum ruhend und von grosser Freude über den Anblick der herrlichen Landschaft erfüllt, an seinem letzten, leider unvollendet gebliebenen Werke. Sein Ende war ein sehr sanftes, ohne Kampf und Todesschauer; es schien, als ob er mit Interesse dem Scheiden der Seele vom Körper folgte; seine Gattin musste ihm Brod und Wein reichen, er trug ihr Grüsse an die Lieben daheim auf und sagte ihr: küsse unser Kind. Sie betete das Vater Unser mit ihm, er konnte nicht mehr sprechen; bei den Worten „Vergieb uns unsere Schuld“ richtete er gläubig das Auge nach oben; sie fühlte seine Hand in der ihrigen kälter werden, und nach einigen Athemzügen hatte sein reines, edeles Herz zu schlagen aufgehört. Der fromme Sinn, der im Vaterhaus gepflanzt war, blieb ihm durch das ganze Leben, und er diente, wenn auch nicht in derselben Form, treu seinem Gott; mit der grössten Pietät vermied er, Andere in ihrem Glauben zu stören; die tägliche Selbstprüfung vor dem%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{R}{0574}{Life}{558}\WHead{L}{558}{B. Riemann's Lebenslauf.}}%
\Folio{R-0574}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0574}{558}}%
\linespread{1.015}\normalsize\parskip=0pt%
Angesichte Gottes war, nach seinem eigenen Ausspruche, für ihn eine Hauptsache in der Religion.

Er ruht auf dem Kirchhofe zu Biganzolo, wohin Selasca eingepfarrt ist. Sein Grabstein trägt die Inschrift:

\begin{center}
Hier ruhet in Gott\\
GEORG FRIEDRICH BERNHARD RIEMANN, Prof. zu Göttingen,\\
geb. in Breselenz 17. Sept. 1826, gest. in Selasca 20. Juli 1866.\\
{\small Denen die Gott lieben müssen alle Dinge zum Besten dienen.\,\WMark{*)}\PrintNote{R-0574-1}{558}{\WMark{*)}\, Der Grabstein, der ihm von italienischen Freunden und Fachgenossen gewidmet war, ist bei einer Verlegung des Friedhofes beseitigt worden.}}
\end{center}
\WRule%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-N-0575,level=0]{Original | Supplements}
\bookmark[dest=rie-orig-N-0575,level=1]{Title and imprint}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0575}{Title}{-}\WHead{N}{}{}}%
\Folio{N-0575}{Supplements\enspace / \enspace Title}{rie-more}{\PrintNumber{N-0575}{Tit.}}%
\begin{center}\vspace*{15mm}\setlength{\parskip}{19pt}
{\large BERNHARD RIEMANN’S}

{\small GESAMMELTE}

{\Huge MATHEMATISCHE WERKE.}

\WRule[.15\linewidth]

{\Large \textls[400]{NACHTRÄGE}}

{\footnotesize HERAUSGEGEBEN VON}

\textbf{M. NOETHER {\footnotesize UND} W. WIRTINGER.}

\WRule[.15\linewidth]

{\footnotesize MIT 9 FIGUREN IM TEXT.}

\setlength{\unitlength}{1pt}
\begin{picture}(26,26)
\linethickness{1.6pt}
\put(0,26){\line(1,0){26}}
\put(0.8,26){\line(0,-1){6}}
\put(25.2,26){\line(0,-1){6}}
\put(13,26){\line(0,-1){26}}
\qbezier(13,17.5)(1,17.5)(1.5,13.5)
\qbezier(1.5,13.5)(2,9.5)(13,9.5)
\qbezier(13,9.5)(0,9.5)(0.5,4.5)
\qbezier(0.5,4.5)(1,0)(13,0)
\qbezier(13,17.5)(22.5,17.5)(22.5,13)
\put(13,0){\line(1,0){12.2}}
\put(25.2,0){\line(0,1){9.5}}
\put(18,9.5){\line(1,0){8}}
\end{picture}

{\large LEIPZIG,}

{\large DRUCK UND VERLAG VON B. G. TEUBNER.}

{\large 1902.}
\end{center}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0576}{Title}{-}\WHead{N}{}{}}%
\Folio{N-0576}{Supplements\enspace / \enspace Title}{rie-more}{\PrintNumber{N-0576}{v.}}%
\begin{center}
{\footnotesize ALLE RECHTE, EINSCHLIESZLICH DES ÜBERSETZUNGSRECHTS, VORBEHALTEN.}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-N-0577,level=1]{Preface by Max Noether and Wilhelm Wirtinger}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0577}{Pref}{III}\WHead{N}{}{}\WSig{}{a*}}%
\Folio{N-0577}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0577}{III}}%
{\centering\Large Vorrede.\par}
\WRule[.07\linewidth]

In den seit dem Erscheinen der zweiten Auflage von Riemanns Werken nunmehr verflossenen zehn Jahren ist für die Hauptgebiete seiner Tätigkeit, die Theorien der Abelschen Funktionen und der linearen Differentialgleichungen, neues Material, und zwar vorwiegend in der Form von Nachschriften seiner \textit{Vorlesungen}, zum Vorschein gekommen\WMark{*)}\PrintNote{N-0577-1}{III}{\WMark{*)}\, Vgl. für einen Teil desselben: F. Klein, in den Göttinger Nachrichten, math.-phys. Klasse, 1897, Heft 2 und Geschäftl. Mitt. 1898, Heft 1.}, welches zeigt oder bestätigt, daß Riemann in seinen Vorlesungen erheblich weiter gegangen ist als in seinen Veröffentlichungen. Dieses Material allgemein zugänglich zu machen, ist der Zweck unserer Publikation der „Nachträge zu Riemanns Ges. Math. Werken“.

Für die \textit{Abelschen Funktionen} ist hierbei zunächst an die Wintervorlesung von 1861/62 gedacht. Diese war als Fortsetzung der Sommervorlesung „Über die Funktionen einer veränderlichen komplexen Größe, insbesondere elliptische und Abelsche“\,\WMark{**)}\PrintNote{N-0577-2}{III}{\WMark{**)}\, Aus dieser Vorlesung ist der Teil über elliptische Funktionen von Herrn H. Stahl, Teubner 1899, herausgegeben (irrtümlich dabei dem W.-S. 1861/62 zugeschrieben). Das in Göttingen liegende Hattendorffsche Heft bezieht sich wesentlich auf diese Sommervorlesung 1861.} angekündigt und sollte dreistündig insbesondere\WMark{***)}\PrintNote{N-0577-3}{III}{\WMark{***)}\, Nach dem in Akt \(19_{5}\) der Göttinger Riemann-Manuskripte im Entwurf enthaltenen Vorlesungsanschlag.} „die allgemeine Theorie der Integrale algebraischer Differentialien“ entwickeln. Auf sie führen eine ganze Reihe neuer und wichtiger Begriffe und Betrachtungsweisen in der Theorie der Theta- und der algebraischen Funktionen zurück, und sind als solche zerstreut in Abhandlungen, besonders von Roch und Prym, eingeführt und seitdem viel benutzt worden, ohne in den Werken Riemanns selbst bisher eine Stelle gefunden zu haben. Nur die Untersuchung über die Konvergenz der Thetareihe ist aus einem Rochschen Hefte in die Werke (XXX der 2., XXIX der 1. Aufl.) aufgenommen; und ebenso die Ausführungen, welche Riemann über die Funktionen im Fall \(p=3\) im Februar 1862 vorgetragen hat (XXXI, bezw. XXX),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0578}{Pref}{IV}\WHead{L}{IV}{Vorrede.}}%
\Folio{N-0578}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0578}{IV}}%
nach demselben Heft, das aber für diesen Teil eine Bearbeitung einer anderen Nachschrift, wohl eines Stückes der Prymschen, darstellt. Der letzte Teil der Vorlesung hat sich hauptsächlich auf die algebraische Darstellung von Thetaquotienten für \(p=3\) und für den allgemeinen hyperelliptischen Fall bezogen und wurde, täglich gehalten und in die Zeit vom 3. bis 11. März zusammengedrängt, zuletzt nur noch in großen Zügen und ohne Ausführung der Rechnungen vorgetragen.

Eine Herausgabe auch dieses interessanten Schlußteils wird durch die Nachschrift des Herrn F. \textls{Prym}, die bis zum 8. März reicht, und durch ein auch die beiden letzten Tage umfassendes Heft von B. \textls{Minnigerode} ermöglicht. Letzteres Heft ist eine mit Bleistift ausgeführte, fast wörtliche Nachschrift der Vorlesung, die sogar das Datum jedes Vortrags enthält\WMark{*)}\PrintNote{N-0578-1}{IV}{\WMark{*)}\, Durch die mitangegebenen Wochentage konnten die meist irrig bezeichneten Datumszahlen richtig gestellt werden. Hiermit, und nach einer gef. Angabe von Herrn Prym, ist auch die Festlegung der ganzen Vorlesung auf W.-S. 1861/62 gesichert. Die Verlegung dieser Vorträge auf Sommer 1862 --- Prym im Vorwort zu seinen „Untersuchungen über die Riemannsche Thetaformel und die Riemannsche Charakteristiken-Theorie“ (Teubner 1882); Stahl im Vorwort zu seinem oben zitierten Buche, und bei anderen --- beruht auf einem Verwechseln der Zeit der Ausarbeitung einiger Bogen des Prymschen Heftes mit der der Nachschrift. Das Minnigerodesche Heft ist nun bei den Göttinger Papieren deponiert worden.}; es konnte noch genügend entziffert werden und bildet die Grundlage der Herausgabe, während das Prymsche zur Kontrolle verglichen wurde. Diese Märzvorträge\WMark{**)}\PrintNote{N-0578-2}{IV}{\WMark{**)}\, Auf einige der in denselben gemachten Fortschritte Riemanns hat schon Herr H. Stahl im Vorwort zu seiner „Theorie der Abelschen Funktionen“ (Teubner 1896) hingewiesen, sowie der Bearbeiter dieser Herausgabe in Bd. 8, Heft 1 des Jahresber. der Deutschen Math.-Vereinigung.} werden hier (unter I) möglichst im Wortlaut veröffentlicht; zur Vollständigkeit wird zugleich eine Übersicht über die Wintervorlesung überhaupt, sowie eine authentische Darstellung der bisher nur zitatweise bekannten originalen Kapitel gegeben, endlich sind auch einige kurze Zusätze zu dem von Weber veröffentlichten Teil aufgenommen.

Die Anmerkungen zu dieser Bearbeitung, zu welchen auch die Göttinger Manuskripte herangezogen worden sind, haben besonders den Zweck, auf den Zusammenhang der Vorlesung mit der späteren Litteratur, sei es daß diese an die Vorlesung anschließt, sei es daß sie einzelne Resultate selbständig wiederfindet, hinzuweisen.

Daß Herr Prof. Prym und Frau Professor Minnigerode, letztere durch gütige Vermittlung der Herren Prym und Stahl, bereitwilligst die Freundlichkeit hatten, die Hefte dem Herausgeber zur Veröffentlichung zu überlassen, verpflichtet denselben zum wärmsten Danke.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0579}{Pref}{V}\WHead{R}{V}{Vorrede.}}%
\Folio{N-0579}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0579}{V}}%
Die \textit{Theorie der linearen Differentialgleichungen und der hypergeometrischen Reihe} hat Riemann in zwei Vorlesungen, beide unter dem Titel: „Die Funktionen einer veränderlichen komplexen Größe, insbesondere hypergeometrische Reihen und verwandte Transcendenten“, behandelt, das erstemal dreistündig im Wintersemester 1856/57, das zweitemal vierstündig im Wintersemester 1858/59.

Von der Vorlesung von 1856/57 liegt eine etwa bis zu den Entwicklungen des Fragmentes XXIII der Gesammelten Werke reichende Nachschrift von E. Schering vor, aus welcher jedoch nur ein kurzer Abschnitt, der sich in der späteren Vorlesung nicht findet, aufgenommen wurde. Diese Nachschrift befindet sich als Akt Nr. 37 der Riemann-Papiere --- zusammen mit derjenigen der Vorlesung über Abelsche Funktionen 1855/56 --- auf der Göttinger Universitätsbibliothek.

Von der zweiten im Wintersemester 1858/59 gehaltenen Vorlesung existiert eine von Herrn Professor W. v. Bezold angefertigte, unmittelbare stenographische Nachschrift, welche als Akt Nr. 29 der Riemann-Papiere ebendort liegt. Das Heft trägt die spätere Aufschrift: „B. Riemanns Vorlesungen über die hypergeometrische Reihe, S.-S. 1859“, wobei aber die Datierung wohl irrtümlich ist\WMark{*)}\PrintNote{N-0579-1}{V}{\WMark{*)}\, Vgl. das Vorlesungsverzeichnis am Schlusse dieser „Nachträge“.}.

Dieses Heft läßt zwar überall die Gedanken Riemanns und mit Ausnahme einiger Stellen auch den Gang der Rechnung unzweideutig erkennen, bedurfte aber für den Druck natürlich einer redaktionellen Überarbeitung. Die Herausgabe beschränkte sich auf zwei Teile der Vorlesung, in welchen die neuen Gedanken Riemanns besonders hervortreten, zumal da der übrige Inhalt, soweit er Riemann eigentümlich ist, von ihm selbst oder aus seinem Nachlaß bereits publiziert ist.

Der erste der hier mitgeteilten Abschnitte handelt von der Herleitung der Eigenschaften der \(P\)-Funktion aus ihrem Ausdruck durch ein bestimmtes Integral, sowie von ihrem Verhalten im Falle des Auftretens einer ganzzahligen Exponentendifferenz und bildet so eine Ergänzung zu Abhandlung IV der Ges. Werke.

Der zweite Teil jedoch hat durchaus selbständige Bedeutung und behandelt die Transcendenten, welche aus der Umkehrung des Integralquotienten einer linearen Differentialgleichung zweiter Ordnung, insbesondere derjenigen der hypergeometrischen Reihe entstehen. Er bringt ferner allgemeine Bemerkungen zur Integration nicht homogener Gleichungen und der dabei auftretenden Transcendenten, endlich die Durchführung dieser Gedanken an dem elliptischen Integral erster Gattung und seinen Perioden.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0580}{Pref}{VI}\WHead{L}{VI}{Vorrede.}}%
\Folio{N-0580}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0580}{VI}}%
Bei der erneuten Durchsicht der auf diese beiden Gebiete sich beziehenden Papiere Riemanns haben wir noch Einiges von allgemeinem Interesse vorgefunden, das wir in mehreren Zusätzen ebenfalls hier mitteilen. Als Schluß geben wir einen kurzen Bericht über die von uns benutzten Göttinger Manuskripte und eine Übersicht über die von Riemann angekündigten Vorlesungen.

Es ist selbstverständlich, daß durch die Feststellung einer Reihe von Gedanken, welche Riemann für sich oder vor einem kleinen Kreis von Zuhörern entwickelte, die Verdienste derjenigen nicht beeinträchtigt werden, ja eher in höherem Lichte erscheinen, welche später dieselben Probleme unabhängig erfaßt und ihnen durch eingehende Bearbeitung die gebührende Stellung in der heutigen Mathematik verschafft haben. Aber die Tatsache, daß diese Fragestellungen und Methoden dem ursprünglichen Riemannschen Gedankenkreis angehören, beansprucht ein ähnliches historisches Interesse, wie die andere, daß Gauß lange vor Abel und Jacobi im Besitz wesentlicher Teile der Theorie der elliptischen Funktionen war. Riemann selbst hatte --- nach dem Entwurf\,\WMark{*)}\PrintNote{N-0580-1}{VI}{\WMark{*)}\, Akt „Varia 25“ der Göttinger Papiere.} eines Begleitbriefes von November 1865 zur Sendung seiner Abhandlung „Über das Verschwinden der Thetafunktionen“ (Werke XI) --- den Plan gefaßt, während seines Aufenthaltes in Italien seine Untersuchungen über Abelsche Funktionen als Fortsetzung der ersten Abhandlung (Werke VI) im Zusammenhang auszuarbeiten, denselben aber aufgeben müssen: meist zu schwach zum Arbeiten, sei es ihm nur bei größter Hitze im Juli 1864 zu Pisa gelungen, jene Abhandlung niederzuschreiben. Unsere jetzige Veröffentlichung kann wohl, soweit sie die Abelschen Funktionen berührt, die Absichten Riemanns aufklären.

Die Anregung zur Herausgabe dieser „Nachträge“ ging von Noether aus, der auch die Stücke I, IV A---D bearbeitete und mit N. zeichnet. Die Stücke II, III, IV E, F sind von Wirtinger bearbeitet, der mit W. zeichnet. Das von den Bearbeitern im Text Hinzugefügte ist, von Unwesentlichem abgesehen, durch eckige Klammern und kleineren Druck kenntlich gemacht. Vor dem Druck ist das Manuskript durch die Hände der Herren Weber und Prym gegangen.

Der kgl. Gesellschaft der Wissenschaften zu Göttingen und dem Kuratorium des Riemannschen Nachlasses, Herrn Direktor Schilling in Bremen und Herrn Professor Weber in Straßburg, haben wir unseren besten Dank auszusprechen für ihr Interesse an der Herausgabe und für die Bereitwilligkeit, mit der sie unseren Zweck förderten.

\textls{Erlangen} und \textls{Innsbruck}, im Mai 1902.

\noindent\hfill\textbf{M. Noether.}\quad\textbf{W. Wirtinger.}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-N-0581,level=1]{Contents of the supplements}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0581}{TOC}{VII}\WHead{N}{}{}}%
\Folio{N-0581}{Supplements\enspace / \enspace Contents}{rie-more}{\PrintNumber{N-0581}{VII}}%
{\centering\LARGE\textbf{Inhalt.}\par}
\WRule[.07\linewidth]

\begingroup\setlength{\parindent}{0pt}
{\raggedleft\footnotesize Seite\par}

\hangindent=1.5em\relax \RJump{hist-16367}{I.~Vorlesungen über die allgemeine Theorie der Integrale algebraischer Differentialien. (Wintersemester 1861/62.)}\RDots~\RNum{hist-16367}{1}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16375}{Übersicht über die Vorlesungen vom 28. Oktober bis 6. November}\RDots~\RNum{hist-16375}{1}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16383}{Prinzip der Zerlegung einer periodischen Funktion (8., 11. Nov.)}\RDots~\RNum{hist-16383}{1}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16545}{Übersicht über die Vorlesungen vom 13. Nov. bis 24. Jan.}\RDots~\RNum{hist-16545}{4}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16573}{Die \(2^{2p}\) Thetareihen (24., 27. Jan.)}\RDots~\RNum{hist-16573}{5}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16680}{Die Abelschen Funktionen (27. Jan. bis 3. Febr.)}\RDots~\RNum{hist-16680}{8}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16763}{Aufstellung der Ausdrücke der Abelschen Funktionen für die einfachsten Fälle:}

\hspace*{5em}\hangindent=6.5em\relax \RJump{hist-16767}{1. Hyperelliptische Funktion (3. Febr.)}\RDots~\RNum{hist-16767}{11}

\hspace*{5em}\hangindent=6.5em\relax \RJump{hist-16804}{2. Allgemeiner Fall \(p=3\) (5. bis 26. Febr.)}\RDots~\RNum{hist-16804}{13}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16895}{Die quadratischen Relationen zwischen den \(p\) Funktionen \(\varphi\), insbesondere für \(p=4\) (28. Febr.)}\RDots~\RNum{hist-16895}{15}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17073}{Die linearen Relationen zwischen je \(p\), zur selben Gruppe gehörigen Produkten zweier Abelschen Funktionen (28. Febr. bis 4. März)}\RDots~\RNum{hist-17073}{19}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17170}{Algebraische Ausdrücke von einfachen Thetaquotienten (4. März)}\RDots~\RNum{hist-17170}{23}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17461}{Ausdrücke der Klassenmoduln bei \(p=3\) durch Thetaquotienten für die Nullwerte der Argumente (5., 6. März)}\RDots~\RNum{hist-17461}{30}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17674}{Hyperelliptischer Fall:}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17678}{1. Die Abelschen Funktionen und ihre Charakteristiken (6., 7. März)}\RDots~\RNum{hist-17678}{35}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17780}{2. Anzahl der Abelschen Funktionen (7., 8. März)}\RDots~\RNum{hist-17780}{38}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17828}{3. Relationen zwischen den Charakteristiken der Abelschen Funktionen (8. März)}\RDots~\RNum{hist-17828}{40}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17918}{4. Ausdrücke von Quotienten Abelscher Funktionen durch Thetaquotienten (8. März)}\RDots~\RNum{hist-17918}{42}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17991}{5. Spezielle Thetaquotienten (10. März)}\RDots~\RNum{hist-17991}{45}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-18098}{6. Thetaquotienten mit beliebigen Argumenten (10. März)}\RDots~\RNum{hist-18098}{47}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-18179}{7. Beweis des vorausgesetzten Satzes (S. 39) (11. März)}\RDots~\RNum{hist-18179}{50}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-18329}{8. Ergänzung der allgemeinen Entwicklungen bei \(p=3\) durch die für den hyperelliptischen Fall geltenden (11. März)}\RDots~\RNum{hist-18329}{53}

\hspace*{7em}\hangindent=8em\relax \RJump{hist-18511}{Anmerkungen zur vorstehenden Vorlesung}\RDots~\RNum{hist-18511}{59}

\hangindent=1.5em\relax \RJump{hist-18760}{II.~Die Integrale einer linearen Differentialgleichung zweiter Ordnung in einem Verzweigungspunkt. (Aus einer Vorlesung Wintersemester 1856/57)}\RDots~\RNum{hist-18760}{67}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-18861}{Anmerkung}\RDots~\RNum{hist-18861}{68}
\par\endgroup%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0582}{TOC}{VIII}\WHead{L}{VIII}{Inhalt.}}%
\Folio{N-0582}{Supplements\enspace / \enspace Contents}{rie-more}{\PrintNumber{N-0582}{VIII}}%
\begingroup\setlength{\parindent}{0pt}
{\raggedleft\footnotesize Seite\par}

\hangindent=2.5em\relax \RJump{hist-18871}{III.~Vorlesungen über die hypergeometrische Reihe (Wintersemester 1858/59).}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-18881}{A. Über die Definition der \(P\)-Funktion durch bestimmte Integrale. (Mit 1 Figur)}\RDots~\RNum{hist-18881}{69}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-19105}{Anmerkungen zu diesem Teil. (Mit 1 Figur)}\RDots~\RNum{hist-19105}{74}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-19190}{B. Über die aus linearen Differentialgleichungen entspringenden Funktionen. (Mit 4 Figuren.)}\RDots~\RNum{hist-19190}{76}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-19893}{Anmerkungen zu diesem Teil}\RDots~\RNum{hist-19893}{94}

\hangindent=2.5em\relax \RJump{hist-19931}{IV.~Mathematische Noten (ausgezogen aus dem Nachlaß).}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-19939}{A. Über eine Verallgemeinerung der sechs Gleichungen (19) der Abhandlung Ges. Werke 2. Aufl. XXXI (1. Aufl. XXX)}\RDots~\RNum{hist-19939}{95}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20069}{B. Bedingungen für die Klassenmoduln von \(p=3\) zur Reduktion auf den Fall \(p=2\)}\RDots~\RNum{hist-20069}{97}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20101}{C. Die Riemannsche Thetaformel}\RDots~\RNum{hist-20101}{98}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20137}{D. Integrale einfacher totaler Differentialien, erster Gattung, bezüglich einer algebraischen Fläche}\RDots~\RNum{hist-20137}{99}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20216}{E. Die Perioden der hyperelliptischen Integrale erster Gattung als Funktionen eines Verzweigungspunktes. (Mit 1 Tafel.)}\RDots~\RNum{hist-20216}{100}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-20473}{Anmerkung zu dieser Note}\RDots~\RNum{hist-20473}{102}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20481}{F. Über die Abbildung der Verzweigungsfläche durch ein Integral erster Gattung. (Mit 1 Figur)}\RDots~\RNum{hist-20481}{103}

\hspace*{5.5em}\hangindent=5.5em\relax \RJump{hist-20481}{(Schriftliche Mitteilung Riemanns an F. Prym auf eine mündliche Frage.)}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-20630}{Anmerkung zu dieser Note}\RDots~\RNum{hist-20630}{105}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20632}{G. Über Thetafunktionen, welche zu besondern Riemannschen Flächen gehören. (Mit 1 Figur)}\RDots~\RNum{hist-20632}{105}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-20756}{Anmerkung zu dieser Note}\RDots~\RNum{hist-20756}{108}

\hangindent=2.5em\relax \RJump{hist-20766}{V.~Berichte.}

\hspace*{3.5em}\hangindent=4.8em\relax \RJump{hist-20773}{Bericht über das Heft: „Vorlesungen über die hypergeometrische Reihe, S.-S. 1859“, niedergeschrieben von W. v. Bezold}\RDots~\RNum{hist-20773}{109}

\hspace*{3.5em}\hangindent=4.8em\relax \RJump{hist-20817}{Bericht über die Akten Nr. 19, 25 (mit 18), 26, 4 des Riemannschen Nachlasses}\RDots~\RNum{hist-20817}{110}

\hspace*{3.5em}\hangindent=4.8em\relax \RJump{hist-20953}{Verzeichnis der von Riemann angekündigten Vorlesungen}\RDots~\RNum{hist-20953}{114}

\hspace*{4.8em}\hangindent=6em\relax \RJump{hist-20996}{Anmerkungen zu diesem Verzeichnis}\RDots~\RNum{hist-20996}{115}
\par\endgroup
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-N-0583,level=1]{I. Lectures on integrals of algebraic differentials}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0583}{I}{1}\WHead{N}{}{}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke.\quad Nachträge.}{1}}%
\Folio{N-0583}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0583}{1}}%
\begin{center}
\RDest{hist-16367}{\Large I.}

{\Large Vorlesungen über die allgemeine Theorie der Integrale\\ algebraischer Differentialien.}

(Wintersemester 1861/62.)
\end{center}

\begin{center}
\RDest{hist-16375}\textbf{Übersicht über die Vorlesungen vom 28. Oktober bis 6. November 1861.}
\end{center}

\textit{28. Okt., 30. Okt., 1. Nov., 4. Nov. 1861:} Konvergenz der \(p\)-fach unendlichen Thetareihe [s. Nr. XXX, S. 483--486 der zweiten (Nr. XXIX der ersten) Auflage von Riemann's Ges. Math. Werken].\WMark{\textsuperscript{(1)}}

\textit{6. Nov:} Bestimmung der Funktion \(\vartheta\) durch Periodizitätseigenschaften (nach Art. 17 der Th. A. F.\WMark{*)}\PrintNote{N-0583-1}{1}{\WMark{*)}\, Die Abhandlung „Theorie der Abelschen Funktionen“, Nr. VI der Werke, wird im Folgenden mit „Th. A. F.“ zitiert.}).

\begin{center}
\RDest{hist-16383}\textbf{Prinzip der Zerlegung einer periodischen Funktion.}\WMark{(\textsuperscript{2})}
\end{center}

\textit{(8., 11. Nov.):}

Aus den Gleichungen (2) und (3) von Art. 17 der Th. A. F. folgt, daß für die \(2p\) linear unabhängigen Systeme zusammengehöriger Periodizitätsmoduln der \(p\) unabhängigen Größen \(v_1, v_2, \Wcdots{3}, v_p\) sich
\[
\log\vartheta(v_1, v_2, \Wcdots{3}, v_p) + \log\vartheta(v_1+b_1, v_2+b_2, \Wcdots{3}, v_p+b_p),
\]
\noindent von ganzen Vielfachen von \(2\pi i\) abgesehen, bezw. um
\[
0,\ \ 0,\ \ \Wcdots{3},\ \ 0,\ \ -4v_1-2b_1-2a_{11},\ \ \Wcdots{3},\ \ -4v_p-2b_p-2a_{pp}
\]
\noindent ändert; also wie eine Funktion
\[
\log\vartheta(2v_1+b_1, \Wcdots{3}, 2v_p+b_p),
\]
\noindent aber gebildet mit den Doppelten der ursprünglichen Periodizitätsmoduln \(\pi i\) und \(a_{\mu,\nu}\).

Setzt man nun
\[
\vartheta(v_1, v_2, \Wcdots{3}, v_p)\cdot\vartheta(v_1+b_1, v_2+b_2, \Wcdots{3}, v_p+b_p) = f(2v_1, 2v_2, \Wcdots{3}, 2v_p),
\]
\noindent so läßt sich diese Funktion nach folgendem Prinzip zerlegen:

Ist \(f(u+2\pi i)=f(u)\), so spaltet sich die Funktion \(f(u)\) durch die Formeln%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0584}{I}{2}\WHead{L}{2}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0584}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0584}{2}}%
\begin{gather*}
f(u) = \varphi_1(u) + \varphi_2(u),\\
\varphi_1(u) = \tfrac{1}{2}\{f(u)+f(u+\pi i)\},\quad \varphi_2(u) = \tfrac{1}{2}\{f(u)-f(u+\pi i)\}
\end{gather*}
\noindent in zwei Teile, von denen bei Änderung von \(u\) um \(\pi i\) der eine den Faktor \(+1\), der andere den Faktor \(-1\) erlangt.

Wendet man diese Zerlegung auf das Produkt
\[
f(2v_1, 2v_2, \Wcdots{3}, 2v_p),
\]
\noindent betrachtet als Funktion von \(u=2v_1\), an, so zerfällt dasselbe in zwei Teile \(\varphi_1\) und \(\varphi_2\); jede dieser Funktionen zerlegt sich dann, als Funktion von \(2v_2\) betrachtet, wieder in zwei Teile; etc. Im ganzen zerlegt sich also das Produkt \(f(2v_1, 2v_2, \Wcdots{3}, 2v_p)\) in eine Summe von \(2^p\) Funktionen \(\varphi\), welche alle bei Änderung der \(2v_1, 2v_2, \Wcdots{3}, 2v_p\) um \(\pi i\) nur Faktoren \(\pm 1\) annehmen. Es möge für irgend eine dieser Funktionen sein:
\[
\varphi(2v_1, 2v_2, \Wcdots{3}, 2v_\nu+\pi i, \Wcdots{3}, 2v_p) = e^{\varepsilon_\nu i\pi}\cdot\varphi(2v\Sic{127}, \Wcdots{3}, 2v_\nu, \Wcdots{3}, 2v_p),
\]
\noindent wo die \(\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\) die Werte \(\genfrac{}{}{0pt}{}{0}{1}\) vorstellen. Dann hat die Funktion
\[
e^{-2\sum\limits_{\nu=1}^{p}\varepsilon_\nu v_\nu}\cdot\varphi(2v_1, \Wcdots{3}, 2v_p) = \psi(2v_1, \Wcdots{3}, 2v_p)
\]
\noindent die Eigenschaft, sich bei Änderung irgend eines der \(2v_1, \Wcdots{3}, 2v_p\) um \(\pi i\) nicht zu ändern, bei gleichzeitiger Änderung der \(2v_1, 2v_2, \Wcdots{3}, 2v_p\) bezüglich um
\[
2a_{1,\mu},\ 2a_{2,\mu},\ \Wcdots{3},\ 2a_{p,\mu}
\]
\noindent aber den Faktor
\[
e^{-4v_\mu-2b_\mu-2\sum\limits_{\nu}\varepsilon_\nu a_{\nu,\mu}-2a_{\mu,\mu}}
\]
\noindent anzunehmen. D. h. die Funktion \(\psi(2v_1, \Wcdots{3}, 2v_p)\) ist bis auf einen konstanten Faktor definiert als eine Funktion \(\vartheta\), gebildet mit den Argumenten:
\[
2v_1+b_1+\sum_{\nu}\varepsilon_\nu a_{\nu,1},\ \ 2v_2+b_2+\sum_{\nu}\varepsilon_\nu a_{\nu,2},\ \ \Wcdots{3},\ \ 2v_p+b_p+\sum_{\nu}\varepsilon_\nu a_{\nu,p},
\]
\noindent und mit den Periodizitätsmoduln
\[
2a_{1,\mu},\ \ 2a_{2,\mu},\ \ \Wcdots{3},\ \ 2a_{p,\mu}\WRight{\scriptsize \((\mu=1, 2, \Wcdots{3}, p)\)\,.}
\]
\noindent Der konstante Faktor kann von den \(b\) abhängen. Man erhält also durch das Prinzip das Produkt
\[
\vartheta(v_1, v_2, \Wcdots{3}, v_p)\cdot\vartheta(v_1+b_1, v_2+b_2, \Wcdots{3}, v_p+b_p)
\]
\noindent als Summe von \(2^p\) \(\vartheta\)-Funktionen, je multipliziert mit Faktoren der Form \(e^{2\sum\limits_{\nu}\varepsilon_\nu v_\nu}\), und mit noch zu bestimmenden konstanten Koeffizienten.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0585}{I}{3}\WHead{R}{3}{der Integrale algebraischer Differentialien.}\WSig{}{1*}}%
\Folio{N-0585}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0585}{3}}%
Das Zerlegungsprinzip läßt sich auf das Produkt von \(n\) Faktoren:
\[
\prod_{m=1}^{m=n}\vartheta(v_1+b_1^{(m)},\ v_2+b_2^{(m)},\ \Wcdots{3},\ v_p+b_p^{(m)}) = f(nv_1,\ nv_2,\ \Wcdots{3},\ nv_p)
\]
\noindent ausdehnen. Das Produkt ändert sich nicht, wenn \(v_\nu\) um \(\pi i\), \(nv_\nu\) also um \(n\pi i\) zunimmt, und nimmt für die zusammengehörigen Änderungen
\[
a_{1,\mu},\ \ a_{2,\mu},\ \ \Wcdots{3},\ \ a_{p,\mu}
\]
\noindent der \(v_1, v_2, \Wcdots{3}, v_p\) den Faktor
\[
e^{-2nv_\mu-2\sum\limits_{m}b_\mu^{(m)}-na_{\mu,\mu}}
\]
\noindent an; es verhält sich wie eine Funktion
\[
\vartheta\biggl(\Wcdots{3},\ nv_\mu+\sum_{m}b_\mu^{(m)},\ \Wcdots{3}\biggr),
\]
\noindent gebildet mit den \(n\)-fachen der ursprünglichen Periodizitätsmoduln \(\pi i\) und \(a_{\mu,\nu}\).

Hat man nun eine Funktion \(f(u)\) von der Eigenschaft, daß
\[
f(u+n\pi i) = f(u)
\]
\noindent ist, so läßt sich dieselbe in eine Summe von \(n\) Funktionen \(\varphi_m(u)\) zerlegen, von denen jede bei Änderung von \(u\) um \(\pi i\) nur einen konstanten Faktor annimmt, der eine \(n^{\mathrm{te}}\) Wurzel der Einheit wird.

Denn sei
\[
\varphi(u+\pi i) = \alpha\varphi(u),\quad \varphi(u+n\pi i) = \varphi(u),
\]
\noindent so wird zunächst
\[
\alpha^n = 1;
\]
\noindent sei dann \(\alpha\) eine primitive \(n^{\mathrm{te}}\) Wurzel von 1, und
\[
\varphi_m(u+\pi i) = \alpha^{m-1}\varphi_m(u),
\]
\noindent so setze man:
\[
f(u) = \sum_{m=1}^{m=n}\varphi_m(u).
\]
\noindent Hieraus wird
\[
f(u+\varkappa\pi i) = \sum_{m}\alpha^{\varkappa(m-1)}\varphi_m(u)\WRight{\scriptsize \((\varkappa=0, 1, \Wcdots{3}, n-1)\)}
\]
\noindent und diese \(n\) Gleichungen ergeben die \(n\) Funktionen \(\varphi_m(u)\) in der Form:
\[
\varphi_m(u) = \frac{1}{n}\sum_{\varkappa=0}^{\varkappa=n-1}\alpha^{-\varkappa(m-1)}f(u+\varkappa\pi i)\WRight{\scriptsize \((m=1, 2, \Wcdots{3}, n)\)\,.}
\]

Indem man diese Zerlegung auf das Produkt
\[
f(nv_1,\ nv_2,\ \Wcdots{3},\ nv_p)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0586}{I}{4}\WHead{L}{4}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0586}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0586}{4}}%
\noindent successiv als Funktion von \(u=nv_1, nv_2, \Wcdots{3}, nv_p\) betrachtet, anwendet, zerlegt sich dasselbe in eine Summe von \(n^p\) Funktionen \(\varphi\), welche alle bei Änderung irgend einer der Größen \(nv_\nu\) um \(\pi i\) nur Faktoren annehmen, die \(n^{\mathrm{te}}\) Wurzeln der Einheit sind. Sei für eine dieser Funktionen:
\[
\varphi(nv_1, nv_2, \Wcdots{3}, nv_\nu+\pi i, \Wcdots{3}, nv_p) = e^{\frac{2\varepsilon_\nu i\pi}{n}}\varphi(nv_1, \Wcdots{3}, nv_\nu, \Wcdots{3}, nv_p),
\]
\noindent wo die \(\varepsilon_\nu\) die Werte \(0, 1, \Wcdots{3}, n-1\) vorstellen; und sei
\[
\varphi(nv_1, \Wcdots{3}, nv_p) = e^{2\sum\limits_{\nu=1}^{p}\varepsilon_\nu v_\nu}\psi(nv_1, \Wcdots{3}, nv_p),
\]
\noindent so ändert sich \(\psi(nv_1, \Wcdots{3}, nv_p)\) bei Änderung irgend eines der \(nv_\nu\) um \(\pi i\) nicht mehr, nimmt aber bei gleichzeitiger Änderung der \(nv_1, nv_2, \Wcdots{3}, nv_p\) bezüglich um
\[
na_{1,\mu},\ \ na_{2,\mu},\ \ \Wcdots{3},\ \ na_{p,\mu},
\]
\noindent da die \(\varphi\) sich hierbei wie das Produkt \(f\) selbst verhalten, den Faktor
\[
e^{-2nv_\mu-2\sum\limits_{m}b_\mu^{(m)}-2\sum\limits_{\nu}\varepsilon_\nu a_{\nu,\mu}-na_{\mu,\mu}}
\]
\noindent an. D. h. die Funktion \(\psi(nv_1, nv_2, \Wcdots{3}, nv_p)\) ist bis auf einen konstanten Faktor definiert als eine Funktion \(\vartheta\), gebildet mit den Argumenten
\[
nv_1+\sum_{m}b_1^{(m)}+\sum_{\nu}\varepsilon_\nu a_{\nu,1},\ \ \ \Wcdots{3},\ \ \ nv_p+\sum_{m}b_p^{(m)}+\sum_{\nu}\varepsilon_\nu a_{\nu,p},
\]
\noindent mit den Perioden \(\pi i\), und mit den Periodizitätsmoduln
\[
na_{1,\mu},\ \ na_{2,\mu},\ \ \Wcdots{3},\ \ na_{p,\mu}\WRight{\scriptsize \((\mu=1, 2, \Wcdots{3}, p)\)\,.}
\]
\noindent Die konstanten, noch zu bestimmenden Koeffizienten in dem Summenausdruck des Produkts durch die \(n^p\) \(\vartheta\)-Funktionen werden von den \(b^{(m)}\) abhängen.

Auf diesem Wege ergibt sich eine Menge von Relationen zwischen Thetareihen. Mit ihrer Hilfe beweist man für \(p=1\), daß der Quotient zweier Thetareihen eine elliptische Funktion ist, d. h. der betreffenden Differentialgleichung genügt, und so hat \textls{Jacobi} die Theorie der elliptischen Funktionen behandelt. Einen analogen Weg ging \textls{Göpel} für \(p=2\); außerdem gab er noch eine Tafel aller möglichen Thetarelationen bis zu einem gewissen Umfang hin. Für \(p=3\) würde das Verfahren ohne Hinzunahme algebraischer Prinzipien nicht zum Ziele führen.

\begin{center}
\RDest{hist-16545}\textbf{Übersicht über die Vorlesungen vom 13. November 1861 bis 24. Januar 1862.}
\end{center}

\textit{13.--27. Nov. 1861}\WMark{(\textsuperscript{3})}: Wiederholung aus dem Kolleg des Sommersemesters 1861 über Abelsche Funktionen (aus allgemeiner Funktionentheorie).

\textit{2.--11. Dez.:} Algebraisches (Art. 6--12 der Th. A. F.).%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0587}{I}{5}\WHead{R}{5}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0587}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0587}{5}}%
\textit{13.---20. Dez.:} Über die Thetafunktion (Art. 17---22 der Th. A. F.).

\textit{6. Jan. 1862:} Die ersten beiden Absätze von Art. 15 der Th. A. F., mit Anwendung auf die Argumente der Thetafunktion; Bestimmung der immer endlich bleibenden Normalintegrale, und deren Einführung in die Thetafunktion.

\textit{8.---13. Jan.:} Art. 23 der Th. A. F. (mit Art. 16 und 5).

\textit{15.---17. Jan.:} Art. 24 der Th. A. F. Zum Beweis des Satzes: „daß ein beliebig gegebenes Größensystem \((e_1, \Wcdots{3}, e_p)\) nur Einem Größensystem von der Form \(\left(\displaystyle\sum_1^p \alpha_1^{(\nu)}, \Wcdots{3}, \sum_1^p \alpha_p^{(\nu)}\right)\) kongruent gesetzt werden kann, oder aber unendlich vielen“, wird hier zuerst gezeigt, daß, wenn noch ein zweites kongruentes Größensystem \(\left(\displaystyle\sum_1^p \beta_1^{(\nu)}, \Wcdots{3}, \sum_1^p \beta_p^{(\nu)}\right)\) vorhanden ist, eine rationale Funktion \(\xi\) von \((s, z)\) existiert, welche in den \(p\) zu den Integralen \(\alpha^{(\nu)}\) gehörigen Punkten unendlich groß von der ersten Ordnung, in den \(p\) zu den \(\beta^{(\nu)}\) gehörigen Punkten unendlich klein von der ersten Ordnung wird. Dies geschieht durch Darstellung von \(\log\xi\) als Summe von Integralen dritter und erster Gattung. Hieraus wird dann der Satz über das identische Verschwinden von \(\vartheta(u_1 - e_1, \Wcdots{3})\) geschlossen.

Statt Art. 25 der Th. A. F. wird nur die Bemerkung gegeben:

„Die nicht immer endlich bleibenden Integrale algebraischer Funktionen lassen sich durch Thetafunktionen ausdrücken, und hieraus lassen sich Relationen zwischen den Integralen herleiten, die sonst schwierig zu finden sind. Hierin besteht der Nutzen dieser Ausdrücke.“

\textit{17.---22. Jan.:} Ausdrücke algebraischer Funktionen von \(z\) durch Quotienten zweier Produkte von gleichvielen Funktionen \(\vartheta(u_1 - e_1, \Wcdots{3})\), multipliziert mit Potenzen der Größen \(e^u\) (Art. 26 der Th. A. F.). \WMark{(\textsuperscript{4})}

\textit{24. Jan.:} Quotient zweier Thetafunktionen (der Quotient in Art. 27 der Th. A. F., soweit er als Funktion von \((s, z)\) betrachtet ist).

\begin{center}
\RDest{hist-16573}\textbf{Die \(\boldsymbol{2^{2p}}\) Thetareihen.}\WMark{(\textsuperscript{5})}
\end{center}

\textit{(24., 27. Jan. 1862:)}

Das im Zähler des Ausdrucks (Art. 27 der Th. A. F.)
\[
\frac{\vartheta\left(v_1 - g_1\pi i - \sum\limits_{\nu} h_\nu a_{1,\nu}, \Wcdots{3}\right)}{\vartheta(v_1, \Wcdots{3}, v_p)}\, e^{-2\sum\limits_{\nu} h_\nu v_\nu}
\]
\noindent vorkommende Produkt kann, wenn die \(h\) gebrochene Zahlen vorstellen, als allgemeine \(\vartheta\)-Reihe dargestellt werden, in der die Summationsindices nicht ganze, sondern gebrochene Zahlen durchlaufen.

Der Exponent des allgemeinen Gliedes des Zählers
\[
\left(\sum_1^p\right)^2 a_{\mu,\mu'} m_\mu m_{\mu'} + 2\sum_1^p\left(v_\mu - g_\mu\pi i - \sum_1^p h_\nu a_{\nu,\mu}\right) m_\mu - 2\sum_1^p h_\nu v_\nu
\]
\noindent geht nämlich durch Zufügung der Konstanten%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0588}{I}{6}\WHead{L}{6}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0588}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0588}{6}}%
\[
\left(\sum_1^p\right)^2 a_{\mu,\mu'} h_\mu h_{\mu'} + 2\sum_1^p g_\mu h_\mu \pi i
\]
\noindent über in
\[
\left(\sum_1^p\right)^2 a_{\mu,\mu'}(m_\mu - h_\mu)(m_{\mu'} - h_{\mu'}) + 2\sum_1^p (m_\mu - h_\mu)(v_\mu - g_\mu\pi i);
\]
\noindent daher
\begin{multline*}
e^{\left(\sum\limits_1^p\right)^2 a_{\mu,\mu'} h_\mu h_{\mu'} + 2\sum\limits_1^p g_\mu h_\mu \pi i - 2\sum\limits_1^p h_\nu v_\nu} \cdot \vartheta\left(v_1 - g_1\pi i - \sum_\nu h_\nu a_{1,\nu}, \Wcdots{3}\right) = \\
= \underset{m_1, m_2, \Wcdots{3}, m_p}{\left(\sum_{-\infty}^{+\infty}\right)^p} e^{\left(\sum\limits_1^p\right)^2 a_{\mu,\mu'}(m_\mu - h_\mu)(m_{\mu'} - h_{\mu'}) + 2\sum\limits_1^p (m_\mu - h_\mu)(v_\mu - g_\mu\pi i)} .
\end{multline*}

Diese Reihe bleibt ungeändert, wenn die \(h\) um ganze Zahlen geändert werden, und nimmt, von dem konstanten Faktor \(e^{2\sum g_\mu h_\mu \pi i}\) herrührend, den Faktor \(e^{2 h_\mu g'_\mu \pi i}\) an, wenn \(g_\mu\) um die ganze Zahl \(g'_\mu\) geändert wird.

Wir betrachten diese Reihen im einfachsten Fall, wo die \(g, h\) Vielfache von \(\frac{1}{2}\) sind, Reihen, welche bei der Darstellung von Quadratwurzeln aus rationalen Funktionen von \((s, z)\) gebraucht werden. Eine solche Reihe bleibt bis aufs Vorzeichen ungeändert, wenn auch die \(g_\mu\) um ganze Zahlen geändert werden. Setzt man daher \WMark{(\textsuperscript{6})}
\[
h_\mu = \frac{\varepsilon_\mu}{2}, \quad g_\mu = \frac{\varepsilon'_\mu}{2},
\]
\noindent so erhält man eine Reihe, welche, bis aufs Vorzeichen, dadurch charakterisiert ist, daß man für die \(\varepsilon_\mu, \varepsilon'_\mu\) nur die Zahlen 0 und 1 einsetzt, welchen sie mod. 2 kongruent sind.

Die Reihe selbst entsteht aus der ursprünglichen Thetareihe:
\[
\vartheta(u_1, \Wcdots{3}, u_p) = \underset{n_1, \Wcdots{3}, n_p}{\left(\sum\right)^p} e^{\left(\sum\right)^2 a_{\mu,\mu'} n_\mu n_{\mu'} + 2\sum n_\mu u_\mu},
\]
\noindent indem man
\[
n_\mu = m_\mu - \frac{\varepsilon_\mu}{2}, \quad u_\mu = v_\mu - \frac{\varepsilon'_\mu}{2}\pi i
\]
\noindent substituiert, also den Index \(n_\mu\) alle ganzen Zahlen oder halben ungeraden Zahlen durchlaufen läßt, je nachdem \(\varepsilon_\mu = 0\) oder 1 ist. Wir bezeichnen sie durch%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0589}{I}{7}\WHead{R}{7}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0589}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0589}{7}}%
\begin{multline*}
\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v) = \vartheta\left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)(v_1, v_2, \Wcdots{3}, v_p)\\
= \underset{m_1, \Wcdots{3}, m_p}{\left(\sum_{-\infty}^{+\infty}\right)^p} e^{\left(\sum\limits_1^p\right)^2 a_{\mu,\mu'}\left(m_\mu - \frac{\varepsilon_\mu}{1}\Sic{128}\right)\left(m_{\mu'} - \frac{\varepsilon_{\mu'}}{2}\right) + 2\sum\limits_1^p\left(m_\mu - \frac{\varepsilon_\mu}{2}\right)\left(v_\mu - \frac{\varepsilon'_\mu}{2}\pi i\right)},
\end{multline*}
\noindent nämlich als \textit{Thetareihe mit der Charakteristik} \(\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right) = \left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)\).

Die ursprüngliche Reihe hat also die Charakteristik \(\left(\begin{smallmatrix}0, 0, \Wcdots{3}, 0\\ 0, 0, \Wcdots{3}, 0\end{smallmatrix}\right)\).

Die Anzahl aller dieser Thetareihen beträgt \(2^{2p}\), da jedes der \(2p\) Elemente der Charakteristik die Werte 0 und 1 annehmen kann. Die ursprüngliche Thetareihe ist eine gerade Funktion. Um zu sehen, welche der übrigen gerade oder ungerade Funktionen sind, verwandle man zunächst in der obigen Reihe die \(m_\mu - \frac{\varepsilon_\mu}{2}\) bezw. in \(-m_\mu + \frac{\varepsilon_\mu}{2}\), wodurch der Wert der Reihe ungeändert bleibt; ersetzt man dann die \(v_\mu\) durch die \(-v_\mu\), so erhält man nach Multiplikation mit \(e^{\sum\varepsilon_\mu\varepsilon'_\mu\pi i}\) wieder die ursprüngliche Reihe; also
\begin{multline*}
(-1)^{\sum\limits_1^p\varepsilon_\mu\varepsilon'_\mu}\,\vartheta\left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)(-v_1, -v_2, \Wcdots{3}, -v_p)\\
= \vartheta\left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)(v_1, v_2, \Wcdots{3}, v_p),
\end{multline*}
\noindent d. h.: die Thetareihe ist eine gerade oder ungerade Funktion ihrer Argumente, je nachdem ihre Charakteristik \(\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right) = \left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', , \Wcdots{2}, \varepsilon'_p\end{smallmatrix}\right)\) „gerade“ oder „ungerade“, nämlich je nachdem
\[
\sum_\mu \varepsilon_\mu\varepsilon'_\mu \equiv 0, \quad \text{oder} \quad \equiv 1 \Wmod{2}.
\]
\noindent In letzterem Fall geht die Entwicklung nur nach ungeraden Potenzen der \(v\), in ersterem nur nach geraden Potenzen der \(v\). Die ungeraden Funktionen verschwinden für die Nullwerte der Argumente, die geraden im allgemeinen nicht, sondern nur bei speziellen Werten der \(a_{\mu,\mu'}\).

Um die Anzahl \(\alpha_p\) der geraden, und \(\beta_p\) der ungeraden Charakteristiken zu bestimmen, beachte man, daß man jene Charakteristiken aus den \(\alpha_{p-1}\) geraden und \(\beta_{p-1}\) ungeraden Charakteristiken, welche aus \(p - 1\) Gliedern \(\begin{smallmatrix}\varepsilon_\mu\\ \varepsilon'_\mu\end{smallmatrix}\) bestehen, durch Vorsetzen eines Gliedes einer der vier Arten%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0590}{I}{8}\WHead{L}{8}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0590}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0590}{8}}%
\[
\begin{matrix}
0 & 0 & 1 & 1\\
0, & 1, & 0, & 1
\end{matrix}
\]
\noindent hervorgehen lassen kann, wobei nur die letztere Zufügung den Charakter des Geraden oder Ungeraden ändert. So erhält man
\[
\begin{aligned}
\alpha_p &= 3\alpha_{p-1} + \beta_{p-1},\\
\beta_p &= 3\beta_{p-1} + \alpha_{p-1};
\end{aligned}
\]
\noindent hieraus, da \(\alpha_1 = 3\), \(\beta_1 = 1\):
\[
\begin{aligned}
\alpha_p + \beta_p &= 4(\alpha_{p-1} + \beta_{p-1}) = 2^{2p},\\
\alpha_p - \beta_p &= 2(\alpha_{p-1} +\Sic{129} \beta_{p-1}) = 2^p,
\end{aligned}
\]
\noindent und somit
\[
\alpha_p = 2^{p-1}(2^p + 1), \qquad \beta_p = 2^{p-1}(2^p - 1).
\]

\begin{center}
\RDest{hist-16680}\textbf{Die Abelschen Funktionen.}\WMark{(\textsuperscript{7})}
\end{center}

\textit{(27., 29., 31. Januar, 3. Februar:)}

Da
\begin{multline*}
\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v) = \vartheta\left(\begin{smallmatrix}\varepsilon_1, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \Wcdots{3}, \varepsilon_p{}'\end{smallmatrix}\right)(v_1, \Wcdots{3}, v_p)\\
= e^{\frac{1}{4}\left(\sum\right)^2 a_{\mu,\mu'}\varepsilon_\mu\varepsilon_{\mu'} + \frac{1}{2}\sum\varepsilon_\mu\varepsilon_\mu{}'\pi i - \sum\varepsilon_\nu v_\nu} \cdot \vartheta\left(v_1 - \frac{\varepsilon_1{}'}{2}\pi i - \sum\frac{\varepsilon_\nu}{2} a_{\nu,1}, \Wcdots{3}\right)
\end{multline*}
\noindent ist, so wird, sobald \(\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(0, 0, \Wcdots{3}, 0) = 0\), auch
\[
\vartheta\left(-\frac{\varepsilon_1{}'}{2}\pi i - \sum\frac{\varepsilon_\nu}{2} a_{\nu,1}, \Wcdots{3}\right) = 0. \tag*{(1)}
\]
\noindent Dies tritt für ungerade Charakteristiken \(\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)\) immer, und im allgemeinen nur für ungerade Charakteristiken, ein. Sind nun \(u_\mu\) und \(u_\mu{}'\) die Werte, welche das Integral erster Gattung \(u_\mu\) für zwei unbestimmte Wertsysteme \((s, z)\) und \((s_1, z_1)\) annimmt, \(\alpha_\mu^{(\nu)}\) der Wert von \(u_\mu\) für \((s, z) = (\sigma_\nu, \zeta_\nu)\), \(a_{\mu,\mu'}\) der Periodizitätsmodul der Funktion \(u_\mu\) an dem Schnitt \(b_{\mu'}\), so lassen sich, sobald die Gleichung (1) erfüllt ist, nach Art. 23 der Th. A. F. die \(p - 1\) Punkte \((\sigma_\nu, \zeta_\nu)\) so bestimmen, daß die Kongruenzen
\[
\left(\frac{\varepsilon_1{}'}{2}\pi i + \sum\frac{\varepsilon_\nu}{2} a_{\nu,1}, \Wcdots{3}, \frac{\varepsilon_p{}'}{2}\pi i + \sum\frac{\varepsilon_\nu}{2} a_{\nu,p}\right) \equiv \left(\sum_1^{p-1}\alpha_1^{(\nu)}, \Wcdots{3}, \sum_1^{p-1}\alpha_p^{(\nu)}\right) \tag*{(2)}
\]
\noindent nach den \(2p\) Modulsystemen der Funktionen \(u\) bestehen; daher verschwindet die Funktion
\[
\vartheta\left(\begin{smallmatrix}\varepsilon_1, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \Wcdots{3}, \varepsilon_p{}'\end{smallmatrix}\right)(u_1 - u_1{}', \Wcdots{3}, u_p - u_p{}'),
\]
\noindent als Funktion von \((s, z)\) betrachtet, wenn sie als solche nicht identisch verschwindet, für \((s, z) = (s_1, z_1)\) und für die \(p - 1\) Punkte \((\sigma_\nu, \zeta_\nu)\).%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0591}{I}{9}\WHead{R}{9}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0591}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0591}{9}}%
Aus den Gleichungen (2) folgt
\[ \left(2\sum_{1}^{p-1}\alpha_1^{(\nu)},\Wcdots{3},2\sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\equiv(0,\Wcdots{3},0). \tag*{(3)} \]
\noindent Die \(p-1\) Größenpaare \((\sigma_\nu,\zeta_\nu)\), jedes doppelt genommen, bilden also (Art.\,23 der Th. A. F.) \(2p-2\) durch eine Gleichung
\[ \varphi=c_1\varphi_1+c_2\varphi_2+\Wcdots{3}+c_p\varphi_p=0 \]
\noindent verknüpfte Wertepaare; d.\,h. man kann die \(p-1\) Konstanten \(c_1:c_2:\Wcdots{3}:c_p\) so bestimmen, daß die \(2p-2\) Nullpunkte des Ausdrucks \(c_1\varphi_1+\Wcdots{3}+c_p\varphi_p\) paarweise zusammenfallen, bez. in die \((\sigma_\nu,\zeta_\nu)\), die Funktion \(\varphi\) also für die \(p-1\) Wertsysteme \((\sigma_\nu,\zeta_\nu)\) unendlich klein von der zweiten Ordnung wird. Während die Anzahl der willkürlichen Konstanten in \(\varphi\) nur die Möglichkeit der algebraischen Aufgabe, die \(2p-2\) Nullpunkte einer Funktion \(\varphi\) paarweise zusammenfallen zu lassen, aufzeigt, können wir nun schließen, daß die Aufgabe im allgemeinen, den ungeraden Charakteristiken entsprechend, \(2^{p-1}(2^p-1)\) Lösungen zuläßt. Denn diese Aufgabe führt auch umgekehrt auf (3), also auf (2), und von da auf (1). Die Ausnahmefälle, in welchen mehr Lösungen existieren, schließen wir vorläufig aus.

Man bilde nun, unter Einführung einer zweiten ungeraden Charakteristik
\[ \binom{\eta}{\eta'}=\binom{\eta_1,\eta_2,\Wcdots{3},\eta_p}{{\eta_1}',{\eta_2}',\Wcdots{3},{\eta_p}'}, \]
\noindent den Quotienten
\[ r=\frac{\vartheta\binom{\varepsilon}{\varepsilon'}(u_1-{u_1}',\Wcdots{3},u_p-{u_p}')}{\vartheta\binom{\eta}{\eta'}(u_1-{u_1}',\Wcdots{3},u_p-{u_p}')}, \tag*{(4)} \]
\noindent so wird derselbe, als Funktion von \((s,z)\), da er an den Querschnitten nur die Faktoren \(\pm1\) annimmt, nämlich an \(a_\nu\) den Faktor \(e^{-(\varepsilon_\nu-\eta_\nu)\pi i}\), an \(b_\nu\) den Faktor \(e^{({\varepsilon_\nu}'-{\eta_\nu}')\pi i}\), nach Art. 27 der Th. A. F. die Quadratwurzel aus einer rationalen Funktion von \(s\) und \(z\). \(r\) wird ferner unendlich klein von der ersten Ordnung in den \(p-1\) Punkten \((\sigma_\nu,\zeta_\nu)\), in welchen der Zähler, als Funktion von \((s,z)\), außer in \((s_1,z_1)\), verschwindet, und in welchen eine Funktion \(\varphi\) je von der zweiten Ordnung unendlich klein wird; und \(r\) wird unendlich groß von der ersten Ordnung in den \(p-1\) Punkten \(({\sigma_\nu}',{\zeta_\nu}')\), in welchen der Nenner, als Funktion von \((s,z)\), außer in \((s_1,z_1)\), verschwindet, und in welchen ebenfalls eine Funktion \(\varphi\) je von der zweiten Ordnung unendlich klein wird. Bezeichnet man diese beiden Funktionen mit \(\varphi(s,z)\) und mit \(\psi(s,z)\), so wird also:%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0592}{I}{10}\WHead{L}{10}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0592}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0592}{10}}%
\[ r=B\cdot\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}, \]
\noindent wo \(B\) eine von \((s_1,z_1)\) abhängige Konstante ist.

Um diese Konstante weiter zu bestimmen, beachte man, daß durch Vertauschen von \((s,z)\) mit \((s_1,z_1)\) die beiden \(\vartheta\)-Funktionen nur ihr Vorzeichen, der Quotient \(r\) sich also gar nicht ändert. Daher wird
\[ r=A\cdot\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}\cdot\sqrt{\frac{\varphi(s_1,z_1)}{\psi(s_1,z_1)}}, \tag*{(4$'$)} \]
\noindent wo \(A\) von \((s,z)\) und \((s_1,z_1)\) unabhängig ist.

Der Quotient \(\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}\) ist, nach seinem Ausdrucke (4), eindeutig in \(T'\) und wird in je \(p-1\) Punkten von \(T\) unendlich klein, bezw. unendlich groß von der ersten Ordnung; bei Überschreiten der Querschnitte nimmt er die Faktoren \(\pm1\) an. Die Funktionen
\[ \sqrt{\varphi(s,z)}, \]
\noindent welchen die ungeraden \(\vartheta\)-Funktionen proportional sind, nennen wir \textit{Abelsche Funktionen}\WMark{*)}\PrintNote{N-0592-1}{10}{\WMark{*)}\, Führt man an Stelle von \(s\) und \(z\) andere Variable rational ein, so erhält eine Abelsche Funktion einen Faktor, der eine rationale Funktion von \(s\) und \(z\) ist; das Verhältnis zweier solcher Funktionen bleibt ungeändert.}.

Die Abelschen Funktionen sind durch (4), (4$'$) den ungeraden \(\vartheta\)-Funktionen in \(T'\) [aber in einer mit der Fläche \(T'\) sich ändernden Weise] einzeln eindeutig zugeordnet; und zwar auf doppelte Weise:

einmal [direkt], indem eine Abelsche Funktion \(\sqrt{\varphi(s,z)}\) existiert, die in denselben \(p-1\) Punkten verschwindet, in denen auch
\[ \vartheta\binom{\varepsilon}{\varepsilon'}(u_1-{u_1}',\Wcdots{3},u_p-{u_p}') \]
\noindent als Funktion von \((s,z)\), außer in \((s_1,z_1)\), verschwindet --- eine Eigenschaft, die mit dem Bestehen der Kongruenzen (2) gleichbedeutend ist. Dieser Abelschen Funktion \(\sqrt{\varphi(s,z)}\) schreiben wir daher ebenfalls die Charakteristik
\[ (\sqrt{\varphi})=\binom{\varepsilon_1,\Wcdots{3},\varepsilon_p}{{\varepsilon_1}',\Wcdots{3},{\varepsilon_p}'} \]
\noindent zu;

sodann [indirekt], indem der Quotient \textit{zweier} Abelschen Funktionen \(\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}\), welche zu den Charakteristiken \(\binom{\varepsilon}{\varepsilon'}\) und \(\binom{\eta}{\eta'}\) gehören, am Querschnitte \(a_\nu\) den Faktor \((-1)^{\varepsilon_\nu-\eta_\nu}\), an \(b_\nu\) den Faktor \((-1)^{{\varepsilon_\nu}'-{\eta_\nu}'}\) annimmt, wie der Quotient (4) aus den beiden entsprechenden \(\vartheta\)-Funktionen, und sich im übrigen in \(T'\) stetig ändert. Diese Eigenschaft%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0593}{I}{11}\WHead{R}{11}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0593}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0593}{11}}%
kann man auch, unter Einführung einzelner Buchstaben für die Charakteristiken, so ausdrücken, daß man, wenn
\begin{gather*}
(a)=\binom{\varepsilon_1,\Wcdots{3},\varepsilon_p}{{\varepsilon_1}',\Wcdots{3},{\varepsilon_p}'}=(\sqrt{\varphi})\\
(b)=\binom{\eta_1,\Wcdots{3},\eta_p}{{\eta_1}',\Wcdots{3},{\eta_p}'}=(\sqrt{\psi})
\end{gather*}
\noindent die Charakteristiken sind, zu denen nach der ersten Zuordnung bezw. \(\sqrt{\varphi}\) und \(\sqrt{\psi}\) gehören,
\[ (a+b)\equiv\binom{\varepsilon_1+\eta_1,\Wcdots{3},\varepsilon_p+\eta_p}{{\varepsilon_1}'+{\eta_1}',\Wcdots{3},{\varepsilon_p}'+{\eta_p}'}\equiv(a-b)\Wmod{2} \]
\noindent setzt, also
\[ (2a)\equiv\binom{0,\Wcdots{3},0}{0,\Wcdots{3},0},\qquad(2b)\equiv\binom{0,\Wcdots{3},0}{0,\Wcdots{3},0}, \]
\noindent und die Charakteristik \((a+b)\) der Funktion \(\sqrt{\frac{\varphi}{\psi}}\) zuschreibt, deren Faktorensystem an den Querschnitten \(a_\nu\) und \(b_\nu\) sich bestimmt durch
\[ (-1)^{\varepsilon_\nu+\eta_\nu},\quad\text{bezw.}\quad(-1)^{{\varepsilon_\nu}'+{\eta_\nu}'}\;. \]
\noindent Dieselbe Charakteristik hat dann auch \(\sqrt{\varphi\cdot\psi}=\psi\sqrt{\frac{\varphi}{\psi}}\), da \(\psi\) an den Querschnitten nur die Faktoren \(+1\) erhält. Bei \textit{einer} Abelschen Funktion kann man noch nicht von bestimmten Faktoren reden, die sie an den Querschnitten annimmt, da sie auch im Unendlichen verzweigt ist, jene Faktoren also vom Wege abhängen.

\begin{center}
\RDest{hist-16763}\textbf{Aufstellung der Ausdrücke der Abelschen Funktionen für die einfachsten Fälle.}
\end{center}

\begin{center}
\RDest{hist-16767}1. \textls{Hyperelliptische Funktion.}\WMark{(\textsuperscript{8})}
\end{center}

\textbf{\textit{(3. Februar:)}}

Es ist zweckmäßig, die Gleichung zwischen \(s\) und \(z\), \(F(s,z)=0\), durch Einführung rationaler Funktionen \(\sigma,\zeta\) von \((s,z)\) zuerst in eine einfache Form \(F_1(\sigma,\zeta)=0\) zu transformieren.

Was zunächst die Wahl von \(\zeta\) betrifft, so führen wir, wenn eine Funktion \(\zeta\) existiert, die nur für zwei Punkte vor\Sic{130} \(T\) unendlich von der ersten Ordnung wird, d. h. im Falle der \textit{hyperelliptischen Funktion}, diese ein.

Sei dann \(\sigma\) irgend eine andere rationale Funktion von \((s,z)\), welche nur nicht für solche zwei Punkte, in denen \(\zeta\) denselben Wert annimmt, ebenfalls denselben Wert erhält, also keine rationale Funktion von \(\zeta\) allein sei. Wenn \(\sigma\) in \(m\) Punkten von \(T\) unendlich von der ersten Ordnung wird, so wird die transformierte Gleichung von der Form%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0594}{I}{12}\WHead{L}{12}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0594}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0594}{12}}%
\[ F_1(\overset{2}{\sigma},\overset{m}{\zeta})=0, \]
\noindent die \(\varphi\) werden dann in \(\sigma\) vom 0\textsuperscript{ten}, in \(\zeta\) vom \((m-2)\)\textsuperscript{ten} Grad, also ganze Funktionen von \(\zeta\) allein, vom \((m-2)\)\textsuperscript{ten} Grade: \(\overset{m-2}{\varphi}(\zeta)\).

Da jede Funktion, die für \(p\) oder weniger Werte unendlich wird, gleich dem Quotienten zweier Funktionen \(\varphi\) wird, hier also rational in \(\zeta\), so wird man für \(\sigma\) niedrigstens eine Funktion wählen, die für \(p+1\) Werte unendlich von der ersten Ordnung wird, wobei die \(p+1\) Punkte beliebig gewählt werden können [nur nicht so, daß in \(p\) der \(p+1\) Punkte eine Funktion \(\varphi\) verschwindet]. Die Gleichung zwischen \(\sigma\) und \(\zeta\) wird dann von der Form \(F_1(\overset{2}{\sigma},\overset{p+1}{\zeta})=0\), und die \(\varphi\) werden Funktionen \(\overset{p-1}{\varphi}(\zeta)\).

Sei
\[ F_1(\sigma,\zeta)=a_0\sigma^2+2a_1\sigma+a_2=0, \]
\noindent wo die \(a\) ganze Funktionen \((p+1)\)\textsuperscript{ten} Grades von \(\zeta\) sind. Dann wird
\[ \frac{1}{2}\,\frac{\partial F_1}{\partial\sigma}=a_0\sigma+a_1=\sqrt{{a_1}^{2}-a_0a_2}, \]
\noindent und irgend ein endlich bleibendes Integral wird die Form haben:
\[ \int\frac{\overset{p-1}{\varphi}(\zeta)\,d\zeta}{2\sqrt{{a_1}^{2}-a_0a_2}}, \]
\noindent wo \(\sqrt{{a_1}^{2}-a_0a_2}\) die Quadratwurzel aus einem Ausdruck \((2p+2)\)\textsuperscript{ten} Grades in \(\zeta\) wird: ein „hyperelliptisches Integral“. Als Verzweigungspunkte der über der \(\zeta\)-Ebene ausgebreiteten Fläche \(T\) hat man, wenn \({a_1}^{2}-a_0a_2=0\) nur einfache Wurzeln hat, die \(w=2p+2\) Nullpunkte von \({a_1}^{2}-a_0a_2=0\); entsprechend der Formel \(w=2n+2(p-1)\) für \(n=2\). Zugleich sieht man, daß, wegen \(w=2m(n-1)-2r\), \(n=2,m=p+1\), auch \(r=0\) sein muß, wenn die endlichen Integrale wirklich zu einer \(\overline{2p+1}\)-fach zusammenhängenden Fläche gehören sollen. Andernfalls würde, wenn zwei Verzweigungspunkte sich aufhebend zusammenfielen, ein rationaler linearer Faktor aus der Quadratwurzel heraustreten, \(\overset{p-1}{\varphi}(\zeta)\) müßte denselben enthalten, und das \(p\) würde um eine Einheit erniedrigt.

Bei der Transformation auf die einfachste Form werden im hyperelliptischen Fall die Beziehungen zwischen den Abelschen Funktionen zwar einfach, aber die Symmetrie geht verloren; es soll daher zweckmäßigerweise dieser Fall erst später weiter behandelt werden. Wenn \(p=1\), so wählt man für \(\zeta\) und \(\sigma\) zwei beliebige verschiedene%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0595}{I}{13}\WHead{R}{13}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0595}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0595}{13}}%
Funktionen, die in je zwei Punkten unendlich von der ersten Ordnung werden; wenn \(p=2\), für \(\zeta\) den Quotienten aus den beiden allein existierenden Funktionen \(\varphi\), der in zwei Punkten \(\infty^1\) wird, für \(\sigma\) eine weitere Funktion, die in drei Punkten \(\infty^1\) wird. Wir wenden uns dem einfachsten Falle zu, in dem keine Funktion existiert, die in nur zwei Punkten unendlich wird, zu dem \textit{allgemeinen} Fall \(p=3\).

\begin{center}
\RDest{hist-16804}2. \textls{Allgemeiner Fall} \(p=3\).
\end{center}

{\small
\textit{5. Februar 1862:} Aufstellung der homogenen Gleichung \(\overset{2p-2}{F(x,y,z)}=0\) für den nicht-hyperelliptischen Fall \(p\geqq 3\) (s. Werke, „Zur Theorie der Abelschen Funktionen für den Fall \(p=3\)“, XXXI, S. 489---490; 1. Aufl. XXX, S. 458---459).

\textit{7.---26. Febr.:} Der allgemeine Fall \(p=3\). Von der homogenen Relation vierten Grades zwischen den Quadraten dreier Abelschen Funktionen \(\sqrt{\varphi}\) ausgehend, werden die 28 Abelschen Funktionen und eine Zuordnung derselben zu den 28 ungeraden Theta-Charakteristiken aufgestellt (s. Werke XXXI, S. 491---504; 1. Aufl. XXX, S. 459---472).

Hierbei sind nur folgende zwei Zusätze nachzutragen:\WMark{(\textsuperscript{9})}

\textls{Zusatz} zu Werke XXXI, S. 496, Formeln (16), (17) (1. Aufl. XXX, S. 464---465).

\textit{(17. Febr.:)}\par}

Wir wollen den umgekehrten Satz beweisen, daß, wenn zwischen den sechs Quadraten von Abelschen Funktionen eine Gleichung (16) existiert, dann \(\sqrt{pq}\), wo \(p, q\) auf S. 496 (1. Aufl. S. 464) je in doppelter Weise angeschrieben sind, ein zur Gruppe \(\sqrt{x\eta}\) gehöriges Produkt Abelscher Funktionen ist.

Indem man zuerst \(ax, by, cz, \frac{\xi}{a}, \frac{\eta}{b}, \frac{\zeta}{c}\) bezw. durch \(x, y, z, \xi, \eta, \zeta\) ersetzt, ändert sich die Relation
\[
\sqrt{x\xi}+\sqrt{y\eta}+\sqrt{z\zeta}=0 \tag*{(10)}
\]
\noindent nicht. Wir nehmen daher zu (10) statt (16) die Relation
\[
x+y+z+\xi+\eta+\zeta=0.
\]
\noindent Indem man den hieraus gewonnenen Wert von \(\zeta\) in (10), oder
\[
z\zeta=x\xi+y\eta+2\sqrt{x\xi y\eta},
\]
\noindent substituiert, erhält man
\[
(z+x+y)\,(z+\xi+\eta)=x\eta+y\xi-2\sqrt{x\xi y\eta}
\]
\noindent d.\,h.
\[
\pm\sqrt{(z+x+y)\,(z+\xi+\eta)}-\sqrt{x\eta}+\sqrt{y\xi}=0,
\]
\noindent was die Umkehrung aussagt. Diese einfache algebraische Bemerkung reicht zur Aufstellung aller Relationen zwischen den Abelschen Funktionen für \(p=3\) hin.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0596}{I}{14}\WHead{L}{14}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0596}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0596}{14}}%
{\small
\textls{Bemerkung} \WMark{(\textsuperscript{10})} zu Werke XXXI, S. 503, Z. 7 v. o. (1. Aufl. XXX, S. 471, Z. 16 v. o.).

\textit{(24. Febr.:)}\par}

Ebenso hat man für die Gruppe \((\sqrt{x\xi})=(p+q+r)\) formal noch die drei Zerlegungen:
\[
\begin{aligned}
&(n+e+f+p+q+r),\ (n+e+f);\\
&(n+e+g+p+q+r),\ (n+e+g);\\
&(n+f+g+p+q+r),\ (n+f+g),
\end{aligned}
\]
\noindent welche aber, da es nur 6 Zerlegungen der Gruppe gibt, mit drei der früheren übereinstimmen müssen. Daraus folgt, daß zwischen den eingeführten 7 Charakteristiken \(d, e, f, g, p, q, r\) eine lineare Relation bestehen muß; nämlich die Gruppe
\[
(d+e+f+g+p+q+r)
\]
\noindent ist die ausgeschlossene Gruppe
\[
\begin{pmatrix}0&0&0\\0&0&0\end{pmatrix}.
\]

Setzt man
\[
n+d',\ n+e',\ n+f',\ n+g'
\]
\noindent für \(d, e, f, g,\) wobei also \(d', e', f', g'\) Gruppencharakteristiken werden, so enthalten die Ausdrücke für die in (21) vorkommenden 22 Charakteristiken, sowie die der 6 Charakteristiken \((k_1), (k_2), \Wcdots{3}, (k_2'')\), alle die Charakteristik \((n)\) \textit{explicite}; daher fällt aus den Ausdrücken der durch Summierung \textit{irgend} zweier von ihnen gebildeten Gruppencharakteristiken dann das \((n)\) ganz heraus. Man kann sonach alle existierenden \(2^6-1=63\) Gruppencharakteristiken linear zusammensetzen aus den 6 Gruppencharakteristiken
\[
d', e', f', p, q, r
\]
\noindent in der Form
\[
\alpha_1d'+\alpha_2e'+\alpha_3f'+\alpha_4p+\alpha_5q+\alpha_6r,
\]
\noindent wo die \(\alpha_i\) die Werte 0 oder 1 haben, ohne alle zu gleicher Zeit 0 zu sein; und da solcher Kombinationen überhaupt nur 63 existieren, so sind die erhaltenen Kombinationen alle von einander verschieden. Solche 6 Gruppencharakteristiken \(d', e', f', p, q, r\) sind daher linear-unabhängig.

Hieraus ergibt sich weiter, daß man alle \(2^6\) Charakteristiken von Thetafunktionen erhält, wenn man \((n)\) selbst nimmt, und außerdem alle, welche aus den ebengenannten \(2^6-1\) Kombinationen von Gruppencharakteristiken durch Addition von \((n)\) entstehen.

Hat man so \((n)\) mit \(\alpha\) der Gruppencharakteristiken \(d', e', f', p, q, r\) verbunden, so ist, nach den in (21) und für die \((k)\) gegebenen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0597}{I}{15}\WHead{R}{15}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0597}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0597}{15}}%
Ausdrücken, eine solche Kombination eine \textit{ungerade} Charakteristik, wenn \(\alpha=1\) oder 2 ist, oder auch \(=5\) oder 6, welch letzteres aus dem ersteren auch daraus folgt, daß die Kombinationen zu 6 oder 5 vermöge der identischen Relation zwischen \(d', e', f', g', p, q, r\) bezw. in solche zu 1 oder 2 zwischen 6 anderen dieser Größen übergehen. Dies gibt die 28 ungeraden Charakteristiken. Für \(\alpha=0, 3, 4\) erhält man also die 36 \textit{geraden} Charakteristiken.

Dieser Satz ist sehr wichtig, um die Abelschen Funktionen in Gruppen anzuordnen; und sein Analogon gilt für beliebiges \(p\).

\begin{center}
\RDest{hist-16895}\textbf{Die quadratischen Relationen zwischen den \(\boldsymbol{p}\) Funktionen \(\boldsymbol{\varphi}\),}\\
\textbf{insbesondere für \(\boldsymbol{p=4}\).}\WMark{(\textsuperscript{11})}
\end{center}

{\small
\textit{(28. Febr.):}

Zuerst der in der zweiten Auflage zugesetzte Abschnitt XXXI, S. 490---491: über Funktionen, die für endliche Werte von \(\xi, \eta\) [\(\xi\) und \(\eta\) sind solche Quotienten von Funktionen \(\varphi\), die in denselben \(2p-2\) Punkten je \(\infty^1\) werden] endlich bleiben und für unendliche \(\xi, \eta\) unendlich in der zweiten Ordnung werden; für die Gleichung \(\overset{2p-2}{F(\xi, \eta)}=0\).

Dann folgende Fortsetzung:\par}

Diese Untersuchung läßt sich verallgemeinern. Eine Funktion, die für endliche Werte von \(\xi, \eta\) endlich bleibt und für unendliche \(\xi, \eta\) unendlich von der \(m^{\text{ten}}\) Ordnung wird, wird für \(2m\,(p-1)\) Wertepaare von \(\xi, \eta\) unendlich klein von der ersten Ordnung, und enthält daher (Th. A. F. Art. 5) für \(m>1\)
\[
(2m-1)\,(p-1)
\]
\noindent Konstanten \Wdots{3}

{\small
[Dies ist so zu ergänzen:

Sie ist daher in der Form
\[
\frac{f(\xi, \eta)}{\psi}
\]
\noindent darstellbar, wo \(f(\xi, \eta)\) eine ganze Funktion von der \((2p+m-6)^{\text{ten}}\) Dimension in \(\xi, \eta\) ist, die für die \(r=2\,(p-1)\,(p-3)\) Wertepaare \((\gamma, \delta)\), in denen allein die Funktion \((2p-6)^{\text{ter}}\) Dimension, \(\psi\) verschwindet, ebenfalls verschwindet. Denn jene Funktion muß, nachdem man (Th. A. F. Art. 8)
\[
\overset{2p+m-6}{f(\xi, \eta)}+\overset{m-4}{\varrho(\xi, \eta)}\cdot\overset{2p-2}{F(\xi, \eta)}
\]
\noindent für \(f(\xi, \eta)\) gesetzt und die \(\tfrac{1}{2}(m-3)\,(m-2)\) Koeffizienten von \(\varrho\) willkürlich angenommen hat, noch
\[
\tfrac{1}{2}(2p+m-5)\,(2p+m-4)-\tfrac{1}{2}(m-3)\,(m-2)-r=(2m-1)\,(p-1)
\]
\noindent willkürliche Konstanten enthalten.

Zu diesen Funktionen gehört jede ganze Funktion \(m^{\text{ten}}\) Grades von den \(p-1\) Variablen \(\dfrac{\varphi}{\psi}\); eine solche enthält \(\dfrac{p\,(p+1)\Wcdots{3}(p+m-1)}{1\cdot 2\Wcdots{3}m}\) Konstanten.\par}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0598}{I}{16}\WHead{L}{16}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0598}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0598}{16}}%
{\small
\noindent Da aber \(\dfrac{f}{\psi}\) nur \((2m-1)\,(p-1)\) Konstanten enthält, so müssen zwischen den \(p\) Funktionen \(\varphi\) [wenigstens]
\[
\frac{p\,(p+1)\Wcdots{3}(p+m-1)}{1\cdot 2\Wcdots{3}m}-(2m-1)\,(p-1)
\]
\noindent homogene Relationen \(m^{\text{ten}}\) Grades bestehen.]\,\WMark{(\textsuperscript{12})}\par}

Für \(p=2\) und 3 existieren keine Gleichungen zweiten Grades zwischen den \(\varphi\).

{\small
[Abgesehen von dem hyperelliptischen Fall bei \(p=3\).\,\WMark{(\textsuperscript{13})}]\par}

Für \(p=4\) findet im allgemeinen \textit{eine} homogene Gleichung zweiten Grades zwischen den vier Funktionen \(\varphi\) statt. Eine homogene Funktion zweiten Grades von 4 Größen läßt sich aber immer als Summe von höchstens 4 Quadraten linearer Kombinationen dieser Größen darstellen. Sei also
\[
y_1{}^2+y_2{}^2+y_3{}^2+y_4{}^2=0 \tag*{(A)}
\]
\noindent die eine existierende Gleichung zweiten Grades, wobei die \(y_i\) lineare Ausdrücke in den \(\varphi\) sind. Wir nehmen je zwei Quadrate zusammen:
\[
y_1+y_2i=z_1,\quad y_3+y_4i=z_2,\quad y_1-y_2i=z_3,\quad -y_3+y_4i=z_4,
\]
\noindent und haben
\[
z_1z_3=z_2z_4,
\]
\noindent wo auch die \(z_i\) lineare Ausdrücke in den den\Sic{131} \(\varphi\) sind.

Hieraus würde nur folgen, daß, wenn \(z_2=0\) ist, auch \(z_1\), oder \(z_3\), gleich 0 sein muß; und man kann nun, da die \(z_i\) je für \(2p-2=6\) Werte zu Null werden, verschiedene Annahmen machen.

a) Die allgemeine Verteilung der 6 Nullwerte von \(z_2\) ist die, daß für drei der Werte \(z_1\), für die drei übrigen \(z_3\) verschwindet. Dann werden
\begin{center}
\begin{tabular}{ccccccccc}
\(z_1\) & und & \(z_2\) & für & drei & Werte & gleichzeitig & zu & 0,\\
\(z_3\) & „ & \(z_2\) & „ & „ & „ & „ & „ & „,\\
\(z_1\) & „ & \(z_4\) & „ & „ & „ & „ & „ & „,\\
\(z_3\) & „ & \(z_4\) & „ & „ & „ & „ & „ & „.
\end{tabular}
\end{center}

Die beiden Funktionen
\[
s=\tfrac{z_2}{z_3}=\tfrac{z_1}{z_4},\qquad z=\tfrac{z_2}{z_1}=\tfrac{z_3}{z_4}
\]
\noindent werden also nur für je drei Werte unendlich von der ersten Ordnung, und die Gleichung zwischen \(s, z\) wird zu
\[
F(\overset{3}{s}, \overset{3}{z})=0,
\]
\noindent als einfachste Form der Gleichung unter den gegebenen Annahmen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0599}{I}{17}\WHead{R}{17}{der Integrale algebraischer Differentialien.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{2}}%
\Folio{N-0599}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0599}{17}}%
Die zugehörigen Funktionen \(\varphi\) werden zu
\[c_0sz+c_1s+c_2z+c_3.\]

\Wadd{Vermöge einer Transformation
\[sz:s:z:1=z_2:z_1:z_3:z_4\]
geht \(F(s,z)=0\) in eine homogene Relation dritter Dimension zwischen \(z_1\), \(z_2\), \(z_3\), \(z_4\) über, welche, nach Zufügung eines Ausdrucks der Form
\[(a_1z_1+a_2z_2+a_3z_3+a_4z_4)\,(z_1z_3-z_2z_4)\]
die allgemeinste ihrer Art ist. Die 9 Moduln ergeben sich, wenn man \(s\) durch eine lineare Funktion von \(s\), und \(z\) durch eine solche von \(z\), mit willkürlichen Konstanten, ersetzt.}

b) Es mögen von den sechs Nullwerten von \(z_2\) vier solche von \(z_1\) sein. Dann würden:
\begin{center}
\begin{tabular}{ccccccccc}
\(z_1\) & und & \(z_2\) & für & 4 & Werte & gleichzeitig & zu & 0,\\
\(z_3\) & „ & \(z_2\) & „ & 2 & „ & „ & „ & 0,\\
\(z_1\) & „ & \(z_4\) & „ & 2 & „ & „ & „ & 0,\\
\(z_3\) & „ & \(z_4\) & „ & 4 & „ & „ & „ & 0.
\end{tabular}
\end{center}
\noindent Die beiden obigen Funktionen \(s\) und \(z\) würden bezw. 4-mal, 2-mal unendlich von der ersten Ordnung, und die einfachste Gleichung würde
\[F(\overset{2}{s},\overset{4}{z})=0.\]

\Wadd{Diese Gleichung ist nun entweder:

\(\alpha\)) irreduktibel; dann gehört sie nicht mehr zu \(p=4\), sondern zum hyperelliptischen Falle von \(p=3\), wobei sich auch \(sz:s:z:1\) nicht mehr wie \(\varphi\)-Funktionen verhalten. Die Annahme (A), b) ist dann also unstatthaft. Oder:

\(\beta\)) reduktibel; \(F(\overset{2}{s},\overset{4}{z})\) wird ein vollständiges Quadrat einer Funktion \(\varPhi(\overset{1}{s},\overset{2}{z})\). Alsdann definieren die beiden Gleichungen
\[z_1z_3-z_2z_4=0,\qquad\varPhi=0\]
nicht mehr die algebraische Klasse; und letztere Gleichung läßt sich mittels ersterer unter Wegschaffen eines linearen Faktors \(z_4\) auf die Form
\[z_3(a_1z_1+a_2z_2+a_3z_3+a_4z_4)+z_4(a_5z_1+a_6z_4)=0\]
bringen, sodaß noch eine zweite quadratische Relation, und damit auch eine dritte, zwischen den vier Funktionen \(\varphi\) besteht: man hat den hyperelliptischen Fall \(p=4\).}

c) Wenn von sechs Nullwerten von \(z_2\) fünf solche von \(z_1\) wären, so würde für den sechsten \(z_3\) zu Null, und die Gleichung würde
\[F(\overset{1}{s},\overset{5}{z})=0\]
\Wadd{eine zu \(p=0\) gehörige Gleichung, so daß auch diese Annahme (A), c) unstatthaft ist}.

Man hat nun weiter den Fall zu untersuchen, daß die homogene Funktion zweiten Grades der vier Größen \(\varphi\) sich auf nur drei Quadrate reduziert:
\[y_1^2+y_2^2+y_3^2=0,\tag*{(B)}\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0600}{I}{18}\WHead{L}{18}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0600}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0600}{18}}%
{\small
\noindent[oder für
\[y_1+y_2i=z_1,\quad y_1-y_2i=z_3,\quad y_3i=z_2\]
die Relation
\[z_1z_3=z_2^2.\]
In diesem Falle gibt die Substition\Sic{132}
\[s=\frac{z_2}{z_3}=\frac{z_1}{z_2},\quad z=\frac{z_2}{z_1}=\frac{z_3}{z_2}\]
schon eine Relation \(sz-1=0\) zwischen \(s\) und \(z\); die algebraische Klasse kann aber nicht durch diese Relation zwischen \(s\) und \(z\) definiert werden, sondern man wird für die in der quadratischen Relation nicht vorkommende vierte der Funktionen \(\varphi\) eine neue Variable einführen, etwa mittels
\[\sigma=\frac{z_4}{z_2}\,.\]

Nach der Gleichung \(z_1z_3-z_2^2=0\) kann man nun zweierlei Annahmen machen:

a) In dreien der 6 Nullpunkte von \(z_2\) verschwindet \(z_1\) je in zweiter Ordnung. Dann verschwindet in den drei übrigen Nullpunkten von \(z_2\) die Funktion \(z_3\) je in zweiter Ordnung. In drei Punkten, für welche \(z=\frac{z_3}{z_2}\) einen gegebenen Wert (\(s\) also den reziproken Wert) annimmt, hat \(\sigma\) drei verschiedene Werte; für gegebenes \(\sigma+az\), bei beliebigem Wert von \(a\), nimmt \(z\) sechs Werte an. Daher wird die Gleichung zwischen \(\sigma\) und \(z\) von der Form
\[F(\overset{3}{\sigma},\overset{6}{z})=0,\]
worin aber auch die Gesamtdimension in \(\sigma\), \(z\) nur bis auf den Grad 6 ansteigen darf. Da ferner für die Verhältnisse der vier Funktionen \(\varphi\) wird:
\[z_1:z_2:z_3:z_4=s:1:z:\sigma=1:z:z^2:\sigma z,\]
\(\sigma\) also in der Gleichung \(F(\overset{3}{\sigma},\overset{6}{z})=0\) nur in der Verbindung \(\sigma z\) vorkommt, so ergibt sich für diese Gleichung die Form:
\[F(\sigma,z)\equiv\sigma^3z^3+\sigma^2z^2f(\overset{2}{z})+\sigma zf(\overset{4}{z})+f(\overset{6}{z})=0.\]
Unter Einführung der Größen \(z_i\) liefert diese Gleichung eine zu \(z_1z_3-z_2^2=0\) hinzutretende homogene Relation dritter Dimension zwischen \(z_1\), \(z_2\), \(z_3\), \(z_4\).

Dabei kann auch die Gleichung \(F(\overset{3}{\sigma},\overset{6}{z})=0\) nicht reduktibel sein, weil \(F\) andernfalls die dritte Potenz eines Ausdrucks \(\sigma z+\frac{1}{3}f(\overset{2}{z})\) werden müßte, eine Relation \(\sigma z+\frac{1}{3}f(\overset{2}{z})=0\), d. h. eine lineare Relation zwischen den \(\varphi\)-Funktionen \(z_i\) aber nicht existiert.

Die acht Moduln dieser algebraischen Klasse ergeben sich aus den 15 Konstanten von \(F=0\), indem man zunächst \(\sigma z\) durch \((a\sigma+bz+c)\,(z+d)\), mit beliebigen Konstanten \(a\), \(b\), \(c\), \(d\) ersetzt, dann auch \(z\) selbst durch eine beliebige gebrochene lineare Funktion von \(z\).

b) Von den sechs Nullpunkten \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\) von \(z_2\) wird in zweien, \(\alpha_1\), \(\alpha_2\), auch \(z_1\) zu \(0^2\), in zwei weiteren, \(\beta_1\), \(\beta_2\), auch \(z_3\) zu \(0^2\), in den beiden letzten, \(\gamma_1\), \(\gamma_2\), sowohl \(z_1\) als \(z_3\) zu \(0^1\).\par}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0601}{I}{19}\WHead{R}{19}{der Integrale algebraischer Differentialien.}\WSig{}{2*}}%
\Folio{N-0601}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0601}{19}}%
{\small
Die Funktion \(s=\frac{z_2}{z_3}=\frac{z_1}{z_2}\) nimmt dann irgend einen gegebenen Wert nur an zwei Stellen an. Man hat also wieder einen hyperelliptischen Fall. Hat nun \(\sigma=\frac{z_4}{z_2}\) an solchen zwei Stellen verschiedene Werte, ist also die Gleichung
\[F(\overset{2}{\sigma},\overset{6}{s})=0\]
irreduktibel, so könnte \(\sigma\) nicht der Quotient zweier zugehöriger Funktionen \(\varphi\) sein, entgegen der Voraussetzung. \(F(\sigma,s)\) muß daher ein vollständiges Quadrat sein; und \(\sigma\) nimmt für die zwei Punkte, in denen \(s\) einen gegebenen Wert annimmt, auch nur einen Wert an. Indem man \(z_4\) durch \(z_4+\lambda z_3\) ersetzt, kann man dann bewirken, daß \(\sigma\) in den beiden Punkten \(\alpha_1\), \(\alpha_2\) verschwindet. Dann nimmt für gegebenes \(\sigma+as\), bei beliebigem \(a\), s nur noch zwei verschiedene Werte an, und es wird \(F\) das Quadrat einer Funktion \(\varPhi(\overset{1}{\sigma},\overset{2}{s})\), wo
\[\varPhi(\overset{1}{\sigma},\overset{2}{s})\equiv\sigma\varPhi(\overset{1}{s})+\varPhi(\overset{2}{s})=0.\]
Dies gibt, in den \(z_i\) geschrieben, eine zweite homogene quadratische Relation:
\[z_4\varPhi(z_1\overset{1}{,}\ z_2)+\varPhi(z_1\overset{2}{,}\ z_2)=0,\]
welche, mit \(z_1z_3-z_2^2=0\) zusammengenommen, noch eine dritte solche bestimmt. Die drei Relationen bestimmen die algebraische Klasse nicht, stellen vielmehr im \(z_i\)-Raum nur eine, doppelt zu nehmende, Raumkurve dritter Ordnung dar. Man kommt so wieder auf den Fall (A), b), \(\beta\).\WMark{(\textsuperscript{14})}]\par}

Auf diese Weise läßt sich die Gleichung für \(p=4\) in allen Fällen auf die einfachste Form reduzieren. Das Verfahren ist auch auf \(p>4\) leicht ausdehnbar. Es läßt sich nämlich zeigen, daß sich aus
\[\tfrac{1}{2}(p-2)\,(p-3)\]
homogenen Funktionen zweiten Grades zwischen \(p\) Veränderlichen immer, und für \(p>4\) auf verschiedene Weisen, ein Aggregat kombinieren lasse, das gleich einer Summe von höchstens vier Quadraten linearer Ausdrücke der Veränderlichen ist. Man kann so z. B. die Kriterien erhalten, daß algebraische Funktionen auf hyperelliptische Integrale führen.

\begin{center}
\RDest{hist-17073}\textbf{Die linearen Relationen zwischen je \(p\), zur selben Gruppe gehörigen Produkten zweier Abelschen Funktionen.}
\end{center}

\textit{(28. Febr., 3., 4. März:)}

Wir gebrauchen für beliebiges \(p\) nun die Bezeichnung
\[x_1=\frac{\varphi_1}{\psi},\ \ x_2=\frac{\varphi_2}{\psi},\ \ \Wcdots{3},\ \ x_p=\frac{\varphi_p}{\psi},\]
wo \(x_1,x_2\) die Stelle der \(\xi,\eta\) von S. 15 vertreten, also eine Gleichung der Form \(F(\overset{2p-2}{x_1,x_2})=0\) existiert, und wo \(\psi\), in \(x_1,x_2\) ausgedrückt, die dortige \(\varphi\)-Funktion \(\psi\) von der \((2p-6)\)\textsuperscript{ten} Ordnung in Bezug auf die Variablen \(x_1,x_2\) vorstellt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0602}{I}{20}\WHead{L}{20}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0602}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0602}{20}}%
Wir betrachten ein Produkt aus zwei Abelschen Funktionen
\[\sigma=\sqrt{\xi\eta},\]
wo also \(\xi\) und \(\eta\) solche ganze lineare homogene Funktionen von \(x_1,x_2,\Wcdots{3},x_p\) sind, welche für je \(p-1\) Stellen von \(F=0\) unendlich klein von der zweiten Ordnung werden.

Verwandelt man die ursprüngliche Fläche \(T\) durch Querschnitte in die einfach zusammenhängende Fläche \(T'\), so wird die Funktion \(\sigma=\sqrt{\xi\eta}\), stetig durch \(T'\) fortgesetzt, allenthalben nur einen bestimmten Wert annehmen, nachdem das Vorzeichen von \(\sigma\) in \textit{einem} Punkte willkürlich festgesetzt ist. Denn \(\sigma\) wird, wo es unendlich klein oder unendlich groß wird, dies überall nur von der ersten Ordnung, ohne Verzweigung; man kann auch sagen: über jeden innerhalb \(T'\) verlaufenden geschlossenen Weg ausgedehnt, gibt das Integral \(\int d\log\sigma\) einen Wert \(2\pi i\cdot k\), wo \(k\) eine ganze Zahl ist. Diese Unendlichkeitstellen von \(\sigma\) sind die \(2p-2\) festen Stellen, in welchen \(x_1,\Wcdots{3},x_p\) zu gleicher Zeit je \(\infty^1\) werden.

In der Fläche \(T\) ist \(\sigma\) ebenfalls unverzweigt, aber zweiwertig. Beim Überschreiten eines Querschnittes von \(T'\) kann \(\sigma\) nur denselben oder den entgegengesetzten Wert annehmen; sodaß \(\sigma\) an dem Querschnittsystem von \(T'\) ein bestimmtes Faktorensystem \(\pm1\) besitzt. Dasselbe ist, wenn die Charakteristiken der beiden Abelschen Funktionen \((a)=\bigl(\sqrt{\xi}\bigr)\), \((b)=\bigl(\sqrt{\eta}\bigr)\) einzeln gegeben sind, nach Seite 11 aus der Gruppencharakteristik \((a+b)\) bestimmt. Wir nennen nun zwei Produkte \(\sigma=\sqrt{\xi\eta}\), \(\sigma'=\sqrt{\xi'\eta'}\) von je zwei Abelschen Funktionen \textit{zur selben Gruppe gehörig}, wenn sie an dem Querschnittsystem \textit{dasselbe} Faktorensystem annehmen. Unser Ziel ist zu beweisen:

(A) \textit{daß zwischen je \(p\) solchen Produkten von je zwei Abelschen Funktionen, die zu derselben Gruppe gehören, eine lineare homogene Relation stattfindet.}

\textls{Erster Beweis}. Da die Anzahl aller Abelschen Funktionen \(\sqrt{\xi}\) im allgemeinen gleich \(2^{p-1}(2^p-1)\) ist, so ist die Anzahl aller Produkte zu zwei, von einander verschiedenen:
\[\tfrac{1}{2}\cdot2^{p-1}(2^p-1)\cdot[2^{p-1}(2^p-1)-1]=2^{p-2}(2^{p-1}-1)\,(2^{2p}-1).\]

Überhaupt gibt es \(2^{2p}-1\) Faktorensysteme \(\pm1\) oder Gruppencharakteristiken; nimmt man nun an, daß zu jeder Gruppe gleichviel Produkte gehören --- eine Annahme, deren Richtigkeit wir später erkennen werden\WMark{(\textsuperscript{15})} ---, so folgt für die Anzahl der Produkte einer Gruppe:
\[2^{p-2}(2^{p-1}-1).\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0603}{I}{21}\WHead{R}{21}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0603}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0603}{21}}%
Ein solches Produkt sei \(\sqrt{\xi\eta}\). Wir wollen nun den allgemeinen Ausdruck einer Funktion \(\sigma'\) bilden, welche mit \(\sqrt{\xi\eta}\) zu derselben Gruppe gehört, also dasselbe Faktorensystem besitzt und zugleich in denselben \(2p-2\) Punkten zu \(\infty^1\) wird, wie \(\sqrt{\xi\eta}\).

Die Funktion \(\sigma'\cdot\sqrt{\xi\eta}\) wird dann an allen Querschnitten die Faktoren \(+1\) annehmen, also rational in den Variablen \(x_1, x_2\) sein. Da sie ferner nur für unendliche \(x_1, x_2\) unendlich, und zwar von der zweiten Ordnung, wird, so wird nach dem früheren (S. 15):
\[
\sigma'\cdot\sqrt{\xi\eta}=\frac{\overset{2p-4}{f(x_1, x_2)}}{\overset{2p-6}{\psi(x_1, x_2)}},
\]
\noindent wo \(f(x_1, x_2)\) noch \(3(p-1)\) willkürliche Konstanten linear und homogen enthält. Damit \(\sigma'\) endlich bleibt für \(\xi=0\) und \(\eta=0\), muß \(f(x_1, x_2)\) für die je \(p-1\) Nullpunkte von \(\sqrt{\xi}\) und \(\sqrt{\eta}\) verschwinden, was \(2(p-1)\) lineare Bedingungsgleichungen für die Konstanten von \(f(x_1, x_2)\) gibt. Es bleiben dann in \(f(x_1, x_2)\) noch \(p-1\) Konstanten willkürlich. \(\sigma'\) enthält somit \(p-1\) willkürliche Konstanten in linearer homogener Weise.

Daher läßt sich auch jedes zur Gruppe \(\sqrt{\xi\eta}\) gehörige Produkt zweier Abelscher Funktionen, als Funktion \(\sigma'\), durch \(p-1\) spezielle dieser Funktionen \(\sigma'\) linear und homogen ausdrücken; d. h. zwischen je \(p\) solcher zu einer Gruppe gehörigen Produkte existiert eine lineare homogene Gleichung mit konstanten Koeffizienten, von der Form:
\[
\sqrt{\xi_1\eta_1}+\sqrt{\xi_2\eta_2}+\Wcdots{3}+\sqrt{\xi_p\eta_p}=0,
\]
\noindent q. e. d.

Dieser Beweis kann aber insofern nicht als streng und allgemein angesehen werden, als er nur auf Konstantenzählung beruht, ohne daß die \(2(p-1)\) Bedingungsgleichungen, die zwischen den Koeffizienten bestehen, untersucht worden sind.\WMark{(\textsuperscript{16})}

\textls{Zweiter Beweis}. Der strenge Beweis des analogen Satzes:

(B) \textit{daß zwischen je \(p+1\) Quadraten von Abelschen Funktionen eine lineare homogene Relation stattfindet,}

\noindent beruht auf der Eigenschaft der Abelschen Funktionen, daß ihre Quadrate Funktionen \(\varphi\) sind, von denen Th. A. F. Art. 4 mittels des Dirichletschen Prinzips allgemein bewiesen war, daß es nur \(p\) linear unabhängige gibt. Einen analogen, auf den Periodizitätseigenschaften der Integrale über Abelsche Funktionen beruhenden Beweis des Satzes (A) wollen wir hier andeuten.

Seien \(\varphi_\mu(s, z)\), \(\varphi_\nu(s, z)\) zwei solche Funktionen \(\varphi\), die für je \(p-1\) Wertsysteme \((s, z)\) von \(F(s, z)=0\) unendlich klein von der zweiten Ordnung werden, so betrachten wir das Integral%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0604}{I}{22}\WHead{L}{22}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0604}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0604}{22}}%
\[
v=\int\frac{\sqrt{\varphi_\mu(s, z)\,\varphi_\nu(s, z)}\,dz}{\dfrac{\partial F}{\partial s}}.
\]
\noindent Dieser Ausdruck ist ein immer endlich bleibendes Integral, ist in der Fläche \(T'\) eindeutig und stetig, und zu beiden Seiten der Querschnitte ist

\noindent\Wadd{von der Gruppe, zu der \(\sqrt{\varphi_\mu\varphi_\nu}\) gehört, abhängig}

\noindent\hspace*{2.5em}\begin{tabular}{@{}l@{\quad}l@{}}
für einige Querschnitte & \(\alpha)\ v^+=v^-+\text{const.}\)\\
für die übrigen (\(\geqq 1\)) Querschnitte & \(\beta)\ v^+=-v^-+\text{const.}\)
\end{tabular}

So wie es für die endlichen Integrale \(w\), für welche an allen Querschnitten die Beziehung \(\alpha\)) gilt, geschehen, läßt sich nun ableiten, daß alle Funktionen \(v'\), welche in \(T'\) eindeutig und stetig sind und an den Querschnitten genau dieselben Beziehungen \(\alpha\)), \(\beta\)) haben, wie \(v\), von \(p-1\) willkürlichen Konstanten linear abhängen. Man braucht nur zu zeigen, daß der reelle Teil von \(v'\) durch die vorgeschriebenen Unstetigkeiten \(\alpha\)), \(\beta\)) hier völlig bestimmt\WMark{(\textsuperscript{17})} ist, und dann, daß jedes \(v'\) durch \(p-1\) unter ihnen linear ausdrückbar ist. Daraus folgt dann der Satz (A).\WMark{(\textsuperscript{18})}

Die in eine Relation
\[
\sqrt{\xi_1\eta_1}+\sqrt{\xi_2\eta_2}+\Wcdots{3}+\sqrt{\xi_p\eta_p}=0
\tag*{a)}
\]
\noindent eingehenden Ausdrücke \(\xi_i, \eta_i\) sind lineare Funktionen von \(x_1, x_2, \Wcdots{3}, x_p\). Man nehme nun \(p-2\) von einander unabhängige Relationen der Art a), so stellt dies zwischen den \(p\) Größen \(x_1, x_2, \Wcdots{3}, x_p\) \(p-2\) unabhängige Gleichungen vor. Eliminiert man also aus denselben die \(p-3\) Größen \(x_4, \Wcdots{3}, x_p\), so bleibt nur \textit{eine} homogene Gleichung zwischen den drei Veränderlichen \(x_1, x_2, x_3\) übrig, welche mit der ursprünglichen Gleichung \(\overset{2p-2}{F(x_1, x_2, x_3)}=0\) übereinstimmen muß. Die Gleichung \(F(x_1, x_2, x_3)\) ist also ersetzbar durch \(p-2\) Gleichungen der Form a); daher muß auch jede algebraische Gleichung \(F(s, z)=0\) für eine \(\overline{2p+1}\)-fach zusammenhängende algebraische Funktion \(s\) von \(z\) ersetzbar sein durch ein System von \(p-2\) Gleichungen zwischen \(p\) Veränderlichen. Da aus diesen auch alle algebraischen Relationen zwischen den Abelschen Funktionen folgen müssen, so muß aus jenen \(p-2\) Gleichungen auch algebraisch herzuleiten sein, daß zwischen je \(p\) zu einer Gruppe gehörigen Produkten eine Relation der Art a) besteht.

Somit sind die Konstanten in den \(p-2\) Relationen nicht unabhängig; sie müssen vielmehr eben derart bestimmt werden, daß aus den \(p-2\) Gleichungen der Form a) alle übrigen von derselben Form folgen. Man wird sich dabei der \textit{beiden} Sätze (A) und (B) bedienen;%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0605}{I}{23}\WHead{R}{23}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0605}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0605}{23}}%
und diese beiden Sätze müßten auch ausreichen, um alle Relationen zwischen Abelschen Funktionen zu finden, wenn man noch deren Beziehungen zu den Thetacharakteristiken und die Sätze über den Zusammenhang der Charakteristiken benutzte, um zu untersuchen, welche Produkte zu derselben Gruppe gehören.

Die Konstanten in den \(p-2\) Gleichungen müssen sich dabei so einrichten lassen, daß die Koeffizienten sämtlicher Quadrate von Abelschen Funktionen sich rational in \(3p-3\) Größen ausdrücken, den \(3p-3\) Moduln der Klasse; wie wir es für \(p=3\) durch die sechs Größen \(\alpha, \beta, \gamma, \alpha', \beta', \gamma'\) getan haben.

So hat man für \(p=4\) zwei Gleichungen zwischen je vier Produkten; und man wird diese so wählen, daß in den beiden Gleichungen dieselben acht Abelschen Funktionen vorkommen.\WMark{(\textsuperscript{19})}

\bigskip

\RDest{hist-17170}\textbf{Algebraische Ausdrücke von einfachen Thetaquotienten.}\WMark{(\textsuperscript{20})}

\textit{(4. März:)}

Um das Ziel: \textit{die Konstanten in den Ausdrücken aller Abelschen Funktionen durch die Thetafunktionen für die Nullwerte der Argumente zu bestimmen}, zu erreichen, ist es zweckmäßig, mehr zu benutzen, als bloß die Beziehung der Abelschen Funktionen zu den Thetaquotienten (S. 10), also bloß die Charakteristikentheorie; wir wollen vielmehr die Quotienten von Thetafunktionen, deren Argumente nicht, wie bei jenen Funktionen, nur von zwei Punkten von \(T'\) abhängen, sondern beliebige Werte haben, algebraisch ausdrücken. Wir geben die Rechnung allgemein für beliebiges \(p\), wenn sie sich auch nur für den Fall zu Ende führen läßt, daß man die \textit{Fundamentalgleichungen} zwischen den Abelschen Funktionen schon kennt, wie bei \(p=3\).

Zum Ausdruck des Quotienten zweier einfacher Thetafunktionen soll (Th. A. F. Art. 27) eine algebraische Funktion \(\sigma\) gebildet werden, welche an den Querschnitten von \(T'\) dieselben Faktoren annimmt, wie \(\sqrt{\xi\eta}\), wo \(\sqrt{\xi}\) und \(\sqrt{\eta}\) zwei Abelsche Funktionen sind, und welche für \(p\) Punkte von \(T'\) unendlich von der ersten Ordnung wird.

Unter den Bezeichnungen des vorigen Abschnittes bilde man zwei verschiedene Funktionen
\[
\frac{\overset{2p-4}{f(x_1, x_2)}}{\overset{2p-6}{\psi(x_1, x_2)}},\qquad
\frac{\overset{2p-4}{f_1(x_1, x_2)}}{\overset{2p-6}{\psi(x_1, x_2)}},
\]
\noindent die beide je \(3(p-1)\) willkürliche Konstanten enthalten und für je \(2(2p-2)\) Punkte unendlich klein von der ersten Ordnung werden. Je \(p-1\) dieser Konstanten sollen so bestimmt werden, daß \(f(x_1, x_2)\) für%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0606}{I}{24}\WHead{L}{24}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0606}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0606}{24}}%
die \(p-1\) Nullwerte von \(\sqrt{\xi}\), \(f_1(x_1, x_2)\) für die \(p-1\) Nullwerte von \(\sqrt{\eta}\) verschwindet, wonach \(f\) und \(f_1\) die Form erhalten:
\[
\left\{
\begin{aligned}
f(x_1, x_2)&=c_1\varPi_1+\;c_2\varPi_2+\Wcdots{3}+c_{2p-2}\varPi_{2p-2},\\
f_1(x_1, x_2)&=c_1{}'X_1+c_2{}'X_2+\Wcdots{3}+c'_{2p-2}X_{2p-2},
\end{aligned}
\right.
\tag*{(1)}
\]
\noindent wo die \(c\) und \(c'\) willkürliche Konstanten sind und die \(\varPi\), bezw. \(X\), voneinander unabhängige Funktionen vorstellen, die für die Nullwerte von \(\sqrt{\xi}\), bezw. \(\sqrt{\eta}\), verschwinden.

Die in \(T'\) eindeutige Funktion
\[
\sigma=\frac{\sqrt{\eta}\cdot f(x_1, x_2)}{\sqrt{\xi}\cdot f_1(x_1, x_2)}
\tag*{(2)}
\]
\noindent wird dann noch für \(3(p-1)\) Punkte zu \(0^1\), für \(3(p-1)\) Punkte zu \(\infty^1\), und verhält sich an den Querschnitten wie \(\sqrt{\xi\eta}\).

In \(\sigma\) bestimme man nun weiter die noch willkürlichen \(2(p-1)\) Konstanten von \(f_1\) so, daß \(f_1\) für \(p\) willkürlich gegebene Punkte \(\beta\) zu Null wird; \(f_1\) verschwindet dann in noch \(2p-3\) weiteren Punkten \(\alpha\), von denen noch \(p-3\) willkürlich sind. Die \(2(p-1)\) noch willkürlichen Konstanten von \(f\) bestimme man alsdann so, daß \(f\) für die \(2p-3\) Punkte \(\alpha\) ebenfalls verschwindet, wodurch die \(p\) letzten Nullpunkte \(\gamma\) von \(f\) mitbestimmt sind.

Alsdann läßt sich \(\sigma\) als Quotient zweier Thetafunktionen darstellen. Seien die Werte des Integrals \(u_\mu\) für die \(p\) Punkte \(\beta_\nu\) mit \(\beta_\mu^{(\nu)}\), für die \(p\) Punkte \(\gamma_\nu\) mit \(\gamma_\mu^{(\nu)}\) bezeichnet. Wir betrachten den Quotienten
\[
r=\dfrac{\vartheta\left(u_1-\sum\limits_{1}^{p}\gamma_1^{(\nu)}, \Wcdots{3}\right)}{\vartheta\left(u_1-\sum\limits_{1}^{p}\beta_1^{(\nu)}, \Wcdots{3}\right)}
\tag*{(3)}
\]
\noindent und führen in die in den Argumenten vorkommenden Summen die Werte der Integrale \(u_\mu\) in den übrigen Punkten, in denen \(f\) und \(f_1\) verschwinden, ein. Seien die Werte von \(u_\mu\) in den \(2p-3\) Punkten \(\alpha_\varkappa\), in welchen \(f(x_1, x_2)\) und \(f_1(x_1, x_2)\) gleichzeitig verschwinden, mit
\[
u_\mu^{(\varkappa)}, \WRight{\footnotesize\((\varkappa=1, 2, \Wcdots{3}, 2p-3)\)}
\]
\noindent bezeichnet; in den \(p-1\) Nullwerten von \(f(x_1, x_2)\) und \(\sqrt{\xi}\) mit
\[
\xi_\mu^{(\lambda)}, \WRight{\footnotesize\((\lambda=1, 2, \Wcdots{3}, p-1)\)}
\]
\noindent in den \(p-1\) Nullwerten von \(f_1(x_1, x_2)\) und \(\sqrt{\eta}\) mit
\[
\eta_\mu^{(\lambda)}. \WRight{\footnotesize\((\lambda=1, 2, \Wcdots{3}, p-1)\)}
\]
\noindent Wenn dann \(\sqrt{\xi}\) und \(\sqrt{\eta}\) bezüglich zu den Charakteristiken%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0607}{I}{25}\WHead{R}{25}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0607}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0607}{25}}%
\[
\left(\begin{smallmatrix}\xi_1, \xi_2, \Wcdots{3}, \xi_p\\ \xi_1', \xi_2', \Wcdots{3}, \xi_p'\end{smallmatrix}\right) = (a), \qquad
\left(\begin{smallmatrix}\eta_1, \eta_2, \Wcdots{3}, \eta_p\\ \eta_1', \eta_2', \Wcdots{3}, \eta_p'\end{smallmatrix}\right) = (b)
\]
gehören, so kann man setzen ((2), S. 8):
\begin{align*}
\left(\sum_{\lambda=1}^{p-1}\xi_1^{(\lambda)}, \Wcdots{3}\right) &\equiv \left(\frac{\xi_1'}{2}\pi i + \sum_1^p \frac{\xi_\nu}{2}a_{\nu,1}, \Wcdots{3}\right) \equiv ((a)_1, \Wcdots{3}),\\
\left(\sum_{\lambda=1}^{p-1}\eta_1^{(\lambda)}, \Wcdots{3}\right) &\equiv \left(\frac{\eta_1'}{2}\pi i + \sum_1^p \frac{\eta_\nu}{2}a_{\nu,1}, \Wcdots{3}\right) \equiv ((b)_1, \Wcdots{3}),
\end{align*}
und hat also, nach dem Abelschen Theorem:
\begin{gather*}
\sum_{\nu=1}^{p}\gamma_\mu^{(\nu)} + \sum_{\varkappa=1}^{2p-3}u_\mu^{(\varkappa)} + (a)_\mu \equiv 0,\\
\sum_{\nu=1}^{p}\beta_\mu^{(\nu)} + \sum_{\varkappa=1}^{2p-3}u_\mu^{(\varkappa)} + (b)_\mu \equiv 0;
\end{gather*}
denn der erstere Ausdruck, der sich auf die \(4(p-1)\) Punkte bezieht, in denen \(\frac{f(x_1, x_2)}{\psi(x_1, x_2)}\) zu Null wird, ist kongruent der Summe, ausgedehnt über die \(2(p-1)\) je doppelt zu rechnenden Wertesysteme, in denen \(x_1\) und \(x_2\) zugleich zu \(\infty^1\) werden und die durch eine Funktion \(\varphi\) verknüpft sind (Th. A. F. Art. 23); während sich der zweite Ausdruck ebenso auf die \(4(p-1)\) Nullpunkte von \(\frac{f_1}{\psi}\) bezieht.

Hiernach wird
\[
r = \frac{\vartheta\left(u_1 + \sum\limits_1^{2p-3}u_1^{(\varkappa)} + (a)_1, \Wcdots{3}\right)}{\vartheta\left(u_1 + \sum\limits_1^{2p-3}u_1^{(\varkappa)} + (b)_1, \Wcdots{3}\right)}. \tag*{(4)}
\]

Um den algebraischen Ausdruck für \(\sigma\) zu bilden, setze man auch in (1) die Koordinaten der \(2p-3\) gleichzeitigen Nullpunkte \(\alpha_1, \alpha_2, \Wcdots{3}\), \(\alpha_{2p-3}\) von \(f(x_1, x_2)\) und \(f_1(x_1, x_2)\) ein und bestimme hieraus die Verhältnisse der \(c\) und der \(c'\). Seien die Werte bez. von \(\varPi_i\) und \(X_i\) in \(\alpha_\varkappa\) bezeichnet mit
\[
\varPi_i^{(\varkappa)}, \quad X_i^{(\varkappa)},
\]
so wird, bis auf einen konstanten Faktor,
\[
f = \sum \pm \varPi_1\varPi_2^{(1)}\Wcdots{3}\varPi_{2p-2}^{(2p-3)}, \quad f_1 = \sum \pm X_1X_2^{(1)}\Wcdots{3}X_{2p-2}^{(2p-3)},
\]
und somit (nach Th. A. F. Art. 27):%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0608}{I}{26}\WHead{L}{26}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0608}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0608}{26}}%
\begin{align*}
&B\cdot\sqrt{\frac{\eta}{\xi}}\cdot\frac{\sum\pm\varPi_1\varPi_2^{(1)}\Wcdots{3}\varPi_{2p-2}^{(2p-3)}}{\sum\pm X_1X_2^{(2)}\Sic{133}\Wcdots{3}X_{2p-2}^{(2p-3)}}\\
&=\frac{\vartheta\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}+(a)_1, \Wcdots{3}\right)}{\vartheta\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}+(b)_1, \Wcdots{3}\right)}\,e^{\sum\limits_1^p(\xi_\mu-\eta_\mu)\left(u_\mu+\sum\limits_1^{2p-3}u_\mu^{(\varkappa)}\right)}\\
&=C\cdot\frac{\vartheta(a)\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}, \Wcdots{3}\right)}{\vartheta(b)\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}, \Wcdots{3}\right)}.
\end{align*}
Die hier eintretenden Konstanten \(B\), \(C\) sind von dem Wertsystem \((x_1, x_2)\), das in \(\varPi_1\) und \(X_1\) und in den Grenzen der \(u_1, u_2, \Wcdots{3}, u_p\) vorkommt, unabhängig. Zugleich ist der Determinantenquotient der linken und der Thetaquotient der rechten Seite symmetrisch in den Wertsystemen, die sich auf die \(2p-2\) Punkte \((x_1, x_2)\), \(\alpha_1, \alpha_2, \Wcdots{3}, \alpha_{2p-3}\) beziehen. Ersetzt man daher den Punkt \((x_1, x_2)\) durch den beliebigen Punkt \(\alpha_0\), das zugehörige Integral \(u_\mu\) durch \(u_\mu^{(0)}\), so kann man schreiben:
\[
\frac{\vartheta(a)\left(\sum\limits_{i=0}^{2p-3}u_1^{(i)}, \Wcdots{3}\right)}{\vartheta(b)\left(\sum\limits_{i=0}^{2p-3}u_1^{(i)}, \Wcdots{3}\right)} = A\cdot\sqrt{\frac{\eta^{(0)}\eta^{(1)}\Wcdots{3}\eta^{(2p-3)}}{\xi^{(0)}\xi^{(1)}\Wcdots{3}\xi^{(2p-3)}}}\cdot\frac{\sum\pm\varPi_1^{(0)}\varPi_2^{(1)}\Wcdots{3}\varPi_{2p-2}^{(2p-3)}}{\sum\pm X_1^{(0)}X_2^{(1)}\Wcdots{3}X_{2p-2}^{(2p-3)}}, \tag*{(5)}
\]
wo \(\sqrt{\xi^{(i)}}\), \(\sqrt{\eta^{(i)}}\) die Werte bezüglich von \(\sqrt{\xi}\), \(\sqrt{\eta}\) im Punkte \(\alpha_i\) sind, und wo nun der Faktor \(A\) unabhängig wird von sämtlichen \(2p-2\) Punkten \(\alpha_i\), für deren Wertsysteme die in den Argumenten der Thetafunktionen vorkommenden Integralsummen gebildet sind.

Um die Konstante \(A\) zu bestimmen, beachte man, daß Argumente von Thetafunktionen, welche aus Summen über \(2p-2\) Integrale mit beliebigen Grenzen bestehen, ganz allgemeine sind. Spezialisiert man diese Argumente, indem man \(p-1\) der Grenzen, \(\alpha_{p-1}, \Wcdots{3}, \alpha_{2p-3}\), in die Nullpunkte einer Abelschen Funktion von der Charakteristik \((c)\) legt, so kommt in der Formel (5) links ein Ausdruck der Form
\[
\frac{\vartheta(a+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}{\vartheta(b+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)} \tag*{(6)}
\]
zu stehen, wo nun die von nur \(p-1\) Punkten abhängenden Argumente nicht mehr willkürliche Werte haben. Man sieht überhaupt, daß solche%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0609}{I}{27}\WHead{R}{27}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0609}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0609}{27}}%
Quotienten nur dann einen einfachen algebraischen Ausdruck erhalten können, wenn die Anzahl der Integrale in den Integralsummen der Argumente ein Vielfaches von \(p-1\) ist; denn nach der Art, wie die unteren Grenzen in Art. 22, 23 der Th. A. F. bestimmt waren, wird die Summe der Integrale, ausgedehnt über \(2(p-1)\) durch eine \(\varphi\) verknüpfte Punkte, kongruent Null.

Die Bestimmung der Konstanten \(A\) läßt sich nun weiter ähnlich vereinfachen, wie es von \textls{Jacobi} in den Fundamenta (Art. 36) für die elliptischen Funktionen geschehen ist. Bei geeigneter Wahl von \((c)\) ist es möglich, in (5) eine zweite Substitution zu machen, derart daß der \textit{inverse} Ausdruck des obigen (6) resultiert. Das Produkt der beiden Ausdrücke liefert dann \(A^2\), ausgedrückt durch die Klassenmoduln.\WMark{(\textsuperscript{21})}

\Wadd{Sei nämlich die Charakteristik \((c)\) in der Gruppe \((a+b)\) enthalten, d. h. \((a+b+c)\), wie \((c)\), eine ungerade Charakteristik; so setze man auch für die \(p-1\) Punkte \(\alpha_{p-1}, \Wcdots{3}, \alpha_{2p-3}\) die \(p-1\) Nullpunkte der zur Charakteristik \((a+b+c)\) gehörigen Abelschen Funktion. Die linke Seite der ursprünglichen Formel nimmt dann die verlangte Form an:
\[
\frac{\vartheta(b+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}{\vartheta(a+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}. \tag*{(7)}
\]

Man findet hieraus, außer \(A^2\), auch die Quotienten der geraden Thetafunktionen, für die Nullwerte der Argumente, ausgedrückt durch die Klassenmoduln, indem man in (6) für die Punkte \(\alpha_0, \Wcdots{3}, \alpha_{p-2}\) die \(p-1\) Nullpunkte einer Abelschen Funktion von solcher Charakteristik \((d)\) setzt, daß die beiden Charakteristiken \((a+c+d)\), \((b+c+d)\) gerade werden.}

Geht man insbesondere für \(p=3\) von der früheren Gleichungsform (Werke, XXXI, S. 492; 1. Aufl. XXX, S. 460)
\[
F\equiv\varPhi^2 - xyzt = 0 \tag*{(8)}
\]
aus, wo \(\varPhi\) eine beliebige homogene Funktion zweiten Grades von \(x\), \(y\), \(z\) ist, und nimmt \(\sqrt{x}\) und \(\sqrt{y}\), mit den Charakteristiken \((a)\), \((b)\), für die beiden in der Formel (5) vorkommenden Abelschen Funktionen \(\sqrt{\xi}\) und \(\sqrt{\eta}\), so soll für das in (2) vorkommende \(f(x_1, x_2)\) ein homogener Ausdruck zweiten Grades in \(x\), \(y\), \(z\) gesetzt werden, der für \(x=0\), \(\varPhi(x, y, z)=0\) verschwindet, also
\[
f\equiv c_1\varPhi + c_2x^2 + c_3xy + c_4xz,
\]
und analog
\[
f_1\equiv c_1'\varPhi + c_2'y^2 + c_3'yx + c_4'yz;
\]
wonach, wenn die Werte von \(\varPhi(x, y, z)\), \(x, y, z\) in den vier beliebigen Punkten \(\alpha_i\) bezw. mit \(\varPhi^{(i)}\), \(x_i\), \(y_i\), \(z_i\) bezeichnet werden:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0610}{I}{28}\WHead{L}{28}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0610}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0610}{28}}%
\[
\frac{\vartheta(a)\left(\sum\limits_{i=0}^{3}u_1^{(i)}, \Wcdots{3}\right)}{\vartheta(b)\left(\sum\limits_{i=0}^{3}u_1^{(i)}, \Wcdots{3}\right)} = A\sqrt{\frac{y_0y_1y_2y_3}{x_0x_1x_2x_3}}\cdot\frac{\left|\begin{array}{cccc}\varPhi^{(0)} & x_0^{2} & x_0y_0 & x_0z_0\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \varPhi^{(3)} & x_3^{2} & x_3y_3 & x_3z_3\end{array}\right|}{\left|\begin{array}{cccc}\varPhi^{(0)} & y_0^{2} & y_0x_0 & y_0z_0\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \varPhi^{(3)} & y_3^{2} & y_3x_3 & y_3z_3\end{array}\right|}. \tag*{(9)}
\]

Hier kann man nun für \((c) = \left(\begin{smallmatrix}\varepsilon^{(c)}\\ \varepsilon'^{(c)}\end{smallmatrix}\right)\) einmal die Charakteristik von \(\sqrt{z}\) wählen, \(\alpha_2\), \(\alpha_3\) als die Verschwindungspunkte von \(\sqrt{z}\); dann wird
\[
\varPhi^{(2)} = 0, \quad \varPhi^{(3)} = 0, \quad z_2 = 0, \quad z_3 = 0;
\]
der Zähler des Determinantenquotienten zu
\[
x_2x_3(x_2y_3 - x_3y_2)\;(\varPhi^{(0)}\cdot x_1z_1 - \varPhi^{(1)}\cdot x_0z_0),
\]
der Nenner zu
\[
-y_2y_3(x_2y_3 - x_3y_2)\;(\varPhi^{(0)}\cdot y_1z_1 - \varPhi^{(1)}\cdot y_0z_0).
\]
Daher:
\[
\frac{\vartheta(a)(u_1^{(0)} + u_1^{(1)} - (c)_1, \Wcdots{3})}{\vartheta(b)(u_1^{(0)} + u_1^{(1)} - (c)_1, \Wcdots{3})} = -A\sqrt{\frac{y_0y_1}{x_0x_1}}\cdot\sqrt{\frac{x_2x_3}{y_2y_3}}\cdot\frac{\varPhi^{(0)}\cdot x_1z_1 - \varPhi^{(1)}\cdot x_0z_0}{\varPhi^{(0)}\cdot y_1z_1 - \varPhi^{(1)}\cdot y_0z_0}. \tag*{(10)}
\]

[Da
\begin{gather*}
\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v_1 - (c)_1, \Wcdots{3})\\
= e^{-\frac14\left(\sum\right)^2 a_{\mu,\mu'}\Sic{134} - \frac12\sum\varepsilon_\mu^{(c)}\left(\varepsilon_\mu' + \varepsilon_\mu'^{(c)}\right)\pi i + \sum\varepsilon_\nu^{(c)}v_\nu}\cdot\vartheta\left(\begin{smallmatrix}\varepsilon+\varepsilon^{(c)}\\ \varepsilon'+\varepsilon'^{(c)}\end{smallmatrix}\right)(v_1, \Wcdots{3}),
\end{gather*}
so wird die linke Seite zu
\[
e^{-\frac12\pi i\sum\varepsilon_\mu^{(c)}\varepsilon_\mu'^{(a-b)}}\cdot\frac{\vartheta(a+c)\,(u_1^{(0)} + u_1^{(1)}, \Wcdots{3})}{\vartheta(b+c)\,(u_1^{(0)} + u_1^{(1)}, \Wcdots{3})}. \tag*{(10$'$)}
\]
Man wird zweitens, wenn \((c)\) zu \(\sqrt{z}\) gehörte, in (9) für \(\alpha_2\), \(\alpha_3\) die Nullpunkte \(\alpha^{(2)}\), \(\alpha^{(3)}\) von \(\sqrt{t}\), mit der Charakteristik
\[
(a+b+c) = \left(\begin{smallmatrix}\varepsilon^{(a+b+c)}\\ \varepsilon'^{(a+b+c)}\end{smallmatrix}\right)
\]
wählen, und hat dann, wenn
\[
t = lx + my + nz,
\]
wo \(l\), \(m\), \(n\) von den Klassenmoduln abhängen:
\begin{gather*}
\varPhi^{(2)} = 0, \quad \varPhi^{(3)} = 0, \quad t_2 = lx^{(2)} + my^{(2)} + nz^{(2)} = 0,\\
t_3 = lx^{(3)} + my^{(3)} + nz^{(3)} = 0.
\end{gather*}
Somit wird der Zähler des Determinantenquotienten von (9) zu%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0611}{I}{29}\WHead{R}{29}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0611}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0611}{29}}%
\[
\frac{1}{n}\,x^{(2)}x^{(3)}\,(x^{(2)}y^{(3)}-x^{(3)}y^{(2)})\;\;(\varPhi^{(0)}\cdot x_1t_1-\varPhi^{(1)}\cdot x_0t_0),
\]
der Nenner zu
\[
-\frac{1}{n}\,y^{(2)}y^{(3)}\,(x^{(2)}y^{(3)}-x^{(3)}y^{(2)})\;\;(\varPhi^{(0)}\cdot y_1t_1-\varPhi^{(1)}\cdot y_0t_0);
\]
daher
\[
\begin{gathered}
\frac{\vartheta(a)\,(u_1^{(0)}+u_1^{(1)}-(a+b+c)_1,\Wcdots{3})}{\vartheta(b)\,(u_1^{(0)}+u_1^{(1)}-(a+b+c)_1,\Wcdots{3})}\\
=-A\sqrt{\frac{y_0y_1}{x_0x_1}}\sqrt{\frac{x^{(2)}x^{(3)}}{y^{(2)}y^{(3)}}}\cdot\frac{\varPhi^{(0)}\cdot x_1t_1-\varPhi^{(1)}\cdot x_0t_0}{\varPhi^{(0)}\cdot y_1t_1-\varPhi^{(1)}\cdot y_0t_0}.
\end{gathered}
\tag*{(11)}
\]

Da
\[
\vartheta(2a+b)\,(v)=e^{\pi i\sum\varepsilon_\mu^{(b)}\varepsilon_\mu^{\prime\,(a)}}\cdot\vartheta(b)\,(v),
\]
so wird die linke Seite zu
\[
e^{\frac{1}{2}\pi i\sum\left(\varepsilon_\mu^{(b+c-a)}\varepsilon_\mu^{\prime\,(a)}-\varepsilon_\mu^{(a+c-b)}\varepsilon_\mu^{\prime\,(b)}\right)}\cdot\frac{\vartheta(b+c)\,(u_1^{(0)}+u_1^{(1)},\Wcdots{3})}{\vartheta(a+c)\,(u_1^{(0)}+u_1^{(1)},\Wcdots{3})}.
\tag*{(11\('\))}
\]
Multipliziert man die beiden Formeln (10\('\)), (11\('\)) miteinander und beachtet, daß
\[
\frac{\varPhi}{xz}=\frac{yt}{\varPhi},\quad\frac{\varPhi}{yz}=\frac{xt}{\varPhi},
\]
so ergibt sich
\[
A^2=e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(a-b)}\varepsilon_\mu^{\prime\,(a+b)}}\cdot\sqrt{\frac{y_2y_3y^{(2)}y^{(3)}}{x_2x_3x^{(2)}x^{(3)}}}.
\tag*{(12)}
\]

Benutzt man noch die Gleichungen:
\begin{gather*}
h_1\sqrt{xy}+h_2\sqrt{zt}+h_3\sqrt{pq}=0,\\
\varPhi=\frac{h_3{}^2pq-h_1{}^2xy-h_2{}^2zt}{2h_1h_2},\\
p=l_1x+m_1y+n_1z,\quad q=l_2x+m_2y+n_2z,
\end{gather*}
so wird für \(z=0\), \(\varPhi=0\):
\begin{gather*}
h_3{}^2p_2q_2-h_1{}^2x_2y_2=0,\ \ h_3{}^2p_3q_3-h_1{}^2x_3y_3=0,\ \ x_3y_3p_2q_2-x_2y_2p_3q_3=0,\\
p_2=l_1x_2+m_1y_2,\ \ q_2=l_2x_2+m_2y_2,\quad p_3=l_1x_3+m_1y_3,\ \ q_3=l_2x_3+m_2y_3,
\end{gather*}
woraus
\[
\frac{y_2}{x_2}\cdot\frac{y_3}{x_3}=\frac{l_1}{m_1}\cdot\frac{l_2}{m_2};
\]
und ebenso für \(t=0\), \(\varPhi=0\):
\[
\frac{y^{(2)}y^{(3)}}{x^{(2)}x^{(3)}}=\frac{(l_1n-ln_1)\,(l_2n-ln_2)}{(m_1n-mn_1)\,(m_2n-mn_2)}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0612}{I}{30}\WHead{L}{30}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0612}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0612}{30}}%
Daher, in Funktion der Klassenmoduln:
\[
A^2=e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(a-b)}\cdot\varepsilon_\mu^{\prime\,(a+b)}}\cdot\sqrt{\frac{l_1l_2}{m_1m_2}\cdot\frac{(l_1n-ln_1)\,(l_2n-ln_2)}{(m_1n-mn_1)\,(m_2n-mn_2)}}.
\tag*{(12\('\))}
\]

Man ersetze weiter in der Formel (10), (10\('\)) die Punkte \(\alpha_0\), \(\alpha_1\) durch die beiden Nullpunkte der Abelschen Funktion \(\sqrt{p}\), mit Charakteristik \((d)\), wobei, nach der Relation
\[
h_1\sqrt{xy}+h_2\sqrt{zt}+h_3\sqrt{pq}=0,
\]
die Charakteristiken \((a+c+d)\), \((b+c+d)\) gerade sind (Werke, XXXI, S. 500; 1. Aufl. XXX, S. 468---469). In dem algebraischen Ausdruck der Formel (10) hat man dann aus \(p=0\):
\[
h_1{}^2xy-h_2{}^2zt=0,\quad\varPhi=-\frac{h_1}{h_2}\,xy,
\]
somit mittels \(p=0\):
\[
\frac{y_0}{x_0}\cdot\frac{y_1}{x_1}=\frac{l_1}{m_1}\cdot\frac{ln_1-l_1n}{mn_1-m_1n},\quad\frac{y_0z_1-y_1z_0}{x_0z_1-x_1z_0}=-\frac{l_1}{m_1},
\]
und, wie oben:
\[
\frac{y_2y_3}{x_2x_3}=\frac{l_1l_2}{m_1m_2}.
\]

Daher:
\[
e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(c+d)}\varepsilon_\mu^{\prime\,(a-b)}}\cdot\frac{\vartheta(a+c+d)\,(0,\,0,\,0)}{\vartheta(b+c+d)\,(0,\,0,\,0)}=A\sqrt{\frac{m_2}{l_2}\cdot\frac{mn_1-m_1n}{ln_1-l_1n}},
\tag*{(13)}
\]
oder:
\begin{gather*}
e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(c+d)}\varepsilon_\mu^{\prime\,(a-b)}+\frac{1}{4}\pi i\sum\varepsilon_\mu^{(a-b)}\varepsilon_\mu^{\prime\,(a+b)}}\cdot\frac{\vartheta(a+c+d)\,(0,\,0,\,0)}{\vartheta(b+c+d)\,(0,\,0,\,0)}\tag*{(14)}\\
=\sqrt[4]{\frac{l_1m_2}{l_2m_1}\cdot\frac{(mn_1-m_1n)\,(ln_2-l_2n)}{(ln_1-l_1n)\,(mn_2-m_2n)}};
\end{gather*}
so daß diese vierte Wurzel durch die Thetamoduln eindeutig bestimmt ist.]\,\WMark{(\textsuperscript{22})}

\begin{center}
\RDest{hist-17461}\textbf{Ausdrücke der Klassenmoduln bei \(\boldsymbol{p=3}\) durch Thetaquotienten\\ für die Nullwerte der Argumente.}
\end{center}

\textit{(5., 6. März:)}

Zunächst beweisen wir einen allgemeinen \textit{Satz} (s. „Werke“, XXXI, S. 487; 1. Aufl. XXX, S. 456):

Man hat [mit den Bezeichnungen der eben angeführten Arbeit, (1), (2)]:
\[
\frac{\vartheta(u_1-u_1{}'-e_1,\Wcdots{3})\,\vartheta(u_1-u_1{}'+e_1,\Wcdots{3})}{\vartheta(u_1-u_1{}'-f_1,\Wcdots{3})\,\vartheta(u_1-u_1{}'+f_1,\Wcdots{3})}=\frac{\sum\limits_1^p c_\nu\varphi_\nu(s,z)\;\;\sum\limits_1^p c_\nu\varphi_\nu(s_1,z_1)}{\sum\limits_1^p b_\nu\varphi_\nu(s,z)\;\;\sum\limits_1^p b_\nu\varphi_\nu(s_1,z_1)},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0613}{I}{31}\WHead{R}{31}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0613}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0613}{31}}%
\noindent wo
\begin{gather*}
\vartheta(e_1,\Wcdots{3})=0,\quad\vartheta(f_1,\Wcdots{3})=0,\\
(e_1,\Wcdots{3})\equiv\left(\sum_1^{p-1}\alpha_1^{(\nu)},\Wcdots{3}\right)\equiv\left(-\sum_p^{2p-2}\alpha_1^{(\nu)},\Wcdots{3}\right),
\end{gather*}
die Summen ausgedehnt über die \(2p-2\) Punkte \(\eta_1,\eta_2,\Wcdots{3},\eta_{2p-2}\), welche durch die Gleichung
\[
\sum_1^p c_\nu\varphi_\nu(s,z)=0
\]
verknüpft sind. In \(\eta_1,\Wcdots{3},\eta_{p-1}\) verschwindet, außer in \((s_1,z_1)\), die Funktion \(\vartheta(u_1-u_1{}'-e_1,\Wcdots{3})\), als Funktion von \(s,z\) betrachtet. Analog für den Nenner.

Unter \(\varphi_1(s,z),\Wcdots{3},\varphi_p(s,z)\) sollen nun diejenigen Funktionen \(\varphi(s,z)\) verstanden werden, welche in den Normalintegralen
\[
u_\nu=\int\frac{\varphi_\nu(s,z)\,dz}{F'(s)}\WRight{\footnotesize(\(\nu=1,2,\Wcdots{3},p\))}
\]
selbst vorkommen, wodurch die \(\varphi_\nu(s,z)\) völlig bestimmt sind. Um alsdann die Verhältnisse der Konstanten \(c\), \(b\), welche von den \((s,z)\) und \((s_1,z_1)\) unabhängig sind, zu bestimmen, nehme man \((s,z)=(s_1,z_1)\), wonach die beiden Faktoren der linken Seite zunächst unter der Form \(\frac{0}{0}\) erscheinen. Durch Differentiation von Zähler und Nenner der beiden Faktoren nach \(z\) ergibt sich aber, wenn man setzt
\[
\frac{\partial\vartheta(v_1,\Wcdots{3})}{\partial v_\nu}=\vartheta_\nu{}'(v_1,\Wcdots{3})
\]
und beachtet, daß \(\vartheta(v_1,\Wcdots{3})\) eine gerade, \(\vartheta_\nu{}'(v_1,\Wcdots{3})\) eine ungerade Funktion ist:
\[
\frac{\left[\sum\limits_1^p\vartheta_\nu'(e_1,\Wcdots{3})\;\varphi_\nu(s_1,z_1)\right]^2}{\left[\sum\limits_1^p\vartheta_\nu'(f_1,\Wcdots{3})\;\varphi_\nu(s_1,z_1)\right]^2}=\frac{\left[\sum\limits_1^pc_\nu\varphi_\nu(s_1,z_1)\right]^2}{\left[\sum\limits_1^pb_\nu\varphi_\nu(s_1,z_1)\right]^2};
\]
und da es auf einen allen \(c\) und \(b\) gemeinsamen Faktor nicht ankommt, kann man also setzen:
\[
\begin{aligned}
c_\nu&=\vartheta_\nu{}'(e_1,\Wcdots{3}),\\
b_\nu&=\vartheta_\nu{}'(f_1,\Wcdots{3}).
\end{aligned}\WMark{(\textsuperscript{23})}
\]

Zur Anwendung des Satzes auf die Abelschen Funktionen setzen wir:
\begin{gather*}
(e_1,\Wcdots{3})\equiv\left(-\frac{\varepsilon_1{}'}{2}\,\pi i-\sum\frac{\varepsilon_\nu}{2}\,a_{\nu1},\Wcdots{3}\right),\\
(f_1,\Wcdots{3})\equiv\left(-\frac{\eta_1{}'}{2}\,\pi i-\sum\frac{\eta_\nu}{2}\,a_{\nu1},\Wcdots{3}\right),
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0614}{I}{32}\WHead{L}{32}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0614}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0614}{32}}%
\noindent und nehmen
\[
(a)=\left(\begin{smallmatrix}\varepsilon_1,\Wcdots{3},\varepsilon_p\\ \varepsilon_1',\Wcdots{3},\varepsilon_p'\end{smallmatrix}\right),\quad(b)=\left(\begin{smallmatrix}\eta_1,\Wcdots{3},\eta_p\\ \eta_1',\Wcdots{3},\eta_p'\end{smallmatrix}\right)
\]
als ungerade Charakteristiken, so wird
\begin{gather*}
\vartheta(e_1,\Wcdots{3})=0,\quad\vartheta(f_1,\Wcdots{3})=0,\\
(e_1,\Wcdots{3})\equiv(-e_1,\Wcdots{3}),\quad(f_1,\Wcdots{3})\equiv(-f_1,\Wcdots{3}),
\end{gather*}
und es folgt wieder die Formel (4), (4\('\)), S. 9, 10, nur mit Konstantenbestimmung in den \(\varphi\). Es wird:
\[
\frac{\vartheta(a)\,(u_1-u_1{}',\Wcdots{3})}{\vartheta(b)\,(u_1-u_1{}',\Wcdots{3})}=\sqrt{\frac{\varphi_a(s,z)}{\varphi_b(s,z)}\cdot\frac{\varphi_a(s_1,z_1)}{\varphi_b(s_1,z_1)}},
\]
wo
\begin{gather*}
\sqrt{\varphi_a(s,z)}=\sqrt{\sum_1^p\vartheta_\nu{}'(a)\,(0,\Wcdots{3})\,\varphi_\nu(s,z)}\\
\sqrt{\varphi_b(s,z)}=\sqrt{\sum_1^p\vartheta_\nu{}'(b)\,(0,\Wcdots{3})\,\varphi_\nu(s,z)}
\end{gather*}
die Abelschen Funktionen von den Charakteristiken \((a)\), \((b)\) sind. Die in diese Ausdrücke eingehenden Konstanten werden, nach S. 7:
\begin{gather*}
\vartheta_\nu{}'(a)\,(0,\Wcdots{3})\\
=\underset{m_1,\Wcdots{3},m_p}{\left(\sum_{-\infty}^{+\infty}\right)^{p}}2\left(m_\nu-\frac{\varepsilon_\nu}{2}\right)(-1)^{\sum\limits_1^p\left(m_\mu-\frac{\varepsilon_\mu}{2}\right)\varepsilon_\mu'}\cdot e^{\left(\sum\limits_1^p\right)^2a_{\mu,\mu'}\left(m_\mu-\frac{\varepsilon_\mu}{2}\right)\left(m_{\mu'}-\frac{\varepsilon_{\mu'}}{2}\right)}\;.
\end{gather*}

Es sollen nun für \(p=3\), nach dem am Anfang des vorigen Abschnittes angegebenen Ziele, umgekehrt wie dort, die algebraischen Moduln \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) durch die Thetamoduln bestimmt, also jene sechs Größen durch Thetaquotienten für die Nullwerte der Argumente, mit gegebenen Thetamoduln, ausgedrückt werden.

Wir gehen hier von den früher gegebenen Entwicklungen und Bezeichnungen aus (Werke XXXI, S. 495---504; 1. Aufl. XXX, S. 463---472), insbesondere von der dortigen Formel (10):
\[
\sqrt{x\xi}+\sqrt{y\eta}+\sqrt{z\zeta}=0.
\]
Von den 28 Abelschen Funktionen stehen 22 in (21), l. c.; die sechs letzten sind die S. 503---4 (1. Aufl. S. 470---1) mit \((k_1)\), \((k_2)\); \((k_1{}')\), \((k_2{}')\); \((k_1{}'')\), \((k_2{}'')\) bezeichneten. Die Moduln \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) sind die in den Formeln (17) vorkommenden Größen. Um sie zu bestimmen, drücken wir erst die Quadrate%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0615}{I}{33}\WHead{R}{33}{der Integrale algebraischer Differentialien.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{3}}%
\Folio{N-0615}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0615}{33}}%
\[
\varphi_{n+p},\ \varphi_{n+q},\ \varphi_{n+r},\ \varphi_{n+q+r},\ \Wcdots{3}
\]
der Abelschen Funktionen, die bezw. zu den Charakteristiken
\[
(n+p),\ (n+q),\ (n+r),\ (n+q+r),\ \Wcdots{3}
\]
gehören, durch diejenigen \(\varphi\) aus, welche in den Normalintegralen \(u_1, u_2, u_3\) vorkommen. Seien diese letzteren \(\varphi\) bezw. mit \(x', y', z'\) bezeichnet, so wird, wenn man zur Abkürzung
\[
\vartheta_\nu'(a)\,(0,\Wcdots{3}) = \vartheta_\nu'(a)
\]
schreibt:
\[
\begin{aligned}
\varphi_{n+p} &= \vartheta_1'(n+p)\cdot x' + \vartheta_2'(n+p)\cdot y' + \vartheta_3'(n+p)\cdot z'\\
\varphi_{n+q} &= \vartheta_1'(n+q)\cdot x' + \vartheta_2'(n+q)\cdot y' + \vartheta_3'(n+q)\cdot z'\\
\varphi_{n+r} &= \vartheta_1'(n+r)\cdot x' + \vartheta_2'(n+r)\cdot y' + \vartheta_3'(n+r)\cdot z'
\end{aligned}
\]
und
\[
\begin{aligned}
\varphi_{n+q+r} &= \vartheta_1'(n+q+r)\cdot x' + \vartheta_2'(n+q+r)\cdot y' + \vartheta_3'(n+q+r)\cdot z'\\
\varphi_{n+r+p} &= \vartheta_1'(n+r+p)\cdot x' + \vartheta_2'(n+r+p)\cdot y' + \vartheta_3'(n+r+p)\cdot z'\\
\varphi_{n+p+q} &= \vartheta_1'(n+p+q)\cdot x' + \vartheta_2'(n+p+q)\cdot y' + \vartheta_3'(n+p+q)\cdot z'.
\end{aligned}
\]

Aus diesen beiden Systemen berechnen wir \(\varphi_d\), von der Charakteristik \((d)\), doppelt, indem wir vermöge
\[
\varphi_d = \vartheta_1'(d)\cdot x' + \vartheta_2'(d)\cdot y' + \vartheta_3'(d)\cdot z'
\]
jeweils \(x', y', z'\) eliminieren. Wir führen zu dem Zwecke allgemein die Bezeichnung ein:
\[
\left|\begin{array}{ccc}
\vartheta_1'(a) & \vartheta_2'(a) & \vartheta_3'(a)\\
\vartheta_1'(b) & \vartheta_2'(b) & \vartheta_3'(b)\\
\vartheta_1'(c) & \vartheta_2'(c) & \vartheta_3'(c)
\end{array}\right| = (a,\,b,\,c),
\]
wo \(a, b, c\) irgend drei ungerade Charakteristiken vorstellen, und erhalten:
\[
\begin{aligned}
\varphi_d &= \frac{1}{(n+p,\,n+q,\,n+r)}\Bigl\{(d,\,n+q,\,n+r)\,\varphi_{n+p}+(n+p,\,d,\,n+r)\,\varphi_{n+q}\\
&\hspace{15em}{}+(n+p,\,n+q,\,d)\,\varphi_{n+r}\Bigr\}\\
&= \frac{1}{(n+q+r,\,n+r+p,\,n+p+q)}\Bigl\{(d,\,n+r+p,\,n+p+q)\,\varphi_{n+q+r}\\
&\hspace{13em}{}+(n+q+r,\,d,\,n+p+q)\,\varphi_{n+r+p}\\
&\hspace{13em}{}+(n+q+r,\,n+r+p,\,d)\,\varphi_{n+p+q}\Bigr\}.
\end{aligned}
\]

Will man, daß die zu
\[
(n+p),\ (n+q),\ (n+r),\ (n+q+r),\ (n+r+p),\ (n+p+q),\ (d)
\]
gehörigen Abelschen Funktionen von der in (21), l. c. angegebenen Form
\[
\sqrt{x},\ \ \sqrt{y},\ \ \sqrt{z},\ \ \sqrt{\xi},\ \ \sqrt{\eta},\ \ \sqrt{\zeta},\ \ \sqrt{x+y+z} = \sqrt{-\xi-\eta-\zeta}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0616}{I}{34}\WHead{L}{34}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0616}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0616}{34}}%
\noindent werden, so setze man
\[
\begin{aligned}
x = \frac{(d,\,n+q,\,n+r)}{(n+p,\,n+q,\,n+r)}\,\varphi_{n+p},\quad
y &= \frac{(n+p,\,d,\,n+r)}{(n+p,\,n+q,\,n+r)}\,\varphi_{n+q},\\
z &= \frac{(n+p,\,n+q,\,d)}{(n+p,\,n+q,\,n+r)}\,\varphi_{n+r},
\end{aligned}
\]
\[
\begin{aligned}
-\xi &= \frac{(d,\,n+r+p,\,n+p+q)}{(n+q+r,\,n+r+p,\,n+p+q)}\,\varphi_{n+q+r},\\
-\eta &= \frac{(n+q+r,\,d,\,n+p+q)}{(n+q+r,\,n+r+p,\,n+p+q)}\,\varphi_{n+r+p},\\
-\zeta &= \frac{(n+q+r,\,n+r+p,\,d)}{(n+q+r,\,n+r+p,\,n+p+q)}\,\varphi_{n+p+q}.
\end{aligned}
\]

Vertauscht man hier überall \((d)\) mit \((e)\), so gehen
\[
x,\ y,\ z,\quad \xi,\ \eta,\ \zeta
\]
bezw. über in
\[
\varkappa\alpha x,\ \varkappa\beta y,\ \varkappa\gamma z,\quad \frac{\varkappa\xi}{\alpha},\ \frac{\varkappa\eta}{\beta},\ \frac{\varkappa\zeta}{\gamma},
\]
wonach durch Division \(\varkappa\alpha\) und \(\frac{\varkappa}{\alpha}\) folgen, und hieraus:
\[
\alpha = \sqrt{\frac{(e,\,n+q,\,n+r)\,(d,\,n+r+p,\,n+p+q)}{(d,\,n+q,\,n+r)\,(e,\,n+r+p,\,n+p+q)}};
\]
und analog \(\beta\) und \(\gamma\), indem man \(p\) mit \(q\), bezw. \(r\) vertauscht. Vertauscht man ferner \(e\) mit \(f\), bezw. \(g\), so ergeben sich auch
\[
\varkappa',\ \alpha',\ \beta',\ \gamma',\quad \text{bezw.}\quad \varkappa'',\ \alpha'',\ \beta'',\ \gamma''.
\]

Die Determinanten, die in diesen Ausdrücken vorkommen, haben alle die Eigenschaft, daß die Summe der in jede derselben eingehenden ungeraden Charakteristiken eine gerade Charakteristik ist,\WMark{(\textsuperscript{24})} da diese Summen die Formen
\[
n,\ n+p+q+r,\ q+r+d = n+q+r+d' = n+p+e'+f'+g'
\]
haben, also \(n\) mit 0, 3, oder 4 der Charakteristiken
\[
p,\ q,\ r,\ \ d',\ e',\ f',\ g'
\]
verbunden ist (s. S. 15).

Die noch ziemlich kompliziert gebauten Ausdrücke für \(\alpha\) etc. kann man vereinfachen, wenn man bemerkt, daß jede Determinante \((a,\,b,\,c)\), für welche die Summe der drei ungeraden Charakteristiken \((a)\), \((b)\), \((c)\) eine gerade Charakteristik ist, sich als Produkt von 5 geraden Thetafunktionen für die Nullwerte der Argumente darstellen läßt, wie wir später durch Entwicklung nach Potenzen der \(e^{a_{\mu,\mu'}}\) nachweisen werden \WMark{(\textsuperscript{25})} --- Formeln, aus denen sich überhaupt alle Relationen zwischen den geraden \(\vartheta\) und den Differentialquotienten der ungeraden \(\vartheta\), für die Nullwerthe der Argumente, ergeben. So folgt%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0617}{I}{35}\WHead{R}{35}{der Integrale algebraischer Differentialien.}\WSig{}{3*}}%
\Folio{N-0617}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0617}{35}}%
\[
\alpha = j\cdot\frac{\vartheta(n+p+d+f)\cdot\vartheta(n+p+d+g)}{\vartheta(n+p+e+f)\cdot\vartheta(n+p+e+g)},
\]
\hspace*{1.2em}\Wadd{wo \(j\) eine numerische Konstante ist};\\
und entsprechend \(\beta,\ \gamma,\ \alpha',\ \Wcdots{3}\)

\begin{center}
\RDest{hist-17674}\textbf{Hyperelliptischer Fall.}
\end{center}

\noindent\RDest{hist-17678}\hspace*{1em}1. \textls{Die Abelschen Funktionen und ihre Charakteristiken.}

\textit{(6., 7. März:)}

Die dem hyperelliptischen Fall [\(p>1\)] zu Grunde zu legende Gleichung nehmen wir (s. S. 12) in der Normalform an:
\[
F(\overset{2}{s},\ \overset{p+1}{z}\,) \equiv a_0s^2 + 2\,a_1s + a_2 = 0,
\]
wo \(a_0, a_1, a_2\) ganze Funktionen \((p+1)^{\text{ten}}\) Grades sind.

Die Integrale erster Gattung werden, wenn \(s\) \(\overline{2p+1}\)-fach zusammenhängend sein soll:
\[
w = \int\frac{\varphi(\overset{p-1}{z})\,dz}{\sqrt{\Wprod\overset{2p+2}{(z-a)}}},
\]
wo
\[
\WRprod\overset{2p+2}{(z-a)} = 4\,(a_1{}^2 - a_0a_2)
\]
ein Produkt von \(2\,(p+1)\) verschiedenen Faktoren der Art \(z-a\) ist.

Die Abelschen Funktionen, welche in je \(p-1\) Punkten unendlich klein von der ersten Ordnung werden, sind hier leicht zu bestimmen. Zunächst werden sie, wenn mit \(c_1, c_2, \Wcdots{3}, c_{p-1}\) die \(0^1\) Punkte einer Abelschen Funktion \(\sqrt{\varphi_c}\) bezeichnet werden, von der Form
\[
\sqrt{\varphi_c} = \sqrt{\WRprod\overset{p-1}{(z-c)}};
\]
und hierbei müssen --- da \(\varphi_c\) nur für \(c_1, \Wcdots{3}, c_{p-1}\), und zwar je in zweiter Ordnung, verschwindet, \(z-c\) aber in \(c\) in erster oder zweiter Ordnung, je nachdem \(c\) von einem der Verzweigungspunkte \(a\) verschieden ist, oder mit einem solchen zusammenfällt --- diejenigen Faktoren \(z-c\), für welche \(c\) mit keinem der Punkte \(a\) zusammenfällt, zweimal vorkommen. Es wird daher
\[
\tag*{(1)}
\sqrt{\varphi_c} = \sqrt{\WRprod\overset{p-1-2m}{(z-a)}}\cdot f(\overset{m}{z}).
\WRight{\footnotesize\((m=0,\,1,\,\Wcdots{3})\)}
\]

Um die Charakteristiken dieser Funktionen zu bestimmen, haben wir zunächst, wenn \(\sqrt{\varphi_c}\) zur Charakteristik
\[
(c) = \begin{pmatrix}
\varepsilon_1^c,\ \Wcdots{3},\ \varepsilon_p^c\\
\varepsilon_1^{\prime c},\ \Wcdots{3},\ \varepsilon_p^{\prime c}
\end{pmatrix}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0618}{I}{36}\WHead{L}{36}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0618}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0618}{36}}%
\noindent gehört, sei es im allgemeinen für ungerade \((c)\), sei es im speziellen Falle für gerade \((c)\):
\[
\tag*{(2)}
\left(\sum_1^{p-1}\alpha_1^{(\nu)},\ \Wcdots{3}\right) \equiv \left(-\frac{\varepsilon_1^{\prime c}}{2}\,\pi i - \sum_1^{p}\frac{\varepsilon_\nu^c}{2}\,a_{\nu,1},\ \Wcdots{3}\right),
\]
die Summen links ausgedehnt über die \(p-1\) Nullpunkte von \(\sqrt{\varphi_c}\); und da dann
\[
\vartheta(c)\,(0,\ \Wcdots{3}) = 0
\]
wird, so verschwindet die Funktion
\[
\tag*{(3)}
\vartheta(c)\,(u_1-u_1',\ \Wcdots{3}),
\]
als Funktion von \((s,\ z)\), wenn sie nicht identisch verschwindet, für \((s_1,\ z_1)\) und für jene \(p-1\) Nullpunkte.

Denn wir haben bewiesen (Th. A. F. Art. 4 und 15), daß, wenn \(e_1, \Wcdots{3}, e_p\) beliebig gegebene Größen sind, man \(2p\) reelle Größen \(g_\nu, h_\nu\) so bestimmen kann, daß
\[
e_\nu = g_\nu\pi i + \sum_{\mu=1}^{p} h_\mu a_{\nu,\mu}.
\WRight{\footnotesize\((\nu=1,\,2,\,\Wcdots{3},\,p)\)}
\]
In der That, wenn \(a_{\mu,\mu'} = p_{\mu,\mu'} + iq_{\mu,\mu'}\), so verlangt dies, daß die Determinante der \(p_{\mu,\mu'}\) von Null verschieden ist, was der Fall ist, weil \(\sum p_{\mu,\mu'}x_\mu x_{\mu'}\) eine wesentlich negative quadratische Form sein soll (Th. A. F. Art. 18). Wenden wir dies auf obige Summen
\[
e_\nu = 2\sum_1^{p-1}\alpha^{(\nu)}
\]
an, so müssen die \(g_\nu, h_\nu\) ganze Zahlen werden, woraus wieder, aber nun für alle, auch die speziellsten Fälle, die Relation (2) resultiert. Sie liefert die zur Funktion \(\sqrt{\varphi_c}\) gehörige Charakteristik \(\bigl(\begin{smallmatrix}\varepsilon_1^c,\ \Wcdots{3},\ \varepsilon_p^c\\ \varepsilon_1^{\prime c},\ \Wcdots{3},\ \varepsilon_p^{\prime c}\end{smallmatrix}\bigr)\), in der die \(\varepsilon, \varepsilon'\) etwa mod.~2 auf 0, 1 reduziert genommen werden können.

Wir haben ferner die S. 10 gegebene Definition der dem \textit{Quotienten} zweier Abelschen Funktionen zuzuschreibenden Gruppencharakteristik auch auf unsere speziellen Fälle auszudehnen.

Nach Th. A. F. Art. 26 läßt sich eine beliebige algebraische Funktion von \(s, z\), die in \(T'\), stetig fortgesetzt, allenthalben eindeutig ist und bei Überschreiten der Querschnitte nur Faktoren vom Modul 1 erlangt, als Quotient von Thetaprodukten ausdrücken. Hat man eine solche Funktion, die in \(m\) Punkten \((s_\nu,\ z_\nu)\) zu \(0^1\), in \(m\) Punkten \((\sigma_\nu,\ \zeta_\nu)\) zu \(\infty^1\) wird, und bezeichnet man die Integrale \(u_\mu\) über die ersteren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0619}{I}{37}\WHead{R}{37}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0619}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0619}{37}}%
Punkte mit \(\gamma_\mu^{(\nu)}\), über die letzteren mit \(\beta_\mu^{(\nu)}\), so wird
\[ \sum_\nu \gamma_\mu^{(\nu)} - \sum_\nu \beta_\mu^{(\nu)} \equiv g_\mu \pi i + \sum_{\nu=1}^{p} a_{\nu,\mu} h_\nu, \]
wo \(g_\mu\), \(h_\nu\) rationale Zahlen sind.

Wenn insbesondere diese Zahlen \(g_\mu\), \(h_\nu\) nur ganze Zahlen werden, also wenn die Kongruenzen
\[ \sum_{\nu=1}^{m} u_\mu^{(\nu)} \equiv \sum_{\nu=1}^{m} \beta_\mu^{(\nu)} \]
sich durch Werte \((s_\nu z_\nu)\) erfüllen lassen, die von den Grenzen \((\sigma_\nu, \zeta_\nu)\) der \(\beta_\mu^{(\nu)}\) verschieden sind, so muß die Funktion, welche in den ersteren \(m\) Punkten zu \(0^1\), in den letzteren \(m\) Punkten zu \(\infty^1\) wird, eine rationale Funktion von \(s, z\) sein. Ist sie der Quotient zweier Abelschen Funktionen (1), so wird ihre Gruppencharakteristik zu \(\left(\begin{smallmatrix} 0 \Wcdots{3} 0 \\ 0 \Wcdots{3} 0 \end{smallmatrix}\right)\) (s. S.~10). Ändert man daher in (1) nur die Koeffizienten von \(f(\overset{m}{z})\), unter Beibehaltung des Faktors \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\), so kommt man zu zwei Funktionen \(\sqrt{\varphi_c}\), \(\sqrt{\varphi_c^{\prime}}\) von derselben Charakteristik \((c)\). Und die einer bestimmten Charakteristik \((c)\) entsprechenden Abelschen Funktionen werden so viele willkürliche Konstanten enthalten, als in \(f(\overset{m}{z})\) vorkommen, nämlich \(m+1\).

Ist die Funktion überhaupt der Quotient zweier Abelschen Funktionen
\[ \sqrt{\frac{\varphi_c}{\varphi_d}}, \]
so wird
\[ g_\mu = \tfrac{1}{2}\Bigl(\varepsilon_\mu^{\prime c} + \varepsilon_\mu^{\prime d}\Bigr), \quad h_\mu = \tfrac{1}{2}\Bigl(\varepsilon_\mu^{c} + \varepsilon_\mu^{d}\Bigr). \]
Die Faktoren, welche \(\sqrt{\dfrac{\varphi_c}{\varphi_d}}\) an den Querschnitten \(a_\mu\), bezw. \(b_\mu\) erlangt, werden \((-1)^{\varepsilon_\mu^c+\varepsilon_\mu^d}\), bezw. \((-1)^{\varepsilon_\mu^{\prime c}+\varepsilon_\mu^{\prime d}}\); und die Gruppencharakteristik des Quotienten wird \(\begin{pmatrix} \varepsilon_1^c + \varepsilon_1^d, \Wcdots{3}, \varepsilon_p^c + \varepsilon_p^d \\ \varepsilon_1^{\prime c} + \varepsilon_1^{\prime d}, \Wcdots{3}, \varepsilon_p^{\prime c} + \varepsilon_p^{\prime d} \end{pmatrix}\).

Man erhält daher so viele wesentlich verschiedene Abelsche Funktionen, mit verschiedenen Charakteristiken, als Ausdrücke \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\) \((m = 0, 1, \Wcdots{3})\) existieren. Denn bei gleichen Charakteristiken müßte der Quotient rational sein, während niemals der Quotient von irgend%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0620}{I}{38}\WHead{L}{38}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0620}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0620}{38}}%
\(p-1\) oder weniger Faktoren der Art \(\sqrt{z-a}\) rational ist, sondern erst das Produkt der \(2p+2\) verschiedenen Faktoren \(\sqrt{\displaystyle\prod\nolimits^{2p+2}(z-a)}\).

Obwohl wir bei diesen Zuordnungen der Abelschen Funktionen zu den Charakteristiken eine bestimmte Zerlegung der Fläche \(T\) zu Grunde legen mußten, braucht doch diese Zerlegung nicht ausgeführt zu werden, insofern die Resultate unabhängig von ihr sind.

\begin{center}
\RDest{hist-17780}\textls{Fortsetzung: 2. Anzahl der Abelschen Funktionen.}
\end{center}

\textit{(7., 8. März:)}

Zählen wir die den verschiedenen Fällen \(m = 0, 1, 2, \Wcdots{3}, \frac{p-2}{2}\), bez. \(\frac{p-1}{2}\) entsprechenden Abelschen Funktionen im hyperelliptischen Fall an
\[ \sqrt{\prod\nolimits^{p-1-2m}(z-a)} \]
((1), S.~35) ab.

1) \(m = 2n\), \(p-1-4n \geqq 0\).

Man hat
\[ \frac{(2p+2)!}{(p-1-4n)!\,(p+3+4n)!} \]
Anordnungen, durch Zerlegung von \(2p+2\) Faktoren in je \(p-1-4n\) und \(p+3+4n\); und ebenso viele Abelsche Funktionen, von verschiedenen Charakteristiken, je mit der Konstantenzahl \(2n+1\).

Zur Summation \(Z\) dieser Charakteristiken für \(n = 0, 1, 2, \Wcdots{3},\) \(n \leqq \frac{p-1}{4}\) bildet man aus dem binomischen Satze:
\[ x^{-(p-1)}(1+x)^{2p+2} = \sum_{\nu=0}^{2p+2} x^{p+3-\nu} \pdot \frac{(2p+2)!}{\nu!\,(2p+2-\nu)!} \]
und summiert beide Seiten über \(x = +1, -1, +i, -i\). Dabei heben sich rechts alle Glieder gegenseitig weg, in welchen der Exponent von \(x\) nicht durch 4 teilbar ist, und die rechte Seite wird für \(\nu = p-1-4n\) zu:
\[ 4\sum_\nu \frac{(2p+2)!}{\nu!\,(2p+2-\nu)!} = 8\sum_{n=0}^{n\overset{=}{<}\frac{p-1}{4}} \frac{(2p+2)!}{(p-1-4n)!\,(p+3+4n)!}, \]
die linke Seite zu
\[ \sum_{\begin{subarray}{r} x=1,-1\\ i,-i \end{subarray}} x^{-(p-1)}(1+x)^{2p+2} = 2^{p+2}(2^p-1). \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0621}{I}{39}\WHead{R}{39}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0621}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0621}{39}}%
Daher wird
\[ Z = \sum_{n=0}^{n\mathrel{\overset{=}{<}}\frac{p-1}{4}} \frac{(2p+2)!}{(p-1-4n)!\,(p+3+4n)!} = 2^{p-1}(2^p-1), \]
also gleich der Anzahl \(\beta_p\) aller ungeraden Charakteristiken.

Sobald also noch ungerade \(m\) zulässig sind, was für \(p \geqq 3\) der Fall ist, muß es noch ebensoviele Abelsche Funktionen mit \textit{geraden} Charakteristiken --- entsprechend geraden Thetafunktionen, die für die Nullwerte der Argumente verschwinden --- geben, als Zerlegungen \(Z'\) von \(2p+2\) Faktoren in je \(p-3-4n\) und \(p+5+4n\), für \(n = 0, 1, \Wcdots{3}, \overset{=}{<}\frac{p-3}{4}\).

2) \(m = 2n+1\), \(p-3-4n \geqq 0\), \(n = 0, 1, \Wcdots{3}, \overset{=}{<}\frac{p-3}{4}\).

[Man erhält im ganzen, durch analoge Rechnung, wie in 1):
\[ Z' = \sum_{n=0}^{n\overset{=}{<}\frac{p-3}{4}} \frac{(2p+2)!}{(p-3-4n)!\,(p+5+4n)!} = 2^{p-1}(2^p+1) - \frac{1}{2}\,\frac{(2p+2)!}{(p+1)!\,(p+1)!} \]
verschiedene Charakteristiken, je zu Abelschen Funktionen mit der Konstantenzahl \(2n+2\) gehörig.]

Es ist \(Z' = 1\) für \(p = 3\); \(Z' = 10\) für \(p = 4\); \(Z' = 66\) für \(p = 5\). Ebensoviele gerade Thetafunktionen verschwinden für die Nullwerte der Argumente. Für \(p = 3\) stellt dies eine, für \(p = 4\) aber, da die hyperelliptische Funktion \(p = 4\) noch 7 algebraische Moduln enthält, nicht 10, sondern nur 3 Relationen zwischen den Moduln der Thetafunktion vor.

Aus dem Umstande, daß es ebensoviel [\(\beta_p\)] Abelsche Funktionen mit ungerader Charakteristik gibt, als Kombinationen \(Z\) von Produkten \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\) mit geradem \(m\), und ebensoviele [\(\alpha_p - \tfrac{1}{2}(2p+2)_{p+1}\)] Abelsche Funktionen mit gerader Charakteristik, als Kombinationen \(Z'\) von Produkten \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\) mit ungeradem \(m\), läßt sich vermuten, \textit{daß den}\\\hspace*{.23\linewidth}\makebox[6em][l]{\textit{geraden,}}\textit{bezw. ungeraden \(m\)}\\\textit{die Abelschen Funktionen mit}\\\hspace*{.23\linewidth}\makebox[6em][l]{\textit{ungerader,}}\textit{bezw. gerader Charakteristik}\\\textit{entsprechen mögen.} Wir setzen diesen Satz, den wir später (s. Fortsetzung 7) vollständig beweisen werden, zunächst voraus.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0622}{I}{40}\WHead{L}{40}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0622}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0622}{40}}%
\begin{center}
\RDest{hist-17828}\textls{Fortsetzung: 3. Relationen zwischen den Charakteristiken}\\
\textls{der Abelschen Funktionen.}
\end{center}

\textit{(8. März:)}

Die \(2p+2\) Verzweigungspunkte \(a\) seien bezeichnet mit
\[ a_0, a_1, a_2, \Wcdots{3}, a_{2p+1}. \]
Die Charakteristik der Abelschen Funktion
\[ \sqrt{(z-a_0)^{p-1}} \]
sei
\[ (n) = \begin{pmatrix} \varepsilon_1^n, \Wcdots{3}, \varepsilon_p^n \\ \varepsilon_1^{\prime n}, \Wcdots{3}, \varepsilon_p^{\prime n} \end{pmatrix}, \]
wobei
\[ \Bigl(\frac{1}{2}\,\varepsilon_1^{\prime n}\pi i + \frac{1}{2}\sum_\mu \varepsilon_\mu^n a_{\mu,1}, \Wcdots{3}\Bigr) \equiv \Bigl((p-1)\,u_1(a_0), \Wcdots{3}\Bigr), \]
wenn \(u_\mu(a)\) der Wert von \(u_\mu\) im Punkte \(a\) ist.

Wir schreiben dann der Funktion
\[ \sqrt{\frac{z-a_\nu}{z-a_0}} \]
die Gruppencharakteristik \((a_\nu)\) zu, indem entweder ihr Faktorensystem an den Querschnitten bestimmt wird, oder
\[ \Bigl(\frac{1}{2}\,\varepsilon_1^{\prime a_\nu}\Sic{135} + \frac{1}{2}\sum \varepsilon_\mu^{a_\nu} a_{\mu,1}, \Wcdots{3}\Bigr) \equiv \Bigl(u_1(a_\nu) - u_1(a_0), \Wcdots{3}\Bigr) \]
sei; beidemal ist die Zuordnung für eine bestimmte Zerschneidung von \(T\) gefunden.

Da das Produkt von \(2p+1\) verschiedenen Faktoren
\[ \sqrt{\frac{\Wprod\nolimits^{2p+1}(z-a_\nu)}{(z-a_0)^{2p+1}}} \WRight{\small (\(\nu=1, 2, \Wcdots{3}, 2p+1\))} \]
eine rationale Funktion von \(s, z\) wird, und da die Charakteristik desselben die Summe der Charakteristiken der einzelnen Faktoren ist, so hat man zwischen den Charakteristiken \((a_1), \Wcdots{3}, (a_{2p+1})\) die identische Relation:
\[ (a_1) + (a_2) + \Wcdots{3} + (a_{2p+1}) \equiv (0), \]
d. h. \((a_{2p+1})\) ist durch die \(2p\) ersteren Charakteristiken bestimmt. Dagegen findet zwischen diesen selbst keine lineare Identität statt, da keines der Produkte, aus irgend \(\varkappa\) verschiedenen der \(2p\) ersten Faktoren zusammengesetzt, eine rationale Funktion sein kann.

Aus der linearen Unabhängigkeit der Charakteristiken
\[ (a_1), (a_2), \Wcdots{3}, (a_{2p}) \]
folgt, daß irgend zwei Charakteristiken, welche sich aus ihnen durch%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0623}{I}{41}\WHead{R}{41}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0623}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0623}{41}}%
Addition zusammensetzen, nur dann einander gleich sind, wenn sie in den \((a_1), \cdots, (a_{2p})\) denselben Ausdruck erhalten. Bildet man aus denselben alle Kombinationen
\[ \alpha_1 \cdot (a_1) + \alpha_2 \cdot (a_2) + \cdots + \alpha_{2p} \cdot (a_{2p}), \]
\noindent wo die \(\alpha\) nur die Werte 0 und 1 erhalten, so erhält man \(2^{2p}\) von einander verschiedene Ausdrücke, und also auch \(2^{2p}\) verschiedene Charakteristiken, wenn man (0) einschließt. Und da es nur ebensoviele Charakteristiken gibt, so lassen sich alle Gruppencharakteristiken aus \((a_1), (a_2), \cdots, (a_{2p})\) zusammensetzen; auch (0) eingeschlossen, wenn man \(\alpha_1 = \alpha_2 = \cdots = \alpha_{2p} = 0\) setzt.

Addiert man weiter die Charakteristik \((n)\) zu allen diesen Gruppencharakteristiken, (0) eingeschlossen, so erhält man wieder alle \(2^{2p}\) Charakteristiken, da aus \((na) = (nb)\) auch \((a) = (b)\) folgt. Wir drücken daher alle Charakteristiken in der Form aus
\[ (n) + \sum (a_\nu), \]
\noindent unter \(\varSigma\) irgend welche Summen der \((a_\nu)\) \((\nu = 1, 2, \cdots, 2p)\) verstanden.

Wenn man nun beachtet, daß der Quotient
\[ \frac{\overset{m}{f(z)}\sqrt{\Wprod\nolimits^{p-1-2m}(z - a_\nu)}}{\sqrt{(z - a_0)^{p-1}}} = \frac{\overset{m}{f(z)}}{(z - a_0)^m}\sqrt{\frac{\Wprod\nolimits^{p-1-2m}(z - a_\nu)}{(z - a_0)^{p-1-2m}}} \]
\noindent die Gruppencharakteristik
\[ \sum^{p-1-2m}(a_\nu), \quad \text{bezw.} \quad \sum^{p-2-2m}(a_\nu) \]
\noindent hat, je nachdem \(a_0\) unter den \(a_\nu\) des Zählers nicht vorkommt, oder ja, so folgt:

die Charakteristik von
\[ \overset{m}{f(z)}\sqrt{\WRprod\nolimits^{p-1-2m}(z - a_\nu)} \]
\noindent ist
\[ (n) + \sum^{p-1-2m}(a_\nu), \quad \text{bezw.} \quad (n) + \sum^{p-2-2m}(a_\nu), \]
\noindent je nachdem \(a_0\) unter den \(a_\nu\) nicht oder ja vorkommt.

Setzt man nun den am Schluß des vorigen Abschnittes (S.~39) vermuteten Satz als richtig voraus, so folgt weiter:

Die \textit{ungeraden} Charakteristiken werden von den Formen
\[ (n) + \sum^{p-1-4m}(a_\nu), \quad (n) + \sum^{p-2-4m}(a_\nu), \]
\noindent wobei sich \(\nu\) auf die Zahlen \(1, 2, \cdots, 2p\) bezieht.

Da dasselbe auch bei Hinzunahme von \(a_{2p+1}\) gelten muß, so erhält man weiter, indem man \((a_{2p+1})\) durch \((a_1) + (a_2) + \cdots + (a_{2p})\) ersetzt:%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0624}{I}{42}\WHead{L}{42}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0624}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0624}{42}}%
Auch die Charakteristiken von den Formen
\[ (n) + \sum^{p+2+4m}(a_\nu), \quad (n) + \sum^{p+3+4m}(a_\nu), \]
\noindent wobei sich \(\nu\) ebenfalls auf die Zahlen \(1, 2, \cdots, 2p\) bezieht, sind \textit{ungerade};

\noindent d.~h. \textit{alle aus} \((n)\) \textit{und den} \((a_1), \cdots, (a_{2p})\) \textit{zusammengesetzten Charakteristiken sind ungerade, sobald die Anzahl dieser} \((a_\nu) \equiv p - 1\) \textit{oder} \(p - 2\) \((\mathit{mod.}\,4)\) \textit{ist.}

Die übrigen Kombinationen müssen dann die \textit{geraden} Charakteristiken liefern; diese werden also von den Formen
\[ (n) + \sum^{p\pm 4m}(a_\nu), \quad (n) + \sum^{p+1\pm 4m}(a_\nu); \]
\noindent d.~h. \textit{alle aus} \((n)\) \textit{und den} \((a_1), \cdots, (a_{2p})\) \textit{zusammengesetzten Charakteristiken sind gerade, sobald die Anzahl dieser} \((a_\nu) \equiv p\) \textit{oder} \(p + 1\) \((\mathit{mod.}\,4)\) \textit{ist.}

In unserem hyperelliptischen Falle existiert auch unter den letzteren Formen von geraden Charakteristiken eine Reihe von Abelschen Funktionen, nämlich diejenigen, für welche die Summen die Formen annehmen:
\[ \begin{gathered}
(n) + \sum^{p-3-4m}(a_\nu), \quad (n) + \sum^{p-4-4m}(a_\nu), \\
(n) + \sum^{p+4+4m}(a_\nu), \quad (n) + \sum^{p+5+4m}(a_\nu), \\
\text{für } m \geqq 0.
\end{gathered} \]

Es bleiben daher noch die Formen, welche auch in unserem Falle keinen Abelschen Funktionen entsprechen:
\[ (n) + \sum^{p}(a_\nu), \quad (n) + \sum^{p+1}(a_\nu); \]
\noindent \textit{und dieses sind daher, unabhängig von dem oben vorausgesetzten Satze, jedenfalls gerade Charakteristiken.} In unserm Falle können denselben keine Thetafunktionen entsprechen, welche für die Nullwerte der Argumente verschwinden; und umgekehrt entsprechen hier solchen Funktionen nur Charakteristiken der letzten beiden Formen.

\begin{center}
\RDest{hist-17918}\textls{Fortsetzung: 4. Ausdrücke von Quotienten Abelscher Funktionen durch Thetaquotienten.}
\end{center}

\textit{(8. März:)}

Betrachten wir die Thetafunktionen zunächst im Falle der Abelschen Funktionen, in dem \(m > 0\) ist (s.~(1) S.~35). Die Charakteristik einer solchen Thetafunktion sei \((q)\).%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0625}{I}{43}\WHead{R}{43}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0625}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0625}{43}}%
\textit{Für} \(m > 0\) \textit{muß} \(\vartheta(q)(u_1 - u_1', \cdots)\) \textit{identisch verschwinden für jedes} \((s, z)\).

Denn sei
\[ \vartheta(q)(u_1 - u_1', \cdots) = c\,\vartheta(u_1 - u_1' - \sum_{\nu} u_1^{(\nu)}, \cdots) \cdot e^{-\sum\limits_{\mu} \varepsilon^{q}_{\mu}(u_\mu - u'_\mu)}, \]
\noindent wo
\[ \sum_{\nu} u_\mu^{(\nu)} \equiv \frac{1}{2}\,\varepsilon'^{q}_{\mu}\,\pi i + \frac{1}{2}\sum_{\mu'} \varepsilon^{q}_{\mu'}\,a_{\mu,\mu'} \equiv e_\mu, \WRight{\footnotesize\((\mu=1,\cdots,p)\)} \]
\noindent und \(\sum\limits_{\nu}\) ausgedehnt wird über die \(p - 1\) Punkte, für welche die \((q)\) zugeordnete Abelsche Funktion verschwindet. Da für \(m > 0\) \textit{verschiedene} Systeme von Summen von \(p - 1\) Integralen existieren, denen die \(e_\mu\) kongruent gesetzt werden können, so muß \(\vartheta(q)(u_1 - u_1', \cdots)\) nach der ersten Formel identisch verschwinden für jedes \((s, z)\).

\textit{Für} \(m > 0\) \textit{verschwinden ferner auch die} \(p\) \textit{Funktionen} \(\vartheta'_\mu(e_1, \cdots, e_p)\).

Denn
\[ \sum_{\mu=1}^{p} \vartheta'_\mu(q)(u_1 - u_1', \cdots)\,\frac{du_\mu}{dz} \]
\noindent wird dann für \((s, z) = (s_1, z_1)\) ebenfalls zu Null, also auch die Koeffizienten \(\vartheta'_\mu(q)(0, \cdots)\), weil zwischen den \(\frac{du_\mu}{dz}\) \((\mu = 1, 2, \cdots, p)\) keine lineare homogene Relation mit konstanten Koeffizienten stattfindet.

Umgekehrt: \textit{Wenn sowohl} \(\vartheta(e_1, \cdots) = 0\), \textit{als die} \(\vartheta'_\mu(e_1, \cdots) = 0\) \((\mu = 1, 2, \cdots, p)\) \textit{sind, so muß die Funktion} \(\vartheta(u_1 - u_1' - e_1, \cdots)\) \textit{identisch für jedes} \((s, z)\) \textit{verschwinden.}

Denn da, nach dem früheren (S.~30, 31), für \(\vartheta(e_1, \cdots) = 0\), \(\vartheta(f_1, \cdots) = 0\):
\[ \frac{\vartheta(u_1 - u_1' - e_1, \cdots)\;\vartheta(u_1 - u_1' + e_1, \cdots)}{\vartheta(u_1 - u_1' - f_1, \cdots)\;\vartheta(u_1 - u_1' + f_1, \cdots)} = \frac{\sum\limits_{\mu} \vartheta'_\mu(e)\,\varphi_\mu(s, z) \cdot \sum\limits_{\mu} \vartheta'_\mu(e)\,\varphi_\mu(s_1, z_1)}{\sum\limits_{\mu} \vartheta'_\mu(f)\,\varphi_\mu(s, z) \cdot \sum\limits_{\mu} \vartheta'_\mu(f)\,\varphi_\mu(s_1, z_1)}, \]
\noindent so folgt aus \(\vartheta'_\mu(e) = 0\) \((\mu = 1, \cdots, p)\) und zwar ohne Hinzunahme von \(\vartheta'_\mu(f) = 0\), daß \(\vartheta(u_1 - u_1' \pm e_1, \cdots)\) für jedes \((s, z)\) identisch gleich Null sei; die beiden Ausdrücke \(\vartheta(u_1 - u_1' - e_1, \cdots)\) und \(\vartheta(u_1 - u_1' + e_1, \cdots)\) verschwinden aber gleichzeitig identisch, oder nicht [da ein solcher Ausdruck, wenn als Funktion von \((s, z)\), auch als Funktion von \((s_1, z_1)\) identisch verschwindet].

Hiernach bedingen sich die beiden Eigenschaften:

\noindent 1)\quad \(\vartheta(u_1 - u_1' - e_1, \cdots)\) verschwindet identisch für jedes \((s, z)\);
\[ \vartheta(e_1, \cdots) = 0, \quad \vartheta'_\mu(e_1, \cdots) = 0 \WRight{\footnotesize\((\mu=1,2,\cdots,p)\)} \tag*{2)} \]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0626}{I}{44}\WHead{L}{44}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0626}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0626}{44}}%
\noindent gegenseitig; und dann lassen sich die Kongruenzen
\[ (e_1, \cdots) \equiv \left(\sum_{\nu=1}^{p-1} u_1^{(\nu)}, \cdots\right) \]
\noindent auf verschiedene Weisen erfüllen. Hieraus folgt:

\textit{Für} \(m > 0\) \textit{müssen alle Größen} \(\vartheta'_\mu(q)\) \textit{gleich Null sein. Wenn} \(\vartheta(q) = 0\) \textit{und alle} \(\vartheta'_\mu(q) = 0\) \textit{sind, so hat man verschiedene Integralsysteme für die} \(e\)\textit{, also für den Faktor} \(\overset{m}{f(z)}\) \textit{der zugehörigen Abelschen Funktion} ((1), S.~35) \textit{mindestens zwei Konstanten, d.~h.} \(m > 0\).

Beachtet man nun weiter, daß bei gerader Charakteristik \((q)\) alle \(\vartheta'_\mu(q)\) immer gleich Null sind, so ergibt sich:

\textit{Ist} \(\vartheta(q) = 0\) \textit{und} \((q)\) \textit{gerade, so muß die zugehörige Abelsche Funktion mindestens zwei willkürliche Konstanten enthalten, also} \(m > 0\) \textit{sein.}

Und hieraus weiter:

\textit{Dem Fall} \(m = 0\) \textit{können nur Abelsche Funktionen mit ungerader Charakteristik und ungerade Thetafunktionen entsprechen.}

Die früher gegebene algebraische Darstellung einfacher Thetaquotienten (S.~9, 10 (4), (4\('\)) und S.~32) als Quotient zweier Abelschen Funktionen, nämlich
\[ \frac{\vartheta(a)(u_1 - u_1', \cdots)}{\vartheta(b)(u_1 - u_1', \cdots)} = \sqrt{\frac{\varphi_a(s, z) \cdot \varphi_a(s_1, z_1)}{\varphi_b(s, z) \cdot \varphi_b(s_1, z_1)}}, \]
\noindent ist nur anwendbar, wenn die beiden Thetafunktionen des Quotienten nicht identisch verschwinden; somit nur entsprechend solchen Abelschen Funktionen \(\sqrt{\varphi_a}\), \(\sqrt{\varphi_b}\), welche zu \(m = 0\) gehören, also jedenfalls nur für ungerade Charakteristiken \((a)\), \((b)\).

Ist \(m > 0\), so wäre
\[ \frac{\overset{m}{f(z)}\sqrt{\Wprod\nolimits^{p-1-2m}(z - a_\nu)}}{\sqrt{(z - a_0)^{p-1}}} \]
\noindent als Quotient von Thetareihen auszudrücken. Tut man dies durch einen einfachen Thetaquotienten, so verschwindet der Zähler identisch in \((s, z)\), und man muß dann, bei \(m = 1\), dafür erste Derivierte nach irgend einem der Argumente \(u\) nehmen; zwischen den Derivierten existieren dabei lineare Relationen. Und ebenso muß man bei \(m > 1\) auch auf die höheren Derivierten übergehen --- was wir jetzt nicht weiter verfolgen können. Dabei würde sich auch die \textit{allgemeine} Gültigkeit des oben vorausgesetzten Satzes (S.~39, 41) ergeben, analog wie oben für \(m = 0\).\WMark{(\textsuperscript{26})} Bisher ist von diesem Satze nur fest bewiesen, daß [was für \(p = 3\) genügen würde] die Charakteristiken der Formen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0627}{I}{45}\WHead{R}{45}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0627}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0627}{45}}%
\begin{gather*}
(n)+\sum^{p}(a_\nu),\quad (n)+\sum^{p+1}(a_\nu)\quad\text{gerade,}\\
(n)+\sum^{p-1}(a_\nu),\ (n)+\sum^{p-2}(a_\nu),\ (n)+\sum^{p+2}(a_\nu),\ (n)+\sum^{p+3}(a_\nu)\quad\text{ungerade}
\end{gather*}
sind. Wir werden später den vollständigen Beweis des Satzes auf anderm Wege erbringen (s.~Fortsetzung 7). Jetzt wenden wir uns den Quotienten aus geraden, nicht identisch verschwindenden \(\vartheta(q)\,(0, \Wcdots{3})\) zu [Spezialisierung von obigen Abschnitten, S. 23---35].\WMark{(\textsuperscript{27})}

\begin{center}
\RDest{hist-17991}\textls{Fortsetzung: 5. Spezielle Thetaquotienten.}
\end{center}

\textit{(10. März:)}

Sei \(m=0\), also eine ungerade Charakteristik \((q)\) betrachtet, für welche \(\vartheta(q)\,(u_1-u_1', \Wcdots{3})\) nicht identisch in \((s, z)\) verschwindet. Wir bezeichnen mit
\[
b_1, b_2, \Wcdots{3}, b_{p-1}
\]
irgend \(p-1\) verschiedene der \(2p+2\) Verzweigungspunkte \(a\); mit
\[
c_1, c_2, \Wcdots{3}, c_{p-1}
\]
irgend \(p-1\) andere, von einander verschiedene, dieser Punkte \(a\). Dann haben wir aus dem früheren allgemeinen Satze über die Quotienten von Thetas (S. 9, 10):
\begin{align*}
&A\sqrt{\frac{\Wprod\limits^{p-1}(z-b_\nu)\,\Wprod\limits^{p-1}(z_1-b_\nu)}{\Wprod\limits^{p-1}(z-c_\nu)\,\Wprod\limits^{p-1}(z_1-c_\nu)}}\\
&\qquad=\frac{\vartheta\left(u_1-u_1'-\sum\limits_{\nu}u_1(b_\nu), \Wcdots{3}\right)}{\vartheta\left(u_1-u_1'-\sum\limits_{\nu}u_1(c_\nu), \Wcdots{3}\right)}\,e^{-\sum\limits_{\mu}\left(\varepsilon_\mu^{(n+\Wsum b_\nu)}-\varepsilon_\mu^{(n+\Wsum c_\nu)}\right)(u_\mu-u'_\mu)}\,,
\end{align*}
wo \(u_\mu(b_\nu)\) der Wert von \(u_\mu\) in \(b_\nu\) ist, und wo
\begin{align*}
\sum_{\nu}u_\mu(b_\nu)&=\frac{1}{2}\,\varepsilon_\mu^{\prime(n+\Wsum b_\nu)}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(n+\Wsum b_\nu)}a_{\mu,\mu'},\\
\sum_{\nu}u_\mu(c_\nu)&=\frac{1}{2}\,\varepsilon_\mu^{\prime(n+\Wsum c_\nu)}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(n+\Wsum c_\nu)}a_{\mu,\mu'}.
\end{align*}
Seien ferner
\[
\alpha,\ \beta,\ \gamma,\ \delta
\]
die vier noch übrigen Verzweigungspunkte \(a\). Setzen wir \(z\) und \(z_1\) gleich irgend zwei verschiedenen dieser vier Größen, und zwar
\[
\text{1)}\quad z=\alpha,\ z_1=\beta;\qquad\text{2)}\quad z=\gamma,\ z_1=\delta,
\]
so wird%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0628}{I}{46}\WHead{L}{46}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0628}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0628}{46}}%
\begin{equation*}
\begin{split}
&A\sqrt{\frac{\Wprod(\alpha-b_\nu)\ \ \Wprod(\beta-b_\nu)}{\Wprod(\alpha-c_\nu)\ \ \Wprod(\beta-c_\nu)}}\\
&\qquad=\frac{\vartheta\left(u_1(\alpha)-u_1(\beta)-\sum\limits_{\nu}u_1(b_\nu), \Wcdots{3}\right)}{\vartheta\left(u_1(\alpha)-u_1(\beta)-\sum\limits_{\nu}u_1(c_\nu), \Wcdots{3}\right)}\,e^{-\sum\limits_{\mu}\varepsilon_\mu^{(\Wsum b_\nu-\Wsum c_\nu)}\left(u_\mu(\alpha)-u_\mu(\beta)\right)}\,.
\end{split}
\tag*{1)}
\end{equation*}
\begin{equation*}
\begin{split}
&A\sqrt{\frac{\Wprod(\gamma-b_\nu)\ \ \Wprod(\delta-b_\nu)}{\Wprod(\gamma-c_\nu)\ \ \Wprod(\delta-c_\nu)}}\\
&\qquad=\frac{\vartheta\left(u_1(\gamma)-u_1(\delta)-\sum\limits_{\nu}u_1(b_\nu), \Wcdots{3}\right)}{\vartheta\left(u_1(\gamma)-u_1(\delta)-\sum\limits_{\nu}u_1(c_\nu), \Wcdots{3}\right)}\,e^{-\sum\limits_{\mu}\varepsilon_\mu^{(\Wsum b_\nu-\Wsum c_\nu)}\left(u_\mu(\gamma)-u_\mu(\delta)\right)}\,.
\end{split}
\tag*{2)}
\end{equation*}
Aber hier wird die Thetareihe im Zähler des einen Ausdrucks jedesmal im wesentlichen gleich der Thetareihe im Nenner des anderen Ausdrucks; wie früher ergibt sich also durch Multiplikation \(A^2\), und durch Division der Wert des Quadrates eines nicht verschwindenden Thetaquotienten für die Nullwerte der Argumente; wobei man für diese Thetafunktionen beliebige solche gerade Charakteristiken, zu denen überhaupt für die Nullwerte nicht verschwindende Thetafunktionen gehören, erhält.

Durch Multiplikation wird, bis auf einen Exponentialfaktor \(\varkappa'\):
\[
A=\varkappa'\sqrt[4]{\frac{\Wprod(\alpha-c_\nu)\ \Wprod(\beta-c_\nu)\ \Wprod(\gamma-c_\nu)\ \Wprod(\delta-c_\nu)}{\Wprod(\alpha-b_\nu)\ \Wprod(\beta-b_\nu)\ \Wprod(\gamma-b_\nu)\ \Wprod(\delta-b_\nu)}}\,.
\]
Zur Division sei
\[
u_\mu(a_\nu)-u_\mu(a_0)=\frac{1}{2}\,\varepsilon_\mu^{\prime a_\nu}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{a_\nu}a_{\mu,\mu'},
\]
gehörig zur Gruppencharakteristik \((a_\nu)\) von \(\sqrt{\frac{z-a_\nu}{z-a_0}}\cdot\) Also wird
\[
u_\mu(\alpha)-u_\mu(\beta)=\frac{1}{2}\,\varepsilon_\mu^{\prime(\alpha)-(\beta)}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(\alpha)-(\beta)}a_{\mu,\mu'}
\]
und die identische Relation
\[
(a_1)+(a_2)\Sic{136}\Wcdots{3}+(a_{2p+1})\equiv(0)
\]
zu
\[
\Wsum(b_\nu)+\Wsum(c_\nu)+(\alpha)+(\beta)+(\gamma)+(\delta)\equiv0\Wmod{2},
\]
wo die Gruppencharakteristiken \((\alpha), \Wcdots{3}\) zu \(\sqrt{\frac{z-\alpha}{z-a_0}}, \Wcdots{3}\) gehören, und wo auf der linken Seite unter den \(2p+2\) Gruppencharakteristiken auch \(\left(\begin{smallmatrix}0, \Wcdots{3}, 0\\ 0, \Wcdots{3}, 0\end{smallmatrix}\right)\) vorkommt, entsprechend \(\sqrt{\frac{z-a_0}{z-a_0}}\cdot\) Durch Division folgt daher, da:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0629}{I}{47}\WHead{R}{47}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0629}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0629}{47}}%
\[
(n)+(\alpha)-(\beta)-\Wsum(b_\nu)\equiv(n)+(\gamma)-(\delta)-\Wsum(c_\nu)\Wmod{2}
\]
wird, die Formel:
\[
\frac{\vartheta(n+\alpha-\beta+\Wsum b_\nu)}{\vartheta(n+\alpha-\beta+\Wsum c_\nu)}=\varkappa_1\sqrt[4]{\frac{\Wprod(\alpha-b_\nu)\ \Wprod(\beta-b_\nu)\ \Wprod(\gamma-c_\nu)\ \Wprod(\delta-c_\nu)}{\Wprod(\alpha-c_\nu)\ \Wprod(\beta-c_\nu)\ \Wprod(\gamma-b_\nu)\ \Wprod(\delta-b_\nu)}}\,,
\]
in der \(\varkappa_1\) ein Exponentialfaktor ist.

Diese Darstellung genügt, um durch Vertauschungen und Produktbildungen alle Quotienten der Form
\[
\sqrt[4]{\frac{(a-b)\,(c-d)}{(a-c)\,(b-d)}}\,,
\]
wo \(a, b, c, d\) irgend vier verschiedene aus den \(2p+2\) Verzweigungswerten vorstellen, durch Thetaquotienten für die Nullwerte der Argumente auszudrücken. Denkt man noch eine lineare gebrochene Substitution zwischen \(z\) und \(z'\) ausgeführt, wobei der letztere Quotient in
\[
\sqrt[4]{\frac{(a'-b')\,(c'-d')}{(a'-c')\,(b'-d')}}
\]
übergehe, und nimmt drei der Größen \(a', b', c', d'\) als \(0, 1, \infty\) an, so erhält man die Ausdrücke für die Moduln der hyperelliptischen Funktion.

{\small [Ausgerechnet wird, mit Hilfe der Definition von \(\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v)\) (Seite 8)
\begin{align*}
\varkappa^{\prime 2}&=\varkappa^2 j,\\
\varkappa_1&=\sqrt{j}\cdot e^{\frac{1}{2}\pi i\sum\limits_{\mu}\varepsilon_\mu^{(\alpha)-(\beta)}\cdot\varepsilon_\mu^{\prime\Wsum(b_\nu)-\Wsum(c_\nu)}}\,,\\
\varkappa^2&=e^{-\frac{1}{2}\left(\sum\limits_{\mu,\mu'}\right)^2a_{\mu,\mu'}\varepsilon_\mu^{(n+\Wsum b_\nu)}\cdot\varepsilon_{\mu'}^{(n+\Wsum b_\nu)}+\frac{1}{2}\left(\sum\limits_{\mu,\mu'}\right)^2a_{\mu,\mu'}\varepsilon_\mu^{(n+\Wsum c_\nu)}\cdot\varepsilon_{\mu'}^{(n+\Wsum c_\nu)}}\,,\\
j&=e^{\frac{1}{2}\pi i\sum\limits_{\mu}\varepsilon_\mu^{(\alpha-\beta+\gamma-\delta)}\cdot\varepsilon_\mu^{\prime(\alpha-\beta+\gamma-\delta-2\Wsum c_\nu-2n)}}\cdot]
\end{align*}\par}

\begin{center}
\RDest{hist-18098}\textls{Fortsetzung: 6. Thetaquotienten mit beliebigen Argumenten.}
\end{center}

\textit{(10. März:)}

Seien \((s_1, z_1), (s_2, z_2), \Wcdots{3}, (s_p, z_p)\) irgend \(p\) Punkte von \(F(s, z)=0\), und \(u_\mu^{(1)}, u_\mu^{(2)}, \Wcdots{3}, u_\mu^{(p)}\) die zugehörigen Werte von \(u_\mu\). \(a, b\) seien irgend zwei Verzweigungspunkte. So kann man den Quotienten
\[
\frac{\vartheta\left(\sum\limits_{\nu=1}^{p}u_1^{(\nu)}-u_1(a), \Wcdots{3}\right)}{\vartheta\left(\sum\limits_{\nu=1}^{p}u_1^{(\nu)}-u_1(b), \Wcdots{3}\right)}\,e^{-\sum\limits_{\nu,\mu}\varepsilon_\mu^{(a)-(b)}u_\mu^{(\nu)}}\,,
\]
wo
\[
u_\mu(a)-u_\mu(b)=\frac{1}{2}\,\varepsilon_\mu^{\prime(a)-(b)}\cdot\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(a)-(b)}a_{\mu,\mu'},
\]
algebraisch ausdrücken durch die Werte \((s_1, z_1,), \Wcdots{3}, (s_p, z_p)\).%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0630}{I}{48}\WHead{L}{48}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0630}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0630}{48}}%
Als Funktion von \((s_1, z_1)\) verschwindet der Zähler dieses Ausdrucks in \(a\) und in den \(p-1\) Punkten \((s_2', z_2'), \Wcdots{3}, (s_p', z_p')\), für welche
\[
\sum_{\nu=2}^{p}u_\mu^{\prime(\nu)}\equiv-\sum_{\nu=2}^{p}u_\mu^{(\nu)}\,.
\]
Die Punkte \((s_2, z_2), \Wcdots{3}, (s_p, z_p), (s_2', z_2'), \Wcdots{3}, (s_p', z_p')\) sind mit einander durch eine Funktion \(\varphi\) verknüpft; daher wird in unserem hyperelliptischen Falle \(z_\nu'=z_\nu\), während \(s_\nu'\) die von \(s_\nu\) verschiedene Wurzel von \(F(s, z_\nu)=0\) wird. Ebenso verschwindet der Nenner des Quotienten, als Funktion von \((s_1, z_1)\), in \(b\) und denselben \(p-1\) Punkten \((s_\nu', z_\nu')\). Der Quotient wird daher zu
\[
A\sqrt{\frac{z_1-a}{z_1-b}}
\]
und wegen der Symmetrie in den \(p\) Punkten \((s_\mu, z_\mu)\) zu
\[
B\sqrt{\dfrac{\WRprod\limits_{\nu=1}^{p}(z_\nu-a)}{\WRprod\limits_{\nu=1}^{p}(z_\nu-b)}}\,,
\]
wo \(B\) von den \(z_\nu\) unabhängig wird und nach der früheren Methode zu bestimmen ist. Zu dem Zwecke teile man hier die \(2p+2\) Verzweigungspunkte in drei Gruppen von einander verschiedener:
\[
a, b;\quad c_1, \Wcdots{3}, c_p;\quad d_1, \Wcdots{3}, d_p;
\]
indem man für die \(z_\nu\) einmal die \(c_\nu\), dann die \(d_\nu\) einsetzt, erhält man
\begin{align*}
B\sqrt{\dfrac{\WRprod(c_\nu-a)}{\WRprod(c_\nu-b)}}&=\frac{\vartheta\left(\sum\limits_{\nu}u_1(c_\nu)-u_1(a), \Wcdots{3}\right)}{\vartheta\left(\sum\limits_{\nu}u_1(c_\nu)-u_1(b), \Wcdots{3}\right)}\,e^{-\sum\limits_{\nu,\mu}\varepsilon_\mu^{(a)-(b)}u_\mu(c_\nu)}\,,\\
B\sqrt{\dfrac{\WRprod(d_\nu-a)}{\WRprod(d_\nu-b)}}&=\frac{\vartheta\left(\sum\limits_{\nu}u_1(d_\nu)-u_1(a), \Wcdots{3}\right)}{\vartheta\left(\sum\limits_{\nu}u_1(d_\nu)-u_1(b), \Wcdots{3}\right)}\,e^{-\sum\limits_{\nu,\mu}\varepsilon_\mu^{(a)-(b)}u_\mu(d_\nu)}\,;
\end{align*}
und da
\[
\sum_{\nu}u_\mu(c_\nu)+\sum_{\nu}u_\mu(d_\nu)+u_\mu(a)+u_\mu(b)\equiv0\Wmod{\text{Perioden}},
\]
so wird durch Multiplikation \(B\) algebraisch erhalten in der Form:
\[
B=h\sqrt[4]{\dfrac{\WRprod\limits_{b'}(b-b')}{\WRprod\limits_{a'}(a-a')}}\,,
\]
wo unter \(a'\) alle Verzweigungspunkte außer \(a\) selbst, unter \(b'\) alle%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0631}{I}{49}\WHead{R}{49}{der Integrale algebraischer Differentialien.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{4}}%
\Folio{N-0631}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0631}{49}}%
solche außer \(b\) selbst verstanden sind, \(h\) ein Exponentialfaktor [der noch die Moduln enthält].

Die hier vorkommenden Größen der Art
\[
\frac{\sqrt{\displaystyle\WRprod\limits_{\nu=1}^{p}(z_\nu-a)}}{\sqrt[4]{\displaystyle\WRprod\limits_{a'}(a-a')}}
\]
sind diejenigen, welche \textls{Weierstraß} vorzugsweise „Abelsche Funktionen“ nennt („Zur Theorie der Abelschen Funktionen“, Formel (2), Crelles J., Bd.\,47). Es verhalten sich nämlich, bei festen \(z_1, \Wcdots{3}, z_p\), diese Ausdrücke wie die entsprechenden Thetafunktionen
\[
\vartheta\left(\sum_{\nu=1}^{p}u_1^{(\nu)}-u_1(a), \Wcdots{3}\right),
\]
bis auf Exponentialfaktoren; um diese letzteren auszurechnen und zu beseitigen, müßte man die Charakteristiken der Thetafunktionen einführen und hierzu die Integrale alle von dem festen Verzweigungspunkte \(a_0\) an nehmen, für welchen dem Ausdruck \(\sqrt{(z-a_0)^{p-1}}\) die Charakteristik \((n)\) zugelegt wurde (S.\,40). Der Quotient, von dem wir ausgingen (S.\,47), erhielte dann die Form
\[
\dfrac{\vartheta(n+a)\left(\sum\limits_{\nu=1}^{p}[u_1^{(\nu)}-u_1(a_0)], \Wcdots{3}\right)}{\vartheta(n+b)\left(\sum\limits_{\nu=1}^{p}[u_1^{(\nu)}-u_1(a_0)], \Wcdots{3}\right)}.
\]
Übrigens gibt auch \textls{Weierstraß} die mit vierten Wurzeln der Einheit zusammenhängenden Faktoren nicht näher an, sondern läßt sie noch unbestimmt, wird sie aber wohl später hinzufügen. Ferner war beim hyperelliptischen Fall, den er allein behandelt, kaum Veranlassung, die vollständigen Ausdrücke für alle \(f(\overset{m}{z})\,{\displaystyle\WRprod\nolimits^{p-1-2m}}(z-a)\Sic{137}\) einzuführen.

Auf den allgemeinen, nicht-hyperelliptischen, Fall lassen sich die \textls{Weierstraß}schen Formeln nicht verallgemeinern. Dann lassen sich die Thetaquotienten nicht als Produkte von Funktionen der einzelnen Variabeln, sondern nur als Quotienten von Determinanten aus Funktionen von je einer Variabeln darstellen, also durch viel kompliziertere Ausdrücke. Diese letzteren einzelnen Funktionen von einer Variabeln zeichnen sich alsdann schon so aus, daß eine besondere Benennung nötig wird; und wir haben sie früher (also in anderem Sinne als dem \textls{Weierstraß}schen) „Abelsche Funktionen“ genannt.

Wir haben auch noch die Konstanten in den Thetarelationen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0632}{I}{50}\WHead{L}{50}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0632}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0632}{50}}%
vollständig zu bestimmen; und gerade hierbei wird die Betrachtung der \textit{hyperelliptischen} Funktionen von wesentlichem Nutzen sein. Insbesondere haben wir im allgemeinen Falle \(p=3\) die Relationen zwischen den \(\vartheta'_\mu(0, \Wcdots{3})\) und den \(\vartheta(0, \Wcdots{3})\) (S.\,34--35) übersichtlich zu entwickeln.

\begin{center}
\RDest{hist-18179}\textls{Fortsetzung: 7. Beweis des vorausgesetzten Satzes} (S.\,39).
\end{center}

\textit{(11. März:)}

Zur Ausfüllung der bei dem Satze (S.\,39) gelassenen Lücke sollen die Charakteristiken mit Bezug auf eine \textit{gegebene} Querschnittzerlegung für den hyperelliptischen Fall wirklich bestimmt werden.

Als bestimmte Zerlegung der die \(z\)-Ebene zweifach bedeckenden Fläche \(T\), mit den Verzweigungspunkten
\[
a_0, a_1, \Wcdots{3}, a_{2p+1},
\]
nehmen wir folgende: man verbinde die Punkte in der genannten Ordnung, zuletzt auch \(a_{2p+1}\) durch das Unendliche mit \(a_0\), durch eine Linie. Auf beiden Seiten der Linie sind die Blätter von \(T\) unverzweigt; die Verbindung wechselt bei jedem Verzweigungswerte. Abwechselnd findet also Kreuzung der Blätter statt, so etwa zwischen \(a_1-a_2, a_3-a_4, \Wcdots{3}, a_{2p+1}-a_0\), während zwischen \(a_2-a_3, a_4-a_5, \Wcdots{3}, a_0-a_1\) keine Kreuzung vorhanden ist. Zur Zerlegung von \(T\) in eine einfach zusammenhängende Fläche \(T'\) seien die Querschnitte
\[
{a_1}', \Wcdots{3}, {a_p}', \quad {b_1}', \quad {b_2}', \Wcdots{3}, {b_p}'
\]
bezw. um
\[
\begin{gathered}
a_1-a_2, \Wcdots{3}, a_{2p-1}-a_{2p},\\
a_2-a_3-\Wcdots{3}-a_{2p+1}, \quad a_4-a_5-\Wcdots{3}-a_{2p+1}, \Wcdots{3}, a_{2p}-a_{2p+1}
\end{gathered}
\]
gezogen.

Wir benutzen zunächst die Definition der Gruppencharakteristiken durch Integralsummen:
\[
u_\mu(a_\nu)-u_\mu(a_0)=\frac{1}{2}\,\varepsilon_\mu^{\prime\,a_\nu}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu,\mu'}^{a_\nu}\Sic{138}a_{\mu,\mu'}.
\]
Wendet man diese Definition auf ein beliebiges Integral erster Gattung
\[
w=\alpha_1u_1+\alpha_2u_2+\Wcdots{3}+\alpha_pu_p+\text{const.}
\]
an, so wird
\[
w(a_\nu)-w(a_0)=\frac{1}{2}\sum_{\mu}\varepsilon_\mu^{\prime\,\nu}k^{(\mu)}+\frac{1}{2}\sum_{\mu}\varepsilon_\mu^{\nu}l^{(\mu)},
\]
wo die \(\varepsilon_\mu^{\nu}, \varepsilon_\mu^{\prime\,\nu}\) ganze Zahlen sind und wo die \(k^{(\mu)}, l^{(\mu)}\) die Periodizitätsmoduln von \(w\) am Querschnitte \(a'_\mu\), bezw. \(b'_\mu\) vorstellen.

Um die Wertänderung eines Integrals \(w\) auf einem in \(T'\) laufenden Weg zwischen zwei Punkten von \(T'\) zu erhalten, kann man auch einen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0633}{I}{51}\WHead{R}{51}{der Integrale algebraischer Differentialien.}\WSig{}{4*}}%
\Folio{N-0633}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0633}{51}}%
nicht in \(T'\) verlaufenden Weg zwischen denselben Punkten wählen, wenn man dabei die sprunghaften Änderungen an den Querschnitten mitnimmt. Insbesondere drückt sich so der Wert des Integrals zwischen zwei Verzweigungspunkten \(a_0\) und \(a_\nu\), auf einem in \(T'\) verlaufenden Wege, aus als der negativ genommene Wert desselben Integrals auf demselben Wege, aber je im anderen Blatt von \(T\) durchlaufen. Auf letzterem Wege liefert jede Überschreitung eines Querschnittes von \(T'\) den bezüglichen Periodizitätsmodul als Beitrag zum Integral. Führt man dies für die einzelnen Integrale \(u_1, \Wcdots{3}, u_p\) aus, so ergibt sich für die Wege von \(a_0\) bis \(a_{2\nu-1}\), bezw. \(a_{2\nu}\):
\[
\begin{array}{cr@{}l}
\text{Charakteristik} & (a_{2\nu-1}) & {}=\left(\binom{1}{0}^{\nu-1}\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p-\nu}\right),\\[2ex]
\text{„} & (a_{2\nu}) & {}=\left(\binom{1}{0}^{\nu-1}\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p-\nu}\right),
\end{array}
\]
wo \(\binom{1}{0}^{\nu-1}\) die \((\nu-1)\)-malige Wiederholung von \(\genfrac{}{}{0pt}{}{1}{0}\) bedeutet.\WMark{(\textsuperscript{28})}

Ganz dasselbe erhält man, wenn man die Definition der Gruppencharakteristiken durch Querschnittsfaktoren benutzt.

Ist nun der zu beweisende Satz richtig, so muß eine Charakteristik \((n)\) existieren, derart daß
\[
(n)+\sum^{p+m}(a_\nu)
\]
gerade ist für \(m\equiv 0\) oder 1, ungerade für \(m\equiv 2, 3\Wmod{4}\).

Wir nehmen an, der Lehrsatz sei bewiesen für Charakteristiken aus bloß \(p\) Gliedern, und beweisen ihn dann für solche aus \(p+1\) Gliedern. Für \(p=1\), wo \((a_1)=\binom{0}{1}\), \((a_2)=\binom{1}{1}\), \((n)=\binom{1}{1}\), gilt aber der Satz. Die \(p\)-gliedrigen Charakteristiken setzen wir aus
\[
(n);\ (a_1), (a_2), \Wcdots{3}, (a_{2p}),
\]
die \((p+1)\)-gliedrigen entsprechend aus
\[
(n');\ ({a_1}'), ({a_2}'), \Wcdots{3}, (a'_{2p+2})
\]
zusammen. Dabei sollen die \(2p+2\) Charakteristiken \((a')\) aus den \(2p\) Charakteristiken \((a)\) entstehen, indem man

1) vor alle \((a)\) das Glied \(\genfrac{}{}{0pt}{}{1}{0}\) setzt,

2) die zwei Charakteristiken \(\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)\), \(\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\) hinzunimmt.

\noindent Das gesuchte \((n')\) ist dann, wie wir zeigen wollen, von der Form anzunehmen:
\[
(n')=\left(\genfrac{}{}{0pt}{}{\varepsilon}{\varepsilon'}n\right).
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0634}{I}{52}\WHead{L}{52}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0634}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0634}{52}}%
Ist nämlich zunächst
\[
(a')=\left(\genfrac{}{}{0pt}{}{1}{0}a\right),
\]
so wird \(\sum\limits^{p}(a')=\left(\genfrac{}{}{0pt}{}{p}{0}\sum\limits^{p}a\right)\), und
\[
(n')+\sum^{p}(a')=\left(\genfrac{}{}{0pt}{}{\varepsilon+p}{\varepsilon'}(n+\sum^{p}a)\right);
\]
da aber, nach Annahme,
\[
(n)+\sum^{p}(a)\equiv 0\Wmod{2},
\]
so wird, wie es sein soll:
\[
(n')+\sum^{p}(a')\equiv 1\Wmod{2},
\]
sobald \(\varepsilon+p\) und \(\varepsilon'\) beide \(\equiv 1\Wmod{2}\) genommen werden. Wir nehmen also
\[
(n')=\left(\genfrac{}{}{0pt}{}{p+1}{1}n\right).
\]

Benutzt man nun dieses \((n')\) für alle möglichen Kombinationen der \((a')\), so gilt der Satz. In der Tat: für die Frage, ob
\[
(n')+\sum^{p+1+m}(a')\;\genfrac{}{}{0pt}{1}{\text{gerade,}}{\text{ungerade,}}\quad\text{wenn }m\equiv\genfrac{}{}{0pt}{1}{0, 1}{2, 3}\Wmod{4},
\]
sind vier Fälle zu betrachten:

1) die \((a')\) der Summe sind alle von der Form \(\left(\genfrac{}{}{0pt}{}{1}{0}a\right)\);

2) eines der \((a')\) der Summe hat die Form \(\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)\);

3) eines der \((a')\) hat die Form \(\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\);

4) zwei der \((a')\) sollen von den letzteren beiden Formen sein.

\noindent Im Fall 1) wird
\[
(n')+\sum^{p+1+m}(a')=\left(\genfrac{}{}{0pt}{}{p+1+p+1+m}{1}(n+\sum^{p+1+m}a)\right)\equiv\left(\genfrac{}{}{0pt}{}{m}{1}(n+\sum^{p+1+m}a)\right),
\]
und der Satz ist für alle Werte von \(m\) erfüllt; in den Fällen 2), 3), 4) wird bezw.
\[
\begin{aligned}
&(n')+\sum^{p+m}(a')+\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)\equiv\left(\genfrac{}{}{0pt}{}{m+1}{0}(n+\sum^{p+m}a)\right),\\
&(n')+\sum^{p+m}(a')+\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\equiv\left(\genfrac{}{}{0pt}{}{m}{0}(n+\sum^{p+m}a)\right),\\
&(n')+\sum^{p+m-1}(a')+\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)+\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\equiv\left(\genfrac{}{}{0pt}{}{m+1}{1}(n+\sum^{p+m-1}a)\right),
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0635}{I}{53}\WHead{R}{53}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0635}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0635}{53}}%
\noindent und auch hier ist der Satz für alle \(m\) erfüllt. Daher gilt der Satz für \(p+1\). Nach dem Gesetz, nach dem \((n')\) aus \((n)\) gebildet wurde, wird zugleich
\[ (n) = \begin{pmatrix} p, & p-1, & \Wcdots{3}, & 1\\ 1, & 1, & \Wcdots{3}, & 1 \end{pmatrix}, \]
\noindent mit abwechselnden Gliedern \(\genfrac{}{}{0pt}{}{0}{1}\) und \(\genfrac{}{}{0pt}{}{1}{1}\), dem Schlußglied \(\genfrac{}{}{0pt}{}{1}{1}\); so z. B. für \(p=3\) und 4:
\[ (n) = \begin{pmatrix} 1 & 0 & 1\\ 1 & 1 & 1 \end{pmatrix}, \quad \text{bezw.} \quad \begin{pmatrix} 0 & 1 & 0 & 1\\ 1 & 1 & 1 & 1 \end{pmatrix}. \]

Zur Auffindung dieses bestimmten Ausdrucks \((n)\) brauchte man übrigens gar nicht auf die Integrale zurückzugehen, da leicht zu zeigen ist, daß \((n)\) durch seine früher genannten Eigenschaften schon völlig gegeben ist.\WMark{(\textsuperscript{29})} Die Folge ist, daß diese Systeme von Charakteristiken nicht nur für die hyperelliptischen, sondern für die \textit{allgemeinen Abelschen Funktionen} verwendbar sind. So haben wir für \(p=3\) solche sechs Gruppencharakteristiken \((a_1), \Wcdots{3}, (a_6)\), nämlich
\[ (p), (q), (r), (d'), (e'), (f') \]
\[ [\text{mit}\ \ (g') \equiv (p) + (q) + (r) + (d') + (e') + (f')] \]
\noindent aufgestellt, daß alle Gruppencharakteristiken sich aus ihnen zusammensetzen lassen; und dann wurde \((n)\) so bestimmt, daß die Charakteristiken
\[ (n) + \sum^{1} (a_\nu),\ (n) + \sum^{2} (a_\nu),\ (n) + \sum^{5} (a_\nu),\ (n) + \sum^{6} (a_\nu) \qquad \text{ungerade,} \]
\[ (n),\ \ (n) + \sum^{3} (a_\nu), \quad (n) + \sum^{4} (a_\nu) \quad \text{gerade} \]
\noindent waren. Dies war früher durch \textit{Induktion} [aus den Gruppen von Paaren Abelscher Funktionen] gefunden; zugleich waren die den Gruppencharakteristiken zugeordneten halben Perioden auch ihrem Werte nach durch Integralsummen völlig bestimmt (S. 13--15, 27--30).

\RDest{hist-18329}\textls{Fortsetzung: 8. Ergänzung der allgemeinen Entwicklungen bei} \(p=3\) \textls{durch die für den hyperelliptischen Fall geltenden.}

\textit{(11. März:)}

Wir betrachten den hyperelliptischen Fall \(p=3\):
\[ w = \int \frac{\varphi(\overset{2}{z})\,dz}{\sqrt{\{(z-a)(z-b)(z-c)(z-d)(z-e)(z-f)(z-g)(z-h)\}}}; \]
\noindent mit den Abelschen Funktionen \(\sqrt{(z-a)(z-b)}\), wo für \(a, b\) irgend zwei verschiedene von den acht Verzweigungspunkten zu nehmen sind,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0636}{I}{54}\WHead{L}{54}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0636}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0636}{54}}%
und \(f(\overset{1}{z})\). Den ersteren 28 Funktionen entsprechen die 28 ungeraden Charakteristiken, der letzteren aber eine gerade Charakteristik und eine gerade Thetafunktion, die für die Nullwerte der Argumente verschwindet. Unter den 36 geraden Thetafunktionen werden also in unserm Falle für die Nullwerte der Argumente eine verschwinden, die übrigen von Null verschieden sein.

Umgekehrt: wenn eine der 36 geraden Thetafunktionen für die Nullwerte der Argumente verschwindet, so wird durch diese Thetafunktionen das Umkehrproblem der hyperelliptischen Integrale gelöst. Sei nämlich, für \((n)\) gerade,
\[ \vartheta(n)(0, 0, 0) = 0; \]
\noindent so muß
\[ \vartheta(u_1 - u_1' - e_1, \Wcdots{3}), \]
\noindent wo
\[ e_\mu = \frac{1}{2} \sum \varepsilon_{\mu}^{\prime n} \pi i + \frac{1}{2} \sum_{\mu'} \varepsilon_{\mu'}^{n} a_{\mu,\mu'}, \]
\noindent so verschwinden für \((s, z) = (s_1, z_1)\), daß die Kongruenzen
\[ (e_1, \Wcdots{3}) \equiv \left(\sum_{\nu=1}^{2} u_1^{(\nu)}, \Wcdots{3}\right) \]
\noindent auf zwei, und damit auf unendlich viele Weisen, erfüllt werden können (s. S. 43). Es existiert also eine Funktion, die für zwei Werte unendlich groß und unendlich klein wird: was eben der hyperelliptische Fall ist. Dieser Fall ist also für \(p=3\) notwendige und hinreichende Bedingung, daß eine gerade Thetafunktion für die Nullwerte der Argumente zu Null wird.

Die Funktion, welche in je zwei Punkten \(0^1\) und \(\infty^1\) wird, wäre
\[ \frac{\vartheta_1'(n)(u_1 - u_1', \Wcdots{3})}{\vartheta_2'(n)(u_1 - u_1', \Wcdots{3})} \cdot \WMark{(\textsuperscript{30})} \]

Für den hyperelliptischen Fall \(p=3\) zerfallen die 63 „Gruppen“ von Paaren Abelscher Funktionen in zwei Kategorien:

a) Produkte von zwei eigentlichen Abelschen Funktionen, von der Form\hfil\break\(\sqrt{(z-a)(z-b)\times(z-c)(z-d)}\), wo \(a, b, c, d\) alle von einander verschieden sind;

b) \((z-\alpha)\sqrt{(z-a)(z-b)}\), wo \(a,b\) von einander verschieden sind.

In beiden Fällen bestimmen sich die sechs Zerlegungen jeder Gruppe leicht. Bei a), indem man einmal das Produkt von vier linearen Faktoren dreimal in Paare teilt, und ebenso das zur selben Gruppencharakteristik gehörige Produkt der vier übrigen linearen Faktoren: \(\sqrt{(z-e)(z-f)(z-g)(z-h)}\); bei b), indem man die sechs Paare%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0637}{I}{55}\WHead{R}{55}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0637}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0637}{55}}%
\(\sqrt{(z-a)(z-c)}\times\sqrt{(z-b)(z-c)}\), \(\sqrt{(z-a)(z-d)}\times\sqrt{(z-b)(z-d)}\), \(\Wcdots{3}\), \(\sqrt{(z-a)(z-h)}\times\sqrt{(z-b)(z-h)}\) bildet. Zu b) muß man hier noch
\[ (z-\alpha)\times\sqrt{(z-a)(z-b)} \]
\noindent hinzunehmen, als Produkt einer ungeraden Abelschen Funktion mit einer zur geraden Charakteristik \((n)\) gehörigen, noch zwei willkürliche Konstanten enthaltenden Abelschen Funktion \(\beta(z-\alpha)\).

Sei nun
\[ \vartheta(n)(0, 0, 0) = 0. \]
\noindent Wir fragen: welche Relation existiert zwischen den Charakteristiken zweier ungeraden Abelschen Funktionen, damit sie einen Faktor der Art \(\sqrt{z-a}\) gemeinschaftlich haben?

Seien die Charakteristiken derselben \((k)\) und \((l)\). Dann muß in der Gruppe \((k)+(l)\) nach b) die gerade Abelsche Funktion, die zu \((n)\) gehört, vorkommen, so daß der andere Faktor die Charakteristik \((n)+(k)+(l)\) haben wird. Also wird \((n)+(k)+(l)\) eine ungerade Charakteristik. Und umgekehrt: wenn \((n)+(k)+(l)\) ungerade ist, so haben \((k)\) und \((l)\) die verlangte Eigenschaft.

Drei ungerade Charakteristiken seien \((k), (l), (m)\). Die Bedingung, daß sie zu je zwei einen gemeinsamen Faktor haben, ist also, daß
\[ (k') = (n) + (l) + (m),\ (l') = (n) + (k) + (m),\ (m') = (n) + (k) + (l), \]
\noindent wobei
\[ (k') + (l') + (m') \equiv (n) \Wmod{2} \]
\noindent wird, alle ungerade seien.

Entweder haben dann \((k), (l), (m)\)

1) alle drei denselben Faktor, die Funktionen sind also von der Form
\[ \begin{gathered} \sqrt{\varphi_k} = \sqrt{(z-d)(z-a)}, \quad \sqrt{\varphi_l} = \sqrt{(z-d)(z-b)},\\ \sqrt{\varphi_m} = \sqrt{(z-d)(z-c)}; \end{gathered} \]
\noindent oder

2) die gemeinsamen Faktoren sind verschieden, die Funktionen werden von der Form
\[ \begin{gathered} \sqrt{\varphi_k} = \sqrt{(z-b)(z-c)}, \quad \sqrt{\varphi_l} = \sqrt{(z-a)(z-c)},\\ \sqrt{\varphi_m} = \sqrt{(z-a)(z-b)}, \end{gathered} \]
\noindent und es wird
\[ (n) + (k) + (l) \equiv (m) \equiv (m'),\ \text{u. s. w.}; \]
\noindent d. h. \((k'), (l'), (m')\) werden bezw. mit \((k), (l), (m)\) identisch oder nicht, je nachdem man im Fall 2) oder Fall 1) ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0638}{I}{56}\WHead{L}{56}{I. Vorlesungen über die allgemeine Theorie}}%
\Folio{N-0638}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0638}{56}}%
Im Fall 1) muß die Determinante
\[ \begin{vmatrix} \vartheta_1'(k) & \vartheta_2'(k) & \vartheta_3'(k)\\ \vartheta_1'(l) & \vartheta_2'(l) & \vartheta_3'(l)\\ \vartheta_1'(m) & \vartheta_2'(m) & \vartheta_3'(m) \end{vmatrix} = (k, l, m) = 0 \]
\noindent sein [da zwischen \(\varphi_k, \varphi_l, \varphi_m\) dann eine lineare homogene Beziehung stattfindet]. Daraus folgt:

\textit{Die Determinante} \((k,l,m)\) \textit{verschwindet, wenn} \(\vartheta(k'+l'+m')(0,0,0)=0\) \textit{ist, wo}
\[ (k') + (l') \equiv (k) + (l),\ \ (k') + (m') \equiv (k) + (m),\ \ (l') + (m') \equiv (l) + (m), \]
\noindent \textit{und} \((k'), (l'), (m')\) \textit{bezw. von} \((k), (l), (m)\) \textit{verschieden sind.}

Um daher alle Fälle zu erhalten, in welchen \((k, l, m) = 0\) ist, hat man von den drei Gruppen
\[ (k) + (l), \quad (k) + (m), \quad (l) + (m) \]
\noindent je alle fünf weiteren Zerlegungen zu bilden. Von irgend einer dieser Zerlegungen, etwa
\[ (k) + (l) \equiv (k') + (l') \]
\noindent wird \textit{eine} Charakteristik (bezw. Abelsche Funktion) \((k')\) in einer Zerlegung der Gruppe \((k)+(m)\) vorkommen:
\[ (k) + (m) \equiv (k') + (m'), \]
\noindent die andere Charakteristik \((l')\) in einer Zerlegung der dritten Gruppe \((l)+(m)\):
\[ (l) + (m) \equiv (l') + (m'), \]
\noindent so daß man auf diese Weise drei Abelsche Funktionen mit Charakteristiken \((k'), (l'), (m')\) erhält, deren Summe \(\equiv (n')\) sei.

\textit{So ergeben sich, den fünf Zerlegungen einer dieser drei Gruppen} \((k)+(l)\), \((k)+(m)\), \((l)+(m)\) \textit{entsprechend, fünf Thetafunktionen, von der Eigenschaft, daß das Verschwinden irgend einer derselben für die Nullwerte der Argumente eine hinreichende Bedingung dafür ist, daß die Determinante} \((k, l, m)\) \textit{verschwindet:}
\[ \vartheta(n_1),\ \vartheta(n_2),\ \Wcdots{3},\ \vartheta(n_5), \]
\noindent \textit{wo}
\[ (n_1) \equiv (k_1) + (l_1) + (m_1),\ \Wcdots{3},\ (n_5) \equiv (k_5) + (l_5) + (m_5), \]
\noindent \textit{und} \((k_\nu), (l_\nu), (m_\nu)\) \textit{eines der eben gefundenen fünf Systeme} \((k'), (l'), (m')\) \textit{vorstellt.}

Von diesen Bedingungen ist auch keine eine Folge der übrigen; und bildet man%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0639}{I}{57}\WHead{R}{57}{der Integrale algebraischer Differentialien.}}%
\Folio{N-0639}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0639}{57}}%
\[
\frac{(k,l,m)}{\displaystyle\WRprod_{\nu=1}^{5}\vartheta\,(k_\nu+l_\nu+m_\nu)\,(0,0,0)}\,,
\]

\noindent so erhält man eine Funktion der \(a_{\mu,\mu'}\), die für alle Wertsysteme der Thetamoduln endlich bleibt, also eine numerische Größe sein muß. Zum Beweis hat man für den allgemeinen Fall \(p=3\) zu zeigen, daß dieser Ausdruck eine algebraische Funktion der sechs Klassenmoduln \(\alpha,\beta,\gamma,\) \(\alpha',\beta',\gamma'\) ist und für alle Werte derselben endlich bleibt, also auch von diesen, daher auch von den sechs Thetamoduln, unabhängig wird. --- Durch Entwicklung nach den Potenzen der \(e^{a_{\mu,\mu'}}\) und Vergleichung der ersten Glieder erhält man dann leicht den Zahlenwert, \(=\pm 1\). --- Um zu zeigen, daß der Quotient von den sechs Klassenmoduln algebraisch abhängt, muß man zeigen, daß derselbe von der Querschnittzerlegung der Fläche \(T\) unabhängig ist. Dies geschieht, indem man statt der Thetaargumente lineare Funktionen dieser Größen nimmt, derart, daß das Periodizitätsmodulsystem dieselbe Form behält; also durch lineare Periodentransformation der Theta, die durch eine Reihe von Vertauschungen der Querschnitte erzielt werden kann (vgl. \textls{Meissel}, Cr. J. 48).

In der Beziehung
\[
(k,l,m)=\pm\WRprod_{\nu=1}^{5}\vartheta\,(n_\nu)\,(0,0,0)
\]

\noindent sind alle Relationen zwischen den \(\vartheta'(a)\) und \(\vartheta(b)\) enthalten; und die Beziehung wäre auch direkt durch Ausmultiplizieren, mit Hilfe der Theorie der ternären quadratischen Formen, beweisbar, was auch den Faktor \(\pm 1\) genauer bestimmte.

\textls{Folgerung}. Wir benutzen im allgemeinen Fall \(p=3\) wieder die Bezeichnungen (S. 14):
\begin{gather*}
(p),(q),(r),\quad (d'),(e'),(f'),(g'),\\
(p)+(q)+(r)+(d')+(e')+(f')+(g')=0;\\
(n),(n)+(d')=(d),\ (n)+(e')=(e),\ (n)+(f')=(f),\ (n)+(g')=(g).
\end{gather*}

Man kann leicht die linearen homogenen Relationen zwischen den Quadraten von irgend vier Abelschen Funktionen, von den Charakteristiken
\[
(n)+(p),\quad (n)+(q),\quad (n)+(r),\quad (n)+(d'),
\]

\noindent für welche die Summe je dreier gerade ist, bilden. Denn da
\[
\varphi_{n+p}=\vartheta_1{}'(n+p)\cdot x'+\vartheta_2{}'(n+p)\cdot y'+\vartheta_3{}'(n+p)\cdot z'
\]

\noindent u.\,s.\,w. (s. S. 33, wo \(x',y',z'\) definiert sind), so braucht man aus den vier Ausdrücken für \(\varphi_{n+p},\varphi_{n+q},\varphi_{n+r},\varphi_{n+d'}\) nur \(x',y',z'\) zu eliminieren%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0640}{I}{58}\WHead{L}{58}{I. Vorlesungen über die allgem. Theorie der Integrale algebr. Differentialien.}}%
\Folio{N-0640}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0640}{58}}%
(S. 33) und die entstehenden Determinantenkoeffizienten der Art \((k,l,m)\) durch Produkte von Thetafunktionen für die Nullwerte auszudrücken. Entwickelt man so, indem man
\[
(k)=(n)+(p),\quad (l)=(n)+(q),\quad (m)=(n)+(r)
\]

\noindent setzt, die Zerlegungen der Gruppen
\[
(p)+(q),\quad (p)+(r),\quad (q)+(r),
\]

\noindent so ergibt sich, außer der Zerlegung \((n+p)+(n+q)\) der ersteren, noch:
\begin{gather*}
(p)+(q)\equiv(n+p+r)+(n+q+r)\\
\equiv(n+p+d')+(n+q+d')\equiv\Wcdots{3}\equiv(n+p+g')+(n+q+g'),
\end{gather*}

\noindent wonach die fünf Systeme von Charakteristiken \((k'),(l)\Sic{139},(m')\) bezw. werden:
\begin{gather*}
(n+q+r),\quad (n+p+r),\quad (n+p+q),\ \text{mit Summe}\ n_1=(n), \tag*{1.}\\
(n+p+d'),\quad (n+q+d'),\quad (n+r+d'), \tag*{2.}\\
\text{mit Summe}\ (n_2)=(n+p+q+r+d')\equiv(e+f+g),\\
\text{\Wrowdots{16}{.6\linewidth}}\\
(n+p+g'),\quad (n+q+g'),\quad (n+r+g'), \tag*{5.}\\
\text{mit Summe}\ (n_5)=(n+p+q+r+g')\equiv(d+e+f).
\end{gather*}

\noindent Daher wird
\begin{gather*}
(n+p,n+q,n+r)\\
=\pm\vartheta(n)\ \vartheta(e+f+g)\ \vartheta(d+f+g)\ \vartheta(d+e+g)\ \vartheta(d+e+f),
\end{gather*}

\noindent woraus durch Vertauschungen von \(p,q,r,\ d',e',f',g'\) sich die übrigen Determinanten bis aufs Vorzeichen ergeben.

Die so gefundene Relation zwischen \(\varphi_{n+p},\varphi_{n+q},\varphi_{n+r},\varphi_{n+d'}\) muß identisch werden, wenn die \(\varphi_{n+p}\) u.\,s.\,w. wieder durch ihre Ausdrücke in \(x',y',z'\) ersetzt werden; aber die hierzu nur nötigen Relationen zwischen den \textit{Verhältnissen} von Determinanten der Form \((k,l,m)\) und den Quotienten von Thetaprodukten für die Nullwerte sind schon durch das \textit{Additionstheorem} leicht zu beweisen, nach dem von \textls{Jacobi} und \textls{Rosenhain} für \(p=1\), bezw. 2 gegebenen Verfahren. Man hat nur das Additionstheorem selbst durch einfache Rechnung an den Thetareihen herzustellen. Daraus folgen dann schon die früher (S. 34, 35) gegebenen vollständigen Ausdrücke der Klassenmoduln durch die Thetaprodukte.

Von diesem Gesichtspunkte aus sind folgende Schriften zu nennen: Preisschrift von \textls{Rosenhain}, in den Mém. Sav. Étrangers XI, 1851, über die ultraelliptischen Funktionen, auch die erweiterten elliptischen Funktionen umfassend; \textls{Göpel}, Crelles Journal 35.\WMark{(\textsuperscript{31})}

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0641}{I}{59}\WHead{N}{}{}}%
\Folio{N-0641}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0641}{59}}%
\begin{center}\large \RDest{hist-18511}Anmerkungen.\end{center}

(1) (Zu Seite 1.) Die Vorlesung begann mit der Überführung einer quadratischen Form in eine Summe von Quadraten und mit dem bekannten einfachen Beweis des Trägheitsgesetzes der quadratischen Formen. Zu letzterem Beweis machte Riemann die für die Geschichte dieses Gesetzes nicht unwichtige Bemerkung (Minnigerodesches Heft, 30. Okt. 1861): „Der Beweis rührt von \textls{Gauß} her, aus der Vorlesung über die Methode der kleinsten Quadrate“ [von Riemann wohl im Wintersemester 1846/47 gehört]; „in der Vorlesung hat ihn \textls{Gauß} an die Spitze gestellt, niemals aber in der Abhandlung gebracht, weil er überall die Maxime hat, das Gerüst abzubrechen, nur das Gebäude stehen zu lassen.“ Vgl. übrigens Gauß, Disquisitiones arithmeticae, Nr. 271.

(2) (Zu Seite 1.) Mitgeteilt aus dem Rochschen und Minnigerodeschen Heft; auch noch in dem Hattendorffschen Heft enthalten. Das Prinzip ist, für \(n=2\), schon von Herrn Prym in dessen „Untersuchungen über die Riemannsche Thetaformel und die Riemannsche Charakteristikentheorie“ (Leipzig, Teubner 1882), Abh. I, Art. 2 --- als (s. dessen Vorrede) von Riemann herrührend und von demselben in einer Vorlesung als ein für die Theorie der Thetafunktionen fundamentales bezeichnet --- mitgeteilt.

(3) (Zu Seite 4.) Die Mitteilungen über die Vorlesungen vom 13. Nov. 1861---24. Jan. 1862 sind den Heften von Prym und Minnigerode entnommen.

(4) (Zu Seite 5.) Cf. G. Rochs Note von 1864 „Über die Doppeltangenten an Kurven vierter Ordnung“, Crelles Journal Bd. 66 (1866), S. 97---120. Der erste Paragraph „Riemannsche Sätze; gerade und ungerade \(\vartheta\); Begriff der Abelschen Funktionen“ dieser Note war im wesentlichen Riemanns Vorlesung von 1861/62 entnommen; dabei ist der unvollständige Beweis Rochs auf S. 99 durch Art. 26 der Th. A. F. zu ersetzen.

(5) (Zu Seite 5.) Rochs Wiedergabe (s. die unter (4) zitierte Note, S. 101---103) ist hier nach den Heften von Roch, Prym und Minnigerode etwas umgestellt. Vgl. Pryms „Neue Theorie der ultraelliptischen Funktionen“ von 1863 (Denkschriften der Wiener Akad., Bd. XXIV, 1864; zweite Ausgabe, mit nachträglichen Bemerkungen und neuen Tafeln, Berlin, Mayer u. Müller 1885; sowie Dissertation, Berlin 1863), \S~15; ferner dessen „Zur Theorie der Funktionen in einer zweiblättrigen Fläche“ (Denkschr. der Schweizerischen Naturf. Ges. Bd. XXII, Zürich 1866; Separatabzüge bei Mayer u. Müller, Berlin), Art. 11, 12, S. 27---30.

(6) (Zu Seite 6.) Die Bezeichnung der Thetafunktion und der Größen \(\varepsilon,\varepsilon'\) ist in völliger Übereinstimmung mit Riemanns Werken, 2. Aufl., XXXI, p. 488 (1. Aufl., XXX, p. 457) und mit Rochs unter (4) angeführter Abhandlung angenommen, während in Riemanns Vorlesung die Größen \(\varepsilon,\varepsilon'\) untereinander%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0642}{I}{60}\WHead{L}{60}{Anmerkungen.}}%
\Folio{N-0642}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0642}{60}}%
vertauscht waren; sie stimmt mit den Bezeichnungen von Prym (Anm. 5) bis auf die Vorzeichen.

(7) (Zu Seite 8.) Vgl. zu dieser, aus dem Minnigerodeschen Heft gegebenen Darstellung die teilweise davon abweichende in Riemanns Werken, „Zur Theorie der Abelschen Funktionen für den Fall \(p=3\)“, 2. Aufl., XXXI, S. 487---489 (1. Aufl., XXX, S. 456---458) und in Rochs Aufsatz (s. Anm. (4)), \S~1; s. ferner auch Pryms erste Abhandlung (s. Anm. (5)), \S\S~16, 17.

(8) (Zu Seite 11.) Diese Einleitung zu der erst vom 7. März 1862 an ausgeführten Behandlung der Abelschen Funktionen im hyperelliptischen Fall ist hier nach dem Minnigerodeschen Hefte wiedergegeben.

(9) (Zu Seite 13.) Seite 13---23 nach den drei Heften.

(10) (Zu Seite 14.) Die „Bemerkung“ fehlt in den beiden Ausgaben von Riemanns Werken. Aber die darin enthaltene Betrachtung ist sehr beachtenswert. Denn sie zeigt noch deutlicher, als schon die S. 10 dieser Nachträge mitgeteilte doppelte Zuordnung der Abelschen Funktionen zu Thetafunktionen, daß Riemann die \(2^6-1\) Gruppencharakteristiken scharf von den \(2^6\) Charakteristiken von Thetafunktionen unterschieden hat, indem er \textit{nur} die letzteren in ungerade und gerade einteilte. Die genauere Charakterisierung der 7 Gruppencharakteristiken, mit der Summe 0: \(d',\ e'\ f',\ g',\ p,\ q,\ r\) findet sich bei Riemann --- wenigstens, was drei derselben \(p,\ q,\ r\) betrifft (s. XXXI, S. 498 und 500; 1. Aufl., XXX, S. 467, 468) --- dahin gegeben: ihre je 6 Zerlegungen in Paare ungerader Charakteristiken haben die Eigenschaft, daß jede Zerlegung der einen Gruppe mit je einer Zerlegung jeder zweiten Gruppe einen Faktor gemein hat; d.\,h. in der Bezeichnung von Frobenius: diese Gruppencharakteristiken sind paarweise „azygetisch“. Daß Riemann aber hierbei nicht drei der sieben Gruppencharakteristiken bevorzugen wollte, sondern die sieben als gleichartig betrachtete, möchte schon aus der allgemeinen Regel des Textes hervorgehen, nach der aus Verbindung von \((n)\) mit denselben sich die ungeraden, bezw. geraden, Thetacharakteristiken ergeben. Die azygetische Eigenschaft des Gruppencharakteristikensystems hat schon Herr H. Stahl in seiner Note „Beweis eines Satzes von Riemann über \(\vartheta\)-Charakteristiken“, Crelles J. Bd. 88, als für beliebige \(p\) von Riemann angegeben bezeichnet. Dies trifft also mindestens teilweise zu. Vgl. übrigens Anm. (24).

Nach Akt Nr. 19 (Konv. \(19_5\)\,d), Bogen 24 der Göttinger Manuskripte) ist die Unterscheidung auf Juli 1861 anzusetzen.

(11) (Zu Seite 15.) Ebenfalls nach den drei Heften. Vgl. hierzu: H. Weber „Über gewisse in der Theorie der Abelschen Funktionen auftretende Ausnahmefälle“, Math. Ann. XIII; L. Kraus „Note über außergewöhnliche Spezialgruppen auf algebraischen Kurven“, ibid. XVI; M. Noether „Über die invariante Darstellung algebraischer Funktionen“, ibid. XVII.

(12) (Zu Seite 16.) Auf einem Blatt der Göttinger Manuskripte („Varia“ Akt 25. Bogen 34, Pisa 1865) bemerkt Riemann, daß die quadratischen Ausdrücke der \(\varphi\) vermöge der \(\frac{1}{2}(p-2)(p-3)\) quadratischen Relationen im allgemeinen auf die Form
\[
f(\varphi_1,\overset{2}{\varphi_2},\varphi_3)+\varphi_1f_1(\varphi_4,\overset{1}{\Wcdots{3}},\varphi_p)+\varphi_2f_2(\varphi_4,\overset{1}{\Wcdots{3}},\varphi_p)+\varphi_3f_3(\varphi_4,\overset{1}{\Wcdots{3}},\varphi_p)
\]

\noindent reduziert werden können.

(13) (Zu Seite 16.) Vgl. etwa die in Anm. (11) zitierten Arbeiten.

(14) (Zu Seite 19.) Nach der Betrachtung des Textes ist die von Herrn Weber,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0643}{I}{61}\WHead{R}{61}{Anmerkungen.}}%
\Folio{N-0643}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0643}{61}}%
S. 47 der in Anm. (11) zitierten Note, zu modifizieren. So sind im hyperelliptischen Falle \(p=4\) auch dessen Gleichungen (19) und (20) nicht miteinander verträglich.

(15) (Zu Seite 20.) S. den freilich nur für \(p=3\) geführten algebraischen Nachweis, Werke 2. Aufl. XXXI (1. Aufl. XXX). Eine allgemein giltige Bestimmung der Anzahl der Zerlegungen einer Gruppencharakteristik in Summen je zweier Thetacharakteristiken findet sich durch den Schluß von \(p\) auf \(p+1\) auf einem Bogen von Riemanns in Göttingen befindlichen Manuskripten, Akt. Nr. 19 (s. das darin enthaltene Heft „Abelsche Funktionen“, Bogen 11):

„Die Anzahl der geraden Charakteristiken ist \(\alpha_p = 2^{p-1}(2^p+1)\), der ungeraden \(\beta_p = 2^{p-1}(2^p-1)\). Sei ferner angenommen, daß für \(p\) die Anzahl der Zerlegungen irgend einer der \(2^{2p}-1\) Gruppencharakteristiken \(\begin{pmatrix}\varepsilon_1, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1', \Wcdots{3}, \varepsilon_p'\end{pmatrix}\) in Paare sei:
\[
\begin{array}{@{}l@{\ }l@{\ }l@{\ \ }l@{\quad}c@{\ }l@{}}
\text{von} & \text{je} & 2 & \text{geraden} & \text{Charakteristiken:} & \gamma_p = 2^{p-2}(2^{p-1}+1) = \alpha_{p-1},\\[.5ex]
\text{„} & \text{„} & 2 & \text{ungeraden} & \text{„} & \zeta_p = 2^{p-2}(2^{p-1}-1) = \beta_{p-1}.
\end{array}
\]
\noindent Da die Anzahl aller Zerlegungen von \(\begin{pmatrix}\varepsilon\\ \varepsilon'\end{pmatrix}\) in Paare \(=2^{2p-1}\), so folgt dann, daß die Anzahl der Zerlegungen in Paare von je 1 geraden und 1 ungeraden Charakteristik sei:
\[
\delta_p = 2^{2p-1} - \gamma_p - \zeta_p = 2^{2p-2} = \alpha_{p-1} + \beta_{p-1}.
\]

Nun hat man aber bei Zufügung einer weiteren Kolonne zu \(\begin{pmatrix}\varepsilon\\ \varepsilon'\end{pmatrix}\) Rekursionsformeln, nämlich für die Paarzerlegung
\[
\begin{array}{@{}l@{}}
\text{von }\begin{pmatrix}\varepsilon & 0\\ \varepsilon' & 0\end{pmatrix}{:}\qquad \gamma_{p+1} = 3\gamma_p + \zeta_p,\quad \zeta_{p+1} = 3\zeta_p + \gamma_p,\quad \delta_{p+1} = 4\delta_p;\\[1.5ex]
\text{von }\begin{pmatrix}\varepsilon & 0\\ \varepsilon' & 1\end{pmatrix}\quad\text{oder}\quad\begin{pmatrix}\varepsilon & 1\\ \varepsilon' & 0\end{pmatrix}\quad\text{oder}\quad\begin{pmatrix}\varepsilon & 1\\ \varepsilon' & 1\end{pmatrix}{:}\\[1.5ex]
\multicolumn{1}{c}{\gamma_{p+1} = 2\gamma_p + \delta_p,\quad \zeta_{p+1} = 2\zeta_p + \delta_p,\quad \delta_{p+1} = 2\gamma_p + 2\zeta_p + 2\delta_p;}\\[1.5ex]
\text{von }\begin{pmatrix}0 \Wcdots{3} 0 & 0\\ 0 \Wcdots{3} 0 & 1\end{pmatrix}\quad\text{oder}\quad\begin{pmatrix}0 \Wcdots{3} 0 & 1\\ 0 \Wcdots{3} 0 & 0\end{pmatrix}\quad\text{oder}\quad\begin{pmatrix}0 \Wcdots{3} 0 & 1\\ 0 \Wcdots{3} 0 & 1\end{pmatrix}{:}\\[1.5ex]
\multicolumn{1}{c}{\gamma_{p+1} = \alpha_p,\quad \zeta_{p+1} = \beta_p,\quad \delta_{p+1} = 2^{2p} = \alpha_p + \beta_p.}
\end{array}
\]

Setzt man hier die Werte von \(\gamma_p\), \(\zeta_p\), \(\delta_p\), welche für \(p=1\) oder 2 direkt zu bestätigen sind, ein, so erhält man dieselben Formeln, für \(p+1\) genommen.“

Für einen direkten Beweis cf. Pryms in Anm. (2) angeführte Arbeit, Abh. III.

(16) (Zu Seite 21.) In der Einleitung zu seiner Habilitationsschrift „De theoremate quodam circa functiones Abelianas“ (Halle, Okt. 1863), welche den vorliegenden Riemannschen Satz (A) behandelt, erwähnt G. Roch, daß Riemann einen abzählenden Beweis gegeben habe, der wegen seiner Abhängigkeit vom Ausdrucke \(F(s,z)=0\) nicht allgemein giltig sei. In der That aber ist dieser Beweis mit leichter Mühe weiter zu führen, indem man nur beachtet, daß die \(2p-2\) Punkte, in denen \(\sqrt{\xi\eta}\) verschwindet, durch keine Funktion \(\varphi\) verknüpft sein können, wenn \(\sqrt{\xi\eta}\) nicht rational werden soll, also den Beweis auf den des Satzes (B) (s. dieselbe Seite) zurückbringt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0644}{I}{62}\WHead{L}{62}{Anmerkungen.}}%
\Folio{N-0644}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0644}{62}}%
(17) (Zu Seite 22.) Riemann hatte durch Versehen gesagt: „bis auf eine additive Konstante bestimmt“; \(v'\) ist aber durch die reellen Teile der Periodizitätsmoduln bis auf eine rein imaginäre Konstante bestimmt. Cf. die in Anm. (18) zitierten Arbeiten.

(18) (Zu Seite 22.) Von diesem zweiten, mittels des Dirichletschen Prinzips geführten Beweise des Satzes (A) hat Roch in seiner Anm. (16) genannten Schrift eine Ausführung versucht. Wie Herr Prym („Zur Integration der gleichzeitigen Differentialgleichungen etc.“, Crelles J. 70, 1869 und „Beweis zweier Sätze der Funktionentheorie“, ibid. 71, 1869) bemerkt, hat Roch dabei übersehen, daß die Funktionen \(v'\) auch an den Begrenzungslinien \(c\) von \(T'\) Periodizitätsmoduln haben müssen, und daß infolgedessen die reellen Teile der Periodizitätsmoduln von \(v'\) an den Querschnitten \(a\), \(b\) nicht völlig willkürlich sind, daß vielmehr zwischen ihnen eine lineare homogene Relation bestehen muß. An Stelle der Untersuchung in den §§ II und III von Rochs Schrift hat daher die von Prym, insbesondere Art. 4 von dessen Aufsatz in Crelles J. 71, zu treten, um zu beweisen, daß der reelle Teil von \(v'\) durch die reellen Teile von \(2p-1\) der \(2p\) Periodizitätsmoduln in den Beziehungen \(\alpha\)), \(\beta\)) völlig bestimmt ist. Die weitere Folgerung, daß jede der Funktionen \(v'\) durch \(p-1\) von ihnen und eine imaginäre Konstante linear und homogen ausdrückbar ist, ist dann bei Roch § IV richtig (nur daß, da dessen Determinante \(D\) immer verschwindet, der erste der beiden Fälle dieses § IV wegfällt); aber das Verständnis dieses Satzes wird eben nur durch die Bemerkung Pryms geklärt. Man sehe auch den unten folgenden Bericht über die Fragmente zur Theorie der allgemeinen Thetafunktionen.

(19) (Zu Seite 23.) Am Schluß der Anm. (16) zitierten Schrift bemerkt Roch, daß Riemann sich auch für \(p>3\) mit den \(p-2\) Relationen und den in sie eingehenden Moduln in seinen Vorlesungen beschäftigt habe. Tatsächlich aber hat, nach den hierin zuverlässigen Heften, Riemann nur das vorgetragen, was im Texte, S. 15---23, in großem Drucke mitgeteilt ist. Insbesondere hat er die für \(p=4\) existierenden beiden unabhängigen Gleichungen zwischen den Produkten je zweier Abelschen Funktionen nicht diskutiert.

Wohl aber finden sich in den Göttinger Papieren, Akt Nr. 19 (Bogen 9---14, 19---28, 33, 35, 44 desjenigen der fünf Konvolute dieses Aktes, das noch besonders mit „Abelsche Funktionen“ überschrieben ist) und Nr. 25 („Varia“, Bogen 2, 10, 19, 22---25, 28), eine Reihe zerstreuter Rechnungen über den Fall \(p=4\), die aber alle nicht über die ersten Ansätze hinausreichen. Ein Teil derselben geht von drei Relationen der Form aus:
\[
\begin{array}{@{}r@{\,}l@{\;}r@{\,}l@{\;}r@{\,}l@{\;}r@{\,}l@{}}
 & \sqrt{x_1x_2}+{} & & \sqrt{x_3x_4}+{} & & \sqrt{x_5x_6}+{} & & \sqrt{x_7x_8} = 0\\
\alpha_1 & \sqrt{x_1x_3}+{} & \alpha_1' & \sqrt{x_2x_4}+{} & \beta_1 & \sqrt{x_5x_7}+{} & \beta_1' & \sqrt{x_6x_8} = 0\\
\alpha_2 & \sqrt{x_1x_4}+{} & \alpha_2' & \sqrt{x_2x_3}+{} & \beta_2 & \sqrt{x_5x_8}+{} & \beta_2' & \sqrt{x_6x_7} = 0,
\end{array}
\]
\noindent leitet daraus durch Quadrieren und lineare Elimination von \(\sqrt{x_1x_2x_3x_4}\) und \(\sqrt{x_5x_6x_7x_8}\) die quadratische Gleichung zwischen den \(\varphi\) her und vereinfacht diese durch verschiedenartige Bestimmungen der Konstanten \(\alpha\), \(\beta\), wie
\[
\begin{array}{@{}l@{}}
\alpha_1 = \alpha_1' = \mu + \dfrac{1}{\mu},\quad \beta_1 = \beta_1' = \lambda + \dfrac{1}{\lambda}\\[2ex]
\alpha_2 = \alpha_2' = \mu - \dfrac{1}{\mu},\quad \beta_2 = \beta_2' = \lambda - \dfrac{1}{\lambda},
\end{array}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0645}{I}{63}\WHead{R}{63}{Anmerkungen.}}%
\Folio{N-0645}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0645}{63}}%
\noindent oder
\[
\begin{array}{@{}l@{}}
\alpha_1 = \mu\alpha,\ \alpha_1' = \dfrac{\mu}{\alpha},\quad \beta_1 = \beta,\ \beta_1' = \dfrac{1}{\beta}\\[2ex]
\alpha_2 = \nu\gamma,\ \alpha_2' = \dfrac{\nu}{\gamma},\quad \beta_2 = \delta,\ \beta_2' = \dfrac{1}{\delta},
\end{array}
\]
\noindent oder auch
\[
\alpha_1\alpha_1' = \beta_1\beta_1',
\]
\noindent bei welch letzterer Annahme sich die quadratische Relation schon aus den beiden ersteren Gleichungen unmittelbar ergibt.

Ein anderer Teil der Rechnungen geht von der Gleichungsform für \(p=4\)
\[
F(\overset{3}{s}, \overset{3}{z}) = 0
\]
\noindent aus, nimmt verschiedenartige Normalformen für die vier Funktionen \(\varphi\) an, und sucht vier lineare Funktionen derselben \(\varphi_1, \Wcdots{2}, \varphi_4\) so zu bestimmen, daß eine Relation
\[
f^2(\overset{2}{s}, \overset{2}{z}) - \varphi_1\varphi_2\varphi_3\varphi_4 \equiv F(\overset{3}{s}, \overset{3}{z})\,\psi(\overset{1}{s}, \overset{1}{z})
\]
\noindent besteht, von hier aus aber den Übergang zu jenen Relationen zwischen Wurzelfunktionen zu machen. Als Grundgleichung findet sich auch:
\[
\begin{array}{@{}l@{}}
(s-z)s^2z^2 + sz[\alpha(s^2-z^2) + \beta z(s-z) + cz^2] + [\gamma(s^3-z^3) + \delta z(s^2-z^2)\\
\hspace{4em}{}+ \varepsilon z^2(s-z) - 2cz^3] + [\zeta(s^2-z^2) + \eta z(s-z) + cz^2] + \vartheta(s-z) = 0,
\end{array}
\]
\noindent mit 9 Moduln explicite.

Dazu kommen noch einige Rechnungen, um die allenthalben endlichen Integrale für \(p=4\) aus der Darstellung durch zwei homogene Gleichungen 2. und 3. Grades zwischen vier Variabeln direkt abzuleiten; sowie für \(p=4\) Zerlegungen von Gruppencharakteristiken in Summen von je zwei Charakteristiken.

(20) (Zu Seite 23.) Seite 23---45 nach den Heften von Prym und Minnigerode.

(21) (Zu Seite 27.) Die Einführung von \(p+1\) \textit{symmetrisch} eingehenden Grenzen in die Argumente der beiden Thetafunktionen findet sich in F. Pryms Arbeiten (a. a. O.), dann bei H. Stahl: „Über die Behandlung des Jacobischen Umkehrproblems der Abelschen Integrale“ (Crelles J. Bd. 89 und Dissertation Berlin 1882); die von \(2p-2\) symmetrisch eingehenden Grenzen für \(p=3\) bei H. Weber: „Theorie der Abelschen Funktionen vom Geschlecht 3“ (Berlin 1876), für beliebiges \(p\) bei M. Noether: „Zum Umkehrproblem in der Theorie der Abelschen Funktionen“ (Math. Ann. Bd. 28), und zwar bei beiden für beliebige Charakteristiken (\(a\)), (\(b\)), während Riemann in seiner Vorlesung die Formel nur für ungerade Charakteristiken aufgestellt hat. Die Verallgemeinerung auf beliebige Vielfache von \(2p-2\) findet sich bei F. Klein: „Zur Theorie der Abelschen Funktionen“ (Math. Ann. Bd. 36). Die Jacobische Konstantenbestimmungsmethode ist auch an allen diesen Stellen angewendet.

(22) (Zu Seite 30.) Riemann hat in seiner Vorlesung die Rechnung nur bis Formel (10) incl. vorgetragen und dieselbe dann mit der Bemerkung abgebrochen: „Wir können die Rechnung [für \(p=3\)] nicht mehr ausführen, weil wir sonst keine Zeit für die hyperelliptischen Funktionen behalten. Man könnte auf diesem Wege die Relationen zwischen allen \(\vartheta(0, 0, 0)\) erhalten, wenn man nur erst das ganze System der Quotienten der \(\vartheta(0, 0, 0)\) durch die sechs algebraischen Moduln berechnete. Sie ergeben sich übrigens auch auf dem nachher folgenden umgekehrten Wege.“%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0646}{I}{64}\WHead{L}{64}{Anmerkungen.}}%
\Folio{N-0646}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0646}{64}}%
Die weitere Rechnung wurde nach Andeutungen Riemanns in den Göttinger Papieren (in dem obengenannten Akt Nr. 19, Bogen 14, 15, und „Varia“ Nr. 25, Bogen 19) ergänzt; sie stimmt im wesentlichen mit der entsprechenden von Weber in dessen Buch, § 24, geführten überein. In Akt 25, Bogen 19, geht Riemann statt von (8) des Textes, von Gleichung (11) der Werke, Nr. XXXI (XXX der 1. Aufl.) aus, ersetzt also \(x\), \(y\), \(z\), \(t\), \(p\), \(q\) bezw. durch \(x\), \(\xi\), \(y\), \(\eta\), \(z\), \(\zeta\), benutzt die Relationen zwischen diesen in der besonderen Form (17) von XXXI (XXX), und drückt daher \(A\) und den Quotienten \(\dfrac{\vartheta(a+c+d)(0, 0, 0)}{\vartheta(b+c+d)(0, 0, 0)}\) durch die Determinanten \((\alpha, \beta, \gamma)\) etc. aus den dortigen Moduln aus.

(23) (Zu Seite 31.) Die Ausdrücke für eine durch \(p-1\) Punkte bestimmte \(\varphi\) finden sich bei Riemann in dessen Aufsatz „Über das Verschwinden der Thetafunktionen“ (Werke XI), Art. 4 enthalten.

(24) (Zu Seite 34.) Hier bieten sich Riemann zwei 7-Systeme von ungeraden Charakteristiken dar:
\[
\begin{gathered}
(n+p),\ (n+q),\ (n+r),\ (d),\ (e),\ (f),\ (g),\ \text{mit Summe}\ (n),\\
(n+p+q),\ (n+p+r),\ (n+q+r),\ (d),\ (e),\ (f),\ (g),\\
\text{mit Summe}\ (n+p+q+r),
\end{gathered}
\]
\noindent von der Art, daß die Summe je dreier Charakteristiken eines Systems gerade ist, also sogenannte „vollständige“ 7-Systeme (vgl. Webers in Anm. (21) zitierte Schrift).

(25) (Zu Seite 34.) Ein indirekter Beweis ist von Riemann später mittels der Theorie der hyperelliptischen Funktionen angedeutet worden. Siehe S. 53---58. Bezüglich der daraus resultierenden Formel für \(\alpha\) vgl. Anm. (31).

(26) (Zu Seite 44.) S. die in Anm. (23) zitierte Abhandlung Riemanns von 1865. Vgl. ferner dazu: Pryms Anm. (5) zitierte Abhandlung von 1866, Art. 12, sowie Webers Anm. (11) zitierte Note aus Math. Ann. XIII (1877).

(27) (Zu Seite 45.) Hier bricht das Prymsche Heft ab. Der Schluß ist nach dem Hefte von Minnigerode mitgeteilt.

(28) (Zu Seite 51.) Vgl. die vollständige Ausführung bei Prym in dessen Anm. (5) zitierten Züricher Abhandlung, Art. 3---6, wo nur für den Punkt \(a_0\) der Punkt \(z=\infty\) genommen ist.

(29) (Zu Seite 53.) Vgl. Prym am eben zitierten Orte, Art. 13, und die Vervollständigung dieses Art., wie der Art. 3---6, in der unter Anm. (2) angeführten Arbeit, Abh. IV.

(30) (Zu Seite 54.) In der Tat: da hier
\[
\vartheta(n)(u_1-{u_1}', \Wcdots{3})
\]
\noindent identisch verschwindet für jedes \((s, z)\) und jedes \((s_1, z_1)\), so wird
\[
\begin{aligned}
&{\vartheta_1}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_1(s, z)+{\vartheta_2}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_2(s, z)\\
&\hspace{11em}+{\vartheta_3}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_3(s, z)=0,\\
&{\vartheta_1}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_1(s_1, z_1)+{\vartheta_2}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_2(s_1, z_1)\\
&\hspace{12em}+{\vartheta_3}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_3(s_1, z_1)=0,
\end{aligned}
\]
\noindent woraus sich der Thetaquotient als ein \(\varphi\)-Quotient berechnet, dessen Zähler und Nenner für zwei feste Punkte \((s_1, z_1)\), \(({s_1}', z_1)\) zu Null werden.

(31) (Zu Seite 58.) Ein Ausdruck der im Fall \(p\) der Funktionaldeterminante \((k, l, m)\) analogen Determinante als Produkt von \(p+2\) geraden Thetafunktionen%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0647}{I}{65}\WHead{R}{65}{Anmerkungen.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{5}}%
\Folio{N-0647}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0647}{65}}%
für die Nullwerte der Argumente existiert für den hyperelliptischen Fall überhaupt, im allgemeinen Fall nur für \(p=3\). Außer Jacobi (\(p=1\)) und Rosenhain (\(p=2\)), bei welch letzterem die Ableitung der Formel nur angedeutet ist, ist bezüglich der hyperelliptischen Thetareihen Thomae (Crelles J. 71, pag. 218, Formel (14)) anzuführen, welcher die Formel nicht durch direkte Zerlegung, sondern durch Beziehung zu den algebraischen Ausdrücken erhält. Für den hyperelliptischen Fall, und für den allgemeinen Fall \(p=3\), hat \textls{Frobenius} die Relation mittels der partiellen Differentialgleichung für die Thetafunktion direkt abgeleitet (Crelles J. 98). Das Vorzeichen \(\pm\) im Ausdruck von \((k, l, m)\) hängt von der Anordnung der Determinante ab.

Die Ableitung der Determinantenverhältnisse aus dem Additionstheorem für \(p=3\), und die Berechnung der Klassenmoduln, findet sich in den Schriften von Weber (s. Anm. (21)) und Schottky („Abriß einer Theorie der Abelschen Funktionen von 3 Variabeln“, 1880) durchgeführt. Hiernach ergibt sich für ein vollständiges 7-System ungerader Charakteristiken (s. Anm. (24))
\[
(a),\ (b),\ (c),\ (d),\ (e),\ (f),\ (g):
\]
\[
\begin{aligned}
&(b, c, d):-(a, c, d)\\
&\qquad\qquad=(-1)^{\mathop{\textstyle\sum}\varepsilon^{efg}_{\mu}\varepsilon'^{a}_{\mu}}\vartheta_{aef}\vartheta_{aeg}\vartheta_{afg}:(-1)^{\mathop{\textstyle\sum}\varepsilon^{efg}_{\mu}\varepsilon'^{b}_{\mu}}\vartheta_{bef}\vartheta_{beg}\vartheta_{bfg},
\end{aligned}
\]
\noindent wo zur Abkürzung
\[
\begin{array}{lll}
abc\Wcdots{3} & \quad\text{statt}\quad & (a)+(b)+(c)+\Wcdots{3}\\
\vartheta_{abc\Wcdots{3}} & \quad\text{statt}\quad & \vartheta(a+b+c+\Wcdots{3})(0, 0, 0)
\end{array}
\]
\noindent gesetzt ist.

Wendet man dies auf die beiden Riemannschen Systeme (Anm. (24)) an, in welchen \((a)\), \((b)\), \((c)\) gleich \((n+p)\), \((n+q)\), \((n+r)\), bezw. gleich \((n+q+r)\), \((n+r+p)\), \((n+p+q)\), sind, so folgt für die Größe \(\varkappa\) von Seite 34 und den Klassenmodul \(\alpha\) von Seite 34---35:
\[
\begin{aligned}
\varkappa&=\delta\frac{\vartheta_{dfg}}{\vartheta_{efg}},\quad\text{wo}\quad\delta=e^{\frac{1}{2}\pi i\mathop{\textstyle\sum}\varepsilon^{pqr}_{\mu}\varepsilon'^{de}_{\mu}},\\
\alpha&=\frac{1}{\delta}\cdot(-1)^{\mathop{\textstyle\sum}\varepsilon^{de}_{\mu}\varepsilon'^{nqr}_{\mu}}\cdot\frac{\vartheta_{npdf}\vartheta_{npdg}}{\vartheta_{npef}\vartheta_{npeg}}.
\end{aligned}
\]
\noindent (Vgl. Webers Schrift, pag. 107 (10), (11).)

Daß der Quotient
\[
(n+p, n+q, n+r):\vartheta_{n}\vartheta_{efg}\vartheta_{dfg}\vartheta_{deg}\vartheta_{def}
\]
\noindent von der Querschnittzerlegung der Fläche \(T\) unabhängig ist, ergibt sich auch, indem man das erste der Riemannschen vollständigen 7-Systeme durch die Gesamtheit der vollständigen 7-Systeme ersetzt und dabei die Formel für die Determinantenverhältnisse in dieser Anmerkung benutzt.

Die Blätter des Riemannschen Nachlasses in Akt 19 (Heft \(19_5\)) und 25 („Varia“) enthalten überall zerstreut eine Menge hierher gehöriger Rechnungen und Formeln, teils auf hyperelliptische Thetafunktionen für die Nullwerte bei allgemeinem \(p\), teils auf den allgemeinen Fall \(p=3\) bezüglich. Dieselben sind, wie es scheint, zum Teil aus den algebraischen Ausdrücken der%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0648}{I}{66}\WHead{L}{66}{Anmerkungen.}}%
\Folio{N-0648}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0648}{66}}%
Thetaquotienten, zum Teil aus der allgemeinen „Riemannschen Thetaformel“ (vgl. Anm. (2)), die sich Nr. 19, Konv. \(19_5\), d), Bogen \(3'\) und Nr. 25, Bogen 17 findet, abgeleitet. So gibt Nr. \(19_5\), b), Bogen 32 (nach Rechnungen, die zu den hier S. 56 bis Schluß mitgeteilten Entwicklungen für \(p=3\) gehören) die Formeln des Additionstheorems zwischen den geraden \(\vartheta(a)(0, 0, 0)\)-Produkten und den linear eingehenden Differentialquotienten der ungeraden \(\vartheta\) (cf. Webers Schrift, p. 42), durch deren Auflösung der Determinantenquotient der letzteren erhalten wird; die entsprechenden Formeln für den hyperelliptischen Fall und \(p\geqq 3\): Nr. \(19_5\), b), Bogen 50; Nr. 25, Blätter 8, 15 (aus Pisa vom 31. Aug. 1864), 21. Für die \(p\)-reihigen Determinanten aus Differentialquotienten \(\vartheta_i'(\alpha)\) selbst enthält Nr. 25, Bogen 6 Darstellungen als \textit{Summen von Produkten} von je \(p+2\) geraden \(\vartheta(0)\), für \(p=3, 4, \Wcdots{3}, 7\); so als einfaches Produkt für \(p=3\), als Summe von 2 Produkten für \(p=4\); die Spezialisierung auf ein einfaches Produkt im hyperelliptischen Fall: Bogen 14, Ansätze auf Bogen 30 (auch Bogen 50, ibid.). Endlich kommen für den allgemeinen Fall \(p=3\) auch dreigliedrige Additionsformeln zwischen Produkten von je 4 geraden \(\vartheta(0)\) vor (cf. Webers Schrift, pag. 44): Akt Nr. 19, Konv. \(19_5\), b), Bogen 34, aus der italienischen Zeit 1862---63 stammend; und 6-gliedrige Relationen zwischen geraden \(\vartheta^4(0)\) (cf. Webers Schrift, p. 40) in Akt Nr. 25, Bogen 16; auf Bogen 17 auch 10-gliedrige zwischen \(\vartheta^4(0)\) für \(p=4\) (cf. Noether, Math. Ann. 16). Die dabei benutzte Charakteristikentheorie ist in früherer Zeit, für \(p=3\), die Hessesche Darstellung durch 8 Indices von der Summe 0, wobei eine gerade Charakteristik ausgezeichnet ist; später die an den hyperelliptischen Funktionen von Riemann selbst entwickelte (cf. Vorlesung).\hfill N.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-N-0649,level=1]{II. Integrals at a branch point}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0649}{II}{67}\WHead{N}{}{}\WSig{}{5*}}%
\Folio{N-0649}{Supplements\enspace / \enspace II}{rie-more}{\PrintNumber{N-0649}{67}}%
\begin{center}
\RDest{hist-18760}{\Large II.\par}

{\large Die Integrale einer linearen Differentialgleichung zweiter Ordnung in einem Verzweigungspunkt.\par}

{\small\textbf{(Aus einer Vorlesung Wintersemester 1856/57.)}\par}
\end{center}

Ist \(a\) ein Verzweigungspunkt der Lösung einer linearen Differentialgleichung zweiter Ordnung und geht, während \(x\) sich im positiven Sinn um \(a\) bewegt, \(z_1\) über in \(z_3\) und \(z_2\) in \(z_4\), was kurz durch \(z_1\rightarrow z_3\) und \(z_2\rightarrow z_4\) angedeutet werden soll, so ist
\[
\begin{aligned}
z_3&=tz_1+uz_2\\
z_4&=rz_1+sz_2.
\end{aligned}
\tag*{(1)}
\]

Ist \(\varepsilon\) irgend eine Konstante, so ist
\[
z_1+\varepsilon z_2\rightarrow z_3+\varepsilon z_4.
\]
\noindent Nun ist
\[
z_3+\varepsilon z_4=(t+\varepsilon r)\,z_1+(u+\varepsilon s)\,z_2.
\tag*{(2)}
\]
\noindent Nimmt man ein solches \(\varepsilon\), daß
\[
\varepsilon\,(t+\varepsilon r)=u+\varepsilon s
\tag*{(3)}
\]
\noindent wird, so ist
\[
z_3+\varepsilon z_4=(t+\varepsilon r)\,(z_1+\varepsilon z_2).
\tag*{(4)}
\]
\noindent Es gibt also ein bestimmtes \(\varepsilon\) so, daß \(z_1+\varepsilon z_2\) in \((z_1+\varepsilon z_2)\cdot\mathrm{const.}\) übergeht.

Eine solche Funktion ist auch \((x-a)^{\alpha}\), welche nach einem positiven Umlauf den Faktor \(e^{2\pi i\alpha}\) erlangt. Bestimmt man \(\alpha\) so, daß \(t+\varepsilon r=e^{2\pi i\alpha}\) wird, so nimmt die Funktion \((z_1+\varepsilon z_2)\,(x-a)^{-\alpha}\) wieder denselben Wert an, wenn \(x\) einen positiven Umlauf um \(a\) macht. Daher ist
\[
(z_1+\varepsilon z_2)=(x-a)^{\alpha}\sum_{n=-\infty}^{n=+\infty}a_n\,(x-a)^{n}.
\tag*{(5)}
\]
\noindent Ist \(\varepsilon'\) die andere Wurzel der Gleichung (3), so ist ebenso%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0650}{II}{68}\WHead{L}{68}{II. Integrale einer linear. Differentialgleich. 2. O. in einem Verzweigungspunkt.}}%
\Folio{N-0650}{Supplements\enspace / \enspace II}{rie-more}{\PrintNumber{N-0650}{68}}%
\[
z_1+\varepsilon'z_2=(x-a)^{\alpha'}\sum_{n=-\infty}^{n=+\infty}a'_n\,(x-a)^{n},
\tag*{(6)}
\]
\noindent wo \(e^{2\pi i\alpha'}=t+\varepsilon'r\).

Sind \(\varepsilon\) und \(\varepsilon'\) nicht einander gleich, so sind die beiden Lösungen \(z_1+\varepsilon z_2=z^{(\alpha)}\) und \(z_1+\varepsilon'z_2=z^{(\alpha')}\) voneinander verschieden, also ist jede andere Lösung durch \(z^{(\alpha)}\), \(z^{(\alpha')}\) linear darstellbar.

Sind aber die Wurzeln der Gleichung (3) einander gleich, so ist
\[
-u=r\varepsilon^{2},\ -2r\varepsilon=t-s=\frac{2u}{\varepsilon},
\]
\noindent also
\[
z_3=tz_1+uz_2=(t+\varepsilon r)\,z_1+\frac{u}{\varepsilon}\,(z_1+\varepsilon z_2)
\]
\noindent und
\[
z_3\,(x-a)^{-\alpha}e^{-2\pi i\alpha}=z_1\,(x-a)^{-\alpha}+(z_1+\varepsilon z_2)\,k\,(x-a)^{-\alpha},
\]
\noindent wenn \(e^{2\pi i\alpha}=t+\varepsilon r\) und \(k=\dfrac{u}{\varepsilon\,(t+\varepsilon r)}\) gesetzt wird.

Da nun
\[
z_1\,(x-a)^{-\alpha}\rightarrow z_3\,(x-a)^{-\alpha}e^{-2\alpha\pi i},
\]
\noindent so muß
\[
z_1\,(x-a)^{-\alpha}\rightarrow z_1\,(x-a)^{-\alpha}+(z_1+\varepsilon z_2)\,k\,(x-a)^{-\alpha}.
\]

Da ferner
\[
\begin{aligned}
\frac{k}{2\pi i}\,(x-a)^{-\alpha}(z_1+\varepsilon z_2)\,l\,(x-a)\rightarrow\frac{k}{2\pi i}\,(x-a)^{-\alpha}(z_1+\varepsilon z_2)\,l\,(x-a)\\
+k\,(x-a)^{-\alpha}(z_1+\varepsilon z_2),
\end{aligned}
\]
\noindent so muß die Funktion
\[
z_1\,(x-a)^{-\alpha}-\frac{k}{2\pi i}\,(x-a)^{-\alpha}(z_1+\varepsilon z_2)\,l\,(x-a)
\]
\noindent bei einem Umlauf von \(x\) um \(a\) ungeändert bleiben, also sich in der Form \(\displaystyle\sum_{-\infty}^{+\infty}b_n\,(x-a)^{n}\) darstellen lassen, daher ist
\[
z_1=(x-a)^{\alpha}\,l\,(x-a)\sum_{-\infty}^{+\infty}a_n\,(x-a)^{n}+(x-a)^{\alpha}\sum_{-\infty}^{+\infty}b_n\,(x-a)^{n},
\]
\noindent wenn
\[
z_1+\varepsilon z_2=(x-a)^{\alpha}\sum_{-\infty}^{+\infty}a_n\,(x-a)^{n}
\]
\noindent ist.

\RDest{hist-18861}{\small \textls{Anmerkung}: Die vorstehenden Ausführungen sind wörtliche Wiedergabe aus einer von E. \textls{Schering} angefertigten Nachschrift der Riemannschen Vorlesung über Differentialgleichungen im Wintersemester 1856/57 und zwar von Seiten 222, 223 des Heftes. Sie zeigen ebenso wie die in III, A mitgeteilten Formeln, daß Riemann das Auftreten logarithmischer Integrale in der Tat in seinen Publikationen nur aus äußeren Gründen ausgeschlossen hat. Vgl. Werke pag. 69, oben (64 der 1. Aufl.) und pag. 381 (359) ff.\hfill W.\par}

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-N-0651,level=1]{III. Lectures on the hypergeometric series}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0651}{III}{69}\WHead{N}{}{}}%
\Folio{N-0651}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0651}{69}}%
\begin{center}
\RDest{hist-18871}{\LARGE III.}

\bigskip
{\Large Vorlesungen über die hypergeometrische Reihe.}

\medskip
{\small\textbf{(Wintersemester 1858/59.)}}
\end{center}

\begin{center}
\RDest{hist-18881}\textbf{A. Über die Definition der \textit{P}-Funktion durch bestimmte Integrale.}
\end{center}

Wir haben das Resultat erhalten, daß Integrale von der Form
\[
\int s^a\,(1-s)^b\,(1-xs)^c ds
\]
zwischen den Grenzen 0, 1, \(\infty\), \(x^{-1}\) genommen auf sehr viele Arten durch hypergeometrische Reihen darstellbar sind, und daher auch einer linearen Differentialgleichung genügen.

Wir wollen nun umgekehrt untersuchen, wie sich ein solches Integral als Funktion von \(x\) verhält, und werden direkt zeigen, daß es eine \(P\)-Funktion ist.

Betrachten wir nämlich das Integral
\[
\int\limits_0^1 s^a\,(1-s)^b\,(1-xs)^c ds,
\]
so wird die Funktion unter dem Integralzeichen nur unstetig, wenn \(s\) einen der Werte 0, \(\infty\), 1, \(x^{-1}\) annimmt, sonst ändert sich die Funktion stetig.

Das Integral ist längs der reellen Achse von 0 bis 1 erstreckt, wir können es aber auch auf jedem andern Weg nehmen, wenn dieser nur keinen der Unstetigkeitspunkte mit der Strecke der reellen Zahlen von Null bis 1 einschließt.

\begin{center}
\setlength{\unitlength}{0.3mm}
\begin{picture}(155,75)(0,-15)
\qbezier(4,13)(45,15)(75,6)
\qbezier(75,6)(95,0)(120,6)
\qbezier(120,6)(148,13)(148,37)
\qbezier(148,37)(148,58)(127,58)
\qbezier(127,58)(110,58)(100,45)
\qbezier(100,45)(88,29)(79,18)
\put(79,18){\circle*{1.5}}
\put(131,39){\circle*{1.2}}
\put(0,2){\textit{0}}
\put(70,16){\textit{1}}
\put(134,36){$x^{-1}$}
\put(67,-12){\makebox(0,0){\scriptsize\textbf{Fig. 1.}}}
\end{picture}
\end{center}

Lassen wir daher \(x^{-1}\) einen positiven Umlauf um den Punkt 1 machen, so ändert sich das Integral immer stetig, solange \(x^{-1}\) nicht durch den Integrationsweg hindurchgeht. Lassen wir also den Integrationsweg immer in geeigneter Weise ausweichen, wenn \(x^{-1}\) den Umlauf um 1 macht, so wird auch am Ende des Umlaufes das Integral übergegangen sein in ein anderes, welches von Null ausgehend um \(x^{-1}\) herumläuft und dann erst nach 1 zurückkehrt.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0652}{III}{70}\WHead{L}{70}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0652}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0652}{70}}%
Der Faktor \((1-xs)^c\) wird während der Integration von 1 nach \(x^{-1}\) einen andern Wert haben, als bei der Integration von \(x^{-1}\) nach 1, weil bei Umlaufung von \(x^{-1}\) das Argument um \(2\pi c\) sich ändert. Ziehen wir daher die beiden Integrale zusammen, so erhalten wir
\[
\int\limits_0^1+(1-e^{2\pi ic})\int\limits_1^{x^{-1}}.
\]

Wir sehen also, daß das Integral von Null bis 1 bei einem Umlauf von \(x^{-1}\) um den Punkt 1 übergeht in eine lineare Verbindung zweier der 6 Integrale, welche zwischen den Punkten 0, 1, \(\infty\), \(x^{-1}\) möglich sind. Dasselbe Resultat würden wir bei jedem der 6 andern Integrale und den Verzweigungspunkten 0, \(\infty\), 1 finden.

Wir werden nun zeigen, daß man die folgenden Gleichungen ansetzen kann:
\begin{align*}
P_\alpha&=\text{const.}\int\limits_0^1 x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_{\alpha'}&=\text{const.}\int\limits_{x^{-1}}^{\infty} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_\beta&=\text{const.}\int\limits_0^{x^{-1}} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_{\beta'}&=\text{const.}\int\limits_1^{\infty} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_\gamma&=\text{const.}\int\limits_{-\infty}^0 x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_{\gamma'}&=\text{const.}\int\limits_1^{x^{-1}} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds.
\end{align*}

Wir untersuchen nämlich, wie sich diese Integrale verhalten für \(x=0,\ \infty,\ 1\).

Das erste Integral verhält sich in der Nähe von \(x=0\) wie \(x^\alpha\cdot\text{const.}\), und um das zweite zu untersuchen braucht man bloß die Substitution \(s=(s'x)^{-1}\) zu machen. Die Grenzen gehen dann in 0 und 1 über, und für \(x=0\) verhält sich das Integral wie \(x^{\alpha'}\cdot\text{const.}\)

Das Integral für \(P_{\beta'}\) verhält sich im Unendlichen in der Tat wie \(x^{-\beta'}\). Das Integral für \(P_\beta\) zeigt aber nach der Substitution \(s'=xs\), daß es sich im Unendlichen verhält wie const.\ \(x^{\alpha+\gamma+\alpha'+\beta'+\gamma'-1}=x^{-\beta}\).%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0653}{III}{71}\WHead{R}{71}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0653}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0653}{71}}%
Das Integral für \(P_\gamma\) zeigt direkt, daß es sich für \(x=1\) verhält wie const.\ \((1-x)^\gamma\) und das Integral für \(P_{\gamma'}\) zeigt nach der Substitution \(s=1-\dfrac{x-1}{x}\,s'\), daß es sich für \(x=1\) verhält wie const.\ \((1-x)^{\gamma'}\).

Jetzt bleibt nur noch zu zeigen, daß sich alle die obigen Integrale immer durch zwei unter ihnen linear ausdrücken lassen.

Wir haben die Funktionen \(P_\alpha\), \(P_{\alpha'}\), \(P_\beta\), \(P_{\beta'}\), \(P_\gamma\), \(P_{\gamma'}\) erst bis auf konstante Faktoren bestimmt. Wir bestimmen nun diese konstanten Faktoren im ersten und letzten Paar so, daß wir die Basen der Potenzen für positives reelles \(x\) zwischen Null und Eins zwischen den Integrationsgrenzen immer reell und positiv haben.

Integrieren wir dann die Funktion
\[
(-s)^a\,(1-s)^b\,(1-xs)^c ds
\]
um das gesamte Gebiet der Größen mit positivem imaginärem Bestandteil, so ist das Integral Null und wir erhalten
\[
\int\limits_{-\infty}^0+\int\limits_0^1+\int\limits_1^{x^{-1}}+\int\limits_{x^{-1}}^{\infty}=0.
\]

Drücken wir nun die einzelnen Integrale durch die nach der früheren Bedingung bestimmten \(P_\alpha\), \(P_{\alpha'}\), \Wcdots{3} etc. aus, so bekommen wir:
\[
P_\gamma+e^{-a\pi i}P_\alpha+e^{-(a+b)\pi i}P_{\gamma'}+e^{-(a+b+c)\pi i}P_{\alpha'}=0,
\]
und wenn wir ebenso um das Gebiet der \(s\)-Werte mit negativem imaginärem Teil integrieren:
\[
P_\gamma+e^{+a\pi i}P_\alpha+e^{(a+b)\pi i}P_{\gamma'}+e^{(a+b+c)\pi i}P_{\alpha'}=0,
\]
wo
\[
a=-\alpha'-\beta'-\gamma',\ b=-\alpha'-\beta-\gamma,\ c=-\alpha-\beta'-\gamma
\]
gesetzt ist. Multipliziert man die erste Gleichung mit \(e^{(\sigma-\alpha')\pi i}\), die zweite mit \(e^{-(\sigma-\alpha')\pi i}\) und subtrahiert, so kommt
\begin{gather*}
P_\gamma\sin(\sigma-\alpha')\pi+P_\alpha\sin(\sigma+\beta'+\gamma')\pi-P_{\gamma'}\sin(\sigma-\alpha)\pi\\
-P_{\alpha'}\sin(\sigma+\beta'+\gamma)\pi=0.
\end{gather*}

Um aus dieser Formel eine Funktion zu eliminieren, braucht man bloß \(\sigma\) so zu wählen, daß der Faktor dieser Funktion verschwindet, so z. B. \(\sigma=\alpha'\) für \(P_\gamma\) oder \(\sigma=\alpha\) für \(P_{\gamma'}\).

Aus diesen Formeln folgt dann, daß sich in der Tat jedes der 6 Integrale durch irgend zwei andere ausdrücken läßt. Denn es lassen sich die Integrale von \(-\infty\) bis Null und von 1 bis \(x^{-1}\) ausdrücken durch die Integrale von Null bis 1 und von \(x^{-1}\) bis \(\infty\), und für die beiden übrigen Integrale hat man%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0654}{III}{72}\WHead{L}{72}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0654}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0654}{72}}%
\begin{gather*}
\int\limits_0^{x^{-1}}=\int\limits_0^1+\int\limits_1^{x^{-1}}\\
\int\limits_1^{\infty}=\int\limits_1^{x^{-1}}+\int\limits_{x^{-1}}^{\infty}.
\end{gather*}

Es haben also in der Tat diese Integrale alle Eigenschaften, welche die \(P\)-Funktion definieren und zwar liefern sie gerade die Funktionen \(P_\alpha\), \(P_{\alpha'}\), \(P_\beta\), \(P_{\beta'}\), \(P_\gamma\), \(P_{\gamma'}\).

Denn sie gehen bei Umläufen um die Verzweigungspunkte in lineare Verbindungen derselben Integrale über, lassen sich durch zwei unter ihnen ausdrücken und zeigen das für die Verzweigungspunkte vorgeschriebene Verhalten.

Führt man zur Abkürzung die Bezeichnung ein:
\[
P(a,b,c,x)=\int\limits_0^1 s^a\,(1-s)^b\,(1-xs)^c ds,
\]
so gibt das obige Verfahren, angewendet auf die Funktion
\[
(-s)^a\,(1-s)^b\,(1-xs)^c ds,
\]
die Relation
\begin{align*}
&\sin\pi\sigma\int\limits_{-\infty}^0(-s)^a\,(1-s)^b\,(1-xs)^c ds+\sin\pi(\sigma+a)\int\limits_0^1 s^\alpha\Sic{140}\,(1-s)^b\,(1-xs)^c ds\\
&\hspace{6em}+\sin\pi(\sigma+a+b)\int\limits_1^{x^{-1}} s^a\,(s-1)^b\,(1-xs)^c ds\\
&\hspace{6em}+\sin\pi(\sigma+a+b+c)\int\limits_{x^{-1}}^{\infty} s^a\,(s-1)^b\,(xs-1)^c ds=0
\end{align*}
oder wenn man sämtliche Integrale auf die Grenzen 0, 1 transformiert, was im ersten durch die Substitution \(s'=\frac{s}{s-1}\), im dritten durch \(s'=\dfrac{x}{1-x}(s-1)\) und im vierten durch \(s'=(xs)^{-1}\) geschieht und \(a+b+c+d+2=0\) setzt:
\begin{gather*}
\sin\pi\sigma\,P(a,d,c,1-x)+\sin\pi(\sigma+a)\,P(a,b,c,x)\\
+\sin\pi(\sigma+a+b)\,P\Bigl(b,c,a,\frac{x-1}{x}\Bigr)\,x^{-b-1}(1-x)^{b+c+1}\\
+\sin\pi(\sigma+a+b+c)\,P(d,c,b,x)\,x^{c+d+1}=0.
\end{gather*}

Setzt man \(\sigma=-a-b\), so erhält man
\[
\sin\pi(c+d)\,P(a,d,c,1-x)=\sin\pi b\,P(a,b,c,x)-\sin\pi c\,P(d,c,b,x)\,x^{c+d+1},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0655}{III}{73}\WHead{R}{73}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0655}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0655}{73}}%
\noindent und diese Relation gestattet das Integral \(P(a, d, c, 1-x)\) durch Potenzreihen nach \(x\) darzustellen, was direkt nicht möglich ist. Dabei ist aber vorausgesetzt, daß nicht etwa \(c+d\) gleich einer ganzen Zahl wird.

Doch kann man auch in diesem Fall die Darstellung von \(P(a, d, c, 1-x)\) finden durch Differentiation der obigen Gleichung. Denken wir uns \(b\) und \(c\) konstant und \(a\) variabel, so ist \(d\) auch von \(a\) abhängig und wir erhalten
\[
\frac{\partial d}{\partial a}=-1.
\]
Nach der Differentiation nach \(a\) ist dann \(a+b+1=-(c+d+1)=m\) zu setzen. Wir erhalten so:
\[
\begin{aligned}
(-1)^m\pi P(a,d,c,1-x)={}&\frac{\partial P(d, c, b, x)}{\partial a}\Sic{141}\sin\pi b+\frac{\partial P(d, c, b, x)}{\partial d}\,x^{-m}\sin\pi c\\
&+lx\cdot x^{-m}P(d, c, b, x)\sin\pi c
\end{aligned}
\]
und bekommen
\[
\begin{aligned}
\frac{\partial P(a, b, c, x)}{\partial a}&=\int\limits_0^1 ls\cdot s^a(1-s)^b(1-xs)^c ds\\[1ex]
\frac{\partial P(d, c, b, x)}{\partial d}&=\int\limits_0^1 ls\cdot s^d(1-s)^c(1-xs)^b ds.
\end{aligned}
\]

Diese Integrale lassen sich nach Potenzen von \(x\) entwickeln, bequemer geht man aber von den Reihenentwicklungen selbst aus.

Es ist
\[
\begin{gathered}
\sin\pi b\,P(a, b, c, x)\\
=-\frac{\pi}{\varPi(-1-b)\,\varPi(-1-c)}\sum_0^\infty\frac{\varPi(-1-c+n)\,\varPi(a+n)}{\varPi n\,\varPi(a+b+n+1)}\,x^n
\end{gathered}
\]
und daher
\[
\begin{gathered}
\sin\pi(c+d)\,P(a, d, c, 1-x)\\
=-\frac{\pi}{\varPi(-1-b)\,\varPi(-1-c)}\left(\sum_0^\infty\frac{\varPi(-1-c+n)\,\varPi(a+n)}{\varPi n\,\varPi(a+b+n+1)}\,x^n\right.\\
\left.-\sum_0^\infty\frac{\varPi(n-1-b)\,\varPi(n+d)}{\varPi(n)\,\varPi(n+c+d+1)}\,x^{n+c+d+1}\right).
\end{gathered}
\]

Wird hier \(a+b+1=-(c+d+1)=m\) gesetzt, so würden bei positivem \(m\) in der zweiten Reihe \(\varPi\)-Funktionen mit negativen ganzen Zahlen als Argument auftreten, solange \(n<m\). Diese müssen vorher umgeformt werden, indem man Zähler und Nenner mit \(\varPi(-2-n-c-d)\) multipliziert.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0656}{III}{74}\WHead{L}{74}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0656}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0656}{74}}%
Man erhält dann für diese Glieder:
\[
\frac{\sin\pi(c+d)}{\pi}\sum_0^{m-1}(-1)^n\frac{\varPi(n-1-b)\,\varPi(n+d)\,\varPi(-2-n-c-d)}{\varPi(n)}\,x^{n+c+d+1}.
\]

Differenziert man nun nach \(a\), so erhält man
\[
\begin{gathered}
(-1)^{m-1}P(a, d, c, 1-x)\\
\begin{aligned}
={}&\frac{(-1)^m}{\varPi(-1-b)\,\varPi(-1-c)}\Sic{142}\sum_0^{m-1}(-1)^n\frac{\varPi(n-1-b)\,\varPi(n+d)\,\varPi(m-n-1)}{\varPi(n)}\,x^{n-m}\\
+{}&\frac{1}{\varPi(-1-b)\,\varPi(-1-c)}\sum_0^\infty\frac{\varPi(-1-c+n)\,\varPi(n+a)}{\varPi(n)\,\varPi(n+m)}(\varPsi(n+a)-\varPsi(n+m))\,x^n\\
+{}&\frac{1}{\varPi(-1-b)\,\varPi(-1-c)}\sum_m^\infty\frac{\varPi(n-1-b)\,\varPi(n+d)}{\varPi(n)\,\varPi(n-m)}(\varPsi(n+d)-\varPsi(n-m)+lx)\,x^{n-m}
\end{aligned}
\end{gathered}
\]
oder nach Reduktion
\[
\begin{gathered}
(-1)^{m-1}P(a, d, c, 1-x)\,\varPi(a-m)\,\varPi(d+m)\\
\begin{aligned}
={}&\sum_{n=-1}^{n=-m}(-1)^n\Sic{143}\frac{\varPi(n+a)\,\varPi(n+m+d)\,\varPi(-n-1)}{\varPi(m+n)}\,x^n\\
+{}&\sum_0^\infty\frac{\varPi(n+a)\,\varPi(n+m+d)}{\varPi n\,\varPi(n+m)}\,x^n(\varPsi(n+a)+\varPsi(n+m+d)-\varPsi(n)-\varPsi(n+m)+lx).
\end{aligned}
\end{gathered}
\]

{\small
\RDest{hist-19105}\textls{Anmerkungen}. Diese Abhandlung und die folgende ist der v. Bezoldschen Nachschrift einer Vorlesung über die hypergeometrische Reihe entnommen, über welche (s. auch Vorrede) weiter unten ausführlich berichtet wird. Für die hier behandelte Frage siehe Werke pag. 81 (76 der ersten Aufl.) unten.

Die Behandlung des Grenzfalles \(c+d+1=-m\) ist in dieser Nachschrift von dem vorhergehenden durch eine Auseinandersetzung über die Normierung der konstanten Faktoren getrennt, welche aber ebenso wie die Entwicklungen über den Grenzfall in den Rechnungen und zum Teil auch im Text lückenhaft ist. Der letztere wurde daher nach einer Vorlesungspräparation mit dem Datum 12./II. 1857 (Heft \(19_2\) von Akt 19) gegeben, jedoch die Bezeichnung mit der vorhergehenden in Übereinstimmung gebracht. \(\varPsi(n)\) ist das Gaußsche Zeichen, dessen Werke III, S. 153.

Zur Behandlung des Ausnahmefalles sei bemerkt, daß er im wesentlichen mit den Nummern 44--47 der von \textls{Gauß} nachgelassenen Abhandlung über die hypergeometrische Reihe Problem und Methode gemeinsam hat. Für die neuere Litteratur der hier behandelten Fragen vgl. man die Dissertation von \textls{Schellenberg}, Göttingen 1892.

\begin{center}
\setlength{\unitlength}{.25mm}
\linethickness{.7pt}
\begin{picture}(93,75)(0,-12)
\qbezier(86.5,29.5)(93,34)(92.5,40)
\qbezier(92.5,40)(92.5,62)(47,62)
\qbezier(47,62)(1,62)(1,42)
\qbezier(1,42)(1,35)(6.5,32)
\qbezier(6.5,32)(26,18)(48,31)
\qbezier(48,31)(66,44)(86.5,29.5)
\qbezier(86.5,29.5)(92,25)(91.5,20)
\qbezier(91.5,20)(91,1)(47,1)
\qbezier(47,1)(0.5,1)(0.5,24)
\qbezier(0.5,24)(0.5,29)(6.5,32)
\qbezier(6.5,32)(25,46)(48,31)
\qbezier(48,31)(66,17)(86.5,29.5)
\put(25.7,31.5){\circle*{2}}
\put(67.5,31){\circle*{2}}
\put(89.7,49.6){\circle*{3}}
\put(46.5,-9){\makebox(0,0){\scriptsize\textbf{Fig.\ 2.}}}
\end{picture}
\end{center}

Was die Doppelumlaufintegrale betrifft (vgl. die Anmerkung (3) Werke pag. 87 der 2. Aufl.), so ist es vielleicht von Interesse, daß sich in den Riemannschen Papieren im Akt „Varia 28“ auf einem einzelnen Blatt ohne jeden Text verschiedene Skizzen zu Integrationswegen, wie sie den kanonischen Querschnitten entsprechen, finden
\par}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0657}{III}{75}\WHead{R}{75}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0657}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0657}{75}}%
{\small
\noindent und ebenda auch zweimal die Doppelumlaufkurve gezeichnet ist und zwar in der vorstehenden Gestalt.

Hierher gehört auch noch ein Blatt aus „Varia 26“, welches zwar ohne Text ist, jedoch zeigt, daß Riemann bereits das hypergeometrische Integral als absolute Invariante auffaßte.

Es sind die folgenden Formeln:
\[
\begin{gathered}
P\,dz=\left(\frac{a-b}{c-d}\right)^{\frac{\gamma+\delta+1}{2}}\left(\frac{a-c}{d-b}\right)^{\frac{\delta+\beta+1}{2}}\left(\frac{a-d}{b-c}\right)^{\frac{\beta+\gamma+1}{2}}\\
\cdot[(a-b)(c-d)(a-d)(d-b)(a-c)(b-c)]^{{}^1/_6}\cdot(z-a)^\alpha(z-b)^\beta(z-c)^\gamma(z-d)^\delta\,dz\\
\alpha+\beta+\gamma+\delta+2=0\\
x=\frac{(a-b)(c-d)}{(c-b)(a-d)}
\end{gathered}
\]
\[
\begin{aligned}
\int\limits_a^b P\,dz&=x^{\frac{\alpha+\beta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\alpha+\gamma+1}{2}+\frac{1}{6}}\int\limits_0^1 y^\alpha(1-y)^\beta(1-xy)^\delta dy\\
&=\frac{\varPi\alpha\,\varPi\beta}{\varPi(\alpha+\beta+1)}\,x^{\frac{\alpha+\beta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\alpha+\gamma+1}{2}+\frac{1}{6}}F(\alpha+1,-\delta,\alpha+\beta+2,x)\\
&=\frac{\varPi\alpha\,\varPi\beta}{\varPi(\alpha+\beta+1)}\,x^{\frac{\alpha+\beta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\beta+\delta+1}{2}+\frac{1}{6}}F(\beta+1,-\gamma,\alpha+\beta+2,x)
\end{aligned}
\]
\[
\begin{aligned}
\int\limits_c^d P\,dz&=x^{\frac{\gamma+\delta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\alpha+\gamma+1}{2}+\frac{1}{6}}\int\limits_0^1 y^\gamma(1-y)^\delta(1-xy)^\beta dy\\
&=\frac{\varPi(\gamma)\,\varPi(\delta)}{\varPi(\gamma+\delta+1)}\,x^{\frac{\gamma+\delta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\delta+\beta+1}{2}+\frac{1}{6}}F(\delta+1,-\beta\Sic{144},\gamma+\delta+2,x)\\
&=\frac{\varPi(\gamma)\,\varPi(\delta)}{\varPi(\gamma+\delta+1)}\,x^{\frac{\gamma+\delta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\gamma+\alpha+1}{2}+\frac{1}{6}}F(\gamma+1,-\beta,\gamma+\delta+2,x).
\end{aligned}
\]

[Durch Integration längs beider Seiten einer geschlossenen Linie durch \(a, b, c, d\) erhält man ähnlich wie im Text die Formel]:
\[
0=\sin s\pi P_1+\sin(s+\beta)\pi P_2+\sin(s+\beta+\gamma)\pi P_3+\sin(s+\beta+\gamma+\delta)\pi P_{8}\Sic{145}=0
\]
[und hieraus für]
\[
\begin{gathered}
\alpha+\beta+1=m=-(\gamma+\delta+1):\\
\pi\cos(m-1)\pi P_2=-\sin\alpha\pi\frac{\partial P_1}{\partial m}+\sin\delta\pi\frac{\partial P_3}{\partial m}\cdot
\end{gathered}
\]

Die Worte in eckiger Klammer sind hier hinzugefügt, und in der ersten Formel \({}^1/_6\) statt dem, wie das folgende zeigt, nur aus Versehen geschriebenen \({}^1/_8\) gesetzt. \hfill W.
\par}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0658}{III}{76}\WHead{L}{76}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0658}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0658}{76}}%
\begin{center}
\RDest{hist-19190}\textbf{B. Über die aus linearen Differentialgleichungen entspringenden Funktionen.}
\end{center}

\begin{center}
1.
\end{center}

Wir wollen eine Funktion betrachten, welche einer Differentialgleichung genügt
\[
a_0y''+a_1y'+a_2y=0. \tag*{(1)}
\]

Wenn wir zwei partikuläre Lösungen der Differentialgleichung mit \(Y_1\), \(Y_2\) bezeichnen, so muß sich jede Lösung der Differentialgleichung durch \(Y_1\), \(Y_2\) linear und homogen darstellen lassen.

Durchläuft \(x\) einen geschlossenen Weg, auf welchem \(a_0\), \(a_1\), \(a_2\) wieder ihre ursprünglichen Werte annehmen, so werden \(Y_1\), \(Y_2\) übergehen in lineare homogene Funktionen der nämlichen Größen mit konstanten Koeffizienten.

Bezeichnen wir nun den Quotienten von \(Y_1\), \(Y_2\) etwa mit \(z\), so wird dieser auf einem solchen Weg übergeführt in
\[
z'=\frac{\alpha z+\beta}{\gamma z+\delta}\cdot \tag*{(2)}
\]

Betrachten wir umgekehrt \(x\) als Funktion von \(z\), so wird die Funktion
\[
x=f(z)
\]
die Eigenschaft haben, daß
\[
f(z)=f\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)\cdot
\]

Wenn die Funktion \(z\) mehrere Verzweigungsstellen hat, so wird es mehrere solche rationale Transformationen ersten Grades geben, bei denen \(f(z)\) ungeändert bleibt, und da durch wiederholte Anwendung mehrerer solcher Transformationen nacheinander wieder eine rationale Transformation ersten Grades entsteht, welche man aus diesen zusammengesetzt nennen kann, so wird \(f(z)\) ungeändert bleiben bei den zu Verzweigungsstellen gehörigen und den daraus zusammengesetzten Transformationen.

Nehmen wir nun an, wir hätten eine Funktion, welche die Eigenschaft hat, ungeändert zu bleiben bei gewissen Substitutionen dieser Art und stellen wir uns die Aufgabe, die Differentialgleichung, mit welcher die Funktion zusammenhängt, daraus abzuleiten.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0659}{III}{77}\WHead{R}{77}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0659}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0659}{77}}%
Wenn \(z\) in \(\frac{\alpha z+\beta}{\gamma z+\delta}\) übergeht, so nimmt \(x=f(z)\) wieder denselben Wert an. Wenn wir nach \(x\) differenzieren, so geht \(\frac{dz}{dx}\) bei Durchlaufung eines geschlossenen Weges von \(x\) über in die Derivierte von \(\frac{\alpha z+\beta}{\gamma z+\delta}\) nach \(x\), wir haben also
\[
\frac{dz'}{dx}=\frac{\alpha\delta-\beta\gamma}{(\gamma z+\delta)^2}\cdot\frac{dz}{dx}.
\]
Wir wollen nun voraussetzen, daß \(\alpha\delta-\beta\gamma=1\) sei. Wir erhalten dann
\[
\begin{aligned}
\left(\frac{dz'}{dx}\right)^{-1/2}&=\left(\frac{dz}{dx}\right)^{-1/2}(\gamma z+\delta)\\
z'\left(\frac{dz'}{dx}\right)^{-1/2}&=\left(\frac{dz}{dx}\right)^{-1/2}(\alpha z+\beta).
\end{aligned}
\]
Es gehen also \(\left(\frac{dz}{dx}\right)^{-1/2}\) und \(z\left(\frac{dz}{dx}\right)^{-1/2}\) über in lineare Ausdrücke derselben Funktionen.

Setzen wir daher
\[
\begin{aligned}
Y_1&=\left(\frac{dz}{dx}\right)^{-1/2}\\
Y_2&=z\left(\frac{dz}{dx}\right)^{-1/2},
\end{aligned}
\]
so sind \(Y_1\), \(Y_2\) zwei partikuläre Lösungen derselben Differentialgleichung zweiter Ordnung, deren Koeffizienten algebraische Funktionen sind.

Wenn also eine Funktion mit einer solchen Eigenschaft gegeben ist, so kann man umgekehrt wieder zur Differentialgleichung übergehen und man wird die Koeffizienten der Differentialgleichung ableiten können, wenn man die Eigenschaften der Funktion \(x\) kennt. Man wird daraus die Eigenschaften von \(Y_1\), \(Y_2\) ableiten können und hieraus die Differentialgleichung. Wir verfahren so, daß wir aus \(Y_1\), \(Y_2\) die Ausdrücke bilden \(Y_2'Y_1-Y_1'Y_2\), \(Y_1''Y_2-Y_2''Y_1\), \(Y_2''Y_1'-Y_1''Y_2'\).

Sind diese Funktionen proportional zu \(a_0\), \(a_1\), \(a_2\), so findet die Gleichung
\[
a_0y''+a_1y'+a_2y=0
\]
statt.

Wir erhalten
\[
\begin{gathered}
Y_2'Y_1-Y_1'Y_2=1,\quad Y_1''Y_2-Y_2''Y_1=0,\\
Y_2''Y_1'-Y_1''Y_2'=-\left(\frac{dz}{dx}\right)^{1/2}\frac{d^2}{dx^2}\left(\frac{dz}{dx}\right)^{-1/2}.
\end{gathered}
\]
Die Differentialgleichung für \(Y_1\), \(Y_2\) lautet also%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0660}{III}{78}\WHead{L}{78}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0660}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0660}{78}}%
\[
y''-\left(\frac{dz}{dx}\right)^{1/2}\frac{d^2}{dx^2}\left(\frac{dz}{dx}\right)^{-1/2}y=0,
\]
und die Funktion \(z\) genügt der Differentialgleichung
\[
\left(\frac{dz}{dx}\right)^{1/2}\frac{d^2}{dx^2}\left(\frac{dz}{dx}\right)^{-1/2}=-a_2,
\]
wo \(a_2\) eine algebraische Funktion von \(x\) ist.\WMark{(\textsuperscript{1})}

Dies ist also der Weg, den man einzuschlagen hat, um die Differentialgleichung abzuleiten, wenn eine Funktion mit der Eigenschaft gegeben ist, daß sie durch rationale Substitutionen ersten Grades ungeändert bleibt. Es lassen sich aber fast immer unmittelbar aus der Aufgabe noch andere Bedingungen herleiten, wodurch sich diese algebraische Funktion bestimmen läßt.

\begin{center}
2.
\end{center}

Wir wollen dies anwenden auf die Funktionen, die sich in hypergeometrische Reihen und die damit zusammenhängenden Funktionen entwickeln lassen. Die Funktion, die wir durch \(P\left(\begin{smallmatrix}\alpha, & \beta, & \gamma\\ \alpha', & \beta', & \gamma'\end{smallmatrix}, x\right)\) bezeichnet haben, wollen wir jetzt als Funktion von \(x\) durch \(y\) bezeichnen und \(x\) betrachten als Funktion des Quotienten zweier Partikularlösungen der Differentialgleichung, welcher diese Funktion \(y\) genügt. Dann können wir \(P^{(\alpha)}\) als die Funktion \(Y_1\) und als die andere Funktion \(P^{(\alpha')}\) betrachten.

Wir müssen zunächst untersuchen, welche Änderungen \(Y_1/Y_2\) mit \(x\) erfährt. Für \(P^{(\alpha)}\) erhalten wir eine Reihe, welche mit \(x^{\alpha}\) anfängt und für \(P^{(\alpha')}\) eine ähnliche Reihe, welche mit \(x^{\alpha'}\) beginnt und nach um 1 steigenden Potenzen von \(x\) fortschreitet.

Wenn wir zunächst annehmen, daß \(\alpha\), \(\beta\), \(\gamma\); \(\alpha'\), \(\beta'\), \(\gamma'\) reell sind und daß die Koeffizienten der Anfangsglieder der Reihen für \(P^{(\alpha)}\), \(P^{(\alpha')}\) reell sind, dann sind die Koeffizienten aller folgenden Glieder ebenfalls reell, und es sind \(P^{(\alpha)}\) und \(P^{(\alpha')}\) für ein reelles \(x\) zwischen 0 und 1 beide reell und positiv. Daher wird auch \(Y_1/Y_2=z\) reell und positiv sein, während \(x\) von 0 nach 1 übergeht. Ist \(\alpha>\alpha'\), so wird \(z=0\) für \(x=0\) und für \(x=1\) wird es einen endlichen Wert haben.

Wie verhält sich nun die Funktion für negative Werte von \(x\)? Hier wird
\[
z=x^{\alpha-\alpha_{\prime}}\Sic{146}Q(x),
\]
wo \(Q\) der Quotient zweier nach ganzen Potenzen von \(x\) fortschreitenden Reihen mit reellen Koeffizienten und für kleine Werte von \(x\) positiv ist.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0661}{III}{79}\WHead{R}{79}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0661}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0661}{79}}%
Also wird in der Nähe von \(x=0\)
\[
z=Q\cdot r^{\alpha-\alpha'}e^{(\alpha-\alpha')i\varphi},
\]
wo \(x=re^{i\varphi}\) gesetzt ist und \(\varphi\) zwischen \(-\pi\) und \(+\pi\) genommen ist. Geht \(x\) in der Nähe der Null von \(+r\) nach \(-r\) durch Werte mit positivem imaginärem Bestandteil, so wird für \(x=-r\)
\[
z=Q(-r)\cdot r^{\alpha-\alpha'}e^{(\alpha-\alpha')i\pi},
\]
also, da für genügend kleines \(r\) \(Q(-r)\) positiv ist, eine Größe mit dem Argument \((\alpha-\alpha')\pi\).

Es sei zunächst \((\alpha-\alpha')<1\), dann wird \(z\) für negative Werte von \(x\) Werte durchlaufen, deren Argument \((\alpha-\alpha')\pi\) ist. Diese Werte liegen daher in der \(z\)-Ebene auf einer geraden Linie, welche mit der Achse der reellen \(z\) den Winkel \((\alpha-\alpha')\pi\) bildet.

Wir haben noch den Verlauf von \(z\) zu untersuchen, wenn \(x\) von 1 bis \(\infty\) geht. Wir wissen, daß \(P^{(\alpha)}\) und \(P^{(\alpha')}\) gleich sind linearen Ausdrücken von \(P^{(\gamma)}\), \(P^{(\gamma')}\) mit konstanten Koeffizienten, und zwar sind diese Koeffizienten reell. Wenn \(x\) größer wird als 1, so ist
\[
\frac{P^{(\gamma')}}{P^{(\gamma)}}=(1-x)^{\gamma'-\gamma}(1+A_1(1-x)+\Wcdots{3}).
\]
Wenn wir für \(0<x<1\) das Argument von \(x\) gleich Null nehmen, so erhalten wir für die Werte von \(z\) die Form
\[
z=\frac{p+p'e^{(\gamma-\gamma')\pi i}}{q+q'e^{(\gamma-\gamma')\pi i}}
\]
und \(p\), \(p'\), \(q\), \(q'\) bleiben immer reell. Die Werte von \(z\) liegen daher auf einem Kreisbogen.

Es fragt sich nur noch, ob \(z\) jeden Wert, der innerhalb dieser Figur liegt, einmal und nur einmal annimmt.

Innerhalb dieses Größengebietes ist \(z\) eine stetige Funktion von \(x\). Wenn wir umgekehrt \(x\) als Funktion von \(z\) betrachten, so wird die Derivierte \(\frac{dz}{dx}\) immer endlich und stetig bleiben, wenn nicht \(x\) eine mehrdeutige Funktion von \(z\) ist; und umgekehrt, wenn dieses der Fall wäre, so würde für einen Verzweigungswert dieser Funktion \(\frac{dz}{dx}=\infty\) oder \(\frac{dz}{dx}=0\) werden müssen.

Um also zu untersuchen, ob \(\frac{dz}{dx}\) immer endlich bleibt, bilden wir
\[
\frac{dz}{dx}=\Sic{147}\frac{Y_1Y_2'-Y_2Y_1'}{Y_2{}^2}
\]

Nun ist
\[
Y_1Y_2'-Y_2Y_1'=Cx^{\alpha+\alpha'-1}(1-x)^{\gamma+\gamma'-1},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0662}{III}{80}\WHead{L}{80}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0662}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0662}{80}}%
\noindent und \(Y_2\) nirgends im Innern unendlich. Also kann \(\frac{dz}{dx}\) nicht verschwinden, außer in den Stellen 0, 1, \(\infty\). [Es wird aber auch nicht unendlich] und darum ist \(x\) innerhalb des von zwei Geraden und dem Kreisbogen begrenzten Gebietes eine eindeutige Funktion von \(z\).\WMark{(\textsuperscript{2})}

Bei komplizierteren Differentialgleichungen wird im allgemeinen \(x\) nicht eine eindeutige Funktion von \(z\) werden.

In der Theorie der ganzen elliptischen Integrale hat man auch den Quotienten \(\frac{K'}{K}\) als Variable eingeführt, und ähnlich ist es auch bei diesen Funktionen.

\begin{center}
3.
\end{center}

Wir bedürfen jetzt der Abbildung der Kugelfläche auf eine Ebene, so daß die kleinsten Teile einander ähnlich werden.\WMark{(\textsuperscript{3})} Wir führen auf der Kugel vom Radius 1 Polarkoordinaten ein und verstehen unter \(\varTheta\) den Bogen eines größten Kreises durch einen festen Punkt \(O\), von 0 an gezählt, und unter \(\varphi\) den Winkel dieses größten Kreises mit einem festen größten Kreis in \(O\), so daß \(\varTheta=\) const. die Gleichung der Parallelkreise und \(\varphi=\) const. die Gleichung der Meridiankurven wird.

Die Koordinaten eines Punktes in der Ebene bezeichnen wir mit \(u\), \(v\) und diese werden zufolge der Abbildung Funktionen von \(\varTheta\), \(\varphi\).

Das Linienelement auf der Kugelfläche wird
\[
d\varTheta^2+\sin\varTheta^2\OldSquare{}d\varphi\Sic{148}
\]
und in der Ebene
\[
du^2+dv^2.
\]
Das Verhältnis
\[
\frac{d\varTheta^2+\sin\varTheta^2d\varphi^2}{du^2+dv^2}=\frac{(d\varTheta+i\sin\varTheta\,d\varphi)\,(d\varTheta-i\sin\varTheta\,d\varphi)}{(du+i\,dv)\,(du-i\,dv)}
\]
soll nun unabhängig von dem Verhältnis \(d\varTheta:d\varphi\) sein. Daher müssen die Faktoren des Zählers einzeln durch die des Nenners teilbar sein, und zwar können wir immer annehmen, daß \(du+idv\) den Faktor \(d\varTheta+i\sin\varTheta d\varphi\) teilt. Denn wir können ja die Koordinaten in der Ebene beliebig annehmen. Würden wir die andere Annahme machen, so würde die Ähnlichkeit die entgegengesetzte sein.

Wenn wir \(u+iv=z\) setzen, so ist
\[
dz=m\,(d\varTheta+i\sin\varTheta d\varphi),
\]
wo \(m\) eine Funktion von \(\varTheta\) und \(\varphi\) bedeutet und so zu wählen ist, daß die rechte Seite ein vollständiges Differential ist. Setzen wir \(m=(\sin\varTheta)^{-1}\), so bekommen wir
\[
z=\log\,\mathrm{tang}\,\frac{\varTheta}{2}+i\varphi.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0663}{III}{81}\WHead{R}{81}{III. Vorlesungen über die hypergeometrische Reihe.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{6}}%
\Folio{N-0663}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0663}{81}}%
\noindent Die allgemeinste Lösung der Aufgabe bekommen wir, wenn wir eine Funktion der complexen Variablen \(\log\mathrm{tang}\,\frac{\varTheta}{2} + i\varphi\) für \(z\) nehmen.

Wir setzen \(z = \mathrm{tang}\,\frac{\varTheta}{2}\,e^{i\varphi}\).

Diese Funktion nimmt auf der Kugeloberfläche jeden Wert einmal und nur einmal an, wenn \(\varTheta\) von \(0\) bis \(\pi\) geht und \(\varphi\) von \(0\) bis \(2\pi\). Für den einen Pol wird dann \(z = 0\) und für den andern unendlich. Man kann den Punkt der Kugel, welcher einem Punkt der Ebene entspricht, leicht finden, wenn man sich die Kugel die \(z\)-Ebene im Nullpunkt berührend denkt, und dann von diesem aus auf der Kugel den Winkel \(\varTheta\) zählt. Man hat nur den andern Pol mit \(z\) zu verbinden und den Schnittpunkt von \(Pz\) mit der Kugel aufzusuchen. Zwei Punkten, welche auf der Kugel diametral gegenüber liegen, entsprechen die Werte \(c\) und \(1/c'\Sic{149}\), wenn \(c\) und \(c'\) konjugierte Größen sind. Geht ein Kreis durch die Punkte \(a\) und \(b\), so ist auf diesem Kreis das Argument von \(\frac{z-a}{z-b}\) konstant.

\begin{center}4.\end{center}

Wir haben früher den Quotienten zweier Partikularlösungen \(P^{(\alpha)}\!:\!P^{(\alpha')}\) durch \(z\) bezeichnet und haben untersucht, wie sich \(z\) ändert, wenn \(x\) die Begrenzung des Gebietes der Größen mit positivem imaginärem Bestandteil durchläuft. Wir erhalten so als Begrenzung des Gebietes für \(z\) zwei gerade Linien, welche den Winkel \((\alpha-\alpha')\pi\) miteinander bilden in dem \(x = 0\) entsprechenden Punkte, und einen Kreisbogen, welcher mit den beiden Geraden resp. die Winkel \((\beta-\beta')\pi\), \((\gamma-\gamma')\pi\) bildet.

Wir setzen diese drei Winkel als positiv und kleiner als \(\pi\) voraus [Ist dann auch noch ihre Summe größer als \(\pi\),] so kann man die Übertragung dieser ebenen Figur auf die Kugel immer so einrichten, daß den Begrenzungslinien größte Kreise entsprechen.

Dann wird das Gebiet von \(z\) auf der Kugel auf ein sphärisches Dreieck abgebildet, dessen Winkel \((\alpha-\alpha')\pi\), \((\beta-\beta')\pi\), \((\gamma-\gamma')\pi\) sind, und die wir mit \(\lambda\pi\), \(\mu\pi\), \(\nu\pi\) bezeichnen. Betrachten wir die Verteilung der Werte von \(x\) auf diesem sphärischen Dreieck, so wird an der Spitze des Winkels \(\lambda\pi\): \(x = 0\), an der Spitze von \(\mu\pi\): \(x = \infty\) und an der Spitze von \(\nu\pi\): \(x = 1\) werden. Denken wir uns die Funktion \(x\) fortgesetzt über eine der Begrenzungslinien, so wird, während \(x\) die Werte mit negativem imaginärem Bestandteil durchläuft, \(z\) die Werte durchlaufen müssen, welche in einem symmetrisch-kongruenten anstoßenden sphärischen Dreieck liegen. Es würden sich so beständig%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0664}{III}{82}\WHead{L}{82}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0664}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0664}{82}}%
symmetrisch-kongruente sphärische Dreiecke anschließen. Auf diese Weise lassen sich die Werte, welche die Funktion \(z\) von \(x\) annimmt, wenn diese Funktion beliebig weit fortgesetzt wird, geometrisch darstellen.

\begin{center}5.\end{center}

Betrachten wir also \(x\) als Funktion von \(z\), \(x = f(z)\), so wird diese Funktion außer von \(z\) nur noch abhängen von den Exponentendifferenzen \(\lambda, \mu, \nu\). Denn die Ausdrücke für \(z\) bleiben ungeändert, wenn wir \(y\) mit einem Ausdruck von der Form \(x^{\delta}(1-x)^{\varepsilon}\) multiplizieren. Bezeichnet \(x_1\) eine andere ähnliche Funktion von \(z\) mit den Exponentendifferenzen \(\lambda_1, \mu_1, \nu_1\), so kann man sich die Frage stellen: \textit{In welchen Fällen findet zwischen \(x\) und \(x_1\) eine algebraische Relation statt?}

Wenn wir nun annehmen, daß zwischen \(x\) und \(x_1\) eine algebraische Gleichung \(F(\overset{m}{x}, \overset{n}{x}_1) = 0\) besteht, so können wir ein Gebiet für \(z\) abgrenzen, so daß in diesem Gebiet die Funktionen \(x\) und \(x_1\) jedes der Gleichung \(F = 0\) genügende Wertepaar einmal und nur einmal annehmen. Nun entsprechen einem bestimmten Werte von \(x\) \(n\) Werte von \(x_1\), es wird also jeder Wert von \(x\) in diesem Gebiete \(n\)-mal vorkommen müssen, also das Größengebiet von \(x\) die ganze unendliche Ebene \(n\)-mal überdecken. Dann aber besteht das Gebiet von \(z\) aus \(n\) Paaren symmetrisch-kongruenter, sphärischer Dreiecke, mit den Winkeln \(\lambda\pi\), \(\mu\pi\), \(\nu\pi\). Ebenso wird aber jeder Wert von \(x_1\) \(m\)-mal vorkommen müssen und es muß daher dieselbe Figur sich auch aus \(m\) Paaren symmetrisch-kongruenter Dreiecke mit den Winkeln \(\lambda_1\pi\), \(\mu_1\pi\), \(\nu_1\pi\) zusammensetzen lassen.

Es muß sich also dann ein und dieselbe sphärische Figur sowohl aus \(n\) Paaren symmetrisch-kongruenter Dreiecke mit den Winkeln \(\lambda\pi\), \(\mu\pi\), \(\nu\pi\) zusammensetzen lassen, als auch aus \(m\) Paaren solcher Dreiecke mit den Winkeln \(\lambda_1\pi\), \(\mu_1\pi\), \(\nu_1\pi\).

Das ist dieselbe Frage, wie die folgende: Wann läßt sich eine Funktion \(z(x)\) durch eine algebraische Substitution in eine ähnliche transformieren?\WMark{(\textsuperscript{4})}

Wir haben nun schon einige solche algebraische Transformationen kennen gelernt und wollen diese jetzt geometrisch deuten.

Es konnte jede der Funktionen \(P(\mu, \nu, \frac{1}{2}, x)\), \(P(\nu, 2\mu, \nu, x_1)\), \(P(\mu, 2\nu, \mu, x_2)\) durch die andern ausgedrückt werden, wobei
\[x = 4x_1(1-x_1) = \frac{1}{4x_2(1-x_2)}\]
war.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0665}{III}{83}\WHead{R}{83}{III. Vorlesungen über die hypergeometrische Reihe.}\WSig{}{6*}}%
\Folio{N-0665}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0665}{83}}%
Wir hätten also ein rechtwinkliges sphärisches Dreieck, in welchem ein Winkel \(\mu\pi\), der andere \(\nu\pi\) ist.

Wenn wir an dieses längs der Basis ein symmetrisch-kongruentes Dreieck anlegen, so können wir das sphärische Viereck \(ABCD\) auch zerlegen in zwei symmetrisch-kongruente Dreiecke mit den Winkeln \(2\mu\pi, \nu\pi, \nu\pi\) oder \(2\nu\pi, \mu\pi, \mu\pi\).

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(46,78)(-4,-12)
\qbezier(0,30)(5,48)(18.75,60)
\qbezier(18.75,60)(32.5,48)(37.5,30)
\qbezier(37.5,30)(32.5,12)(18.75,0)
\qbezier(18.75,0)(5,12)(0,30)
\put(0,30){\line(1,0){37.5}}
\put(18.75,0){\line(0,1){60}}
\put(17.6,61.5){\small$B$}
\put(17.6,-4.5){\small$D$}
\put(-4,29){\small$A$}
\put(38.6,29){\small$C$}
\put(16.3,54){\scriptsize$\nu$}
\put(19.5,54){\scriptsize$\nu$}
\put(16.3,4){\scriptsize$\nu$}
\put(19.5,4){\scriptsize$\nu$}
\put(2.6,31){\scriptsize$\mu$}
\put(2.6,27.3){\scriptsize$\mu$}
\put(32.5,31){\scriptsize$\mu$}
\put(32.5,27.3){\scriptsize$\mu$}
\put(15.6,31.9){\tiny$\frac{1}{2}$}
\put(19.8,31.9){\tiny$\frac{1}{2}$}
\put(12.9,26.8){\tiny$\frac{1}{2}$}
\put(15.4,26.8){\scriptsize$O$}
\put(19.8,26.8){\tiny$\frac{1}{2}$}
\put(14.5,-10){\scriptsize Fig.~3.}
\end{picture}
\end{center}

Wir können auch leicht die algebraischen Gleichungen zwischen den Funktionen \(x, x_1, x_2\) finden, welche zu den einzelnen Dreiecken gehören, nämlich \(x\) zu \(AOB\), \(x_1\) zu \(ADB\) und \(x_2\) zu \(ACB\). Nehmen wir an, \(x\) erhalte in \(O\) den Wert \(1\), in \(B\) den Wert \(0\) und in \(C\) --- und daher auch in \(A\) --- den Wert \(\infty\). Weil nun das Viereck einerseits aus zwei Paaren zu \(x\) gehöriger und andrerseits aus einem Paar zu \(x_1\) gehöriger Dreiecke zusammengesetzt ist, so ist \(x\) eine rationale Funktion von \(x_1\), welche jeden Wert zweimal annimmt, wenn \(x_1\) alle seine Werte einmal annimmt. Nehmen wir an, \(x_1\) nehme die Werte \(\infty, 1, 0\) an resp. in \(ADB\), so wird \(x_1\) auch in \(C\) den Wert \(\infty\) annehmen. Dann wird \(x\) nur unendlich, wenn es auch \(x_1\) wird, und ist daher eine ganze rationale Funktion zweiten Grades von \(x_1\), welche für \(x_1 = 0, 1\) verschwindet. Daher ist
\[x = cx_1(1-x_1),\]
wo die Konstante \(c\) durch die Bemerkung bestimmt werden kann, daß bei einmaliger Umlaufung des Punktes \(0\) mit der Variablen \(z\) der zugehörige Wert von \(x_1\) einmal umkreist wird, dagegen von \(x\) der Wert \(1\) zweimal. Also verschwindet, wenn \(x_1\) für \(z = 0\) den Wert \(\xi_1\) annimmt, auch die Derivierte \(\dfrac{dx}{dx_1}\) für \(x_1 = \xi_1\). Dies gibt \(\xi_1 = \dfrac{1}{2}\), \(c = 4\). Damit ist die frühere Transformation
\[x = 4x_1(1-x_1)\]
wiedergewonnen. Ebenso könnte man die Gleichung \(x = \frac{1}{4x_2(1-x_2)}\) erhalten.

Man würde auch auf geometrischem Wege finden, daß, wenn zwei Exponentendifferenzen ganz willkürlich bleiben sollen, keine andern Transformationen möglich sind, indem sich keine andere Figur auf mehr als eine Art aus Paaren symmetrisch-kongruenter Dreiecke zusammensetzen läßt. Für den Fall, daß nur eine Exponentendifferenz willkürlich ist, haben wir zunächst das gleichseitige Dreieck \(ABC\) (Fig.~4) mit den Winkeln \(\nu\pi\). Zerlegen wir dieses durch die%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0666}{III}{84}\WHead{L}{84}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0666}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0666}{84}}%
\par\noindent\begin{minipage}[c]{.292\linewidth}\centering
\setlength{\unitlength}{.803mm}
\begin{picture}(52,136)(-6,-13)
\qbezier(20.8,116.5)(-2,100)(0,58)
\qbezier(0,58)(-2,16)(20.8,0)
\qbezier(20.8,116.5)(43.6,100)(41.6,58)
\qbezier(41.6,58)(43.6,16)(20.8,0)
\put(20.8,0){\line(0,1){116.5}}
\put(0,58){\line(1,0){41.6}}
\qbezier(1.3,82.3)(20.15,78.85)(41.6,58)
\qbezier(40.3,82.3)(21.45,78.85)(0,58)
\qbezier(1.3,33.7)(20.15,37.15)(41.6,58)
\qbezier(40.3,33.7)(21.45,37.15)(0,58)
\put(19.2,118.5){\scriptsize$C$}
\put(19.2,-5){\scriptsize$D$}
\put(-5,56.8){\scriptsize$A$}
\put(42.8,56.8){\scriptsize$B$}
\put(-4.5,81.5){\scriptsize$E$}
\put(41.8,81.5){\scriptsize$F$}
\put(-4.5,32.5){\scriptsize$H$}
\put(41.8,32.5){\scriptsize$G$}
\put(21.5,77){\scriptsize$K$}
\put(16.6,53.8){\scriptsize$M$}
\put(16.9,36.1){\scriptsize$L$}
\put(17.3,109){\tiny$\frac{\nu}{2}$}
\put(21.4,109){\tiny$\frac{\nu}{2}$}
\put(2.6,84.8){\tiny$\frac{1}{2}$}
\put(2,78.5){\tiny$\frac{1}{2}$}
\put(36.8,84.8){\tiny$\frac{1}{2}$}
\put(37.8,78.5){\tiny$\frac{1}{2}$}
\put(17.2,78.6){\tiny$\frac{1}{3}$}
\put(26.0,79.7){\tiny$\frac{1}{3}$}
\put(13,73.8){\tiny$\frac{1}{3}$}
\put(26.3,73.6){\tiny$\frac{1}{3}$}
\put(17.4,69){\tiny$\frac{1}{3}$}
\put(21.6,69){\tiny$\frac{1}{3}$}
\put(1.2,62){\tiny$\frac{\nu}{2}$}
\put(5,59){\tiny$\frac{\nu}{2}$}
\put(38,62){\tiny$\frac{\nu}{2}$}
\put(35,59){\tiny$\frac{\nu}{2}$}
\put(17.3,60){\tiny$\frac{1}{2}$}
\put(21.9,60){\tiny$\frac{1}{2}$}
\put(16.8,46.6){\tiny$\frac{1}{3}$}
\put(22.7,46.6){\tiny$\frac{1}{3}$}
\put(17.3,4){\tiny$\frac{\nu}{2}$}
\put(21.4,4){\tiny$\frac{\nu}{2}$}
\put(15,-12){\scriptsize Fig.~4.}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.684\linewidth}
\setlength{\parindent}{1.2em}\setlength{\emergencystretch}{2em}
\noindent Winkelhalbierenden, so erhalten wir drei Paare symmetrisch-kongruenter Dreiecke mit den Winkeln \(\dfrac{\pi}{2}\), \(\dfrac{\pi}{3}\), \(\dfrac{\nu\pi}{2}\), und daher läßt sich die Funktion \(P(\nu, \nu, \nu, x)\) durch eine algebraische Transformation in die Funktion
\[P\left(\frac{1}{2}, \frac{1}{3}, \frac{\nu}{2}, x_1\right)\]
überführen oder auch unter Anwendung der vorigen Transformation in die Funktion
\[P\left(\frac{1}{3}, \frac{1}{3}, \nu, x_2\right) \text{ und } P\left(\frac{2}{3}, \frac{\nu}{2}, \frac{\nu}{2}, x_3\right),\]
und auch in
\[P\left(\nu, \frac{\nu}{2}, \frac{1}{2}, x_4\right), \quad P\left(\frac{\nu}{2}, 2\nu, \frac{\nu}{2}, x_5\right).\]

Das rechtwinklig gleichschenklige sphärische Dreieck \(ABC\) (Fig.~5) würde zur Funktion
\[P\left(\frac{1}{2}, \nu, \nu, x\right)\]
gehören und die Transformation ergeben in \(P(\nu, 2\nu, \nu, x_1)\) und \(P\Bigl(\dfrac{1}{4}, \nu, \dfrac{1}{2}, x_2\Bigr)\), sowie in \(P\Bigl(\dfrac{1}{4}, 2\nu, \dfrac{1}{4}, x_3\Bigr)\).
\end{minipage}\par
\medskip
\par\noindent\begin{minipage}[c]{.292\linewidth}\centering
\setlength{\unitlength}{.803mm}
\begin{picture}(58,114)(-7,-12)
\qbezier(0,82.5)(20,104)(47,94)
\qbezier(47,94)(50,67)(35,47.5)
\qbezier(35,47.5)(54,24)(46.5,0)
\qbezier(46.5,0)(20.75,-8.5)(0,13)
\put(0,13){\line(0,1){69.5}}
\put(0,47.5){\line(1,0){35}}
\Line(0,47.5)(47,94)
\Line(0,47.5)(46.5,0)
\qbezier(0,82.5)(22.5,69.6)(35,47.5)
\qbezier(0,13)(22.5,23.95)(35,47.5)
\put(-5.5,83){\scriptsize$C$}
\put(48,95){\scriptsize$D$}
\put(-6,46.3){\scriptsize$A$}
\put(37,46.3){\scriptsize$B$}
\put(-6,11.5){\scriptsize$E$}
\put(47.8,-1.5){\scriptsize$H$}
\put(18.8,70.3){\scriptsize$F$}
\put(20.0,31.4){\scriptsize$G$}
\put(3.3,82.3){\tiny$\nu$}
\put(1.2,78.8){\tiny$\nu$}
\put(41,91.5){\tiny$\frac{1}{4}$}
\put(43.8,87.5){\tiny$\frac{1}{4}$}
\put(15.2,66.3){\tiny$\frac{1}{2}$}
\put(23.3,66.3){\tiny$\frac{1}{2}$}
\put(18.8,62){\tiny$\frac{1}{2}$}
\put(1.5,52.5){\tiny$\frac{1}{4}$}
\put(4.8,49.3){\tiny$\frac{1}{4}$}
\put(4.8,44.5){\tiny$\frac{1}{4}$}
\put(1.5,41.3){\tiny$\frac{1}{4}$}
\put(35.5,50.8){\tiny$\nu$}
\put(30.8,49){\tiny$\nu$}
\put(31.2,44.5){\tiny$\nu$}
\put(35,42.8){\tiny$\nu$}
\put(16.4,31.8){\tiny$\frac{1}{2}$}
\put(14.2,26.5){\tiny$\frac{1}{2}$}
\put(23.2,26.5){\tiny$\frac{1}{2}$}
\put(19,22.3){\tiny$\frac{1}{2}$}
\put(1.2,16){\tiny$\nu$}
\put(4,12){\tiny$\nu$}
\put(44.5,7){\tiny$\frac{1}{4}$}
\put(40.8,2){\tiny$\frac{1}{4}$}
\put(17,-11){\scriptsize Fig.~5.}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.684\linewidth}
\setlength{\parindent}{1.2em}\setlength{\emergencystretch}{2em}
Außer diesen Transformationen, bei denen noch eine Exponentendifferenz willkürlich bleibt, müssen aber noch einige andere stattfinden, bei welchen alle Exponentendifferenzen feste Werte haben. Jeder reguläre Körper muß auf eine solche Transformation führen, denn wir haben ja hier die Zusammensetzung einer und derselben sphärischen Figur aus kongruenten sphärischen Dreiecken. Ist aber diese bekannt, so lassen sich die Transformationen leicht wirklich aufstellen.

Eine besondere Behandlung würde der Fall erfordern, wo eine Exponentendifferenz gleich Null [oder die Summe der drei Winkel \(\leqq \pi\) ist].\WMark{(\textsuperscript{5})} In diesem Falle wird man statt der sphärischen Dreiecke ebene Figuren zu betrachten haben.
\end{minipage}\par

\begin{center}6.\end{center}

Wir wurden auf diese letztere Betrachtung geführt durch die Einführung des Quotienten zweier Partikularlösungen unserer%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0667}{III}{85}\WHead{R}{85}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0667}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0667}{85}}%
Differentialgleichung oder vielmehr durch Betrachtung des Quotienten als Funktion der unabhängigen Variablen.

Wir müssen nun noch andere Funktionen betrachten, die ebenfalls mit den Lösungen linearer homogener Differentialgleichungen zusammenhängen.

Wir haben bisher nur Differentialgleichungen von der Form behandelt
\[
a_0\,\frac{d^ny}{dx^n}+a_1\,\frac{d^{n-1}y}{dx^{n-1}}+a_2\,\frac{d^{n-2}y}{dx^{n-2}}+\Wcdots{3}+a_ny=0,
\]
wo die \(a_0, a_1, a_2, \Wcdots{3}, a_n\) rationale Funktionen von \(x\) waren, und die wesentlichste Eigenschaft der Lösungen war, daß, wenn wir \(n\) Partikularlösungen haben, jede andere Lösung ein linearer Ausdruck mit konstanten Koeffizienten eben dieser ist. Daraus folgt, daß, wenn die Koeffizienten und \(x\) wieder denselben Wert annehmen, diese Funktionen lineare Funktionen der früheren sein müssen. Wir haben aber den Fall noch nicht behandelt, wo die Differentialgleichung linear ist, aber nicht homogen, so daß die rechte Seite nicht Null ist, sondern eine gegebene Funktion von \(x\). Wir wollen annehmen, wir hätten eine solche Differentialgleichung
\[
a_0\,\frac{d^n\eta}{dx^n}+a_1\,\frac{d^{n-1}\eta}{dx^{n-1}}+a_2\,\frac{d^{n-2}\eta}{dx^{n-2}}+\Wcdots{3}+a_n\eta=C(x).
\]
Die Auflösung einer solchen Gleichung läßt sich zurückführen auf die Auflösung einer linearen homogenen Gleichung \(n^{\text{ter}}\) Ordnung, und zwar gibt es hauptsächlich zwei Methoden, die beide von \textls{Lagrange} herrühren.

Wenn man die \(n\) partikulären Integrale \(y_1, y_2, y_3, \Wcdots{3}, y_n\) der Gleichung für \(C(x)=0\) kennt, so wird, wenn man für \(y\) den Ausdruck \(C_1y_1+C_2y_2+C_3y_3+\Wcdots{3}+C_ny_n\) setzt, dieser Ausdruck der ersten Differentialgleichung genügen, wenn die \(C_i\) Konstanten sind. Wenn man aber diesen Ausdruck in die zweite Differentialgleichung einführt und die \(C_i\) als Funktionen von \(x\) betrachtet, so verschwinden die Glieder, welche die \(C_i\) selbst enthalten und man hat dann noch einen Ausdruck, der nur die Derivierten der \(C_i\) enthält. Diese Differentialgleichung für die Derivierten der \(C_i\) läßt sich dann integrieren und \(\eta\) daraus bestimmen. Man bekommt dann die \(C_i\) durch bloße Quadraturen, aber es sind mehrere Integrationen nacheinander auszuführen.

Es gibt nun eine andere, ebenfalls von \textls{Lagrange} herrührende Methode, die bequemer ist. Diese besteht darin, daß man die gegebene Differentialgleichung mit einem unbestimmten Faktor \(v\) multipliziert und dann zwischen den Grenzen 0 und \(x\) beiderseits integriert. Die%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0668}{III}{86}\WHead{L}{86}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0668}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0668}{86}}%
einzelnen Glieder der linken Seite sind dann durch partielle Integration so umzuformen, daß in jedem Glied \(\eta\) als Faktor unter dem Integralzeichen erscheint.

Man erhält so bei unbestimmter Integration
\begin{gather*}
\int\eta\left(a_nv-\frac{d(a_{n-1}v)}{dx}+\frac{d^2(a_{n-2}v)}{dx^2}-\frac{d^3(a_{n-3}v)}{dx^3}+\Wcdots{3}\right)dx\\
+\eta\left(a_{n-1}v-\frac{d(a_{n-2}v)}{dx}+\Wcdots{3}\right)+\frac{d\eta}{dx}\left(a_{n-2}v-\frac{d(a_{n-3}v)}{dx}+\Wcdots{3}\right)\\
\qquad\qquad+\Wcdots{3}+a_0v\,\frac{d^{n-1}\eta}{dx^{n-1}}=\int C(x)v\,dx.
\end{gather*}
Wird dann für \(v\) eine Lösung der Differentialgleichung\,\WMark{(\textsuperscript{6})}
\[
a_nv-\frac{d(a_{n-1}v)}{dx}+\frac{d^2(a_{n-2}v)}{dx^2}-\Wcdots{3}+(-1)^n\,\frac{d^n(a_0v)}{dx^n}=0
\]
gesetzt, so fällt das Integral links weg. Bezeichnen wir die \(n\) unabhängigen partikulären Lösungen derselben mit \(v_1, v_2, v_3, \Wcdots{3}, v_n\), so können wir für \(v\) setzen \(c_1v_1+c_2v_2+\Wcdots{3}+c_nv_n\) und die Verhältnisse der \(c_1, c_2, \Wcdots{3}, c_n\) so bestimmen, daß, wenn wir die Integration zwischen 0 und \(x\) ausführen, an der obern Grenze alle Koeffizienten von \(\eta\) und seinen Derivierten verschwinden bis auf eine. Wir erhalten so \(\eta\) und seine Derivierten ausgedrückt durch einfache Integrale. Was nun die Eigenschaften dieser Funktionen betrifft, so haben wir früher nur bemerkt, daß dieselben sich zurückführen lassen auf die Lösungen einer homogenen Differentialgleichung \(n^{\text{ter}}\) Ordnung. Wenn \(\eta\) irgend eine Lösung bedeutet, so ist auch \(\eta+c_1y_1+c_2y_2+c_3y_3+\Wcdots{3}+c_ny_n\) eine solche und jede andere ist in dieser Form enthalten, denn der Teil, der von den \(y\) herrührt, wird gleich 0 und der von \(\eta\) herührende\Sic{150} \(=C(x)\). Daraus folgt nun, daß die Funktion \(\eta\) übergeht in \(\eta+c_1y_1+c_2y_2+c_3y_3+\Wcdots{3}+c_ny_n\), wenn \(x\) und die Koeffizienten wieder denselben Wert annehmen.

\begin{center}
7.
\end{center}

Gehen wir jetzt zu speziellen Fällen über, so haben wir gefunden, daß das Integral
\[
\int s^a(1-s)^b(1-xs)^c\,ds
\]
zwischen irgend zwei Werten genommen, für welche die Funktion unter dem Integralzeichen gleich Null wird, als Funktion von \(x\) einer Differentialgleichung zweiter Ordnung mit rationalen Koeffizienten in \(x\) genügen muß, und zwar folgt dies daraus, daß sich die Werte, in welche%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0669}{III}{87}\WHead{R}{87}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0669}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0669}{87}}%
das Integral übergeht, wenn \(x\) einen der Punkte \(0,\ 1,\ \infty\) umläuft, homogen und linear mit konstanten Koeffizienten durch zwei unter ihnen ausdrücken ließen. Die Differentialgleichung können wir leicht verifizieren, indem wir das Integral einsetzen. Wenn wir nun links statt des bestimmten Integrals das unbestimmte einsetzen, so läßt sich die Integration auch unbestimmt ausführen, aber das Resultat verschwindet dann nicht an den Grenzen und die rechte Seite wird dann nicht gleich Null.

Es war
\begin{gather*}
P\begin{pmatrix}0&\infty&1&\\ \alpha&\beta&\gamma&x\\ \alpha'&\beta'&\gamma'&\end{pmatrix}\\
=\mathrm{const.}\;x^{\alpha}(1-x)^{\gamma}\int s^{-\alpha'-\beta'-\gamma'}(1-s)^{-\alpha'-\beta-\gamma}(1-xs)^{\alpha-\beta-\gamma}\Sic{151}\,ds,
\end{gather*}
das Integral genommen zwischen irgend zweien der Werte \(0, 1, \infty, x^{-1}\). Wir wollen noch \(\alpha\) und \(\gamma\) gleich Null setzen und schreiben
\[
y=\int s^a(1-s)^b(1-xs)^c\,ds.
\]
Die linke Seite der Differentialgleichung wird dann
\[
(1-x)\,\frac{d^2y}{(d\log x)^2}+(a+b+1-(a-c+1)x)\,\frac{dy}{d\log x}+c(1+a)xy.
\]
Substituieren wir für \(y\) die Funktion
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds,
\]
so wird der obige Ausdruck eine Funktion von \(s\) und \(x\), \(F(s,x)\). Wenn nun \(s\) einen geschlossenen Weg durchläuft, so wird sich \(\eta\) ändern, aber der neue Wert von \(\eta\) wird sich homogen und linear ausdrücken lassen durch das Integral von 0 bis \(s\) und Integrale zwischen den Grenzen \(0, 1, \infty, x^{-1}\). Da nun die letzteren Integrale den Differentialausdruck zu Null machen, so kann sich \(F(s,x)\) nur um einen konstanten Faktor ändern, wenn \(s\) einen geschlossenen Weg durchläuft; außerdem muß es für \(s=0,\ 1,\ \infty,\ x^{-1}\) verschwinden bei geeigneter Beschränkung von \(a, b, c\). Dadurch könnte man den Ausdruck direkt bestimmen. Rechnet man denselben durch Einsetzen des Integrals für \(\eta\) aus, so erhält man
\begin{gather*}
F(s,x)=cx\int s^a(1-s)^b(1-xs)^{c-2}((a+1)(1-xs)(1-s)\\
-(b+1)s(1-xs)-(c-1)s(1-s)x)\,ds=cxs^{a+1}(1-s)^{b+1}(1-xs)^{c-1},
\end{gather*}
wenn für die untere Grenze eine Nullstelle der rechten Seite gewählt wird.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0670}{III}{88}\WHead{L}{88}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0670}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0670}{88}}%
Wir erhalten also für das Integral
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds
\]
die Differentialgleichung
\begin{gather*}
(1-x)\,\frac{d^2\eta}{(d\log x)^2}+(a+b+1-(a-c+1)x)\,\frac{d\eta}{d\log x}+c(1+a)x\eta\\
=cxs^{a+1}(1-s)^{b+1}(1-xs)^{c-1}.
\end{gather*}

\begin{center}
8.
\end{center}

Wir wollen annehmen, wir hätten eine Differentialgleichung von der Form
\[
f(x)\,\frac{d^2y}{dx^2}+g(x)\,\frac{dy}{dx}+h(x)y=0
\]
und wollen versuchen, unsere Differentialgleichung durch ein bestimmtes Integral zu lösen.

Dies gelingt sehr häufig durch den Ansatz\,\WMark{(\textsuperscript{7})}
\[
y=\int(x-s)^{\alpha}v\,ds,
\]
wobei \(v\) eine Funktion von \(s\) allein ist, und die Grenzen von \(x\) unabhängig sein sollen. Wir substituieren den Ausdruck in die Differentialgleichung und bekommen dann unter dem Integralzeichen
\[
v\Bigl(\alpha(\alpha-1)f(x)(x-s)^{\alpha-2}+\alpha g(x)(x-s)^{\alpha-1}+h(x)(x-s)^{\alpha}\Bigr).
\]
Wir können nun \(f(x), g(x), h(x)\) nach Potenzen von \((x-s)\) entwickeln, und wenn die Funktionen \(f, g, h\) ganze rationale Funktionen sind, so werden wir nur eine endliche Anzahl von Gliedern erhalten von der Form
\[
C\varphi(s)(x-s)^{\alpha+h}v.
\]
Durch partielle Integration können wir dann den Exponenten von \((x-s)\) beliebig in jedem Glied erhöhen und so erreichen, daß wir unter dem Integralzeichen einen Ausdruck bekommen
\[
(x-s)^{\alpha+n}P(v),
\]
wo \(P(v)=0\) eine homogene lineare Differentialgleichung für \(v\) ist, welche zwar noch den Parameter \(\alpha\), aber nicht mehr \(x\) enthält.

Die Grenzen müssen dann so gewählt werden, daß der Ausdruck, welcher bei der partiellen Integration heraustritt, an diesen verschwindet.

Wenn wir z.\,B. setzen
\[
f(x)=a_0+a_1x+a_2x^2,\quad g(x)=b_0+b_1x,\quad h(x)=c_0,
\]
so würde die Entwicklung von \(f(x)\) nach Potenzen von \((x-s)\) nur drei Glieder, die von \(g(x)\) nur zwei erhalten und der höchste Exponent von \((x-s)\) würde \(\alpha\) sein.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0671}{III}{89}\WHead{R}{89}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0671}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0671}{89}}%
Wir würden dann für \(v\) die Differentialgleichung erhalten
\[
\frac{d^2(vf(s))}{ds^2}+\frac{d}{ds}(v(\alpha-1)f'(s)+g(s))\Sic{152}+\left(\frac{1}{2}\,\alpha(\alpha-1)f''(s)+\alpha g'(s)+c_0\right)v=0,
\]
und die Grenzen \(s_0\), \(s_1\) im Integral wären so zu bestimmen, daß
\[
\mathop{\Bigg|}\limits_{s_0}^{s_1}\alpha(x-s)^{\alpha-1}\cdot vf(s)+(x-s)^{\alpha}\left(\frac{d(vf(s))}{ds}+v((\alpha-1)f'(s)+g(s))\right)
\]
verschwindet.

Ließen wir aber z. B. die obere Grenze veränderlich, so würden wir eine nicht homogene lineare Differentialgleichung erhalten, welcher das Integral
\[
\eta=\int\limits_{s_0}^{s}(x-s)^{\alpha}v\,ds
\]
genügt.

Wendet man dieses Verfahren auf die Differentialgleichung für
\[
y=\int\limits_0^1 s^a(1-s)^b(1-xs)^c\,ds
\]
an, nachdem man für \(x\) geschrieben hat \(x^{-1}\), so erhält man wieder die früher abgeleitete Differentialgleichung für
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds.
\]

Wenden wir nun diese Betrachtung auf die elliptischen Integrale erster Gattung an.

Man bezeichnet so die Integrale
\[
\frac{1}{2}\int(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}x^{-{}^1\!/_2}\,dx.
\]
Sind die Grenzen 0 und 1, so heißt das Integral ein ganzes elliptisches Integral:
\[
K=\frac{1}{2}\int\limits_0^1(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}x^{-{}^1\!/_2}\,dx.
\]
Die Differentialgleichung für die ganzen elliptischen Integrale lautet
\[
(1-k^2)\,\frac{d^2K}{(2\,d\log k)^2}-k^2\,\frac{dK}{(2\,d\log k)}-\frac{1}{4}\,k^2K=0.
\]

Wenn wir nun aus dieser Differentialgleichung die für das Integral
\[
u=\int\limits_0^x(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}x^{-{}^1\!/_2}\,dx
\]
herleiten, so ergibt sich%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0672}{III}{90}\WHead{L}{90}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0672}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0672}{90}}%
\[
(1-k^2)\,\frac{d^2u}{(2\,d\log k)^2}-k^2\,\frac{du}{(2\,d\log k)}-\frac{1}{4}\,k^2u=-\frac{1}{2}\,k^2x^{{}^1\!/_2}(1-x)^{{}^1\!/_2}(1-k^2x)^{-{}^3\!/_2}
\]
als Differentialgleichung, welcher das unbestimmte elliptische Integral genügt.

Die allgemeine Lösung ist dann
\[
u+CK+C'K'.
\]

Sehr viele Eigenschaften der ganzen elliptischen Integrale wurden erst gefunden durch die Untersuchung des unbestimmten Integrals, und in der That ist dieses eine sehr einfache Funktion des Parameters \(x\). Ebenso verhält es sich mit dem allgemeineren Integral
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds.
\]

Es ist eine viel einfachere Funktion von \(s\) wie von \(x\) und die bestimmten Integrale zwischen den Grenzen 0 und 1 oder 1 und \(x^{-1}\) treten dann bei der Untersuchung des \(\eta\) als Funktion von \(s\) auf. Die allgemeine Lösung der Differentialgleichung ist dann
\[
\eta+C\int\limits_0^1+C'\int\limits_1^{1/x}.
\]

Auf die Differentialgleichungen, welche sich nach der auseinandergesetzten Methode durch bestimmte Integrale lösen lassen, kann man dieselben Bemerkungen anwenden. Aber auch bei solchen, welche sich nicht durch bestimmte Integrale lösen lassen, kann man ähnlich verfahren.

Sei die Differentialgleichung
\[
a_0\,\frac{d^ny}{dx^n}+a_1\,\frac{d^{n-1}y}{dx^{n-1}}+\Wcdots{3}+a_ny=0
\]
und setzt man in die linke Seite für \(y\) eine Funktion von \(x\), welche einen Parameter enthält, so wird die rechte Seite eine Funktion von \(x\) und dem Parameter, welche wir mit \(X\) bezeichnen. Betrachten wir dann die Differentialgleichung
\[
a_0\,\frac{d^n\eta}{dx^n}+a_1\,\frac{d^{n-1}\eta}{dx^{n-1}}+a_2\,\frac{d^{n-2}\eta}{dx^{n-2}}+\Wcdots{3}+a_n\eta=X,
\]
so wird bei passender Wahl von \(X\) und dem Parameter sehr häufig \(\eta\) eine viel einfachere Funktion vom Parameter sein als von \(x\). Diese Transcendenten spielen eine sehr wichtige Rolle für die Theorie dieser Differentialgleichungen.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0673}{III}{91}\WHead{R}{91}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0673}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0673}{91}}%
\begin{center}
9.
\end{center}

Wir wollen noch die ganzen elliptischen Integrale etwas ausführlicher betrachten und untersuchen, wie sich \(K\) und \(K'\) ändern, wenn \(k^2\) nach einem Umlauf um den Punkt 1 wieder denselben Wert annimmt. \(K\) würde dann übergehen in ein Integral von 0 ausgehend positiv um \(k^{-2}\) herum und wieder nach 1 zurück, und wenn wir den letzten Teil dieses Integrationsweges auf das Stück von 1 bis \(k^{-2}\) zusammenziehen, so erhalten wir für den neuen Wert von \(K\)
\[
\begin{aligned}
&\int\limits_0^1\frac{1}{2}\,x^{-{}^1\!/_2}(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}\,dx\\
-2&\int\limits_1^{k^{-2}}\frac{1}{2}\,x^{-{}^1\!/_2}(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}\,dx=K-2iK'.
\end{aligned}
\]

Das Integral für \(K'\) wird dabei gar nicht geändert. Bei einem positiven Umlauf von \(k^{-2}\) um den Nullpunkt geht \(K\) über in \(3K-2iK'\) und \(iK'\) in \(2K-iK'\). Ein positiver Umlauf um den Punkt \(\infty\), oder was dasselbe ist ein negativer um die Punkte 0, 1, würde \(K\) unverändert lassen und \(iK'\) überführen in \(iK'+2K\).

Die Formeln, welche die Abhängigkeit der ganzen elliptischen Integrale vom Modul \(k^2\) geben, sind von \textls{Jacobi} in den \textit{Fundamenta nova theoriae functionum ellipticarum} entwickelt worden. Er nahm als Variable \(q=e^{-\pi\frac{K'}{K}}\), aber in der Differentialgleichung führte er bereits den Quotienten \(K'/K\), also den Quotienten zweier Partikularlösungen, als Variable ein. Wenn wir nun \(K'/K\) als Variable einführen und \(k^2\) als Funktion derselben betrachten wollen,\WMark{(\textsuperscript{8})} so müssen wir fragen: Wie verhält sich \(K'/K\), wenn \(k^2\) die Werte mit positivem imaginärem Teil durchläuft?

Wenn \(k^2\) von 0 bis 1 geht, so bleibt \(K'/K\) reell, und zwar wird es \(\infty\) für \(k^2\) gleich 0 und 0 für \(k'^2=1-k^2=0\), also \(k^2=1\).

Nun läßt sich \(K\) in der Nähe von \(k^2=0\) nach ganzen positiven Potenzen dieser Größe entwickeln und \(K'\) darstellen in der Form
\[
-\frac{1}{\pi}\Sic{153}\log k^2-\frac{2}{\pi}(a_0+a_1k^2+\Wcdots{3}).
\]

Daraus erkennt man, daß wenn \(k^2\) durch Werte mit positivem imaginärem Teil übergeführt wird in \(-k^2\) und dann nach \(-\infty\) geht, \(\dfrac{K'}{K}\) Werte annimmt, deren imaginärer Bestandteil beständig gleich \(-i\) ist, also die Strecke 0, \(-\infty\) auf eine zur reellen Achse parallele Gerade durch den Punkt \(-i\) abgebildet wird.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0674}{III}{92}\WHead{L}{92}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0674}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0674}{92}}%
Ferner gehen \(K\) und \(K'\) ineinander über, wenn \(k^2\) und \(1-k^2\) miteinander vertauscht werden. Damit folgt dann aus der angegebenen Reihenentwicklung, daß der imaginäre Teil von \(\frac{K}{K'}\) konstant, und zwar \(+i\) wird, wenn \(k^2\) von 1 bis \(\infty\) geht, die Werte von \(K'/K\) also auf einem Halbkreis vom Radius \({}^1\!/_2\) liegen, dessen Mittelpunkt im Punkte \(-\frac{1}{2}i\) gelegen ist, und der daher die beiden geraden Linien, nämlich die reelle Achse und die durch den Punkt \(-i\) zu ihr gezogene Parallele, berührt. Diese Figur würde uns die Werte veranschaulichen, welche \(K'/K\) annimmt, wenn \(k^2\) die Werte mit positivem imaginärem Bestandteil annimmt. Fügen wir dazu das Gebiet der Werte von \(K'/K\), welche den Werten mit negativen imaginären Bestandteilen entsprechen und welches längs der Linie \(k^2=0\) bis \(k^2=1\) mit dem ersten zusammenhängt, so gibt uns das Innere dieser Figur die Werte, welche \(\frac{K'}{K}\) annimmt, wenn \(k^2\) die ganze Ebene durchläuft, ohne jedoch eine der Strecken \(0, -\infty\) oder \(1, \infty\) zu überschreiten.

Wir können nun auch untersuchen, welche Werte \(\frac{K'}{K}\) annimmt, wenn \(k^2\) eine dieser Strecken überschreitet und also z. B. einen positiven Umlauf um den Punkt 1 macht. Dann geht \(\frac{K'}{K}\) über in \(\frac{K'}{K-2iK'}\), und wir haben nur nachzusehen, welche Größen \(\frac{K'}{K-2iK'}\) durchläuft, wenn \(\frac{K'}{K}\) die erste Figur durchläuft. Wir würden dann finden, daß dieses Größengebiet ebenfalls von einem Halbkreis, welcher über der Strecke \(0, i\) steht und drei kleineren Halbkreisen, von denen einer über \(\frac{1}{2}i, i\) und die beiden andern über \(\frac{1}{2}i, \frac{1}{3}i\) und \(\frac{1}{3}i, 0\) stehen, begrenzt wird.

Dem Werte \(k^2=0\) würde jetzt der Wert \(\frac{1}{2}i\) entsprechen, dem Werte \(k^2=1\) der Wert \(\frac{1}{3}i\). Wir würden überhaupt \(k\) bestimmen können, wenn \(\frac{K'}{K}\) gleich wird \(\sqrt{-1}\) multipliziert mit rationalen Zahlen, bloß dadurch, daß wir untersuchen, wie sich die Funktion \(\frac{K'}{K}\) ändert, wenn \(k^2\) immer wieder denselben Wert, aber auf verschiedenen Wegen, annimmt.

Wenn wir auf diese Weise die Funktion \(\frac{K'}{K}\) verfolgen, so würden wir auch finden, daß, wie weit wir auch die Funktion fortsetzen mögen, \(\frac{K'}{K}\) doch jeden Wert nur einmal annimmt, wenn \(k^2\) beliebig oft sich um die Punkte 0, 1, \(\infty\) herum bewegt. Die Funktion nimmt also jeden komplexen Wert [mit positivem reellem Teil] nur einmal an.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0675}{III}{93}\WHead{R}{93}{III. Vorlesungen über die hypergeometrische Reihe.}}%
\Folio{N-0675}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0675}{93}}%
Haben wir nun eine Funktion \(Y\), die nur unstetig und vieldeutig wird für 0, 1, \(\infty\), so können wir in diese Funktion für \(x\) setzen \(\varphi(z)\), wo \(k^2=\varphi\left(\frac{K'}{K}\right)\) ist. Dann wird \(Y\) eine Funktion von \(z\), die für

\begin{center}
\setlength{\unitlength}{.8pt}
\begin{picture}(340,375)(0,0)
\put(40,3){\line(0,1){368}}
\put(40,350){\line(1,0){297}}
\put(40,190){\line(1,0){297}}
\put(40,30){\line(1,0){297}}
\put(40,270){\arc[-90,90]{80}}
\put(40,310){\arc[-90,90]{40}}
\put(40,256.67){\arc[-90,90]{13.33}}
\put(40,216.67){\arc[-90,90]{26.67}}
\put(40,110){\arc[-90,90]{80}}
\put(40,163.33){\arc[-90,90]{26.67}}
\put(40,123.33){\arc[-90,90]{13.33}}
\put(40,70){\arc[-90,90]{40}}
\put(36,350){\makebox(0,0)[r]{\small\(i\)}}
\put(36,270){\makebox(0,0)[r]{\small\({}^1\!/_2\,i\)}}
\put(36,243.33){\makebox(0,0)[r]{\small\({}^1\!/_3\,i\)}}
\put(36,190){\makebox(0,0)[r]{\small\(\mathit{0}\)}}
\put(36,136.67){\makebox(0,0)[r]{\small\(-{}^1\!/_3\,i\)}}
\put(36,110){\makebox(0,0)[r]{\small\(-{}^1\!/_2\,i\)}}
\put(36,30){\makebox(0,0)[r]{\small\(-i\)}}
\end{picture}

\smallskip
{\footnotesize\textbf{Fig. 6.}}
\end{center}

\noindent jeden Wert von \(z\) nur einen bestimmten Wert annimmt. Es würde dann \(z\), wenn \(x\) sich z. B. um Null herumbewegt, aus einem Gebiet in ein anderes übergehen. Wir erhalten also \(Y\) und beliebige eindeutige Funktionen von \(Y\) als eindeutige Funktionen von \(z\), wenn wir für \(x\) setzen \(\varphi(z)\), wo \(\varphi\) die Funktion ist, welche \(k^2\) [als Funktion von \(\frac{K'}{K}\) liefert]. \WMark{(\textsuperscript{9})}

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0676}{III}{94}\WHead{N}{}{}}%
\Folio{N-0676}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0676}{94}}%
\begin{center}
\large \RDest{hist-19893}Anmerkungen.
\end{center}

\begingroup\small
Die hier entwickelten Gedanken Riemanns sind erst viel später und unabhängig von ihm zur Geltung gekommen. Für die hypergeometrische Reihe kommt hierbei zunächst die Arbeit von H. A. Schwarz, Crelles J. 75 (Ges. Abh. II, S. 211 ff., vgl. auch S. 353---355 u. 363 ff.) in Betracht.

Was die Entwicklung und Bedeutung der Lehre von den Kreisbogendreiecken, den Dreiecksfunktionen, elliptischen Modulfunktionen und allgemeinen automorphen Funktionen betrifft, so sei hier auf die autographierten Vorlesungen von F. Klein über die hypergeometrische Funktion und über lineare Differentialgleichungen, sowie auf dessen gemeinsam mit Fricke herausgegebenen Vorlesungen über Modulfunktionen und über automorphe Funktionen, ferner auf das Handbuch der Theorie der linearen Differentialgleichungen von Schlesinger verwiesen. Die Redaktion des Textes schließt so eng als möglich an den Wortlaut des Heftes an.

\noindent\hangindent=2em\hangafter=1 (1) (Zu Seite 78.)\enspace Vgl. Schwarz, Ges. Abh. II, S. 353 ff.

\noindent\hangindent=2em\hangafter=1 (2) (Zu Seite 80.)\enspace Die Richtigkeit dieser Behauptung hängt wesentlich von den Voraussetzungen über \(\alpha, \alpha', \beta, \beta', \gamma, \gamma'\) ab. Vgl. Schwarz, Ges. Abh. II, S. 221---233. Weitere Untersuchungen über allgemeine Kreisbogendreiecke bei Klein, Math. Ann. 37; Schilling, Math. Ann. 39, 44, 46.

\noindent\hangindent=2em\hangafter=1 (3) (Zu Seite 80.)\enspace Dieser Abschnitt wurde aufgenommen, weil C. Neumann in der Vorrede seiner Vorlesungen über Abelsche Funktionen und auch Klein in seiner Schrift über Riemanns Theorie der algebraischen Funktionen und ihrer Integrale auf eine derartige Mitteilung aus Riemanns Vorlesungen Bezug nehmen.

\noindent\hangindent=2em\hangafter=1 (4) (Zu Seite 82.)\enspace Man sehe hierzu E. Papperitz, Math. Ann. 27. Dort auch weitere Litteraturangaben.

\noindent\hangindent=2em\hangafter=1 (5) (Zu Seite 84.)\enspace Die in eckige Klammern eingeschlossenen Worte sind Zusatz des Herausgebers.

\noindent\hangindent=2em\hangafter=1 (6) (Zu Seite 86.)\enspace Vgl. Schlesinger, Handbuch I, Abschnitt 2, Kap. 3, 4.

\noindent\hangindent=2em\hangafter=1 (7) (Zu Seite 88.)\enspace Vgl. Schlesinger, Handbuch II, Abschnitt 12.

\noindent\hangindent=2em\hangafter=1 (8) (Zu Seite 91.)\enspace Über die weitverzweigte Litteratur der elliptischen Modulfunktionen sehe man Klein-Fricke, Modulfunktionen; Schlesinger, Handbuch II, Abschnitt 13.

\noindent\hangindent=2em\hangafter=1 (9) (Zu Seite 93.)\enspace Zu diesem Theorem s. F. Klein, Math. Ann. 14; E. Papperitz, Math. Ann. 34. Die Litteratur über weitergehende Verwertung und Verallgemeinerung dieses Satzes bei W. Osgood, Encyklop. d. math. Wiss. II B 2, Nr. 27---29.

{\raggedleft W.\hspace*{1.5em}\par}
\endgroup

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-N-0677,level=1]{IV. Mathematical notes A to G}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0677}{IV}{95}\WHead{N}{}{}}%
\Folio{N-0677}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0677}{95}}%
\begin{center}
\RDest{hist-19931}{\Large IV.}

{\large Mathematische Noten}

(ausgezogen aus dem Nachlaß).
\end{center}

\begin{center}
\RDest{hist-19939}\textbf{A. Über eine Verallgemeinerung der sechs Gleichungen (19) der Abhandlung Ges. Werke 2. Aufl. XXXI (XXX der 1. Aufl.).}

{\small (Aus Akt Nr. 19, Konv. \(19_5\), d) und Konv. \(19_5\), b), Bogen 4---6; Akt Nr. 25, Bogen 1, 24.)}
\end{center}

Indem sich Riemann eine Abelsche Funktion für \(p = 3\) in der Form
\[
\sqrt{\alpha x + \alpha' x' + \alpha'' x''}, \quad \text{wo} \quad \alpha\,\alpha'\alpha'' = 1,
\]
geschrieben denkt, nimmt er die 6 Verhältnisse
\[
\alpha : \beta : \gamma : \delta, \quad \alpha' : \beta' : \gamma' : \delta'
\]
aus den Koeffizienten von 4 Abelschen Funktionen
\begin{gather*}
\sqrt{\alpha x + \alpha' x' + \alpha'' x''}, \quad \sqrt{\beta x + \beta' x' + \beta'' x''}, \quad \sqrt{\gamma x + \gamma' x' + \gamma'' x''},\\
\sqrt{\delta x + \delta' x' + \delta'' x''}
\end{gather*}
als Klassenmoduln, und stellt bezüglich der 6 Paare von Abelschen Funktionen, welche in einer „Gruppe“ enthalten sind, die Aufgabe:

„Wenn die Größen \(a, b, c, d;\ a', b', c', d';\ a'', b'', c'', d''\) beliebig gegeben sind, die Lösungen der 6 Gleichungen
\begin{align*}
\alpha a + \beta b + \gamma c + \delta d &= 0, & \frac{a}{\alpha} + \frac{b}{\beta} + \frac{c}{\gamma} + \frac{d}{\delta} &= 0; \tag*{(1)}\\
\alpha' a' + \beta' b' + \gamma' c' + \delta' d' &= 0, & \frac{a'}{\alpha'} + \frac{b'}{\beta'} + \frac{c'}{\gamma'} + \frac{d'}{\delta'} &= 0; \tag*{(2)}\\
\alpha\alpha' a'' + \beta\beta' b'' + \gamma\gamma' c'' + \delta\delta' d'' &= 0, & \frac{a''}{\alpha\alpha'} + \frac{b''}{\beta\beta'} + \frac{c''}{\gamma\gamma'} + \frac{d''}{\delta\delta'} &= 0 \tag*{(3)}
\end{align*}
zu finden, d. h. die ihnen genügenden Wertsysteme der 6 Größen
\[
\frac{\beta}{\alpha}, \frac{\gamma}{\alpha}, \frac{\delta}{\alpha}; \quad \frac{\beta'}{\alpha'}, \frac{\gamma'}{\alpha'}, \frac{\delta'}{\alpha'}
\]
zu bestimmen.

Die Aufgabe hat 6 Lösungssysteme. Um sie zu finden, sei die Bezeichnung eingeführt:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0678}{IV}{96}\WHead{L}{96}{IV. Mathematische Noten.}}%
\Folio{N-0678}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0678}{96}}%
\begin{gather*}
(\beta a'b'' - \alpha a''b')\left(\frac{a'b''}{\beta} - \frac{a''b'}{\alpha}\right) \equiv a'^2b''^2 + a''^2b'^2 - a'a''b'b''\left(\frac{\alpha}{\beta} + \frac{\beta}{\alpha}\right)\\
= (ab) = (ba), \quad \text{etc.};
\end{gather*}
so ergibt die Elimination von \(\alpha', \beta', \gamma', \delta'\) aus (2), (3):
\[
\begin{aligned}
&\phantom{{}+{}}(ab)(cd)[(ab) + (cd) - (ad) - (bc) - (ac) - (bd)]\\
&+ (ac)(bd)[(ac) + (bd) - (ad) - (bc) - (ab) - (cd)]\\
&+ (ad)(bc)[(ad) + (bc) - (ac) - (bd) - (ab) - (cd)]\\
&+ (ab)(ac)(ad) + (ba)(bc)(bd) + (ca)(cb)(cd) + (da)(db)(dc) = 0.
\end{aligned}
\tag*{(4)}
\]
Aus den Gleichungen (1) folgt
\begin{align*}
&a^2 + d^2 + ad\left(\frac{\alpha}{\delta} + \frac{\delta}{\alpha}\right) \equiv b^2 + c^2 + bc\left(\frac{\beta}{\gamma} + \frac{\gamma}{\beta}\right) = r,\\
&a^2 + c^2 + ac\left(\frac{\alpha}{\gamma} + \frac{\gamma}{\alpha}\right) \equiv b^2 + d^2 + bd\left(\frac{\beta}{\delta} + \frac{\delta}{\beta}\right) = s,\\
&a^2 + b^2 + ab\left(\frac{\alpha}{\beta} + \frac{\beta}{\alpha}\right) \equiv c^2 + d^2 + cd\left(\frac{\gamma}{\delta} + \frac{\delta}{\gamma}\right) = t.
\end{align*}

Man führe statt \(\alpha : \beta : \gamma : \delta\) die Unbekannten \(r, s, t\) ein, so folgt aus (1)
\[
r + s + t = a^2 + b^2 + c^2 + d^2; \tag*{(5)}
\]
und aus der identischen Relation
\[
l^2 + m^2 + n^2 - lmn - 4 = 0
\]
zwischen
\[
l = \frac{\beta}{\gamma} + \frac{\gamma}{\beta}, \quad m = \frac{\gamma}{\alpha} + \frac{\alpha}{\gamma}, \quad n = \frac{\alpha}{\beta} + \frac{\beta}{\alpha}
\]
folgt mit Hilfe von (5)
\[
\begin{aligned}
&rst - s(a^2 - b^2)(c^2 - d^2) - t(a^2 - c^2)(b^2 - d^2) - a^2d^2(a^2 + d^2)\\
&\qquad - b^2c^2(b^2 + c^2) + b^2c^2d^2 + a^2c^2d^2 + a^2b^2d^2 + a^2b^2c^2 = 0.
\end{aligned}
\tag*{(6)}
\]

Da (4), entwickelt, in den Gliedern 3. Dimension nur \(r \cdot s \cdot t\) enthält, so erhält man aus (4) mit Hilfe von (6) eine Gleichung 2. Grades in \(r, s, t\); dieser Gleichung, und (5), (6) genügen also 6 Wertsysteme von \(r, s, t\); und jedem derselben entsprechen 2 zueinander reziproke Wertsysteme der Größen \(\frac{\beta}{\alpha}, \frac{\gamma}{\alpha}, \frac{\delta}{\alpha};\ \frac{\beta'}{\alpha'}, \frac{\gamma'}{\alpha'}, \frac{\delta'}{\alpha'}\).“

Um (4) zu erhalten, sei gesetzt:
\[
\beta a'b'' - \alpha a''b' = (AB) = -(BA), \quad \frac{a'b''}{\beta} - \frac{a''b'}{\alpha} = (A_1B_1) = -(B_1A_1),
\]
\begin{flalign*}
\text{wo} && (AB)(A_1B_1) &= (ab), &&
\end{flalign*}
so wird aus (2), (3):
\[
\beta'(AB) + \gamma'(AC) + \delta'(AD) = 0, \quad \frac{(A_1B_1)}{\beta'} + \frac{(A_1C_1)}{\gamma'} + \frac{(A_1D_1)}{\delta'} = 0,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0679}{IV}{97}\WHead{R}{97}{IV. Mathematische Noten.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{7}}%
\Folio{N-0679}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0679}{97}}%
\noindent also
\[
(ad) - (ab) - (ac) = \frac{\beta'}{\gamma'}(AB)(A_1C_1) + \frac{\gamma'}{\beta'}(AC)(A_1B_1); \quad \text{etc.}
\]

Setzt man
\begin{gather*}
(ad) - (ab) - (ac) = l',\ (bd) - (ba) - (bc) = m',\ (cd) - (ca) - (cb) = n',\\
(AB)(A_1C_1) = \lambda,\ (AC)(A_1B_1) = \lambda';\ (BC)(B_1A_1) = \mu,\ (BA)(B_1C_1) = \mu';\\
(CA)(C_1B_1) = \nu,\ (CB)(C_1A_1) = \nu',
\end{gather*}
also
\[
\lambda'\mu'\nu' = \lambda\mu\nu = -(ab)(ac)(bc),
\]
und betrachtet die 3 Gleichungen
\[
l' = \lambda\frac{\beta'}{\gamma'} + \lambda'\frac{\gamma'}{\beta'}, \quad m' = \mu\frac{\gamma'}{\alpha'} + \mu'\frac{\alpha'}{\gamma'}, \quad n' = \nu\frac{\alpha'}{\beta'} + \nu'\frac{\beta'}{\alpha'},
\]
so hat man die identische Relation
\[
l'm'n' - \lambda\mu\nu\left(\frac{l'^2}{\lambda\lambda'} + \frac{m'^2}{\mu\mu'} + \frac{n'^2}{\nu\nu'} - 4\right) = 0,
\]
daher
\begin{gather*}
[(ad) - (ab) - (ac)][(bd) - (ba) - (bc)][(cd) - (ca) - (cb)] - 4(ab)(ac)(bc)\\
+ (bc)[(ad) - (ab) - (ac)]^2 + (ca)[(bd) - (ba) - (bc)]^2\\
+ (ab)[(cd) - (ca) - (cb)]\Sic{154} = 0,
\end{gather*}
was mit Gleichung (4) übereinstimmt. \hfill N.

\begin{center}
\RDest{hist-20069}\textbf{B. Bedingungen für die Klassenmoduln von \(\boldsymbol{p = 3}\) zur Reduktion auf den Fall \(\boldsymbol{p = 2}\).}

{\small (Aus Akt Nr. 19, Konv. \(19_5\), b), Bogen 30; Akt Nr. 25, Blatt 18.)}
\end{center}

„Die notwendige und hinreichende Bedingung dafür, daß für sämtliche 6 Paare von Abelschen Funktionen \textit{einer} Gruppe die beiden Glieder einander gleich werden (und folglich sich die 6-fach periodischen Thetareihen auf 4-fach periodische reduzieren lassen), ist die, daß eine lineäre Gleichung zwischen drei Gliedern verschiedener Paare einer Gruppe stattfindet“ [d. h. daß sich für die Kurve 4. Ordnung drei Doppeltangenten mit ungeraden Charakteristiken, deren Summe gerade ist, in einem Punkte treffen].

[Je nach der Gruppe hat man für die Moduln folgende Möglichkeiten:]

\noindent\begin{tabular}{@{}r@{\quad}l@{\quad}c@{\ }c@{\ }c@{\ }c@{\ }c@{}}
„(1) & \((\alpha, \beta, \gamma) = 0\colon\ \alpha'' = \beta'' = \gamma'' = 0;\) & im & ganzen & 32 & ähnliche & Fälle.\\
(2) & \(\alpha = \beta\colon\ \alpha'\beta' = \alpha''\beta'';\) & „ & „ & 18 & „ & „\\[1ex]
(3) & \multicolumn{6}{l}{\(\displaystyle \frac{\alpha + \frac{1}{\alpha} - \beta - \frac{1}{\beta}}{\alpha' + \frac{1}{\alpha'} - \beta' - \frac{1}{\beta'}} = \frac{\alpha + \frac{1}{\alpha} - \gamma - \frac{1}{\gamma}}{\alpha' + \frac{1}{\alpha'} - \gamma' - \frac{1}{\gamma'}}\colon\ \alpha'' = \beta'' = \gamma'' = 1;\)}\\[1ex]
 & \multicolumn{6}{c}{im ganzen 6 ähnliche Fälle.}
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0680}{IV}{98}\WHead{L}{98}{IV. Mathematische Noten.}}%
\Folio{N-0680}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0680}{98}}%
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
(4) & \(\alpha = \beta,\ \alpha' = \beta',\ \alpha'' = \beta'';\)\quad im ganzen 6 ähnliche Fälle.\\
(5) & \(\alpha = \alpha' = \beta = \beta' = \gamma = \gamma' = 1;\)\quad 1 Fall.
\end{tabular}

Wenn man die halbe Gruppe, von der man ausgeht, mit der zuletzt erhaltenen vertauscht, geht (3) in (4) über, (1), (2), (5) in sich selbst.“

Über letzteren Punkt enthält \(19_5\), b), 30 noch einige Rechnungen.

{\small (Cf. Roch, in Crelles Journ. Bd. 66, S. 111; ferner Cayley in Crelles J. 94, S. 107 ff. (Werke XII, S. 87 ff.), F. Klein in Math. Ann. Bd. 36, S. 59 ff.) \hfill N.\par}

\begin{center}
\RDest{hist-20101}\textbf{C. Die Riemannsche Thetaformel.}

{\small (Aus Akt Nr. 19, Konv. \(19_5\), d); Nr. 25, Bogen 17; Andeutungen in Nr. 19, Konv. \(19_5\), b), Bogen 33, 34; Nr. 25, Bogen 10, 16.)}
\end{center}

Die von Prym („Untersuchungen über die Riemannsche Thetaformel etc.“ Leipzig, Teubner 1882, und Crelles J. Bd. 93) sogenannte „Riemannsche Thetaformel“ findet sich in folgender Gestalt vor:
\begin{multline*}
\sum_{\varepsilon}\sum_{\varepsilon'}(-1)^{\sum(\varepsilon_\nu\eta'_\nu + \varepsilon'_\nu\eta_\nu)}\,\vartheta\left({x_\nu}' + {\varepsilon_\nu}'\frac{\pi i}{2} + \sum\varepsilon_\mu\frac{a_{\mu,\nu}}{2}\right)e^{\sum\varepsilon_\nu x'_\nu + \sum\varepsilon_\mu\varepsilon_\nu\frac{a_{\mu,\nu}}{4}}\\
\shoveright{\times({y_\nu}')\cdot({z_\nu}')\cdot({t_\nu}')}\\
= 2^p\cdot\vartheta\left(x_\nu + {\eta_\nu}'\frac{\pi i}{2} + \sum\eta_\mu\frac{a_{\mu,\nu}}{2}\right)e^{\sum\eta_\nu x_\nu + \sum\eta_\mu\eta_\nu\frac{a_{\mu,\nu}}{4}}\cdot(y_\nu)\cdot(z_\nu)\cdot(t_\nu),
\end{multline*}
wo
\begin{align*}
2{x_\nu}' &= x_\nu + y_\nu + z_\nu + t_\nu, & 2{y_\nu}' &= x_\nu + y_\nu - z_\nu - t_\nu,\\
2{z_\nu}' &= x_\nu - y_\nu + z_\nu - t_\nu, & 2{t_\nu}' &= x_\nu - y_\nu - z_\nu + t_\nu.
\end{align*}

Nur steht an beiden Orten
\begin{gather*}
\sum{\varepsilon_\nu}^2\frac{a_{\nu,\nu}}{4} \quad \text{statt} \quad \sum\varepsilon_\mu\varepsilon_\nu\frac{a_{\mu,\nu}}{4},\\
\sum{\eta_\nu}^2\frac{a_{\nu,\nu}}{4} \quad \text{statt} \quad \sum\eta_\mu\eta_\nu\frac{a_{\mu,\nu}}{4}.
\end{gather*}

Von hier geht Riemann durch die Substitutionen
\begin{align*}
x_\nu &= 2{s_\nu}' + s_\nu, & y_\nu &= s_\nu + {m_\nu}'\frac{\pi i}{2} + \sum m_\mu\frac{a_{\mu,\nu}}{2}\cdot\\
z_\nu &= s_\nu + {n_\nu}'\frac{\pi i}{2} + \sum n_\mu\frac{a_{\mu,\nu}}{2}, & t_\nu &= s_\nu - ({m_\nu}' + {n_\nu}')\frac{\pi i}{2} - \sum(m_\mu + n_\mu)\frac{a_{\mu,\nu}}{2}
\end{align*}
weiter (cf. auch Prym, Acta Math. III, Formel (\(\mathrm{R}''\))) und zu Additionsformeln für die Nullwerte über. \hfill N.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0681}{IV}{99}\WHead{R}{99}{IV. Mathematische Noten.}\WSig{}{7*}}%
\Folio{N-0681}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0681}{99}}%
\begin{center}
\RDest{hist-20137}\textbf{D. Integrale einfacher totaler Differentialien erster Gattung, bezüglich einer algebraischen Fläche.}

{\small (Aus Akt Nr. 19, Konv. \(19_5\), d); Nr. 26, Bogen 1.)}
\end{center}

An einigen Stellen der Papiere (Nr. \(19_5\), b), Bogen 44, 45; Nr. 25, Bogen 27, 30) finden sich Bildungen von Integralen erster Gattung, die zu einer vollständigen \textit{Schnittkurve} zweier algebraischer Flächen, oder zu der Kurve, die aus \(q\) Gleichungen mit \(q+1\) Variabeln entsteht, gehören; mit Abzählungen über die Zahl der Verzweigungspunkte.

Ebenso findet sich schon (Nr. 25, Bogen 27) der \textit{Begriff eines zu einer algebraischen Fläche \(F=0\) gehörigen Doppelintegrals erster Gattung}, mit Normierung für die nicht-homogene und für die homogene Form der Gleichung \(F=0\). Dabei ist aber nur an isolierte Doppelpunkte der Fläche gedacht, und irrtümlich angenommen, daß die Zählerfunktion \(\varphi\) des Differentialausdrucks für diese Doppelpunkte verschwinden müsse. Analog (Nr. \(19_5\), b)) das \(m\)-fache Integral 1. Gattung für eine algebraische Gleichung mit \(m+1\) Variabeln.

Der Begriff des \textit{totalen einfachen Differentials erster Gattung für eine algebraische Fläche} ist von Riemann gefaßt und in einigen Rechnungen verfolgt worden.

Für die nicht-homogene Gleichungsform
\[
F(\overset{m}{x},\overset{n}{y},\overset{r}{z})=0
\]
finden sich die Formeln (Nr. \(19_5\), d)):
\[
du=\frac{\xi\,dy-\eta\,dx}{F'(z)}=\frac{\eta\,dz-\zeta\,dy}{F'(x)}=\frac{\zeta\,dx-\xi\,dz}{F'(y)},
\]
wo \(\xi=\xi(\overset{m-1}{x},\ \overset{n-2}{y},\ \overset{r-2}{z})\) etc., und
\[
\xi F'(x)+\eta F'(y)+\zeta F'(z)=F\cdot\varphi(\overset{m-2}{x},\ \overset{n-2}{y},\ \overset{r-2}{z});
\]
und aus der Integrabilitätsbedingung:
\begin{gather*}
\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}+\frac{\partial\zeta}{\partial z}=\varphi,\\
\xi F'(x)+\eta F'(y)+\zeta F'(z)=F\cdot\Bigl(\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}+\frac{\partial\zeta}{\partial z}\Bigr)\cdot
\end{gather*}

Aus der homogenen Form von
\[
F(x,\overset{n}{y},z)=0,
\]
nämlich
\[
t^nF\Bigl(\frac{x}{t},\frac{y}{t},\frac{z}{t}\Bigr)\equiv f(x,\overset{n}{y},z,t)
\]
wird%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0682}{IV}{100}\WHead{L}{100}{IV. Mathematische Noten.}}%
\Folio{N-0682}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0682}{100}}%
\[
du=\frac{\xi'\,dy-\eta'\,dx}{f'(z)}=\Wcdots{3},\quad \xi',\eta',\zeta'\ \text{homogen vom Grade}\ n-2,
\]
abgeleitet; und aus dem Verhalten für \(t=0\) wird geschlossen:
\[
\xi'=-\psi_4x+\psi_1t,\quad \eta'=-\psi_4y+\psi_2t,\quad \zeta'=-\psi_4z+\psi_3t,
\]
und hieraus auf die Form der obigen \(\xi\), \(\eta\), \(\zeta\) für die Gleichung \(F(x,\overset{n}{y},z)=0\):
\[
\xi=-\psi_4x+\psi_1,\quad \eta=-\psi_4y+\psi_2,\quad \zeta=-\psi_4z+\psi_3,
\]
wo \(\psi_1,\psi_2,\psi_3,\psi_4\) vom Grade \(n-3\) in \(x,y,z\) werden. Ferner die Formeln:
\begin{gather*}
\psi_1f'(x)+\psi_2f'(y)+\psi_3f'(z)+\psi_4f'(t)=f\cdot\varphi,\\
\varphi=\frac{\partial\psi_1}{\partial x}+\frac{\partial\psi_2}{\partial y}+\frac{\partial\psi_3}{\partial z}+\frac{\partial\psi_4}{\partial t}\cdot
\end{gather*}
Auch Versuche der Konstantenzählung für die Anzahl der durch diese Relationen hervorgebrachten Bedingungen. Sodann (ibid. und Nr. 26, Bogen 1) Anwendung auf die Bedingungen für vollständige Differentialien, bezüglich einer Gleichung
\[
F(x_1,{\overset{n}{x}}_2,\Wcdots{3},x_m)=0
\]
mit mehr als 2 unabhängigen Variabeln.

Endlich wird (Nr. 26, Bogen 1) zur Anwendung eine Fläche
\[
F(t,y,z)=0
\]
berechnet, deren Punkte den Punktpaaren einer Kurve mit \(p=2\) zugeordnet sind, vermöge
\begin{gather*}
s_1{}^2=f({\overset{6}{x}}_1),\quad s_2{}^2=f({\overset{6}{x}}_2),\\
t=s_1+s_2,\quad y=x_1+x_2,\quad z=x_1x_2;
\end{gather*}
und dafür werden die beiden Integralsummen \(u_1\), \(u_2\) des Umkehrproblems als zugehörige Integrale erster Gattung totaler Differentialien angegeben.

{\small (Cf. Picard in Journ. de Math., sér. IV, t. 1, 1885.)\hfill N.}

\begin{center}
\RDest{hist-20216}\textbf{E. Die Perioden der hyperelliptischen Integrale erster Gattung als Funktionen eines Verzweigungspunktes.}

{\small (Akt Nr. 4.)}
\end{center}

Die Werte der Funktion \(s=\sqrt{(z-\alpha)(z-\beta)(z-\gamma)(z-\delta)(z-x)}\) seien auf der doppelt überdeckten \(z\)-Ebene derart ausgebreitet, daß die beiden Blätter längs der Verzweigungsschnitte \(\alpha\beta\), \(\gamma\delta\), \(x\infty\), zusammenhängen Ist dann \(w\) ein zur Fläche gehöriges Integral erster Gattung, so sind%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0683}{IV}{101}\WHead{R}{101}{IV. Mathematische Noten.}}%
\Folio{N-0683}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0683}{101}}%
\[
y_1=2\int\limits_{\infty}^{\alpha}dw,\quad y_2=2\int\limits_{\alpha}^{\beta}dw,\quad y_3=2\int\limits_{\gamma}^{\delta}dw,\quad y_4=2\int\limits_{\delta}^{x}dw
\tag*{(1)}
\]
die Perioden desselben. Dabei sollen die Integrale im ersten Blatt auf der obern Seite des Verzweigungsschnittes genommen werden.

Wird dann noch gesetzt
\[
u=\int\limits_{\beta}^{\gamma}dw,\quad v=\int\limits_{x}^{\infty}dw,
\tag*{(2)}
\]
\begin{center}
\setlength{\unitlength}{1.15pt}
\begin{picture}(290,212)(0,-2)
\put(29,203.8){\makebox(0,0){$\infty$}}
\put(78.3,204.8){\makebox(0,0){$\alpha$}}
\put(116,206){\makebox(0,0){$\beta$}}
\put(158.6,206){\makebox(0,0){$\gamma$}}
\put(195.7,206){\makebox(0,0){$\delta$}}
\put(230,206){\makebox(0,0){$x$}}
\Line(11,201)(74.3,201)
\qbezier(74.3,201)(75.5,203.6)(76.7,201)
\Line(76.7,201)(111.6,201)
\Line(76.7,199.9)(111.6,199.9)
\qbezier(111.6,201)(112.9,203.6)(114.2,201)
\Line(114.2,201)(155,201)
\qbezier(155,201)(156.3,203.6)(157.6,201)
\Line(157.6,201)(193.6,201)
\Line(157.6,199.9)(193.6,199.9)
\qbezier(193.6,201)(194.9,203.6)(196.2,201)
\Line(196.2,201)(224,201)
\qbezier(224,201)(225.3,203.6)(226.6,201)
\Line(226.6,201)(289,201)
\Line(226.6,199.9)(283.6,199.9)
\put(8.6,154.5){\makebox(0,0){$(\delta)$}}
\put(30.7,155.2){\makebox(0,0){$\infty$}}
\put(76.4,157.3){\makebox(0,0){$\alpha$}}
\Line(75.7,153.6)(112.1,153.6)
\put(116,158){\makebox(0,0){$\beta$}}
\put(157.9,158.6){\makebox(0,0){$\gamma$}}
\Line(155.4,154.3)(190,154.3)
\qbezier(155.4,154.3)(172,166)(190,154.3)
\put(196.4,159.3){\makebox(0,0){$\delta$}}
\qbezier(190,154.3)(208,167)(228.6,156.4)
\qbezier(190,154.3)(209,148.5)(228.6,154.3)
\qbezier(228.6,156.4)(230.4,155.4)(228.6,154.3)
\Line(191.4,152.9)(193.3,151.9)
\Line(195.1,151)(197,150.3)
\Line(198.8,149.6)(200.7,149.1)
\Line(202.6,148.6)(204.4,148.3)
\Line(206.3,148)(208.1,147.9)
\Line(210,147.9)(211.9,148)
\Line(213.7,148.2)(215.6,148.5)
\Line(217.4,148.9)(219.3,149.4)
\Line(221.2,150)(223,150.8)
\Line(224.9,151.6)(226.7,152.5)
\put(231.4,160){\makebox(0,0){$x$}}
\Line(229.3,155.7)(288.6,155.7)
\put(9.3,109.5){\makebox(0,0){$(\gamma)$}}
\put(32.1,109){\makebox(0,0){$\infty$}}
\put(77.7,112.8){\makebox(0,0){$\alpha$}}
\Line(75.9,108.9)(111.7,108.9)
\put(115.1,113.6){\makebox(0,0){$\beta$}}
\put(154,111.3){\makebox(0,0){$\gamma$}}
\Line(156.1,110.3)(194,110.3)
\put(197.9,111.3){\makebox(0,0){$\delta$}}
\qbezier(194,110.3)(172,121)(151.9,117)
\qbezier(151.9,117)(145,115)(147.8,108.5)
\qbezier(147.8,108.5)(152,101)(170.8,98)
\qbezier(170.8,98)(187,94)(202.4,96.9)
\qbezier(202.4,96.9)(222,101)(227.7,111)
\qbezier(194,110.3)(176.9,100.3)(156.6,109.6)
\put(153.2,111.3){\arc[20,45]{3.8}}
\put(153.2,111.3){\arc[70,95]{3.8}}
\put(153.2,111.3){\arc[120,145]{3.8}}
\put(153.2,111.3){\arc[170,195]{3.8}}
\put(153.2,111.3){\arc[220,245]{3.8}}
\multiput(156.1,108)(2.94,-0.84){5}{\Line(0,0)(1.76,-0.5)}
\multiput(170.8,103.8)(3.01,-0.27){7}{\Line(0,0)(1.81,-0.16)}
\multiput(191.9,101.9)(3.15,0.48){6}{\Line(0,0)(1.89,0.29)}
\multiput(210.8,104.8)(3.17,1.6){3}{\Line(0,0)(1.9,0.96)}
\Line(220.3,109.6)(221.5,111.7)
\Line(222.4,113.3)(223.7,114.4)
\Line(225.3,114.4)(226.6,113.3)
\multiput(150.6,108.6)(2.53,-1.77){3}{\Line(0,0)(1.52,-1.06)}
\multiput(158.2,103.3)(3.15,-0.73){4}{\Line(0,0)(1.89,-0.44)}
\multiput(170.8,100.4)(3.01,-0.24){7}{\Line(0,0)(1.81,-0.15)}
\multiput(191.9,98.7)(3,0.43){7}{\Line(0,0)(1.8,0.26)}
\multiput(212.9,101.7)(2.38,1.45){4}{\Line(0,0)(1.43,0.87)}
\Line(222.4,107.5)(223.4,109.6)
\put(231.9,114.9){\makebox(0,0){$x$}}
\Line(226,111.2)(288.2,111.2)
\put(10,64.5){\makebox(0,0){$(\beta)$}}
\put(32,64){\makebox(0,0){$\infty$}}
\put(77.2,67.8){\makebox(0,0){$\alpha$}}
\Line(76.1,63.5)(111.9,63.5)
\put(115.4,65.9){\makebox(0,0){$\beta$}}
\qbezier(76.1,63.5)(89,71.5)(102.4,63.5)
\qbezier(102.4,63.5)(105,60.5)(108.2,58.6)
\qbezier(107.2,63.5)(106.5,69.5)(111.9,69.4)
\qbezier(111.9,69.4)(125,69.5)(144.5,63.4)
\qbezier(144.5,63.4)(160,57.5)(176.1,59.1)
\qbezier(176.1,59.1)(190,58.5)(192.4,65)
\put(157.2,68.6){\makebox(0,0){$\gamma$}}
\Line(156.1,65)(192.4,65)
\put(195.6,68.6){\makebox(0,0){$\delta$}}
\qbezier(108.5,62)(112,58)(128.7,57.7)
\qbezier(128.7,57.7)(160,55.5)(191.9,57.4)
\qbezier(191.9,57.4)(213,58.5)(219.3,65.7)
\qbezier(219.3,65.7)(221,71.5)(225.6,71.2)
\qbezier(225.6,71.2)(230.5,71)(230,65.7)
\qbezier(230,65.7)(229.6,61.5)(227.7,59.2)
\multiput(109.3,60.4)(2.27,-1.4){3}{\Line(0,0)(1.36,-0.84)}
\multiput(116.1,56.2)(3.15,-0.68){4}{\Line(0,0)(1.89,-0.41)}
\multiput(128.7,53.5)(3.01,-0.23){7}{\Line(0,0)(1.81,-0.14)}
\multiput(149.8,51.9)(3,-0.07){7}{\Line(0,0)(1.8,-0.04)}
\multiput(170.8,51.4)(3.01,0.16){7}{\Line(0,0)(1.81,0.09)}
\multiput(191.9,52.5)(3,0.6){7}{\Line(0,0)(1.8,0.36)}
\multiput(212.9,56.7)(2.65,0.93){4}{\Line(0,0)(1.59,0.56)}
\multiput(108.2,58.3)(2.63,-1.77){3}{\Line(0,0)(1.58,-1.06)}
\multiput(116.1,53)(3.15,-0.8){4}{\Line(0,0)(1.89,-0.48)}
\multiput(128.7,49.8)(3.01,-0.23){7}{\Line(0,0)(1.81,-0.14)}
\multiput(149.8,48.2)(3,-0.04){7}{\Line(0,0)(1.8,-0.03)}
\multiput(170.8,47.9)(3.01,0.2){7}{\Line(0,0)(1.81,0.12)}
\multiput(191.9,49.3)(3,0.67){7}{\Line(0,0)(1.8,0.4)}
\multiput(212.9,54)(2.74,1.18){5}{\Line(0,0)(1.64,0.71)}
\put(232.9,70.4){\makebox(0,0){$x$}}
\Line(225.6,66.5)(288.2,66.5)
\put(10,21){\makebox(0,0){$(\alpha)$}}
\put(33.6,21.4){\makebox(0,0){$\infty$}}
\qbezier(27,18.2)(33,16)(40,17.6)
\qbezier(40,17.6)(47,19)(54.1,17.8)
\qbezier(54.1,17.8)(67,13)(79.4,10.6)
\qbezier(79.4,10.6)(100,5.6)(127.5,3.6)
\qbezier(127.5,3.6)(152,0.5)(175.7,1.6)
\qbezier(175.7,1.6)(203,2.4)(217.8,7)
\qbezier(217.8,7)(229,11)(230.5,17.8)
\qbezier(230.5,17.8)(231,21)(226.9,21.7)
\put(77,20.8){\makebox(0,0){$\alpha$}}
\put(77,20.8){\arc[30,50]{4.6}}
\put(77,20.8){\arc[70,90]{4.6}}
\put(77,20.8){\arc[110,130]{4.6}}
\put(77,20.8){\arc[150,170]{4.6}}
\put(77,20.8){\arc[190,210]{4.6}}
\put(77,20.8){\arc[230,245]{4.6}}
\Line(79,19.4)(112.5,20.6)
\put(115.5,23.9){\makebox(0,0){$\beta$}}
\put(158.8,23.5){\makebox(0,0){$\gamma$}}
\Line(157,20.8)(193.2,20.8)
\put(195.8,23.9){\makebox(0,0){$\delta$}}
\qbezier(79.4,19.3)(95,14.5)(115.5,14.5)
\qbezier(115.5,14.5)(140,12.8)(163.7,13.6)
\qbezier(163.7,13.6)(189,14)(193.2,20.8)
\multiput(78.2,16.6)(3.3,-0.9){4}{\Line(0,0)(1.98,-0.54)}
\multiput(91.4,13)(3.01,-0.3){8}{\Line(0,0)(1.81,-0.18)}
\multiput(115.5,10.6)(3.01,-0.13){8}{\Line(0,0)(1.81,-0.08)}
\multiput(139.6,9.6)(3.01,0.05){8}{\Line(0,0)(1.81,0.03)}
\multiput(163.7,10)(3,0.23){8}{\Line(0,0)(1.8,0.14)}
\multiput(187.7,11.8)(3.02,0.5){6}{\Line(0,0)(1.81,0.3)}
\multiput(205.8,14.8)(2.7,0.75){4}{\Line(0,0)(1.62,0.45)}
\Line(216.6,17.8)(218.8,19.6)
\multiput(74.6,16)(2.4,-1.2){3}{\Line(0,0)(1.44,-0.72)}
\multiput(81.8,12.4)(3.1,-0.6){7}{\Line(0,0)(1.86,-0.36)}
\multiput(103.5,8.2)(3,-0.225){8}{\Line(0,0)(1.8,-0.135)}
\multiput(127.5,6.4)(3.01,-0.125){8}{\Line(0,0)(1.81,-0.075)}
\multiput(151.6,5.4)(3.01,0.05){8}{\Line(0,0)(1.81,0.03)}
\multiput(175.7,5.8)(3.01,0.3){8}{\Line(0,0)(1.81,0.18)}
\multiput(199.8,8.2)(3.12,0.72){5}{\Line(0,0)(1.87,0.43)}
\multiput(215.4,11.8)(2.43,1.4){3}{\Line(0,0)(1.46,0.84)}
\put(224.8,23){\makebox(0,0){$x$}}
\put(225,22.4){\arc[0,20]{4.4}}
\put(225,22.4){\arc[40,60]{4.4}}
\put(225,22.4){\arc[80,100]{4.4}}
\put(225,22.4){\arc[120,140]{4.4}}
\put(225,22.4){\arc[160,180]{4.4}}
\put(225,22.4){\arc[200,220]{4.4}}
\Line(227,22)(287.7,22)
\end{picture}

{\small\textbf{Fig. 7.}}
\end{center}
\noindent so erhält man die Relationen
\[
\begin{gathered}
y_1+y_2+u+y_3+y_4+v=0\\
y_1-y_2+u-y_3+y_4-v=0
\end{gathered}
\tag*{(3)}
\]
oder
\[
\begin{gathered}
u+y_1+y_4=0\\
v+y_2+y_3=0,
\end{gathered}
\tag*{(4)}
\]
indem man einmal an der obern Seite einer von \(-\infty\) nach \(\alpha\beta\gamma\delta\) und \(+\infty\) ziehenden Linie integriert, das andere Mal an der untern Seite derselben Linie.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0684}{IV}{102}\WHead{L}{102}{IV. Mathematische Noten.}}%
\Folio{N-0684}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0684}{102}}%
Setzt man
\[
w=\int\frac{(z-x)}{s}\,dz,
\tag*{(5)}
\]
so wird \(\dfrac{dw}{dx}=-\dfrac{1}{2}\displaystyle\int\frac{dz}{s}\) das zweite Integral erster Gattung mit den Perioden \(y_1{}'\), \(y_2{}'\), \(y_3{}'\), \(y_4{}'\), und es ist
\[
y_1y_2{}'-y_2y_1{}'+y_3y_4{}'-y_4y_3{}'=0.
\tag*{(6)}
\]

Vollzieht nun \(x\) der Reihe nach einen positiven Umlauf um \(\delta\), \(\gamma\), \(\beta\), \(\alpha\), so daß der Integrationsweg der \(y\) beständig vor dem Punkte \(x\) ausweicht, so erhält man die Substitutionen, welche die Perioden bei diesen Umläufen erleiden, indem man die Integrale auf dem abgeänderten Weg mit Hilfe von (4) durch die ursprünglichen ausdrückt. (In der Figur sind die im zweiten Blatt verlaufenden Linien gestrichelt.) Man erhält so
\[
\begin{array}{l@{\ }c@{\ \ }c@{\ \ }c|c|c|c|c}
\multicolumn{4}{c}{} & \multicolumn{1}{c}{\delta} & \multicolumn{1}{c}{\gamma} & \multicolumn{1}{c}{\beta} & \multicolumn{1}{c}{\alpha}\\[1ex]
y_1 & \text{geht} & \text{über} & \text{in} & y_1 & y_1 & y_1 & -y_1-2y_2-2y_3\\
y_2 & \text{”} & \text{”} & \text{”} & y_2 & y_2 & 2y_1+y_2+2y_3 & 2y_1+3y_2+2y_3\\
y_3 & \text{”} & \text{”} & \text{”} & y_3-2y_4 & 3y_3-2y_4 & y_3 & y_3\\
y_4 & \text{”} & \text{”} & \text{”} & y_4 & 2y_3-y_4 & 2y_1+2y_3+y_4 & 2y_1+2y_2+2y_3\\
 & & & & & & & +y_4
\end{array}
\]

Bildet man nun die 6 Verbindungen \((y_iy_k{}'-y_ky_i{}')=(ik)\), so erleiden auch diese lineare homogene Substitutionen, und zwar folgende:
\[
\begin{array}{c|c|c|c|c}
\multicolumn{1}{c}{} & \multicolumn{1}{c}{\delta} & \multicolumn{1}{c}{\gamma} & \multicolumn{1}{c}{\beta} & \multicolumn{1}{c}{\alpha}\\[1ex]
(12) & (12) & (12) & (12)+2(13) & (12)+2(23)\\
 & & & & +2(13)\\
(43) & (43) & (43) & (43)+2(13) & (43)+2(23)\\
 & & & & -2(13)\Sic{155}\\
(13) & (13)-2(14) & 3(13) & (13) & -(13)-2(23)\\
 & & -2(14) & & \\
(24) & (24) & 2(23) & (24)+2(14)-2(12) & -2(12)-2(23)\Sic{156}\\
 & & -(24) & -2(23)\Sic{157}+2(34) & +2(14)+3(24)+2(34)\\
(14) & (14) & 2(13) & 2(13)+(14) & 2(12)+2(13)\\
 & & -(14) & & -2(24)-(14)-2(34)\\
(23) & (23)-2(24) & 3(23) & 2(13)+(23) & 2(13)+3(23)\\
 & & -2(24) & &
\end{array}
\]

\RDest{hist-20473}{\small \textls{Anmerkung}. Das Blatt in Riemanns Nachlaß enthält nur die Formeln mit einigen hier verbesserten Versehen und einer verwischten Bleistiftskizze, aus welcher das Verfahren zu erkennen ist. Die zweite Tabelle ist überdies lückenhaft.\par}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0685}{IV}{103}\WHead{R}{103}{IV. Mathematische Noten.}}%
\Folio{N-0685}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0685}{103}}%
{\small Über den Gegenstand selbst, der erst von \textls{Fuchs}, Crelles J., Bd.\,71 unabhängig wieder aufgenommen wurde, und die Litteratur vgl. man \textls{Schlesinger}, Handbuch d. Th. d. linearen Differentialgleichungen, §~246---250. Für den Zusammenhang mit Riemanns Untersuchungen über Abelsche Funktionen Th. A. F., Art.~25 (Werke, S.\,138 (131 der 1.\,Aufl.)), sowie den Schluß von Nr.~IV, F dieser Nachträge.\hfill W.\par}

\begin{center}
\RDest{hist-20481}\textbf{F. Über die Abbildung der Verzweigungsfläche durch ein\\ Integral erster Gattung.}\\[2pt]
{\small (Schriftliche Mitteilung Riemanns an Fr. Prym auf eine mündliche Frage.)}
\end{center}

Ich habe in meinen Vorlesungen bemerkt, daß man die Zerschneidung der Fläche \(T\) durch die \(p\) Linien \(a\) und \(b\) immer so einrichten könne, daß das Bild \((S)\) der Fläche in der \(w\)-Ebene aus \(p\) Blättern bestehe, deren jedes durch zwei Paare kongruenter Kurven begrenzt ist, und \(2p-2\) einfache Verzweigungspunkte habe. Dies Verfahren ist aber nicht in allen Fällen das bequemste und zweckmäßigste, so z.\,B., wie ich schon sagte, nicht für die Integrale, die ich durch \(u\)\WMark{*)}\PrintNote{N-0685-1}{103}{\WMark{*)}\, Die transcendent normierten Integrale erster Gattung.} bezeichne, und auch nicht in Ihrem Falle. In diesen beiden Fällen kann man eine einblättrige Fläche \((S)\) erhalten.

Sie wünschen jedoch zu wissen, was aus der obigen \(p\)-blättrigen Fläche für \(p=2\) in Ihrem speziellen Falle wird.

Dies läßt sich am leichtesten übersehen, wenn man an die Fläche \((S)\) eine kongruente benachbarte Fläche anfügt. In der Figur sind die beiden benachbarten Flächen längs einer Seite der kleineren Parallelogramme aneinander gefügt, so daß diese zusammen ein (blau gezeichnetes) Blatt bilden. Außerdem hat sowohl die Fläche \((S)\), als die ihr kongruente ein anderes Blatt, welches für die eine rot, für die andere schwarz gezeichnet ist. Die Kreuzungslinien zweier Flächen haben die Farben beider.\WMark{**)}\PrintNote{N-0685-2}{103}{\WMark{**)}\, In der Figur sind hier die blauen Linien durch Strichelung, die roten durch Strichpunktierung gegeben.}

Sie werden nun leicht erkennen, daß man, wenn man zwei Verzweigungspunkte, einen von \((S)\) und einen der benachbarten Fläche, umkreist, erst nach drei Umläufen zum Ausgangspunkt zurückkommt.

Fallen also diese beiden Punkte zusammen, so erhält man einen Punkt, um welchen die Fläche sich dreimal windet.

Ihr Integral kann als ein spezieller Fall angesehen werden von dem Integral
\[
w=\int\frac{\varphi(s,z)\,dz}{\dfrac{\partial F}{\partial s}},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0686}{IV}{104}\WHead{L}{104}{IV. Mathematische Noten.}}%
\Folio{N-0686}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0686}{104}}%
\noindent worin \(\varphi\) das Quadrat einer sogenannten Abelschen Funktion, d.\,h. so beschaffen ist, daß die \(2p-2\) Punkte, für welche \(\frac{\varphi(s,z)}{\frac{\partial F}{\partial s}}\) unendlich klein von der ersten Ordnung wird, paarweise zusammenfallen.

In diesem Falle kann man diese \(p-1\) Punkte zu gemeinschaftlichen Anfangs- und Endpunkten von \(p-1\) Paaren der Linien \(a\) und \(b\) machen.

\begin{center}
\setlength{\unitlength}{0.18pt}
\begin{picture}(1350,1650)
\linethickness{0.9pt}
\polygon(25,175)(25,1120)(1035,1625)(1035,680)
\multiput(315,30)(0,54){18}{\Line(0,0)(0,30)}
\multiput(315,72)(0,54){17}{\Line(0,0)(0,3)}
\multiput(1325,535)(0,54){18}{\Line(0,0)(0,30)}
\multiput(1325,577)(0,54){17}{\Line(0,0)(0,3)}
\multiput(315,975)(48,24){21}{\Line(0,0)(26,13)}
\multiput(353,994)(48,24){21}{\Line(0,0)(2,1)}
\multiput(315,30)(48,24){21}{\Line(0,0)(26,13)}
\multiput(353,49)(48,24){21}{\Line(0,0)(2,1)}
\multiput(493,1125)(32.3,-16.4){18}{\Line(0,0)(21.5,-10.9)}
\multiput(1063,835)(-11.3,-34.7){11}{\Line(0,0)(-7.6,-23.1)}
\multiput(942,465)(-32.3,16.4){18}{\Line(0,0)(-21.5,10.9)}
\multiput(372,755)(11.3,34.7){11}{\Line(0,0)(7.6,23.1)}
\multiput(772,983)(-11.3,-34.7){11}{\Line(0,0)(-7.6,-23.1)}
\linethickness{0.5pt}
\multiput(489,899)(26.5,0){7}{\Line(0,0)(17.7,0)}
\Line(489,892)(666,892)
\multiput(759,743)(26.2,0){8}{\Line(0,0)(14,0)}
\multiput(778,743)(26.2,0){7}{\Line(0,0)(2,0)}
\multiput(759,736)(26.2,0){8}{\Line(0,0)(17.5,0)}
\cbezier(593,900)(593,950)(615,969)(645,969)
\cbezier(645,969)(700,969)(821,830)(821,742)
\cbezier(821,736)(821,712)(805,695)(784,695)
\cbezier(784,695)(740,695)(650,820)(638,891)
\multiput(636,900)(1,13.5){2}{\Line(0,0)(0.6,8.1)}
\multiput(638,927)(11,5){2}{\Line(0,0)(6.6,3)}
\multiput(660,937)(12.5,-6){2}{\Line(0,0)(7.5,-3.6)}
\multiput(685,925)(8.33,-8.33){3}{\Line(0,0)(5,-5)}
\multiput(710,900)(8.33,-11.33){3}{\Line(0,0)(5,-6.8)}
\multiput(735,866)(7.33,-11.67){3}{\Line(0,0)(4.4,-7)}
\multiput(757,831)(5.67,-11.67){3}{\Line(0,0)(3.4,-7)}
\multiput(774,796)(5,-14.5){2}{\Line(0,0)(3,-8.7)}
\multiput(784,767)(2,-12){2}{\Line(0,0)(1.2,-7.2)}
\multiput(852,736)(-2,-12){2}{\Line(0,0)(-1.2,-7.2)}
\multiput(848,712)(-7,-11){2}{\Line(0,0)(-4.2,-6.6)}
\multiput(834,690)(-12.5,-7.5){2}{\Line(0,0)(-7.5,-4.5)}
\multiput(809,675)(-12.5,-2){2}{\Line(0,0)(-7.5,-1.2)}
\multiput(784,671)(-12.5,2){2}{\Line(0,0)(-7.5,1.2)}
\multiput(759,675)(-14.5,7.5){2}{\Line(0,0)(-8.7,4.5)}
\multiput(730,690)(-11.67,10.67){3}{\Line(0,0)(-7,6.4)}
\multiput(695,722)(-7.5,11.25){4}{\Line(0,0)(-4.5,6.75)}
\multiput(665,767)(-7.25,12.25){4}{\Line(0,0)(-4.35,7.35)}
\multiput(636,816)(-6.67,13.33){3}{\Line(0,0)(-4,8)}
\multiput(616,856)(-6.5,12){2}{\Line(0,0)(-3.9,7.2)}
\Line(603,880)(601.8,886)
\multiput(556,900)(4.67,20){3}{\Line(0,0)(2.33,10)}
\multiput(559.4,914.4)(4.67,20){3}{\Line(0,0)(0.47,2)}
\multiput(570,960)(10,13){2}{\Line(0,0)(5,6.5)}
\multiput(577.2,969.4)(10,13){2}{\Line(0,0)(1,1.3)}
\multiput(590,986)(15,7.5){2}{\Line(0,0)(7.5,3.75)}
\multiput(600.8,991.4)(15,7.5){2}{\Line(0,0)(1.5,0.75)}
\multiput(620,1001)(15.5,3){2}{\Line(0,0)(7.75,1.5)}
\multiput(631.2,1003.2)(15.5,3){2}{\Line(0,0)(1.55,0.3)}
\multiput(651,1007)(17.5,-3.5){2}{\Line(0,0)(8.75,-1.75)}
\multiput(663.6,1004.5)(17.5,-3.5){2}{\Line(0,0)(1.75,-0.35)}
\multiput(686,1000)(19.5,-9){2}{\Line(0,0)(9.75,-4.5)}
\multiput(700,993.5)(19.5,-9){2}{\Line(0,0)(1.95,-0.9)}
\multiput(725,982)(17.5,-16){2}{\Line(0,0)(8.75,-8)}
\multiput(737.6,970.5)(17.5,-16){2}{\Line(0,0)(1.75,-1.6)}
\multiput(760,950)(10,-13.67){3}{\Line(0,0)(5,-6.83)}
\multiput(767.2,940.2)(10,-13.67){3}{\Line(0,0)(1,-1.37)}
\multiput(790,909)(8.33,-15.33){3}{\Line(0,0)(4.17,-7.67)}
\multiput(796,898)(8.33,-15.33){3}{\Line(0,0)(0.83,-1.53)}
\multiput(815,863)(8.25,-20.25){4}{\Line(0,0)(4.13,-10.13)}
\multiput(820.9,848.4)(8.25,-20.25){4}{\Line(0,0)(0.83,-2.03)}
\multiput(848,782)(2.5,-19.5){2}{\Line(0,0)(1.25,-9.75)}
\multiput(849.8,768)(2.5,-19.5){2}{\Line(0,0)(0.25,-1.95)}
\Line(556,890)(557.5,878)
\Line(558.2,872.7)(558.5,870.3)
\multiput(559,866)(6,-15){2}{\Line(0,0)(3,-7.5)}
\multiput(563.3,855.2)(6,-15){2}{\Line(0,0)(0.6,-1.5)}
\multiput(571,836)(10,-17.5){2}{\Line(0,0)(5,-8.75)}
\multiput(578.2,823.4)(10,-17.5){2}{\Line(0,0)(1,-1.75)}
\multiput(591,801)(12.5,-19.5){2}{\Line(0,0)(6.25,-9.75)}
\multiput(600,787)(12.5,-19.5){2}{\Line(0,0)(1.25,-1.95)}
\multiput(616,762)(14.5,-20){2}{\Line(0,0)(7.25,-10)}
\multiput(626.4,747.6)(14.5,-20){2}{\Line(0,0)(1.45,-2)}
\multiput(645,722)(15,-17.5){2}{\Line(0,0)(7.5,-8.75)}
\multiput(655.8,709.4)(15,-17.5){2}{\Line(0,0)(1.5,-1.75)}
\multiput(675,687)(15,-13.5){2}{\Line(0,0)(7.5,-6.75)}
\multiput(685.8,677.3)(15,-13.5){2}{\Line(0,0)(1.5,-1.35)}
\multiput(705,660)(14.5,-7.5){2}{\Line(0,0)(7.25,-3.75)}
\multiput(715.4,654.6)(14.5,-7.5){2}{\Line(0,0)(1.45,-0.75)}
\Line(734,645)(746.5,645)
\Line(752,645)(754.5,645)
\Line(759,645)(769,651.5)
\Line(773.4,654.4)(775.4,655.7)
\Line(779,658)(783.5,667.5)
\Line(785.5,671.7)(786.4,673.6)
\Line(788,677)(789,689.5)
\Line(789.4,695)(789.6,697.5)
\multiput(790,702)(0,16){2}{\Line(0,0)(0,8)}
\multiput(790,713.5)(0,16){2}{\Line(0,0)(0,1.6)}
\put(168,645){\large\boldmath$S$}
\end{picture}

{\footnotesize\textbf{Fig. 8.}}
\end{center}

Die Fläche, welche die Werte von \(w\) repräsentiert, wird dann ein Parallelogramm, dessen Seiten die Bilder des \(p^{\text{ten}}\) Paares \((a,b)\) sind, und aus welchem \(p-1\) Parallelogramme ausgeschieden sind, in deren jedem die vier Eckpunkte Bilder Eines Punktes sind, in welchem \(\frac{\varphi}{\frac{\partial F}{\partial s}}\) unendlich klein von der zweiten Ordnung wird.

(Für \(p=2\) erhalten Sie ein Parallelogramm, aus welchem ein Parallelogramm ausgeschnitten ist.)

Die Betrachtung dieses Falles ist vorteilhaft für die Untersuchung%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0687}{IV}{105}\WHead{R}{105}{IV. Mathematische Noten.}}%
\Folio{N-0687}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0687}{105}}%
der Differentialgleichungen, welche bei beliebigem \(p\) der bekannten Differentialgleichung
\[
k(1-k^2)\frac{\partial^2 K}{\partial k^2}+(1-3k^2)\frac{\partial K}{\partial k}=kK
\]
entsprechen.

\textls{Pisa}, 27.\,März 65.\hfill B.~R.

\RDest{hist-20630}{\small \textls{Anmerkung}. Diese Mitteilung fand sich zunächst in einem Entwurf im Akte 26 („Varia“). Einer gütigen Mitteilung von Herrn F. Prym verdanken wir dann den Text des in seinem Besitz befindlichen Originals und die weitere Nachricht, daß dieser Aufsatz als Antwort auf seine mündliche Anfrage von Riemann niedergeschrieben wurde, als diesem das Sprechen schwer fiel. Die Mitteilung enthält auch die Skizze einer Figur, welche jedoch hier aus rein technischen Gründen etwas abgeändert wurde. Zum Gegenstande vgl. Th. A. F. Art.~12. Ferner F. \textls{Klein}, Vorlesungen über Riemannsche Flächen, I, S.~60---77 mit weiteren Litteraturangaben.\hfill W.\par}

\begin{center}
\RDest{hist-20632}\textbf{G. Über Thetafunktionen, welche zu besondern Riemannschen\\ Flächen gehören.}
\end{center}

Im Akt 19 („Abelsche Funktionen VI“), sowie im Akt 25 („Varia“) der Göttinger Papiere finden sich auf einigen Bogen Rechnungen und Andeutungen mit spärlichem Text, welche das im folgenden auseinandergesetzte Problem behandeln. Es sind dies die Bogen \(4'\), \(5'\), \(6'\) von Nr.~\(19_5\), d), von denen \(4'\) das Datum „Göttingen, Oktober 1862“, \(5'\) das Datum „Göttingen\Sic{158}, Januar 1865“ trägt. Ferner Bogen 4, 10, 29, 31, 32, 33 von Akt 25. Es sind verschiedene Spezialfälle behandelt, welche jedoch in der Bezeichnung nicht immer deutlich getrennt sind. Auch für die Deutung der Schlußformeln reicht der Text nicht aus, jedoch lassen sie etwa die Richtung erkennen, nach welcher Riemann vorzudringen suchte. Der Ansatz Riemanns gibt übrigens auch einen von den Thetafunktionen unabhängigen Existenzbeweis für die Wurzelfunktionen\WMark{*)}\PrintNote{N-0687-1}{105}{\WMark{*)}\, Vgl. Anm. (18) zu der in diesen „Nachträgen“ unter I publizierten Vorlesung.}.

Man denke sich eine Verzweigungsfläche vom Geschlechte \(p\) in der Gestalt eines Systems \(P\) von \(p\) Parallelogrammen, welche durch \(2p-2\) Verzweigungspunkte zu einem Ganzen verbunden sind, gegeben und diese Fläche über \(a_p\) hinaus fortgesetzt und \(\lambda\)-mal wiederholt. Die Seite \(b_p\) wird dabei \(\lambda\)-mal so lang und die Seiten \(a_\nu\), \(b_\nu\) \((\nu<p)\) vervielfältigen sich \(\lambda\)-mal zu \(a_\nu^{(\alpha)}\), \(b_\nu^{(\alpha)}\) \((\alpha=1,\Wcdots{3},\lambda)\). Man sehe die Figur, zu welcher sich Skizzen auf den erwähnten Blättern finden.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0688}{IV}{106}\WHead{L}{106}{IV. Mathematische Noten.}}%
\Folio{N-0688}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0688}{106}}%
Das so entstehende System \(P'\) von \(\lambda(p-1)+1\) Parallelogrammen mit \(\lambda(2p-2)\) Verzweigungspunkten ist vom Geschlechte \(\lambda(p-1)+1\) und definiert seinerseits eine Klasse algebraischer Funktionen. Diejenige Funktion erster Gattung auf \(P'\), welche am Querschnitt \(a_\nu^{(\alpha)}\) den Periodizitätsmodul 1\Sic{159}, aber an den übrigen Schnitten \(a\) den Periodizitätsmodul 0 hat, sei \(w_\nu^{(\alpha)}\). Der Modul von \(w_\nu^{(\alpha)}\) am Querschnitt \(b_\nu^{(\alpha+\beta)}\Sic{160}\), oder von \(w_\nu^{(\alpha+\beta)}\Sic{161}\) an \(b_\nu^{(\alpha)}\), sei \(c_{\nu,\nu'}^{(\beta)}=c_{\nu',\nu}^{(-\beta)}\). Die Funktion, welche am Querschnitt \(a_p\) den Modul \(\pi i\), an den übrigen Schnitten \(a\) den Modul 0 hat, ist \(\frac{1}{\lambda}u_p\), wenn mit \(u_\nu\) die Funktion erster Gattung des Systems \(P\) bezeichnet wird, welche an \(a_\nu\) den Modul \(\pi i\), an den übrigen Schnitten \(a\) den Modul 0 und am Schnitt \(b'_\mu\Sic{162}\) den Modul \(a_{\nu,\mu}\) hat. Am Querschnitt \(b_\nu^{(\alpha)}\)

\begin{center}
\small\setlength{\unitlength}{1.22pt}
\begin{picture}(334,110)(0,-15)
\put(0,0){\framebox(334,95){}}
\put(112.6,0){\line(0,1){95}}
\put(223.6,0){\line(0,1){95}}
\put(17,13){\framebox(26,53){}}
\put(28.6,26){\line(0,1){27}}
\put(73.4,32.4){\framebox(21.6,41.2){}}
\put(84.2,42){\line(0,1){16}}
\put(130,14.4){\framebox(25.4,52.6){}}
\put(140,27){\line(0,1){25}}
\put(185,32.4){\framebox(22.6,41.2){}}
\put(196.4,42.6){\line(0,1){16.8}}
\put(239.6,15){\framebox(25.8,52){}}
\put(251,27){\line(0,1){22.4}}
\put(296.4,33){\framebox(21,40.6){}}
\put(307,43){\line(0,1){15}}
\put(-1,49){\makebox(0,0)[r]{$a_p^{(0)}$}}
\put(44,39){\makebox(0,0)[l]{$a_1^{(1)}$}}
\put(30,6.6){\makebox(0,0){$b_1^{(1)}$}}
\put(63,9){\makebox(0,0){$P$}}
\put(96.8,62){\makebox(0,0)[l]{$a_2^{(1)}$}}
\put(84,24){\makebox(0,0){$b_2^{(1)}$}}
\put(111,42){\makebox(0,0)[r]{$a_p^{(1)}$}}
\put(65,-8){\makebox(0,0){$b_p$}}
\put(156.4,36){\makebox(0,0)[l]{$a_1^{(2)}$}}
\put(142,7.2){\makebox(0,0){$b_1^{(2)}$}}
\put(208.6,62){\makebox(0,0)[l]{$a_2^{(2)}$}}
\put(196,24){\makebox(0,0){$b_2^{(2)}$}}
\put(222.6,41){\makebox(0,0)[r]{$a_p^{(2)}$}}
\put(157,-8){\makebox(0,0){$b_p$}}
\put(266.4,37){\makebox(0,0)[l]{$a_1^{(3)}$}}
\put(252,7.5){\makebox(0,0){$b_1^{(3)}$}}
\put(318.4,54){\makebox(0,0)[l]{$a_1^{(3)}\Sic{163}$}}
\put(307,24){\makebox(0,0){$b_2^{(3)}$}}
\put(336,49){\makebox(0,0)[l]{$a_p^{(3)}$}}
\put(257,-8){\makebox(0,0){$b_p$}}
\end{picture}

\smallskip
{\footnotesize\textbf{Fig. 9.}}
\end{center}

\noindent hat sie den Modul \(\frac{1}{\lambda}a_{\nu,p}\), folglich ist auch der Modul von \(w_\nu^{(\alpha)}\) an dem Querschnitt \(b_p\) gegeben durch \(\frac{1}{\lambda}a_{\nu,p}\). Der Modul von \(\frac{1}{\lambda}u_p\) an diesem Querschnitt ist \(\frac{1}{\lambda}a_{p,p}\).

Da nun das System \(P'\) längs \(a_p^{(0)}\) und \(a_p^{(\lambda)}\) geschlossen zu denken ist, so bleibt es bei cyklischer Vertauschung der \(\lambda\) Parallelogramme des Systems \(P'\) umgeändert\Sic{164}. Es folgt dann aus der Betrachtung der Periodeneigenschaften ohne weiteres:
\[
\sum_{\alpha=1}^{\lambda} w_\nu^{(\alpha)} = u_\nu.
\]

Versteht man unter \(\varepsilon\) eine primitive Wurzel der Gleichung \(\varepsilon^{\lambda}=1\) und setzt
\[
\sum_{\alpha=1}^{\lambda} w_\nu^{(\alpha)}\,\varepsilon^{\alpha\varkappa} = v_\nu^{(\varkappa)},
\]
\noindent so folgt
\[
\lambda w_\nu^{(\alpha)} = u_\nu + \sum_{\varkappa=1}^{\lambda-1} v_\nu^{(\varkappa)}\,\varepsilon^{-\alpha\varkappa}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0689}{IV}{107}\WHead{R}{107}{IV. Mathematische Noten.}}%
\Folio{N-0689}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0689}{107}}%
\noindent Dabei haben die \(dv_\nu^{(\varkappa)}\) die Eigenschaft, daß sie an entsprechenden Stellen des ersten, zweiten etc. Systems \(P\) sich verhalten wie \(\varepsilon^{\varkappa}:\varepsilon^{2\varkappa}:\varepsilon^{3\varkappa}\) etc.

Man erhält die Perioden der \(v_\nu^{(\varkappa)}\) an den Schnitten \(a_\mu^{(\alpha)}\) gleich Null, wenn \(\nu\) von \(\mu\) verschieden ist und gleich \(\pi i\,\varepsilon^{\alpha\varkappa}\), wenn \(\mu=\nu\) ist. Setzt man ferner
\[
\sum_{\alpha=1}^{\lambda} c_{\nu',\nu}^{(\alpha)}\,\varepsilon^{\alpha\varkappa} = b_{\nu,\nu'}^{(\alpha)}\Sic{165},
\]
\noindent so ist die Periode von \(v_\nu^{(\varkappa)}\) am Schnitte \(b_{\nu'}^{(\beta)}\) gegeben durch \(\varepsilon^{\beta\varkappa}\,b_{\nu,\nu'}^{(\varkappa)}\).

Nun folgen verschiedene Ansätze und Rechnungen, welche zeigen, daß Riemann mit den Perioden der Größen \(w_\nu^{(\alpha)}\) Thetareihen bildete, welche er mit \(\varOmega\) bezeichnet, und ebenso aus den Perioden der \(v_\nu^{(\varkappa)}\) und denen der \(u_\nu\). Er untersuchte dann das Verhalten dieser drei Arten von Thetafunktionen, wenn einfache Integrale für die Argumente eingeführt werden und deren Beziehungen zueinander. Doch ist ein bestimmtes Resultat nicht erkennbar.

Auf andern Blättern finden sich Ansätze, in denen zuerst das System \(P\) über die Linie \(a_p\) hinaus einmal, sodann das ganze so entstandene System über \(b_p\) hinaus \(\lambda\)-mal wiederholt wird. Es finden sich Rechnungen, welche darauf hinweisen, daß Riemann diese Theta durch Heranziehung von den Integralen \(\int d\log\vartheta\) und \(\int\log\vartheta\,du\) analogen Integralen auf ihr Verschwinden auf dem System \(P'\) untersuchte. Nähere Ausführungen beziehen sich auf \(\lambda=2\), also einmalige Wiederholung der ursprünglichen Fläche. Diese tragen auch das Datum „Göttingen, Oktober 1862“.

Hier bildet er \(\vartheta(v_1-e_1, v_2-e_2, \Wcdots{3}, v_{p-1}-e_{p-1})\) und sodann die Integrale \(\int d\log\vartheta\), \(\int\log\vartheta\,du_\nu\), \(\int\log\vartheta\,dv_\nu\) und erhält so, wenn die Werte von \(v_\nu\) an den \(2p-2\) Stellen, für welche \(\vartheta=0\) ist, mit \(\beta_\nu^{(\mu)}(\mu=1,\Wcdots{3},2p-2,\ \nu>1\Sic{166},\Wcdots{3},p-1)\), entsprechend die von \(u_\nu\) mit \(\alpha_\nu^{(\mu)}(\nu=1,\Wcdots{3},p)\) bezeichnet werden:
\begin{align*}
&\sum_{\mu=1}^{2p-2}\alpha_\nu^{(\mu)} = (h'_\nu-h_\nu)\pi i + \sum_{1}^{p} a_{\nu,\mu}(g'_\mu-g_\mu) - 2a_{\nu,p}g_p,\\
&\frac{1}{2}\sum_{1}^{2p-2}\beta_\nu^{(\mu)} + \frac{h_\nu+h'_\nu}{2}\pi i + \sum_{\mu=1}^{p}\frac{g_\mu+g'_\mu}{2}\,b_{\nu,\mu} = r_\nu, \tag*{(A)}\\
&\sum_{1}^{2p-2}\alpha_p^{(\mu)} = h_p\pi i + \sum_{\mu=1}^{p-1}a_{p,\mu}(g'_\mu-g_\mu).
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0690}{IV}{108}\WHead{L}{108}{IV. Mathematische Noten.}}%
\Folio{N-0690}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0690}{108}}%
\noindent Es findet sich noch die Notiz:
\[
\begin{array}{@{}l@{\ }c@{}}
\text{wenn \(\vartheta\) \ gerade \ \(h_p\equiv 0\ \mathrm{mod}\ 2\) \ vorzusetzen} & \begin{smallmatrix}1\\1\end{smallmatrix}\\[2ex]
\text{wenn \(\vartheta\) ungerade \(h_p\equiv 1\ \mathrm{mod}\ 2\) \ vorzusetzen} & \begin{smallmatrix}1\\0\end{smallmatrix}
\end{array}
\ \text{Gruppe}\ \begin{smallmatrix}0\\1\end{smallmatrix}\left(\begin{smallmatrix}0\\0\end{smallmatrix}\right)^{p-1}, \tag*{(B)}
\]
\noindent so daß unverkennbar der Plan vorhanden ist, das Verschwinden von \(\vartheta(g_h)\,(v_1\Wcdots{3}v_{p-1})\) in Zusammenhang zu bringen mit den Charakteristiken der auf \(P\) unverzweigten \(\sqrt{\varphi}\). Die übrigen Aufzeichnungen konnte ich nicht in bestimmter Weise deuten.

Am Schlusse finden sich die auch sonst wiederkehrenden Formeln
\begin{align*}
&\frac{\varOmega(2u_1, 2u_2, \Wcdots{3}, 2u_p, 0, 0\Wcdots{3}0)}{\vartheta(u_1\Wcdots{3}u_p)\,\vartheta\left(u_1, \Wcdots{3}, u_{p-1}, u_p+\dfrac{\pi i}{2}\right)}\quad\text{unabhängig von den Größen \(u\),} \tag*{1)}\\
&\frac{\varOmega(0, 0\Wcdots{3}0, 2v_1, 2v_2, \Wcdots{3}, 2v_{p-1})}{\bigl(\varTheta(v_1\Wcdots{3}v_{p-1})\bigr)^2}\quad\text{unabhängig von den Größen \(v\),} \tag*{2)}\\
&\frac{\varOmega(u_\nu-u'_\nu-a_{p,\nu},\ v_\nu-v'_\nu-2e_\nu)}{\varTheta(v_\nu-e_\nu)\ \varTheta(v'_\nu-e_\nu)}\quad\text{unabhängig von den Größen \(e\),} \tag*{3)}\\
&\frac{\varOmega(u_\nu-u'_\nu-2e_\nu,\ v_\nu-v'_\nu)}{\vartheta(u_\nu-u'_\nu-e_\nu)\ \vartheta\left(e_1\Wcdots{3}e_{p-1}, e_p+\dfrac{\pi i}{2}\right)}\quad\begin{array}{@{}l@{}}\text{unabhängig von den Größen \(e\),}\\[1ex]\text{wenn \(\vartheta(e_1\Wcdots{3}e_p)=0\),}\end{array} \tag*{4)}\\
&\frac{\varOmega(u_\nu-u'_\nu,\ 2s_\nu)}{\varTheta\left(\dfrac{v_\nu-v'_\nu}{2}+s_\nu\right)\ \varTheta\left(\dfrac{v'_\nu-v_\nu}{2}-s_\nu\right)}\quad\text{unabhängig von den Größen \(s\).} \tag*{3*)}
\end{align*}

Hiernach steht es außer Zweifel, daß Riemann ähnliche Untersuchungen, wie sie der Herausgeber im zweiten Teil seines Buches „Untersuchungen über Thetafunktionen“ 1895 angestellt hat, geplant und teilweise durchgeführt hat. Man vergleiche zu den Formeln (A) und (B) die § 40--48 dieser Schrift, wo sich das Ergebnis am Ende von § 48 mit (B) genau deckt.

Die Formeln 1, 2, 3, 4, 3* lassen erkennen, daß Riemann das Zerfallen der -- übrigens wechselnd und nirgends vollständig definierten -- Funktion \(\varOmega\) nach einer Transformation zweiten Grades in bloß von den \(v_\nu\) und den \(u_\nu\) einzeln abhängige Faktoren bereits ins Auge gefaßt hat.

\RDest{hist-20756}{\small \textls{Anmerkung.} Auf Bogen \(4'\), Akt \(19_5\), d) der Riemann-Papiere stimmt die Tinte des Datums (Göttingen, Oktober 1862) nicht mit der des Textes überein, wohl aber mit Tinte des Textes und Datums (Pisa, Januar 1865) von Bogen \(5'\). Es scheint also, daß Riemann sich diese Notizen aus Göttingen mitgenommen und in Pisa nachträglich bei der Benutzung datiert hat. Beide Bögen machen einen durchaus zusammengehörigen Eindruck, und stellen sie wohl einen Teil der Untersuchungen über Abelsche Funktionen dar, welche Riemann in Italien auszuarbeiten beabsichtigte.\hfill W.\par}

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-N-0691,level=1]{V. Reports on the papers and lectures}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0691}{V}{109}\WHead{N}{}{}}%
\Folio{N-0691}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0691}{109}}%
\begin{center}
\RDest{hist-20766}{\Large V.}

\medskip
{\LARGE \textls{Berichte.}}

\medskip
\RDest{hist-20773}\textbf{Bericht über das Heft: „Vorlesungen über die hypergeometrische Reihe, S.-S. 1859“}

(niedergeschrieben von W. v. \textls{Bezold}).
\end{center}

Cod. Msc. Riemann 29. Gr. 8. 136 Seiten, in Gabelsberger Stenographie, sogenanntes Pandektenpapier. Die einzelnen Vorlesungen sind nicht äußerlich getrennt und die Trennung nicht mehr festzustellen. Das Heft bezieht sich wahrscheinlich auf die W.-S. 1858/59 gehaltene Vorlesung (vgl. Vorrede dieser „Nachträge“).

S. 1---26 enthält eine ziemlich ausführliche Einleitung über komplexe Größen und Funktionen, Integrale und Integrierbarkeit im allgemeinen, den Cauchyschen Satz und seine Anwendung zu Reihenentwicklungen und Auswertung bestimmter Integrale.

S. 27---35. Die Konvergenz und die gliedweise Integration von Reihen, Potenzreihen, Hinweis auf Briot und Bouquet, Études des fonctions avec des variables imaginaires, J. d. l'école polytechnique, Cah. 36 (1856).

S. 36---42. Das Unendlichwerden der Funktionen, Definition der Ordnung desselben durch \(\int d\log y\), die algebraischen Funktionen und ihre Verzweigung.

S. 43---60. Allgemeine Sätze über Verzweigung und lineare Substitutionen, das Funktionensystem \(Q\left(\begin{matrix} a, & b, & c\Wcdots{3}\\ A, & B, & C\Wcdots{3}\end{matrix}\;x\right)\). Im wesentlichen der Inhalt des Fragmentes XXI bis etwa S. 385 (363 der 1. Aufl.) der Werke. Eingeschoben ein kurzer Abriß der Determinantentheorie unter Hinweis auf Vandermonde und Cramer.

S. 61. Es werden zunächst nur zwei Verzweigungspunkte angenommen und gezeigt, daß das ganze Funktionensystem \(Q\) sich dann zusammensetzen läßt aus Funktionen der Form \((x-a)^{\mu}\,(x-b)^{-\varkappa-\mu}\,g_{\varkappa}(x)\), wo \(g_{\varkappa}(x)\) eine ganze Funktion \(\varkappa^{\text{ten}}\) Grades von \(x\) ist.

S. 61---83. Gibt etwa den Inhalt der Abhandlung über die hypergeometrische Reihe (Werke IV). Eingeschoben sind S. 71, 72 die Haupteigenschaften der Eulerschen Integrale und namentlich der \(\varPi\)-Funktion, insbesondere die Darstellung von \(\varPi(\mu)\) als Schlingenintegral. (Die Formel
\[
\frac{2\pi i}{\varPi(\mu)}=\int\limits_{\infty}^{\infty}e^{-x}(-x)^{-\mu-1}\,dx
\]
\noindent findet sich bereits in einer Vorlesungspräparation von 1855, Akt 19\textsubscript{3} „Best. Integrale. Funktionentheorie“. Vgl. auch Werke, S. 146 (137 der 1. Aufl.).)%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0692}{V}{110}\WHead{L}{110}{V. Berichte.}}%
\Folio{N-0692}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0692}{110}}%
Die in diesen Nachträgen unter III, A mitgeteilten Ausführungen finden sich von S. 75 an.

S. 84---97 enthält die Herleitung des Gaußschen Kettenbruches, insbesondere S. 89---94 die Entwicklungen des Fragmentes, Werke XXIII. (Der Anfang der Untersuchung, einschließlich des Beginnes der Herleitung der asymptotischen Formel, findet sich bereits auf den letzten Seiten und der Innenseite des Einbandes des Scheringschen Heftes über die Vorlesung W.-S. 1856/57, sodaß also diese Entwicklungen spätestens in diese Zeit zu datieren sind. Es sei bei der Gelegenheit bemerkt, daß aus der ganzen Fassung namentlich bei Schering hervorgeht, daß es sich bei der asymptotischen Formel um eine Weiterentwicklung der von \textls{Laplace} herrührenden Methode zur Gewinnung asymptotischer Ausdrücke handelt. Man vergleiche Théorie analytique des probabilités, livre I, 2. partie. Mit diesen Gedanken stehen auch im Zusammenhang die Entwicklungen im § 13 der Habilitationsschrift [Werke, S. 260 (246)], welchen man übrigens in dieser Zeit auch bei andern Autoren z. B. \textls{Hamilton} begegnet.)

Der Abschnitt enthält noch Anwendungen der Kettenbruchentwicklungen auf das Wahrscheinlichkeitsintegral und das Integral \(\displaystyle\int\limits_{y}^{\infty}e^{-t}t^{c-1}\,dt\), sowie Bemerkungen über semikonvergente Reihen und den Integrallogarithmus.

S. 97---106 enthält der Hauptsache nach die Anwendung der allgemeinen Theoreme auf die \textit{functiones contiguas} und eine Andeutung, wie die Kettenbrüche zu benutzen seien zur wirklichen Herstellung der Relationen zwischen diesen.

S. 107 gibt die 24 Ausdrücke der \(P\)-Funktion durch die hypergeometrische Reihe und die Konvergenzverhältnisse.

S. 108---114 gibt als Beispiel die Anwendung der vorgetragenen Theorie auf die ganzen elliptischen Integrale, die Kugelfunktionen, die Entwicklungskoeffizienten von \((1-2r\cos\varphi+r^{2})^{-{}^{1}\!/_{2}}\) nach \(\cos n\varphi\) durch hypergeometrische Reihen.

S. 114---118 reproduziert den Hauptinhalt der Arbeiten \textls{Heines}, Crelles J. 32, 34.

S. 118---136 ist im vorstehenden unter III, B wiedergegeben.\hfill W.

\begin{center}
\RDest{hist-20817}\textbf{Bericht über die Akten Nr. 19, 25 (mit 18), 26, 4 des Riemannschen Nachlasses.}
\end{center}

Die auf der kgl. Universitätsbibliothek zu Göttingen aufbewahrten Nachlaßpapiere Riemanns, welche zum größeren Teil aus losen Bogen und Blättern bestehen, sind von Herrn Weber behufs Herausgabe der Werke zu Konvoluten zusammengefaßt und benutzt worden. Da auf die Aktenhefte, nun bezeichnet als Nr. 19, 25, 26, 4, in unsern „Nachträgen“ wiederholt Bezug genommen ist, und da wir vorstehend einige Riemannsche Untersuchungen aus diesen Papieren mitgeteilt haben, so sei über dieselben hier kurz berichtet, als Ergänzung zu dem bereits in den „Anmerkungen“ zu den „Vorlesungen“ und „Noten“ angeführten.

\begin{center}
\textls{Akt Nr. 19.}
\end{center}

Dieser Akt zerfällt in 5 Hefte, die mit 19\textsubscript{1}---19\textsubscript{5} bezeichnet seien.

\textit{Heft 19\textsubscript{1}:} In 4\textsuperscript{0}, „\(P\)-Funktion“, aus Wintersemester 1856/57. Lose, datierte Vorbereitungen zur Vorlesung und zur Abhandlung, Werke IV.

\textit{Heft 19\textsubscript{2}:} In 4\textsuperscript{0}, „\(P\)-Funktion durch bestimmte Integrale“, 12. Februar 1857. Nur einige lose Blätter.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0693}{V}{111}\WHead{R}{111}{V. Berichte.}}%
\Folio{N-0693}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0693}{111}}%
\textit{Heft 19\textsubscript{3}:} In 4\textsuperscript{0}, „Bestimmte Integrale. Funktionentheorie“. Teilweise datierte Vorbereitungen zur Vorlesung über Funktionentheorie, Winter 1855/56, den Gang der Abhandlung über Abelsche Funktionen, Werke VI, bis zum Abelschen Theorem gehend. Ferner Blätter zur Vorlesung über die Theorie der Funktionen einer komplexen Größe, Winter 1856/57, ausmündend in Betrachtung von Funktionen, die einer linearen Differentialgleichung 2. Ordnung genügen, wozu Hefte 19\textsubscript{1}, 19\textsubscript{2} gehören.

\textls{Einige Notizen.} 7. Nov. 1855: „In der Mathematik muß man solche Begriffe, wie Stetigkeit, Unendlichkeit, Ähnlichkeit und Unähnlichkeit immer auf Gleichheiten und Ungleichheiten zurückzuführen suchen. Nur dadurch können die Methoden, durch welche man sie der Rechnung (Untersuchung) unterwirft, zur völligen Klarheit gebracht werden. Es werden die Beweise der Fundamentalsätze der Infinitesimalrechnung dadurch, daß man zugleich diese Aufgabe zu lösen hat, etwas umständlicher.“

15. Nov. 1855: „Die Erkenntnis des Umstandes, daß die unendlichen Reihen und die mehrfachen Integrale in zwei Klassen zerfallen [je nachdem der Grenzwert unabhängig von der Anordnung, bezw. von der Art, wie man das Gebiet, wenn es ins Unendliche geht, wachsen läßt; oder nicht], bildet einen Wendepunkt in der Auffassung des Unendlichen in der Mathematik.“

28. Febr. 1856, auf Jacobis Bemerkung über die Umkehrung eines Abelschen Integrals bezüglich: „Vielleicht etwas unvorsichtig, es lasse sich keine mehr als zweifach periodische Funktion von einer Variabeln denken.“

\textit{Heft 19\textsubscript{4}:} In 4\textsuperscript{0}, „Elliptische und Abelsche Funktionen. Funktionentheorie.“ Vorbereitung zur Vorlesung über elliptische Funktionen, von Sommer 1856, an Legendre anknüpfend und bis zur Transformationstheorie und Darstellung durch die Thetafunktionen gehend; sodann Fortsetzung über Abelsche Funktionen, von Sommer 1856. Ferner Manuskriptentwürfe und Abklatsch von Abhandlung VI. Zusatz zum ersten Absatz von XIV. Anfang der Vorlesung von Sommer 1859 über elliptische und Abelsche Funktionen.

\textit{Heft 19\textsubscript{5}:} In 2\textsuperscript{0}, in blauem Umschlag mit Aufschrift „Abelsche Funktionen VI, 19“. Dieses Heft zerfällt wieder in vier einzelne Konvolute:

a) Entwurf zu Abhandlung XI „Über das Verschwinden der Thetafunktionen“; der Abhandlung fast wörtlich entsprechend. Mit Briefentwurf an Dedekind, aus Italien 1865. --- Einige Seiten aus der algebraischen Theorie von Weierstraß über Integrale erster und zweiter Gattung; sehr wahrscheinlich aus einer Mitteilung von Weierstraß an Riemann\WMark{*)}\PrintNote{N-0693-1}{111}{\WMark{*)}\, Diese Blätter sind Herrn Mittag-Leffler zur Publikation in den Acta Mathematica übergeben.}.

b) 51 lose Bogen und Blätter, mit Bleistift nochmals überschrieben: „Abelsche Funktionen“. Dieses Konvolut enthält hauptsächlich Vorbereitungen und Rechnungen zu der hier herausgegebenen Vorlesung von 1861/62, besonders über \(p=3\), auch 4; beginnend 1858, wo schon die Gleichungen (17)---(20) von Werke XXXI (XXX der 1. Aufl.) auftreten. Dazu zahlreiche zerstreute Notizen anderer Art. (Dies ist das in den Anmerkungen zitierte Konvolut 19\textsubscript{5}, b), Bogen 1---51.)

c) Überschrieben: „Abelsche Funktionen. Entwürfe zu der großen Abhandlung“. Bleistiftentwürfe zu VI.

d) Überschrieben: „\(\vartheta\)-Funktionen“, innen: „Italien. \(\vartheta\)-Funktionen“. 6 Bogen, teilweise aus der italienischen Zeit (in den Anmerkungen mit 19\textsubscript{5}, d), Bogen \(1'\)---\(6'\) zitiert).\hfill N.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0694}{V}{112}\WHead{L}{112}{V. Berichte.}}%
\Folio{N-0694}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0694}{112}}%
\begin{center}
\textls{Akt Nr. 25, „Varia“, mit Akt Nr. 18.}
\end{center}

Der Akt Nr. 25 enthält 47 lose Bogen und Blätter und eine Reihe besondere Konvolute. Die Blätter gehören mit Akt 19\textsubscript{5}, b) zusammen. Einige der Hefte enthalten Notizen aus der Frühzeit, besonders physikalischen Inhalts. Ferner naturphilosophisch-mechanische Rechnungen: Variationsformeln bei sich zeitlich fortpflanzendem Potential; über Kräfte, die das „Widerstreben eines Raumatoms gegen die Verschmelzung mit einem benachbarten“ messen; wobei es sich um die Zurückführung von Fernwirkungen auf Aktionen von zwischenliegenden materiellen Atomen zu handeln scheint. Ferner einige Bogen mit historisch-litterarischen Anmerkungen über Leibniz' Leben und Schriften. Heftchen über Zahlentheorie, Vorlesungsheft über Elastizität und Elektrizität von 1858, Entwürfe zur Habilitationsschrift XII und zum Habilitationsgesuch, mit den [Werke, 2. Aufl. S. 547 (1. Aufl. S. 515) berührten] drei zur Probevorlesung vorgeschlagenen Thematen:

1) Geschichte der Frage über die Darstellbarkeit einer Funktion durch eine trigonometrische Reihe.

2) Über die Auflösung zweier Gleichungen zweiten Grades mit zwei unbekannten Größen.

3) Über die Hypothesen, welche der Geometrie zu Grunde liegen.

Akt Nr. 18, „Naturphilosophisches“, gehört eigentlich zu den Heften des Aktes Nr. 25; er enthält auch noch Blätter zu XII der Werke.\hfill N.

An einigen Stellen finden sich Rechnungen über das Integral
\[
\int e^{-av}\,\vartheta\,(v-a)^{\alpha}\,\vartheta\,(v-b)^{\beta}\,\vartheta\,(v-c)^{\gamma}\,\vartheta\,(v-d)^{\delta}\,dv,
\]
\noindent wo \(\vartheta\) die elliptische Thetafunktion bezeichnet, \(\alpha+\beta+\gamma+\delta=0\) und die Integration zwischen singulären Stellen zu verstehen ist. Doch ist ein bestimmtes Resultat nicht erkennbar.\hfill W.

\begin{center}
\textls{Akt Nr. 26, „Varia“.}
\end{center}

Enthält, außer wenigen Rechnungen --- so über die Reihe
\[
\varphi(b)=\sum\limits_{-\infty}^{+\infty}e^{an^{4}+bn^{3}+cn^{2}+dn},
\]
\noindent in der \(c\) und \(d\) als Funktionen von \(b\) angesehen werden ---, ein frühes Heft mit einem Aufsatz: „Über den Gang des Potentials auf der Achse einer Franklinschen Tafel mit kreisförmigen Belegungen“ und ähnlichem, nach Clausius; ferner ein Heft: „\(\vartheta\)-Funktionen, Nobilische Ringe, Attraktion des elliptischen Zylinders. Reziprozitätsgesetz“. Dann den Vorschlag zu einer von der Fakultät zu stellenden hydrodynamischen Preisfrage; Berichtsentwürfe bez. der Hannoverschen Gradmessungsarbeiten und Arbeiten in Bezug auf die Gestalt der Erde, an denen sich Riemann theoretisch beteiligen will; und die folgenden Thesenentwürfe zur Doktor-Disputation:

1) Es existieren keine magnetischen Fluida.

2) Faradays „Induction in curved lines“ ist nicht haltbar.

3) Man kann ohne der Allgemeinheit zu schaden die Differentialrechnung der Analysis vorausschicken.

4) Das Reversionspendel ist nicht das geeignetste Mittel um die Pendellängen zu bestimmen.%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0695}{V}{113}\WHead{R}{113}{V. Berichte.}\WSig{\textsc{Riemann}'s gesammelte mathematische Werke. Nachträge.}{8}}%
\Folio{N-0695}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0695}{113}}%
5) Die Lehre von der Erhaltung der Kraft ist experimentell noch nicht genügend erwiesen.

6) Der Begriff Spannung ist bisher in der Elektrizitätslehre noch nicht mit der gehörigen Schärfe aufgefaßt worden.\hfill N.

\begin{center}
\textls{Akt Nr. 4: „\(P\)-Funktionen, Svolgimento XXIII. 4.“}
\end{center}

Enthält 101 lose Blätter, darunter Entwürfe zu dem Fragment XXIII der Werke von H. Weber, und Korrespondenz, welche sich auf die Herausgabe bezieht. Auf einigen schlecht erhaltenen Blättern finden sich nicht näher zu entziffernde Ansätze und Rechnungen über \(P\)-Funktionen mit 4 und 5 Verzweigungspunkten. Auf einem Blatt ist die unter IV, E mitgeteilte Untersuchung skizziert.\hfill W.

\begin{center}
\textls{Persönliches.}
\end{center}

In den hier besprochenen Papieren Riemanns finden sich mitten unter Rechnungen auf einigen Blättern Zitate aus der antiken und deutschen Litteratur, welche, da er sie bei der Arbeit vor sich hatte, seinen Stimmungen und Anschauungen besonders entsprochen haben dürften. Einige darunter sind recht bezeichnend und wir setzen sie darum her.

\begin{itemize}
\item[1.] Non hoc praecipuum amicorum munus est, prosequi defunctum ignavo questu, sed quae voluerit meminisse, quae mandaverit consequi.\\
\hspace*{\fill}(Tacitus, Annales II. 71.)
\item[2.] Wo es die Sache leidet, halte ich es immer für besser, nicht mit dem Anfang anzufangen, der immer das Schwerste ist.\\
\hspace*{\fill}(Schiller, Briefwechsel mit Goethe vom 5./II. 1796.)\\
\hspace*{\fill}{\footnotesize (Das Original enthält nach „Schwerste“ noch die Worte „und Leerste“.)}\hspace*{\fill}
\item[3.] Wenn Du Wissenschaft lehrst und sie nicht mit lebender Anmut\\
Vorträgst, gehet der Jüngling, der hört, zu dem lieberen Buche.\\
Schneller lernt er sie dort und besser, weil er sie froh lernt.\\
Aber es kann auch kein Buch den erfreuenden Lehrer verdrängen,\\
Der mit Beredtsamkeit sprechend den horchenden Jüngling begeistert.\\
Er bereitet sich vor, wie, wer gefällt auf dem Schauplatz.\\
Dies hat er oft zwei Stunden gethan, um eine zu lehren.\\
\hspace*{\fill}(Klopstock, Werke, Epigramm 62.)
\item[4.] Sei, wenn neues du wagst, so bestimmt als möglich; doch sei auch\\
\hspace*{2em}Völlig gewiss, man seh's schief und erkläre dich falsch.\\
Denn du begehst ja nur einmal den schrecklichen Fehler der Neuheit,\\
\hspace*{2em}Und kein Leisten ist noch, dem man sie passe, gemacht.\\
\hspace*{\fill}(Klopstock, Werke, Epigramm 67.)
\item[5.] \hspace*{6em}Die Wissenschaft hat dreierlei Thun:\\
\hspace*{6em}Suchen, Binden, Gestalten.\\
\hspace*{6em}Sie denken, sie könnten lorbeerruhn,\\
\hspace*{6em}Wenn sie's mit \textls{einem} gehalten.\hspace*{\fill}(Franz Kugler.)
\item[6.] Ταράσσει τοὺς ἀνθρώπους οὐ τὰ πράγματα ἀλλὰ τὰ περὶ τῶν πραγμάτων δόγματα.\hspace*{\fill}(Epictet, Enchiridion c. 5.)
\end{itemize}

Das Interesse Riemanns an physiologischer Optik bezeugen zwei von ihm selbst angefertigte Aufnahmen des blinden Fleckes in beiden Augen.\hfill W. N.%
\par\endgroup%
\Needspace{9\baselineskip}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0696}{V}{114}\WHead{L}{114}{V. Berichte.}}%
\Folio{N-0696}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0696}{114}}%
\begin{center}
\RDest{hist-20953}\textbf{Verzeichnis der von Riemann angekündigten Vorlesungen.}\WMark{(\textsuperscript{1})}
\end{center}

\noindent\begin{tabular}{@{}l@{\quad}p{.76\linewidth}@{}}
W.-S. 1854/55: & Die Theorie der Integration der partiellen Differentialgleichungen nebst Anwendung derselben auf verschiedene Probleme der Physik.\WMark{(\textsuperscript{2})}\\
S.-S. 1855: & Bestimmte Integrale. \ 4 Std. wöch.\\
W.-S. 1855/56: & Die Funktionen einer veränderlichen komplexen Größe, insbesondere elliptische und Abelsche.\WMark{(\textsuperscript{3})} \ 3 Std. wöch.\\
\end{tabular}\par
\noindent\begin{tabular}{@{}l@{\quad}p{.76\linewidth}@{}}
S.-S. 1856: & Die mathematische Theorie der Elastizität fester Körper. \ 4 Std. wöch., morgens um 7 Uhr.\\
\multicolumn{1}{@{}c@{\quad}}{„} & Auserlesene physikalische Probleme. \ 2 Std. wöch., unentgeltlich.\\
W.-S. 1856/57: & Die Funktionen einer veränderlichen komplexen Größe, insbesondere hypergeometrische Reihen und verwandte Transcendenten.\WMark{(\textsuperscript{4})} \ Freit. von 12---1 Uhr, Sonnab. von 11---1 Uhr.\\
S.-S. 1857: & Die Theorie der elliptischen und Abelschen Funktionen. \ 5 Std. wöch. um 11 Uhr.\\
W.-S. 1857/58: & Die Theorie der elliptischen und Abelschen Funktionen. \ 4 Std. wöch. um 8 Uhr.\\
S.-S. 1858: & Die mathematische Theorie der Elektrizität und des Magnetismus.\WMark{(\textsuperscript{6})} 4 Std. wöch. um 9 Uhr.\\
\multicolumn{1}{@{}c@{\quad}}{„} & Ausgewählte physikalische Probleme. \ Mittw. um 9 Uhr öffentlich.\\
W.-S. 1858/59: & Über Funktionen einer veränderlichen Größe, insbesondere über hypergeometrische Reihen und verwandte Transcendenten.\WMark{(\textsuperscript{5})} \ 4 Std. wöch. um 10 Uhr.\\
\multicolumn{1}{@{}c@{\quad}}{„} & Die höhere Mechanik. \ 4 Std. wöch. um 9 Uhr.\\
S.-S. 1859: & Die mathematische Theorie der Schwere, des Magnetismus und der Elektrizität.\WMark{(\textsuperscript{6})} \ Mont., Dienst., Donnerst., Freit. um 9 Uhr.\\
\multicolumn{1}{@{}c@{\quad}}{„} & Über elliptische Funktionen. \ Mont., Dienst., Donnerst., Freit. um 5 Uhr.\\
W.-S. 1859/60: & Die mathematische Theorie der Elastizität fester Körper. \ 4 Std. wöch. um 11 Uhr.\\
S.-S. 1860: & Die mathematische Theorie der Schwere, der Elektrizität und des Magnetismus.\WMark{(\textsuperscript{6})} \ Mont., Dienst., Mittw. u. Donnerst. um 9 Uhr.\\
\multicolumn{1}{@{}c@{\quad}}{„} & Die Methode der kleinsten Quadrate. \ 2 Std. wöch. um 5 Uhr öffentl.\\
W.-S. 1860/61: & Die Theorie der partiellen Differentialgleichungen mit Anwendung auf physikalische Probleme.\WMark{(\textsuperscript{2})} \ Mont., Dienst., Mittw., Donnerst. u. Freit. um 11 Uhr.\\
S.-S. 1861: & Die mathematische Theorie der Schwere, der Elektrizität und des Magnetismus.\WMark{(\textsuperscript{6})} \ 5 Std. wöch. um 9 Uhr.\\
\multicolumn{1}{@{}c@{\quad}}{„} & Über Funktionen einer veränderlichen komplexen Größe, insbesondere elliptische und Abelsche.\WMark{(\textsuperscript{7})} \ 4 Std. wöch. um 10 Uhr.\\
W.-S. 1861/62: & Fortsetzung der Vorlesungen über die Theorie der Funktionen einer veränderlichen komplexen Größe.\WMark{(\textsuperscript{8})} \ 3 Std. wöch. um 11 Uhr, unentgeltlich.\\
S.-S. 1862: & Die Theorie der partiellen Differentialgleichungen mit Anwendungen auf physikalische Fragen.\WMark{(\textsuperscript{2})} \ 5 Std. wöch. um 9 Uhr.\\
W.-S. 1862/63: & Die mathematische Theorie der Schwere, des Magnetismus und der Elektrizität. \ 5 Std. wöch. um 11 Uhr.\\
S.-S. 1863: & [wie ad S.-S. 1862].\\
W.-S. 1863/64: & Ausgewählte Kapitel der mathematischen Physik.
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0697}{V}{115}\WHead{R}{115}{V. Berichte.}\WSig{}{8*}}%
\Folio{N-0697}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0697}{115}}%
\linespread{1.015}\normalsize\parskip=0pt%
\noindent\begin{tabular}{@{}l@{\quad}p{.76\linewidth}@{}}
S.-S. 1864: & [wie ad S.-S. 1862].\\
W.-S. 1864/65, & S.-S. 1865, W.-S. 1865/66 (und W.-S. 1866/67): Ankündigung soll nach Rückkehr von der Reise erfolgen.\\
S.-S. 1866: & Ankündigung wird erfolgen, sobald seine Gesundheit Riemann zu lesen erlaubt.\WMark{(\textsuperscript{9})}
\end{tabular}

\begin{center}
\RDest{hist-20996}\textls{Anmerkungen.}
\end{center}

\begin{itemize}
\item[(1)] Das Verzeichnis ist aus den „Göttinger Nachrichten“, Jahrg. 1854---1866, gezogen.
\item[(2)] Auf diese Vorlesung bezieht sich K. Hattendorffs Herausgabe: „Partielle Differentialgleichungen und deren Anwendung auf physikalische Fragen. Vorlesungen von Bernh. Riemann,“ Braunschweig, Fr. Vieweg u. Sohn, 1869, von der jetzt, statt einer 4. Ausgabe, eine völlige Neugestaltung durch Herrn H. Weber vorliegt. Die Hattendorffsche Nachschrift (vgl. die Vorrede dieses Buches) war die der Vorlesung von W.-S. 1860/61. Das von Riemann herrührende Manuskript der Vorlesung, datiert Michaelis 1854, welches Hattendorff benutzt hat, liegt bei den Göttinger Papieren (vgl. F. Klein in Gött. Nachr. 1897, H. 2, S. 189).
\item[(3)] An diese Vorlesung schließt Riemanns Abhandlung über die Theorie der Abelschen Funktionen (Werke VI) an. Nach einer Bemerkung in der Einleitung zu dieser Abhandlung (Werke, S. 102 der 2., S. 95 der 1. Ausgabe) hat sich die Vorlesung noch auf das Sommersemester 1856 ausgedehnt, obwohl für dieses Semester keine Fortsetzung angekündigt war. Auf diese Vorlesung bezieht sich ferner der erste und größere Teil, S. 1---192, des bei den Göttinger Papieren als Akt Nr. 37 liegenden Heftes von E. Schering (vgl. F. Klein in Gött. Nachr., Gesch. Mitteil. 1898, H. 1, S. 18 Anm.). Aus dem ersten Stück des Heftes sei hervorgehoben, daß die Einleitung Begriff und Bedeutung der komplexen Größen eingehend bespricht und daß einige Ausführungen zum Dirichletschen Prinzip gegeben werden, welche in den ersten Versuchen etwas abweichen von der Ausführung in der Abhandlung; aus dem letzten Stück, neben dem von H. Stahl benutzten Teil über elliptische Funktionen (Sommer 1856), eine eingehende Diskussion der Abbildung der zweiblättrigen Riemannschen Fläche durch ein Integral erster Gattung, sowie für diesen nämlichen Fall die Erledigung der algebraischen Darstellung einfacher Thetaquotienten mit vollständiger Konstantenbestimmung. Diese letzteren Diskussionen scheinen nachträgliche Bearbeitungen Scherings zu sein. Eine kürzere Nachschrift der Vorlesung durch Herrn R. Dedekind erwähnt Herr H. Stahl in dem Vorwort zu seinen „Elliptische Funktionen, Vorlesungen von B. Riemann“, Leipzig, B. G. Teubner 1899.
\item[(4)] An diese Vorlesung schließen IV, XXI und XXIII der Ges. Werke an; ferner II dieser „Nachträge“. Auf sie bezieht sich der zweite Teil des in Anm. (3) angeführten Scheringschen Heftes, von S. 193---276. (Vgl. Vorrede und Anm. zu II dieser „Nachträge“.)
\item[(5)] Zu dieser Vorlesung gehört III, A und III, B dieser „Nachträge“. Über die bezügliche v. Bezoldsche Nachschrift, Akt Nr. 29 der Göttinger Papiere, vgl. den besonderen Bericht auf S. 109 und die Vorrede.
\item[(6)] Von dieser 1858---1861 viermal angekündigten Vorlesung existiert eine Bearbeitung durch K. Hattendorff: „Schwere, Elektrizität und Magnetismus. Nach den Vorlesungen von B. Riemann“, Hannover 1876, C. Rümpler, welche, nach der Vorrede dieser Bearbeitung, auf einer Nachschrift der letzten Vorlesung von Sommer 1861 beruht.
\end{itemize}%
\par\endgroup%
\Needspace{.36\textheight}%
\begingroup%
\selectlanguage{ngerman}%
\PrintInfo{\WPage{N}{0698}{V}{116}\WHead{L}{116}{V. Berichte.}}%
\Folio{N-0698}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0698}{116}}%
\linespread{1.015}\normalsize\parskip=0pt%
\begin{itemize}
\item[(7)] Zu dieser Vorlesung gehört die bei den Göttinger Papieren liegende Nachschrift von K. Hattendorff; einige jetzt nachträglich nach Göttingen abgegebene Bogen beziehen sich auf den Anfang der anschließenden Vorlesung von W.-S. 1861/62. Aus dieser Nachschrift ist das in einer kleineren Anzahl von Exemplaren autographisch vervielfältigte Heft von Herrn F. Prym entstanden, ebenso eine Reihe weiterer noch existierender Vorlesungshefte; das Rochsche Heft (vgl. Ges. Werke, S. 483 (456 der 1. Aufl.)) ist in diesem Teile vielleicht selbständige Nachschrift. Aus dem Hattendorff-Prymschen Hefte, in Verbindung mit dem in (3) angeführten Scheringschen, ist dann das ebenda angeführte Buch von Herrn H. Stahl (vgl. das Vorwort dieses Buches) hervorgegangen.
\item[(8)] Aus dieser Vorlesung stammen XXX und XXXI (XXIX u. XXX der 1. Aufl.) der Ges. Werke und I der „Nachträge“. Vgl. darüber die Vorrede zu diesen Nachträgen, ebenso über die bezüglichen Nachschriften von Herrn F. Prym und B. Minnigerode, und die Bearbeitung eines Teils derselben durch G. Roch. Diese Vorlesung war zugleich die letzte \textls{vollständig} gehaltene Vorlesung Riemanns.
\item[(9)] Von den angekündigten Vorlesungen S.-S. 1855 (Bestimmte Integrale), S.-S. 1856 und W.-S. 1859/60 (Elastizität fester Körper), S.-S. 1857 und W.-S. 1857/58 (Elliptische und Abelsche Funktionen), W.-S. 1858/59 (Höhere Mechanik), S.-S. 1859 (Elliptische Funktionen), S.-S. 1860 (Methode der kleinsten Quadrate) liegen bis jetzt keine Nachschriften vor.\hfill N.
\end{itemize}

\WRule[.16\linewidth]%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-F-0006,level=0]{Original | French edition}
\bookmark[dest=rie-orig-F-0006,level=1]{Half-title, imprint and title}%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0006}{Title}{-}\WHead{N}{}{}}%
\Folio{F-0006}{French edition\enspace / \enspace Title}{rie-more}{\PrintNumber{F-0006}{I}}%
\vspace*{13mm}
\begin{center}
{\LARGE ŒUVRES MATHÉMATIQUES}

\vspace{2\baselineskip}
{\small\textls{DE}}

\vspace{2\baselineskip}
{\Huge\bfseries\textls{RIEMANN}.}
\end{center}%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0007}{Title}{-}\WHead{N}{}{}}%
\Folio{F-0007}{French edition\enspace / \enspace Title}{rie-more}{\PrintNumber{F-0007}{II}}%
\vspace*{9mm}
\WRule[.32\linewidth]

\begin{flushleft}
\textbf{23281}\qquad\textbf{Paris. --- Impr. GAUTHIER-VILLARS ET FILS}, quai des Grands-Augustins, 55.
\end{flushleft}

\WRule[.32\linewidth]%
\par\endgroup%
\clearpage
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0008}{Title}{-}\WHead{N}{}{}}%
\Folio{F-0008}{French edition\enspace / \enspace Title}{rie-more}{\PrintNumber{F-0008}{III}}%
\begin{center}
{\LARGE ŒUVRES MATHÉMATIQUES}

\medskip
{\small\textls{DE}}

\medskip
{\Huge\bfseries\textls{RIEMANN},}

\bigskip
{\small\textls{TRADUITES}}

\medskip
{\Large\textsc{Par} L. LAUGEL,}

\bigskip
{\footnotesize\textsc{avec une}}

\smallskip
{\Large PRÉFACE}

{\large\textls{DE M. HERMITE}}

\smallskip
{\footnotesize\textsc{et un}}

\smallskip
{\Large\textls{DISCOURS}}

{\large\textls{DE M. \textsc{Félix} KLEIN.}}

\vspace{2\baselineskip}
\setlength{\unitlength}{1pt}
\begin{picture}(120,116)(-10,-2)
\qbezier(44,38)(-10,58)(22,104)
\qbezier(60,38)(114,58)(82,104)
\qbezier(25.8,47)(20.8,47.4)(18.8,52)
\qbezier(25.8,47)(23.8,51.6)(18.8,52)
\qbezier(25.8,47)(27.3,51.3)(31.8,52)
\qbezier(25.8,47)(30.3,47.7)(31.8,52)
\qbezier(14.6,58.2)(9.6,58.6)(7.6,63.2)
\qbezier(14.6,58.2)(12.6,62.8)(7.6,63.2)
\qbezier(14.6,58.2)(16.1,62.5)(20.6,63.2)
\qbezier(14.6,58.2)(19.1,58.9)(20.6,63.2)
\qbezier(10.2,71.4)(5.2,71.8)(3.2,76.4)
\qbezier(10.2,71.4)(8.2,76)(3.2,76.4)
\qbezier(10.2,71.4)(11.7,75.7)(16.2,76.4)
\qbezier(10.2,71.4)(14.7,72.1)(16.2,76.4)
\qbezier(12.6,86.6)(7.6,87)(5.6,91.6)
\qbezier(12.6,86.6)(10.6,91.2)(5.6,91.6)
\qbezier(12.6,86.6)(14.1,90.9)(18.6,91.6)
\qbezier(12.6,86.6)(17.1,87.3)(18.6,91.6)
\qbezier(22,104)(21.9,108.7)(26,111)
\qbezier(22,104)(26.1,106.3)(26,111)
\qbezier(78.2,47)(83.2,47.4)(85.2,52)
\qbezier(78.2,47)(80.2,51.6)(85.2,52)
\qbezier(78.2,47)(76.7,51.3)(72.2,52)
\qbezier(78.2,47)(73.7,47.7)(72.2,52)
\qbezier(89.4,58.2)(94.4,58.6)(96.4,63.2)
\qbezier(89.4,58.2)(91.4,62.8)(96.4,63.2)
\qbezier(89.4,58.2)(87.9,62.5)(83.4,63.2)
\qbezier(89.4,58.2)(84.9,58.9)(83.4,63.2)
\qbezier(93.8,71.4)(98.8,71.8)(100.8,76.4)
\qbezier(93.8,71.4)(95.8,76)(100.8,76.4)
\qbezier(93.8,71.4)(92.3,75.7)(87.8,76.4)
\qbezier(93.8,71.4)(89.3,72.1)(87.8,76.4)
\qbezier(91.4,86.6)(96.4,87)(98.4,91.6)
\qbezier(91.4,86.6)(93.4,91.2)(98.4,91.6)
\qbezier(91.4,86.6)(89.9,90.9)(85.4,91.6)
\qbezier(91.4,86.6)(86.9,87.3)(85.4,91.6)
\qbezier(82,104)(82.1,108.7)(78,111)
\qbezier(82,104)(77.9,106.3)(78,111)
\put(52,37){\circle{7}}
\qbezier(44,38)(50,33)(56,28)
\qbezier(60,38)(54,33)(48,28)
\put(52,77){\makebox(0,0){\SourceUncertain{\scalebox{4.5}[6.5]{\(\mathcal{G}\)}\kern-22pt\scalebox{4.5}[6.5]{\(\mathcal{V}\)}}{F-0008, device, monogram}}}
\qbezier(19.5,31.7)(50,11)(80.5,31.7)
\qbezier(19,26)(50,4)(81,26)
\polyline(19.5,31.7)(15,25)(10.9,13.1)(16,16)(14.9,8.5)(26,20)(19,26)
\polyline(80.5,31.7)(85,25)(89.1,13.1)(84,16)(85.1,8.5)(74,20)(81,26)
\put(28.3,23.5){\makebox(0,0){\rotatebox[origin=c]{-26}{\tiny\(\mathrm{A}\mathrm{EI}\;\mathrm{O}\)}}}
\put(41.6,19){\makebox(0,0){\rotatebox[origin=c]{-11}{\tiny\(\Theta\mathrm{EO}\Sigma\)}}}
\put(65.3,20.8){\makebox(0,0){\rotatebox[origin=c]{19}{\tiny\(\Gamma\mathrm{E}\Omega\mathrm{METPEI}\)}}}
\end{picture}

\vspace{2\baselineskip}
{\Large PARIS,}

\medskip
{\large GAUTHIER-VILLARS ET FILS, IMPRIMEURS-LIBRAIRES}

{\footnotesize\bfseries\textls{DU BUREAU DES LONGITUDES, DE L'ÉCOLE POLYTECHNIQUE,}}

Quai des Grands-Augustins, 55.

\WRule[.025\linewidth]

{\Large\bfseries 1898}

{\small (Tous droits réservés.)}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-orig-F-0010,level=1]{Dedication}%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0010}{Dedication}{-}\WHead{N}{}{}}%
\Folio{F-0010}{French edition\enspace / \enspace Dedication}{rie-more}{\PrintNumber{F-0010}{V}}%
\begin{center}
A

\bigskip

{\LARGE \textsc{Monsieur Charles} \textbf{HERMITE},}

\medskip

\textls{\textsc{membre de l’institut}},

\medskip

\textbf{A l’occasion de son 75\textsuperscript{e} anniversaire}

{\small (25 \textsc{décembre} 1822-1897).}
\end{center}

\begin{flushright}
L. LAUGEL.
\end{flushright}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-F-0012,level=1]{Preface by Charles Hermite}%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0012}{Pref}{VII}\WHead{N}{}{}}%
\Folio{F-0012}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0012}{VII}}%
\WRule[\linewidth]

\begin{center}
{\Large\textbf{PRÉFACE.}}
\end{center}

\WRule[.12\linewidth]

L'œuvre de Bernhard Riemann est la plus belle et la plus grande de l'Analyse à notre époque~: elle a été consacrée par une admiration unanime, elle laissera dans la Science une trace impérissable. Les géomètres contemporains s'inspirent dans leurs travaux de ses conceptions, ils en révèlent chaque jour par leurs découvertes l'importance et la fécondité. L'illustre géomètre a ouvert dans l'Analyse comme une ère nouvelle qui porte l'empreinte de son génie. Elle s'ouvre avec un vif éclat par la dissertation inaugurale si célèbre qui porte pour titre~: \textit{Principes fondamentaux pour la Théorie générale des fonctions d'une grandeur variable complexe}. Riemann a été, dans cet ordre de recherches, le continuateur de Cauchy; il l'a dépassé, mais la reconnaissance des analystes associe étroitement à ses travaux ceux du premier élaborateur de la Théorie des fonctions, qui avait ouvert la voie et surmonté des obstacles longtemps infranchissables dont l'histoire de la Science a conservé la trace. Les principes de Riemann sont d'une originalité saisissante; ils donnent, comme instrument à l'Analyse, ces surfaces, auxquelles est attaché le nom de l'inventeur, qui sont à la fois une représentation et une force%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0013}{Pref}{VIII}\WHead{L}{VIII}{PRÉFACE.}}%
\Folio{F-0013}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0013}{VIII}}%
nouvelles; ils mettent en pleine lumière, par les notions profondes de classes et de genres, la nature intime, restée jusqu'alors inconnue, des fonctions algébriques; ils conduisent à ce nombre extrêmement caché des modules ou des constantes qui appartiennent essentiellement à chaque classe; ils définissent, dans le sens le plus général, les intégrales de première, de seconde et de troisième espèce. Puis, une éclatante découverte~: la solution, au moyen des fonctions \(\Theta\) généralisées, du problème général de l'inversion de ces intégrales, problème résolu seulement dans des cas particuliers, et au prix des plus grands efforts, par Göpel et Rosenhain, pour les intégrales hyperelliptiques de première classe, et par Weierstrass, pour les intégrales hyperelliptiques d'ordre quelconque. Jamais, dans aucune publication mathématique, le don de l'invention n'était apparu avec plus de puissance, jamais on n'avait admiré autant de belles conquêtes dans les plus difficiles questions de l'Analyse. Ces découvertes ont eu sur le mouvement de la Science une influence qui ne s'est pas fait attendre; par une heureuse fortune, qui a manqué à Cauchy, nos plus éminents géomètres contemporains se sont efforcés à l'envi de développer les principes de Riemann, d'en poursuivre les conséquences et d'appliquer ses méthodes. La notion de l'intégration le long d'une courbe avait été exposée, sous la forme la plus simple et la plus facile, avec de nombreuses et importantes applications qui en montraient la portée, dès 1825, dans un Mémoire de Cauchy ayant pour titre~: \textit{Sur les intégrales définies prises entre des limites imaginaires;} mais elle reste dans les mains de l'illustre Auteur; elle n'est connue ni de Jacobi, ni d'Eisenstein, et l'on constate avec regret maintenant combien elle leur a fait défaut; il faut attendre vingt-cinq ans, jusqu'aux travaux de Puiseux, de Briot et Bouquet, pour qu'elle prenne son essor et rayonne dans l'Analyse. La notion profonde des surfaces%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0014}{Pref}{IX}\WHead{R}{IX}{PRÉFACE.}}%
\Folio{F-0014}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0014}{IX}}%
de Riemann, qui est d'un accès difficile, s'introduit sans retard et domine bientôt dans la Science pour y rester à jamais. Un instant, je me suis arrêté à la \textit{Dissertation inaugurale} et à la \textit{Théorie des fonctions abéliennes} qui suffiraient à immortaliser leur Auteur; mais sur combien d'autres sujets, pendant sa trop courte carrière, se porte le génie du grand géomètre. Dans le Travail \textit{Sur la Théorie des fonctions représentées par la série de Gauss,} il fait connaître, pour la première fois, comment se comportent les solutions d'une équation différentielle linéaire du second ordre, lorsque la variable décrit un contour fermé comprenant une discontinuité, et il parvient comme conséquence à la notion de groupe pour une telle équation. Le Mémoire \textit{Sur le nombre des nombres premiers inférieurs à une grandeur donnée} traite, sous un point de vue tout différent et du plus haut intérêt, une question célèbre qui avait occupé Legendre et Dirichlet. L'idée, entièrement nouvelle, de l'extension à tout le plan d'une quantité qui n'a d'existence que dans une région limitée se trouve déjà dans le précédent Travail; elle sert de fondement, elle joue le principal rôle dans cette recherche arithmétique sur les nombres premiers. Riemann l'applique à une série depuis longtemps considérée par Euler, qui est soumise à une condition déterminée de convergence. La série devient l'origine d'une fonction uniforme, elle donne naissance à une nouvelle transcendante se rapprochant à certains égards de la fonction gamma. C'est un nouveau Chapitre qui s'ajoute ainsi aux théories de l'Analyse et où M. Hadamard et M. von Mangoldt ont trouvé l'origine de leurs belles recherches. Le Mémoire \textit{Sur la propagation d'ondes aériennes planes, ayant une amplitude de vibration finie,} concerne les questions délicates et difficiles auxquelles ont donné naissance les célèbres découvertes de von Helmholtz en Acoustique. Le grand géomètre était aussi un physicien, il connaissait les%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0015}{Pref}{X}\WHead{L}{X}{PRÉFACE.}}%
\Folio{F-0015}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0015}{X}}%
nouvelles méthodes expérimentales et les plus récents progrès de la Science; il dit cependant, avec cette modestie qui est le fond de son caractère, avoir surtout en vue une question de Calcul concernant les équations aux dérivées partielles. A cet égard, on doit signaler des résultats qui sont toujours de grande importance, une Méthode pour la recherche des intégrales des équations linéaires du second ordre, sous la condition qu'elles passent par une courbe donnée, en ayant des plans tangents donnés, puis aussi la notion de l'équation adjointe qui joue un rôle essentiel dans beaucoup de questions intéressantes.

Je m'étendrais trop en voulant encore passer en revue les Mémoires \textit{Sur l'évanouissement des fonctions} \(\Theta\), \textit{Sur les surfaces d'aire minima pour un contour donné, Sur la possibilité de représenter une fonction par une série trigonométrique;} il serait trop long de faire ressortir la grandeur et la beauté des découvertes, d'en montrer la portée, de parler des nombreux travaux auxquels elles ont donné lieu. Je ne ferai que mentionner en quelques mots l'admirable Travail \textit{Sur les hypothèses qui servent de fondement à la Géométrie}.

L'Auteur dépasse infiniment la question du postulatum d'Euclide qui, après des siècles de vaines tentatives, avait trouvé une solution dans les recherches de Lobatscheffsky, de Bolyai, et qu'on a appris, par une publication du plus grand intérêt due à M. Stäckel, avoir été, pendant toute sa vie, l'objet des méditations de Gauss. Riemann aborde la considération de l'espace ou d'une multiplicité à un nombre quelconque de dimensions, il en établit le caractère essentiel consistant en ce que la position d'un point dépend de ce même nombre de variables, et il étudie les mesures dont cet espace est susceptible. C'est tout un monde inconnu intéressant à la fois le philosophe et le géomètre, que s'ouvre avec une extraordinaire puissance d'abstraction le merveilleux%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0016}{Pref}{XI}\WHead{R}{XI}{PRÉFACE.}}%
\Folio{F-0016}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0016}{XI}}%
inventeur. Un domaine particulier s'y trouve qui se rapproche des réalités accessibles à notre existence, dans ce sens qu'on y peut déplacer une figure sans altérer ses dimensions et fonder des démonstrations sur la méthode de superposition. Et c'est là que vient s'offrir, pour le cas de deux dimensions, en même temps que la Géométrie de Lobatscheffsky et de Bolyai, où la somme des angles d'un triangle est inférieure à deux droits, celle de Riemann où elle lui est supérieure.

Mettre à la disposition des lecteurs français le riche trésor sur lequel j'ai jeté un coup d'œil a été le but de cet Ouvrage. Il paraît avec l'autorisation de M\textsuperscript{me} Riemann et de l'éditeur allemand M. B.-G. Teubner. Il est offert à M\textsuperscript{me} Riemann comme un hommage à une mémoire immortelle et le témoignage de la plus respectueuse, de la plus profonde sympathie.

L'impression s'est faite avec les soins consciencieux que la maison Gauthier-Villars consacre à ses publications mathématiques, et les épreuves ont été revues avec la plus grande obligeance par M. Goursat.

D'illustres disciples du grand géomètre, M. Klein, MM. Weber et Dedekind, M. Minkowski ont encouragé et secondé par leur bienveillant concours le travail du traducteur, M. Laugel. Qu'ils reçoivent l'assurance d'une bien sincère gratitude, et le vœu que les \textit{Œuvres de Riemann} servent de plus en plus, en propageant la gloire du Maître, au progrès, à la marche en avant de la Science!

\begin{flushright}
C.~\textsc{Hermite}.\hspace*{4em}
\end{flushright}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-F-0018,level=1]{Félix Klein on Riemann and modern mathematics}%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0018}{Speech}{XIII}\WHead{N}{}{}}%
\Folio{F-0018}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0018}{XIII}}%
\WRule[\linewidth]

\begin{center}
{\large RIEMANN ET SON INFLUENCE}

{\scriptsize SUR}

{\LARGE LES MATHÉMATIQUES MODERNES.}
\end{center}

\WRule[.3\linewidth]

\begin{center}
\textbf{Discours de M. le Professeur Félix KLEIN, de l'Université de Göttingue, prononcé à Vienne le 27 septembre 1894.}
\end{center}

\textsc{Messieurs},

Il y a certainement une difficulté toute spéciale à parler devant un grand public sur les choses mathématiques ou même seulement sur les relations générales qui confinent à ce domaine.

La difficulté résulte de ceci : les conceptions dont nous nous occupons et dont nous étudions la connexion intime sont elles-mêmes le produit d'un travail prolongé de la pensée mathématique et sont très éloignées des pensées qui sont d'usage courant dans la vie.

Cependant, je n'ai pas hésité à répondre à la mise en demeure dont j'ai eu l'honneur d'être l'objet de la part du Comité de votre Société, qui m'a prié de vous adresser aujourd'hui la parole dans ce discours d'ouverture de son Congrès \WMark{(\textsuperscript{1})}\PrintNote{F-0018-1}{XIII}{\WMark{(\textsuperscript{1})}\, \textit{Versammlung deutscher Naturforscher und Aerzte.}}.%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0019}{Speech}{XIV}\WHead{L}{XIV}{F. KLEIN.}}%
\Folio{F-0019}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0019}{XIV}}%
J'ai devant les yeux l'exemple de ce grand chercheur, qui vient de mourir et que j'ai dû remplacer ici aujourd'hui. Sans aucun doute, ce n'est pas un des moindres mérites de Hermann von Helmholtz de s'être efforcé, dès le début de sa carrière, de présenter les problèmes et les résultats des recherches scientifiques, dans tous les domaines qu'il a explorés, dans des leçons populaires, à la portée des savants qui cultivent les autres branches de la Science. Il nous a ainsi fait progresser chacun dans notre propre domaine. S'il semble impossible d'en faire autant pour les Mathématiques pures, néanmoins, on doit le tenter dans les limites du possible. Et je ne parle pas ainsi en mon nom seul, mais au nom de tous les membres de la Société mathématique, qui s'est unie depuis quelques années à la Société des Sciences naturelles et médicales, et qui, si ce n'est en titre, peut en être néanmoins en fait considérée comme la première Section.

Nous sentons que, sous l'influence des développements modernes, notre Science, à mesure qu'elle avance à pas rapides, tend de plus en plus à s'isoler. Le rapport intime entre les Mathématiques et les Sciences naturelles théoriques, tel qu'il existait au point de jonction des deux domaines lorsque commença le développement de l'Analyse moderne, paraît devoir se rompre. C'est là un grand danger et qui grandit de jour en jour. Aussi, nous membres de la Société mathématique, nous voulons le combattre de toutes nos forces; et c'est aussi dans ce but que nous nous sommes réunis à la Société des Sciences naturelles. Unis par des relations personnelles avec vous, nous voulons apprendre, à votre école, comment la pensée scientifique se développe dans les autres domaines et où doit être pris le point d'attache auquel on peut relier le travail du mathématicien. D'autre part, nous désirons, de notre côté, trouver chez vous quelque intérêt à nos idées et à nos efforts. C'est en cette qualité que je me présente à vous, et que je vais tenter de vous décrire l'influence de ce chercheur, dont l'influence fut sans rivale sur le développement des Mathématiques modernes, et qui a nom Bernhard Riemann.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0020}{Speech}{XV}\WHead{R}{XV}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0020}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0020}{XV}}%
J'espère pouvoir compter, en tous cas, sur l'attention de ceux d'entre vous qui travaillent dans l'ordre d'idées de la Mécanique et de la Physique théorique, mais tous vous devez bien sentir qu'il se présente ici des points de réunion avec le domaine des Sciences naturelles.

On ne peut que ressentir de la sympathie pour la vie extérieure de Riemann; mais, à part cela, elle ne présente aucun intérêt particulier. Riemann était un de ces savants retirés qui laissent longtemps mûrir en silence, dans leur esprit, leurs profondes pensées. Lorsqu'en 1851, à Göttingue, parut la prééminente dissertation inaugurale, il avait 25 ans; et il en attendit encore trois avant de terminer son « Habilitation ».

A partir de ce moment se succèdent rapidement ces travaux si marquants dont j'ai à vous rendre compte. A la mort de Dirichlet, Riemann lui succède comme professeur à l'Université de Göttingue en 1859; mais, dès 1863, se déclare la maladie funeste à laquelle il succombe en 1866, à peine âgé de 40 ans. Ses œuvres réunies, éditées pour la première fois par MM. Heinrich Weber et R. Dedekind en 1876, ne sont pas très volumineuses. Elles forment un volume in-8\textsuperscript{o} de 550 pages environ, dont la première moitié seule est remplie par les travaux parus durant la vie de Riemann.

La grande activité de travail qui a son point de départ dans Riemann, et qui continue toujours, est uniquement la conséquence \textit{de la puissance incomparable de ses conceptions mathématiques si originales et profondes}.

Le dernier point est impossible à traiter ici; aussi chercherai-je plutôt avant tout à éclaircir cette originalité des méthodes de Riemann, en insistant sur la pensée commune de base, source de tous leurs développements. Je dois vous prévenir d'abord que Riemann s'est beaucoup occupé, et d'une manière très suivie, de considérations physiques. Élevé dans la grande tradition dont les noms réunis de Gauss et Wilhelm Weber sont le symbole, influencé, d'autre part, par la philosophie de Herbart, il a toujours, et à maintes reprises, travaillé à la recherche d'une forme%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0021}{Speech}{XVI}\WHead{L}{XVI}{F. KLEIN.}}%
\Folio{F-0021}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0021}{XVI}}%
mathématique sous laquelle pourraient être exprimées, d'une manière unique, les lois auxquelles tous les phénomènes naturels sont soumis. Ces recherches, paraît-il, ne sont jamais arrivées à terme déterminé, et l'on ne trouve sur ces sujets que de courts fragments dans l'œuvre posthume de Riemann. Il y est question de quelques principes qui n'ont en commun que cette idée aujourd'hui bien généralement adoptée, du moins par la nouvelle école de physiciens qui suit la trace de Maxwell dans sa théorie électromagnétique de la lumière. C'est l'hypothèse d'après laquelle l'espace est rempli d'un fluide répandu d'une manière continue et qui est, en même temps, le véhicule des manifestations de la lumière, de l'électricité et de la gravité. Je ne m'arrêterai pas sur ces points qui n'ont aujourd'hui qu'un intérêt historique. Mais je veux faire observer, en y insistant, que \textit{c'est dans cet ordre d'idées qu'il faut chercher la source des développements mathématiques purs dus à Riemann}. Le rôle joué en Physique par la négation de forces agissant à distance et l'explication des phénomènes au moyen des forces intérieures d'un éther qui remplit l'espace, ce rôle, dis-je, est joué, en Mathématiques, par la définition des fonctions \textit{au moyen de leur mode d'existence dans le domaine infinitésimal et, par conséquent, en particulier au moyen des équations différentielles auxquelles elles satisfont}.

Et, de même que, dans la Physique, un phénomène particulier dépend aussi de l'ordonnancement général des conditions de l'expérience, de même Riemann individualise les fonctions par les différentes conditions limitatives qu'il leur attribue. La formule dont on a besoin dans l'étude de la fonction au moyen du calcul se présente alors comme le résultat des recherches et non comme leur point de départ. Si je l'osais, pour indiquer l'analogie d'une manière saillante, je dirais que \textit{Riemann, dans le domaine des Mathématiques, et Faraday, dans celui de la Physique, marchent en avant parallèlement}. Cette remarque se rapporte d'abord à la \textit{mesure qualitative} dans ces deux ordres d'idées. Mais je puis dire encore que la \textit{portée} des résultats%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0022}{Speech}{XVII}\WHead{R}{XVII}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}\WSig{R.}{}}%
\Folio{F-0022}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0022}{XVII}}%
obtenus par ces deux inventeurs est exactement pareille lorsqu'on la mesure relativement aux conditions respectives de leurs branches d'études.

Devant m'appliquer à parcourir, dans la direction ainsi donnée, les principaux domaines des recherches de Riemann, il convient naturellement de commencer par cette branche, qui est le plus intimement liée à son nom, quoique lui-même regardât seulement les principes et les méthodes qu'il y expose comme une justification à l'appui de tendances encore plus générales et embrassant encore davantage. Je veux parler de la \textit{Théorie des fonctions d'une variable complexe}.

Le principe fondamental de cette théorie est bien connu. Dans l'étude des fonctions d'une variable \(z\), l'on substitue à cette variable une grandeur formée de deux parties associées \(x+iy\), sur laquelle on effectue toutes les opérations, en ayant toujours égard à la condition \(i^2=-1\).

Comme conséquence, il arrive que toutes les fonctions connues d'une variable, ainsi que leurs propriétés déjà traitées, deviennent d'une compréhension bien supérieure à celle que l'on en avait avant l'emploi de cette méthode. Pour employer les propres paroles de Riemann dans la Dissertation de 1851 (où il esquisse les grandes lignes de son traitement original de nos théories) : « Il se présente alors (par ce passage aux valeurs complexes) une harmonie, une régularité qui sans cela restent cachées. »

Le fondateur de ces théories est le grand mathématicien français Cauchy \WMark{(\textsuperscript{1})}\PrintNote{F-0022-1}{XVII}{\WMark{(\textsuperscript{1})}\, Dans cette présentation je fais abstraction de Gauss qui ici, comme dans d'autres domaines, a anticipé sur son époque par de fécondes découvertes, mais n'en a publié alors quoi que ce soit. Il est très remarquable de trouver chez Gauss des principes de la théorie des fonctions qui sont complètement orientés dans la direction des méthodes inventées plus tard par Riemann, ainsi qu'une transmission d'idées par l'entremise d'une chaîne invisible, s'étendant de l'ancien au moderne inventeur. --- (F. \textsc{Klein}).}, mais c'est en Allemagne d'abord, qu'elles ont reçu l'empreinte moderne, et qu'elles ont été, pour ainsi dire,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0023}{Speech}{XVIII}\WHead{L}{XVIII}{F. KLEIN.}}%
\Folio{F-0023}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0023}{XVIII}}%
amenées à former le point central de toutes nos convictions en Mathématiques.

C'est là l'effet des efforts simultanés des deux créateurs dont nous aurons souvent à citer les noms en même temps : d'un côté Riemann, de l'autre Weierstrass.

Tendant au même but, les méthodes de ces deux géomètres sont aussi différentes que possible. Ils semblent être contraires l'un à l'autre; mais, en regardant les choses à un point de vue plus élevé, on reconnaît que, tout naturellement, ils se complètent.

Weierstrass définit les fonctions d'une variable complexe analytiquement, à l'aide d'une formule qui leur est commune, celle des séries infinies de puissances. Il évite, autant que possible, les moyens auxiliaires empruntés à la Géométrie, et se complaît davantage dans la rigueur absolument inattaquable des méthodes de raisonnement.

\medskip

Riemann commence (d'après les principes généraux dont j'ai déjà parlé) en considérant certaines équations différentielles auxquelles satisfont les fonctions de \(x+iy\). Ceci répond évidemment à la présentation physique suivante. Posons
\[
f(x+iy)=u+iv.
\]

Alors, en vertu des équations différentielles susdites, chaque \textit{partie de fonction,} \(u\) aussi bien que \(v\), se présente comme un \textit{potentiel} dans l'espace relatif aux deux variables \(x\) et \(y\) et l'on peut indiquer, d'une manière abrégée, les développements de Riemann en disant \textit{qu'il fait l'application, à ces parties de fonction, des théorèmes fondamentaux de la théorie du potentiel.} Son point de départ prend ainsi racine dans le domaine de la Physique mathématique. Vous voyez donc, Messieurs, que, même dans le domaine des Mathématiques, l'individualité joue un grand rôle.

Remarquez, d'ailleurs, que la Théorie du potentiel, indispensable aujourd'hui comme instrument d'un emploi universel dans%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0024}{Speech}{XIX}\WHead{R}{XIX}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0024}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0024}{XIX}}%
l'étude des phénomènes de l'électricité et des autres branches de la Physique mathématique, était encore presque nouvelle à l'époque de Riemann. Green avait, il est vrai, publié son Ouvrage fondamental, en 1828, mais ce travail était resté longtemps dans l'oubli. Vient Gauss en 1839. La propagation de la théorie, le développement ultérieur des principaux théorèmes, en Allemagne du moins, est essentiellement l'œuvre des leçons de Dirichlet. C'est à celles-ci que se rattache immédiatement Riemann.

Ainsi, c'est à Riemann le premier que l'on doit ce progrès consistant à donner à la Théorie du potentiel une signification fondamentale en Mathématiques et, d'autre part, ensuite, se présente chez lui l'invention de \textit{constructions géométriques} ou, j'aimerais plutôt dire, de \textit{créations géométriques} dont je vais, si vous le permettez, parler un instant.

Comme premier pas, Riemann envisage toujours l'équation
\[
u+iv=f(x+iy)
\]
\noindent comme une représentation du plan \((x, y)\) sur un plan \((u, v)\). On constate que cette représentation est conforme, autrement dit, elle conserve les angles, et elle peut être également caractérisée par cette propriété. Nous avons ainsi un nouveau moyen à notre disposition pour la définition des fonctions de \(x+iy\). Riemann développe, à ce point de vue, son merveilleux théorème : qu'il existe toujours une fonction \(f\), par l'entremise de laquelle un domaine quelconque, simplement connexe, du plan \((x, y)\), est représentable sur un domaine quelconque, simplement connexe, donné du plan \((u, v)\). Cette fonction est complètement déterminée à trois constantes près, qui demeurent arbitraires.

Il établit, en outre, cette représentation, si célèbre aujourd'hui sous le nom de \textit{surface de Riemann}, c'est-à-dire une surface à plusieurs feuillets recouvrant le plan, et dont les feuillets sont soudés les uns aux autres aux \textit{points} dits de \textit{ramification}. C'était là le concept le plus difficile à imaginer, mais aussi combien fécond en résultats! Tous les jours, nous voyons l'extrême difficulté qu'éprouve le débutant à se figurer le mode d'existence des%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0025}{Speech}{XX}\WHead{L}{XX}{F. KLEIN.}}%
\Folio{F-0025}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0025}{XX}}%
surfaces de Riemann, mais nous savons aussi qu'il entre en possession de toute la théorie des fonctions dès qu'il est maître de cette méthode capitale de représentation.

La surface de Riemann nous fournit le moyen de comprendre et de saisir la marche des fonctions multiformes de \((x+iy)\). Pour cette surface en effet existent aussi des potentiels, analogues à ceux relatifs au plan simplement uni (qui n'est recouvert que d'un feuillet) et dont les propriétés peuvent s'étudier de même ; et la méthode de la représentation conforme n'est pas moins applicable ici. Un principe capital de classification nous est encore donné par l'\textit{ordre de connexion} des surfaces ; on désigne ainsi le nombre des \textit{sections transverses} que l'on peut pratiquer sans morceler la surface. C'est là une nouvelle question géométrique que, malgré son caractère élémentaire, personne n'avait songé même à effleurer avant Riemann.

Peut-être suis-je entré dans trop de détails sur ces questions. Aussi n'en ajouterai-je que plus volontiers ceci : ces méthodes, que Riemann a tirées de l'intuition physique pour les appliquer aux Mathématiques pures, sont devenues \textit{vice versa} de la plus haute importance pour l'étude de la Physique mathématique. Toujours, partout où il s'agit de \textit{courants permanents} de fluides dans des domaines à deux dimensions, les principes de Riemann sont d'une application générale. De la sorte, toute une série de problèmes des plus intéressants, qui paraissaient autrefois insolubles, se sont trouvés résolus. A ce point de vue, un des exemples les plus célèbres est la détermination, par Helmholtz, de la forme d'un rayon fluide libre. Il y a une autre application, peut-être un peu moins connue, où se trouvent combinés les principes de Riemann de la manière la plus heureuse. Je veux parler de la \textit{théorie des surfaces minima}.

Les recherches propres de Riemann sur ce sujet parurent en 1867, peu après sa mort, presque au même moment que les recherches parallèles de Weierstrass sur le même sujet. La question, à partir de ce jour, a été étudiée et poussée bien plus loin par Schwarz et d'autres encore. Il s'agit de déterminer la forme des surfaces d'aire%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0026}{Speech}{XXI}\WHead{R}{XXI}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0026}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0026}{XXI}}%
\textit{minima} ayant un contour fixe donné ; en Physique, nous dirions la figure d'équilibre d'une lame fluide qui est encadrée par un contour donné. Et ce qui est tout à fait remarquable, c'est que, d'après les méthodes de Riemann, dans les cas les plus simples, les fonctions bien étudiées depuis longtemps dans l'Analyse suffisent à la résolution du problème.

Ces applications dont je parle ne sont, il est clair, qu'un côté de la question, car l'importance capitale des méthodes, qui appartiennent à la théorie générale des fonctions, a trait, sans nul doute, au côté qui touche aux Mathématiques \textit{pures}. Il me faut chercher à développer cet ordre d'idées d'une manière plus précise, comme l'exige l'importance du sujet, sans pour cela présupposer que l'auditeur en ait déjà une connaissance approfondie.

Permettez-moi de répondre, dès le début, à une question générale : celle relative au progrès, dans le domaine des Mathématiques pures. Aux regards de ceux qui sont étrangers à cette science, l'avancement en paraît peut-être tenir de l'arbitraire, car pour celui qui n'est pas ici sur son terrain, il manque un point de comparaison bien déterminé sur lequel puisse se concentrer l'attention. Et cependant il n'en existe pas moins un guide sûr et, dans un sens plus restreint, bien connu dans toutes les autres disciplines de l'intelligence humaine.

\medskip

\textit{C'est la continuité historique. Les Mathématiques pures progressent à mesure que les problèmes connus sont approfondis en détail d'après des méthodes nouvelles. A mesure que nous comprenons mieux les anciens problèmes, les nouveaux se présentent d'eux-mêmes.}

\medskip

En partant de ce principe, nous devons jeter un coup d'œil sur la matière élaborée dans la théorie des fonctions que trouvait à sa disposition Riemann dans les débuts de sa carrière. On avait découvert que, parmi les fonctions analytiques d'une variable, c'est-à-dire les fonctions de \((x + iy)\), trois grandes catégories sont particulièrement dignes d'attention.

Ce sont d'abord les fonctions \textit{algébriques}, qui sont définies%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0027}{Speech}{XXII}\WHead{L}{XXII}{F. KLEIN.}}%
\Folio{F-0027}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0027}{XXII}}%
par un nombre fini d'opérations élémentaires (addition, multiplication, division) et regardées ainsi par opposition aux fonctions \textit{transcendantes} dont la fixation nécessite une suite infinie desdites opérations. Parmi ces dernières fonctions, les plus simples qui se présentent d'abord sont naturellement : d'une part, les logarithmes ; de l'autre, les fonctions trigonométriques, le sinus, cosinus, etc. Des recherches ultérieures avaient conduit alors, d'une part, aux \textit{fonctions elliptiques} qui proviennent de l'inversion de l'intégrale elliptique de première espèce et, d'autre part, à d'autres fonctions qui ont des relations avec la \textit{série hypergéométrique} de Gauss, et qui sont les fonctions sphériques, les fonctions de Bessel, la fonction gamma, etc.

La gloire de Riemann peut être dépeinte en peu de mots, en disant que, dans chacune de ces trois grandes catégories de fonctions, il a trouvé des résultats et des méthodes inconnus avant lui, et que ses découvertes forment une source qui, loin d'être tarie, n'en est que chaque jour plus féconde. Quelques indications nous le feront mieux saisir.

L'étude des \textit{fonctions algébriques} revient essentiellement à celle des \textit{courbes algébriques}, dont les propriétés font le sujet d'étude des géomètres, qu'ils se comptent parmi les adeptes de la \textit{Géométrie analytique}, où les formules jouent le rôle principal, ou bien de la \textit{Géométrie synthétique}, au sens de Steiner et de von Staudt, où l'on étudie la manière dont sont engendrées les courbes, à l'aide de séries de points ou de faisceaux de rayons. Le point de vue essentiellement nouveau qu'a introduit Riemann dans cette théorie est celui de la transformation générale univoque. Dès ce moment, les courbes algébriques, en nombre immense de formes, sont réunies en grandes catégories où, faisant abstraction des propriétés spéciales de la forme particulière des courbes, l'on aborde l'étude générale des propriétés communes à toutes les courbes ainsi réunies. Les géomètres ne manquèrent pas d'étudier, à leurs points de vue spéciaux, les résultats obtenus par ces méthodes et de poursuivre cette voie, et principalement Clebsch, qui attaqua aussitôt le problème consistant à introduire ces méthodes dans l'étude%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0028}{Speech}{XXIII}\WHead{R}{XXIII}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0028}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0028}{XXIII}}%
des figures algébriques à plusieurs dimensions. Il est devenu nécessaire que la géométrie sur les courbes cherche à s'assimiler toutes \textit{les méthodes} et \textit{conceptions} de Riemann dans ce qu'elles ont de plus profond. Un premier pas déjà fait est la construction, sur la courbe même, d'une sorte de contre-partie, d'image de la surface de Riemann à deux dimensions, ce qui peut se faire de bien des manières. Le progrès qui reste à faire serait d'apprendre à traiter alors les recherches qui se présentent par les méthodes de la théorie des fonctions, au moyen de cette image de la surface de Riemann.

La théorie des \textit{intégrales elliptiques} trouva son extension dans la considération des intégrales les plus générales de fonctions algébriques après que, dans la décade commençant par la vingtième année du siècle, le Norvégien Abel eut publié ses premières recherches fondamentales. On devra toujours regarder comme un des plus beaux titres de gloire de Jacobi, d'avoir réussi, par une espèce de divination, à poser pour ces intégrales un problème d'inversion qui, de même que l'inversion directe dans le cas de l'intégrale elliptique, conduit à des fonctions uniformes. La résolution explicite et complète de ce problème de l'inversion est la question centrale dont la solution a été enfin atteinte en même temps, mais par des moyens différents, et par Weierstrass et par Riemann.

On a toujours considéré le grand Mémoire \textit{Sur les fonctions abéliennes,} où Riemann publia sa théorie en 1857, comme la plus brillante de toutes les merveilleuses productions de son génie. En effet, les résultats y sont obtenus par des moyens qui ne sont pas pénibles, à l'aide des réflexions immédiates basées sur les méthodes géométriques auxquelles nous avons fait allusion.

Autrefois \WMark{(\textsuperscript{1})}\PrintNote{F-0028-1}{XXIII}{\WMark{(\textsuperscript{1})}\, \textit{Ueber Riemann's Theorie der algebraischen Functionen und ihrer Integrale,} par F. Klein; Leipzig, Teubner, 1882. --- Une traduction anglaise par Miss F. Hardcastle a été récemment publiée par Mac Millan et C\textsuperscript{ie}; Londres. --- Comparer aussi : \textit{Elliptische Modulfunctionen,} t.\,I, p.\,492 et suiv., Klein-Fricke; ainsi que le Cours lithographié de M. Klein, \textit{Riemannsche Flächen.} --- (L. L.).}, j'ai démontré que l'on obtient les résultats de%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0029}{Speech}{XXIV}\WHead{L}{XXIV}{F. KLEIN.}}%
\Folio{F-0029}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0029}{XXIV}}%
Riemann relatifs aux intégrales, aussi bien que les conclusions relatives aux fonctions algébriques, d'une manière des plus claires, en considérant des courants permanents d'un fluide, disons des courants électriques, sur des surfaces fermées quelconques situées dans l'espace. Mais tout ceci n'a trait qu'à la première partie du travail de Riemann. La seconde partie, qui se rapporte aux séries thêta, est peut-être encore plus remarquable. On y arrive à ce merveilleux résultat, que les séries thêta qu'exige pour sa résolution le problème jacobien de l'inversion ne sont pas les séries thêta les plus générales; et il se présente alors cette nouvelle question : déterminer le rôle des séries générales thêta dans cette théorie.

D'après une remarque de M. Hermite, Riemann connaissait déjà le théorème publié plus tard par Weierstrass, et qu'ont traité dernièrement Picard et Poincaré, théorème qui fait voir que les séries thêta suffisent pour la représentation des fonctions périodiques les plus générales de plusieurs variables.

\medskip

Mais je ne puis ici entrer dans plus de détails sur ces questions.

Donner un exposé du développement qui a suivi les \textit{fonctions abéliennes} de Riemann serait chose d'autant plus hasardeuse que les recherches étendues de Weierstrass sur le même sujet ne sont encore connues que par quelques cahiers de leçons des cours de ce grand géomètre. Je m'en tiendrai encore à cette seule remarque que l'important ouvrage de Clebsch et Gordan, qui parut en 1866, tendait essentiellement à démontrer les résultats de Riemann, en les rattachant à la Géométrie analytique et à l'étude des courbes algébriques. Les méthodes de Riemann furent à cette époque comme une espèce d'arcane mystérieux appartenant à ses élèves directs, et elles furent regardées d'abord avec défiance par les autres mathématiciens. Mais aujourd'hui, je dois encore le répéter, comme je l'ai déjà fait à propos des courbes, les progrès de la Science ont amené nécessairement toutes les méthodes de Riemann à faire partie intégrante du domaine commun à tous les%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0030}{Speech}{XXV}\WHead{R}{XXV}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}\WSig{R.}{\textit{b}.}}%
\Folio{F-0030}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0030}{XXV}}%
mathématiciens. Il est intéressant, à ce point de vue, de lire les traités les plus récents publiés en France \WMark{(\textsuperscript{1})}\PrintNote{F-0030-1}{XXV}{\WMark{(\textsuperscript{1})}\, Voir \textsc{Picard}, \textit{Traité d'Analyse}, t. I, II, III, parus; 1893-1894-1895. --- \textsc{Appell} et \textsc{Goursat}, \textit{Théorie des fonctions algébriques et de leurs intégrales}, avec Préface de M. Hermite; 1894. Paris, Gauthier-Villars et fils. --- (F. \textsc{Klein}).}.

La troisième grande catégorie de fonctions dont j'ai parlé embrasse les lois de dépendance qui se rattachent à la \textit{série hypergéométrique} de Gauss. Dans une signification plus large, ce sont les fonctions qui peuvent être définies à l'aide d'équations différentielles linéaires à coefficients algébriques. Sur ce sujet, Riemann, pendant sa vie, a publié seulement un premier travail (1856) qui s'occupe du cas hypergéométrique même et qui démontre, d'une façon tout à fait extraordinaire, comment toutes les remarquables propriétés déjà connues de la fonction hypergéométrique peuvent, sans aucun autre calcul, se déduire du mode d'existence de la fonction, lors de circuits décrits autour des points critiques. Nous savons aujourd'hui, par ses manuscrits posthumes, sous quelle forme analogue il pensait aborder la théorie générale des équations différentielles linéaires d'ordre \(n\) : ici aussi le groupe des substitutions linéaires qu'admettent les solutions, lors de circuits décrits autour des points critiques, tient la première place et fournit la principale caractéristique servant à la classification.

Le principe de cette méthode, qui correspond à un certain point au traitement des intégrales abéliennes par Riemann, n'a pas encore été appliqué complètement de la manière toute générale qu'avait en vue celui-ci. Les nombreuses recherches sur les équations différentielles, publiées par les autres géomètres depuis trente ans, n'ont encore assemblé que quelques portions de cette théorie. On doit, en particulier, citer à ce point de vue les recherches de Fuchs.

Du reste, cette théorie, tant qu'on s'en tient aux équations différentielles linéaires du \textit{second} ordre, est susceptible d'interprétation géométrique simple. On est amené à y considérer la représentation conforme du champ d'évolution de la variable%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0031}{Speech}{XXVI}\WHead{L}{XXVI}{F. KLEIN.}}%
\Folio{F-0031}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0031}{XXVI}}%
indépendante que l'on obtient à l'aide du quotient de deux solutions particulières de l'équation différentielle.

Dans le cas simple de la fonction hypergéométrique, on obtient alors la représentation conforme d'un demi-plan sur un triangle, dont les côtés sont formés par des arcs de cercle, et l'on passe ainsi d'une manière remarquable à des études qui appartiennent à la Trigonométrie sphérique. En général, il y a des cas où l'inversion est uniforme, ce qui nous donne alors accès à ces remarquables fonctions d'une variable qui, à l'instar des fonctions périodiques, se reproduisent inaltérées par l'effet de transformations linéaires en nombre infini et que j'ai désignées en conséquence par le nom de \textit{fonctions automorphes}. Ces développements, dont s'occupent actuellement ceux qui prennent comme sujet d'études la théorie des fonctions, se trouvent tous d'une manière générale plus ou moins explicite dans les manuscrits laissés par Riemann, et, en particulier, surtout dans le travail sur les \textit{surfaces minima}, dont j'ai déjà parlé. Je ne puis ici passer sous silence le Mémoire de Schwarz sur la série hypergéométrique et les recherches de Poincaré qui ont déblayé la voie dans la théorie des fonctions automorphes. Dans cette grande catégorie rentrent encore les études sur les fonctions modulaires elliptiques et les fonctions des corps réguliers.

\bigskip

Je ne puis achever le compte rendu des écrits de Riemann sur la théorie des fonctions, sans parler d'un Mémoire qui tient une place à part. C'est un Mémoire qui renferme d'intéressantes contributions à la théorie des intégrales définies et qui est devenu des plus célèbres, surtout par une application que Riemann y fait à un problème de la théorie des nombres. Il s'agit de la \textit{loi de distribution des nombres premiers dans la série naturelle des nombres}.

Riemann en donne une expression asymptotique qui se rapproche essentiellement plus près des résultats des dénombrements empiriques que toutes les formules qui avaient été tirées par induction de ces dénombrements mêmes.%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0032}{Speech}{XXVII}\WHead{R}{XXVII}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0032}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0032}{XXVII}}%
Deux importantes remarques se rattachent à ceci. Et d'abord, veuillez bien observer la connexion merveilleuse entre les diverses branches des hautes Mathématiques, car voici un problème qui semble appartenir aux éléments de la théorie des nombres et qui trouve une solution bien inattendue au moyen de recherches les plus fines de la théorie des fonctions. Et ensuite, je dois remarquer que les démonstrations de Riemann, comme il en fait lui-même l'observation, ne sont pas complètes et que même aujourd'hui, malgré de nombreux efforts en ces tout derniers temps, elles n'ont pu encore être établies sans quelques lacunes. Riemann doit avoir beaucoup travaillé à l'aide seule de l'intuition. Et ceci s'applique, il est nécessaire de le dire aussi, à la manière dont il a posé les principes de base de la théorie des fonctions.

En effet, Riemann y emploie un procédé de raisonnement dont on fait souvent usage en Physique mathématique et qu'il a désigné, en l'honneur de son maître Dirichlet, sous le nom de \textit{principe de Dirichlet}. Il s'agit de la détermination d'une fonction continue, pour laquelle une certaine intégrale double doit atteindre un minimum et le principe \WMark{(\textsuperscript{1})}\PrintNote{F-0032-1}{XXVII}{\WMark{(\textsuperscript{1})}\, Par \textit{principe} j'entends ici, contrairement par conséquent à une manière de s'exprimer très répandue, l'enchaînement, la marche du raisonnement, et non les résultats qu'on en déduit. A cette occasion, j'attire l'attention sur un Mémoire de W. Thomson (Lord Kelvin), publié en 1847 dans le \textit{Journal de Mathématiques} de Liouville, t. XII, et qui a été trop peu étudié par les géomètres allemands. Le principe en question y est énoncé en grande généralité. --- (F. \textsc{Klein}).} susdit sous-entend, dans le traitement de la question, que l'\textit{existence} d'une telle fonction est évidente par soi.

Or Weierstrass a montré qu'il y a là une conclusion défectueuse. Il se pourrrait\Sic{167}, en effet, que le minimum, que nous cherchons, désignât seulement une limite que l'on ne puisse jamais atteindre dans le domaine des fonctions continues. Ainsi une grande partie des développements de Riemann menaceraient ruine. Mais non, au contraire; car malgré cela, les féconds résultats que Riemann établit à l'aide du principe susdit sont tous parfaitement exacts, comme l'ont démontré en détail plus tard Karl Neumann et Schwarz%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0033}{Speech}{XXVIII}\WHead{L}{XXVIII}{F. KLEIN.}}%
\Folio{F-0033}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0033}{XXVIII}}%
avec une rigueur parfaite. Il faut donc se figurer que Riemann a dû originairement tirer ses théorèmes mêmes de l'intuition physique qui s'est confirmée encore une fois ici comme une méthode de découverte (\textit{heuristisch}) et que, s'il a eu recours après à la méthode de raisonnement en question, c'était pour conserver un ordre dans les idées et un ensemble de procédés mathématiques homogènes; et, comme l'indiquent de plus longs développements de la dissertation, Riemann a parfaitement bien senti certaines difficultés, mais il n'y a pas insisté autant qu'il ait été nécessaire, en voyant que son entourage immédiat et Gauss lui-même avaient accepté des raisonnements pareils dans des cas analogues.

Nous en avons maintenant fini avec ce sujet des variables complexes. Elles représentent le seul domaine que Riemann ait travaillé d'une manière complète. Ses autres Mémoires sont plutôt des travaux détachés. Mais hâtons-nous d'ajouter que l'on se ferait une image bien insuffisante du grand mathématicien qui a nom Riemann, si l'on voulait laisser de côté ces autres recherches. En effet, abstraction faite des très remarquables résultats qu'il y obtient, ils nous donnent l'indication de la présentation générale qu'il avait à cœur et du programme de travaux qu'il espérait mener à bonne fin. Et chacune de ces contributions a une influence dominante et déterminante, que je désire vous exposer, sur les développements ultérieurs du progrès de la Science.

Avant tout, répétons encore que le traitement, employé par Riemann dans la théorie des fonctions d'une variable complexe et qui a, pour point de départ, l'équation aux dérivées partielles du potentiel, n'est qu'un \textit{unique} exemple du traitement analogue qu'il avait en vue pour tous les autres problèmes de la Physique qui conduisent à des équations aux dérivées partielles ou, en général, à des équations différentielles. Son but était de rechercher quelles sont les discontinuités compatibles avec des équations différentielles et jusqu'à quel point les solutions peuvent être déterminées par les discontinuités qui se présentent et par les conditions accessoires du problème. L'accomplissement de ce programme, avancé depuis lors de bien des côtés différents et%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0034}{Speech}{XXIX}\WHead{R}{XXIX}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0034}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0034}{XXIX}}%
qui a été essentiellement attaqué avec un succès tout particulier par l'école des géomètres français dans les dernières années, \textit{ne tend à rien moins qu'à établir systématiquement, sur de nouvelles bases, les méthodes d'intégration de la Mécanique et de la Physique mathématique}.

Dans cet ordre d'idées, Riemann lui-même n'a traité en détail qu'un seul problème. Ceci se rapporte au Mémoire \textit{Sur la propagation des ondes aériennes planes à ondulations d'amplitude finie} (1860).

Dans les équations linéaires aux dérivées partielles de la Physique mathématique, on doit distinguer deux types principaux~: le type elliptique et le type hyperbolique, types dont l'équation différentielle du potentiel et l'équation différentielle des cordes vibrantes forment respectivement l'exemple le plus simple. A côté d'eux se présente, comme cas intermédiaire de passage, le type parabolique, auquel appartient, par exemple, l'équation différentielle de la conduction thermique.

De récentes recherches de Picard ont démontré que les méthodes d'intégration de la théorie du potentiel peuvent, en général, avec une modification convenable, s'étendre, aux équations différentielles du type elliptique. Mais qu'arrive-t-il relativement aux autres types? A ce point de vue, ce Mémoire de Riemann est une première contribution très importante. Riemann y fait voir les modifications bien remarquables qui doivent être apportées au problème de contour bien connu de la théorie du potentiel et à sa solution par l'entremise de la fonction de Green, afin que le développement subséquent reste légitime dans le cas des équations différentielles du type hyperbolique. Mais le Mémoire de Riemann est encore particulièrement intéressant à d'autres points de vue.

La réduction du problème, indiqué dans le titre, à une équation différentielle linéaire est déjà un résultat très important. Ensuite, dans tout le Mémoire, se présente une méthode de traitement qui certainement n'étonnera pas les physiciens~: \textit{c'est le traitement graphique du problème}. Je puis faire de ceci l'objet d'une%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0035}{Speech}{XXX}\WHead{L}{XXX}{F. KLEIN.}}%
\Folio{F-0035}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0035}{XXX}}%
remarque toute spéciale. La méthode en question est, de nos jours, très peu prisée des mathématiciens, habitués aux recherches abstraites. Il est alors d'autant plus satisfaisant de voir une autorité mathématique, comme Riemann, en faire usage lorsque l'occasion s'en présente et savoir en tirer les conséquences les plus remarquables.

\bigskip

Il nous reste encore à parler des deux grandes esquisses que présente Riemann en 1854, à l'âge de 28 ans, lors de son «~Habilitation~»~: le Mémoire \textit{Sur les hypothèses qui servent de fondement à la Géométrie,} et l'écrit: \textit{Sur la possibilité de représenter une fonction par une série trigonométrique}. Il est extraordinaire que le public mathématique général ait apprécié si différemment ces deux travaux. Les \textit{hypothèses qui servent de fondement à la Géométrie} ont depuis longtemps reçu l'accueil que méritait cette œuvre, et cela surtout depuis que Helmholtz y porta son attention comme nombre d'entre vous le savent; mais l'étude relative aux séries trigonométriques n'a été connue pendant bien longtemps que dans un cercle restreint de mathématiciens. N'empêche que les résultats qu'elle renferme ou, je dirais plutôt, les considérations auxquelles cette étude a donné lieu, et celles qui s'y rattachent, sont de l'intérêt le plus élevé au point de vue philosophique des théories de la Science.

\bigskip

Pour ce qui est des \textit{hypothèses de la Géométrie,} je n'ai pas l'intention de m'étendre sur la portée philosophique de la question, car je n'ai rien de nouveau à en dire aujourd'hui. Dans cette discussion, il s'agit, pour les mathématiciens, moins de l'origine des axiomes géométriques que de leur corrélation logique. La question la plus célèbre est celle qui a trait à l'axiome des parallèles.

Les recherches de Gauss, Lobatscheffsky et Bolyai (pour citer seulement les noms les plus célèbres) ont, comme on sait, démontré que l'axiome des parallèles n'est nullement une conséquence des axiomes restants et que, si l'on fait abstraction de cet%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0036}{Speech}{XXXI}\WHead{R}{XXXI}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0036}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0036}{XXXI}}%
axiome, on peut construire une Géométrie générale parfaitement logique qui renferme la Géométrie habituelle comme cas particulier.

Riemann a donné à ces importantes recherches une tournure nouvelle et spécifique, par son exposition des principes de la Géométrie \textit{analytique}.

L'espace se présente alors à lui comme un cas particulier d'une variété triplement étendue où le carré de l'élément d'arc est exprimé par une forme quadratique des différentielles des coordonnées. Je ne parlerai pas davantage des résultats géométriques spéciaux qu'il obtient ainsi, ni encore moins des développements subséquents qui ont été faits dans ces théories. L'essentiel à remarquer en cette connexion, c'est que Riemann est encore ici resté fidèle à son idée fondamentale~: \textit{Saisir les propriétés des choses, d'après leur mode d'existence dans l'infiniment petit.} Il a ainsi ouvert ici le chemin à un nouveau Chapitre du Calcul différentiel~: \textit{l'étude des expressions différentielles quadratiques à nombre de variables quelconque;} et, conjointement à ceci, à \textit{l'étude des invariants que possèdent ces expressions différentielles} pour des transformations quelconques des variables. Pour compléter les précédentes considérations de cette allocution, je vais ici tenter un instant d'exposer le côté abstrait de ces questions.

Certainement il n'est pas indifférent, dans la recherche et la découverte des lois mathématiques, d'attribuer ou non aux symboles avec lesquels on opère une signification déterminée~; en effet, la présentation concrète nous fournit la liaison des idées qui doit nous conduire en avant. A l'appui de ce dire, je n'aurais qu'à répéter ce que j'ai déjà dit sur le rapport intime de la Mathématique de Riemann et de la Physique mathématique. Mais, indépendamment de ceci, les résultats qui dérivent des recherches des Mathématiques pures sont bien au-dessus de tout ce genre de particularisations. C'est un \textit{schéma} général logique, système dont le contenu particulier n'est pas\Sic{168} indifférent, ce contenu pouvant être choisi de manières diverses. A ce point de vue, il n'y a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0037}{Speech}{XXXII}\WHead{L}{XXXII}{F. KLEIN.}}%
\Folio{F-0037}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0037}{XXXII}}%
donc rien d'étonnant à ce fait que plus tard (1864) Riemann, dans son Mémoire en réponse à une question mise au concours par l'Académie des Sciences de Paris, ait fait une application des principes du Mémoire sur les hypothèses de la Géométrie aux équations différentielles d'un problème relatif à la conduction thermique, problème, par conséquent, qui certes n'a rien à faire avec les hypothèses de la Géométrie. Et c'est dans le même sens que se rattachent au même sujet les recherches actuelles sur l'équivalence et la classification des questions les plus générales de la Mécanique. En effet, on peut, d'après Lagrange et Jacobi, représenter les équations différentielles de la Mécanique en les faisant dépendre d'une unique forme quadratique des différentielles des coordonnées.

\bigskip

J'arrive enfin au travail \textit{sur les séries trigonométriques,} que j'ai intentionnellement réservé pour la fin, car ce Mémoire permet de faire ressortir un dernier caractère essentiel du portrait de Riemann. Dans mes rapides exposés précédents, j'ai pu toujours m'appuyer sur les présentations connues de la Physique ou de la Géométrie. Mais le génie profond et pénétrant de Riemann ne s'est pas contenté de faire l'emploi de l'intuition géométrique et physique. Il est allé plus loin et a abordé la critique de la Science même et des questions relatives à la nécessité des relations mathématiques dérivant des intuitions précitées.

Il s'agit, en un mot, des \textit{Principes de l'Analyse infinitésimale}. Dans les travaux déjà analysés, Riemann n'a abordé qu'en passant, ou d'une façon détournée, les questions dont il s'agit maintenant. Il en est tout autrement dans ce travail sur les séries trigonométriques. Il ne traite malheureusement que quelques problèmes qui peuvent se résumer ainsi~: une fonction peut-elle être discontinue en chaque point, et, pour des fonctions d'une nature si générale, y a-t-il des circonstances où l'on puisse encore parler d'une intégration~? Mais Riemann traite ce problème d'une façon tellement supérieure que les recherches des autres savants sur les principes mêmes de l'Analyse en ont reçu une impulsion%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0038}{Speech}{XXXIII}\WHead{R}{XXXIII}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0038}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0038}{XXXIII}}%
extraordinaire. La tradition nous apprend que plus tard Riemann lui-même indiquait à ses élèves le point suivant qui s'y trouve comme étant le résultat le plus merveilleux de la critique moderne : l'existence de fonctions continues qui ne sont, en aucun point, susceptibles de différentiation. Certes, plus tard, on en a appris davantage sur ce genre de fonctions \textit{illogiques}, suivant une expression longtemps usitée, par les travaux de Weierstrass, qui a contribué le plus à cette \textit{Théorie des fonctions réelles de variables réelles,} comme l'on nomme ce domaine entier, développé principalement par lui sous la forme rigoureuse actuelle.

Pour moi, les développements de Riemann sur les séries trigonométriques doivent être regardés, quant aux principes fondamentaux, comme parfaitement d'accord avec les méthodes d'exposition de Weierstrass, qui, dans cette question, bannit complètement l'intuition géométrique et n'opère exclusivement que sur des définitions arithmétiques. Mais je ne puis m'imaginer que Riemann, dans son for intérieur, ait jamais pu regarder l'intuition géométrique, ainsi que le font certains représentants zélés des Mathématiques hypermodernes, comme quelque chose de contraire à l'esprit mathématique et devant conduire nécessairement à des conclusions erronées. Il a dû, au contraire, penser que, dans les difficultés qui se présentent ici, il est possible de trouver un terrain de conciliation.

Nous sommes précisément amenés ainsi à effleurer une question qui peut être d'importance capitale pour le développement de la Science pure actuelle.

Dès le début de leurs études, ceux qui cultivent notre Science apprennent chaque jour davantage à connaître les relations compliquées et délicates dont l'Analyse moderne a révélé la possibilité. Ceci est certainement une bonne chose, mais qui a pour conséquence possible et digne de réflexion que les jeunes mathématiciens n'aient trop de tendance à craindre de formuler des théorèmes déterminés et manquent de cette fraîcheur dans les idées sans laquelle, même en la Science, on ne peut contribuer au%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0039}{Speech}{XXXIV}\WHead{L}{XXXIV}{F. KLEIN.}}%
\Folio{F-0039}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0039}{XXXIV}}%
progrès. Et, d'autre part, le plus grand nombre de ceux qui s'occupent d'applications croit pouvoir se soustraire à la considération de toutes les difficiles recherches que nous venons d'indiquer. Ils se séparent ainsi de la Science rigoureuse et tendent à développer, pour leur usage personnel, une espèce de mathématique particulière qui, comme un rejeton, sort de terre et grandit en enlevant la force au vieil arbre.

Il faut unir toutes nos forces pour triompher de ce danger de scission. Qu'il me soit permis de préciser, à l'aide de deux articles de foi, la position que je prends à cet égard.

Je crois d'abord que les imperfections, que l'on reproche du côté mathématique à l'intuition géométrique, ne sont que temporaires, et que l'on peut développer l'intuition de telle sorte qu'à son aide on arrive à saisir les considérations abstraites des analystes, au moins \textit{dans leur tendance}.

Je crois ensuite qu'au moyen d'un tel développement de l'intuition exercée, la possibilité d'appliquer notre Science aux circonstances du monde extérieur ne changera jamais profondément, pourvu qu'on soit toujours bien résolu à considérer ces applications, en général, comme une sorte d'\textit{interpolation} représentant les relations avec une exactitude qui suffit au but pratique envisagé, mais ne jouissant que d'une exactitude limitée.

\bigskip

Je termine par ces remarques l'adresse que vous avez bien voulu écouter si patiemment. Vous avez pu reconnaître que, dans les Sciences mathématiques, il n'y a pas un instant d'arrêt, et que l'activité y est aussi incessante que dans les Sciences naturelles. Et ceci est une loi générale. Nombreux, certes, sont les travailleurs au développement de la Science, mais c'est à un bien petit nombre d'éminents chercheurs qu'elle doit ses impulsions nouvelles et fécondes. La période d'activité et d'influence de ces grands hommes n'est pas limitée aux seuls instants de leur court passage sur la terre; leur travail continue, car chaque jour on saisit davantage leurs profondes pensées. Indubitablement il en est ainsi de Riemann.%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0040}{Speech}{XXXV}\WHead{R}{XXXV}{RIEMANN ET SON INFLUENCE SUR LES MATHÉMATIQUES MODERNES.}}%
\Folio{F-0040}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0040}{XXXV}}%
Puissé-je avoir réussi aujourd'hui à vous faire regarder cette allocution, non comme le tableau d'une époque déjà écoulée, inspiré par un sentiment de pieuse admiration pour le maître, mais bien plutôt comme un rapport sur les questions vitales qui déterminent le caractère de la Science mathématique moderne.

\bigskip

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(72,6)(-36,-3)
\put(-36,0){\line(1,0){72}}
\polygon*(-32,0)(-20,1.3)(-10,0)(-20,-1.3)
\put(-6,0){\circle*{4.5}}
\put(0,0){\circle*{4.5}}
\put(6,0){\circle*{4.5}}
\polygon*(10,0)(20,1.3)(32,0)(20,-1.3)
\end{picture}
\end{center}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-orig-F-0166,level=1]{VI. Theory of Abelian functions, extract on pp. 125--128}%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0166}{VI}{125}\WHead{R}{125}{THÉORIE DES FONCTIONS ABÉLIENNES.}}%
\Folio{F-0166}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0166}{125}}%
Désignons donc l'expression, par laquelle \(s'\) doit être représentée, par \(\dfrac{\psi(\overset{\nu}{s}, \overset{\mu}{z})}{\chi(\overset{\nu}{s}, \overset{\mu}{z})}\), et soient en outre \(\nu \geqq n - 1\), \(\mu \geqq m - 1\). Lorsque deux branches de la fonction \(s\) deviennent égales sans se prolonger l'une dans l'autre, et lorsque l'on a, par conséquent, en deux points distincts de la surface T, \(z = \gamma\), \(s = \delta\)\Sic{169}, \(s'\), en général, prendra des valeurs différentes en ces deux points; pour que l'on ait partout \(\psi - s'\chi = 0\), on doit donc avoir, pour deux valeurs différentes de \(s'\),
\[
\psi(\gamma, \delta) - s'\chi(\gamma, \delta) = 0,
\]
\noindent et, par suite,
\[
\chi(\gamma, \delta) = 0 \qquad \text{et} \qquad \psi(\gamma, \delta) = 0.
\]

Par conséquent, les fonctions \(\chi\) et \(\psi\) s'évanouissent pour les \(r\) couples de valeurs \((s = \gamma_{\rho},\ z = \delta_{\rho})\) [p.~120] \WMark{(\textsuperscript{1})}\PrintNote{F-0166-1}{125}{\WMark{(\textsuperscript{1})}\, Ici, comme il a été indiqué précédemment, l'on ne s'occupe que du cas où les points de ramification de la fonction \(s\) coïncident seulement par paires en se détruisant. En général, les fonctions \(\chi\) et \(\psi\), en un point de T, où coïncident, conformément au \S~6, des points de ramification qui se détruisent lorsque T tourne \(\rho\) fois autour de ce point, doivent devenir infiniment petites comme l'est \(\mathrm{F}'(s)\,dz^{\frac{1}{\rho}-1}\), afin que les premiers termes du développement suivant les puissances entières de \((\Delta z)^{\frac{1}{\rho}}\) de la fonction à représenter puissent prendre des valeurs quelconques. --- (\textsc{Riemann}.)}.

La fonction \(\chi\) s'évanouit, pour une valeur de \(z\), pour laquelle la fonction uniforme de \(z\) et finie pour \(z\) fini,
\[
\mathrm{K}(z) = a_0^{\nu}\,\chi(s_1)\,\chi(s_2)\Wdots{3}\chi(s_n),
\]
\noindent est égale à zéro; cette fonction, pour \(z\) infini, devient infinie d'ordre \(m\nu + n\mu\); c'est, par conséquent, une fonction entière de degré \(m\nu + n\mu\).

Puisque, pour les couples de valeurs \((\gamma, \delta)\), deux facteurs du produit \(\prod\limits_{i}\chi(s_i)\) deviennent infiniment petits du premier ordre, et que, par conséquent, \(\mathrm{K}(z)\) devient infiniment petit du second ordre, alors \(\chi\) sera en outre infiniment petit du premier ordre pour
\[
i = m\nu + n\mu - 2r
\]
\noindent couples de valeurs de \(s\) et \(z\), c'est-à-dire de points sur T.%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0167}{VI}{126}\WHead{L}{126}{PREMIÈRE PARTIE. --- MÉMOIRES PUBLIÉS PAR RIEMANN.}}%
\Folio{F-0167}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0167}{126}}%
Si \(\nu > n - 1\), \(\mu > m - 1\), alors la valeur de la fonction \(\chi\) reste inaltérée lorsque l'on remplace
\[
\chi(\overset{\nu}{s}, \overset{\mu}{z})
\]
\noindent par
\[
\chi(\overset{\nu}{s}, \overset{\mu}{z}) + \rho(\overset{\nu-n}{s},\ \overset{\mu-m}{z})\,\mathrm{F}(\overset{n}{s}, \overset{m}{z}),
\]
\noindent où \(\rho\) est quelconque; par conséquent, parmi les coefficients de cette expression, il y en a
\[
(\nu - n + 1)(\mu - m + 1)
\]
\noindent qui peuvent être pris arbitrairement. Maintenant, si parmi les
\[
(\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1)
\]
\noindent qui restent, on en détermine \(r\) comme fonctions linéaires des autres, en sorte que \(\chi\) s'évanouit pour les \(r\) couples de valeurs \((\gamma, \delta)\), alors la fonction \(\chi\) renferme encore
\[
\begin{aligned}
\varepsilon &= (\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1) - r\\
&= n\mu + m\nu - (n - 1)(m - 1) - r + 1
\end{aligned}
\]
\noindent constantes arbitraires. On a, par conséquent,
\[
i - \varepsilon = (n - 1)(m - 1) - r - 1 = p - 1.
\]

Maintenant, si l'on choisit \(\mu\) et \(\nu\) tels que l'on ait \(\varepsilon > m'\), l'on peut déterminer \(\chi\) de telle sorte que, pour \(m'\) couples de valeurs quelconques donnés, cette fonction devienne infiniment petite du premier ordre, et alors, lorsque \(m' > p\), l'on peut disposer de \(\psi\), de façon que \(\frac{\psi}{\chi}\) reste finie pour toutes les autres valeurs restantes.

En effet, \(\psi\) est également une fonction linéaire homogène de \(\varepsilon\) constantes arbitraires, et, par conséquent, on peut, lorsque \(\varepsilon - i + m' > 1\), déterminer \(i - m'\) d'entre elles comme fonctions linéaires de celles qui restent, en sorte que \(\psi\) s'évanouit également pour les \(i - m'\) couples de valeurs de \(s\) et \(z\) pour lesquels \(\chi\) est encore infiniment petit du premier ordre. La fonction \(\psi\) renferme donc
\[
\varepsilon - i + m' = m' - p + 1
\]%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0168}{VI}{127}\WHead{R}{127}{THÉORIE DES FONCTIONS ABÉLIENNES.}}%
\Folio{F-0168}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0168}{127}}%
\noindent constantes arbitraires, et, par conséquent, \(\frac{\psi}{\chi}\) peut représenter toute fonction \(s'\).

\begin{center}
\S\ \textbf{IX}.
\end{center}

Comme les fonctions \(\frac{d\omega}{dz}\) sont des fonctions algébriques de \(z\) ramifiées comme l'est \(s\), elles peuvent, en vertu de la proposition qui vient d'être démontrée, s'exprimer rationnellement en \(s\) et \(z\), et toutes les fonctions \(\omega\) peuvent être représentées comme intégrales de fonctions rationnelles de \(s\) et \(z\).

Si l'on désigne par \(w\) une fonction \(\omega\) qui est partout finie, \(\frac{dw}{dz}\) sera infinie du premier ordre en chaque point de ramification simple de la surface T, puisque \(dw\) et \((dz)^{\frac{1}{2}}\) y sont infiniment petits du premier ordre, mais partout ailleurs elle reste continue, et, pour \(z = \infty\), elle est infiniment petite du second ordre. Réciproquement, l'intégrale d'une fonction qui se comporte ainsi demeure partout finie.

Pour exprimer cette fonction \(\frac{dw}{dz}\) comme quotient de deux fonctions entières de \(s\) et \(z\), l'on doit (d'après le \S~VII), prendre pour dénominateur une fonction qui s'évanouit en les points de ramifications et pour les \(r\) couples de valeurs \((\gamma, \delta)\). On remplira cette condition de la manière la plus simple en prenant une fonction qui s'annule pour ces seules valeurs et
\[
\frac{\partial \mathrm{F}}{\partial s} = a_0 n s^{n-1} + a_1(n - 1) s^{n-2} + \Wdots{3} + a_{n-1}
\]
\noindent est une telle fonction.

Cette fonction, pour \(s\) infini, devient infinie d'ordre \((n - 2)\) (puisque \(a_0\) est alors infiniment petit du premier ordre), et, pour \(z\) infini, elle devient infinie d'ordre \(m\).

De plus, \(\frac{dw}{dz}\) devant, hormis en les points de ramification, rester fini, et, pour \(z\) infini, être infiniment petit du second ordre, le numérateur doit être, par conséquent, une fonction entière \(\mathrm{F}(\overset{n-2}{s},\ \overset{m-2}{z})\), qui s'évanouit pour les \(r\) couples de valeurs \((\gamma, \delta)\) (p.~121).%
\par\endgroup%
\begingroup%
\selectlanguage{french}%
\PrintInfo{\WPage{F}{0169}{VI}{128}\WHead{L}{128}{PREMIÈRE PARTIE. --- MÉMOIRES PUBLIÉS PAR RIEMANN.}}%
\Folio{F-0169}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0169}{128}}%
On a donc
\[
w = \int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,dz}{\dfrac{\partial \mathrm{F}}{\partial s}} = -\int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,ds}{\dfrac{\partial \mathrm{F}}{\partial z}},
\]
\noindent où \(\varphi = 0\) pour \(s = \gamma_{\rho}\), \(z = \delta_{\rho}\), avec \(\rho = 1,\ 2,\ \Wdots{3},\ r\).

La fonction \(\varphi\) renferme \((n - 1)(m - 1)\) coefficients constants, et lorsque \(r\) d'entre eux sont déterminés comme fonctions linéaires de ceux qui restent de telle sorte que \(\varphi = 0\) pour les \(r\) couples de valeurs \(s = \gamma\), \(z = \delta\), alors il en reste encore \((m - 1)(n - 1) - r\), c'est-à-dire \(p\), qui sont arbitraires et \(\varphi\) prend ainsi la forme
\[
\alpha_1\varphi_1 + \alpha_2\varphi_2 + \Wdots{3} + \alpha_p\varphi_p,
\]
\noindent où les \(\varphi_1\), \(\varphi_2\), \(\Wdots{3}\), \(\varphi_p\) sont des fonctions \(\varphi\) particulières, dont aucune n'est une fonction linéaire de celles qui restent, et où \(\alpha_1\), \(\alpha_2\), \(\Wdots{3}\), \(\alpha_p\) désignent des constantes quelconques.

Comme expression la plus générale de \(w\), on obtient, comme il a été fait précédemment \WMark{(\textsuperscript{1})}\PrintNote{F-0169-1}{128}{\WMark{(\textsuperscript{1})}\, \textit{Voir} le \S~IV. --- (L.~L.)} d'une autre manière,
\[
\alpha_1 w_1 + \alpha_2 w_2 + \Wdots{3} + \alpha_p w_p + \text{const.}
\]

Les fonctions \(\omega\) qui ne restent pas partout finies et, par conséquent, les intégrales de deuxième et de troisième espèces, peuvent s'exprimer, en vertu des mêmes principes, rationnellement en \(s\) et \(z\), mais nous ne nous arrêterons pas sur ce sujet, vu que les règles générales du paragraphe précédent n'ont besoin d'aucun éclaircissement ultérieur, et que, pour la considération de formes déterminées de ces intégrales, la théorie des fonctions \(\vartheta\) nous fournira la première occasion d'y revenir.

\begin{center}
\S\ \textbf{X}.
\end{center}

La fonction \(\varphi\) sera infiniment petite du premier ordre, outre pour les \(r\) couples de valeurs \((\gamma, \delta)\), encore pour
\[
m(n - 2) + n(m - 2) - 2r,
\]%
\par\endgroup%
\ReadEnd

\ReadBegin{20.5}%
\def\ThisPrefix{rie-en-}%
\def\Twin{rie-orig-}%
\def\BookName{RIEMANN}%
\def\LangName{English}%
\def\TwinName{Original}%
\def\FrontKey{rie-title}%
\def\Side{en}\def\Other{orig}\def\SideName{English}\def\OtherName{Original}
\bookmark[dest=rie-en-R-0006,level=0]{English | Works}
\bookmark[dest=rie-en-R-0006,level=1]{Frontispiece and signature}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0006}{Portrait}{-}\WHead{N}{}{}}%
\Folio{R-0006}{Works\enspace / \enspace Frontispiece}{rie-contents}{\PrintNumber{R-0006}{Fig.}}%
\begin{center}
\vspace*{2cm}
\includegraphics[height=17cm]{portrait.png}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-R-0007,level=1]{Title of the second edition}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0007}{Title}{-}\WHead{N}{}{}}%
\Folio{R-0007}{Works\enspace / \enspace Title}{rie-contents}{\PrintNumber{R-0007}{Tit.}}%
\begin{center}\vspace*{15mm}\setlength{\parskip}{13pt}
{\LARGE BERNHARD RIEMANN'S}

{\Large COLLECTED}

{\Huge MATHEMATICAL WORKS}

{\small AND}

{\Large SCIENTIFIC REMAINS.}

\WRule[.13\linewidth]

{\small\textbf{EDITED}}

{\large WITH THE COLLABORATION OF RICHARD DEDEKIND}

{\small\textbf{BY}}

{\Large\textbf{\textls{HEINRICH WEBER.}}}

\WRule[.13\linewidth]

{\large SECOND EDITION}

{\scriptsize\textbf{REVISED BY}}

{\large\textbf{\textls{HEINRICH WEBER.}}}

\WRule[.13\linewidth]

{\small\textbf{WITH A PORTRAIT OF RIEMANN.}}

{\LARGE\textbf{\ooalign{\hfil\raisebox{.75em}{\scalebox{1.9}[.6]{T}}\hfil\cr B\kern-.08em G\cr}}}

{\Large\textls{LEIPZIG,}}

\textbf{\textls{PRINTED AND PUBLISHED BY B. G. TEUBNER.}}

{\large 1892.}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-R-0009,level=1]{Preface to the first edition}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0009}{Pref1}{III}\WHead{N}{}{}}%
\Folio{R-0009}{Works\enspace / \enspace First preface}{rie-contents}{\PrintNumber{R-0009}{III}}%
\begin{center}
{\Large\textbf{Preface to the first edition.}}\par\WRule[.08\linewidth]
\end{center}

The work that now comes before the public brings a long-planned undertaking to completion. Given the importance of \textls{Riemann's} great creations for the development of modern mathematics, most of \textls{Riemann's} papers are among the mathematician's most indispensable resources. A collection of his works should therefore meet a widely shared wish, all the more so since most of them are either unavailable through booksellers or difficult to get. There is also the urgent duty we owe to science not to withhold any longer from the public the investigations and thoughts still hidden in the papers he left in manuscript.

The plan for such a collection had therefore already taken shape among several of \textls{Riemann's} friends in the spring of 1872. \textls{Clebsch} had thrown all his energy into leading the undertaking and had joined forces with \textls{Dedekind}, into whose hands the manuscript papers had passed after the author's death, in keeping with \textls{Riemann's} wishes, and who had already published several papers from them.

The regrettable and unexpected death of \textls{Clebsch} unfortunately brought the undertaking to a halt, and for a long time it lay entirely untouched. When, in November 1874, \textls{Dedekind} asked me on behalf of Mrs. \textls{Riemann} to take charge of the edition, I agreed, though not without serious misgivings. For although I had no real idea at the time how much work it would involve, I knew very well what responsibility I was taking on. The only thing that helped me overcome my misgivings was the thought that, if I refused, the undertaking was in danger of being put off once more for a long time, if not of coming to nothing altogether. And so I decided to do what I could to bring it to a satisfactory conclusion, since \textls{Dedekind} assured me that he would give me all the help he could with the work, a promise he faithfully kept.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0010}{Pref1}{IV}\WHead{L}{IV}{Preface.}}%
\Folio{R-0010}{Works\enspace / \enspace First preface}{rie-contents}{\PrintNumber{R-0010}{IV}}%
The papers already published, either by \textls{Riemann} himself or after his death, were checked, supplemented here and there with an addition found in the papers he left, and corrected in a few minor details, but otherwise included unchanged. Only the paper on surfaces of least area underwent some more substantial changes as a result of a revision that K. \textls{Hattendorff} carried out at my request.

Some of the drafts among the papers he left were found almost ready for print, but others were so fragmentary that it was very difficult to piece them together and set them out. Little could be used for print from the great mass of papers that contained only formulas without text. Among the first group, particular mention should go to the work on the residual charge in the Leyden jar, which \textls{Riemann} had already prepared for publication following his communication at the Göttingen meeting of natural scientists, and to the answer, written in Latin, to a prize question of the Paris Academy on isothermal curves. The latter is of particular interest because it sets out the main lines of \textls{Riemann's} investigations into the general properties of multiply extended manifolds and puts them to a striking use. The exposition in this paper is extremely concise, and the paths by which the final results were reached are indicated only in broad outline. \textls{Riemann} had intended to give a second, fuller account of the subject, but his health prevented him from doing so. That I am able to print this fine investigation in the last version prepared by \textls{Riemann} himself I owe to the kindness of the permanent secretary of the Paris Academy, Mr. \textls{Dumas}. In response to a request addressed to him by Mr. \textls{Wöhler} on behalf of the Göttingen Society of Sciences, he placed the original manuscript at my disposal with a readiness for which I am most grateful.

The first part of \textls{Riemann's} investigations on linear differential equations with algebraic coefficients survives in \textls{Riemann's} own hand, nearly ready for print, and was presumably intended for the publication announced in the paper on \textls{Abelian} functions but never carried out. A second part, containing the true generalization of the theory of hypergeometric series, was found only in a first draft, but in such a state that the train of thought could be reconstructed in full.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0011}{Pref1}{V}\WHead{R}{V}{Preface.}}%
\Folio{R-0011}{Works\enspace / \enspace First preface}{rie-contents}{\PrintNumber{R-0011}{V}}%
I should also mention here the beginning, written in Italian, of an investigation into the representability of the quotient of two hypergeometric series by a continued fraction. H. A. \textls{Schwarz} in Göttingen undertook to edit it, and I wish to thank him here for this and for his advice on a number of other points.

Although \textls{Riemann's} lectures were to be excluded from this collection under the original plan, I have nevertheless decided to include two shorter, self-contained investigations \textls{on the convergence of the} \(p\)\textls{-fold infinite theta series and on Abelian functions for the case} \(p = 3\), which could be prepared on the basis of a lecture notebook kept by G. \textls{Roch}. I did so partly because the subjects are of such great interest and partly because, for the time being, there seems to be no prospect of publishing these lectures as a whole.

I should also mention here the fragments on natural philosophy that form the appendix. They can give at least a rough idea of the content of the speculations to which \textls{Riemann} devoted much of his intellectual effort and which stayed with him for many years of his life. Despite their gaps and their incompleteness, these fragments may well attract attention in wider circles too, even if they contain little more than the beginnings and the broadest outlines of a distinctive and profound view of the world.

Finally, a welcome addition for \textls{Riemann's} friends and admirers will be the biographical sketch that \textls{Dedekind} wrote at my request, drawing on letters and other communications from \textls{Riemann's} family, with the help of his own recollections.

As for the arrangement of the material, strict chronological order has been kept in the first two sections. In the third section, which contains the papers he left, it was not possible to follow this order quite consistently, partly because the date of composition could not always be established precisely, and partly because the more fully worked-out investigations were to come before the fragmentary material.

\textls{Königsberg}, March 1876.

\begin{flushright}
\textbf{H. Weber.}\hspace*{2em}
\end{flushright}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0012,level=1]{Preface to the second edition}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0012}{Pref2}{VI}\WHead{N}{}{}}%
\Folio{R-0012}{Works\enspace / \enspace Second preface}{rie-contents}{\PrintNumber{R-0012}{VI}}%
\begin{center}
\Large Preface to the second edition.
\end{center}
\WRule[.07\linewidth]

Sixteen years have passed since the first edition of \textls{Riemann's} collected works appeared. The course mathematics has taken in that time shows clear traces of \textls{Riemann's} influence in many places. We need only recall the further development of the theory of \textls{Abelian} functions and of linear differential equations, the theory of multiply extended manifolds, and non-Euclidean geometry, all of which, with everything connected with them, now stand at the forefront of scientific interest. Not only \textls{Riemann's} completed papers but also a number of the suggestions and fragments found among the papers he left and included in the collected works have prompted further investigations.

The form and manner of publication of the collected works have met with the approval of mathematicians. The misgivings and objections that have appeared here and there in the literature concern chiefly the notes added by the editors. They have been taken into account as far as possible in the new edition, and a somewhat fuller exposition should settle them.

The papers he left in manuscript were gone through several times over the years, especially in preparing the new edition. The yield was not very large, but it did supply a good number of valuable additions that could be included in the notes. New here are the short fragment XXV on the motion of heat in the ellipsoid and an addition to No. XXX (now XXXI), on the quadratic relations that hold among the functions \(\varphi\) of the theory of \textls{Abelian} functions. An addition was made to the title of fragment XXV (now XXVI) to bring out its great general significance more clearly.

The notes have been carefully revised and expanded, which we hope will make them more useful. The explanations%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0013}{Pref2}{VII}\WHead{R}{VII}{Preface.}}%
\Folio{R-0013}{Works\enspace / \enspace Second preface}{rie-contents}{\PrintNumber{R-0013}{VII}}%
by \textls{Dedekind} of the fragment on the limiting cases of the elliptic modular functions have been completely rewritten and in this form make \textls{Riemann's} formulas still more accessible.

The explanations of No. XXII, “Commentatio mathematica etc.”, have also been made somewhat fuller, since the exposition in the first edition did not seem to help the reader enough. The editor has not, on the other hand, undertaken to pursue the application to the Paris Academy's prize problem any further, nor has he learned of any attempt to carry the question further, so the problem still cannot be considered completely solved. Perhaps these lines will encourage younger colleagues who are not afraid of laborious calculations to take up the problem afresh. It is of great scientific value, not only in itself but especially because of the profound and distinctive means \textls{Riemann} devised to solve it.

\textls{Marburg}, July 1892.

\noindent\hfill\textbf{H. Weber.}\qquad\qquad%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-R-0014,level=1]{Contents of the German volume}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0014}{TOC}{VIII}\WHead{N}{}{}}%
\Folio{R-0014}{Works\enspace / \enspace Contents}{rie-contents}{\PrintNumber{R-0014}{VIII}}%
{\centering\LARGE Contents.\par}

\WRule[.06\linewidth]

{\centering\RJump{R-0017}{\textbf{First Division.}}\par}

{\centering\RJump{R-0017}{ Papers published by Riemann himself.}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\multicolumn{2}{@{}r@{}}{\footnotesize Page}\\
\hangindent=2.7em\hangafter=1\RJump{R-0019}{\makebox[2.2em][r]{I.}\enspace Foundations for a general theory of functions of a complex variable. (Inaugural dissertation, Göttingen 1851.)}\dotfill & \RNum{R-0019}{3}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0062}{Notes to the preceding paper}\dotfill & \RNum{R-0062}{46}\\
\hangindent=2.7em\hangafter=1\RJump{R-0065}{\makebox[2.2em][r]{II.}\enspace On the laws of the distribution of electrostatic charge in ponderable bodies when these are considered to resist the presence of electrostatic charge with a finite force rather than to be perfect conductors or non-conductors}\dotfill & \RNum{R-0065}{49}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0065}{(Official report on the 31st meeting of German natural scientists and physicians at Göttingen in September 1854. Lecture delivered on September 21, 1854.)} & \\
\hangindent=2.7em\hangafter=1\RJump{R-0071}{\makebox[2.2em][r]{III.}\enspace On the theory of Nobili's colored rings}\dotfill & \RNum{R-0071}{55}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0071}{(From Poggendorff's Annalen der Physik und Chemie, vol.\ 95. March 28, 1855.)} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0079}{Notes to the preceding paper}\dotfill & \RNum{R-0079}{63}\\
\hangindent=2.7em\hangafter=1\RJump{R-0083}{\makebox[2.2em][r]{IV.}\enspace Contributions to the theory of functions representable by the Gaussian \mbox{series \(F(\alpha, \beta, \gamma, x)\)}}\dotfill & \RNum{R-0083}{67}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0083}{(From the seventh volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1857.)} & \\
\hangindent=2.7em\hangafter=1\RJump{R-0100}{\makebox[2.2em][r]{V.}\enspace Author's notice of the preceding paper}\dotfill & \RNum{R-0100}{84}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0100}{(Göttinger Nachrichten 1857. No.\ 1.)} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0102}{Notes to paper IV.}\dotfill & \RNum{R-0102}{86}\\
\hangindent=2.7em\hangafter=1\RJump{R-0104}{\makebox[2.2em][r]{VI.}\enspace Theory of Abelian functions.} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0104}{(From Borchardt's Journal für reine und angewandte Mathematik, vol.\ 54. 1857.)} & \\
\hangindent=5.2em\hangafter=1\RJump{hist-2425}{\hspace*{3.8em}\makebox[.9em][l]{1.}\enspace General assumptions and aids for the investigation of functions of unrestricted variables}\dotfill & \RNum{hist-2425}{88}\\
\hangindent=5.2em\hangafter=1\RJump{hist-2473}{\hspace*{3.8em}\makebox[.9em][l]{2.}\enspace Theorems from analysis situs for the theory of integrals of exact two-term differentials}\dotfill & \RNum{hist-2473}{91}\\
\hangindent=5.2em\hangafter=1\RJump{hist-2681}{\hspace*{3.8em}\makebox[.9em][l]{3.}\enspace Determination of a function of a complex variable by boundary conditions and conditions of discontinuity}\dotfill & \RNum{hist-2681}{96}\\
\hangindent=5.2em\hangafter=1\RJump{hist-2778}{\hspace*{3.8em}\makebox[.9em][l]{4.}\enspace Theory of Abelian functions}\dotfill & \RNum{hist-2778}{100}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0159}{Notes to the preceding paper}\dotfill & \RNum{R-0159}{143}\\
\hangindent=2.7em\hangafter=1\RJump{R-0161}{\makebox[2.2em][r]{VII.}\enspace On the number of prime numbers less than a given magnitude}\dotfill & \RNum{R-0161}{145}\\
\hangindent=3.8em\hangafter=0 \RJump{R-0161}{(Monatsberichte der Berliner Akademie, November 1859.)} & \\
\hangindent=3.8em\hangafter=0 \RJump{R-0170}{Notes to the preceding paper}\dotfill & \RNum{R-0170}{154}
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0015}{TOC}{IX}\WHead{R}{IX}{Contents.}}%
\Folio{R-0015}{Works\enspace / \enspace Contents}{rie-contents}{\PrintNumber{R-0015}{IX}}%
\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\multicolumn{2}{@{}r@{}}{\footnotesize Page}\\
\hangindent=3.4em\hangafter=1\RJump{R-0172}{\makebox[2.9em][r]{VIII.}\enspace On the propagation of plane air waves of finite amplitude}\dotfill & \RNum{R-0173}{157}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0172}{(From the eighth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1860.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0192}{\makebox[2.9em][r]{IX.}\enspace Author's notice of the preceding paper}\dotfill & \RNum{R-0192}{176}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0192}{(Göttinger Nachrichten, 1859. No.\ 19.)} & \\
\hangindent=4.5em\hangafter=0 \RJump{R-0195}{Notes to paper VIII.}\dotfill & \RNum{R-0195}{179}\\
\hangindent=3.4em\hangafter=1\RJump{R-0198}{\makebox[2.9em][r]{X.}\enspace A contribution to the investigations on the motion of a homogeneous fluid ellipsoid}\dotfill & \RNum{R-0198}{182}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0198}{(From the ninth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen, 1861.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0228}{\makebox[2.9em][r]{XI.}\enspace On the vanishing of the theta functions}\dotfill & \RNum{R-0228}{212}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0228}{(From Borchardt's Journal für reine und angewandte Mathematik, vol.\ 65. 1865.)} &
\end{tabular}

{\centering\RJump{R-0241}{\textbf{Second Division.}}\par}

{\centering\RJump{R-0241}{ Papers already published after Riemann's death.}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\hangindent=3.4em\hangafter=1\RJump{R-0243}{\makebox[2.9em][r]{XII.}\enspace On the representability of a function by a trigonometric series}\dotfill & \RNum{R-0243}{227}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0243}{(Habilitation thesis, 1854, from the thirteenth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)} & \\
\hangindent=4.5em\hangafter=0 \RJump{R-0282}{Notes to the preceding paper}\dotfill & \RNum{R-0282}{266}\\
\hangindent=3.4em\hangafter=1\RJump{R-0288}{\makebox[2.9em][r]{XIII.}\enspace On the hypotheses which lie at the foundations of geometry}\dotfill & \RNum{R-0288}{272}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0288}{(Habilitation thesis, 1854, from the thirteenth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0304}{\makebox[2.9em][r]{XIV.}\enspace A contribution to electrodynamics. (1858.)}\dotfill & \RNum{R-0304}{288}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0304}{(From Poggendorff's Annalen der Physik und Chemie. Vol.\ CXXXI.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0310}{\makebox[2.9em][r]{XV.}\enspace Proof of the theorem that a single-valued function of \(n\) variables with more than \(2n\) periods is impossible}\dotfill & \RNum{R-0310}{294}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0310}{(Extract from a letter from Riemann to Mr. Weierstrass, October 26, 1859. From Borchardt's Journal für reine und angewandte Mathematik, vol.\ 71.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0314}{\makebox[2.9em][r]{XVI.}\enspace Extract from a letter written in Italian on January 21, 1864, to Professor Enrico Betti}\dotfill & \RNum{R-0314}{298}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0314}{(Annali di Matematica, Ser.\ 1.\ T.\ VII.)} & \\
\hangindent=3.4em\hangafter=1\RJump{R-0317}{\makebox[2.9em][r]{XVII.}\enspace On the surface of least area with a given boundary}\dotfill & \RNum{R-0317}{301}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0317}{(From the thirteenth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)} & \\
\hangindent=4.5em\hangafter=0 \RJump{R-0350}{Notes to the preceding paper}\dotfill & \RNum{R-0350}{334}\\
\hangindent=3.4em\hangafter=1\RJump{R-0354}{\makebox[2.9em][r]{XVIII.}\enspace Mechanics of the ear}\dotfill & \RNum{R-0354}{338}\\
\hangindent=4.5em\hangafter=0 \RJump{R-0354}{(From Henle and Pfeuffer's Zeitschrift für rationelle Medicin, third series. Vol.\ 29.)} &
\end{tabular}

{\centering\RJump{R-0367}{\textbf{Third Division.}}\par}

{\centering\RJump{R-0367}{\textls{Posthumous papers.}}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\hangindent=3.4em\hangafter=1\RJump{R-0369}{\makebox[2.9em][r]{XIX.}\enspace Attempt at a general conception of integration and differentiation. (1847.)}\dotfill & \RNum{R-0369}{353}
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0016}{TOC}{X}\WHead{L}{X}{Contents.}}%
\Folio{R-0016}{Works\enspace / \enspace Contents}{rie-contents}{\PrintNumber{R-0016}{X}}%
\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\multicolumn{2}{@{}r@{}}{\footnotesize Page}\\
\hangindent=4.4em\hangafter=1\RJump{R-0383}{\makebox[3.9em][r]{XX.}\enspace New theory of the residual charge in electrical condensers. (1854.)}\dotfill & \RNum{R-0383}{367}\\
\hangindent=4.4em\hangafter=1\RJump{R-0395}{\makebox[3.9em][r]{XXI.}\enspace Two general theorems on linear differential equations with algebraic coefficients. (Feb.\ 20, 1857.)}\dotfill & \RNum{R-0395}{379}\\
\hangindent=4.4em\hangafter=1\RJump{R-0407}{\makebox[3.9em][r]{XXII.}\enspace Mathematical treatise attempting to answer the question proposed by the illustrious Academy of Paris:} & \\
\hangindent=5.5em\hangafter=0 \RJump{R-0407}{“To find what the state of heat of an unbounded homogeneous solid must be for a system of curves that are isothermal at a given instant to remain isothermal after any length of time, so that the temperature of a point can be expressed as a function of the time and of two other independent variables.” (1861.)}\dotfill & \RNum{R-0407}{391}\\
\hangindent=4.4em\hangafter=0 \RJump{R-0421}{Notes to the preceding paper}\dotfill & \RNum{R-0421}{405}\\
\hangindent=4.4em\hangafter=1\RJump{R-0440}{\makebox[3.9em][r]{XXIII.}\enspace On the expansion of the quotient of two hypergeometric series into an infinite continued fraction. (1863.)}\dotfill & \RNum{R-0440}{424}\\
\hangindent=4.4em\hangafter=1\RJump{R-0447}{\makebox[3.9em][r]{XXIV.}\enspace On the potential of a ring}\dotfill & \RNum{R-0447}{431}\\
\hangindent=4.4em\hangafter=1\RJump{R-0453}{\makebox[3.9em][r]{XXV.}\enspace Propagation of heat in the ellipsoid}\dotfill & \RNum{R-0453}{437}\\
\hangindent=4.4em\hangafter=1\RJump{R-0456}{\makebox[3.9em][r]{XXVI.}\enspace Equilibrium of electricity on cylinders with circular cross-section and parallel axes. Conformal mapping of figures bounded by circles}\dotfill & \RNum{R-0456}{440}\\
\hangindent=4.4em\hangafter=1\RJump{R-0461}{\makebox[3.9em][r]{XXVII.}\enspace Examples of surfaces of least area with a given boundary}\dotfill & \RNum{R-0461}{445}\\
\hangindent=4.4em\hangafter=1\RJump{R-0471}{\makebox[3.9em][r]{XXVIII.}\enspace Fragments on the limiting cases of the elliptic modular functions. (1852.)} & \RNum{R-0471}{455}\\
\hangindent=4.4em\hangafter=0 \RJump{R-0482}{Explanations of the preceding fragments, by R. Dedekind}\dotfill & \RNum{R-0482}{466}\\
\hangindent=4.4em\hangafter=1\RJump{R-0495}{\makebox[3.9em][r]{XXIX.}\enspace Fragment on analysis situs}\dotfill & \RNum{R-0495}{479}\\
\hangindent=4.4em\hangafter=1\RJump{R-0499}{\makebox[3.9em][r]{XXX.}\enspace Convergence of the \(p\)-fold infinite theta series}\dotfill & \RNum{R-0499}{483}\\
\hangindent=4.4em\hangafter=1\RJump{R-0503}{\makebox[3.9em][r]{XXXI.}\enspace On the theory of Abelian functions}\dotfill & \RNum{R-0503}{487}
\end{tabular}

{\centering\RJump{R-0521}{\textbf{Appendix.}}\par}

{\centering\RJump{R-0523}{\textls{Fragments of philosophical content.}}\par}

\noindent\begin{tabular}{@{}b{.92\linewidth}@{\hspace{.4em}}r@{}}
\hangindent=4.4em\hangafter=1\RJump{R-0525}{\makebox[3.9em][r]{I.}\enspace On psychology and metaphysics}\dotfill & \RNum{R-0525}{509}\\
\hangindent=4.4em\hangafter=1\RJump{R-0537}{\makebox[3.9em][r]{II.}\enspace On the theory of knowledge}\dotfill & \RNum{R-0537}{521}\\
\hangindent=4.4em\hangafter=1\RJump{R-0542}{\makebox[3.9em][r]{III.}\enspace Natural philosophy}\dotfill & \RNum{R-0542}{526}\\[3ex]
\RJump{R-0555}{{\large The life of Bernhard Riemann}}\dotfill & \RNum{R-0555}{539}
\end{tabular}

\WRule[.14\linewidth]%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-R-0017,level=1]{First division}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0017}{Div1}{1}\WHead{N}{}{}\WSig{\textsc{Riemann}'s collected mathematical works.}{1}}%
\PrintInfo{\WPage{R}{0018}{Div1}{2}\WHead{N}{}{}}%
\Folio{R-0017}{Works\enspace / \enspace First division}{rie-contents}{\PrintNumber{R-0017}{1}--\PrintNumber{R-0018}{2}}%
\begin{center}
{\Large First Division.}
\end{center}
\WRule[.1\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0019,level=1]{I. Functions of a complex variable}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0019}{I}{3}\WHead{N}{}{}\WSig{}{1*}}%
\Folio{R-0019}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0019}{3}}%
\begin{center}
{\Large I.}

{\large Foundations for a general theory of functions of a complex variable.}

{\small (Inaugural dissertation, Göttingen, 1851; second unchanged impression, Göttingen 1867.)}
\end{center}

\begin{center}
\RDest{hist-295}1.
\end{center}

Think of \(z\) as a variable quantity that can take on all possible real values in succession. If a single value of the indeterminate quantity \(w\) corresponds to each of its values, \(w\) is called a function of \(z\); and if, as \(z\) runs continuously through all the values between two fixed values, \(w\) varies continuously as well, this function is called continuous or uninterrupted on that interval.\,\WMark{(\textsuperscript{1})}

This definition obviously lays down no law at all connecting the individual values of the function: once the function has been specified for a given interval, how it is continued outside that interval is left entirely to free choice.

The dependence of the quantity \(w\) on \(z\) may be given by a mathematical law, so that for each value of \(z\) the corresponding \(w\) is found by specified operations on quantities. It was formerly thought that only a certain kind of function could be determined by the same law of dependence for all values of \(z\) within a given interval (functiones continuae in Euler's terminology); more recent investigations, however, have shown that there are analytical expressions that can represent any continuous function on a given interval. It makes no difference, then, whether we define the dependence of the quantity \(w\) on the quantity \(z\) as given arbitrarily or as determined%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0020}{I}{4}\WHead{L}{4}{I. Foundations for a general theory}}%
\Folio{R-0020}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0020}{4}}%
by specified operations on quantities. As a consequence of the theorems just mentioned, the two concepts coincide.

But it is different if the variability of the quantity \(z\) is not confined to real values and complex values of the form \(x+yi\) (where \(i=\sqrt{-1}\)) are also admitted.

Let \(x+yi\) and \(x+yi+dx+dyi\) be two values of the quantity \(z\) that differ by an infinitely small amount, and let \(u+vi\) and \(u+vi+du+dvi\) be the corresponding values of the quantity \(w\). Then, if we assume an arbitrary dependence of the quantity \(w\) on \(z\), the ratio \(\frac{du+dvi}{dx+dyi}\) will, generally speaking, vary with the values of \(dx\) and \(dy\), for if we set \(dx+dyi=\varepsilon e^{\varphi i}\), we get
\[
\begin{gathered}
\frac{du+dvi}{dx+dyi}\\
\begin{aligned}
&=\tfrac{1}{2}\left(\frac{\partial u}{\partial x}+\frac{\partial v}{\partial y}\right)+\tfrac{1}{2}\left(\frac{\partial v}{\partial x}-\frac{\partial u}{\partial y}\right)i\\
&+\tfrac{1}{2}\left[\frac{\partial u}{\partial x}-\frac{\partial v}{\partial y}+\left(\frac{\partial v}{\partial x}+\frac{\partial u}{\partial y}\right)i\right]\frac{dx-dyi}{dx+dyi}\\
&=\tfrac{1}{2}\left(\frac{\partial u}{\partial x}+\frac{\partial v}{\partial y}\right)+\tfrac{1}{2}\left(\frac{\partial v}{\partial x}-\frac{\partial u}{\partial y}\right)i\\
&+\tfrac{1}{2}\left[\frac{\partial u}{\partial x}-\frac{\partial v}{\partial y}+\left(\frac{\partial v}{\partial x}+\frac{\partial u}{\partial y}\right)i\right]e^{-2\varphi i}.
\end{aligned}
\end{gathered}
\]
But however \(w\) may be determined as a function of \(z\) by combining the elementary operations on quantities, the value of the differential quotient \(\frac{dw}{dz}\) will always be independent of the particular value of the differential \(dz\)\WMark{*)}\PrintNote{R-0020-1}{4}{\WMark{*)}\, This claim is obviously justified in all cases where the rules of differentiation give an expression for \(\frac{dw}{dz}\) in terms of \(z\) from the expression for \(w\) in terms of \(z\); for now we leave open whether it holds in full generality.}. Obviously, then, not every arbitrary dependence of the complex quantity \(w\) on the complex quantity \(z\) can be expressed in this way.

The characteristic just singled out, which is shared by all functions that can in any way be determined by operations on quantities, will serve as the basis of the investigation that follows, in which we shall consider such a function independently of its expression. We shall accordingly start from the following definition, without proving for now that this characteristic applies generally and suffices for the concept of a dependence expressible by operations on quantities:%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0021}{I}{5}\WHead{R}{5}{of functions of a complex variable.}}%
\Folio{R-0021}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0021}{5}}%
A variable complex quantity \(w\) is called a function of another variable complex quantity \(z\) if it varies with it in such a way that the value of the differential quotient \(\frac{dw}{dz}\) is independent of the value of the differential \(dz\).

\begin{center}
\RDest{hist-335}2.
\end{center}

Both the quantity \(z\) and the quantity \(w\) are considered as variable quantities that can take on any complex value. It is much easier to grasp such variability, which extends over a connected domain of two dimensions, if we relate it to spatial intuition.

Imagine each value \(x+yi\) of the quantity \(z\) represented by a point \(O\) of the plane \(A\) whose rectangular coordinates are \(x\), \(y\), and each value \(u+vi\) of the quantity \(w\) by a point \(Q\) of the plane \(B\) whose rectangular coordinates are \(u\), \(v\). Any dependence of the quantity \(w\) on \(z\) will then appear as a dependence of the position of the point \(Q\) on that of the point \(O\). If each value of \(z\) has a definite corresponding value of \(w\) that varies continuously with \(z\), in other words, if \(u\) and \(v\) are continuous functions of \(x\), \(y\), then to each point of the plane \(A\) there corresponds a point of the plane \(B\), to each line, generally speaking, a line, and to each connected piece of surface a connected piece of surface. We can thus picture this dependence of the quantity \(w\) on \(z\) as a mapping of the plane \(A\) to the plane \(B\).

\begin{center}
\RDest{hist-343}3.
\end{center}

We shall now investigate what property this mapping has when \(w\) is a function of the complex quantity \(z\), that is, when \(\frac{dw}{dz}\) is independent of \(dz\).

Let \(o\) denote an unspecified point of the plane \(A\) near \(O\), \(q\) its image in the plane \(B\), and \(x+yi+dx+dyi\) and \(u+vi+du+dvi\) the values of the quantities \(z\) and \(w\) at these points. Then \(dx\), \(dy\) and \(du\), \(dv\) can be taken as rectangular coordinates of the points \(o\) and \(q\) with the points \(O\) and \(Q\) as origins, and if we set \(dx+dyi=\varepsilon e^{\varphi i}\) and \(du+dvi=\eta e^{\psi i}\), the quantities \(\varepsilon\), \(\varphi\), \(\eta\), \(\psi\) will be polar coordinates of these points with the same%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0022}{I}{6}\WHead{L}{6}{I. Foundations for a general theory}}%
\Folio{R-0022}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0022}{6}}%
origins. Now let \(o'\) and \(o''\) be any two definite positions of the point \(o\) infinitely close to \(O\), and use corresponding indices for the values of the other symbols that depend on them. Then the assumption gives
\[
\frac{du'+dv'i}{dx'+dy'i}=\frac{du''+dv''i}{dx''+dy''i}
\]
and hence
\[
\frac{du'+dv'i}{du''+dv''i}=\frac{\eta'}{\eta''}e^{(\psi'-\psi'')i}=\frac{dx'+dy'i}{dx''+dy''i}=\frac{\varepsilon'}{\varepsilon''}e^{(\varphi'-\varphi'')i},
\]
from which we get \(\frac{\eta'}{\eta''}=\frac{\varepsilon'}{\varepsilon''}\) and \(\psi'-\psi''=\varphi'-\varphi''\), that is, in the triangles \(o'Oo''\) and \(q'Qq''\) the angles \(o'Oo''\) and \(q'Qq''\) are equal and the sides enclosing them are proportional.

There is thus similarity between two corresponding infinitely small triangles, and hence, in general, between the smallest parts of the plane \(A\) and of its image on the plane \(B\). The only exceptions to this theorem arise in the special cases where the corresponding changes in the quantities \(z\) and \(w\) are not in a finite ratio to one another; in deriving the theorem we tacitly assumed a finite ratio\WMark{*)}\PrintNote{R-0022-1}{6}{\WMark{*)}\, On this subject see:\par “Allgemeine Auflösung der Aufgabe: Die Theile einer gegebenen Fläche so abzubilden, dass die Abbildung dem Abgebildeten in den kleinsten Theilen ähnlich wird,” by C. F. \textls{Gauss}. (In answer to the prize problem set for 1822 by the Royal Society of Sciences in Copenhagen, printed in: “Astronomische Abhandlungen, herausgegeben von Schumacher. Drittes Heft. Altona. 1825.”) (Gauss Werke, vol. IV, p. 189.)}.

\begin{center}
\RDest{hist-367}4.
\end{center}

If we put the differential quotient \(\frac{du+dvi}{dx+dyi}\) in the form
\[
\frac{\left(\dfrac{\partial u}{\partial x}+\dfrac{\partial v}{\partial x}i\right)dx+\left(\dfrac{\partial v}{\partial y}-\dfrac{\partial u}{\partial y}i\right)dyi}{dx+dyi},
\]
it is clear that it will have the same value for any two choices of \(dx\) and \(dy\) if and only if
\[
\frac{\partial u}{\partial x}=\frac{\partial v}{\partial y}\quad\text{and}\quad\frac{\partial v}{\partial x}=-\frac{\partial u}{\partial y}.
\]
These conditions are therefore sufficient and necessary for \(w=u+vi\) to be a function of \(z=x+yi\). For the individual components of this function they give the following:%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0023}{I}{7}\WHead{R}{7}{of functions of a complex variable.}}%
\Folio{R-0023}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0023}{7}}%
\[
\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} = 0, \quad \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} = 0,
\]
which form the basis for investigating the properties of either component of such a function when considered by itself. We shall prove the most important of these properties before examining the full function more closely; but first we shall discuss and settle a few points that belong to more general domains, to prepare the ground for those investigations.

\begin{center}
*\qquad\quad*\\[-.6ex]
*
\end{center}

\begin{center}
\RDest{hist-395}5.
\end{center}

For the considerations that follow we confine the variability of the quantities \(x\), \(y\) to a finite domain by taking as the locus of the point \(O\) no longer the plane \(A\) itself but a surface \(T\) spread over it. We choose this way of putting it, in which there is nothing amiss in speaking of surfaces lying on top of one another, to leave open the possibility that the locus of the point \(O\) may extend more than once over the same part of the plane. In that case, however, we assume that the superposed parts of the surface are not joined along a line, so that the surface neither folds over nor splits into superposed parts.

The number of superposed parts of the surface in each part of the plane is then completely determined if the boundary is given in position and sense (that is, with its inner and outer sides specified); the way the parts of the surface run, however, may still vary.

Indeed, if we draw an arbitrary line \(l\) through the part of the plane covered by the surface, the number of superposed parts of the surface changes only when we cross the boundary, by \(+ 1\) in passing from outside to inside and by \(- 1\) in the opposite case, and so it is determined everywhere. Now along the bank of this line each adjoining part of the surface continues in a completely definite way so long as the line does not meet the boundary, since any ambiguity can in any case occur only at an isolated point, and thus either at a point on the line itself or at a finite distance from it. If, then, we confine our attention to a part of the line \(l\) that lies in the interior of the surface and to a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0024}{I}{8}\WHead{L}{8}{I. Foundations for a general theory}}%
\Folio{R-0024}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0024}{8}}%
sufficiently narrow strip of the surface on either side, we can speak of \textls{definite} adjoining parts of the surface, equal in number on the two sides; giving the line a definite direction, we denote those on the left by \(a_1, a_2, \Wdots{3} a_n\) and those on the right by \(a_1'\Sic{1}, a_2', \Wdots{3} a_n'\). Each part of the surface \(a\) will then continue into one of the parts \(a'\); this will in general be the same along the whole course of the line \(l\), but for particular positions of \(l\) it may change at a point on it. Suppose that above such a point \(\sigma\) (that is, along the preceding part of \(l\)) the parts of the surface \(a_1', a_2', \Wdots{3} a_n'\) are joined in order to the parts of the surface \(a_1, a_2, \Wdots{3} a_n\), but that below it they are joined to the parts \(a_{\alpha_1}, a_{\alpha_2}, \Wdots{3} a_{\alpha_n}\), where \(\alpha_1, \alpha_2, \Wdots{3} \alpha_n\) differ from \(1, 2, \Wdots{3} n\) only in their order. A point that passes from \(a_1\) to \(a_1'\) above \(\sigma\) will then reach the part of the surface \(a_{\alpha_1}\) if it crosses back to the left below \(\sigma\); and if it goes around the point \(\sigma\) from left to right (\textsuperscript{2}), the index of the part of the surface it is in will run through the numbers
\[
1,\ \alpha_1,\ \alpha_{\alpha_1},\ \Wdots{3}\ \mu,\ \alpha_\mu,\ \Wdots{3}
\]
in succession. In this sequence, until the term 1 recurs, all the terms must be different from one another, since any intermediate term \(\alpha_\mu\) must be immediately preceded by \(\mu\), and in succession by all the earlier terms back to 1. But if the term 1 recurs after a number of terms that must obviously be less than \(n\) and that we set \(= m\), the remaining terms must follow in the same order. The point moving around \(\sigma\) then returns to the same part of the surface after every \(m\) circuits and is confined to \(m\) of the superposed parts of the surface, which come together over \(\sigma\) in a single point. We call this point a winding point of the \((m - 1)\)th order on the surface \(T\). Applying the same procedure to the remaining \(n - m\) parts of the surface, we find that, if they do not run separately, they break up into systems of \(m_1, m_2, \Wdots{3}\) parts of the surface; in that case there are also winding points of the \((m_1 - 1)\)th, \((m_2 - 1)\)th\Wdots{3} orders at the point \(\sigma\).

If the position and sense of the boundary of \(T\) and the positions of its winding points are given, then \(T\) is either completely determined or at least restricted to a finite number of different forms; the latter to the extent that these data can refer to different superposed parts of the surface.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0025}{I}{9}\WHead{R}{9}{of functions of a complex variable.}}%
\Folio{R-0025}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0025}{9}}%
A variable quantity that, generally speaking—that is, without ruling out exceptions along individual lines and at individual points\WMark{*)}\PrintNote{R-0025-1}{9}{\WMark{*)}\, The concept of a function does not in itself call for this restriction, to be sure, but we need it if we are to apply infinitesimal calculus to the function: a function that is discontinuous at every point of a surface, for example a function whose value is 1 for a commensurable \(x\) and a commensurable \(y\), and 2 otherwise, can be neither differentiated nor integrated, and so cannot be treated (directly) by infinitesimal calculus at all. The restriction on the surface \(T\), made arbitrarily here, will be justified later (Art. 15).}—takes a single definite value at every point \(O\) of the surface \(T\), varying continuously with the position of that point, can obviously be considered a function of \(x, y\), and this is how we shall define the concept wherever we speak of functions of \(x, y\) in what follows.

Before we turn to such functions, however, we shall take up a few more points about the connectivity of a surface. We confine ourselves here to surfaces that do not split along a line.

\begin{center}
\RDest{hist-425}6.
\end{center}

We consider two parts of the surface connected, or belonging to a single piece, if a line can be drawn through the interior of the surface from a point of one to a point of the other, and separate if this cannot be done.

The investigation of the connectivity of a surface rests on decomposing it by cross-cuts, that is, lines that make a simple cut through the interior—not passing through any point more than once—from one boundary point to a boundary point. The latter can also lie on the part that has been added to the boundary, that is, at an earlier point of the cross-cut.

A connected surface is called simply connected if every cross-cut splits it into pieces, and multiply connected otherwise.

Theorem I. A simply connected surface \(A\) is split by any cross-cut \(ab\) into two simply connected pieces.

Suppose that one of these pieces were not divided into pieces by a cross-cut \(cd\). Then, according as neither of its endpoints, the endpoint \(c\) alone, or both endpoints lay in \(ab\), restoring the connection along the whole line \(ab\), along its part \(cb\), or along its part \(cd\) would obviously yield a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0026}{I}{10}\WHead{L}{10}{I. Foundations for a general theory}}%
\Folio{R-0026}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0026}{10}}%
connected surface obtained from \(A\) by a cross-cut, contrary to the assumption.

Theorem II. If \(n_1\)\WMark{*)}\PrintNote{R-0026-1}{10}{\WMark{*)}\, A decomposition by several cross-cuts is always understood to be successive, that is, the surface \textls{produced} by one cross-cut is divided further by a new cross-cut.} cross-cuts \(q_1\) divide a surface \(T\) into a system \(T_1\) of \(m_1\) simply connected pieces of surface, and \(n_2\) cross-cuts \(q_2\) divide it into a system \(T_2\) of \(m_2\) pieces of surface, then \(n_2 - m_2\) cannot be \(> n_1 - m_1\).

Every line \(q_2\), if it does not lie entirely within the system of cross-cuts \(q_1\), also forms one or more cross-cuts \(q_2'\) of the surface \(T_1\). We are to count as endpoints of the cross-cuts \(q_2'\): \begin{itemize} \item[1)] the \(2n_2\) endpoints of the cross-cuts \(q_2\), except where their ends coincide with a part of the system of lines \(q_1\), \item[2)] every intermediate point of a cross-cut \(q_2\) at which it enters a line \(q_1\) at an intermediate point, except where it is already on another line \(q_1\), that is, where an end of a cross-cut \(q_1\) coincides with it. \end{itemize}

Now let \(\mu\) count how often lines of the two systems meet or part company along their paths (so that an isolated common point is counted twice), \(\nu_1\) how often an end segment of one of the \(q_1\) coincides with a middle segment of one of the \(q_2\), \(\nu_2\) how often an end segment of one of the \(q_2\) coincides with a middle segment of one of the \(q_1\), and finally \(\nu_3\) how often an end segment of one of the \(q_1\) coincides with an end segment of one of the \(q_2\). Then No. 1 gives \(2n_2 - \nu_2 - \nu_3\) and No. 2 gives \(\mu - \nu_1\) endpoints of the cross-cuts \(q_2'\); the two cases taken together, however, include all the endpoints and each only once, so the number of these cross-cuts is
\[
\frac{2n_2 - \nu_2 - \nu_3 + \mu - \nu_1}{2} = n_2 + s.
\]
By much the same reasoning we find that the number of cross-cuts \(q_1'\) of the surface \(T_2\) formed by the lines \(q_1\) is
\[
= \frac{2n_1 - \nu_1 - \nu_3 + \mu - \nu_2}{2},
\]
and hence \(= n_1 + s\). Now the \(n_2 + s\) cross-cuts \(q_2'\) obviously turn the surface \(T_1\) into the same surface into which the \(n_1 + s\) cross-cuts \(q_1'\) divide \(T_2\). But \(T_1\) consists of \(m_1\) simply connected pieces and hence, by Theorem I, is divided by \(n_2 + s\) cross-cuts into \(m_1 + n_2 + s\) pieces of surface. Consequently, if \(m_2 < m_1 + n_2 - n_1\), then \(n_1 + s\) cross-cuts would have to increase the number of pieces of surface in \(T_2\) by more than \(n_1 + s\), which is absurd.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0027}{I}{11}\WHead{R}{11}{of functions of a complex variable.}}%
\Folio{R-0027}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0027}{11}}%
It follows from this theorem that, if we write \(n\) for the number of cross-cuts and \(m\) for the number of pieces, leaving the numbers unspecified, \(n - m\) is constant for all decompositions of a surface into simply connected pieces. For if we take any two particular decompositions, one by \(n_1\) cross-cuts into \(m_1\) pieces and one by \(n_2\) cross-cuts into \(m_2\) pieces, then if the former pieces are simply connected we must have \(n_2 - m_2 \mathrel{\overline{<}} n_1 - m_1\), and if the latter pieces are simply connected we must have \(n_1 - m_1 \mathrel{\overline{<}} n_2 - m_2\); and so if both are the case we must have \(n_2 - m_2 = n_1 - m_1\).

This number may well be called the “order of connectivity” of a surface; it is

lowered by 1 by every cross-cut—by definition;

left unchanged by a line that makes a simple cut through the interior from an interior point to a boundary point or to an earlier point on the cut; and

raised by 1 by a cut wholly in the interior, simple throughout and ending at two points,

since the first kind of cut can be turned into a cross-cut by one cross-cut and the second by two.

Finally, we find the order of connectivity of a surface made up of several pieces by adding the orders of connectivity of those pieces.

In what follows, however, we shall mostly confine ourselves to a surface consisting of a single piece, and use the plainer terms simply connected, doubly connected, and so on, for its connectivity. By an \(n\)-ply connected surface we mean one that can be cut by \(n - 1\) cross-cuts into a simply connected surface.

It is easy to see how the connectivity of the boundary depends on that of the surface:

1) The boundary of a simply connected surface necessarily consists of a single line returning into itself.

If the boundary consisted of separate pieces, a cross-cut \(q\) joining a point of one piece \(a\) to a point of another \(b\) would separate only parts of the surface that remain connected, since a line could be drawn through the interior of the surface along \(a\) from one side of the cross-cut \(q\) to the opposite side; and so \(q\) would not divide the surface into pieces, contrary to the assumption.

2) Each cross-cut either decreases or increases the number of boundary pieces by 1.

A cross-cut \(q\) either joins a point of a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0028}{I}{12}\WHead{L}{12}{I. Foundations for a general theory}}%
\Folio{R-0028}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0028}{12}}%
piece \(a\) of the boundary to a point of another piece \(b\)—in this case all these lines, taken together in the order \(a\), \(q\), \(b\), \(q\), form a single piece of the boundary returning into itself—

or joins two points of one piece of the boundary—in this case its two endpoints divide that piece into two parts, each of which, taken together with the cross-cut, forms a piece of the boundary returning into itself—

or, finally, ends at one of its earlier points and can be considered as made up of a line \(o\) returning into itself and another line \(l\) joining a point of \(o\) to a point of a piece \(a\) of the boundary—in which case \(o\) on the one hand, and \(a\), \(l\), \(o\), \(l\) on the other, each form a piece of the boundary returning into itself.

Thus either, in the first case, one piece of the boundary takes the place of two, or, in the last two cases, two take the place of one, and our theorem follows.

Thus the number of pieces that make up the boundary of an \(n\)-ply connected piece of surface is either \(= n\) or smaller by an even number.

From this we also draw the corollary:

If an \(n\)-ply connected surface has a number of boundary pieces \(= n\), then every cut in its interior that is simple throughout and returns into itself divides it into two separate pieces.

For the order of connectivity is not changed by the cut, while the number of pieces of the boundary is increased by 2; if the surface were still connected, then, it would be \(n\)-ply connected with \(n + 2\) pieces of the boundary, which is impossible.

\begin{center}
\RDest{hist-513}7.
\end{center}

If \(X\) and \(Y\) are two functions of \(x\), \(y\) that are continuous at every point of the surface \(T\) spread over \(A\), then for the integral taken over all elements \(dT\) of this surface we have
\[
\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT = -\int(X\cos\xi + Y\cos\eta)\,ds,
\]
where at each point of the boundary \(\xi\) denotes the angle an inward normal to the boundary makes with the \(x\)-axis and \(\eta\) the angle it makes with the \(y\)-axis, and the latter integration extends over all elements \(ds\) of the boundary line.

To transform the integral \(\displaystyle\int\frac{\partial X}{\partial x}\,dT\), we divide the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0029}{I}{13}\WHead{R}{13}{of functions of a complex variable.}}%
\Folio{R-0029}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0029}{13}}%
part of the plane \(A\) covered by the surface \(T\) into elementary strips by a system of lines parallel to the \(x\)-axis, arranged so that every winding point of the surface \(T\) falls on one of these lines. On this assumption, the part of \(T\) lying over each strip consists of one or more separate trapezoidal pieces. The contribution of an unspecified one of these strips of surface, which cuts off the element \(dy\) on the \(y\)-axis, to the value of \(\displaystyle\int\frac{\partial X}{\partial x}\,dT\) is then obviously \(\displaystyle = dy\int\frac{\partial X}{\partial x}\,dx\), if the integration extends over the straight line or lines belonging to the surface \(T\) that lie on a normal through a point of \(dy\). Now let their lower endpoints (that is, those to which the smallest values of \(x\) correspond) be \(O_{,}\), \(O_{,,}\), \(O_{,,,}\), \Wdots{3}, and their upper endpoints \(O'\), \(O''\), \(O'''\), \Wdots{3}, and let \(X_{,}\), \(X_{,,}\), \Wdots{4} \(X'\), \(X''\), \Wdots{4} denote the values of \(X\) at these points, \(ds_{,}\), \(ds_{,,}\), \Wdots{4} \(ds'\), \(ds''\), \Wdots{4} the corresponding elements that the strip cuts off from the boundary, and \(\xi_{,}\), \(\xi_{,,}\), \Wdots{4} \(\xi'\), \(\xi''\), \Wdots{4} the values of \(\xi\) at these elements. Then
\[
\begin{aligned}
\int\frac{\partial X}{\partial x}\,dx = {}&-X_{,} - X_{,,} - X_{,,,}\;\Wdots{4}\\
&+X' + X'' + X'''\;\Wdots{4}.
\end{aligned}
\]
The angles \(\xi\) are obviously acute at the lower endpoints and obtuse at the upper ones, so
\[
\begin{aligned}
dy &= \phantom{-}\cos\xi_{,}\,ds_{,} = \phantom{-}\cos\xi_{,,}\,ds_{,,}\;\Wdots{4}\\
&= -\cos\xi'\,ds' = -\cos\xi''\,ds''\;\Wdots{4}.
\end{aligned}
\]
Substituting these values gives
\[
dy\int\frac{\partial X}{\partial x}\,dx = -\Wsum X\cos\xi\,ds,
\]
where the sum extends over all boundary elements whose projection on the \(y\)-axis is \(dy\).

Integrating over all the \(dy\) in question obviously takes in every element of the surface \(T\) and every element of the boundary, so, with the integrals taken over the whole of each, we get
\[
\int\frac{\partial X}{\partial x}\,dT = -\int X\cos\xi\,ds.
\]
By much the same reasoning we find
\[
\int\frac{\partial Y}{\partial y}\,dT = -\int Y\cos\eta\,ds,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0030}{I}{14}\WHead{L}{14}{I. Foundations for a general theory}}%
\Folio{R-0030}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0030}{14}}%
\noindent and hence
\[
\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT = -\int(X\cos\xi + Y\cos\eta)\,ds,\ \text{Q. E. D.}
\]

\begin{center}
\RDest{hist-567}8.
\end{center}

Let \(s\) denote the length along the boundary line from a fixed starting point, measured in a definite direction to be chosen later, up to a variable point \(O_{o}\), and let \(p\) denote the distance from that point to a variable point \(O\) on the normal drawn at \(O_{o}\), counted positive inward. The values of \(x\) and \(y\) at the point \(O\) can obviously then be considered functions of \(s\) and \(p\), and at the points of the boundary line the partial derivatives are
\[
\frac{\partial x}{\partial p} = \cos\xi,\quad \frac{\partial y}{\partial p} = \cos\eta,\quad \frac{\partial x}{\partial s} = \pm\cos\eta,\quad \frac{\partial y}{\partial s} = \mp\cos\xi,
\]
where the upper signs apply if the direction in which the quantity \(s\) is taken to increase makes with \(p\) the same angle as the \(x\)-axis makes with the \(y\)-axis, and the lower signs if it makes the opposite angle. We shall take this direction in every part of the boundary so that
\[
\frac{\partial x}{\partial s} = \frac{\partial y}{\partial p}\quad\text{and consequently}\quad\frac{\partial y}{\partial s} = -\frac{\partial x}{\partial p},
\]
which does not materially limit the generality of our results.

We can obviously extend these conventions to lines in the interior of \(T\) as well; here, however, to determine the signs of \(dp\) and \(ds\) once their dependence on each other has been fixed as above, we must also specify the sign of either \(dp\) or \(ds\). For a line returning into itself we shall specify which of the parts of the surface separated by the line is to have it as its boundary, which fixes the sign of \(dp\); for a line not returning into itself we shall specify its starting point, that is, the endpoint where \(s\) takes its smallest value.

Substituting the values found for \(\cos\xi\) and \(\cos\eta\) into the equation proved in the preceding Art. gives, with the same ranges of integration as there,
\[
\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT = -\int\Bigl(X\frac{\partial x}{\partial p} + Y\frac{\partial y}{\partial p}\Bigr)\,ds = \int\Bigl(X\frac{\partial y}{\partial s} - Y\frac{\partial x}{\partial s}\Bigr)\,ds.
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0031}{I}{15}\WHead{R}{15}{of functions of a complex variable.}}%
\Folio{R-0031}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0031}{15}}%
\begin{center}\RDest{hist-593}9.\end{center}

Applying the theorem at the end of the preceding Art. to the case in which
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0
\]
holds in every part of the surface, we get the following theorems:

I. If \(X\) and \(Y\) are two functions that are finite and continuous at every point of \(T\) and satisfy the equation
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0,
\]
then, integrating over the entire boundary of \(T\), we have
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds=0.
\]

If we imagine an arbitrary surface \(T_1\) spread over \(A\) and divided in any way into two pieces \(T_2\) and \(T_3\), then the integral
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
over the boundary of \(T_2\) can be taken as the difference between the integrals over the boundary of \(T_1\) and over the boundary of \(T_3\): where \(T_3\) reaches the boundary of \(T_1\), the two integrals cancel, and every other element corresponds to an element of the boundary of \(T_2\).

With this rearrangement we get the following from I:

II. The value of the integral
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds\,,
\]
extended over the entire boundary of a surface spread over \(A\) remains constant under any enlargement or contraction of the surface, provided only that no parts of the surface are taken in or left out in which the assumptions of Theorem I are not met.

If the functions \(X\), \(Y\) do satisfy the prescribed differential equation in every part of the surface \(T\), but have a discontinuity along individual lines or at individual points, we can enclose each such line and each such point in an arbitrarily small piece of surface. Applying Theorem II then gives:%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0032}{I}{16}\WHead{L}{16}{I. Foundations for a general theory}}%
\Folio{R-0032}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0032}{16}}%
III. The integral
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
over the entire boundary of \(T\) is equal to the sum of the integrals
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
over the boundaries enclosing all the places of discontinuity; and for each of these places individually the integral retains the same value, however tightly it is enclosed.

For a discontinuity confined to a point, this value is necessarily zero if, as the distance \(\varrho\) of the point \(O\) from it becomes infinitely small, \(\varrho X\) and \(\varrho Y\) do so as well. For if we introduce polar coordinates \(\varrho\), \(\varphi\), taking this point as origin and choosing an arbitrary initial direction, and enclose the point in a circle of radius \(\varrho\) centered on it, the integral over that circle is expressed by
\[
\int\limits_0^{2\pi}\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,\varrho\,d\varphi
\]
and so cannot have a nonzero value \(\varkappa\). For whatever \(\varkappa\) may be, we can always take \(\varrho\) so small that, disregarding sign, \(\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,\varrho\) is less than \(\frac{\varkappa}{2\pi}\) for every value of \(\varphi\), and consequently
\[
\int\limits_0^{2\pi}\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,\varrho\,d\varphi<\varkappa.
\]

IV. If, for every part of a simply connected surface spread over \(A\), we have, with the integral taken over its entire boundary,
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds
\]
or
\[
\int\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds=0\,,
\]
then for any two fixed points \(O_0\) and \(O\) this integral has the same value along all lines on the surface leading from \(O_0\) to \(O\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0033}{I}{17}\WHead{R}{17}{of functions of a complex variable.}\WSig{\textsc{Riemann}'s collected mathematical works.}{2}}%
\Folio{R-0033}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0033}{17}}%
Any two lines \(s_1\) and \(s_2\) joining the points \(O_0\) and \(O\) form together a line \(s_3\) returning into itself. Either this line itself passes through no point more than once, or it can be decomposed into several lines that are simple throughout and return into themselves: starting at an arbitrary point and following the line, each time we return to a point already passed, we set aside the part traversed in the meantime and take the part that follows as a direct continuation of what came before. But each such line divides the surface into a simply connected and a doubly connected piece; it must therefore form the entire boundary of one of these pieces, and by assumption the integral
\[
\int\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds
\]
over it is \(=0\). The same therefore holds for the integral over the whole line \(s_3\) if the quantity \(s\) is taken to increase in the same direction throughout. The integrals over the lines \(s_1\) and \(s_2\) must therefore cancel one another if this direction is left unchanged, that is, if in one it goes from \(O_0\) to \(O\) and in the other from \(O\) to \(O_0\); so they become equal if it is reversed in the latter.

Now take any surface \(T\) on which, generally speaking,
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0
\]
holds. First exclude, if necessary, the places of discontinuity, so that in the remaining piece of surface, for each part of the surface,
\[
\int\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds=0
\]
holds, and decompose this piece by cross-cuts into a simply connected surface \(T^*\). Our integral then has the same value for every line going from one point \(O_0\) to another point \(O\) in the interior of \(T^*\). If we take \(O_0\) as fixed and \(O\) as variable, this value, for which we may use the abbreviated notation
\[
\int\limits_{O_0}^{O}\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds,
\]
is therefore definite for every position of \(O\), independently of the course of the connecting line, and can thus be considered a function of \(x\), \(y\). When \(O\) is displaced along an arbitrary line element \(ds\), the change in this function is given by%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0034}{I}{18}\WHead{L}{18}{I. Foundations for a general theory}}%
\Folio{R-0034}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0034}{18}}%
\[
\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds,
\]
is continuous throughout \(T^*\), and is the same on both sides along a cross-cut of \(T\);

V. the integral
\[
Z=\int\limits_{O_0}^{O}\Bigl(Y\frac{\partial x}{\partial s}-X\frac{\partial y}{\partial s}\Bigr)\,ds,
\]
with \(O_0\) taken as fixed, therefore defines a function of \(x\), \(y\) that varies continuously throughout \(T^*\) but, on crossing the cross-cuts of \(T\), changes by a quantity that is constant along them from one branch point to the next, and whose partial derivatives are
\[
\frac{\partial Z}{\partial x}=Y,\quad\frac{\partial Z}{\partial y}=-X.
\]

The changes on crossing the cross-cuts depend on as many mutually independent quantities as there are cross-cuts. For if we follow the system of cross-cuts backward—the later parts first—the change is determined everywhere once its value at the start of each cross-cut is given; and these values are independent of one another. \WMark{(\textsuperscript{3})}

\begin{center}\RDest{hist-705}10.\end{center}

If for the function so far denoted by \(X\) and for \(Y\) we substitute
\[
u\frac{\partial u'}{\partial x}-u'\frac{\partial u}{\partial x}\quad\text{and}\quad u\frac{\partial u'}{\partial y}-u'\frac{\partial u}{\partial y},
\]
we get
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=u\Bigl(\frac{\partial^2u'}{\partial x^2}+\frac{\partial^2u'}{\partial y^2}\Bigr)-u'\Bigl(\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}\Bigr);
\]
so if the functions \(u\) and \(u'\) satisfy the equations
\[
\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0,\quad\frac{\partial^2u'}{\partial x^2}+\frac{\partial^2u'}{\partial y^2}=0,
\]
then
\[
\frac{\partial X}{\partial x}+\frac{\partial Y}{\partial y}=0,
\]
and the expression
\[
\int\Bigl(X\frac{\partial x}{\partial p}+Y\frac{\partial y}{\partial p}\Bigr)\,ds,
\]
which%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0035}{I}{19}\WHead{R}{19}{of functions of a complex variable.}\WSig{}{2*}}%
\Folio{R-0035}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0035}{19}}%
takes the form
\[ =\int\left(u\frac{\partial u'}{\partial p} - u'\frac{\partial u}{\partial p}\right) ds, \]
falls under the theorems of the preceding Art.

Suppose now that any discontinuities in the function \(u\) or its first derivatives do not, in any case, occur along a line, and that at each point of discontinuity \(\varrho\,\frac{\partial u}{\partial x}\) and \(\varrho\,\frac{\partial u}{\partial y}\) become infinitely small together with the distance \(\varrho\) of the point \(O\) from it. Then, by the remark on III of the preceding Art., we can disregard the discontinuities of \(u\) altogether.

For then, along each straight line issuing from a point of discontinuity, we can choose a value \(R\) of \(\varrho\) below which
\[ \varrho\,\frac{\partial u}{\partial\varrho} = \varrho\,\frac{\partial u}{\partial x}\,\frac{\partial x}{\partial\varrho} + \varrho\,\frac{\partial u}{\partial y}\,\frac{\partial y}{\partial\varrho} \]
always remains finite; and if \(U\) denotes the value of \(u\) for \(\varrho = R\), and \(M\) the greatest value, disregarding sign, of the function \(\varrho\,\frac{\partial u}{\partial\varrho}\) in that interval, then, with the same understanding, \(u - U < M(\log\varrho - \log R)\) always holds. Consequently \(\varrho\,(u - U)\), and hence \(\varrho u\) as well, become infinitely small together with \(\varrho\); by assumption the same holds for \(\varrho\,\frac{\partial u}{\partial x}\) and \(\varrho\,\frac{\partial u}{\partial y}\), and hence, if \(u'\) has no discontinuity, for
\[ \varrho\left(u\frac{\partial u'}{\partial x} - u'\frac{\partial u}{\partial x}\right)\ \text{ and }\ \varrho\left(u\frac{\partial u'}{\partial y} - u'\frac{\partial u}{\partial y}\right). \]
So we are in the case discussed in the preceding Art.

Let us now assume further that the surface \(T\) in which the point \(O\) ranges is everywhere single-sheeted over \(A\), and take an arbitrary fixed point \(O_{o}\) on it, where \(u\), \(x\), \(y\) take the values \(u_{o}\), \(x_{o}\), \(y_{o}\). The quantity
\[ \tfrac{1}{2}\log\bigl((x - x_{o})^{2} + (y - y_{o})^{2}\bigr) = \log r, \]
considered as a function of \(x\), \(y\), then has the property that
\[ \frac{\partial^{2}\log r}{\partial x^{2}} + \frac{\partial^{2}\log r}{\partial y^{2}} = 0, \]
and has a discontinuity only at \(x = x_{o}\), \(y = y_{o}\), that is, in our case at only one point of the surface \(T\).

Thus by Art. 9, III, if we put \(\log r\) for \(u'\), the integral
\[ \int\left(u\frac{\partial\log r}{\partial p} - \log r\,\frac{\partial u}{\partial p}\right) ds, \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0036}{I}{20}\WHead{L}{20}{I. Foundations for a general theory}}%
\Folio{R-0036}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0036}{20}}%
\noindent taken over the entire boundary of \(T\), equals the same integral taken over any boundary enclosing the point \(O_{o}\). So if we choose for this boundary the circumference of a circle, on which \(r\) has a constant value, and let \(\varphi\) denote the arc from one of its points to \(O\), measured in any fixed direction in units of the radius, the value is
\[ -\int\limits_{0}^{2\pi}u\,\frac{\partial\log r}{\partial r}\,r\,d\varphi - \log r\int\frac{\partial u}{\partial p}\,ds, \]
or, since (\textsuperscript{4})
\[ \int\frac{\partial u}{\partial p}\,ds = 0\ \text{holds},\quad = -\int\limits_{0}^{2\pi}u\,d\varphi. \]
If \(u\) is continuous at the point \(O_{o}\), this value tends to \(-u_{o}2\pi\) for infinitely small \(r\).

Under the assumptions made about \(u\) and \(T\), we therefore have, for any point \(O_{o}\) in the interior of the surface at which \(u\) is continuous,
\[ u_{o} = \frac{1}{2\pi}\int\left(\log r\,\frac{\partial u}{\partial p} - u\,\frac{\partial\log r}{\partial p}\right) ds \]
when the integral is taken over the entire boundary of the surface, and
\[ = \frac{1}{2\pi}\int\limits_{0}^{2\pi}u\,d\varphi \]
when it is taken over a circle drawn about \(O_{o}\). From the first of these expressions we draw the following

\textls{Theorem}. If a function \(u\) within a surface \(T\) that is everywhere single-sheeted over the plane \(A\) satisfies, generally speaking, the differential equation
\[ \frac{\partial^{2}u}{\partial x^{2}} + \frac{\partial^{2}u}{\partial y^{2}} = 0, \]
and does so in such a way that

1) the points at which this differential equation is not satisfied do not continuously fill any part of the surface,

2) the points at which \(u\), \(\frac{\partial u}{\partial x}\), \(\frac{\partial u}{\partial y}\) become discontinuous do not continuously fill any line,

3) for each point of discontinuity, as the distance \(\varrho\) of the point \(O\) from it becomes infinitely small, so do the quantities \(\varrho\,\frac{\partial u}{\partial x}\), \(\varrho\,\frac{\partial u}{\partial y}\), and%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0037}{I}{21}\WHead{R}{21}{of functions of a complex variable.}}%
\Folio{R-0037}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0037}{21}}%
4) a discontinuity in \(u\) that can be removed by altering its value at individual points is ruled out,

\noindent then it and all its derivatives must be finite and continuous at every point in the interior of this surface.

Indeed, if we take the point \(O_{o}\) as variable, the only values that change in the expression
\[ \int\left(\log r\,\frac{\partial u}{\partial p} - u\,\frac{\partial\log r}{\partial p}\right) ds \]
are \(\log r\), \(\frac{\partial\log r}{\partial x}\), and \(\frac{\partial\log r}{\partial y}\cdot\) For every element of the boundary, however, so long as \(O_{o}\) remains in the interior of \(T\), these quantities and all their derivatives are finite and continuous functions of \(x_{o}\), \(y_{o}\), since the derivatives are expressed by rational fractions in these quantities with only powers of \(r\) in the denominator. The same therefore holds for the value of our integral and hence for the function \(u_{o}\). For under the preceding assumptions this function could differ from the value of the integral only at individual points, where it would be discontinuous, and assumption 4) of our theorem rules out that possibility.

\begin{center}\RDest{hist-791}11.\end{center}

Under the same assumptions on \(u\) and \(T\) as at the end of the preceding Art., we have the following theorems:

I. If \(u = 0\) and \(\frac{\partial u}{\partial p} = 0\) along a line, then \(u\) is everywhere \(= 0\).

We first prove that a line \(\lambda\) on which \(u = 0\) and \(\frac{\partial u}{\partial p} = 0\) cannot form the boundary of a part \(a\) of the surface where \(u\) is positive.

Suppose it could. Cut out of \(a\) a piece bounded in part by \(\lambda\) and in part by a circle and not containing the center \(O_{o}\) of that circle; this construction is always possible. Then if we denote the polar coordinates of \(O\) relative to \(O_{o}\) by \(r\), \(\varphi\), we have, taking the integrals over the entire boundary of this piece,
\[ \int\log r\,\frac{\partial u}{\partial p}\,ds - \int u\,\frac{\partial\log r}{\partial p}\,ds = 0, \]
and so by assumption we have for the whole circular arc belonging to that boundary
\[ \int u\,d\varphi + \log r\int\frac{\partial u}{\partial p}\,ds = 0, \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0038}{I}{22}\WHead{L}{22}{I. Foundations for a general theory}}%
\Folio{R-0038}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0038}{22}}%
\noindent or, since
\[ \int\frac{\partial u}{\partial p}\,ds = 0, \]

\[ \int u\,d\varphi = 0, \]
which is incompatible with the assumption that \(u\) is positive in the interior of \(a\).

In much the same way we prove that the equations \(u = 0\) and \(\frac{\partial u}{\partial p} = 0\) cannot hold along a part of the boundary of a piece of surface \(b\) where \(u\) is negative.

Now if we have \(u = 0\) and \(\frac{\partial u}{\partial p} = 0\) along a line in the surface \(T\), and if \(u\) were different from zero in any part of the surface, such a part would obviously be bounded either by this line itself or by a part of the surface where \(u = 0\), and so in either case by a line where both \(u\) and \(\frac{\partial u}{\partial p} = 0\). This necessarily brings us back to one of the assumptions just disproved.

II. If the value of \(u\) and that of \(\frac{\partial u}{\partial p}\) are given along a line, they determine \(u\) in every part of \(T\).

If \(u_{1}\) and \(u_{2}\) are any two given functions satisfying the conditions imposed on the function \(u\), the same holds for their difference \(u_{1} - u_{2}\), as we see at once by substituting it into those conditions. If, then, \(u_{1}\) and \(u_{2}\) and their first derivatives with respect to \(p\) agreed along a line but not in some other part of the surface, we would have \(u_{1} - u_{2} = 0\) and \(\frac{\partial(u_{1} - u_{2})}{\partial p} = 0\) along that line without the difference being \(= 0\) everywhere, contrary to Theorem I.

III. The points in the interior of \(T\) where \(u\) has a constant value, if \(u\) is not constant everywhere, necessarily form lines that separate parts of the surface where \(u\) is greater from parts where it is smaller.

This theorem is made up of the following statements:

\(u\) cannot have a minimum or a maximum at a point in the interior of \(T\);

\(u\) cannot be constant in \textls{only} part of the surface;

the lines on which \(u = a\) cannot bound on both sides parts of the surface where \(u - a\) has the same sign;%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0039}{I}{23}\WHead{R}{23}{of functions of a complex variable.}}%
\Folio{R-0039}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0039}{23}}%
the contrary of any of these statements would, as is easy to see, always violate the equation proved in the preceding Art.,
\[ u_0 = \frac{1}{2\pi}\int\limits_0^{2\pi} u\,d\varphi \]
or
\[ \int\limits_0^{2\pi}(u - u_0)\,d\varphi = 0, \]
and is therefore impossible.

\begin{center}\RDest{hist-842}12.\end{center}

We now return to the variable complex quantity \(w = u + vi\) which, generally speaking (that is, without ruling out exceptions along individual lines and at individual points), has a single definite value for each point \(O\) of the surface \(T\), varying continuously with the position of that point and in accordance with the equations
\[ \frac{\partial u}{\partial x} = \frac{\partial v}{\partial y},\ \ \frac{\partial u}{\partial y} = - \frac{\partial v}{\partial x}, \]
and, as settled earlier, we express this property of \(w\) by calling \(w\) a function of \(z = x + yi\). To simplify what follows, we stipulate in advance that a function of \(z\) is not to have any discontinuity that can be removed by altering its value at a single point.

For now we assume that the surface \(T\) is simply connected and everywhere single-sheeted over the plane \(A\).

\textls{Theorem}. If a function \(w\) of \(z\) has no break in continuity along a line, and if, further, for any point \(O'\) of the surface, where \(z = z'\), \(w(z - z')\) becomes infinitely small as the point \(O\) comes infinitely close to it, then it and all its derivatives are necessarily finite and continuous at every point in the interior of the surface.

If we set \(z - z' = \varrho e^{\varphi i}\), the assumptions about how the quantity \(w\) varies break down as follows for \(u\) and \(v\):
\[ \text{1)}\quad \frac{\partial u}{\partial x} - \frac{\partial v}{\partial y} = 0 \]
and
\[ \text{2)}\quad \frac{\partial u}{\partial y} + \frac{\partial v}{\partial x} = 0 \]
for every part of the surface \(T\);%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0040}{I}{24}\WHead{L}{24}{I. Foundations for a general theory}}%
\Folio{R-0040}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0040}{24}}%
3) the functions \(u\) and \(v\) are not discontinuous along a line;

4) for each point \(O'\), as the distance \(\varrho\) of the point \(O\) from it becomes infinitely small, so do \(\varrho u\) and \(\varrho v\);

5) for the functions \(u\) and \(v\), discontinuities that could be removed by changing their values at individual points are ruled out.

By assumptions 2), 3), 4), the integral
\[ \int\Bigl(u\,\frac{\partial x}{\partial s} - v\,\frac{\partial y}{\partial s}\Bigr)\,ds \]
extended over the entire boundary of any part of the surface \(T\) is by Art. 9, III.~\(= 0\), so the integral
\[ \int\limits_{O_o}^{O}\Bigl(u\,\frac{\partial x}{\partial s} - v\,\frac{\partial y}{\partial s}\Bigr)\,ds \]
(by Art. 9, IV.) has the same value along every line from \(O_o\) to \(O\). With \(O_o\) taken as fixed, it defines a function \(U\) of \(x\), \(y\) that is necessarily continuous except at individual points and whose derivatives—in fact, by 5), at every point—are \(\frac{\partial U}{\partial x} = u\) and \(\frac{\partial U}{\partial y} = - v\). But if we substitute these values for \(u\) and \(v\), assumptions 1), 3), 4) become the conditions of the theorem at the close of Art. 10. The function \(U\) and all its derivatives are therefore finite and continuous at every point of \(T\), and the same consequently holds for the complex function \(w = \frac{\partial U}{\partial x} - \frac{\partial U}{\partial y}\,i\) and its derivatives with respect to \(z\).

\begin{center}\RDest{hist-874}13.\end{center}

We are now to investigate what happens if we retain the other assumptions of Art. 12 but suppose that, for a particular point \(O'\) in the interior of the surface, \((z - z')\,w = \varrho e^{\varphi i}\,w\) no longer becomes infinitely small as the point \(O\) comes infinitely close. In that case \(w\) becomes infinitely large as the point \(O\) comes infinitely close to \(O'\), and we assume that if the quantity \(w\) does not remain of the same order as \(\frac{1}{\varrho}\)—that is, if their quotient does not approach a finite limit—then at least the orders of the two quantities stand in a finite ratio to each other. Thus we can specify a power of \(\varrho\) whose product with \(w\), for infinitely small \(\varrho\), either becomes infinitely%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0041}{I}{25}\WHead{R}{25}{of functions of a complex variable.}}%
\Folio{R-0041}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0041}{25}}%
small or remains finite. If \(\mu\) is the exponent of such a power and \(n\) the next greater integer, then the quantity \((z - z')^n\,w = \varrho^n\,e^{n\varphi i}\,w\) becomes infinitely small together with \(\varrho\), and so \((z - z')^{n-1}\,w\) is a function of \(z\) (since \(\frac{d(z - z')^{n-1}\,w}{dz}\) is independent of \(dz\)) that satisfies the assumptions of Art. 12 in this part of the surface and is consequently finite and continuous at the point \(O'\). Let \(a_{n-1}\) denote its value at the point \(O'\). Then \((z - z')^{n-1}\,w - a_{n-1}\) is a function that at this point is continuous and \(= 0\), and so becomes infinitely small together with \(\varrho\); from this we infer by Article 12 that \((z - z')^{n-2}\,w - \frac{a_{n-1}}{z - z'}\) is continuous at the point \(O'\). It is obvious that if we continue this procedure, subtracting an expression of the form
\[ \frac{a_1}{z - z'} + \frac{a_2}{(z - z')^2} + \Wcdots{4} + \frac{a_{n-1}}{(z - z')^{n-1}} \]
turns \(w\) into a function that remains finite and continuous at the point \(O'\).

If, then, the assumptions of Art. 12 are altered so that the function \(w\) becomes infinitely large as \(O\) comes infinitely close to a point \(O'\) in the interior of the surface \(T\), the order of this infinitely large quantity (counting a quantity that grows in inverse proportion to the distance as an infinitely large quantity of the first order) is, if finite, necessarily an integer. And if this integer is \(= m\), the function \(w\) can be made continuous at this point \(O'\) by adding a function containing \(2m\) arbitrary constants.

{\small \textls{Note.} We say that a function contains one arbitrary constant if the possible ways of determining it extend over a continuous domain of one dimension.\par}

\begin{center}\RDest{hist-890}14.\end{center}

The restrictions on the surface \(T\) in Arts. 12 and 13 are not essential to the validity of the results we have reached. Obviously any point in the interior of an arbitrary surface can be surrounded by a piece of that surface with the properties assumed there, with the sole exception of a point that is a winding point of the surface.

To investigate this case, let us imagine the surface \(T\), or an arbitrary piece of it containing an \((n - 1)\)th-order winding point \(O'\), where \(z = z' = x' + y'i\), mapped onto another plane \(\varLambda\) by means of the function%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0042}{I}{26}\WHead{L}{26}{I. Foundations for a general theory}}%
\Folio{R-0042}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0042}{26}}%
\(\zeta = (z - z')^{\frac{1}{n}}\). That is, we represent the value of the function \(\zeta = \xi + \eta i\) at the point \(O\) by a point \(\varTheta\) in this plane whose rectangular coordinates are \(\xi\), \(\eta\), and take \(\varTheta\) as the image of the point \(O\). In this way the image of this part of the surface \(T\) is a connected surface spread over \(\varLambda\) that has no winding point at the point \(\varTheta'\), the image of the point \(O'\), as we shall now show.

To fix ideas, imagine a circle drawn about the point \(O'\)\Sic{2} in the plane \(A\) with radius \(R\), and a diameter drawn parallel to the \(x\)-axis, along which \(z - z'\) will thus take real values. The piece of the surface \(T\) cut out by this circle and surrounding the winding point will then, if \(R\) is chosen sufficiently small, fall on either side of the diameter into \(n\) separate semicircular pieces of surface. On the side of the diameter where \(y - y'\) is positive, we denote these pieces of surface by \(a_1\), \(a_2 \Wdots{4} a_n\), and on the opposite side by \(a_1'\), \(a_2' \Wdots{4} a_n'\). We assume that for negative values of \(z - z'\) the pieces \(a_1\), \(a_2 \Wdots{4} a_n\) are joined in order to \(a_1'\), \(a_2' \Wdots{4} a_n'\), but for positive values to \(a_n'\), \(a_1' \Wdots{4} a_{n-1}'\), so that a point circling \(O'\) (in the requisite sense) passes in order through the surfaces \(a_1\), \(a_1'\), \(a_2\), \(a_2' \Wdots{4} a_n\), \(a_n'\) and returns through \(a_n'\) to \(a_1\); this assumption is obviously permissible. If we now introduce polar coordinates in both planes by setting \(z - z' = \varrho e^{\varphi i}\), \(\zeta = \sigma e^{\psi i}\), and choose for the mapping of the piece of surface \(a_1\) the value of \((z - z')^{\frac{1}{n}} = \varrho^{\frac{1}{n}}\,e^{\frac{\varphi}{n}i}\) that this expression takes under the assumption \(0 \mathrel{\overline{\overline{<}}} \varphi \mathrel{\overline{\overline{<}}} \pi\), then for all points of \(a_1\) we have \(\sigma \mathrel{\overline{\overline{<}}} R^{\frac{1}{n}}\) and \(0 \mathrel{\overline{\overline{<}}} \psi \mathrel{\overline{\overline{<}}} \frac{\pi}{n}\). Their images in the plane \(\varLambda\) therefore all fall in a sector extending from \(\psi = 0\) to \(\psi = \frac{\pi}{n}\) of a circle drawn about \(\varTheta'\) with radius \(R^{\frac{1}{n}}\). To each point of \(a_1\) there corresponds a single point of this sector moving continuously with it, and conversely, so the image of the surface \(a_1\) is a connected, single-sheeted surface spread over this sector. In the same way we obtain as the image of the surface \(a_1'\) a sector extending from \(\psi = \frac{\pi}{n}\) to \(\psi = \frac{2\pi}{n}\), for \(a_2\) one from \(\psi = \frac{2\pi}{n}\) to%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0043}{I}{27}\WHead{R}{27}{of functions of a complex variable.}}%
\Folio{R-0043}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0043}{27}}%
\(\psi=\frac{3\pi}{n}\), and finally for \(a'_n\) one from \(\psi=\frac{2n-1}{n}\pi\) to \(\psi=2\pi\), if we choose \(\varphi\) for each point of these surfaces in turn between \(\pi\) and \(2\pi\), \(2\pi\) and \(3\pi\) \Wdots{4} \((2n-1)\pi\) and \(2n\pi\), which can always be done in just one way. But these sectors adjoin one another in the same order as the surfaces \(a\) and \(a'\), and in such a way that the points that meet in one correspond to points that meet in the other. They can therefore be fitted together into a connected image of a piece of the surface \(T\) containing the point \(O'\), and this image is obviously a single-sheeted surface spread over the plane \(\varLambda\).

A variable quantity with a definite value for every point \(O\) also has one for every point \(\varTheta\), and conversely, since to each \(O\) there corresponds only one \(\varTheta\) and to each \(\varTheta\) only one \(O\). If, further, it is a function of \(z\), it is also a function of \(\zeta\), since if \(\frac{dw}{dz}\) is independent of \(dz\), then \(\frac{dw}{d\zeta}\) is independent of \(d\zeta\), and conversely. It follows that the theorems of Arts.~12 and 13 can be applied to all functions \(w\) of \(z\) at the winding point \(O'\) as well, if we consider them as functions of \((z-z')^{\frac{1}{n}}\). This gives the following theorem:

If a function \(w\) of \(z\) becomes infinite as \(O\) comes infinitely close to an \((n-1)\)th-order winding point \(O'\), then this infinitely large quantity is necessarily of the same order as a power of the distance whose exponent is a multiple of \(\frac{1}{n}\). If this exponent is \(=-\frac{m}{n}\), the function can be made continuous at the point \(O'\) by adding an expression of the form
\[\frac{a_1}{(z-z')^{\frac{1}{n}}}+\frac{a_2}{(z-z')^{\frac{2}{n}}}+\Wcdots{3}+\frac{a_m}{(z-z')^{\frac{m}{n}}},\]
where \(a_1, a_2 \Wdots{4} a_m\) are arbitrary complex quantities.

A corollary of this theorem is that the function \(w\) is continuous at the point \(O'\) if \((z-z')^{\frac{1}{n}}w\) becomes infinitely small as the point \(O\) comes infinitely close to \(O'\).%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0044}{I}{28}\WHead{L}{28}{I. Foundations for a general theory}}%
\Folio{R-0044}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0044}{28}}%
\begin{center}\RDest{hist-923}15.\end{center}

Let us now represent geometrically a function of \(z\) that has a definite value for each point \(O\) of the surface \(T\) spread in an arbitrary way over \(A\), and that is not constant everywhere. We represent its value \(w=u+vi\) at the point \(O\) by a point \(Q\) of the plane \(B\) whose rectangular coordinates are \(u\), \(v\). We then have the following:

I. We can regard the aggregate of the points \(Q\) as forming a surface \(S\), to each point of which there corresponds a single definite point \(O\) that moves continuously with it in \(T\).

To prove this, we obviously need show only that the position of the point \(Q\) always changes (and, generally speaking, continuously) when that of the point \(O\) changes. This is contained in the theorem:

A function \(w=u+vi\) of \(z\) cannot be constant along a line unless it is constant everywhere.

Proof: If \(w\) had a constant value \(a+bi\) along a line, then the following would be \(=0\): \(u-a\) and \(\frac{\partial(u-a)}{\partial p}\), which is \(=-\frac{\partial v}{\partial s}\), along this line, and
\[\frac{\partial^2(u-a)}{\partial x^2}+\frac{\partial^2(u-a)}{\partial y^2}\]
everywhere. So by Art.~11, I, \(u-a\), and hence, since
\[\frac{\partial u}{\partial x}=\frac{\partial v}{\partial y},\quad\frac{\partial u}{\partial y}=-\frac{\partial v}{\partial x},\]
\(v-b\) too, would have to be \(=0\) everywhere, contrary to the assumption.

II. Under the assumption made in I, there can be no connectivity between parts of \(S\) unless the corresponding parts of \(T\) are connected. Conversely, wherever there is connectivity in \(T\) and \(w\) is continuous, we can assign the surface \(S\) a corresponding connectivity.

On this assumption the boundary of \(S\) corresponds in part to the boundary of \(T\) and in part to the places of discontinuity; its interior parts, however, except at individual points, are spread everywhere sheetwise over \(B\), that is, nowhere do they split into superposed parts and nowhere do they fold over.

Since \(T\) has the corresponding connectivity everywhere, the former could obviously happen only if \(T\) split somewhere---contrary to the assumption ---; we shall now prove that the latter cannot happen.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0045}{I}{29}\WHead{R}{29}{of functions of a complex variable.}}%
\Folio{R-0045}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0045}{29}}%
We first prove that a point \(Q'\) where \(\frac{dw}{dz}\) is finite cannot lie in a fold of the surface \(S\).

Indeed, surround the point \(O'\) corresponding to \(Q'\) with a piece of the surface \(T\) of arbitrary shape and unspecified dimensions. Then (by Art.~3) we must always be able to take its dimensions so small that the shape of the corresponding part of \(S\) differs as little as we please, and hence so small that its boundary cuts out of the plane \(B\) a piece enclosing \(Q'\). But this is impossible if \(Q'\) lies in a fold of the surface \(S\).

Now \(\frac{dw}{dz}\), as a function of \(z\), can by I be \(=0\) only at individual points and, since \(w\) is continuous at the points of \(T\) under consideration, can become infinite only at the winding points of this surface; hence, etc. Q. E. D.

III. The surface \(S\) is thus a surface for which the assumptions made in Art.~5 for \(T\) hold; and on this surface the indeterminate quantity \(z\) has a single definite value at every point \(Q\), varying continuously with the position of \(Q\) in such a way that \(\frac{dz}{dw}\) is independent of the direction of the displacement. Thus, in the sense settled earlier, \(z\) is a continuous function of the variable complex quantity \(w\) on the domain of quantities represented by \(S\).

It follows further:

Let \(O'\) and \(Q'\) be two corresponding interior points of the surfaces \(T\) and \(S\), with \(z=z'\), \(w=w'\) at those points. If neither is a winding point, then as \(O\) comes infinitely close to \(O'\), \(\frac{w-w'}{z-z'}\) approaches a finite limit, and the mapping gives similarity in the smallest parts there. But if \(Q'\) is a winding point of the \((n-1)\)th order and \(O'\) one of the \((m-1)\)th order, then as \(O\) comes infinitely close to \(O'\), \(\frac{(w-w')^{\frac{1}{n}}}{(z-z')^{\frac{1}{m}}}\) approaches a finite limit, and the adjoining parts of the surface are mapped in a way that follows readily from Art.~14.

\begin{center}
*\qquad*\par
*
\end{center}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0046}{I}{30}\WHead{L}{30}{I. Foundations for a general theory}}%
\Folio{R-0046}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0046}{30}}%
\begin{center}\RDest{hist-971}16. \WMark{(\textsuperscript{5})}\end{center}

\textls{Theorem}. If \(\alpha\) and \(\beta\) are two arbitrary functions of \(x\), \(y\) for which the integral
\[\int\left[\left(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\right)^2+\left(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\right)^2\right]dT,\]
extended over all parts of the surface \(T\) spread in an arbitrary way over \(A\), has a finite value, then as we vary \(\alpha\) by adding functions that are continuous, or at most discontinuous at individual points, and that are \(=0\) at the boundary, the integral always takes a minimum value for one of these functions and, if discontinuities removable by changing values at individual points are ruled out, for only one.

We denote by \(\lambda\) an indeterminate function, continuous or at most discontinuous at individual points, which is \(=0\) at the boundary and for which the integral
\[L=\int\left(\left(\frac{\partial\lambda}{\partial x}\right)^2+\left(\frac{\partial\lambda}{\partial y}\right)^2\right)dT\]
has a finite value when extended over the whole surface, by \(\omega\) an indeterminate one of the functions \(\alpha+\lambda\), and finally by \(\varOmega\) the integral
\[\int\left[\left(\frac{\partial\omega}{\partial x}-\frac{\partial\beta}{\partial y}\right)^2+\left(\frac{\partial\omega}{\partial y}+\frac{\partial\beta}{\partial x}\right)^2\right]dT\]
extended over the whole surface. The totality of the functions \(\lambda\) forms a connected domain closed in itself, since each of these functions can pass continuously into any other, but cannot approach a function discontinuous along a line infinitely closely without \(L\) becoming infinite (Art.~17). Now for each \(\lambda\), if we set \(\omega=\alpha+\lambda\), \(\varOmega\) takes a finite value, which becomes infinite together with \(L\), varies continuously with the form of \(\lambda\), and can never fall below zero; consequently \(\varOmega\) has a minimum for at least one form of the function \(\omega\).

To prove the second part of our theorem, let \(u\) be one of the functions \(\omega\) that gives \(\varOmega\) a minimum value, and let \(h\) be an unspecified quantity constant over the whole surface, so that \(u+h\lambda\) satisfies the conditions prescribed for the function \(\omega\). The value of \(\varOmega\) for \(\omega=u+h\lambda\), for which the expression
\[\begin{aligned}
&=\quad\int\left[\left(\frac{\partial u}{\partial x}-\frac{\partial\beta}{\partial y}\right)^2+\left(\frac{\partial u}{\partial y}+\frac{\partial\beta}{\partial x}\right)^2\right]dT\\
&+2h\int\left[\left(\frac{\partial u}{\partial x}-\frac{\partial\beta}{\partial y}\right)\frac{\partial\lambda}{\partial x}+\left(\frac{\partial u}{\partial y}+\frac{\partial\beta}{\partial x}\right)\frac{\partial\lambda}{\partial y}\right]dT\\
&+h^2\int\left(\left(\frac{\partial\lambda}{\partial x}\right)^2+\left(\frac{\partial\lambda}{\partial y}\right)^2\right)dT=M+2Nh+Lh^2\quad\text{is obtained,},
\end{aligned}\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0047}{I}{31}\WHead{R}{31}{of functions of a complex variable.}}%
\Folio{R-0047}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0047}{31}}%
\noindent must then, for every \(\lambda\) (by the definition of a minimum), exceed \(M\) as soon as we take \(h\) sufficiently small. This requires, however, that \(N = 0\) for every \(\lambda\); otherwise
\[2Nh + Lh^2 = Lh^2\left(1 + \frac{2N}{Lh}\right)\]
would become negative if we took \(h\) with sign opposite to that of \(N\) and, disregarding sign, \(< \frac{2N}{L}\). The value of \(\varOmega\) for \(\omega = u + \lambda\), a form that obviously includes all possible values of \(\omega\), is therefore \(= M + L\), and so, since \(L\) is positive by its very nature, no form of the function \(\omega\) can give \(\varOmega\) a smaller value than \(\omega = u\) does.

If now \(\varOmega\) has a minimum value \(M'\) for another \(u'\) of the functions \(\omega\), the same must obviously hold for it, and we therefore have \(M' \mathrel{\overline{\overline{<}}} M\) and \(M \mathrel{\overline{\overline{<}}} M'\), hence \(M = M'\). But if we put \(u'\) in the form \(u + \lambda'\), we get for \(M'\) the expression \(M + L'\), where \(L'\) denotes the value of \(L\) for \(\lambda = \lambda'\), and the equation \(M = M'\) gives \(L' = 0\). This is possible only if
\[\frac{\partial\lambda'}{\partial x} = 0,\quad \frac{\partial\lambda'}{\partial y} = 0\]
in all parts of the surface; thus wherever \(\lambda'\) is continuous, this function necessarily has a constant value and, since it is \(= 0\) at the boundary and is not discontinuous along a line, can differ from zero at most at individual points. Two of the functions \(\omega\) that give \(\varOmega\) a minimum value can therefore differ only at individual points, and if all discontinuities that can be removed by changing values at individual points are eliminated from the function \(u\), it is completely determined.

\begin{center}\RDest{hist-1002}17.\end{center}

It remains to prove that \(\lambda\) cannot, without \(L\) ceasing to be finite, approach infinitely closely a function \(\gamma\) that is discontinuous along a line. That is, if we require the function \(\lambda\) to agree with \(\gamma\) outside a part of the surface \(T'\) enclosing the line of discontinuity, we can always take \(T'\) so small that \(L\) must exceed any given quantity \(C\).

We take \(s\) and \(p\) in their usual sense relative to the line of discontinuity and, at an unspecified \(s\), count the curvature as positive if the line is convex on the side where \(p\) is positive.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0048}{I}{32}\WHead{L}{32}{I. Foundations for a general theory}}%
\Folio{R-0048}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0048}{32}}%
Let \(\varkappa\) denote the curvature, \(p_1\) the value of \(p\) at the boundary of \(T'\) on the positive side, \(p_2\) its value on the negative side, and \(\gamma_1\) and \(\gamma_2\) the corresponding values of \(\gamma\). Now take any continuously curved part of this line. The part of \(T'\) lying between the normals at its endpoints, if it does not extend as far as the centers of curvature, contributes to \(L\) the amount
\[\int ds\int\limits_{p_2}^{p_1} dp\,(1 - \varkappa p)\left[\left(\frac{\partial\lambda}{\partial p}\right)^2 + \left(\frac{\partial\lambda}{\partial s}\right)^2\frac{1}{(1 - \varkappa p)^2}\right];\]
but when \(\lambda\) has the fixed limiting values \(\gamma_1\) and \(\gamma_2\), the least value of the expression
\[\int\limits_{p_2}^{p_1}\left(\frac{\partial\lambda}{\partial p}\right)^2(1 - \varkappa p)\,dp\]
is found by the usual rules to be
\[= \frac{(\gamma_1 - \gamma_2)^2\varkappa}{\log(1 - \varkappa p_2) - \log(1 - \varkappa p_1)}.\]
Consequently, however we choose \(\lambda\) within \(T'\), that contribution necessarily satisfies
\[> \int\frac{(\gamma_1 - \gamma_2)^2\varkappa\,ds}{\log(1 - \varkappa p_2) - \log(1 - \varkappa p_1)}.\]
The function \(\gamma\) would be continuous at \(p = 0\) if the greatest value that \((\gamma_1 - \gamma_2)^2\) can take for \(\pi_1 > p_1 > 0\) and \(\pi_2 < p_2 < 0\) became infinitely small together with \(\pi_1 - \pi_2\). Hence for each value of \(s\) we can choose a finite quantity \(m\) so that, however small we take \(\pi_1 - \pi_2\), there are always values of \(p_1\) and \(p_2\) within the bounds expressed by \(\pi_1 > p_1 \geq 0\) and \(\pi_2 < p_2 \mathrel{\overline{\overline{<}}} 0\) (where the equalities exclude each other) for which \((\gamma_1 - \gamma_2)^2 > m\). Now choose arbitrarily, under the earlier restrictions, a shape for \(T'\) by giving \(p_1\) and \(p_2\) definite values \(P_1\) and \(P_2\), and let \(a\) denote the value of the integral
\[\int\frac{m\varkappa\,ds}{\log(1 - \varkappa P_2) - \log(1 - \varkappa P_1)}\]
taken over the part of the line of discontinuity under consideration. Then we can obviously ensure that
\[\int\frac{(\gamma_1 - \gamma_2)^2\varkappa\,ds}{\log(1 - \varkappa p_2) - \log(1 - \varkappa p_1)} > C\]
by choosing \(p_1\) and \(p_2\) for each value of \(s\) so that the inequalities%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0049}{I}{33}\WHead{R}{33}{of functions of a complex variable.}\WSig{\textsc{Riemann}'s collected mathematical works.}{3}}%
\Folio{R-0049}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0049}{33}}%
\[p_1 < \frac{1 - (1 - \varkappa P_1)^{\frac{a}{C}}}{\varkappa},\quad p_2 > \frac{1 - (1 - \varkappa P_2)^{\frac{a}{C}}}{\varkappa}\ \text{ and }\ (\gamma_1 - \gamma_2)^2 > m\]
are satisfied. But this means that no matter how we choose \(\lambda\) within \(T'\), the part of \(L\) contributed by the piece of \(T'\) in question, and all the more \(L\) itself, is \(> C\), Q. E. D. \WMark{(\textsuperscript{6})}

\begin{center}\RDest{hist-1033}18.\end{center}

By Art. 16, for the function \(u\) determined there and for any of the functions \(\lambda\), we have
\[N = \int\left[\left(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\right)\frac{\partial\lambda}{\partial x} + \left(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\right)\frac{\partial\lambda}{\partial y}\right]dT,\]
which, taken over the whole surface \(T\), is \(= 0\). We shall now draw further conclusions from this equation.

If we cut out of the surface \(T\) a piece \(T'\) enclosing the places of discontinuity of \(u\), \(\beta\), \(\lambda\), we can use Arts. 7 and 8 to find the part of \(N\) contributed by the remaining piece \(T''\). Putting \(\left(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\right)\lambda\) for \(X\) and \(\left(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\right)\lambda\) for \(Y\) gives
\[= -\int\lambda\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\right)dT - \int\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)\lambda\,ds.\]
Because of the boundary condition imposed on the function \(\lambda\), the part of
\[\int\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)\lambda\,ds\]
that comes from the piece of boundary shared by \(T''\) and \(T\) is equal to 0, so we can think of \(N\) as made up of the integral
\[-\int\lambda\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\right)dT\]
over \(T''\) and
\[\int\left[\left(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\right)\frac{\partial\lambda}{\partial x} + \left(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\right)\frac{\partial\lambda}{\partial y}\right]dT + \int\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)\lambda\,ds\]
over \(T'\).

Obviously, if \(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\) differed from 0 in any part of the surface \(T\), then \(N\) would also take a value different from 0 as soon as we chose \(\lambda\), as we are free to do, to be 0 within \(T'\) and such that within \(T''\) the expression \(\lambda\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\right)\) everywhere had%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0050}{I}{34}\WHead{L}{34}{I. Foundations for a general theory}}%
\Folio{R-0050}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0050}{34}}%
the same sign. But if \(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2}\) is \(= 0\) in every part of \(T\), then the part of \(N\) contributed by \(T''\) vanishes for every \(\lambda\), and the condition \(N = 0\) then shows that the parts relating to the places of discontinuity become \(= 0\).

For the functions \(\frac{\partial u}{\partial x} - \frac{\partial\beta}{\partial y}\), \(\frac{\partial u}{\partial y} + \frac{\partial\beta}{\partial x}\), then, if we set the first \(= X\) and the second \(= Y\), we not only have, generally speaking, the equation
\[\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y} = 0,\]
but over the entire boundary of any part of \(T\) we also have
\[\int\left(X\frac{\partial x}{\partial p} + Y\frac{\partial y}{\partial p}\right)ds = 0,\]
provided this expression has a definite value at all.

So if the surface \(T\) is multiply connected and we decompose it (by Art. 9, V) by cross-cuts into a simply connected surface \(T^*\), the integral
\[-\int\limits_{O_o}^{O}\left(\frac{\partial u}{\partial p} + \frac{\partial\beta}{\partial s}\right)ds\]
has the same value along every line from \(O_o\) to \(O\) in the interior of \(T^*\). With \(O_o\) taken as fixed, it defines a function of \(x\), \(y\) that varies continuously everywhere in \(T^*\) and undergoes the same change on both sides along a cross-cut. Adding this function \(\nu\) to \(\beta\) gives us a function \(v = \beta + \nu\) whose derivatives are \(\frac{\partial v}{\partial x} = -\frac{\partial u}{\partial y}\) and \(\frac{\partial v}{\partial y} = \frac{\partial u}{\partial x}\).

We therefore have the following

Theorem. If in a connected surface \(T\), decomposed by cross-cuts into a simply connected surface \(T^*\), a complex function \(\alpha + \beta i\) of \(x\), \(y\) is given for which
\[\int\left[\left(\frac{\partial\alpha}{\partial x} - \frac{\partial\beta}{\partial y}\right)^2 + \left(\frac{\partial\alpha}{\partial y} + \frac{\partial\beta}{\partial x}\right)^2\right]dT\]
has a finite value when extended over the whole surface, then it can always, and in only one way, be turned into a function of \(z\) by adding a function \(\mu + \nu i\) of \(x\), \(y\) that satisfies the following conditions:

1) \(\mu\) is \(= 0\) at the boundary, or at any rate differs from that value only at individual points; \(\nu\) is given arbitrarily at one point,%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0051}{I}{35}\WHead{R}{35}{of functions of a complex variable.}\WSig{}{3*}}%
\Folio{R-0051}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0051}{35}}%
2) the changes in \(\mu\) in \(T\) and in \(\nu\) in \(T^{*}\) are discontinuous only at individual points, and only in such a way that
\[\int\left[\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right]dT\;\;\text{and}\int\left[\left(\frac{\partial\nu}{\partial x}\right)^{2}+\left(\frac{\partial\nu}{\partial y}\right)^{2}\right]dT\]
remain finite when taken over the whole surface, and the latter changes are the same on both sides along the cross-cuts.

That these conditions suffice to determine \(\mu+\nu i\) follows from the fact that \(\mu\), which determines \(\nu\) up to an additive constant, always gives at the same time a minimum of the integral \(\varOmega\), for if we set \(u=\alpha+\mu\), we obviously have \(N=0\) for every \(\lambda\). By Art. 16, this property can belong to only one function.

\begin{center}
\RDest{hist-1085}19.
\end{center}

The principles on which the theorem at the close of the preceding Art. rests open the way to investigating \textls{particular} functions of a variable complex quantity (independently of an expression for them).

To get our bearings in this field, it will help to estimate how many conditions we need to determine such a function within a given domain of quantities.

To begin\Sic{3} with a particular case, if the surface spread over \(A\) that represents this domain of quantities is simply connected, the function \(w=u+vi\) of \(z\) can be determined under the following conditions:

1) A value is given for \(u\) at every boundary point; for an infinitely small change in position it changes by an infinitely small quantity of the same order, but otherwise varies arbitrarily\WMark{*)}\PrintNote{R-0051-1}{35}{\WMark{*)}\, In themselves the changes of this value are subject only to the restriction that it not be discontinuous along a \textls{part} of the boundary; we impose a further restriction only to avoid going into needless detail here.};

2) The value of \(v\) is given arbitrarily at any one point;

3) The function is to be finite and continuous at every point.

But these conditions determine it completely.

Indeed, this follows from the theorem of the preceding Art. if we choose \(\alpha+\beta i\), as we can always do, so that \(\alpha\) equals the given value at the boundary, and throughout the surface every infinitely small change of position produces a change in \(\alpha+\beta i\) that is infinitely small of the same order.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0052}{I}{36}\WHead{L}{36}{I. Foundations for a general theory}}%
\Folio{R-0052}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0052}{36}}%
Generally speaking, then, \(u\) on the boundary can be given as an entirely arbitrary function of \(s\), and this determines \(v\) everywhere as well. Conversely, however, \(v\) can be chosen arbitrarily at every boundary point, and the value of \(u\) then follows. The freedom to choose the values of \(w\) on the boundary therefore extends over a manifold of one dimension for each boundary point, and to determine them completely requires one equation for each boundary point. It is not essential, though, that each of these equations concern only the value of one component at a single boundary point. We can also determine the values by giving, for each boundary point, one equation that contains both components and whose form varies continuously with the position of the point. Or we can do so for several parts of the boundary at once, by assigning to each point of one of these parts \(n-1\) definite points, one from each of the other parts, and giving for each such set of \(n\) points \(n\) equations that vary continuously with their position and apply to them jointly. These conditions, which together form a continuous manifold and are expressed by equations between arbitrary functions, will, however, generally speaking, still have to be restricted or supplemented by individual equations of condition—equations for arbitrary constants—if they are to be admissible and sufficient for determining a function continuous everywhere in the interior of the domain of quantities. For our estimate is obviously not precise enough to account for these constants.

When the domain over which the quantity \(z\) varies is represented by a multiply connected surface, these considerations undergo no essential change, for by applying the theorem in Art. 18 we get a function of the same kind as before apart from its changes on crossing the cross-cuts—changes that can be made \(=0\) if the boundary conditions contain as many available constants as there are cross-cuts.

The case where we dispense with continuity along a line in the interior comes under the preceding case if we consider this line a cut in the surface.

Finally, if we allow a break in continuity at an individual point, and hence, by Art. 12, allow the function to become infinite there, then, while keeping the other assumptions of our initial case, we may prescribe for that point any function of \(z\) whose subtraction is to make the function to be determined continuous%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0053}{I}{37}\WHead{R}{37}{of functions of a complex variable.}}%
\Folio{R-0053}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0053}{37}}%
; but this determines it completely. For if we take the quantity \(\alpha+\beta i\) in an arbitrarily small circle drawn around the point of discontinuity to be equal to the given function, and elsewhere choose it as prescribed before, then the integral
\[\int\left(\left(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\right)^{2}+\left(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\right)^{2}\right)dT\]
taken over this circle is \(=0\), and taken over the rest is equal to a finite quantity. We can therefore apply the theorem of the preceding Art. and so arrive at a function with the required properties. From this, with the help of the theorem in Art. 13, we can infer that, in general, if the function is allowed to become infinitely large of order \(n\) at an individual point of discontinuity, \(2n\) constants become available.

When represented geometrically (by Art. 15), a function \(w\) of a complex quantity \(z\) varying within a given domain of quantities of two dimensions gives an image \(S\) covering \(B\) of a given surface \(T\) covering \(A\), the two being similar to one another in their smallest parts except at individual points. The conditions just found to be sufficient and necessary to determine the function concern its value either at boundary points or at points of discontinuity. Thus (Art. 15) they all appear as conditions on the position of the boundary of \(S\), and give one equation of condition for each boundary point. If each of them concerns only one boundary point, they are represented by a family of curves, one of which is the geometric locus for each boundary point. If two boundary points moving continuously together are jointly subject to two equations of condition, this establishes a dependence between two parts of the boundary such that, if the position of one is assumed arbitrarily, the position of the other follows. A geometric meaning for other forms of the equations of condition follows in a similar way, but we will not pursue this further.

\begin{center}
\RDest{hist-1127}20.
\end{center}

The introduction of complex quantities into mathematics has its origin and immediate purpose in the theory of simple\WMark{*)}\PrintNote{R-0053-1}{37}{\WMark{*)}\, The elementary operations we consider here are addition and subtraction, multiplication and division, integration and differentiation; we regard a law of dependence as \textls{simpler} the fewer elementary operations it takes to determine the dependence. In fact, every function used so far in analysis can be defined by a finite number of these operations.} laws of dependence between variable quantities, as expressed by%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0054}{I}{38}\WHead{L}{38}{I. Foundations for a general theory}}%
\Folio{R-0054}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0054}{38}}%
operations on quantities. For when we apply these laws of dependence more widely, giving complex values to the variable quantities to which they apply, a harmony and regularity that would otherwise remain hidden come to light. The cases in which this has been done still cover only a small domain—they can almost all be reduced to those laws of dependence between two variable quantities in which one is either an algebraic\WMark{*)}\PrintNote{R-0054-1}{38}{\WMark{*)}\, That is, when an algebraic equation holds between the two.} function of the other or a function whose derivative is an algebraic function—but nearly every step taken here has not only given the results found without the aid of complex quantities a simpler, more unified form, but also opened the way to new discoveries. The history of investigations of algebraic functions, circular or exponential functions, and elliptic and Abelian functions bears this out.

Let us briefly indicate what our investigation has yielded for the theory of such functions.

Earlier methods of treating these functions always took an \textls{expression} for the function as its definition, giving its value for \textls{every} value of its argument. Our investigation has shown that, because of the general character of a function of a variable complex quantity, some of the data that determine it in a definition of this kind follow from the rest, and the data have been reduced to those needed to determine the function. This makes it considerably easier to treat these functions. For example, to prove that two expressions for the same function were equal, one used to have to transform one into the other, that is, show that they agreed for every value of the variable quantity; now it is enough to show that they agree over a much smaller range.

A theory of these functions on the foundations laid here would fix the form of the function (that is, its value for every value of its argument) independently of any way of determining it by operations on quantities: it would add to the general concept of a function of a variable complex quantity only the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0055}{I}{39}\WHead{R}{39}{of functions of a complex variable.}}%
\Folio{R-0055}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0055}{39}}%
characteristics needed to determine the function, and then go on to the different expressions the function admits. The common character of a kind of function expressed in similar ways by operations on quantities then appears in the form of the boundary and discontinuity conditions imposed on them. If, for example, the domain over which the quantity \(z\) varies is extended once or several times over the whole infinite plane \(A\), and the function is allowed discontinuities within it only at individual points, and there only by becoming infinite to a finite order (where for infinite \(z\) we count this quantity itself as an infinitely large quantity of the first order, but for every finite value \(z'\) of it we count \(\frac{1}{z-z'}\) as such a quantity), then the function is necessarily algebraic, and conversely every algebraic function satisfies this condition.

We shall not, however, develop this theory now. It is meant, as we have said, to bring to light simple laws of dependence determined by operations on quantities, and for the present we are leaving the expression of a function out of account.

For the same reason we shall not show here either that our theorems can serve as the foundations of a \textls{general} theory of these laws of dependence. That would require proving that the concept of a function of a variable complex quantity on which we have based our investigation coincides completely with that of a dependence expressible by operations on quantities\WMark{*)}\PrintNote{R-0055-1}{39}{\WMark{*)}\, This means any dependence that can be expressed by a finite or infinite number of the four simplest operations of calculation, addition and subtraction, multiplication and division. The expression operations on quantities, as opposed to operations on numbers, is meant to indicate those operations of calculation in which the commensurability of the quantities does not matter.}. (\textsuperscript{7})

\begin{center}
\RDest{hist-1155}21.
\end{center}

To illustrate our general theorems, however, it will be useful to give a worked-out example of their application.

The application indicated in the preceding Art., although it was the one we had principally in mind when we formulated these theorems, is after all only a special one. For if the dependence is governed by a finite number of the operations on quantities we considered elementary there, the function contains only a finite number of parameters. The consequence for the form of a system of mutually independent boundary and discontinuity conditions that%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0056}{I}{40}\WHead{L}{40}{I. Foundations for a general theory}}%
\Folio{R-0056}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0056}{40}}%
suffice to determine the function is that conditions to be chosen arbitrarily at every point along a line cannot occur among them at all. For our present purpose, therefore, it seemed better not to choose an example of that kind, but one in which the function of the complex variable depends on an arbitrary function.

To make this example easier to visualize and formulate, we cast it in the geometric form used at the close of Art. 19. It then becomes an investigation into whether we can give an image of a given surface that is connected, is similar to the surface in its smallest parts, and has a given shape. Thus, in the terms used above, a locus curve is given for each boundary point of the image, the same one for all of them, and in addition (Art. 5) the sense of its boundary and its winding points are given. We confine ourselves to solving this problem in the case where to each point of either surface there is to correspond just one point of the other and the surfaces are simply connected. In that case the solution is contained in the following theorem.

Two given simply connected flat surfaces can always be put in correspondence so that to each point of one there corresponds a single point of the other moving continuously with it, and their corresponding smallest parts are similar. And for one interior point and one boundary point the corresponding point can be given arbitrarily; this, however, determines the correspondence at every point.

If two surfaces \(T\) and \(R\) are put in correspondence with a third \(S\) so that their corresponding smallest parts are similar, this gives a correspondence between the surfaces \(T\) and \(R\) for which the same obviously holds. The problem of putting any two surfaces in correspondence so that there is similarity in their smallest parts is thus reduced to that of mapping an arbitrary surface onto one fixed surface with similarity in the smallest parts. Accordingly, if we draw in the plane \(B\) a circle \(K\) of radius 1 about the point where \(w=0\), to prove our theorem we need only show the following: an arbitrary simply connected surface \(T\) covering \(A\) can always be mapped onto the circle \(K\) so that the image is connected and similar to the surface in its smallest parts, and there is only one such mapping in which the center corresponds to an arbitrarily given interior point \(O_0\) and an arbitrarily given point of the circumference corresponds to an arbitrarily given boundary point \(O'\) of the surface \(T\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0057}{I}{41}\WHead{R}{41}{of functions of a complex variable.}}%
\Folio{R-0057}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0057}{41}}%
We use corresponding indices to denote the particular values of \(z\), \(Q\) for the points \(O_0\), \(O'\), and draw in \(T\) an arbitrary circle \(\varTheta\) centered at \(O_0\) that does not reach the boundary of \(T\) and contains no winding point. If we introduce polar coordinates by setting \(z-z_0=re^{\varphi i}\), the function becomes \(\log(z-z_0)=\log r+\varphi i\). The real value therefore varies continuously throughout the circle except at the point \(O_0\), where it becomes infinite. If, however, of the possible values of \(\varphi\) we choose the smallest positive one everywhere, the imaginary value is 0 on one side of the radius along which \(z-z_0\) takes positive real values, and \(2\pi\) on the other, but then varies continuously at all other points. This radius can obviously be replaced by an entirely arbitrary line \(l\) drawn from the center to the circumference, so that the function \(\log(z-z_0)\), on the passage of the point \(O\) from the negative side of the line (that is, where by Art. 8 \(p\) becomes negative) to the positive side, undergoes a sudden decrease of \(2\pi i\), but otherwise varies continuously with the position of the point throughout the circle \(\varTheta\). Now let us take the complex function \(\alpha+\beta i\) of \(x\), \(y\) to be \(=\log(z-z_0)\) in the circle \(\varTheta\) and, extending \(l\) arbitrarily to the boundary, choose it outside the circle so that it \begin{itemize} \item[1)] is \(=\log(z-z_0)\) on the circumference of \(\varTheta\) and purely imaginary on the boundary of \(T\), \item[2)] on passing from the negative to the positive side of the line \(l\) changes by \(-2\pi i\), but otherwise, for every infinitely small change of position, changes by an infinitely small quantity of the same order, \end{itemize} \noindent as will always be possible. Then the integral
\[
\int\Bigl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^2+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^2\Bigr)\,dT,
\]
has value zero when extended over \(\varTheta\) and a finite value when extended over the whole of the remainder. Hence we can turn \(\alpha+\beta i\) into a function \(t=m+ni\) of \(z\) by adding a continuous function of \(x\), \(y\) that is determined up to a purely imaginary constant remainder and is purely imaginary at the boundary. The real part \(m\) of this function is \(=0\) at the boundary, \(=-\infty\) at the point \(O_0\), and varies continuously throughout the rest of \(T\). For each value \(a\) of \(m\) between 0 and \(-\infty\), \(T\) is therefore divided by a line on which \(m=a\) into parts where \(m<a\) and which contain \(O_0\) in their interior, on the one hand, and on the other into parts where \(m>a\) and whose%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0058}{I}{42}\WHead{L}{42}{I. Foundations for a general theory}}%
\Folio{R-0058}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0058}{42}}%
boundary is formed partly by the boundary of \(T\) and partly by lines on which \(m=a\). The order of connectivity of the surface \(T\) is either left unchanged or lowered by this division; since this order is \(=-1\), the surface therefore falls either into two pieces of order of connectivity 0 and \(-1\), or into more than two pieces. But the latter is impossible, because in at least one of these pieces \(m\) would then have to be finite and continuous everywhere and constant in all parts of the boundary. Hence it would have to take a constant value in a part of the surface, or have a maximum or minimum value somewhere—at a point or along a line—contrary to Art. 11, III. The points where \(m\) is constant therefore form lines that return into themselves and are simple throughout, bounding a piece that contains the point \(O_0\). And \(m\) necessarily decreases inward, so that in a positive circuit (where \(s\) increases according to Art. 8) \(n\) always increases wherever it is continuous; and since only in crossing from the negative to the positive side of the line \(l\) does it change suddenly by \(-2\pi\)\WMark{*)}\PrintNote{R-0058-1}{42}{\WMark{*)}\, Since the line \(l\) leads from a point in the interior of the piece to a point outside it, if it intersects the boundary of the piece several times, it must pass from inside to outside once more than from outside to inside, so the sum of the sudden changes in \(n\) during a positive circuit is always \(=-2\pi\).}, it takes each value between 0 and \(2\pi\) once, apart from a multiple of \(2\pi\). If we now set \(e^t=w\), \(e^m\) and \(n\) are the polar coordinates of the point \(Q\) relative to the center of the circle \(K\). The totality of the points \(Q\) then obviously forms a surface \(S\) spread in a single sheet everywhere over \(K\); its point \(Q_0\) falls at the center of the circle, while the point \(Q'\) can be moved, using the constant still available in \(n\), to an arbitrarily given point of the circumference. Q. E. D.

If the point \(O_0\) is an \((n-1)\)th-order winding point, we need only replace \(\log(z-z_0)\) by \(\frac{1}{n}\log(z-z_0)\) to reach our goal by quite similar arguments; the rest of the argument, however, is readily supplied from Art. 14.

\begin{center}
\RDest{hist-1198}22.
\end{center}

We shall not carry out the investigation of the preceding Art. in full for the more general case in which a single point of one surface%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0059}{I}{43}\WHead{R}{43}{of functions of a complex variable.}}%
\Folio{R-0059}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0059}{43}}%
is to correspond to several points of the other and the surfaces are not assumed to be simply connected, all the more since, from a geometric point of view, our whole investigation could have been carried out in a more general form. The restriction to flat surfaces spread sheetwise except at individual points is not essential to the investigation; rather, the problem of mapping an arbitrarily given surface onto another arbitrarily given surface with similarity in the smallest parts admits a quite similar treatment. On this subject we shall content ourselves with referring to two papers by \textls{Gauss}, the one cited in Art.~3 and the disquis.\ gen.\ circa superf.\ art.~13.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0060}{I}{44}\WHead{N}{}{}}%
\Folio{R-0060}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0060}{44}}%
\begin{center}\Large\textls{Contents.}\WMark{*)}\PrintNote{R-0060-1}{44}{\WMark{*)}\, This outline of the contents is almost entirely Riemann's own.}\end{center}

\noindent\hfill{\scriptsize Page}

\noindent\hangindent=2em\hangafter=1\RJump{hist-295}{\makebox[2em][r]{1.\ }A variable complex quantity \(w = u + vi\) is called a function of another variable quantity \(z = x + yi\) if it changes with it in such a way that \(\dfrac{dw}{dz}\) is independent of \(dz\). The reason for this definition is that this is always the case when the dependence of the quantity \(w\) on \(z\) is given by an analytic expression}\RDots\makebox[2em][r]{\RNum{hist-295}{3}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-335}{\makebox[2em][r]{2.\ }The values of the variable complex quantities \(z\) and \(w\) are represented by the points \(O\) and \(Q\) of two planes \(A\) and \(B\), and their dependence on one another as a mapping of one plane onto the other.}\RSpace\makebox[2em][r]{\RNum{hist-335}{5}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-343}{\makebox[2em][r]{3.\ }If the dependence is such (Art.~1) that \(\dfrac{dw}{dz}\) is independent of \(dz\), the original and its image are similar in their smallest parts}\RDots\makebox[2em][r]{\RNum{hist-343}{5}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-367}{\makebox[2em][r]{4.\ }The condition that \(\dfrac{dw}{dz}\) is independent of \(dz\) is identical with the following: \(\dfrac{\partial u}{\partial x} = \dfrac{\partial v}{\partial y}\), \(\dfrac{\partial u}{\partial y} = -\dfrac{\partial v}{\partial x}\cdot\) From these we get \(\dfrac{\partial^2 u}{\partial x^2} + \dfrac{\partial^2 u}{\partial y^2} = 0\), \(\dfrac{\partial^2 v}{\partial x^2} + \dfrac{\partial^2 v}{\partial y^2} = 0\)}\RDots\makebox[2em][r]{\RNum{hist-367}{6}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-395}{\makebox[2em][r]{5.\ }As the locus of the point \(O\) we take, instead of the plane \(A\), a bounded surface \(T\) spread out over it. Winding points of this surface.}\RSpace\makebox[2em][r]{\RNum{hist-395}{7}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-425}{\makebox[2em][r]{6.\ }On the connectivity of a surface}\RDots\makebox[2em][r]{\RNum{hist-425}{9}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-513}{\makebox[2em][r]{7.\ }The integral \(\displaystyle\int\Bigl(\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y}\Bigr)\,dT\), taken over the whole surface \(T\), equals \(-\int(X\cos\xi + Y\cos\eta)\,ds\) taken over its whole boundary if \(X\) and \(Y\) are any functions of \(x\) and \(y\) that are continuous at all points of \(T\)}\RDots\makebox[2em][r]{\RNum{hist-513}{12}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-567}{\makebox[2em][r]{8.\ }Introduction of the coordinates \(s\) and \(p\) of the point \(O\) with respect to an arbitrary line. The signs of \(ds\) and \(dp\) are made to depend on each other in such a way that \(\dfrac{\partial x}{\partial s} = \dfrac{\partial y}{\partial p}\)}\RDots\makebox[2em][r]{\RNum{hist-567}{14}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-593}{\makebox[2em][r]{9.\ }Application of the theorem in Art.~7 to the case in which}
\[\frac{\partial X}{\partial x} + \frac{\partial Y}{\partial y} = 0\]
\RJump{hist-593}{in all parts of the surface}\RDots\makebox[2em][r]{\RNum{hist-593}{15}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-705}{\makebox[2em][r]{10.\ }Conditions under which a function \(u\) that, generally speaking, satisfies the equation \(\dfrac{\partial^2 u}{\partial x^2} + \dfrac{\partial^2 u}{\partial y^2} = 0\) is finite and continuous, together with all its derivatives, everywhere in the interior of a surface \(T\) that covers \(A\) simply}\RDots\makebox[2em][r]{\RNum{hist-705}{18}}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0061}{I}{45}\WHead{R}{45}{Contents.}}%
\Folio{R-0061}{Works\enspace / \enspace I}{rie-contents}{\PrintNumber{R-0061}{45}}%
\noindent\hfill{\scriptsize Page}

\noindent\hangindent=2em\hangafter=1\RJump{hist-791}{\makebox[2em][r]{11.\ }Properties of such a function}\RDots\makebox[2em][r]{\RNum{hist-791}{21}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-842}{\makebox[2em][r]{12.\ }Conditions under which a function \(w\) of \(z\) is finite and continuous, together with all its derivatives, everywhere in the interior of a simply connected surface \(T\) that covers \(A\) simply}\RDots\makebox[2em][r]{\RNum{hist-842}{23}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-874}{\makebox[2em][r]{13.\ }Discontinuities of such a function at an interior point}\RDots\makebox[2em][r]{\RNum{hist-874}{24}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-890}{\makebox[2em][r]{14.\ }Extension of the theorems of Arts.~12 and 13 to points in the interior of an arbitrary plane surface}\RDots\makebox[2em][r]{\RNum{hist-890}{25}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-923}{\makebox[2em][r]{15.\ }General properties of the mapping of a surface \(T\) spread out in the plane \(A\) onto a surface \(S\) spread out in the plane \(B\), by which the values of a function \(w\) of \(z\) are represented geometrically.}\RSpace\makebox[2em][r]{\RNum{hist-923}{28}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-971}{\makebox[2em][r]{16.\ }When \(\alpha\) is changed by functions that are continuous, or discontinuous only at individual points, and are \(= 0\) on the boundary, the integral \(\displaystyle\int\biggl[\Bigl(\frac{\partial\alpha}{\partial x} - \frac{\partial\beta}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial\alpha}{\partial y} + \frac{\partial\beta}{\partial x}\Bigr)^2\biggr]\,dT\), taken over the whole surface \(T\), always has a minimum value for one of them, and for only one if we exclude discontinuities that can be removed by changes at individual points}\RDots\makebox[2em][r]{\RNum{hist-971}{30}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1002}{\makebox[2em][r]{17.\ }Proof, by the method of limits, of a theorem assumed in the preceding Art.}\RDots\makebox[2em][r]{\RNum{hist-1002}{31}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1033}{\makebox[2em][r]{18.\ }Let an arbitrary connected plane surface \(T\) be cut by cross-cuts into a simply connected surface \(T^*\), and let a function \(\alpha + \beta i\) of \(x\), \(y\) be given on it for which}
\[\int\biggl[\Bigl(\frac{\partial\alpha}{\partial x} - \frac{\partial\beta}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial\alpha}{\partial y} + \frac{\partial\beta}{\partial x}\Bigr)^2\biggr]\,dT,\]
\RJump{hist-1033}{taken over the whole surface, is finite. Then it can always be turned into a function of \(z\), and in only one way, by adding a function \(\mu + \nu i\) of \(x\), \(y\) that satisfies these conditions: 1) \(\mu\) is \(= 0\) on the boundary, and \(\nu\) is given at one point. 2) The changes of \(\mu\) in \(T\) and of \(\nu\) in \(T^*\) are discontinuous only at individual points, and only in such a way that} \RJump{hist-1033}{\(\displaystyle\int\biggl[\Bigl(\frac{\partial\mu}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial\mu}{\partial y}\Bigr)^2\biggr]\,dT\) and \(\displaystyle\int\biggl[\Bigl(\frac{\partial\nu}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial\nu}{\partial y}\Bigr)^2\biggr]\,dT\), taken over the whole surface, remain finite, and the latter changes are the same on both sides of the cross-cuts}\RDots\makebox[2em][r]{\RNum{hist-1033}{33}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1085}{\makebox[2em][r]{19.\ }Estimate of the conditions that are sufficient and necessary to determine a function of a complex argument within a given domain of quantities}\RDots\makebox[2em][r]{\RNum{hist-1085}{35}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1127}{\makebox[2em][r]{20.\ }The earlier way of determining a function, by operations on quantities, contains superfluous elements. The considerations carried out here reduce the data that determine a function to what is necessary}\RDots\makebox[2em][r]{\RNum{hist-1127}{37}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1155}{\makebox[2em][r]{21.\ }Two given simply connected surfaces can always be related to one another in such a way that to every point of one there corresponds one point of the other, which moves continuously with it, and that their corresponding smallest parts are similar. For one interior point and for one boundary point the corresponding point can be given arbitrarily. This determines the relation for all points}\RDots\makebox[2em][r]{\RNum{hist-1155}{39}}

\noindent\hangindent=2em\hangafter=1\RJump{hist-1198}{\makebox[2em][r]{22.\ }Concluding remarks}\RDots\makebox[2em][r]{\RNum{hist-1198}{42}}

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0062,level=1]{Notes to I}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0062}{I-Notes}{46}\WHead{N}{}{}}%
\Folio{R-0062}{Works\enspace / \enspace I, notes}{rie-contents}{\PrintNumber{R-0062}{46}}%
\begin{center}
{\Large\textls{Notes.}}
\end{center}

(1) (On page 3.) In Riemann's papers we find the following addition to this passage:

“By the expression ‘the quantity \(w\) varies continuously with \(z\) between the limits \(z = a\) and \(z = b\)’ we mean that in this interval every infinitely small change in \(z\) is matched by an infinitely small change in \(w\), or, to put it more concretely, that for any given quantity \(\varepsilon\) one can always choose the quantity \(\alpha\) so that within an interval for \(z\) smaller than \(\alpha\) the difference between any two values of \(w\) is never greater than \(\varepsilon\). Continuity of a function thus entails that it is finite throughout, even when this is not expressly stated.”

(2) (On page 8.) Unless there is a slip here, the expression “from left to right” is used in the opposite of its usual sense, in which the direction of the circuit is judged from the standpoint of an observer stationed at the center who follows the point with their eyes as it goes around.

(3) (On page 18.) The following example may help explain this passage, whose wording is a little obscure:

\begin{center}
\setlength{\unitlength}{1.1pt}
\begin{picture}(158,112)
\moveto(0,0)\lineto(0,112)\lineto(158,112)\lineto(158,0)\closepath
\moveto(123.7,70)\curveto(119.1,89.9)(94,101.2)(67.7,95.1)\curveto(41.4,89)(23.7,67.9)(28.3,48)\curveto(32.9,28.1)(58,16.8)(84.3,22.9)\curveto(110.6,29)(128.3,50.1)(123.7,70)\closepath
\fillpath
\moveto(70,62)\curveto(70,70)(56,71)(50,63)\curveto(45,56)(52,42)(62,43)\curveto(70,45)(71,55)(70,62)\closepath
\fillpath
\moveto(96,64)\curveto(96,71)(101,77)(105,76)\curveto(109,75)(107,66)(102,60)\curveto(98,55)(95,56)(96,64)\closepath
\fillpath
\Line(70,62)(96,64)
\Line(79.5,62.7)(76.5,21.6)
\put(80,77){$T$}
\put(71,63.5){$a$}
\put(81.5,65.5){$c$}
\put(89.5,65.5){$b$}
\put(78.5,24){$d$}
\end{picture}
\end{center}

In the accompanying figure, \(T\) is a triply connected surface. Let \((ab)\) be the first cross-cut \(q_1\), and \((cd)\) the second, \(q_2\). There are three distinct constant differences in the values of the function
\[
Z = \int\limits_{O_0}^{O} \left(Y \frac{\partial x}{\partial s} - X \frac{\partial y}{\partial s}\right) ds
\]
to distinguish here. Let them be as follows: along the segment \((ac)\), \(A\); along the segment \((cb)\), \(B\); along the segment \((cd)\), \(C\). If we first traverse \((cd)\), then \(C\) can have any value there. If we then traverse \((bc)\), \(B\) can have another arbitrary value there. Along \((ac)\), however, the constant difference in the values of the function \(Z\) is now completely determined, namely (with a suitable choice of signs) \(A = B + C\). In the same way we conclude in general that, whenever we come to a junction with a cross-cut already traversed as we go through the system of cross-cuts in reverse order, the resulting change in the constant difference in the values of the function is completely determined.

(4) (On page 20.) We get the formula
\[
\int \frac{\partial u}{\partial p}\, ds = 0
\]
if, in the integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0063}{I-Notes}{47}\WHead{R}{47}{Notes.}}%
\Folio{R-0063}{Works\enspace / \enspace I, notes}{rie-contents}{\PrintNumber{R-0063}{47}}%
\[
\int \left(u \frac{\partial u'}{\partial p} - u' \frac{\partial u}{\partial p}\right) ds,
\]
we take \(u' = 1\), so that the integral vanishes when taken over the boundary of a piece of surface in which \(u\) satisfies the assumptions of Art. 10.

(5) (On page 30.) Riemann later calls the method of proof in Art. 16 \textls{Dirichlet's principle} (Theory of Abelian functions, paper VI of this edition, No. 3 and No. 4, Art. 1), following Dirichlet's lectures. Gauss also uses similar reasoning (Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte, Werke vol. V). The cogency of this line of reasoning has since been challenged. In particular, it has been disputed, and rightly so, that the existence of a minimum for the integral \(\varOmega\) is evident. The theorem itself, which this reasoning was meant to prove and which gives Riemann's work on function theory its distinctive simplicity and generality, has been proved on a different basis by more recent investigations. (Cf. in particular the relevant papers by H. A. Schwarz, Monatsberichte der Berliner Akademie, October 1870, Journal f. Mathematik vol. 74, also in his collected papers, and C. Neumann, Untersuchungen über das logarithmische und Newton'sche Potential, Leipzig 1877; Vorlesungen über Riemann's Theorie der Abel'schen Integrale, 2nd ed., Leipzig 1884.)

(6) (On page 33.) The following remarks are taken almost word for word from the drafts of Art. 17 found among the papers Riemann left in manuscript, and serve partly to clarify the investigation and partly to supplement it.

One of the values \(P_1\) and \(P_2\) can also be taken to be \(= 0\) everywhere, provided only that \(T'\) retains a finite width. This makes our proof applicable to the case in which the discontinuity occurs along part of the boundary or is produced by changing \(\gamma\) along a line in the interior. We do not simply take \(m\) to be the least value of \((\gamma_1 - \gamma_2)^2\) in the specified range of \(p_1\) and \(p_2\), so that the proof also applies when \(\gamma\) has infinitely many maxima and minima and might thus, for example, take the value \(\sin \dfrac{1}{p}\) near the line of discontinuity.

In much the same way we can show that \(L\) grows beyond all bounds if \(\lambda\) approaches arbitrarily closely a function \(\gamma\) that becomes discontinuous at a point \(O'\) in such a way that, on part of a circle of radius \(\varrho\) about \(O'\), \(\varrho \dfrac{\partial \gamma}{\partial x}\), \(\varrho \dfrac{\partial \gamma}{\partial y}\) approach a finite limit or become infinite for infinitely small \(\varrho\).

In this case we can choose a value \(R\) of \(\varrho\) below which
\[
\varrho^2 \int\limits_{0}^{2\pi} \left[\left(\frac{\partial\gamma}{\partial x}\right)^2 + \left(\frac{\partial\gamma}{\partial y}\right)^2\right] d\varphi
\]
does not become 0. If we denote the smallest value of this quantity in this interval by \(a\), the contribution to \(L\) of an annulus lying between \(\varrho=R\) and \(\varrho=r\) (where \(r<R\)) is%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0064}{I-Notes}{48}\WHead{L}{48}{Notes.}}%
\Folio{R-0064}{Works\enspace / \enspace I, notes}{rie-contents}{\PrintNumber{R-0064}{48}}%
\[
\int\limits_r^R d\varrho \int\limits_0^{2\pi} \left[\left(\frac{\partial\gamma}{\partial x}\right)^2 + \left(\frac{\partial\gamma}{\partial y}\right)^2\right] \varrho\, d\varphi > \int\limits_r^R \frac{a}{\varrho}\, d\varrho =\Sic{4} a\,(\log R - \log r),
\]
and hence, if we take \(r = Re^{-\frac{C}{a}}\), is \(> C\). So if we choose as the boundary of \(T'\) a circle on which \(\varrho < Re^{-\frac{C}{a}}\), the part of \(L\) contributed by the rest of \(T\), and hence \(L\) itself, no matter how we choose \(\lambda\) inside the circle, is \(> C\).

(Although this investigation concerns in the first instance a point that is neither a winding point nor a boundary point, it changes substantially only for a boundary point at which the surface has a sharp point, that is, its boundary has a cusp. Even here, however, finding a degree of discontinuity that \(\lambda\) cannot reach rests on the same principles, so we are content merely to indicate this case.)

So if the part of the surface where \(\lambda\) and \(\gamma\) differ becomes infinitely small, then an infinite contribution to \(L\) comes from \(T'\) itself in the case of a line of discontinuity, and from the rest of \(T\) in the case of a point of discontinuity. Our assertion is therefore justified if the discontinuity reaches the degree assumed here. Its validity to this extent is enough for us, and in fact it fails for milder discontinuities, as, for example, when \(\gamma\) at the distance \(\varrho\) of point \(O\) from the point of discontinuity is \(= \left(\log \dfrac{1}{\varrho}\right)^{\mu}\) and \(\mu < \frac{1}{2}\). We therefore restrict the first part of the theorem in Art. 16 as follows: The integral \(\varOmega\), with \(\omega = \alpha + \lambda\), either has a minimum for one of the functions \(\lambda\), or, as \(\varOmega\) approaches a least limiting value, \(\lambda\) develops a discontinuity, but only at individual points, at which the order of \(\dfrac{\partial\lambda}{\partial x}\), \(\dfrac{\partial\lambda}{\partial y}\), if they become infinite, does not reach unity.

A discontinuity of the function \(\omega\) that can be removed by changing one value at a point would have to occur, for example, if we were to assume a puncture somewhere in the surface, that is, a single boundary point at which \(\lambda = 0\) would have to hold.

(7) (On page 39.) Later investigations have shown that the power of analytic expressions goes further than this statement by Riemann might suggest. Seidel gave the first striking examples (Crelle's Journal vol. 73, p. 279). Among other things, he constructed analytic expressions depending on \(z\) that equal an arbitrary function of \(z\) inside a circle and are, \textls{outside}, \(= 0\), or that are \(= 0\) everywhere except on the circumference of a circle and \(= 1\) on the circumference. If we allow definite integrals, we can go further still and represent, for example, \(x\) or \(y\) or \(\sqrt{x^2 + y^2}\) as a function of \(z = x + yi\).

Weierstrass has shown (zur Functionentheorie, Monatsberichte der Berliner Akademie, August 1880, also in the Sammlung von Abhandlungen aus der Functionenlehre, Berlin 1886) how to find infinite series whose terms are rational functions of \(z\) and which represent different arbitrarily given functions of \(z\) in an arbitrary number of different domains of the variable \(z\).

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0065,level=1]{II. The distribution of electrostatic charge}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0065}{II}{49}\WHead{N}{}{}\WSig{\textsc{Riemann}'s collected mathematical works.}{4}}%
\Folio{R-0065}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0065}{49}}%
\begin{center}
{\Large II.}

{\large On the laws of the distribution of electrostatic charge in ponderable bodies when these are considered to resist the presence of electrostatic charge with a finite force rather than to be perfect conductors or non-conductors.}

{\small\textbf{(Official report on the 31st meeting of German natural scientists and physicians at Göttingen in September 1854.\WMark{*)}\PrintNote{R-0065-1}{49}{\WMark{*)}\, \textbf{Lecture delivered on Sept. 21, 1854.}}}}
\end{center}

Using the ingenious instruments for electrostatic charge that he mentioned at yesterday's meeting of this section, Prof.\ \textls{Kohlrausch} has also investigated the formation of residual charge in the Leyden jar and in other apparatus for holding electricity. The phenomenon is essentially this: if a Leyden jar is discharged after it has stood charged for a considerable time, and is then left insulated for a while, a perceptible charge reappears after some time. This leads to the assumption that at the first discharge only part of the quantity of electricity that had been separated recombined, while part remained in the jar. The first part is called the available charge, the second the residual charge. The precision of the measurements that Prof.\ \textls{Kohlrausch} made of the decline in available charge and the reappearance of residual charge tempted me to test against them a law that seemed probable on other grounds and fills a gap in the theory of electrostatic charge as it stands.

As is well known, mathematical investigations of electrostatic charge deal with its distribution in perfect and completely insulated conductors; ponderable bodies are thus treated either as absolute conductors or as absolute nonconductors. It follows that, in this theory, at equilibrium the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0066}{II}{50}\WHead{L}{50}{II. On the laws of the distribution of electrostatic charge etc.}}%
\Folio{R-0066}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0066}{50}}%
whole of the electrostatic charge collects only at the interfaces between conductors and insulators. Admittedly, however, this is a mere fiction. In nature there will be neither a body into which no electrostatic charge can penetrate at all, nor one in which all the electrostatic charge can contract onto a mathematical surface. We must instead assume that ponderable bodies resist taking up or containing electrostatic charge with a finite force, and the assumption whose consequences agree with experience is this: they resist not becoming electrified, or taking up electrostatic charge, but being electrified, or containing electrostatic charge. The law of this resistance is as follows, according as we take the dualistic or the unitary view. On the dualistic view, in which electrostatic charge is the excess of positive electricity over negative, we must assume at every point of the ponderable body a cause that tends, with an intensity proportional to the density of this excess, to diminish the density of electricity of the same sign—that which is in excess—and to increase that of the opposite sign. On the unitary view, in which electrostatic charge is the excess of the electricity contained in the body over the quantity natural to it, we must assume at every point of the body a cause that tends, with an intensity proportional to the density of this excess, to diminish the density of electricity or, if the excess is negative, to increase it. Apart from this cause of motion, when there are no appreciable thermal, magnetic, or voltaic induction effects or influences, and the ponderable bodies are at rest relative to one another, we need take into account only the electromotive force given by Coulomb's law. Under the same circumstances, we can take the resulting motion to depend on its causes through a proportionality between electromotive force and current intensity.

To put these laws of motion into formulas, let \(x, y, z\) be rectangular coordinates, let \(\varrho\) be the density of electrostatic charge at the point \((x, y, z)\) at time \(t\), and let \(u\) be the \(4\pi^{\mathrm{th}}\) part of the potential of all the electrostatic charge, according to Gauss's definition, by which the potential at a given point is equal to the integral over all the masses of electrostatic charge, each divided by its distance from that point. The electromotive force given by Coulomb's law%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0067}{II}{51}\WHead{R}{51}{II. On the laws of the distribution of electrostatic charge etc.}\WSig{}{4*}}%
\Folio{R-0067}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0067}{51}}%
is then, when resolved along the three axes, proportional to
\[ -\frac{\partial u}{\partial x},\quad -\frac{\partial u}{\partial y},\quad -\frac{\partial u}{\partial z}, \]
and that due to the reaction of the ponderable body proportional to
\[ -\frac{\partial\varrho}{\partial x},\quad -\frac{\partial\varrho}{\partial y},\quad -\frac{\partial\varrho}{\partial z}. \]
The components of the electromotive force can therefore be set equal to
\[ -\frac{\partial u}{\partial x}-\beta^2\frac{\partial\varrho}{\partial x},\quad -\frac{\partial u}{\partial y}-\beta^2\frac{\partial\varrho}{\partial y},\quad -\frac{\partial u}{\partial z}-\beta^2\frac{\partial\varrho}{\partial z}, \]
where \(\beta^2\) depends only on the nature of the ponderable body. The components of the current intensity are in turn proportional to these, so the force components are \(=\alpha\xi\), \(\alpha\eta\), \(\alpha\zeta\), if we denote the components of the current intensity by \(\xi\), \(\eta\), \(\zeta\) and a constant that depends on the nature of the ponderable body by \(\alpha\).

If we combine this with the phoronomic equation
\[ \frac{\partial\varrho}{\partial t}+\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}+\frac{\partial\zeta}{\partial z}=0, \]
which we get by expressing in two ways the quantity of electricity flowing into the element of space \(dx\,dy\,dz\) in the element of time \(dt\), and with the equation
\[ \frac{\partial^2 u}{\partial x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial z^2}=-\varrho, \]
which follows from the concept of the potential, then, multiplying the first equation by \(\alpha\) and substituting the values of \(\xi\), \(\eta\), \(\zeta\), we arrive at the equation
\[ \alpha\frac{\partial\varrho}{\partial t}+\varrho-\beta^2\left\{\frac{\partial^2\varrho}{\partial x^2}+\frac{\partial^2\varrho}{\partial y^2}+\frac{\partial^2\varrho}{\partial z^2}\right\}=0. \]

This gives a partial differential equation for \(u\) that is of the first order with respect to \(t\) and of the fourth with respect to the spatial coordinates. To determine \(u\) completely at every point inside the ponderable body from a given time onward, we shall need, besides this equation, one condition at each point of the body at the initial time and, thereafter, two conditions at each point of the surface.

I shall now compare the consequences of these laws with experience in a few special cases.

For equilibrium (in a system of isolated conductors) we have%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0068}{II}{52}\WHead{L}{52}{II. On the laws of the distribution of electrostatic charge etc.}}%
\Folio{R-0068}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0068}{52}}%
\[ \frac{\partial u}{\partial x} + \beta^2\,\frac{\partial \varrho}{\partial x} = 0, \quad \frac{\partial u}{\partial y} + \beta^2\,\frac{\partial \varrho}{\partial y} = 0, \quad \frac{\partial u}{\partial z} + \beta^2\,\frac{\partial \varrho}{\partial z} = 0, \]

\noindent or
\[ u + \beta^2\varrho = \text{Const.}, \]

\noindent or, since
\[ -\varrho = \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}, \]

\[ u - \beta^2\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\right) = \text{Const.} \]

\noindent For the steady current, or the steady state of the distribution (in the external circuit of constant batteries), we have
\[ \frac{\partial \varrho}{\partial t} = 0 \]

\noindent or
\[ \varrho - \beta^2\left(\frac{\partial^2 \varrho}{\partial x^2} + \frac{\partial^2 \varrho}{\partial y^2} + \frac{\partial^2 \varrho}{\partial z^2}\right) = 0. \]

Now if the length \(\beta\) is very small compared with the dimensions of the ponderable body, then \(u - \text{Const.}\) in the first case and \(\varrho\) in the second decrease very rapidly away from the surface and are very small throughout the interior; specifically, these quantities vary with the distance \(p\) from the surface nearly as \(e^{-\frac{p}{\beta}}\). We shall have to assume this case for metallic\Sic{5} conductors; setting \(\beta = 0\) gives the familiar formulas for perfect conductors.

In applying these laws to the formation of residual charge in the Leyden jar, I had to assume, since no dimensions of the apparatus had been supplied, that its dimensions could be treated as infinitely large compared with the distance between the coatings. I would not presume to tire this audience with the details of the calculation, and shall content myself with giving its result.

The measurements made by Prof. \textls{Kohlrausch} had shown that the available charge, considered as a function of time, is approximately represented by a parabola, but that the parameter of the parabola that fits the charge curve most closely decreases slowly. Thus if we denote the initial charge by \(L_0\) and the charge at time \(t\) by \(L_t\), then \(\dfrac{L_0 - L_t}{\sqrt{t}}\) is a quantity that gradually decreases as \(t\) increases.

The calculation gave the same result on the assumption that both \(\alpha\) and \(\beta^2\) are very large for glass, as was to be expected from the outset, and may be treated%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0069}{II}{53}\WHead{R}{53}{II. On the laws of the distribution of electrostatic charge etc.}}%
\Folio{R-0069}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0069}{53}}%
as infinitely large, while their quotient remains finite. I have not compared the calculation with the observations any more closely, chiefly because I had no data on the dimensions of the apparatus and, more generally, no means at all of determining the corrections made necessary by departures from the assumptions of the calculation. Such a comparison would be desirable, especially for determining the electrical constants of glass. Nevertheless, I take the law for the distribution of electrostatic charge proposed here to be fully confirmed by the measurements of Prof. \textls{Kohlrausch}.

Perhaps I may also say a few words on how this law applies to another subject.

As is well known, the electrostatic charge that arises in metallic conductors brings about the propagation of galvanic currents and the consequent establishment of a steady current when the electromotive forces are constant or vary slowly. Because of its extraordinarily short duration and the accompanying thermal and magnetic effects, this process is open to experimental investigation only through its results, and the only experimental findings we have for it are measurements of the velocity of propagation in telegraph wires and \textls{Ohm's} laws for steady current. A closer analysis of \textls{Ohm's} laws, however, also leads to the assumption made here, and in fact that is what first led me to it.

\textls{Ohm} determines how a steady current is distributed by the following two conditions:

1) To find the electromotive forces proportional to the current intensities actually produced, one must supplement the external electromotive forces with forces given by the derivatives of a single function of position, the tension.

2) In a steady current, just as much electricity flows into each part of the ponderable conductor as flows out.

\textls{Ohm}, for his part, believed that the tension, this function of position whose derivatives give the internal electromotive forces, depended on the electrostatic charge in such a way that it was proportional to its density, an assumption that does indeed explain how both conditions are met. But Prof. \textls{Weber}\WMark{*)}\PrintNote{R-0069-1}{53}{\WMark{*)}\, Abhandlungen d. k. sächs. Ges. d. W. 1852, I. p. 293.} and \textls{Kirchhoff}\WMark{**)}\PrintNote{R-0069-2}{53}{\WMark{**)}\, Poggendorff's Annalen. Vol. 79, p. 506.} had already drawn attention, almost simultaneously,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0070}{II}{54}\WHead{L}{54}{II. On the laws of the distribution of electrostatic charge etc.}}%
\Folio{R-0070}{Works\enspace / \enspace II}{rie-contents}{\PrintNumber{R-0070}{54}}%
to the fact that electricity would then have to be in equilibrium if it filled the ponderable body with uniform density, whereas experience shows that at equilibrium it is distributed over the surface. The tension must be a function that is constant throughout the conductor at equilibrium, and so must instead be proportional to the potential of the electrostatic charge; these internal electromotive forces are identical with those given by Coulomb's law.

Most investigators also adopted this view of tension. What remained unexamined, however, was what causes the second condition to be met as the current becomes steady, namely that the quantity of electricity in each part of the ponderable body remain constant.

On the dualistic view, both the quantity of positive electricity and that of negative electricity must remain constant. The absence of any appreciable excess of either kind of electricity seems, at least as long as we do not look more closely at how the quantities compare, to be explicable by the attraction between the opposite electricities under Coulomb's law; but we must still assume a cause for the neutral electricity remaining constant in every part of the body, and thus a pressure exerted on it by ponderable matter. At the suggestion of Prof. \textls{Weber}, I tried several years ago to put this assumption to the test of calculation, without reaching a satisfactory result.

On the unitary view, only one cause is needed, one tending to keep constant the quantity of electricity contained in a part of a ponderable body. This leads directly to the assumption above, that every ponderable body tends to have electricity of a definite density and resists being filled to either a greater or a lesser degree. We may take the law of this resistance to be the one confirmed by experience for glass.

These considerations thus lead us to adopt \textls{Franklin's} original view of electrical phenomena as the basis on which to look more deeply into the connection of these phenomena with one another and with other phenomena, and as the view to develop and reshape further in accordance with the demands and hints of experience.

May the circle of accomplished investigators before whom I had the honor of setting out these considerations find them worthy of closer examination.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0071,level=1]{III. Nobili's coloured rings}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0071}{III}{55}\WHead{N}{}{}}%
\Folio{R-0071}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0071}{55}}%
\begin{center}
{\Large III.}

{\large On the theory of \textls{Nobili}'s colored rings.}

{\small (From Poggendorff's Annalen der Physik und Chemie.\ \ Vol. 95, March 28, 1855.)}
\end{center}

\textls{Nobili's} colored rings are a valuable means of studying experimentally the laws governing the division of current in a body that conducts by decomposition. The rings are produced as follows. A plate of platinum, gilded silver, or German silver is covered with a solution of lead oxide in concentrated caustic potash, and the current of a strong galvanic battery is passed into the layer of fluid through the tip of a fine platinum wire fused into a glass tube, and out through the plate. The anion, lead peroxide according to \textls{Beetz}, is then deposited on the metal plate as a delicate transparent layer, whose thickness varies with the distance from the point where the current enters, so that after the fluid is removed the plate shows \textls{Newton's} colored rings. From these colored rings one can then determine the relative thickness of the layer at different distances, and from that, by \textls{Faraday's} law, which says that the amount of substance deposited must everywhere be proportional to the quantity of electricity that has passed through, deduce the distribution of current where it leaves the fluid.

The first attempt to calculate the current distribution and compare the result with experience was made by E.~\textls{Becquerel}. He assumed that the extent of the layer of fluid could be treated as infinitely large compared with its thickness, that the current enters through a point on its surface, and that it spreads through the layer according to \textls{Ohm's} laws. On these assumptions he believes he can treat the curves of flow as straight lines%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0072}{III}{56}\WHead{L}{56}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0072}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0072}{56}}%
without appreciable error, and from this assumption he derives the law that the thickness of the deposited layer should be inversely proportional to the distance from the point of entry, a law he says he has confirmed by experiment.

Mr. \textls{du Bois-Reymond}, on the other hand, showed in a talk given to the Physical Society in Berlin that, if the lines of flow are assumed to be straight, the thickness of the substance deposited at their endpoints turns out instead to be inversely proportional to the cube of their length. This prompted Mr. \textls{Beetz} to carry out a series of apparently confirmatory experiments, which are described in Poggendorff's Annalen, vol. 71, p. 71, and inspire considerable confidence.

An exact calculation, however, shows that the assumption of straight lines of flow is inadmissible and gives an altogether false result. To be sure, the lines of flow, at least when their point of exit is farther away (since they lie between two very close parallel lines and have at most one point of inflection), are very slightly curved over a considerable stretch in the middle of their course; but that in no way entitles us to conclude that they can be replaced without appreciable error by straight lines running from their point of entry to their point of exit. I shall first work out what follows from the assumptions of Mr. E.~\textls{Becquerel} and Mr. \textls{du Bois-Reymond} when the calculation is carried out exactly, and shall then take the liberty of returning to Mr. \textls{Beetz's} experiments.

I assume that the current enters at a single point in the layer of fluid bounded by two horizontal planes, and for a point in that layer I denote by \(r\) its horizontal distance from the point of inflow, by \(z\) its height above the lower bounding surface, and by \(u\) the amount by which its tension exceeds the tension on the upper side of that bounding surface.\WMark{(\textsuperscript{1})} Further, let \(S\) be the strength of the whole current, \(w\) the specific resistance of the fluid, \(z=\alpha\) at the point of inflow, and \(z=\beta\) at the surface. We must now find \(u\) as a function of \(r\) and \(z\); the current intensity at the point \((r,0)\), to which the thickness we seek of the layer deposited there must be proportional by \textls{Faraday's} law, is then equal to the value of \(\frac{1}{w}\frac{\partial u}{\partial z}\) at that point.

If, to begin with, we assume that the extent of the layer of fluid can be treated as infinitely large in comparison with its thickness, the conditions for determining \(u\) are%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0073}{III}{57}\WHead{R}{57}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0073}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0073}{57}}%
\begin{alignat*}{2}
&\text{for } -\infty<r<\infty,\ 0<z<\beta, \tag*{(1)}\\
&&\frac{\partial^2u}{\partial r^2}+\frac{1}{r}\frac{\partial u}{\partial r}+\frac{\partial^2u}{\partial z^2}&=0;\\
&\text{for } -\infty<r<\infty,\ z=0,\qquad\qquad &u&=0; \tag*{(2)}\\
&\text{for } -\infty<r<\infty,\ z=\beta,\qquad\qquad &\frac{\partial u}{\partial z}&=0; \tag*{(3)}\\
&\text{for } r=\pm\infty,\ 0<z<\beta,\qquad\qquad &u&\ \text{finite}; \tag*{(4)}\\
&\text{for } r=0,\ z=\alpha, \tag*{(5)}
\end{alignat*}

\[
\left.\begin{aligned}
u&=\frac{wS}{4\pi}\,\frac{1}{\sqrt{rr+(z-\alpha)^2}}\\
\text{or}\quad&=\frac{wS}{2\pi}\,\frac{1}{\sqrt{rr+(z-\alpha)^2}}
\end{aligned}\right\}+\text{a}
\]
continuous function of \(r\), \(z\), according as the point of inflow lies in the interior or on the surface.

These conditions are satisfied by
\[
u=\frac{Sw}{4\pi}\sum_{-\infty,\ \infty}(-1)^m\left(\frac{1}{\sqrt{rr+(z+2m\beta-\alpha)^2}}-\frac{1}{\sqrt{rr+(z+2m\beta+\alpha)^2}}\right)
\]
or, if for simplicity we take \(S=\frac{4\pi}{w}\), by
\[
u=\sum_{-\infty,\ \infty}(-1)^m\left(\frac{1}{\sqrt{rr+(z+2m\beta-\alpha)^2}}-\frac{1}{\sqrt{rr+(z+2m\beta+\alpha)^2}}\right).
\]

If we put \(u=a_1\sin\frac{\pi z}{2\beta}+a_2\sin 2\frac{\pi z}{2\beta}+a_3\sin 3\frac{\pi z}{2\beta}+\Wcdots{2}\), then for even \(n\) the coefficient satisfies \(a_n=0\), and for odd values we have
\begin{align*}
\beta a_n&=\int\limits_0^{2\beta}\sin n\frac{\pi t}{2\beta}\sum_{-\infty,\ \infty}(-1)^m\biggl(\frac{dt}{\sqrt{rr+(t+2m\beta-\alpha)^2}}\\
&\qquad\qquad\qquad\qquad\qquad-\frac{dt}{\sqrt{rr+(t+2m\beta+\alpha)^2}}\biggr)\\
&=\int\limits_{-\infty}^{\infty}\biggl(\sin n\frac{\pi}{2\beta}(t+\alpha)-\sin n\frac{\pi}{2\beta}(t-\alpha)\biggr)\frac{dt}{\sqrt{rr+tt}}\\
&=2\sin n\frac{\pi\alpha}{2\beta}\int\limits_{-\infty}^{\infty}\cos n\frac{\pi t}{2\beta}\,\frac{dt}{\sqrt{rr+tt}}=2\sin n\frac{\pi\alpha}{2\beta}\int\limits_{-\infty}^{\infty}\frac{e^{n\frac{\pi}{2\beta}ti}\,dt}{\sqrt{rr+tt}}.
\end{align*}

In the latter integral we can also write \(\displaystyle 2\int\limits_{ri}^{\infty i}\) in place of \(\displaystyle\int\limits_{-\infty}^{\infty}\). If we introduce \(tri\) in place of \(t\) as the variable, we get%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0074}{III}{58}\WHead{L}{58}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0074}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0074}{58}}%
\[
a_n=\frac{4\sin n\frac{\pi}{2\beta}\,\alpha}{\beta}\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}},\qquad\qquad\WMark{(\textsuperscript{2})},
\]
and hence
\[
u=\Wsum\sin n\frac{\pi}{2\beta}\,z\,\frac{4\sin n\frac{\pi}{2\beta}\,\alpha}{\beta}\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}},
\]
with the sum taken over all positive odd values of \(n\).

If we assume that the fluid is bounded at \(r=c\), say by a nonconductor, then \(\frac{\partial u}{\partial r}=0\) must hold at \(r=c\), so to the value of \(u\) found above, which we may denote by \(u'\), we must add a function \(u''\) that satisfies the following conditions
\begin{alignat*}{2}
&\text{for } -c<r<c,\ 0<z<\beta, \tag*{(1)}\\
&&\frac{\partial^2u''}{\partial r^2}+\frac{1}{r}\frac{\partial u''}{\partial r}+\frac{\partial^2u''}{\partial z^2}&=0;\\
&\text{for } -c<r<c,\ z=0,\qquad\qquad &u''&=0; \tag*{(2)}\\
&\text{for } -c<r<c,\ z=\beta,\qquad\qquad &\frac{\partial u''}{\partial z}&=0; \tag*{(3)}\\
&\text{for } r=\pm c;\ 0<z<\beta,\qquad\qquad &\frac{\partial u''}{\partial r}&=-\frac{\partial u'}{\partial r}; \tag*{(4)}
\end{alignat*}
and is continuous everywhere.

By conditions (1) to (3), \(u''\) must also be expressible in the form
\[
b_1\sin\frac{\pi}{2\beta}z+b_3\sin 3\frac{\pi}{2\beta}z+b_5\sin 5\frac{\pi}{2\beta}z+\Wcdots{3},
\]
and (1) then gives the following condition on \(b_n\):
\[
\frac{d^2b_n}{dr^2}+\frac{1}{r}\frac{db_n}{dr}-\frac{nn\pi\pi}{4\beta\beta}b_n=0.
\]

One particular solution of this equation, as is already known, is \(\displaystyle\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}}\); we get another by taking the same integral between \(-1\) and \(1\). The most general solution, if \(c_n\) and \(\gamma_n\) denote constants, is therefore
\[
b_n=c_n\int\limits_1^{\infty}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{tt-1}}+\gamma_n\int\limits_{-1}^{1}\frac{e^{-n\frac{\pi}{2\beta}rt}\,dt}{\sqrt{1-tt}},
\]
or, if we denote%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0075}{III}{59}\WHead{R}{59}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0075}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0075}{59}}%
\[
\int\limits_{1}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{tt-1}}\text{ by }f(q),\ \int\limits_{-1}^{1}\frac{e^{-2qt}\,dt}{\sqrt{1-tt}}\text{ by }\varphi(q),
\]

\[
b_n=c_nf\left(n\frac{\pi}{4\beta}\,r\right)+\gamma_n\varphi\left(n\frac{\pi}{4\beta}\,r\right).
\]

Expanding in ascending powers of \(q\) gives
\[
\begin{aligned}
f(q)&=\sum_{0,\;\infty}\frac{q^{2m}}{m!\,m!}\,(\varPsi(m)-\log q)\\
\varphi(q)&=\pi\sum_{0,\;\infty}\frac{q^{2m}}{m!\,m!};\qquad\qquad\qquad\WRight{(\textsuperscript{3})}.
\end{aligned}
\]
Thus \(f(q)\) becomes infinite for \(q=0\), and if \(u''\) is to remain continuous at \(r=0\), we must have \(c_n=0\). Then from (4) we find \(\gamma_n\) equal to
\[
-\frac{\displaystyle 4\sin n\,\frac{\pi}{2\beta}\,\alpha\quad f'\left(n\frac{\pi}{4\beta}\,c\right)}{\displaystyle\beta\qquad\qquad\varphi'\left(n\frac{\pi}{4\beta}\,c\right)},
\]
and so
\[
u=\Wsum\nolimits^{n}\sin n\frac{\pi}{2\beta}\,z\,\frac{4\sin n\frac{\pi}{2\beta}\,\alpha}{\beta}\left\{f\left(n\frac{\pi}{4\beta}\,r\right)-\varphi\left(n\frac{\pi}{4\beta}\,r\right)\frac{f'\left(n\frac{\pi}{4\beta}\,c\right)}{\varphi'\left(n\frac{\pi}{4\beta}\,c\right)}\right\},
\]
with the sum taken over all positive odd values of \(n\).

To calculate \(f(q)\) and \(\varphi(q)\) for large values of \(q\), we may use the semiconvergent series
\[
\begin{aligned}
f(q)&=e^{-2q}\sqrt{\frac{\pi}{4q}}\sum_{m<4q+1}(-1)^m\,\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!\,(16q)^m},\\
\varphi(q)&=e^{2q}\;\;\sqrt{\frac{\pi}{4q}}\sum_{m<4q+1}\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!\,(16q)^m}\qquad\qquad\WRight{(\textsuperscript{4})},
\end{aligned}
\]
which, however, give their values only to within fractions of the order of \(e^{-4q}\); if that is not accurate enough, it is probably best to use the expansions in ascending powers of \(q\).

Thus for sufficiently large values of \(\frac{r}{\beta}\), neglecting quantities of the order of the quantity \(e^{-3\frac{\pi}{2\beta}r}\), we get%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0076}{III}{60}\WHead{L}{60}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0076}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0076}{60}}%
\[
\begin{gathered}
u=\sin\frac{\pi z}{2\beta}\,\frac{4\sin\frac{\pi\alpha}{2\beta}}{\beta}\sqrt{\frac{\beta}{r}}\left\{e^{-\frac{\pi r}{2\beta}}\sum\frac{(1\pdot 3\Wdots{3}2m-1)^2}{m!}\left(-\frac{\beta}{4\pi r}\right)^m\right.\\
+\Sic{6}\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\left(\frac{\beta}{4\pi r}\right)^m e^{\frac{\pi}{2\beta}(r-2c)}\times\\
\left.\frac{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(-\frac{\beta}{4\pi c}\right)^m}{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(\frac{\beta}{4\pi c}\right)^m}\right\},
\end{gathered}
\]
and the thickness of the layer is proportional to \(\left(\frac{\partial u}{\partial z}\right)_0\), or proportional to
\[
\begin{gathered}
\frac{e^{-\frac{\pi r}{2\beta}}}{\sqrt{r}}\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\left(-\frac{\beta}{4\pi r}\right)^m\\
+\Sic{7}\frac{e^{\frac{\pi}{2\beta}(r-2c)}}{\sqrt{r}}\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\left(\frac{\beta}{4\pi r}\right)^m\times\\
\frac{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(-\frac{\beta}{4\pi c}\right)^m}{\displaystyle\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2\,(2m+1)}{m!\,(2m-1)}\left(\frac{\beta}{4\pi c}\right)^m}.
\end{gathered}
\]

This result still holds in general if we take an arbitrary surface of revolution as the cathode instead of the point of inflow; for at values of \(r\) between \(c\) and the value up to which conditions (1) to (3) remain valid, \(u\) must in that case too be represented by a series of the form
\[
u=\Wsum K_n\sin n\frac{\pi z}{2\beta}\left\{f\left(n\frac{\pi r}{4\beta}\right)-\varphi\left(n\frac{\pi r}{4\beta}\right)\frac{f'\left(n\frac{\pi c}{4\beta}\right)}{\varphi'\left(n\frac{\pi c}{4\beta}\right)}\right\}.
\]
The only exception would be if \(K_1=0\).

The particular assumption made by Mr. E. \textls{Becquerel} and retained in substance by Mr. \textls{du Bois-Reymond} is that the cathode is a point on the surface, so that \(\alpha=\beta\). In this case, as the calculation shows, for large values of \(\frac{r}{\alpha}\) the thickness of the layer is inversely proportional neither to the distance from the point of inflow, as Mr. \textls{Becquerel} found, nor to its cube, as Mr.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0077}{III}{61}\WHead{R}{61}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0077}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0077}{61}}%
\textls{du Bois-Reymond} found; rather, as \(\frac{r}{\alpha}\) increases, it decreases like a power with exponent \(\frac{r}{\alpha}\), so that \(\frac{\alpha\log\left(\frac{\partial u}{\partial z}\right)_0}{r}\) eventually comes as close as one pleases to the fixed limiting value \(-\frac{\pi}{2}\). Mr. \textls{du Bois-Reymond's} law, on the other hand, is correct not just approximately for large values of \(\frac{r}{\alpha}\), but exactly if \(\beta=\infty\), since then
\[
u=\sum_{-\infty,\,\infty}(-1)^m\left(\frac{1}{\sqrt{rr+(z+2m\beta-\alpha)^2}}-\frac{1}{\sqrt{rr+(z+2m\beta+\alpha)^2}}\right)
\]
reduces to
\[
\frac{1}{\sqrt{rr+(z-\alpha)^{2}}}-\frac{1}{\sqrt{rr+(z+\alpha)^2}}
\]
and consequently
\[
\left(\frac{\partial u}{\partial z}\right)_0\ \text{to}\ \frac{2\alpha}{\sqrt{rr+\alpha\alpha}^{\,3}}.
\]
But the supposition from which he derived this result, namely that the lines of flow could be treated as straight, is by no means confirmed. The equation of the lines of flow is
\[
\int\left(r\,\frac{\partial u}{\partial z}\,dr-r\,\frac{\partial u}{\partial r}\Sic{8}\,dz\right)=v=\text{const.},
\]
and if the integral is taken to vanish at \(r=0\), the constant, multiplied by \(\frac{2\pi}{w}\), is equal to the part of the current flowing inside the surface of revolution (\(v=\text{const.}\)). In our case, then, the lines of flow are the curves given by the equation
\[
v=2-\frac{z+\alpha}{\sqrt{rr+(z+\alpha)^2}}\pm\frac{z-\alpha}{\sqrt{rr+(z-\alpha)^2}}=\text{const.},
\]
and for all larger values of the constant these curves depart considerably from a straight line. Now Mr. \textls{du Bois-Reymond} does assume that the point of inflow lies on the surface, but does not rely on this assumption in any essential way for his later conclusions. It is therefore natural to suspect that in Mr. \textls{Beetz's} experiments, which show an unmistakable approximation to the law of cubes, Mr. \textls{du Bois-Reymond's} requirement that the surface of the fluid pass through the point of inflow was not observed, and that Mr. \textls{Beetz} instead used larger quantities of fluid, which might be the better course, so that in the series for \(\left(\frac{\partial u}{\partial z}\right)_0\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0078}{III}{62}\WHead{L}{62}{III. On the theory of Nobili's coloured rings.}}%
\Folio{R-0078}{Works\enspace / \enspace III}{rie-contents}{\PrintNumber{R-0078}{62}}%
\[
\sum_{0,\,\infty}(-1)^m\left(\frac{2m\beta+\alpha}{\sqrt{rr+(2m\beta+\alpha)^2}^{\,3}}-\frac{2m\beta-\alpha}{\sqrt{rr+(2m\beta-\alpha)^2}^{\,3}}\right)
\]
the later terms, or at least their sum, could be neglected in comparison with the first. In that case Mr. \textls{Beetz's} pretty experiments would indeed count as proof that the current distribution follows the assumed laws approximately. If, however, this supposition were mistaken, the conclusion to draw from Mr. \textls{Beetz’s} experiments would be that still other circumstances have to be taken into account in calculating the current distribution, and that it would take a new experimental investigation to identify them.\WMark{*)}\PrintNote{R-0078-1}{62}{\WMark{*)}\, In a later paper (Poggendorff’s Annalen, vol. 95, p. 22), Beetz returned to this subject. It is clear from that paper, first, that in Beetz's experiments the point of inflow always lay directly at the surface of the fluid, so Riemann's supposition was mistaken. Nevertheless, there is no need to look for other circumstances that might affect the laws of current distribution, since Riemann's theoretical result agrees even more closely with the experiments than du Bois-Reymond's does, as can be seen from the comparisons in the paper just mentioned.\par In the early eighties, Guébhard carried out such experiments on a large scale and under widely varied conditions. The theoretical interpretation Guébhard gives his experiments does not agree with Riemann's. It seems that besides the conduction of electricity other influences, particularly the electromotive force of polarization, must be taken into account in these processes. (Compt. rend. 90, 93, 94. Journal de Physique (2) I. and II. and in the journal L’Electricien.)\hfill W.}
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0079,level=1]{Notes to III}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0079}{III-Notes}{63}\WHead{N}{}{}}%
\Folio{R-0079}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0079}{63}}%
\begin{center}\large\textls{Notes.}\end{center}

(1) (On page 56.) The assumption here is that the tension (the potential) is constant in the bounding plate, or, equivalently, that the flow is everywhere perpendicular to the boundary surface. Since in the experiments the bounding plate is made of metal, whose conductivity is extraordinarily high compared with that of the fluid, this assumption is permissible. An objection to it would arise only if the metal plate were very thin. (Cf. a communication by the editor, “Ueber stationäre Strömung der Electricität in Platten,” in the Nachrichten der Göttinger Gesellschaft der Wissenschaften, 1889 No. 6.)

(2) (On page 58.) The transformation
\[
\int\limits_{-\infty}^{+\infty}\frac{e^{n\frac{\pi}{2\beta}ti}\,dt}{\sqrt{rr+tt}}=2\int\limits_{ri}^{\infty i}\frac{e^{n\frac{\pi}{2\beta}ti}\,dt}{\sqrt{rr+tt}}=2\int\limits_{1}^{\infty}\frac{e^{-\frac{n\pi rt}{2\beta}}\,dt}{\sqrt{tt-1}}
\]
rests on the theorem that, in integrating a function of a complex argument, we may change the path of integration provided no singular point is crossed.

(3) (On page 59.) The series expansions for the functions \(f(q)\) and \(\varphi(q)\) can be derived by elementary means as follows.

The two functions
\[
f(q)=\int\limits_{1}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{tt-1}},\qquad \varphi(q)=\int\limits_{-1}^{+1}\frac{e^{-2qt}\,dt}{\sqrt{1-tt}}
\]
are particular solutions of the differential equation (on page 58)
\[
\frac{d^2y}{dq^2}+\frac{1}{q}\,\frac{dy}{dq}-4y=0.
\]

If we integrate this differential equation using a series in ascending powers of \(q\), fixing a constant factor by \(\varphi(0)=\pi\), we get
\[
\varphi(q)=\pi\sum\limits_{0,\,\infty}^{m}\frac{q^{2m}}{\varPi(m)\,\varPi(m)},
\]
where we use Gauss's symbol \(\varPi(m)\), which for an integer \(m\) means \(1\pdot 2\pdot 3\Wdots{3}m\) or \(m!\).

We now find a second particular solution by setting
\[
y=u-\frac{1}{\pi}\,\varphi(q)\log q
\]
and using the differential equation to derive for \(u\) a power series of the form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0080}{III-Notes}{64}\WHead{L}{64}{Notes.}}%
\Folio{R-0080}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0080}{64}}%
\[
\sum\frac{a_m\,q^{2m}}{\varPi(m)\,\varPi(m)}.
\]

For the coefficients \(a_m\) we get the recurrence relation
\[
a_m-a_{m-1}=\frac{1}{m},
\]
and hence, if we take the first coefficient, which remains undetermined, to be \(a_0=\varPsi(0)\),
\[
a_m=\varPsi(0)+1+\frac{1}{2}+\Wcdots{3}+\frac{1}{m}=\varPsi(m),
\]
where \(\varPsi(m)\) is the function \(\dfrac{d\log\varPi(m)}{dm}\) introduced by Gauss. (Gauss, Disq. circa ser. inf., Werke vol. III, p. 153.)

Now if we put
\[
F(q)=\sum\limits_{0,\,\infty}^{m}\frac{q^{2m}}{\varPi(m)\,\varPi(m)}\,(\varPsi(m)-\log q),,
\]
with \(A\), \(B\) constants still to be determined, we must have
\[
F(q)=Af(q)+B\varphi(q).
\]
We find the values of these constants from \(q=0\). Indeed,
\[
\mathop{\mathrm{Lim}}\limits_{q=0}(F(q)+\log q)=\varPsi(0),
\]
and integration by parts gives
\begin{align*}
f(q)&=\int\limits_{q}^{\infty}\frac{e^{-2t}\,dt}{\sqrt{tt-qq}}=\int\limits_{q}^{\infty}e^{-2t}\,d\log\bigl(\sqrt{tt-qq}+t\bigr)\\
&=-e^{-2q}\log q+2\int\limits_{q}^{\infty}e^{-2t}\log\bigl(\sqrt{tt-qq}+t\bigr)\,dt,
\end{align*}
so
\[
\mathop{\mathrm{Lim}}\limits_{q=0}(f(q)+\log q)=2\int\limits_{0}^{\infty}e^{-2t}\log 2t\,dt=\int\limits_{0}^{\infty}e^{-t}\log t\,dt=\varPsi(0).
\]

Thus we get \(A=1\), \(B=0\) and, in agreement with the formula in the text, \(f(q)=F(q)\).

(4) (On page 59.) Of the two (semiconvergent) series that proceed in descending powers of \(q\), we get the first, together with its limit of accuracy, from the integral expression
\begin{align*}
f(q)&=\int\limits_{1}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{tt-1}}=e^{-2q}\int\limits_{0}^{\infty}\frac{e^{-2qt}\,dt}{\sqrt{t\,(t+2)}}\\
&=\frac{e^{-2q}}{\sqrt{2q}}\int\limits_{0}^{\infty}\frac{e^{-t}\,dt}{\sqrt{t}\,\sqrt{\frac{t}{2q}+2}},
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0081}{III-Notes}{65}\WHead{R}{65}{Notes.}\WSig{\textsc{Riemann}'s collected mathematical works.}{5}}%
\Folio{R-0081}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0081}{65}}%
\noindent by expanding \(\left(\frac{t}{2q}+2\right)^{-\frac{1}{2}}\) in ascending powers of \(t\) using Taylor's theorem and taking account of the remainder term. The second of these formulas, however, presented difficulties that H. Hankel had already pointed out in a paper on cylinder functions (vol. I of the Mathem. Annalen). The following remarks are offered here to clarify the matter, with reference to a paper by the editor (Zur Theorie der Bessel'schen Functionen, Mathem. Annalen vol. XXXVII, p. 404).

Using a notation now customary, we define two functions of the complex argument \(x\) by
\begin{align*}
J(x)&=\sum\limits_{0,\,\infty}^{m}\frac{(-1)^m\left(\frac{x}{2}\right)^{2m}}{\varPi(m)\,\varPi(m)},\\
Y(x)&=2\sum\limits_{0,\,\infty}^{m}\frac{(-1)^m\left(\frac{x}{2}\right)^{2m}\Sic{9}\left(\log\frac{x}{2}-\varPsi(m)\right)}{\varPi(m)\,\varPi(m)},
\end{align*}
where, to determine \(Y(x)\) uniquely, we take \(\log\frac{x}{2}\) to be real for positive real values of \(x\) and take the \(x\)-plane to be bounded by a cut along the negative part of the real axis. Then, assuming \(q\) real and positive, we have
\begin{align*}
\varphi(q)&=\pi J(2iq),\\
f(q)&=-\frac{1}{2}\,Y(2iq)+\frac{\pi i}{2}\,J(2iq).
\end{align*}

The paper mentioned above defines two functions
\[
S_1(x)=\frac{1}{\sqrt{\pi}}\int\limits_{0}^{\infty}\frac{e^{-s}\,ds}{\sqrt{s\left(1-\frac{s}{2ix}\right)}}
\]

\[
S_2(x)=\frac{1}{\sqrt{\pi}}\int\limits_{0}^{\infty}\frac{e^{-s}\,ds}{\sqrt{s\left(1+\frac{s}{2ix}\right)}},
\]
in terms of which \(J(x)\), \(Y(x)\), and hence also \(\varphi(q)\), \(f(q)\), can be expressed:
\begin{align*}
&\sqrt{\frac{4q}{\pi}}\,{e}^{2q}f(q)=S_1(2iq),\\
&\sqrt{\frac{4q}{\pi}}\,e^{-2q}\,\varphi(q)=S_2(2iq)-ie^{-4q}S_1(2iq).
\end{align*}

Now it follows from Art. X of that paper that if we replace \(S_1(2iq)\), \(S_2(2iq)\) by the finite series
\begin{align*}
&\sum\limits_{0,\,n-1}^{m}(-1)^m\,\frac{\bigl(1\cdot 3\Wcdots{3}\overline{2m-1}\bigr)^2}{\varPi(m)\,(16q)^m},\\
&\sum\limits_{0,\,n-1}^{m}\frac{\bigl(1\cdot 3\Wcdots{3}\overline{2m-1}\bigr)^2}{\varPi(m)\,(16q)^m},
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0082}{III-Notes}{66}\WHead{L}{66}{Notes.}}%
\Folio{R-0082}{Works\enspace / \enspace III, notes}{rie-contents}{\PrintNumber{R-0082}{66}}%
\noindent the error for a positive real \(q\), provided \(n<4q\) and \(n\) is not too small, is about the size
\[
\sqrt{2n}\,e^{-n}
\]
or, if we take the arbitrary number \(n\) as close to \(4q\) as possible,
\[
\sqrt{8q}\,e^{-4q}.
\]
Thus we can represent
\[
\sqrt{\frac{4q}{\pi}}\,e^{2q}f(q),\qquad \sqrt{\frac{4q}{\pi}}\,e^{-2q}\varphi(q)
\]
by the same expressions to the same accuracy, in agreement\Sic{10} with the formulas in the text.

Of course, the notion of a semiconvergent series must not be used here in the restricted sense in which the sum of the first \(n\) terms approaches a definite value in such a way that the difference is always less than the term last added. A divergent series with only positive terms can, of course, represent any arbitrary positive value approximately in the sense that adding \textls{one} more term takes the sum past the value to be represented, so that, if we stop just before or just after this term, the error is less than that term, and then goes on increasing again. All that matters, then, is to find the most suitable number of terms to use and the approximate size of the last of them. In the present case this is achieved by taking the number of terms \(n\) as close as possible to \(4q\).

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0083,level=1]{IV. The Gaussian hypergeometric series}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0083}{IV}{67}\WHead{N}{}{}\WSig{}{5*}}%
\Folio{R-0083}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0083}{67}}%
\begin{center}
{\Large IV.\par}

\bigskip
{\large Contributions to the theory of functions representable by the Gaussian series\\
\(F(\alpha, \beta, \gamma, x)\).\par}

\medskip
{\small (From the seventh volume of the Abhandlungen der Königlichen Gesellschaft\\
der Wissenschaften zu Göttingen. 1857.)\par}
\end{center}

The \textls{Gaussian} series \(F(\alpha, \beta, \gamma, x)\), considered as a function of its fourth element \(x\), represents this function only as long as the modulus of \(x\) does not exceed one. To investigate this function in its full extent, allowing this argument to vary without restriction, previous work on it offers two paths. One can start either from a linear differential equation it satisfies or from its expression by definite integrals. Each path has advantages of its own; but so far, in \textls{Kummer's} substantial paper in volume 15 of \textls{Crelle's} mathematical journal and also in the still unpublished investigations of \textls{Gauss}\WMark{*)}\PrintNote{R-0083-1}{67}{\WMark{*)}\, Gauss Werke. Vol. III, 1886, p. 207. \hfill W.}, only the first has been taken, probably chiefly because the calculus of definite integrals between complex limits was still too little developed, or at any rate could not be assumed familiar to a wide readership.

In the following paper I have treated this transcendental function by a new method, which remains applicable in essence to any function satisfying a linear differential equation with algebraic coefficients. The results previously found, in part by rather laborious calculations, can by this method be deduced almost directly from the definition, and this is what I have done in the part of the paper presented here, chiefly to give a convenient survey of the possible representations of this function for its many applications in physical and astronomical investigations. First, a few general remarks are needed about how to treat a function when its argument is allowed to vary without restriction.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0084}{IV}{68}\WHead{L}{68}{IV. Contributions to the theory}}%
\Folio{R-0084}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0084}{68}}%
To make it easier to picture how the independently variable quantity \(x = y + zi\) varies, let its value be represented by a point of an infinite plane whose rectangular coordinates\Sic{11} are \(y\), \(z\), and suppose that the function \(w\) is given in part of this plane. By an easily proved theorem it can then be continued continuously from there in only one way in accordance with the equation \(\frac{\partial w}{\partial z} = i\frac{\partial w}{\partial y}\). This continuation must of course take place not along mere lines, where a partial differential equation could not be applied, but through strips of finite width. In functions that, like the one under investigation here, are “many-valued,” or can take several values for the same value of \(x\) depending on the path along which they have been continued, there are certain points of the \(x\)-plane around which the function continues into a different one; in \(\sqrt{(x-a)}\), \(\log(x-a)\), and \((x-a)^{\mu}\), when \(\mu\) is not an integer, \(a\) is such a point. If we imagine an arbitrary line drawn from this point \(a\), the value of the function in the neighborhood of \(a\) can be chosen so that it varies continuously everywhere off this line; on the two sides of the line, however, it takes different values, so that continuing the function across the line gives a function different from the one already there on the other side.

For ease of expression, let us call the different continuations of a single function over the same part of the \(x\)-plane “branches” of that function, and a value of \(x\) around which one branch continues into another a “branch value”; at a value where no branching occurs, the function is said to be “single-valued or monodromic.”

\begin{center}
1.
\end{center}

I denote by
\[
P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\}
\]
a function of \(x\) satisfying the following conditions:

1) It is single-valued and finite for all values of \(x\) other than \(a, b, c\).

2) Any three branches \(P'\), \(P''\), \(P'''\) of this function satisfy a homogeneous linear equation with constant coefficients,
\[
c'\,P' + c''\,P'' + c'''\,P''' = 0.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0085}{IV}{69}\WHead{R}{69}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}}%
\Folio{R-0085}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0085}{69}}%
3) The function can be put in the forms
\[
c_{\alpha}\,P^{(\alpha)} + c_{\alpha'}\,P^{(\alpha')},\ c_{\beta}\,P^{(\beta)} + c_{\beta'}\,P^{(\beta')},\ c_{\gamma}\,P^{(\gamma)} + c_{\gamma'}\,P^{(\gamma')},
\]
with constant \(c_{\alpha}, c_{\alpha'}, \Wcdots{3}, c_{\gamma'}\), so that
\[
P^{(\alpha)}\,(x-a)^{-\alpha},\ P^{(\alpha')}\,(x-a)^{-\alpha'}
\]
remain single-valued at \(x = a\) and become neither zero nor infinite, and likewise \(P^{(\beta)}\,(x-b)^{-\beta}\), \(P^{(\beta')}\,(x-b)^{-\beta'}\) at \(x = b\) and \(P^{(\gamma)}\,(x-c)^{-\gamma}\), \(P^{(\gamma')}\,(x-c)^{-\gamma'}\) at \(x = c\). As for the six quantities \(\alpha, \alpha', \Wdots{3}, \gamma'\), we assume that none of the differences \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) is an integer and that for the sum of all six we have \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' = 1\).

How varied the functions satisfying these conditions may be is left open for the time being, and will emerge in the course of the investigation (Art. 4). For convenience of expression I shall call \(x\) the variable, \(a\), \(b\), \(c\) the first, second, and third branch values, and \(\alpha, \alpha'\); \(\beta, \beta'\); \(\gamma, \gamma'\) the first, second, and third pairs of exponents of the P-function.

\begin{center}
2.
\end{center}

First, a few immediate consequences of the definition.

In the function \(P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\}\), we can interchange the first three columns at will, and likewise exchange \(\alpha\) and \(\alpha'\), \(\beta\) and \(\beta'\), \(\gamma\) and \(\gamma'\). Furthermore,
\[
P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\} = P\left\{\begin{matrix} a' & b' & c' & \\ \alpha & \beta & \gamma & x' \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\},
\]
if we substitute for \(x'\) a rational expression of the first degree in \(x\) that takes the values \(a', b', c'\) for \(x = a, b, c\).

For \(P\left\{\begin{matrix} 0 & \infty & 1 & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\}\), to which all P-functions with the same \(\alpha, \alpha', \Wdots{3}, \gamma'\) can therefore be reduced, I shall also use the shorter notation \(P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\).

In such a function, then, we may exchange the two quantities within each of the pairs \(\alpha, \alpha'\); \(\beta, \beta'\); \(\gamma, \gamma'\), and may also interchange the three pairs of quantities at will, provided only that in the resulting P-function we substitute for the variable a rational expression of the first degree in \(x\) that takes the values \(0, \infty, 1\) at the values of \(x\) belonging to the first,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0086}{IV}{70}\WHead{L}{70}{IV. Contributions to the theory}}%
\Folio{R-0086}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0086}{70}}%
second, and third pairs of exponents of this function. In this way we get the function \(P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\) expressed in terms of P-functions with the variables \(x\), \(1-x\), \(\frac{1}{x}\), \(1-\frac{1}{x}\), \(\frac{x}{x-1}\), \(\frac{1}{1-x}\) and the same exponents in a different order.

It follows further from the definition that
\[
P\left\{\begin{matrix} a & b & c & \\ \alpha & \beta & \gamma & x \\ \alpha' & \beta' & \gamma' & \end{matrix}\right\} \Bigl(\tfrac{x-a}{x-b}\Bigr)^{\delta} = P\left\{\begin{matrix} a & b & c & \\ \alpha+\delta & \beta-\delta & \gamma & x \\ \alpha'+\delta & \beta'-\delta & \gamma' & \end{matrix}\right\};
\]
and hence also that
\[
x^{\delta}\,(1-x)^{\varepsilon}\;P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right) = P\left(\begin{matrix} \alpha+\delta & \beta-\delta-\varepsilon & \gamma+\varepsilon \\ \alpha'+\delta & \beta'-\delta-\varepsilon & \gamma'+\varepsilon \end{matrix}\ x\right).
\]
This transformation lets us give two exponents from different pairs any prescribed values, and since the exponents satisfy the condition \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' = 1\), we can use any other values for the exponents for which the three differences \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) are the same. For this reason, to make the whole easier to survey, I shall later use
\[
P(\alpha-\alpha', \beta-\beta', \gamma-\gamma', x)
\]
to denote all the functions included in the form \(x^{\delta}\,(1-x)^{\varepsilon}\,P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\).

\begin{center}
3.
\end{center}

The first thing we need now is to look a little more closely at how the function behaves. To this end imagine a closed line \(l\) drawn through all the branch points of the function, dividing the aggregate of complex values into two domains of quantities. Within each domain every branch of the function will then vary continuously and separately from the rest; but on their common boundary line, the relations between the branches in the two domains will be different on different parts of the boundary. To express these relations more conveniently, I shall denote the linear expressions formed with the system of coefficients \(S = \begin{pmatrix} p, q \\ r, s \end{pmatrix}\) from the quantities \(t\), \(u\), namely \(pt + qu\), \(rt + su\), by \((S)\,(t, u)\). Further, by analogy with \textls{Gauss's} proposed name “positive lateral unit” for \(+\,i\), let the “positive” lateral direction relative to a given direction be the one that bears the same relation to it%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0087}{IV}{71}\WHead{R}{71}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}}%
\Folio{R-0087}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0087}{71}}%
as \(+\,i\) does to 1 (so in the usual representation of complex quantities it is the one to the left). Accordingly, \(x\) makes a “positive circuit around a branch value \(a\)” when it traverses the whole boundary of a domain of quantities containing this and no other branch value, in the direction positive relative to the direction from inside to outside. Now let the line \(l\) pass in order through the points \(x = c\), \(x = b\), \(x = a\), and let \(P'\), \(P''\) be two branches of the function \(P\) in the domain on the positive side of the line that are not in a constant ratio. Every other branch \(P'''\) can then be expressed linearly in \(P'\) and \(P''\) with constant coefficients, since \(c'''\) cannot vanish in the equation \(c'\,P' + c''\,P'' + c'''\,P''' = 0\), which we have assumed holds. Now suppose \(P'\), \(P''\) pass on a positive circuit of the quantity \(x\) around \(a\) into \((A)\,(P', P'')\), around \(b\) into \((B)\,(P', P'')\), and around \(c\) into \((C)\,(P', P'')\). The coefficients of the systems \((A)\), \((B)\), \((C)\) will then completely determine the periodicity of the function. But there are still relations among these systems. For when \(x\) runs along the negative bank of the line \(l\), the functions \(P'\), \(P''\) must return to their former values, since the path it traverses forms, on the negative side, the whole boundary of a domain of quantities in which these functions are single-valued everywhere. But this is the same as if the value \(x\) proceeded from one of the values \(c\), \(b\), \(a\) to the next on the positive side, and each time went around the value it reached in the positive sense, with \((P', P'')\) passing successively into \((C)\,(P', P'')\), \((C)\,(B)\,(P', P'')\), and finally into \((C)\,(B)\,(A)\,(P', P'')\). Thus
\[
(C)\,(B)\,(A) = \begin{pmatrix} 1, 0 \\ 0, 1 \end{pmatrix}, \tag*{(1)}
\]
which supplies four equations of condition among the twelve coefficients of \(A\), \(B\), \(C\).

To fix ideas as I discuss these equations of condition, I shall restrict myself to the function \(P\left(\begin{matrix} \alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma' \end{matrix}, x\right)\), that is, to the case \(a = 0\), \(b = \infty\), \(c = 1\), which does not materially limit the generality of the results. For the line \(l\) to be drawn through \(1, \infty, 0\), I choose the line of real values, which, in order to pass through \(c\), \(b\), \(a\) in succession, must be directed from \(-\infty\) to \(+\infty\). Within the domain on the positive side of this line, which contains the complex values whose imaginary part is positive, the components of the function \(P\) characterized above, the quantities \(P^\alpha\), \(P^{\alpha'}\), \(P^{\beta}\), \(P^{\beta'}\), \(P^{\gamma}\), \(P^{\gamma'}\), are single-valued%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0088}{IV}{72}\WHead{L}{72}{IV. Contributions to the theory}}%
\Folio{R-0088}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0088}{72}}%
functions of \(x\). Once the function \(P\) is given, they are completely determined apart from constant factors that depend on the choice of the quantities \(c_\alpha, c_{\alpha'}, \Wdots{3}, c_{\gamma'}\). When the quantity \(x\) makes a positive circuit around 0, the functions \(P^\alpha\), \(P^{\alpha'}\) pass into \(P^\alpha e^{\alpha 2\pi i}\), \(P^{\alpha'} e^{\alpha' 2\pi i}\). Likewise, on a positive circuit of this quantity around \(\infty\), the functions \(P^\beta\), \(P^{\beta'}\) pass into \(P^\beta e^{\beta 2\pi i}\), \(P^{\beta'} e^{\beta' 2\pi i}\), and on a positive circuit around 1 the functions \(P^\gamma\), \(P^{\gamma'}\) pass into \(P^\gamma e^{\gamma 2\pi i}\), \(P^{\gamma'} e^{\gamma' 2\pi i}\). If \(P'\) denotes the value into which \(P\) passes when \(x\) makes a positive circuit around 0, then
\[ P = c_\alpha\, P^\alpha + c_{\alpha'}\, P^{\alpha'},\ P' = c_\alpha\, e^{\alpha 2\pi i}\, P^\alpha + c_{\alpha'}\, e^{\alpha' 2\pi i}\, P^{\alpha'}. \]
These expressions have a nonzero determinant since, by assumption, \(\alpha-\alpha'\) is not an integer, and hence, conversely, \(P^\alpha\), \(P^{\alpha'}\) can be expressed linearly with constant coefficients in terms of \(P, P'\), and thus also in terms of \(P^\beta, P^{\beta'}\) or \(P^\gamma\, P^{\gamma'}\). If we now set
\[ \begin{aligned} P^\alpha &= \alpha_\beta\, P^\beta + \alpha_{\beta'}\, P^{\beta'} = \alpha_\gamma\, P^\gamma + \alpha_{\gamma'}\, P^{\gamma'},\\ P^{\alpha'} &= \alpha'_\beta\, P^\beta + \alpha'_{\beta'}\, P^{\beta'} = \alpha'_\gamma\, P^\gamma + \alpha'_{\gamma'}\, P^{\gamma'}, \end{aligned} \]

\noindent and write for short \(\left\{\begin{matrix}\alpha_\beta, & \alpha_{\beta'}\\ \alpha'_\beta, & \alpha'_{\beta'}\end{matrix}\right\} = (b)\), \(\left\{\begin{matrix}\alpha_\gamma, & \alpha_{\gamma'}\\ \alpha'_\gamma, & \alpha'_{\gamma'}\end{matrix}\right\} = (c)\),

\noindent with \((b)\) and \((c)\) having inverse substitutions \((b)^{-1}\) and \((c)^{-1}\), we get for the functions \((P^\alpha, P^{\alpha'})\) the substitutions
\[ (A) = \left\{\begin{array}{@{}l@{\,}l@{}} e^{\alpha 2\pi i}, & 0\\ 0 & , e^{\alpha' 2\pi i}\end{array}\right\}, (B) = (b)\left\{\begin{array}{@{}l@{\,}l@{}} e^{\beta 2\pi i}, & 0\\ 0 & , e^{\beta' 2\pi i}\end{array}\right\}(b)^{-1}, (C) = (c)\left\{\begin{array}{@{}l@{\,}l@{}} e^{\gamma 2\pi i}, & 0\\ 0 & , e^{\gamma' 2\pi i}\end{array}\right\}(c)^{-1}. \]
Now since the determinant of a composite substitution equals the product of the determinants of its components, the equation \((C)\ (B)\ (A) = \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}\) first gives
\[ \begin{aligned} 1 &= \mathrm{Det}\,(A)\ \mathrm{Det}\,(B)\ \mathrm{Det}\,(C)\\ &= e^{(\alpha+\alpha'+\beta+\beta'+\gamma+\gamma')2\pi i}\ \mathrm{Det}\,(b)\ \mathrm{Det}\,(b)^{-1}\ \mathrm{Det}\,(c)\ \mathrm{Det}\,(c)^{-1}, \end{aligned} \]

\noindent or, since \(\mathrm{Det}\,(b)\ \mathrm{Det}\,(b)^{-1} = 1\), \(\mathrm{Det}\,(c)\ \mathrm{Det}\,(c)^{-1} = 1\),

\noindent (2)\enspace \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' =\) an integer, which is consistent with the assumption above that this sum of exponents is \(= 1\).

The remaining three relations in \((C)\,(B)\,(A) = \begin{pmatrix}1, & 0\\ 0, & 1\end{pmatrix}\) give three conditions on \((b)\) and \((c)\), but these are more easily found as follows.

If \(x\) goes in the negative direction first around 0 and then around \(\infty\), the path it follows is at the same time a positive circuit around 1. The value into which \(P^\alpha\) passes is therefore
\[ {}= \alpha_\gamma\, e^{\gamma 2\pi i}\, P^\gamma + \alpha_{\gamma'}\, e^{\gamma' 2\pi i}\, P^{\gamma'} = (\alpha_\beta\, e^{-\beta 2\pi i}\, P^\beta + \alpha_{\beta'}\, e^{-\beta' 2\pi i}\, P^{\beta'})\, e^{-\alpha 2\pi i}. \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0089}{IV}{73}\WHead{R}{73}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}}%
\Folio{R-0089}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0089}{73}}%
If we multiply this equation by an arbitrary factor \(e^{-\sigma\pi i}\) and the equation
\[ \alpha_\gamma\, P^\gamma + \alpha_{\gamma'}\, P^{\gamma'} = \alpha_\beta\, P^\beta + \alpha_{\beta'}\Sic{12}\, P^{\beta'} \text{ by } e^{\sigma\pi i}, \]
then subtract, we get, after dropping a common factor,
\[ \begin{gathered} \alpha_\gamma \sin(\sigma-\gamma)\pi\, e^{\gamma\pi i}\, P^\gamma + \alpha_{\gamma'} \sin(\sigma-\gamma')\pi\, e^{\gamma'\pi i}\, P^{\gamma'} =\\ \alpha_\beta \sin(\sigma+\alpha+\beta)\pi\, e^{-(\alpha+\beta)\pi i}\, P^\beta + \alpha_{\beta'} \sin(\sigma+\alpha+\beta')\pi\, e^{-(\alpha+\beta')\pi i}\, P^{\beta'}. \end{gathered} \]
For much the same reasons, if we put \(\alpha'\) for \(\alpha\) everywhere, we also have the equation
\[ \begin{gathered} \alpha'_\gamma \sin(\sigma-\gamma)\pi\, e^{\gamma\pi i}\, P^\gamma + \alpha'_{\gamma'} \sin(\sigma-\gamma')\pi\, e^{\gamma'\pi i}\, P^{\gamma'} =\\ \alpha'_\beta \sin(\sigma+\alpha'+\beta)\pi\, e^{-(\alpha'+\beta)\pi i}\, P^\beta + \alpha'_{\beta'} \sin(\sigma+\alpha'+\beta')\pi\, e^{-(\alpha'+\beta')\pi i}\, P^{\beta'} \end{gathered} \]
with the arbitrary quantity \(\sigma\). If we eliminate one of the functions, say \(P^{\gamma'}\), from both equations by choosing \(\sigma\) accordingly, the resulting equations can differ only by a common constant factor, since \(\frac{P^\beta}{P^{\beta'}}\) is not constant. Eliminating \(P^{\gamma'}\) thus gives
\[ \frac{\alpha_\gamma}{\alpha'_\gamma} = \frac{\alpha_\beta \sin(\alpha+\beta+\gamma')\pi\, e^{-\alpha\pi i}}{\alpha'_\beta \sin(\alpha'+\beta+\gamma')\pi\, e^{-\alpha'\pi i}} = \frac{\alpha_{\beta'} \sin(\alpha+\beta'+\gamma')\pi\, e^{-\alpha\pi i}}{\alpha'_{\beta'} \sin(\alpha'+\beta'+\gamma')\pi\, e^{-\alpha'\pi i}}, \tag*{(3)} \]
and eliminating \(P^\gamma\) in the same way gives
\[ \frac{\alpha_{\gamma'}}{\alpha'_{\gamma'}} = \frac{\alpha_\beta \sin(\alpha+\beta+\gamma)\pi\, e^{-\alpha\pi i}}{\alpha'_\beta \sin(\alpha'+\beta+\gamma)\pi\, e^{-\alpha'\pi i}} = \frac{\alpha_{\beta'} \sin(\alpha+\beta'+\gamma)\pi\, e^{-\alpha\pi i}}{\alpha'_{\beta'} \sin(\alpha'+\beta'+\gamma)\pi\, e^{-\alpha'\pi i}}. \tag*{(3)} \]
These are the four relations we were looking for. They give the ratios of the quotients \(\frac{\alpha_\beta}{\alpha'_\beta}\), \(\frac{\alpha_{\beta'}}{\alpha'_{\beta'}}\), \(\frac{\alpha_\gamma}{\alpha'_\gamma}\), \(\frac{\alpha_{\gamma'}}{\alpha'_{\gamma'}}\) to one another. The two values of \(\frac{\alpha_\beta}{\alpha'_\beta} : \frac{\alpha_{\beta'}}{\alpha'_{\beta'}}\) that follow from the second and fourth are easily seen to be equal, by \(\alpha + \alpha' + \beta + \beta' + \gamma + \gamma' = 1\) and the identity \(\sin s\pi = \sin(1-s)\pi\).

Thus, among the quantities \(\frac{\alpha_\beta}{\alpha'_\beta}\), \(\frac{\alpha_{\beta'}}{\alpha'_{\beta'}}\), \(\frac{\alpha_\gamma}{\alpha'_\gamma}\), \(\frac{\alpha_{\gamma'}}{\alpha'_{\gamma'}}\), any one, for example \(\frac{\alpha_\beta}{\alpha'_\beta}\), determines the others, and the three quantities \(\alpha'_{\beta'}\), \(\alpha'_\gamma\), \(\alpha'_{\gamma'}\) are determined by the five quantities \(\alpha_\beta\), \(\alpha'_\beta\), \(\alpha_{\beta'}\), \(\alpha_\gamma\), \(\alpha_{\gamma'}\). But these five quantities depend on the factors that are still arbitrary in \(P^\alpha\), \(P^{\alpha'}\), \(P^\beta\), \(P^{\beta'}\), \(P^\gamma\), \(P^{\gamma'}\) once the function \(P\) is given, or rather on the ratios of those factors, and can be made to take any finite values by choosing the factors appropriately. \WMark{(\textsuperscript{1})}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0090}{IV}{74}\WHead{L}{74}{IV. Contributions to the theory}}%
\Folio{R-0090}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0090}{74}}%
\begin{center}
4.
\end{center}

The remark just made prepares the way for the theorem that, in two P-functions with the same exponents, the components corresponding to the same exponents differ only by a constant factor.

Indeed, if \(P_1\) is a function with the same exponents as \(P\), we can take the five quantities \(\alpha_\beta\), \(\alpha_{\beta'}\), \(\alpha_\gamma\), \(\alpha_{\gamma'}\) and \(\alpha'_\beta\) to be the same for both functions, and then the quantities \(\alpha'_{\beta'}\), \(\alpha'_\gamma\), \(\alpha'_{\gamma'}\) must also agree for the two. We therefore have at the same time
\[ (P^\alpha, P^{\alpha'}) = (b)\,(P^\beta, P^{\beta'}) = (c)\,(P^\gamma, P^{\gamma'}) \]
and
\[ (P_1{}^\alpha, P_1{}^{\alpha'}) = (b)\,(P_1{}^\beta, P_1{}^{\beta'}) = (c)\,(P_1{}^\gamma, P_1{}^{\gamma'}), \]
so
\[ (P^\alpha P_1{}^{\alpha'} - P^{\alpha'} P_1{}^\alpha) = \mathrm{Det}(b)(P^\beta P_1{}^{\beta'} - P^{\beta'} P_1{}^\beta) = \mathrm{Det}(c)(P^\gamma P_1{}^{\gamma'} - P^{\gamma'} P_1{}^\gamma). \]
The first of these three expressions, multiplied by \(x^{-\alpha-\alpha'}\), obviously remains single-valued and finite at \(x = 0\); so does the second, multiplied by \(x^{\beta+\beta'} = x^{-\alpha-\alpha'-\gamma-\gamma'+1}\), at \(x = \infty\), and the third, multiplied by \((1-x)^{-\gamma-\gamma'}\), at \(x = 1\); and the same holds for all three expressions for all values of \(x\) other than 0, \(\infty\), 1. Hence
\[ (P^\alpha\, P_1{}^{\alpha'} - P^{\alpha'}\, P_1{}^\alpha)\ x^{-\alpha-\alpha'}\ (1-x)^{-\gamma-\gamma'} \]
is an everywhere continuous and single-valued function, and therefore a constant. It is also \(= 0\) for \(x = \infty\), and so must be \(= 0\) everywhere.

It follows that
\[ \begin{aligned} &\frac{P_1{}^{\alpha'}}{P^{\alpha'}} = \frac{P_1{}^\alpha}{P^\alpha}\\ &\frac{P_1{}^\beta}{P^\beta} = \frac{P_1{}^{\beta'}}{P^{\beta'}} = \frac{\alpha_\beta\, P_1{}^\beta + \alpha_{\beta'}\, P_1{}^{\beta'}}{\alpha_\beta\, P^\beta + \alpha_{\beta'}\, P^{\beta'}} = \frac{P_1{}^\alpha}{P^\alpha}\\ &\frac{P_1{}^\gamma}{P^\gamma} = \frac{P_1{}^{\gamma'}}{P^{\gamma'}} = \frac{\alpha_\gamma\, P_1{}^\gamma + \alpha_{\gamma'}\, P_1{}^{\gamma'}}{\alpha_\gamma\, P^\gamma + \alpha_{\gamma'}\, P^{\gamma'}} = \frac{P_1{}^\alpha}{P^\alpha}\,. \end{aligned} \]

The function \(\frac{P_1{}^\alpha}{P^\alpha}\) is therefore single-valued; it must also be finite everywhere and hence, as we wish to prove, constant, once we show that \(P^\alpha\) and \(P^{\alpha'}\) cannot both vanish at a value of \(x\) other than 0, 1, \(\infty\).

To this end notice that
\[ \begin{gathered} P^\alpha \frac{dP^{\alpha'}}{dx} - P^{\alpha'} \frac{dP^\alpha}{dx} = \mathrm{Det}\,(b) \left(P^\beta \frac{dP^{\beta'}}{dx} - P^{\beta'}\ \frac{dP^\beta}{dx}\right)\\ = \mathrm{Det}\,(c) \left(P^\gamma \frac{dP^{\gamma'}}{dx} - P^{\gamma'} \frac{dP^\gamma}{dx}\right), \end{gathered} \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0091}{IV}{75}\WHead{R}{75}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}}%
\Folio{R-0091}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0091}{75}}%
\noindent and that this expression therefore becomes infinitely small at \(x = 0, \infty, 1\) to orders \(\alpha + \alpha' - 1, \beta + \beta' + 1 = 2 - \alpha - \alpha' - \gamma \mathbin{-} \gamma', \gamma + \gamma' - 1\), respectively, but otherwise remains continuous and single-valued, so that
\[ \left(P^\alpha \frac{dP^{\alpha'}}{dx} - P^{\alpha'} \frac{dP^\alpha}{dx}\right) x^{-\alpha-\alpha'+1}\, (1-x)^{-\gamma-\gamma'+1} \]
is an everywhere continuous and single-valued function, and consequently has a constant value. This constant value is necessarily nonzero, for otherwise \(\log P^\alpha - \log P^{\alpha'} =\) const., and hence \(\alpha = \alpha'\), contrary to the assumption; obviously it would have to be zero if, at any value of \(x\) other than 0, 1, \(\infty\), \(P^\alpha\) and \(P^{\alpha'}\) vanished together, since \(\frac{dP^\alpha}{dx}\), \(\frac{dP^{\alpha'}}{dx}\), as derivatives of functions that remain single-valued and continuous, cannot become infinite.

Thus \(P^\alpha\) and \(P^{\alpha'}\) are not both \(= 0\) for any value of \(x\) other than 0, 1, \(\infty\), and the single-valued function
\[ \frac{P_1{}^\alpha}{P^\alpha} = \frac{P_1{}^{\alpha'}}{P^{\alpha'}} = \frac{P_1{}^\beta}{P^\beta} = \frac{P_1{}^{\beta'}}{P^{\beta'}} = \frac{P_1{}^\gamma}{P^\gamma} = \frac{P_1{}^{\gamma'}}{P^{\gamma'}} \]
remains finite everywhere and is therefore constant, Q. E. D.

It follows from the theorem just proved that every other P-function with the same exponents can be expressed linearly with constant coefficients in two branches of a single P-function whose quotient is not constant, and that the properties required in Art. 1 determine the function to be defined completely, up to two constants that enter into it linearly. In each case these are easily found from the values of the function at special values of the variable, most conveniently by setting the variable equal to one of the branch values.

Whether a function satisfying those conditions always exists is, to be sure, still unsettled, but actually representing the function by definite integrals and hypergeometric series will settle the question later, so it calls for no separate investigation.

\begin{center}
5.
\end{center}

Besides the transformations of Art. 2 that are possible for any values of the exponents, two more transformations follow readily from the definition:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0092}{IV}{76}\WHead{L}{76}{IV. Contributions to the theory}}%
\Folio{R-0092}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0092}{76}}%
\[ \tag*{(A)} P\left\{\begin{matrix} 0 & \infty & 1 & \\ 0 & \beta & \gamma & x \\ \frac12 & \beta' & \gamma' & \end{matrix}\right\} = P\left\{\begin{matrix} -1 & \infty & 1 & \\ \gamma & 2\beta & \gamma & \surd x \\ \gamma' & 2\beta' & \gamma' & \end{matrix}\right\}, \]
where, by what precedes, we must have \(\beta+\beta'+\gamma+\gamma'=\frac12\), and
\[ \tag*{(B)} P\left\{\begin{matrix} 0 & \infty & 1 & \\ 0 & 0 & \gamma & x \\ \frac13 & \frac13 & \gamma' & \end{matrix}\right\} = P\left\{\begin{matrix} 1 & \varrho & \varrho^2 & \\ \gamma & \gamma & \gamma & \sqrt[3]{x} \\ \gamma' & \gamma' & \gamma' & \end{matrix}\right\}, \]
where \(\gamma+\gamma'=\frac13\) and \(\varrho\) denotes an imaginary cube root of unity. To get a convenient view of all the functions that can be reduced to one another by these transformations, it is useful to introduce the differences of the exponents in place of the exponents themselves and, as proposed above, to denote by \(P(\alpha-\alpha', \beta-\beta', \gamma-\gamma', x)\) all the functions included in the form \(x^\delta(1-x)^\varepsilon P\left(\begin{matrix}\alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma'\end{matrix}, x\right)\), calling \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) the first, second, and third differences of exponents.

It follows from the formulas in Art. 2 that in the function
\[ P(\lambda, \mu, \nu, x) \]
any of the quantities \(\lambda\), \(\mu\), \(\nu\) may be replaced by its negative, and the three may be interchanged at will. The variable then takes one of the 6 values \(x\), \(1-x\), \(\frac{1}{x}\), \(1-\frac{1}{x}\), \(\frac{1}{1-x}\), \(\frac{x}{x-1}\); of the 48 P-functions that thus result, each group of \textls{eight} that differ only in the signs of the quantities \(\lambda\), \(\mu\), \(\nu\) has the same variable.

Of the transformations A and B given in this Art., the first applies if either one of the differences of exponents is equal to \(\frac12\) or two are equal to each other; the second, if either two of them are \(=\frac13\) or all three are equal. By applying these transformations successively we can therefore express the following functions in terms of one another:
\[ \tag*{I.} P(\mu, \nu, \tfrac12, x_2),\ P(\mu, 2\nu, \mu, x_1) \text{ and } P(\nu, 2\mu, \nu, x_3), \]

\[ \text{where } \surd(1-x_2) = 1-2x_1,\ \surd\left(1-\frac{1}{x_2}\right) = 1-2x_3, \text{ hence} \]

\[ x_2 = 4x_1(1-x_1) = \frac{1}{4x_3(1-x_3)} \text{ follows.} \]

\[ \tag*{II.} P(\nu, \nu, \nu, x_3),\ P\left(\nu, \frac{\nu}{2}, \tfrac12, x_2\right),\ P\left(\frac{\nu}{2}, 2\nu, \frac{\nu}{2}, x_1\right), \]

\[ P(\tfrac13, \nu, \tfrac13, x_4),\ P\left(\tfrac13, \frac{\nu}{2}, \tfrac12, x_5\right),\ P\left(\frac{\nu}{2}, \tfrac23, \frac{\nu}{2}, x_6\right), \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0093}{IV}{77}\WHead{R}{77}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}}%
\Folio{R-0093}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0093}{77}}%
\noindent
\begin{flalign*}
&\text{if } 1-\frac{1}{x_4} = \left(\frac{x_3+\varrho}{x_3+\varrho^2}\right)^3 \text{ and consequently } \frac{1}{x_4} = \frac{3(\varrho-\varrho^2)x_3(1-x_3)}{(\varrho^2+x_3)^3}, &&\\
&x_4(1-x_4) = \frac{(\varrho+x_3)^3(\varrho^2+x_3)^3}{27x_3{}^2(1-x_3)^2} = \frac{(1-x_3(1-x_3))^3}{27x_3{}^2(1-x_3)^2}\text{; further, by I.} &&\\
&4x_4(1-x_4) = x_5 = \frac{1}{4x_6(1-x_6)},\ 4x_3(1-x_3) = x_2 = \frac{1}{4x_1(1-x_1)}. &&.
\end{flalign*}

\begin{align*}
\tag*{III.} &P(\nu, \nu, \tfrac12, x_2),\ P(\nu, 2\nu, \nu, x_1),\\
&P(\tfrac14, \nu, \tfrac12, x_3),\ P(\tfrac14, 2\nu, \tfrac14, x_4),
\end{align*}

\[ \text{if } x_3 = \tfrac14\left(2-x_2-\frac{1}{x_2}\right) = 4x_4(1-x_4),\ x_2 = 4x_1(1-x_1). \]
All these functions can be transformed further by the general transformations, so that we can interchange their differences of exponents at will and give them any signs. Apart from the two transcendental functions II and III, if one difference of exponents is to remain arbitrary, the only function that allows transformations A and B to be repeated more often is \(P(\nu, \frac12, \frac12) = P(\nu, 1, \nu)\); this, however, since
\[ P\left(\begin{matrix} 0 & 0 & 0 \\ \nu & -\nu & 1 \end{matrix}\; x\right) = \text{const. } x^\nu + \text{const.}', \]
leads to quite elementary formulas.

Indeed, transformation B applies only to \(P(\nu, \nu, \nu)\) or \(P(\frac13, \nu, \frac13)\), and hence only to the transcendental function II. Transformation A, on the other hand, can be repeated more often than in I only if either one of the quantities \(\mu\), \(\nu\), \(2\mu\), \(2\nu\) is set equal to \(\frac12\), or one of the equations \(\mu=\nu\), \(\mu=2\nu\), \(\nu=2\mu\) is assumed. Of these assumptions, \(\mu=2\nu\) or \(\nu=2\mu\) leads to the transcendental function II; \(\mu=\nu\), as well as \(2\mu\) or \(2\nu=\frac12\), leads to the transcendental function III; and finally \(\mu\) or \(\nu=\frac12\) leads to the function \(P(\nu, \frac12, \frac12)\).

The number of distinct expressions that these transformations give for each of the transcendental functions I–III is found by taking into account that all the roots of the equations defining the variables in the preceding P-functions are admissible as variables, and that each root belongs to a system of 6 values that the general transformation allows us to substitute for one another as variables.

But in case I the two values apiece of \(x_1\) and \(x_3\) that belong to a given \(x_2\) lead in each case to the same system of 6 values, so that each of the functions in I can be expressed in terms of P-functions with \(6\pdot3=18\) distinct variables.

In case II, among the values belonging to a given value of \(x_5\), the two values apiece of \(x_6\) and \(x_4\), all 6 values of \(x_3\), and the 6 values of \(x_1\) taken two at a time lead in each group to the same system%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0094}{IV}{78}\WHead{L}{78}{IV. Contributions to the theory}}%
\Folio{R-0094}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0094}{78}}%
of 6 values, while the three values of \(x_2\) lead to three distinct systems of 6 values each. Thus \(x_1\) and \(x_2\) each give three systems of 6 values, and \(x_3\), \(x_4\), \(x_5\), \(x_6\) each give one, making altogether \(6\pdot10=60\) values whose P-functions express each of the functions in II.

Finally, in case III, \(x_3\), the two values of \(x_2\), the two values of \(x_4\), and the four values of \(x_1\) taken two at a time each give a system of 6 values, so that each of the functions in III can be represented by P-functions of \(6\pdot5=30\) distinct variables.

Now in every P-function the general transformations allow the differences of exponents to be given arbitrary signs without changing the variable, and since none of these differences of exponents is \(=0\), one and the same function can be represented in 8 different ways as a P-function of the same variable. The total number of expressions is therefore \(8\pdot6\pdot3=144\) in case I, \(8\pdot6\pdot10=480\) in case II, and \(8\pdot6\pdot5=240\) in case III.

\begin{center}6.\end{center}

If we change every exponent of a P-function by an integer, the following quantities in equations (3) of Art. 3 remain unchanged:
\begin{gather*}
\frac{\sin(\alpha+\beta+\gamma')\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta+\gamma')\pi\, e^{-\alpha'\pi i}},\quad \frac{\sin(\alpha+\beta'+\gamma')\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta'+\gamma')\pi\, e^{-\alpha'\pi i}}\\
\frac{\sin(\alpha+\beta+\gamma)\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta+\gamma)\pi\, e^{-\alpha'\pi i}},\quad \frac{\sin(\alpha+\beta'+\gamma)\,\pi\, e^{-\alpha\pi i}}{\sin(\alpha'+\beta'+\gamma)\,\pi\, e^{-\alpha'\pi i}}.
\end{gather*}

So if, in the functions \(P\left(\begin{matrix}\alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right)\), \(P_1\left(\begin{matrix}\alpha_1 & \beta_1 & \gamma_1 \\ \alpha_1' & \beta_1' & \gamma_1'\end{matrix}\; x\right)\), the corresponding exponents \(\alpha_1\) and \(\alpha\), etc., differ by integers, we can take the eight quantities \((\alpha_\beta)_1\), \((\alpha'_\beta)_1\), \((\alpha_{\beta'})_1\), \Wdots{3} to be equal to the eight quantities \(\alpha_\beta\), \(\alpha'_\beta\), \(\alpha_{\beta'}\), \Wdots{3}, since if the five arbitrary ones are equal, the other three are equal as well.

By the reasoning used in Art. 4, it follows that
\[ P^\alpha P_1{}^{\alpha'_1} - P^{\alpha'} P_1{}^{\alpha_1} = \mathrm{Det}(b)(P^\beta P_1{}^{\beta'_1} - P^{\beta'} P_1{}^{\beta_1}) = \mathrm{Det}(c)(P^\gamma P_1{}^{\gamma'_1} - P^{\gamma'} P_1{}^{\gamma_1}); \]
and if, in each of the pairs \(\alpha+\alpha_1'\) and \(\alpha_1+\alpha'\), \(\beta+\beta_1'\) and \(\beta_1+\beta'\), \(\gamma+\gamma_1'\) and \(\gamma_1+\gamma'\), we take the member that is smaller than the other by a \textit{positive} integer and denote these members in order by \(\overline{\alpha}\), \(\overline{\beta}\), \(\overline{\gamma}\), then
\[ (P^\alpha P_1{}^{\alpha'_1} - P^{\alpha'} P_1{}^{\alpha_1})\, x^{-\overline{\alpha}}(1-x)^{-\overline{\gamma}} \]
is a function of \(x\) that remains single-valued and finite for \(x=0\), \(x=1\), and all other finite values of \(x\), but at \(x=\infty\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0095}{IV}{79}\WHead{R}{79}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}}%
\Folio{R-0095}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0095}{79}}%
becomes infinite of order \(-\overline{\alpha}-\overline{\gamma}-\overline{\beta}\), and hence is a polynomial \(F\) of degree \(-\overline{\alpha}-\overline{\beta}-\overline{\gamma}\).

Now denote the differences of exponents \(\alpha-\alpha'\), \(\beta-\beta'\), \(\gamma-\gamma'\) by \(\lambda\), \(\mu\), \(\nu\), as before. The first thing to note about them is that their sum changes by an even number when all the exponents change by integers: it exceeds the sum of all the exponents, which remains unchanged, \(=1\), by
\[ -2(\alpha'+\beta'+\gamma'), \]
and this quantity changes by an even number. But they can change by any integers whose sum is even. If we further denote \(\alpha_1-\alpha_1'\), \(\beta_1-\beta_1'\), \(\gamma_1-\gamma_1'\) by \(\lambda_1\), \(\mu_1\), \(\nu_1\), and the absolute values of the differences \(\lambda-\lambda_1\), \(\mu-\mu_1\), \(\nu-\nu_1\) by \(\varDelta\lambda\), \(\varDelta\mu\), \(\varDelta\nu\), then the one of the quantities \(\alpha+\alpha_1'\) and \(\alpha'+\alpha_1\) that is smaller than the other by the positive number \(\varDelta\lambda\) is
\begin{align*}
&= \frac{\alpha+\alpha_1'+\alpha'+\alpha_1}{2} - \frac{\varDelta\lambda}{2}, \text{ hence}\\
&-\overline{\alpha} = \frac{\varDelta\lambda}{2} - \frac{\alpha+\alpha_1'+\alpha'+\alpha_1}{2} \text{ and likewise}\\
&-\overline{\beta} = \frac{\varDelta\mu}{2} - \frac{\beta+\beta_1'+\beta'+\beta_1}{2}\\
&-\overline{\gamma} = \frac{\varDelta\nu}{2} - \frac{\gamma+\gamma_1'+\gamma'+\gamma_1}{2}.
\end{align*}
The degree of the polynomial \(F\), which is equal to the sum of these quantities, is therefore
\[ = \frac{\varDelta\lambda+\varDelta\mu+\varDelta\nu}{2} - 1. \]

\begin{center}7.\end{center}

Suppose now that \(P\left(\begin{matrix}\alpha & \beta & \gamma \\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right)\), \(P_1\left(\begin{matrix}\alpha_1 & \beta_1 & \gamma_1 \\ \alpha_1' & \beta_1' & \gamma_1'\end{matrix}\; x\right)\), \(P_2\left(\begin{matrix}\alpha_2 & \beta_2 & \gamma_2 \\ \alpha_2' & \beta_2' & \gamma_2'\end{matrix}\; x\right)\) are three functions in which the corresponding exponents differ by integers. Then this theorem, together with the identity
\begin{gather*}
P^\alpha(P_1{}^{\alpha_1}P_2{}^{\alpha'_2} - P_1{}^{\alpha'_1}P_2{}^{\alpha_2}) + P_1{}^{\alpha_1}(P_2{}^{\alpha_2}P^{\alpha'} - P_2{}^{\alpha'_2}P^\alpha)\\
+ P_2{}^{\alpha_2}(P^\alpha P_1{}^{\alpha'_1} - P^{\alpha'}P_1{}^{\alpha_1}) = 0,
\end{gather*}
yields the important theorem that their corresponding terms satisfy a linear homogeneous equation whose coefficients are polynomials in \(x\), and hence that \begin{quote} “all P-functions whose corresponding exponents differ by integers can be expressed in terms of any two of them \end{quote}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0096}{IV}{80}\WHead{L}{80}{IV. Contributions to the theory}}%
\Folio{R-0096}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0096}{80}}%
linearly with rational functions of \(x\) as coefficients.”

One particular consequence of the arguments used to prove this theorem is that the second derivative of a P-function can be expressed linearly in the first derivative and the function itself, with rational functions as coefficients, so that the function satisfies a linear homogeneous differential equation of the second order.

To make the derivation as simple as possible, let us restrict ourselves to the case \(\gamma = 0\), to which the general case is easily reduced by Art. 2, and put \(P = y\), \(P^{\alpha} = y'\), \(P^{\alpha'} = y''\). We find that the functions
\begin{gather*}
y'\,\frac{d y''}{d\log x} - y''\,\frac{d y'}{d\log x},\\
\frac{d^{2} y'}{d\log x^{2}}\,y'' - \frac{d^{2} y''}{d\log x^{2}}\,y',\\
\frac{d y'}{d\log x}\,\frac{d^{2} y''}{d\log x^{2}} - \frac{d y''}{d\log x}\,\frac{d^{2} y'}{d\log x^{2}},
\end{gather*}
when multiplied by \(x^{-\alpha-\alpha'}\,(1-x)^{-\gamma'+2}\), remain finite and single-valued for finite values of \(x\) and become infinite of the first order at \(x = \infty\). Moreover, the first of these products becomes infinitely small of the first order at \(x = 1\). Hence for
\[y = \text{const.}'\,y' + \text{const.}''\,y''\]
there is an equation of the form
\[(1-x)\,\frac{d^{2} y}{d\log x^{2}} - (A+Bx)\,\frac{d y}{d\log x} + (A'-B'x)\,y = 0,\]
in which \(A\), \(B\), \(A'\), \(B'\) denote constants still to be determined.

By the method of undetermined coefficients we can expand a solution of this differential equation into a series
\[\Wsum a_{n}\,x^{n}\]
in powers whose exponents increase or decrease by 1. In the first case, when the exponent \(\mu\) of the initial term is the lowest, it is determined by the equation
\[\mu\mu - A\mu + A' = 0;\]
in the second, when it is the highest, it is determined by the equation
\[\mu\mu + B\mu + B' = 0.\]
The roots of the first equation must be \(\alpha\) and \(\alpha'\), and those of the second \(-\beta\) and \(-\beta'\). Hence
\begin{align*}
A &= \alpha + \alpha',\ A' = \alpha\alpha',\\
B &= \beta + \beta',\ B' = \beta\beta',
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0097}{IV}{81}\WHead{R}{81}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}\WSig{\textsc{Riemann}'s collected mathematical works.}{6}}%
\Folio{R-0097}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0097}{81}}%
\noindent and the function \(P\left(\begin{matrix}\alpha & \beta & 0\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = y\) satisfies the differential equation
\[(1-x)\,\frac{d^{2} y}{d\log x^{2}} - \bigl(\alpha + \alpha' + (\beta + \beta')\,x\bigr)\,\frac{d y}{d\log x} + (\alpha\alpha' - \beta\beta'\,x)\,y = 0.\]

Furthermore, we can determine the coefficients from one of them by the recurrence relation
\[\frac{a_{n+1}}{a_{n}} = \frac{(n+\beta)\,(n+\beta')}{(n+1-\alpha)\,(n+1-\alpha')},\]
which is satisfied by \(a_{n} = \dfrac{\text{Const.}}{\varPi(n-\alpha)\;\varPi(n-\alpha')\;\varPi(-n-\beta)\;\varPi(-n-\beta')}\).

The series
\[y = \text{Const.}\ \Wsum \frac{x^{n}}{\varPi(n-\alpha)\;\varPi(n-\alpha')\;\varPi(-n-\beta)\;\varPi(-n-\beta')},\]
is therefore a solution of the differential equation both when the exponents increase by one at a time starting from \(\alpha\) or \(\alpha'\) and when they decrease by one at a time starting from \(-\beta\) or \(-\beta'\). These cases give, in that order, the particular solutions denoted above by \(P^{\alpha}\), \(P^{\alpha'}\), \(P^{\beta}\), \(P^{\beta'}\).

Following \textls{Gauss}, who denotes by \(F(a, b, c, x)\) a series in which the quotient of the term following the \((n+1)\)th by that term is \(= \dfrac{(n+a)\,(n+b)}{(n+1)\,(n+c)}\,x\) and the first term is \(= 1\), we can express this result in the simplest case, for \(\alpha = 0\), as follows:
\[P^{\alpha}\left(\begin{matrix}0 & \beta & 0\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = \text{Const.}\ F(\beta, \beta', 1-\alpha', x)\]
or
\[F(a, b, c, x) = P^{\alpha}\left(\begin{array}{@{}lll@{}}0 & a & 0\\ 1-c & b & c-a-b\end{array}\; x\right).\]

From the same result we can also easily derive an expression for the P-function as a definite integral, by introducing into the general term of the series an \textls{Euler} integral of the second kind for the \(\varPi\)-functions and then interchanging summation and integration. In this way one finds that the integral
\[x^{\alpha}\,(1-x)^{\gamma}\int s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}\Sic{13}\,ds,\]
taken from one of the four values \(0, 1, \frac{1}{x}, \infty\) to one of these four values along an arbitrary path, gives a function \(P\left(\begin{matrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right)\), and that with a suitable choice of these limits and of the path from one to the other it represents each of the six functions \(P^{\alpha}, P^{\beta}, \Wdots{3}, P^{\gamma'}\). \WMark{(\textsuperscript{2})} It%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0098}{IV}{82}\WHead{L}{82}{IV. Contributions to the theory}}%
\Folio{R-0098}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0098}{82}}%
can also be shown directly, however, that the integral has the characteristic properties of such a function. This will be done later, when the representation of the P-function by a definite integral is to be used to determine the factors in \(P^{\alpha}\), \(P^{\alpha'}\), \Wdots{2} still left arbitrary; here I will only add that, to make this expression generally applicable, the path of integration must be modified when for one of the values \(0, 1, \frac{1}{x}, \infty\) the integrand becomes infinite in such a way that the integration cannot be carried as far as that value. \WMark{(\textsuperscript{3})}

\begin{center}
8.
\end{center}

By the equations found in Art. 2 and in the preceding article,
\begin{gather*}
P^{\alpha}\left(\begin{matrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = x^{\alpha}\,(1-x)^{\gamma}\,P^{\alpha}\left(\begin{array}{@{}lll@{}}0 & \beta+\alpha+\gamma & 0\\ \alpha'-\alpha & \beta'+\alpha+\gamma & \gamma'-\gamma\end{array}\; x\right) =\\
\text{Const.}\ x^{\alpha}\,(1-x)^{\gamma}\,F(\beta+\alpha+\gamma, \beta'+\alpha+\gamma, \alpha-\alpha'+1, x),
\end{gather*}
every expression of a function in terms of a P-function yields an expansion of that function in a hypergeometric series proceeding in ascending powers of the variable in this P-function. According to Art. 5 there are 8 representations of a function by P-functions with the same variable, obtained from one another by interchanging exponents that belong together, for example, 8 representations with the variable \(x\). But any two of these that differ by an interchange of their second pair, \(\beta\) and \(\beta'\), give the same expansion; thus we get four expansions in ascending powers of \(x\), of which two, obtained from one another by interchanging \(\gamma\) and \(\gamma'\), represent the function \(P^{\alpha}\), and the other two the function \(P^{\alpha'}\). These four expansions converge as long as the modulus of \(x < 1\) and diverge when it is greater than 1, while the four series in descending powers of \(x\) that represent \(P^{\beta}\) and \(P^{\beta'}\) behave in the opposite way. When the modulus of \(x\) equals 1, it follows from the \textls{Fourier} series that the series cease to converge if at \(x = 1\) the function becomes infinite of an order higher than the first, but remain convergent if it becomes infinite only of an order lower than 1 or remains finite. \WMark{(\textsuperscript{4})} So in this case, too, only half of the 8 expansions in powers of \(x\) converge so long as the real part of \(\gamma' - \gamma\) is not between \(-1\) and \(+1\), and they all converge as soon as it is.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0099}{IV}{83}\WHead{R}{83}{of functions representable by Gauss's series \(F(\alpha, \beta, \gamma, x)\).}\WSig{}{6*}}%
\Folio{R-0099}{Works\enspace / \enspace IV}{rie-contents}{\PrintNumber{R-0099}{83}}%
Thus in general we have 24 distinct hypergeometric series for representing a P-function, proceeding in ascending or descending powers of three different quantities, and for a given value of \(x\) at least half of them, that is, twelve, converge. In case I of Art. 5 all these numbers must be multiplied by 3, in case II by 10, and in case III by 5. For numerical calculation, those series whose fourth element has the smallest modulus will usually be the most suitable.

As for the expressions of a P-function by definite integrals that can be deduced from the transformations of Art. 5 by means of the expressions at the end of the preceding article, all these expressions are distinct. Thus in general we get 48 definite integrals, in case I 144, in case II 480, and in case III 240, which represent the same term of a P-function and therefore have ratios to one another that are independent of \(x\). Of these, each set of 24 that arise from one another through an even number of interchanges of the exponents can also be transformed into one another by a substitution of the first degree such that for any three of the values \(0, 1, \infty, \frac{1}{x}\) of the variable of integration \(s\), the new variable takes the values \(0, 1, \infty\). The remaining equations, so far as I have investigated them, require the transformation of multiple integrals if they are to be confirmed by the methods of integral calculus.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0100,level=1]{V. Riemann's notice of paper IV}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0100}{V}{84}\WHead{N}{}{}}%
\Folio{R-0100}{Works\enspace / \enspace V}{rie-contents}{\PrintNumber{R-0100}{84}}%
\begin{center}
{\Large V.}

\medskip
{\large Author's notice of the preceding paper.}

\smallskip
{\small\textbf{(Göttinger Nachrichten, 1857, No. 1.)}}
\end{center}

On November 6, 1856, a mathematical paper submitted by its assessor, Dr. \textls{Riemann}, was presented to the Royal Society of Sciences. It contains “\textls{Contributions to the theory of functions representable by the Gaussian series} \(F(\alpha,\ \beta,\ \gamma,\ x)\).”

This paper is devoted to a class of functions used in solving certain problems of mathematical physics. Series formed from them serve in more difficult problems just as the now so widely used series in cosines and sines of multiples of a variable quantity do in simpler cases. After Euler had already studied these functions on several occasions out of theoretical interest, it seems to have been these applications, especially the astronomical ones, that prompted Gauss to investigate them; he published part of his investigations in the paper on the series he denotes by \(F(\alpha, \beta, \gamma, x)\), which he presented to the Royal Society of Sciences in 1812.

This is a series in which the quotient of the term following the \((n+1)\)th by that term is
\[
=\frac{(n+\alpha)\,(n+\beta)}{(n+1)\,(n+\gamma)}\;x
\]
and the first term is \(=1\). The name hypergeometric series, now usual for it, had already been proposed by Johann Friedrich Pfaff for the more general series in which the quotient of the term following a given term by that term is a rational function of the index; Euler, on the other hand, following Wallis, meant by it a series in which this quotient is a polynomial of the first degree in the index.

The unpublished part of Gauss's investigations of this series, which was found among the papers he left, had%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0101}{V}{85}\WHead{R}{85}{V. Author's notice of the preceding memoir.}}%
\Folio{R-0101}{Works\enspace / \enspace V}{rie-contents}{\PrintNumber{R-0101}{85}}%
in the meantime been supplemented, as early as 1835, by Kummer's work in volume 15 of Crelle's journal. They concern expressions for the series in terms of similar series in which the element \(x\) is replaced by an algebraic function of that quantity. Euler had already discovered a special case of these transformations and treated it in his work on the integral calculus and in several papers (in its simplest form in the N. Acta Acad. Petr., vol. XII, p. 58); this relation was later proved in different ways by Pfaff (Disquis. anal. Helmstadii 1797), Gudermann (Crelle J. vol. 7, p. 306), and Jacobi. Kummer succeeded in developing Euler's method into a procedure by which all the transformations could be found; carrying it out, however, called for such lengthy discussions that he did not pursue it for the transformations of the third degree, and contented himself with deriving in full the transformations of the first and second degrees and those composed from them.

The paper described here applies to these transcendental functions a method whose principle was stated in the author's doctoral dissertation (Art. 20), and by which all the results found earlier follow almost without calculation. The author hopes to present some further results found by the same method to the Royal Society of Sciences before long.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0102,level=1]{Notes to IV}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0102}{IV-Notes}{86}\WHead{N}{}{}}%
\Folio{R-0102}{Works\enspace / \enspace IV, notes}{rie-contents}{\PrintNumber{R-0102}{86}}%
{\centering\Large Notes to paper IV.\par}

(1) (On page 73.) In a handwritten note by Riemann (dated July 1856) we find the following formulas, which we can derive from (3) by choosing the 5 arbitrary coefficients appropriately:
\[
\begin{array}{ll}
\alpha_{\beta}=\dfrac{\sin(\alpha+\beta'+\gamma')\pi}{\sin(\beta'-\beta)\pi}, & \alpha_{\beta'}=-\,\dfrac{\sin(\alpha+\beta+\gamma)\pi}{\sin(\beta'-\beta)\pi},\\[2.5ex]
\alpha'_{\beta}=\dfrac{\sin(\alpha'+\beta'+\gamma)\pi}{\sin(\beta'-\beta)\pi}, & \alpha'_{\beta'}=-\,\dfrac{\sin(\alpha'+\beta+\gamma')\pi}{\sin(\beta'-\beta)\pi},\\[4ex]
\alpha_{\gamma}=\dfrac{\sin(\alpha+\beta'+\gamma')\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha'+\gamma)\pi i}, & \alpha_{\gamma'}=-\,\dfrac{\sin(\alpha+\beta+\gamma)\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha'+\gamma')\pi i},\\[2.5ex]
\alpha'_{\gamma}=\dfrac{\sin(\alpha'+\beta+\gamma')\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha+\gamma)\pi i}, & \alpha'_{\gamma'}=-\,\dfrac{\sin(\alpha'+\beta'+\gamma)\pi}{\sin(\gamma'-\gamma)\pi}\,e^{(\alpha+\gamma')\pi i}.
\end{array}
\]

(2) (On page 81.) If for brevity we put
\[
S=s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma},
\]
we get, apart from constant factors,
\[
P^{\alpha}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{0}^{1}S\,ds,\ \ P^{\beta}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{0}^{\frac{1}{x}}S\,ds,\ \ P^{\gamma}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{-\infty}^{0}S\,ds
\]

\[
P^{\alpha'}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{\frac{1}{x}}^{\infty}S\,ds,\ \ P^{\beta'}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{1}^{\infty}S\,ds,\ \ P^{\gamma'}=x^{\alpha}\,(1-x)^{\gamma}\int\limits_{1}^{\frac{1}{x}}S\,ds.
\]

In each of these integrals the meaning of the many-valued function \(S\) can be fixed arbitrarily. Once we make a definite choice, we have the following formulas for determining the constant factors:
\[
\begin{array}{l@{\quad}l@{\;\;}l}
\bigl(P^{\alpha}\,x^{-\alpha}\bigr)_{0} & = & \dfrac{\varPi(-\alpha'-\beta'-\gamma')\;\varPi(-\alpha'-\beta-\gamma)}{\varPi(\alpha-\alpha')}\\[2.5ex]
\bigl(P^{\alpha'}x^{-\alpha'}\bigr)_{0} & =- & \dfrac{\varPi(-\alpha-\beta-\gamma')\;\varPi(-\alpha-\beta'-\gamma)}{\varPi(\alpha'-\alpha)}\,e^{\pi i(\gamma-\gamma')}\\[2.5ex]
\bigl(P^{\beta}\,x^{\beta}\bigr)_{\infty} & = & \dfrac{\varPi(-\alpha'-\beta'-\gamma')\;\varPi(-\alpha-\beta'-\gamma)}{\varPi(\beta-\beta')}\,e^{\pi i\gamma}\\[2.5ex]
\bigl(P^{\beta'}\,x^{\beta'}\bigr)_{\infty} & = & \dfrac{\varPi(-\alpha-\beta-\gamma')\;\varPi(-\alpha'-\beta-\gamma)}{\varPi(\beta'-\beta)}\,e^{-\pi i\gamma'}\\[2.5ex]
\bigl(P^{\gamma}\,(1-x)^{-\gamma}\bigr)_{1} & = & \dfrac{\varPi(-\alpha'-\beta'-\gamma')\;\varPi(-\alpha-\beta-\gamma')}{\varPi(\gamma-\gamma')}\,e^{-\pi i(\alpha'+\beta'+\gamma')}\\[2.5ex]
\bigl(P^{\gamma'}(1-x)^{-\gamma'}\bigr)_{1} & = & \dfrac{\varPi(-\alpha-\beta'-\gamma)\;\varPi(-\alpha'-\beta-\gamma)}{\varPi(\gamma'-\gamma)}\,e^{\pi i(\alpha'+\beta+\gamma)}.
\end{array}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0103}{IV-Notes}{87}\WHead{R}{87}{Notes to Memoir IV.}}%
\Folio{R-0103}{Works\enspace / \enspace IV, notes}{rie-contents}{\PrintNumber{R-0103}{87}}%
These formulas too are found in several places in Riemann's papers.

We can also determine the constants \(\alpha_{\beta}\) \Wdots{3} as follows. If we take the function \(S\) in the quadrilateral \(0\), \(\infty\), \(1\), \(\frac{1}{x}\) in the accompanying figure, the branches \(P^{\alpha}\), \(P^{\alpha'}\), \(P^{\beta}\), \(P^{\beta'}\), \(P^{\gamma}\), \(P^{\gamma'}\) can be defined by the integrations indicated by the arrows in the figure. We can then read off directly from the figure the relations
\[
\begin{array}{r@{\;=\;}l@{\;=\;}l}
P^{\alpha} & P^{\beta}-P^{\gamma'} & -\,P^{\beta'}-P^{\gamma}\\
P^{\alpha'} & -\,P^{\beta}-P^{\gamma} & P^{\beta'}-P^{\gamma'},
\end{array}
\]
which, together with formulas (3) on p. 73, suffice to determine the coefficients \(\alpha_{\beta}\), \(\alpha_{\beta'}\), \(\alpha'_{\beta}\), \(\alpha'_{\beta'}\), \(\alpha_{\gamma}\Sic{14}\), \(\alpha_{\gamma'}\), \(\alpha'_{\gamma}\), \(\alpha'_{\gamma'}\).

\begin{center}
{\setlength{\unitlength}{.2mm}%
\begin{picture}(240,172)(-20,-16)
\put(0,78){\line(100,64){100}}
\put(100,142){\line(100,-64){100}}
\put(0,78){\line(100,-78){100}}
\put(100,0){\line(100,78){100}}
\put(100,0){\line(0,1){142}}
\put(0,78){\line(1,0){200}}
\put(76,121){\vector(-100,-64){26}}
\put(123,119){\vector(100,-64){28}}
\put(153,83){\vector(-1,0){33}}
\put(104,23){\vector(0,1){30}}
\put(35,56){\vector(100,-78){26}}
\put(133,33){\vector(100,78){28}}
\put(40,116){\makebox(0,0){$\beta'$}}
\put(161,115){\makebox(0,0){$\gamma'$}}
\put(140,69){\makebox(0,0){$\alpha'$}}
\put(90,39){\makebox(0,0){$\alpha$}}
\put(38,35){\makebox(0,0){$\gamma$}}
\put(161,37){\makebox(0,0){$\beta$}}
\put(97,146){\makebox(0,0)[b]{\textit{1}}}
\put(-11,78){\makebox(0,0){$\infty$}}
\put(204,77){\makebox(0,0)[l]{$\frac{\mathit{1}}{x}$}}
\put(97,-9){\makebox(0,0){\textit{0}}}
\end{picture}}
\end{center}

(3) (On page 82.) Following Pochhammer (Math. Annalen vol. 35), we get a path of integration that is permissible in all cases by making a double circuit around two branch points, as the figure shows. If integration as far as \(a\) and \(b\) is permissible, this path of integration can be contracted to four lines running between \(a\) and \(b\). If \(P\) denotes the integral over one of these lines, then the integral taken over the double circuit is
\[
\bigl(1-e^{2\alpha\pi i}\bigr)\,\bigl(1-e^{-2\beta\pi i}\bigr)\,P\,.
\]

\begin{center}
{\setlength{\unitlength}{.24mm}%
\begin{picture}(180,108)(-6,-6)
\qbezier(86,44)(64,14)(42,12)
\qbezier(42,12)(20,10)(8,25)
\qbezier(8,25)(-4,40)(3,66)
\qbezier(3,66)(10,92)(46,96)
\qbezier(46,96)(83,100)(120,96)
\qbezier(120,96)(156,92)(164,66)
\qbezier(164,66)(172,40)(161,19)
\qbezier(161,19)(150,-2)(130,4)
\qbezier(130,4)(110,10)(86,44)
\qbezier(86,44)(64,70)(44,69)
\qbezier(44,69)(24,68)(19,54)
\qbezier(19,54)(14,40)(21,32)
\qbezier(21,32)(28,24)(42,26)
\qbezier(42,26)(56,28)(86,44)
\qbezier(86,44)(108,70)(128,69)
\qbezier(128,69)(148,68)(153,54)
\qbezier(153,54)(158,40)(151,32)
\qbezier(151,32)(144,24)(130,26)
\qbezier(130,26)(116,28)(86,44)
\multiput(33,42)(6,0){18}{\line(1,0){3}}
\put(30,42){\makebox(0,0){$\scriptstyle\times$}}
\put(139,42){\makebox(0,0){$\scriptstyle\times$}}
\put(31,51){\makebox(0,0){$a$}}
\put(137,51){\makebox(0,0){$b$}}
\put(70,91){\vector(1,0){20}}
\put(64,14){\vector(1,0){20}}
\put(98,42){\vector(-1,1){9}}
\put(98,48){\vector(-1,-1){9}}
\end{picture}}
\end{center}

F. Klein has given these representations of P-functions a still more elegant form by introducing homogeneous variables. (Math. Annalen vol. 38.)

(4) (On page 82.) According to the extension Dirichlet made to his proof of convergence of the Fourier series in the addendum to the paper on spherical harmonics (Crelle's Journal vol. 4, Dove's Repertorium vol. I, Crelle's Journal vol. 17, Dirichlet's Werke pp. 117, 133, 305), a periodic function of a real argument that becomes infinite at a point to an order less than one can be expanded in a Fourier series. If we apply this theorem to the values on the unit circle of a P-function that can be expanded in a hypergeometric series, we get a series that cannot differ from the one we get by setting the modulus (absolute value) of \(x\) equal to \(1\) in the hypergeometric series.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0104,level=1]{VI. Theory of Abelian functions}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0104}{VI}{88}\WHead{N}{}{}}%
\Folio{R-0104}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0104}{88}}%
\begin{center}
{\Large VI.}

\medskip
{\large Theory of \textls{Abel}ian functions.}

\smallskip
{\small (From Borchardt's Journal für reine und angewandte Mathematik, Vol.~54. 1857.)}
\end{center}

\begin{center}
\RDest{hist-2425}\textbf{1. General assumptions and aids for the investigation\\ of functions of unrestricted variables.}
\end{center}

As I intend to present to the readers of the Journal für Mathematik investigations of various transcendental functions, and of \textls{Abelian} functions in particular, I should like, to avoid repetitions, to begin with a separate essay setting out the general assumptions from which I shall start in treating them.

For the independently variable quantity I shall always assume the now familiar geometric representation of \textls{Gauss}, according to which a complex quantity \(z = x + yi\) is represented by a point of an infinite plane whose rectangular coordinates are \(x\), \(y\); I shall use the same letters for the complex quantities and the points that represent them. I regard as a function of \(x + yi\) any quantity \(w\) that varies with it in accordance with the equation
\[
i\,\frac{\partial w}{\partial x} = \frac{\partial w}{\partial y},
\]
without assuming an expression for \(w\) in terms of \(x\) and \(y\). It follows from this differential equation, by a well-known theorem, that the quantity \(w\) can be represented by a series in integer powers of \(z - a\) of the form \(\Wsum\limits_{n=0}^{n=\infty} a_n\,(z - a)^n\), whenever it has throughout the neighborhood of \(a\) \textit{one} definite value varying continuously with \(z\), and that it can be so represented up to a distance from \(a\), or modulus of \(z - a\), at which a discontinuity occurs. But it follows from the considerations underlying the method of undetermined coefficients%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0105}{VI}{89}\WHead{R}{89}{VI. Theory of Abelian functions.}}%
\Folio{R-0105}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0105}{89}}%
that the coefficients \(a_n\) are completely determined if \(w\) is given along a finite but otherwise arbitrarily short line starting at \(a\).

Putting the two observations together, we can easily see that the following theorem is true:

\textit{A function of \(x + yi\) given in one part of the \((x, y)\)-plane can be continued continuously beyond that part in only one way.}

Now suppose the function under investigation is specified not by any analytic expressions or equations containing \(z\), but by giving its value in an arbitrarily bounded part of the \(z\)-plane and continuing it continuously from there (in accordance with the partial differential equation
\[
i\,\frac{\partial w}{\partial x} = \frac{\partial w}{\partial y}
\]
). By the theorems above this continuation is completely determined, provided it is made not along mere lines, where a partial differential equation could not be applied, but through strips of finite width. Depending on the nature of the function to be continued, it will either always take the same value again for the same value of \(z\), whatever path the continuation took, or it will not. In the first case I call it \textit{single-valued}: it is then completely determined for each value of \(z\) and is not discontinuous along a line. In the latter case, where I shall call it \textit{many-valued}, to grasp how it behaves we must above all direct our attention to certain points of the \(z\)-plane around which the function continues into a different one. For example, for the function \(\log (z - a)\) the point \(a\) is such a point. If we imagine an arbitrary line drawn from this point \(a\), we can choose the value of the function in the neighborhood of \(a\) so that it varies continuously everywhere except along that line; but on the two sides of the line it takes different values, the one on the negative\WMark{*)}\PrintNote{R-0105-1}{89}{\WMark{*)}\, Following \textls{Gauss's} proposed name positive lateral unit for \(+\, i\), I shall call the positive lateral direction relative to a given direction the one that stands in the same relation to it as \(+\, i\) does to 1.} side greater by \(2\pi i\) than the one on the positive side. Continuing the function from one side of this line, for example from the negative side, across it into the domain on the other side then obviously gives a function different from the one already there, in the case at hand everywhere greater by \(2\pi i\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0106}{VI}{90}\WHead{L}{90}{VI. Theory of Abelian functions.}}%
\Folio{R-0106}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0106}{90}}%
To speak more conveniently of these relations, let us call the different continuations of \textit{one} function over the same part of the \(z\)-plane \textit{branches} of that function, and a point around which one branch continues into another a \textit{branch place} of the function; where no branching occurs, the function is called \textit{single-valued} or \textit{monodromic}.

A branch of a function of several independently variable quantities, \(z\), \(s\), \(t\), \Wdots{3} is \textit{single-valued} in the neighborhood of a given system of values \(z = a\), \(s = b\), \(t = c\), \Wdots{3}, if to every combination of values within a finite distance of it (or up to a definite finite bound on the moduli of \(z - a\), \(s - b\), \(t - c\), \Wdots{3}) there corresponds a definite value of this branch of the function that varies continuously with the variable quantities. For a function of several variables, a branch place, or a place around which one branch continues into another, is formed by all the values of the independently variable quantities that satisfy an equation among them.

By a well-known theorem cited above, a function's being single-valued is the same as its being expandable in positive or negative integer powers of the changes in the variable quantities, and its branching the same as its not being so expandable. But it does not seem advisable to express the former properties, which are independent of the way the function is represented, by the latter criteria, which are tied to a particular form of its expression.

For many investigations, especially those of algebraic and \textls{Abelian} functions, it is useful to represent the branching of a many-valued function geometrically as follows. Imagine a second surface spread out in the \((x, y)\)-plane and coinciding with it (or an infinitely thin body on the plane), extending as far as the function is given and no farther. As the function is continued, this surface too is extended. In a part of the plane for which two or more continuations of the function exist, the surface will be double or multiple; there it will consist of two or more sheets, each representing a branch of the function. Around a branch point of the function, one sheet of the surface continues into another, so that in the neighborhood of such a point the surface can be viewed as a helical surface whose axis is perpendicular to the \((x, y)\)-plane at that point and whose pitch is infinitely small. If the function recovers its former value after several%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0107}{VI}{91}\WHead{R}{91}{VI. Theory of Abelian functions.}}%
\Folio{R-0107}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0107}{91}}%
circuits of \(z\) around the branch value (as, for example, \((z - a)^{\frac{m}{n}}\) does, if \(m\), \(n\) are relatively prime numbers, after \(n\) circuits of \(z\) around \(a\)), we must of course then assume that the uppermost sheet of the surface continues through the others into the lowest.

The many-valued function has only \textit{one} definite value for each point of such a surface representing its branching, and so we may view it as a completely determined function of position on that surface.

\begin{center}
\RDest{hist-2473}\textbf{2. Theorems from analysis situs for the theory of integrals\\ of exact two-term differentials.}
\end{center}

In investigating the functions that arise by integrating exact differentials, some theorems belonging to analysis situs are almost indispensable. We may, I think, use this name, which \textls{Leibniz} used, though perhaps not in quite the same sense, for a part of the theory of continuous quantities that does not treat them as existing independently of position and measurable by one another, but leaves metric relations entirely aside and investigates only their relations of position and domain. Reserving for myself a treatment of the subject that abstracts altogether from metric relations, I shall present here in geometric dress only the theorems needed for integrating exact differentials of two terms.

Let a surface \(T\) spread out in one or more sheets in the \((x, y)\)-plane be given\WMark{*)}\PrintNote{R-0107-1}{91}{\WMark{*)}\, See the preceding paper, p.~90.}, and let \(X\), \(Y\) be continuous functions of position on this surface such that \(Xdx + Ydy\) is an exact differential everywhere on it, so that
\[
\frac{\partial X}{\partial y} - \frac{\partial Y}{\partial x} = 0.
\]
As is well known,
\[
\int (Xdx + Ydy),
\]
taken in the positive or negative sense around a part of the surface \(T\)—that is, along its entire boundary, everywhere in the positive%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0108}{VI}{92}\WHead{L}{92}{VI. Theory of Abelian functions.}}%
\Folio{R-0108}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0108}{92}}%
or everywhere in the negative lateral direction relative to the direction from inside to outside (see the note on p. 89 of the preceding paper)—is \(= 0\), since this integral is identically equal in the first case, and opposite in the second, to the surface integral
\[\int\left(\frac{\partial Y}{\partial x} - \frac{\partial X}{\partial y}\right) dT\]
extended over this part of the surface. Hence the integral
\[\int (Xdx + Ydy),\]
taken between two fixed points along two different paths, has the same value when these paths together form the entire boundary of a part of the surface \(T\). If, then, every closed curve in the interior of \(T\) forms the entire boundary of a part of \(T\), the integral from a fixed starting point to one and the same endpoint always has the same value, and is a function of the position of the endpoint that is independent of the path of integration and continuous everywhere in \(T\). This leads us to distinguish between simply connected surfaces, in which every closed curve completely bounds a part of the surface, such as a disk, and multiply connected surfaces, for which this is not so, such as an annular surface bounded by two concentric circles. A multiply connected surface can be made simply connected by cutting it (see the examples illustrated by drawings at the end of this paper). Since this operation is of great use in investigating the integrals of algebraic functions, I shall briefly collect the theorems about it; they hold for surfaces placed arbitrarily in space.

If on a surface \(F\) two systems of curves \(a\) and \(b\) together completely bound a part of the surface, then any other system of curves that together with \(a\) completely bounds a part of \(F\) also forms, together with \(b\), the entire boundary of a part of the surface. This part is put together from the first two parts of the surface along \(a\) (by addition or subtraction, according as they lie on opposite sides or on the same side of \(a\)). Thus the two systems of curves serve equally for completely bounding a part of \(F\), and for that purpose can replace each other. \WMark{(\textsuperscript{1})}

\textit{If on a surface \(F\) we can draw \(n\) closed curves \(a_{1}, a_{2}, \Wdots{3}, a_{n}\) that neither separately nor together completely bound any part of this}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0109}{VI}{93}\WHead{R}{93}{VI. Theory of Abelian functions.}}%
\Folio{R-0109}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0109}{93}}%
\textit{surface \(F\), but with whose aid every other closed curve can form the entire boundary of a part of the surface \(F\), then the surface is called \((n + 1)\)-ply connected.}

This property of the surface is independent of the choice of the system of curves \(a_{1}, a_{2}, \Wdots{3}, a_{n}\), since any other \(n\) closed curves \(b_{1}, b_{2}, \Wdots{3}\; b_{n}\) that do not suffice to bound a part of this surface completely likewise completely bound a part of \(F\) when taken together with any other closed curve.

Indeed, since \(b_{1}\) taken together with lines \(a\) completely bounds a part of \(F\), one of these curves \(a\) can be replaced by \(b_{1}\) together with the remaining curves \(a\). Thus any other curve, and so \(b_{2}\) as well, together with \(b_{1}\) and these \(n - 1\) curves \(a\), suffices to bound a part of \(F\) completely, and we can replace one of these \(n - 1\) curves \(a\) by \(b_{1}\), \(b_{2}\), and the remaining \(n - 2\) curves \(a\). If, as assumed, the curves \(b\) do not suffice to bound a part of this surface completely, we can obviously continue in this way until all the \(a\) have been replaced by the \(b\).

\textit{An \((n + 1)\)-ply connected surface \(F\) can be made into an \(n\)-ply connected surface \(F'\) by a cross-cut—that is, a cut drawn from a boundary point through the interior to a boundary point. The parts of the boundary produced by cutting already count as boundary while the cutting continues, so that a cross-cut cannot cut through any point more than once, but may end at one of its earlier points.}

Since the lines \(a_{1}, a_{2}, \Wdots{3}, a_{n}\) do not suffice to bound a part of \(F\) completely, if we imagine \(F\) cut along these lines, both the piece of surface adjoining \(a_{n}\) on the right and the one adjoining it on the left must contain still other parts of the boundary, distinct from the lines \(a\) and hence belonging to the boundary of \(F\). From a point of \(a_{n}\) we can therefore draw, in each of these pieces of surface, a line that does not cross the curves \(a\) and runs to the boundary of \(F\). These two lines \(q'\) and \(q''\) together then form a cross-cut \(q\) of the surface \(F\) that does what is required.

In fact, in the surface \(F'\) produced from \(F\) by this cross-cut, the lines \(a_{1}, a_{2}, \Wdots{3}, a_{n-1}\) are closed curves running in the interior of \(F'\) that do not suffice to bound a part of \(F\), and hence of \(F'\), completely. But every other closed curve \(l\) running in the interior of \(F'\) forms with these curves the entire boundary of a part of \(F'\). For the line \(l\), together with a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0110}{VI}{94}\WHead{L}{94}{VI. Theory of Abelian functions.}}%
\Folio{R-0110}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0110}{94}}%
collection drawn from the lines \(a_{1}, a_{2}, \Wdots{3}, a_{n}\), forms the entire boundary of a part \(f\) of \(F\). Yet it can be shown that \(a_{n}\) cannot occur in the boundary of that part; for if it did, then, according as \(f\) lay on the left or the right side of \(a_{n}\), \(q'\) or \(q''\) would lead from the interior of \(f\) to a boundary point of \(F\), hence to a point outside \(f\), and would therefore have to cross the boundary of \(f\), contrary to the assumption that both \(l\) and the lines \(a\) remain in the interior of \(F'\) except at the intersection of \(a_{n}\) and \(q\).

So the surface \(F'\) into which \(F\) is divided by the cross-cut \(q\) is \(n\)-ply connected, as required.

We shall now prove that every cross-cut \(p\) that does not split the surface \(F\) into separate pieces turns it into an \(n\)-ply connected surface \(F'\). If the parts of the surface adjoining the two sides of the cross-cut \(p\) are connected, we can draw a line \(b\) from one side of it through the interior of \(F'\) to the other side and back to its starting point. This line \(b\) forms a closed line in the interior of \(F\) which, since the cross-cut runs from it on both sides to a boundary point, is not the whole boundary of either of the two pieces of surface into which it cuts \(F\). We can therefore replace one of the curves \(a\) by the curve \(b\), and each of the remaining \(n - 1\) curves \(a\) by a curve running in the interior of \(F'\), together with the curve \(b\) if needed. The same reasoning as before then proves that \(F'\) is \(n\)-ply connected.

\textit{An \((n + 1)\)-ply connected surface is thus made \(n\)-ply connected by any cross-cut that does not split it into pieces.}

The surface produced by a cross-cut can be cut further by a new cross-cut, and if this operation is repeated \(n\) times, an \((n + 1)\)-ply connected surface is made simply connected by making \(n\) cross-cuts in succession, none of them splitting it into pieces.

To apply these considerations to a surface without boundary, a closed surface, we must turn it into a surface with boundary by removing an arbitrary point, so that the first cut is made through this point and along a cross-cut that starts and ends there, that is, along a closed curve. The surface of a ring, for example, which is%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0111}{VI}{95}\WHead{R}{95}{VI. Theory of Abelian functions.}}%
\Folio{R-0111}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0111}{95}}%
triply connected, is made simply connected by a closed curve and a cross-cut.

We now apply the procedure just discussed for cutting multiply connected surfaces into simply connected ones to the integral of the exact differential \(Xdx + Ydy\) considered at the outset, as follows. If the surface \(T\) covering the \((x, y)\)-plane, in which \(X\), \(Y\) are everywhere continuous functions of position satisfying the equation
\[\frac{\partial X}{\partial y} - \frac{\partial Y}{\partial x} = 0,\]
is \((n+1)\Sic{15}\)-ply connected, it is cut by \(n\) cross-cuts into a simply connected surface \(T'\). Integrating \(Xdx + Ydy\) from a fixed starting point along curves in the interior of \(T'\) then gives a value depending only on the position of the endpoint, which can be treated as a function of its coordinates. Substituting the quantities \(x, y\) for the coordinates gives a function
\[z = \int (Xdx + Ydy)\]
of \(x, y\), which is completely determined for every point of \(T'\) and varies continuously everywhere within \(T'\), but, generally speaking, changes on crossing a cross-cut by a finite amount that is constant from one junction of the network of cuts to the next. The changes on crossing the cross-cuts depend on as many independent quantities as there are cross-cuts; for if we follow the system of cuts in reverse order—the later parts first—the change is determined everywhere once its value at the beginning of each cross-cut is given; these latter values, however, are independent of one another.

To make it clearer what is meant above (pp.~92, 93) by an \(n\)-ply connected surface, the following drawings show examples of simply, doubly, and triply connected surfaces.

\begin{center}\small\textbf{\textls{Simply connected surface.}}\end{center}

\noindent\begin{minipage}[c]{.44\linewidth}
\hspace*{1.5em}Every cross-cut splits it into pieces, and every closed curve on it forms the entire boundary of a part of the surface.
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\setlength{\unitlength}{.65mm}
\begin{picture}(96,60)
\multiput(0,1)(0,2){4}{\line(1,0){96}}
\put(0,9){\line(1,0){36.97}}\put(59.03,9){\line(1,0){36.97}}
\put(0,11){\line(1,0){29.35}}\put(66.65,11){\line(1,0){29.35}}
\put(0,13){\line(1,0){24.51}}\put(71.49,13){\line(1,0){24.51}}
\put(0,15){\line(1,0){20.93}}\put(75.07,15){\line(1,0){20.93}}
\put(0,17){\line(1,0){18.15}}\put(77.85,17){\line(1,0){18.15}}
\put(0,19){\line(1,0){15.96}}\put(80.04,19){\line(1,0){15.96}}
\put(0,21){\line(1,0){14.24}}\put(81.76,21){\line(1,0){14.24}}
\put(0,23){\line(1,0){12.92}}\put(83.08,23){\line(1,0){12.92}}
\put(0,25){\line(1,0){11.97}}\put(84.03,25){\line(1,0){11.97}}
\put(0,27){\line(1,0){11.35}}\put(84.65,27){\line(1,0){11.35}}
\put(0,29){\line(1,0){11.04}}\put(84.96,29){\line(1,0){11.04}}
\put(0,31){\line(1,0){11.04}}\put(84.96,31){\line(1,0){11.04}}
\put(0,33){\line(1,0){11.35}}\put(84.65,33){\line(1,0){11.35}}
\put(0,35){\line(1,0){11.97}}\put(84.03,35){\line(1,0){11.97}}
\put(0,37){\line(1,0){12.92}}\put(83.08,37){\line(1,0){12.92}}
\put(0,39){\line(1,0){14.24}}\put(81.76,39){\line(1,0){14.24}}
\put(0,41){\line(1,0){15.96}}\put(80.04,41){\line(1,0){15.96}}
\put(0,43){\line(1,0){18.15}}\put(77.85,43){\line(1,0){18.15}}
\put(0,45){\line(1,0){20.93}}\put(75.07,45){\line(1,0){20.93}}
\put(0,47){\line(1,0){24.51}}\put(71.49,47){\line(1,0){24.51}}
\put(0,49){\line(1,0){29.35}}\put(66.65,49){\line(1,0){29.35}}
\put(0,51){\line(1,0){36.97}}\put(59.03,51){\line(1,0){36.97}}
\multiput(0,53)(0,2){4}{\line(1,0){96}}
\moveto(85,30)
\curveto(85,42.15)(68.44,52)(48,52)
\curveto(27.56,52)(11,42.15)(11,30)
\curveto(11,17.85)(27.56,8)(48,8)
\curveto(68.44,8)(85,17.85)(85,30)
\strokepath
\end{picture}
\end{minipage}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0112}{VI}{96}\WHead{L}{96}{VI. Theory of Abelian functions.}}%
\Folio{R-0112}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0112}{96}}%
{\centering\small\textbf{\textls{Doubly connected surface.}}\par}

\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}
\setlength{\unitlength}{.01\linewidth}
\begin{picture}(100,57)
\moveto(0,0)\lineto(100,0)\lineto(100,57)\lineto(0,57)\closepath
\moveto(7,26)\curveto(7,40)(38,54)(60,54)\curveto(80,54)(97,47)(97,40)\curveto(97,28)(70,2)(40,2)\curveto(18,2)(7,12)(7,26)\closepath
\fillpath
\moveto(36.2,28.9)\curveto(36.2,34.9)(43,39.7)(51.4,39.7)\curveto(59.8,39.7)(66.6,34.9)(66.6,28.9)\curveto(66.6,22.9)(59.8,18.1)(51.4,18.1)\curveto(43,18.1)(36.2,22.9)(36.2,28.9)\closepath
\fillpath
\moveto(22,27)\curveto(22,40)(35,49)(48,49)\curveto(65,49)(84,44)(84,34)\curveto(84,22)(68,11)(52,11)\curveto(36,11)(22,16)(22,27)\closepath
\strokepath
\Line(64.5,34)(95.9,43.1)
\put(18,26){\makebox(0,0){\footnotesize$a$}}
\put(74,32.5){\makebox(0,0){\footnotesize$q$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[t]{.45\linewidth}\vspace{0pt}
\setlength{\parindent}{1.5em}Every cross-cut \(q\) that does not split it into pieces turns it into a simply connected surface. Together with the curve \(a\), every closed curve on it can form the entire boundary of a part of the surface.
\end{minipage}

\medskip
{\centering\small\textbf{\textls{Triply connected surface.}}\par}

\noindent\begin{minipage}[t]{.52\linewidth}\vspace{0pt}
\setlength{\unitlength}{.01\linewidth}
\begin{picture}(100,57)
\moveto(0,0)\lineto(100,0)\lineto(100,57)\lineto(0,57)\closepath
\moveto(7,26)\curveto(7,42)(30,55)(55,55)\curveto(78,55)(95,50)(95,42)\curveto(95,28)(70,3.5)(42,3.5)\curveto(20,3.5)(7,12)(7,26)\closepath
\fillpath
\moveto(27.2,34.4)\curveto(30.24,33.96)(31.72,30.29)(30.5,26.2)\curveto(29.29,22.12)(25.84,19.16)(22.8,19.6)\curveto(19.76,20.04)(18.29,23.72)(19.5,27.8)\curveto(20.72,31.89)(24.16,34.84)(27.2,34.4)\closepath
\fillpath
\moveto(75.5,34)\curveto(74.95,37.97)(70.24,40.3)(65,39.2)\curveto(59.76,38.1)(55.95,33.97)(56.5,30)\curveto(57.05,26.03)(61.76,23.7)(67,24.8)\curveto(72.24,25.9)(76.05,30.03)(75.5,34)\closepath
\fillpath
\moveto(14,27)\curveto(14,38)(26,46.5)(36,46.5)\curveto(42,46.5)(44,38)(44,30)\curveto(44,20)(37,11)(30,11)\curveto(21,11)(14,18)(14,27)\closepath
\strokepath
\moveto(53.5,30.3)\curveto(53.5,39)(63,46.4)(73.9,46.4)\curveto(82,46.4)(88.4,42)(88.4,36.7)\curveto(88.4,28)(78,19.5)(68.5,19.5)\curveto(60,19.5)(53.5,24)(53.5,30.3)\closepath
\strokepath
\Line(26.5,33.8)(19,44.8)
\Line(74.5,36.5)(90.7,48.3)
\put(28.5,38.5){\makebox(0,0){\footnotesize$q_1$}}
\put(80,35.5){\makebox(0,0){\footnotesize$q_2$}}
\put(60,16.8){\makebox(0,0){\footnotesize$a_2$}}
\put(40,10.5){\makebox(0,0){\footnotesize$a_1$}}
\end{picture}

\vspace{4ex}
\begin{picture}(100,58)
\moveto(0,0)\lineto(100,0)\lineto(100,58)\lineto(0,58)\closepath
\moveto(2.4,32)\curveto(2.4,46)(14,57)(26,57)\curveto(38,57)(49,49)(56.1,43.3)\curveto(63,48.5)(70,52)(78,52)\curveto(89,52)(97,45)(97,34)\curveto(97,18)(76,1.5)(52,1.5)\curveto(24,1.5)(2.4,16)(2.4,32)\closepath
\fillpath
\moveto(44.9,33.2)\curveto(40,36.5)(34,39.3)(29.7,39.3)\curveto(25,39.3)(22.5,36)(22.5,32)\curveto(22.5,27.5)(26,25.4)(30.6,25.4)\curveto(35,25.4)(40,30)(44.9,33.2)\closepath
\fillpath
\moveto(64.2,36.1)\curveto(69,39)(74,41.2)(79.4,41.2)\curveto(85,41.2)(87.4,38.5)(87.4,34.5)\curveto(87.4,30.5)(85.5,27.8)(81.6,27.8)\curveto(76,27.8)(69,32)(64.2,36.1)\closepath
\fillpath
\moveto(53.5,27)\curveto(55.5,24.5)(59.4,23.5)(59.4,20.1)\curveto(59.4,16.5)(57.5,13.6)(54.8,13.6)\curveto(52,13.6)(50,16)(50,19)\curveto(50,22)(51.8,24.5)(53.5,27)\closepath
\fillpath
\Line(44.9,33.2)(56.1,43.3)
\Line(53.5,27)(64.2,36.1)
\multiput(44.9,33.2)(1.72,-1.24){5}{\Line(0,0)(0.86,-0.62)}
\multiput(56.1,43.3)(1.62,-1.44){5}{\Line(0,0)(0.81,-0.72)}
\moveto(12,36.1)\curveto(12,44)(19,50.8)(27.5,50.8)\curveto(37,50.8)(45.5,42.3)(50.5,38.3)
\strokepath
\multiput(50.5,38.3)(1.68,-1.34){5}{\Line(0,0)(0.84,-0.67)}
\moveto(58.9,31.6)\curveto(62,29)(66.6,25)(66.6,20.1)\curveto(66.6,13)(61,9.1)(54.3,9.1)\curveto(47,9.1)(41,10)(35.6,12)\curveto(29,14)(21,18.5)(16.3,23.8)\curveto(13,28)(12,32)(12,36.1)
\strokepath
\moveto(49.2,30.1)\lineto(60.2,39.7)\curveto(64.2,43.2)(71,46.8)(77.8,46.8)\curveto(86,46.8)(92.2,41)(92.2,34)\curveto(92.2,26)(86,18.5)(78.3,14.7)\curveto(70,9.5)(60,5.9)(51.6,5.9)\curveto(46,5.9)(44.1,10)(44.1,14.7)\curveto(44.1,21)(46.45,27.7)(49.2,30.1)\closepath
\strokepath
\Line(30.4,39)(33,56.1)
\Line(81.6,41)(84.2,51.2)
\put(35,43){\makebox(0,0){\footnotesize$q_1$}}
\put(86,42.5){\makebox(0,0){\footnotesize$q_2$}}
\put(47.9,33.4){\makebox(0,0){\scriptsize$\alpha$}}
\put(55.3,40.4){\makebox(0,0){\scriptsize$\beta$}}
\put(60.4,36.1){\makebox(0,0){\scriptsize$\gamma$}}
\put(54,30.4){\makebox(0,0){\scriptsize$\delta$}}
\put(18.5,17.5){\makebox(0,0){\footnotesize$a_1$}}
\put(74.5,8.6){\makebox(0,0){\footnotesize$a_2$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[t]{.45\linewidth}\vspace{0pt}
\setlength{\parindent}{1.5em}On this surface every closed curve, together with the curves \(a_1\) and \(a_2\), can form the entire boundary of a part of the surface. Every cross-cut that does not split it into pieces turns it into a doubly connected surface, and two such cross-cuts, \(q_1\) and \(q_2\), turn it into a simply connected one.

In the part \(\alpha\,\beta\,\gamma\,\delta\) of the plane the surface is double. The arm of the surface that contains \(a_1\) is taken to pass under the other one and is therefore drawn with dotted lines.
\end{minipage}

\bigskip
{\centering\RDest{hist-2681}\textbf{3. Determination of a function of a complex variable by boundary conditions and conditions of discontinuity.}\par}

If the value of a function of \(x+yi\) is given along a finite line in a plane in which the rectangular coordinates of a point are \(x\), \(y\), it can be continued continuously from there in only one way and is therefore completely determined (see above, p.~89). But its value cannot be assigned arbitrarily even along this line if it is to admit continuous continuation from there into the adjoining parts of the surface on both sides,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0113}{VI}{97}\WHead{R}{97}{VI. Theory of Abelian functions.}\WSig{\textsc{Riemann}'s collected mathematical works.}{7}}%
\Folio{R-0113}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0113}{97}}%
since its behavior on any finite part of this line, however small, already determines it on the rest. In this way of specifying a function, then, the conditions used to determine it are not independent of one another.

As a basis for investigating a transcendental function, the first thing we need is to set up a system of mutually independent conditions sufficient to determine it. In many cases, especially for integrals of algebraic functions and for their inverse functions, we can use a principle that \textls{Dirichlet} has for a number of years been giving in his lectures on forces proportional to the inverse square of the distance. The principle, probably prompted by a similar idea of \textls{Gauss}, serves there to solve this problem for a function of three variables satisfying \textls{Laplace's} partial differential equation. For this application to the theory of transcendental functions, however, there is one particularly important case to which the principle in its simplest form there does not apply, and which in that setting can be left aside as of quite subordinate importance. This is the case in which the function is to have prescribed discontinuities at certain places in the domain where it is to be determined. This means that at every such place it is subject to the condition that it become discontinuous like a given function that is discontinuous there, or differ from it only by a function continuous there. I shall present the principle here in the form required for the intended application, and on some subsidiary questions take the liberty of referring to my account of it in my doctoral dissertation (Foundations for a general theory of functions of a complex variable. Göttingen 1851).

Suppose that we are given a surface \(T\) with an arbitrary boundary, covering the \((x, y)\)-plane once or several times, and in it two real functions of \(x\), \(y\), the functions \(\alpha\) and \(\beta\), each uniquely determined at every point of the surface, and denote the integral over the surface \(T\),
\[
\int\biggl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\biggr)\,dT,
\]
by \(\varOmega\,(\alpha)\); the functions \(\alpha\) and \(\beta\) may have arbitrary discontinuities, so long as these do not make the integral infinite. Then \(\varOmega\,(\alpha-\lambda)\) also remains finite when \(\lambda\) is continuous everywhere and has finite derivatives. If this continuous function \(\lambda\) is required%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0114}{VI}{98}\WHead{L}{98}{VI. Theory of Abelian functions.}}%
\Folio{R-0114}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0114}{98}}%
to differ from a discontinuous function \(\gamma\) only in an infinitely small part of the surface \(T\), then \(\varOmega\,(\alpha-\lambda)\) becomes infinitely large if \(\gamma\) is discontinuous along a line or is so discontinuous at a point that
\[
\int\biggl(\Bigl(\frac{\partial\gamma}{\partial x}\Bigr)^{2}+\Bigl(\frac{\partial\gamma}{\partial y}\Bigr)^{2}\biggr)\,dT
\]
becomes infinite (my doctoral dissertation, Art. 17); but \(\varOmega\,(\alpha-\lambda)\) remains finite if \(\gamma\) is discontinuous only at isolated points and only in such a way that
\[
\int\biggl(\Bigl(\frac{\partial\gamma}{\partial x}\Bigr)^{2}+\Bigl(\frac{\partial\gamma}{\partial y}\Bigr)^{2}\biggr)\,dT,
\]
extended over the surface \(T\), remains finite, as for example when \(\gamma\) in the neighborhood of a point, at distance \(r\) from it, is \(=(-\log r)^{\varepsilon}\) and \(0<\varepsilon<\frac{1}{2}\). For brevity, let us call the functions into which \(\lambda\) can pass without impairing the finiteness of \(\varOmega\,(\alpha-\lambda)\) discontinuous of the first kind, and those for which this is not possible discontinuous of the second kind. Now if for \(\mu\) in \(\varOmega\,(\alpha-\mu)\) we put all functions that are continuous or discontinuous of the first kind and vanish on the boundary, this integral always has a finite value, but by its nature never a negative one, and therefore must attain a minimum at least once, for \(\alpha-\mu=u\), so that \(\varOmega\) for every function \(\alpha-\mu\) differing infinitely little from \(u\) is greater than \(\varOmega\,(u)\).

If, then, \(\sigma\) denotes an arbitrary function of position on the surface \(T\) that is continuous or discontinuous of the first kind and equals 0 everywhere on the boundary, and \(h\) a quantity independent of \(x\), \(y\), then \(\varOmega\,(u+h\sigma)\) must be greater than \(\varOmega\,(u)\) for a sufficiently small positive as well as a sufficiently small negative \(h\), and therefore the coefficient of \(h\) in the expansion of this expression in powers of \(h\) must vanish. If this coefficient is 0, then
\[
\varOmega\,(u+h\sigma)=\varOmega\,(u)+h^{2}\int\biggl(\Bigl(\frac{\partial\sigma}{\partial x}\Bigr)^{2}+\Bigl(\frac{\partial\sigma}{\partial y}\Bigr)^{2}\biggr)\,dT,
\]
and consequently \(\varOmega\) always has a minimum. The minimum is attained for only one function \(u\); for if it were also attained for \(u+\sigma\), then \(\varOmega\,(u+\sigma)\) could not be \(>\varOmega\,(u)\), since otherwise
\[
\varOmega\,(u+h\sigma)<\varOmega\,(u+\sigma)
\]
would hold for \(h<1\), and so \(\varOmega\,(u+\sigma)\) could not be smaller than the neighboring values. But if \(\varOmega\,(u+\sigma)=\varOmega\,(u)\), then \(\sigma\) must be constant and, since it is 0 on the boundary, must be 0 everywhere. Therefore%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0115}{VI}{99}\WHead{R}{99}{VI. Theory of Abelian functions.}\WSig{}{7*}}%
\Folio{R-0115}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0115}{99}}%
only for a single function \(u\) does the integral \(\varOmega\) attain a minimum, and the first variation, or the term proportional to \(h\) in \(\varOmega\,(u+h\sigma)\), is
\[
2h\int dT\,\biggl(\Bigl(\frac{\partial u}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)\frac{\partial\sigma}{\partial x}+\Bigl(\frac{\partial u}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)\frac{\partial\sigma}{\partial y}\biggr)=0.
\]

From this equation it follows that the integral
\[
\int\biggl(\Bigl(\frac{\partial\beta}{\partial x}+\frac{\partial u}{\partial y}\Bigr)\,dx+\Bigl(\frac{\partial\beta}{\partial y}-\frac{\partial u}{\partial x}\Bigr)\,dy\biggr),
\]
taken around the entire boundary of a part of the surface \(T\), is always \(=0\). If we now cut the surface \(T\), when it is multiply connected, into a simply connected surface \(T'\) (as in the preceding paper), integration through the interior of \(T'\) from a fixed starting point to the point \((x, y)\) gives a function of \(x\), \(y\),
\[
\nu=\int\biggl(\Bigl(\frac{\partial\beta}{\partial x}+\frac{\partial u}{\partial y}\Bigr)\,dx+\Bigl(\frac{\partial\beta}{\partial y}-\frac{\partial u}{\partial x}\Bigr)\,dy\biggr)+\text{const.},
\]
which in \(T'\) is everywhere continuous or discontinuous of the first kind and which, on crossing the cross-cuts, changes by finite amounts that are constant from one junction of the network of cuts to the next. Then \(v=\beta-\nu\) satisfies the equations
\[
\frac{\partial v}{\partial x}=-\frac{\partial u}{\partial y},\quad\frac{\partial v}{\partial y}=\frac{\partial u}{\partial x},
\]
and consequently \(u+vi\) is a solution of the differential equation
\[
\frac{\partial\,(u+vi)}{\partial y}-i\,\frac{\partial\,(u+vi)}{\partial x}=0,
\]
or a function of \(x+yi\).

In this way we get the theorem stated in Art. 18 of the paper mentioned above:

\textit{If in a connected surface \(T\) divided by cross-cuts into a simply connected surface \(T'\) we are given a complex function \(\alpha+\beta\,i\) of \(x\), \(y\) for which}
\[
\int\biggl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\biggr)\,dT
\]
\textit{has a finite value when extended over the whole surface, then it can always, and in only one way, be turned into a function of \(x+yi\) by subtracting a function \(\mu+\nu\,i\) of \(x\), \(y\) that satisfies the following conditions:}

1) \textit{\(\mu\) is \(=0\) at the boundary, or at any rate differs from that value only at individual points; \(\nu\) is given arbitrarily at one point.}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0116}{VI}{100}\WHead{L}{100}{VI. Theory of Abelian functions.}}%
\Folio{R-0116}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0116}{100}}%
2) \textit{The changes in \(\mu\) in \(T\) and in \(\nu\) in \(T'\) are discontinuous only at individual points, and only in such a way that}
\[
\int\left(\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right)dT
\]
\textit{and}
\[
\int\left(\left(\frac{\partial\nu}{\partial x}\right)^{2}+\left(\frac{\partial\nu}{\partial y}\right)^{2}\right)dT,
\]
\textit{remain finite when taken over the whole surface, and the latter changes are the same on both sides along the cross-cuts.}

If, at places where its derivatives become infinite, the function \(\alpha+\beta i\) becomes discontinuous like a given function of \(x+yi\) discontinuous there, and if it has no discontinuity that can be removed by changing its value at a single point, then \(\varOmega(\alpha)\) remains finite and \(\mu+\nu i\) is everywhere continuous in \(T'\). For since a function of \(x+yi\) cannot have certain discontinuities at all, such as discontinuities of the first kind (my dissertation, Art. 12), the difference of two such functions must be continuous as soon as it is not discontinuous of the second kind.

Thus by the theorem just proved one can determine a function of \(x+yi\) so that in the interior of \(T\) it has given discontinuities, apart from the discontinuity of the imaginary part along the cross-cuts, and its real part takes an arbitrarily prescribed value at every point of the boundary, provided only that, at each point where its derivatives are to become infinite, the prescribed discontinuity is that of a given function of \(x+yi\) discontinuous there. As is easy to see, the boundary condition can be replaced by various others without substantially changing the reasoning.

\begin{center}
\RDest{hist-2778}\textbf{4. Theory of \textls{Abel}ian functions.}
\end{center}

In the following paper I have treated \textls{Abelian} functions by a method whose principles were set out in my doctoral dissertation\WMark{*)}\PrintNote{R-0116-1}{100}{\WMark{*)}\, Foundations for a general theory of functions of a complex variable. Göttingen 1851.} and have been presented in a somewhat modified form in the three preceding essays. To make the paper easier to survey, I begin with a brief account of its contents.

The first part contains the theory of a system of algebraic functions with the same branching and their integrals, so far as that theory is not governed by the study of \(\vartheta\)-series. It deals%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0117}{VI}{101}\WHead{R}{101}{VI. Theory of Abelian functions.}}%
\Folio{R-0117}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0117}{101}}%
in §§ 1–5 with how to determine these functions by their branching and their discontinuities, in §§ 6–10 with their rational expressions in two variable quantities linked by an algebraic equation, and in §§ 11–13 with transforming these expressions by rational substitutions. The concept that emerges in this investigation, of a \textls{class} of algebraic equations that can be transformed into one another by rational substitutions, is likely to be important for other investigations too, and transforming such an equation into equations of lowest degree in its class (§ 13) is likely to be useful on other occasions as well. Finally, in §§ 14–16, to prepare for what follows, this part deals with applying \textls{Abel's} addition theorem for an arbitrary system of everywhere finite integrals of algebraic functions with the same branching to the integration of a system of differential equations.

In the second part, for an arbitrary system of always finite integrals of algebraic functions that have the same branching and are \(\overline{2p+1}\)-ply connected, \textls{Jacobi's} inverse functions of \(p\) variable quantities are expressed by \(p\)-fold infinite \(\vartheta\)-series, that is, by series of the form
\[
\vartheta\,(v_{1},\,v_{2},\,\Wdots{3},\,v_{p})=\left(\sum_{-\infty}^{\infty}\right)^{p}e^{\left(\mathop{\Sigma}\limits_{1}^{p}\right)^{2}a_{\mu,\,\mu'}\,m_{\mu}\,m_{\mu'}+2\mathop{\Sigma}\limits_{1}^{p}v_{\mu}\,m_{\mu}},
\]
in which the summations in the exponent run over \(\mu\) and \(\mu'\), and the outer summations over \(m_{1},\,m_{2},\,\Wdots{3},\,m_{p}\). It turns out that to solve this problem in general it is enough to use a kind of \(\vartheta\)-series—a special kind if \(p>3\)—in which the \(\frac{p\,(p+1)}{2}\) quantities \(a\) satisfy \(\frac{(p-2)\,(p-3)}{1\pdot 2}\) relations, so that only \(3p-3\) are left arbitrary. This part of the paper at the same time forms a theory of this special kind of \(\vartheta\)-functions; the general \(\vartheta\)-functions are left out here, but can be treated by a quite similar method.

\textls{Jacobi's} inversion problem, settled here, has already been solved for hyperelliptic integrals in several ways through the persistent work of \textls{Weierstrass}, crowned with such fine success, of which a survey was given in vol. 47 of the Journ. für Mathem. (p. 289). So far, however, the full details have been published only for the part of this work outlined in §§ 1 and 2 and in the first half of § 3, the half dealing with elliptic functions, of the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0118}{VI}{102}\WHead{L}{102}{VI. Theory of Abelian functions.}}%
\Folio{R-0118}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0118}{102}}%
paper cited (vol. 52, p. 285 of the Journ. f. Math.). How far the later parts of that work and the work I present here agree not only in their results but also in the methods that lead to them will largely become clear only when the promised detailed account of that work appears.

Except for §§ 26 and 27, the last two sections, whose subject could then only be indicated briefly, this paper is an extract from part of the lectures I gave at Göttingen from Michaelmas 1855 to Michaelmas 1856. As for how I arrived at the individual results, it was investigations of the conformal mapping of multiply connected surfaces in the fall of 1851 and at the beginning of 1852 that led me to what is reported in §§ 1–5, 9, and 12 and to the preliminary theorems needed for it, which were later worked out further for the lectures, as they have been in this paper. But another subject then drew me away from this investigation. It was not taken up again until around Easter 1855, and was carried through § 21 inclusive during that year's Easter and Michaelmas vacations; the rest was added by Michaelmas 1856. A few supplementary additions were made in various places during the preparation of the paper.

\begin{center}
\textbf{First part.}
\end{center}

\begin{center}
1.
\end{center}

If \(s\) is a root of an irreducible equation of the \(n\)th degree whose coefficients are polynomials of degree \(m\) in \(z\), then to each value of \(z\) there correspond \(n\) values of \(s\), which vary continuously with \(z\) wherever they do not become infinite. If we therefore represent the branching of this function (as on p. 90) by an unbounded surface \(T\) spread out in the \(z\)-plane, this surface is \(n\)-fold in every part of the plane, and \(s\) is then a single-valued function of position on that surface. An unbounded surface can be viewed either as a surface with an infinitely distant boundary or as a closed surface, and we shall take the latter view of the surface \(T\), so that to the value \(z=\infty\) there corresponds one point on each of the \(n\) sheets of the surface, unless perhaps there is branching at \(z=\infty\).

Any rational function of \(s\) and \(z\) is obviously also a single-valued function of position on the surface \(T\), and so has%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0119}{VI}{103}\WHead{R}{103}{VI. Theory of Abelian functions.}}%
\Folio{R-0119}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0119}{103}}%
the same branching as the function \(s\); it will emerge below that the converse also holds.

Integrating such a function gives a function whose different continuations for the same part of the surface \(T\) differ only by constants, since its derivative always takes the same value again at the same point of this surface.

Such a system of algebraic functions with the same branching and of integrals of these functions is what we shall consider first; but instead of starting from these expressions for the functions, we shall use \textls{Dirichlet's} principle (p. 99) to define them by their discontinuities.

\begin{center}
2.
\end{center}

To simplify what follows, let a function be called \textit{infinitely small of the first order at a point of the surface \(T\)} if its logarithm increases by \(2\pi i\) during a positive circuit around a piece of surface that surrounds this point and in which the function remains finite and different from zero. Thus at a point around which the surface \(T\) winds \(\mu\) times, if \(z\) has a finite value \(a\) there, \((z-a)^{\frac{1}{\mu}}\), and hence \((dz)^{\frac{1}{\mu}}\), is infinitely small of the first order; but if \(z=\infty\), then \(\left(\frac{1}{z}\right)^{\frac{1}{\mu}}\) is infinitely small of the first order. The case in which a function becomes infinitely small or infinitely large of the \(\nu\)th order at a point of the surface can be treated as the case in which it becomes infinitely small or infinitely large of the first order at \(\nu\) points that coincide there (or are infinitely close together), as we shall sometimes do in what follows.

The way in which the functions we are to consider here become discontinuous can then be expressed as follows. If one of them becomes infinite at a point of the surface \(T\), then, if \(r\) denotes any function that becomes infinitely small of the first order at that point, it can always be made continuous there by subtracting a finite expression of the form
\[
A\log r+Br^{-1}+Cr^{-2}+\Wcdots{3},
\]
as follows from the familiar theorems on the expansion of a function in power series, which can be proved by \textls{Cauchy's} method or by means of the \textls{Fourier} series.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0120}{VI}{104}\WHead{L}{104}{VI. Theory of Abelian functions.}}%
\Folio{R-0120}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0120}{104}}%
\begin{center}3.\end{center}

Imagine now that we are given a connected, unbounded surface \(T\), spread everywhere \(n\)-fold over the \(z\)-plane and counted as closed for the reasons given above, and that we cut it into a simply connected surface \(T'\). Since the boundary of a simply connected surface consists of a single piece, while a closed surface acquires an even number of boundary pieces after an odd number of cuts and an odd number after an even number of cuts, this cutting requires an even number of cuts. Let the number of these cross-cuts be \(=2p\). To simplify what follows, make the cuts so that each later cut runs from a point of an earlier one to the adjoining point on its other side: if a quantity then varies continuously along the whole boundary of \(T'\) and undergoes the same changes on both sides throughout the system of cuts, the difference between the two values it takes at the same point of the network of cuts is equal to the same constant in all parts of any one cross-cut.

Now put \(z=x+yi\) and take in \(T\) a function \(\alpha+\beta i\) of \(x\), \(y\) as follows:

In the neighborhood of the points \(\varepsilon_1\), \(\varepsilon_2\), \Wdots{3}, set it equal to given functions of \(x+yi\) that become infinite at these points; more precisely, around \(\varepsilon_\nu\), denote by \(r_\nu\) an arbitrary function of \(z\) that becomes infinitely small of the first order at \(\varepsilon_\nu\), and set the function equal to a finite expression of the form
\[
A_\nu\log r_\nu+B_\nu r_\nu^{-1}+C_\nu r_\nu^{-2}+\Wcdots{3}=\varphi_\nu(r_\nu),
\]
in which \(A_\nu\), \(B_\nu\), \(C_\nu\), \Wdots{3} are arbitrary constants. Next, from all the points \(\varepsilon\) for which the quantity \(A\) is different from zero, draw lines that do not intersect one another through the interior of \(T'\) to an arbitrary point, the line from \(\varepsilon_\nu\) being \(l_\nu\). Finally, choose the function on the entire remainder of the surface \(T\) so that it is continuous everywhere except along the lines \(l\) and the cross-cuts, so that it is greater on the positive (left) side of the line \(l_\nu\) by \(-2\pi iA_\nu\) and on the positive side of the \(\nu\)th cross-cut by the given constant \(h^{(\nu)}\) than on the other side, and so that the integral
\[
\int\Bigl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}\Sic{16}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\Bigr)\,dT,
\]
extended over the surface \(T\), has a finite value. This, as is easily seen, is always possible if the sum of all the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0121}{VI}{105}\WHead{R}{105}{VI. Theory of Abelian functions.}}%
\Folio{R-0121}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0121}{105}}%
quantities \(A\) is zero, but only on this condition, since only then can the function return to its former value after a circuit around the system of lines \(l\).

The constants \(h^{(1)}, h^{(2)}, \Wdots{3}, h^{(2p)}\), by which such a function is greater on the positive side of the cross-cuts than on the other, will be called the \textit{moduli of periodicity} of this function.

By \textls{Dirichlet's} principle, the function \(\alpha+\beta i\) can now be turned into a function \(\omega\) of \(x+yi\) by subtracting a similar function of \(x\), \(y\) that is continuous everywhere in \(T'\) and has purely imaginary moduli of periodicity; this latter function is completely determined up to an additive constant. The function \(\omega\) then agrees with \(\alpha+\beta i\) in its discontinuities in the interior of \(T'\) and in the real parts of its moduli of periodicity. Thus for \(\omega\) the functions \(\varphi_\nu\) and the real parts of its moduli of periodicity can be prescribed arbitrarily. These conditions determine it completely up to an additive constant, and hence also determine the imaginary part of its moduli of periodicity.

We shall see that this function \(\omega\) includes as special cases all the functions described in §~1.

\begin{center}4.\end{center}

\begin{center}\textls{\textit{Functions \(\omega\) finite everywhere.}} \textit{(Integrals of the first kind.)}\end{center}

We will now consider the simplest of them, beginning with those that always remain finite and are therefore continuous everywhere in the interior of \(T'\). If \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) are such functions, then
\[
w=\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.},
\]
in which \(\alpha_1\), \(\alpha_2\), \Wdots{3}, \(\alpha_p\) are arbitrary constants, is also such a function. Let the moduli of periodicity of the functions \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) for the \(\nu\)th cross-cut be \(k_1^{(\nu)}\), \(k_2^{(\nu)}\), \Wdots{3}, \(k_p^{(\nu)}\). The modulus of periodicity of \(w\) for this cross-cut is then \(\alpha_1\,k_1^{(\nu)}+\alpha_2\,k_2^{(\nu)}+\Wcdots{3}+\alpha_p\,k_p^{(\nu)}=k^{(\nu)}\); and if we write the quantities \(\alpha\) in the form \(\gamma+\delta i\), the real parts of the \(2p\) quantities \(k^{(1)}\), \(k^{(2)}\), \Wdots{3}, \(k^{(2p)}\) are linear functions of the quantities \(\gamma_1\), \(\gamma_2\), \Wdots{3}, \(\gamma_p\), \(\delta_1\), \(\delta_2\), \Wdots{3}, \(\delta_p\). Now if no linear equation with constant coefficients holds among the quantities \(w_1\), \(w_2\), \Wdots{3}, \(w_p\), the determinant of these linear expressions cannot vanish; otherwise the ratios of the quantities \(\alpha\) could be chosen so that the moduli of periodicity of the real part of \(w\) would all be 0, and hence by \textls{Dirichlet's} principle the real part of \(w\), and thus \(w\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0122}{VI}{106}\WHead{L}{106}{VI. Theory of Abelian functions.}}%
\Folio{R-0122}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0122}{106}}%
itself, would have to be constant. The \(2p\) quantities \(\gamma\) and \(\delta\) can then be chosen so that the real parts of the moduli of periodicity take given values; consequently \(w\) can represent any function \(\omega\) that always remains finite, provided that \(w_1\), \(w_2\), \Wdots{3}, \(w_p\) satisfy no linear equation with constant coefficients. But these functions can always be chosen to meet this condition; for as long as \(\mu<p\), there are linear equations of condition among the moduli of periodicity of the real part of
\[
\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_\mu\,w_\mu+\text{const.};
\]
so \(w_{\mu+1}\) is not of this form if, as is always possible by the above, the moduli of periodicity of the real part of this function are chosen not to satisfy those equations of condition.

\begin{center}\textls{\textit{Functions \(\omega\) that become infinite at one point of the surface \(T\)}}\\ \textls{\textit{of the first order.}} \textit{(Integrals of the second kind.)}\end{center}

Suppose that \(\omega\) is infinite at only one point \(\varepsilon\) of the surface \(T\), and that for this point all the coefficients in \(\varphi\) except \(B\) are 0. Such a function is then determined up to an additive constant by the quantity \(B\) and the real parts of its moduli of periodicity. If \(t^0(\varepsilon)\) denotes any such function, then in the expression
\[
t(\varepsilon)=\beta t^0(\varepsilon)+\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.}
\]
the constants \(\beta\), \(\alpha_1\), \(\alpha_2\), \Wdots{3}, \(\alpha_p\) can always be chosen so that the quantity \(B\) and the real parts of the moduli of periodicity take any given values for it. This expression therefore represents every such function.

\begin{center}\textls{\textit{Functions \(\omega\) which at two points of the surface \(T\)}}\\ \textls{\textit{become logarithmically infinite.}} \textit{(Integrals of the third kind.)}\end{center}

Third, consider the case in which the function \(\omega\) becomes infinite only logarithmically. Since the sum of the quantities \(A\) must be 0, this must happen at no fewer than two points of the surface \(T\), \(\varepsilon_1\) and \(\varepsilon_2\), and \(A_2=-A_1\) must hold. If \(\varpi^0(\varepsilon_1, \varepsilon_2)\) is any one of the functions for which this is so and for which both of the latter quantities are \(=1\), then by reasoning similar to that above all the others are included in the form
\[
\varpi(\varepsilon_1, \varepsilon_2)=\varpi^0(\varepsilon_1, \varepsilon_2)+\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0123}{VI}{107}\WHead{R}{107}{VI. Theory of Abelian functions.}}%
\Folio{R-0123}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0123}{107}}%
To simplify the remarks that follow, we assume that the points \(\varepsilon\) are not branch points and do not lie at infinity. We can then set \(r_\nu=z-z_\nu\), denoting by \(z_\nu\) the value of \(z\) at \(\varepsilon_\nu\). If we then differentiate \(\varpi(\varepsilon_1, \varepsilon_2)\) with respect to \(z_1\), keeping the real parts of the moduli of periodicity (or alternatively \(p\) of the moduli of periodicity) and the value of \(\varpi(\varepsilon_1, \varepsilon_2)\) at an arbitrary point of the surface \(T\) constant, we get a function \(t(\varepsilon_1)\) that becomes discontinuous at \(\varepsilon_1\) like \(\frac{1}{z-z_1}\). Conversely, if \(t(\varepsilon_1)\) is such a function, then \(\displaystyle\int\limits_{z_2}^{z_3}t(\varepsilon_1)\,dz_1\), taken along any line in \(T\) leading from \(\varepsilon_2\) to \(\varepsilon_3\), is equal to a function \(\varpi(\varepsilon_2, \varepsilon_3)\). In much the same way, by differentiating such a \(t(\varepsilon_1)\) successively \(n\) times with respect to \(z_1\), we get functions \(\omega\) that become discontinuous at the point \(\varepsilon_1\) like \(n!\,(z-z_1)^{-n-1}\) and otherwise remain finite.

When the points \(\varepsilon\) occupy the excluded positions, these theorems need a slight modification.

Obviously, a linear expression formed with constant coefficients from functions \(w\), from functions \(\varpi\) and their derivatives with respect to the values of discontinuity can be chosen so that in the interior of \(T'\) it has any given discontinuities of the same form as those of \(\omega\), and the real parts of its moduli of periodicity take any given values. Thus any given function \(\omega\) can be represented by such an expression.

\begin{center}5.\end{center}

From what precedes, the general expression for a function \(\omega\) that becomes infinite of the first order at \(m\) points of the surface \(T\), \(\varepsilon_1\), \(\varepsilon_2\), \Wdots{3}, \(\varepsilon_m\), is
\[
s=\beta_1\,t_1+\beta_2\,t_2+\Wcdots{3}+\beta_m\,t_m+\alpha_1\,w_1+\alpha_2\,w_2+\Wcdots{3}+\alpha_p\,w_p+\text{const.},
\]
where \(t_\nu\) is an arbitrary function \(t(\varepsilon_\nu)\) and the quantities \(\alpha\) and \(\beta\) are constants. If some number \(\varrho\) of the \(m\) points \(\varepsilon\) coincide at the same point \(\eta\) of the surface \(T\), the \(\varrho\) functions \(t\) belonging to those points must be replaced by a function \(t(\eta)\) and its first \(\varrho-1\) derivatives with respect to its value of discontinuity (§~2).

The \(2p\) moduli of periodicity of this function \(s\) are homogeneous linear functions of the \(p+m\) quantities \(\alpha\) and \(\beta\). If \(m\geqq p+1\), then \(2p\) of the quantities \(\alpha\) and \(\beta\) can be chosen as homogeneous linear functions of the others so that the moduli of periodicity all become 0%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0124}{VI}{108}\WHead{L}{108}{VI. Theory of Abelian functions.}}%
\Folio{R-0124}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0124}{108}}%
. The function then still contains \(m-p+1\) arbitrary constants, of which it is a homogeneous linear function, and it can be viewed as a linear expression in \(m-p\) functions, each of which becomes infinite of the first order for only \(p+1\) values.

If \(m=p+1\), the ratios of the \(2p+1\) quantities \(\alpha\) and \(\beta\) are completely determined for every arrangement of the \(p+1\) points \(\varepsilon\). For special positions of these points, however, some of the quantities \(\beta\) may be equal to 0. Let the number of these quantities be \(=m-\mu\), so that the function becomes infinite of the first order at only \(\mu\) points. These \(\mu\) points must then be so situated that, of the \(2p\) equations of condition among the remaining \(p+\mu\) quantities \(\beta\) and \(\alpha\), \(p+1-\mu\) follow identically from the others, and therefore only \(2\mu-p-1\) of these points can be chosen arbitrarily. In addition, the function still contains 2 arbitrary constants.

Let \(s\) now be chosen so that \(\mu\) is as small as possible. If \(s\) becomes infinite of the first order \(\mu\)\,times, so does any rational function of the first degree in \(s\); thus, to solve this problem, one of the \(\mu\) points can be chosen arbitrarily. The remaining points must then be placed so that \(p+1-\mu\) of the equations of condition among the quantities \(\alpha\) and \(\beta\) follow identically from the others; so, if the branch values of the surface \(T\) satisfy no special equations of condition, we must have \(p+1-\mu\leqq\mu-1\) or \(\mu\geqq\frac{1}{2}p+1\).

The number of arbitrary constants in a function \(s\) that becomes infinite of the first order at only \(m\) points of the surface \(T\) and otherwise remains continuous is in all cases \(=2m-p+1\).

\textit{Such a function is a root of an \(n^{\mathit{th}}\)-degree equation whose coefficients are \(m^{\mathit{th}}\)-degree polynomials in \(z\).}

If \(s_1, s_2, \Wdots{3}, s_n\) are the \(n\) values of the function \(s\) for the same \(z\), and \(\sigma\) denotes an arbitrary quantity, then \((\sigma-s_1)(\sigma-s_2)\Wdots{3}(\sigma-s_n)\) is a single-valued function of \(z\). It becomes infinite only at a point of the \(z\)-plane that coincides with a point \(\varepsilon\), and it becomes infinite of as high an order as the number of points \(\varepsilon\) that lie over it. In fact, for each point \(\varepsilon\) lying over it that is not a branch point, only \textit{one} factor of this product becomes infinite of an order greater by 1; but for a point \(\varepsilon\) around which the surface \(T\) winds \(\mu\)\,times, \(\mu\) factors become infinite of an order greater by \(\frac{1}{\mu}\). Now denote the values of \(z\) at \textit{those} points \(\varepsilon\) where \(z\) is not%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0125}{VI}{109}\WHead{R}{109}{VI. Theory of Abelian functions.}}%
\Folio{R-0125}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0125}{109}}%
infinite by \(\zeta_1, \zeta_2, \Wdots{3}, \zeta_\nu\), and \((z-\zeta_1)(z-\zeta_2)\Wdots{3}(z-\zeta_\nu)\) by \(a_0\). Then \(a_0(\sigma-s_1)\Wdots{3}(\sigma-s_n)\) is a single-valued function of \(z\) that is finite for all finite values of \(z\) and becomes infinite of the \(m^{\mathit{th}}\) order at \(z=\infty\), and so is an \(m^{\mathit{th}}\)-degree polynomial in \(z\). At the same time it is an \(n^{\mathit{th}}\)-degree polynomial in \(\sigma\), vanishing for \(\sigma=s\). If we call it \(F\) and, as we shall do from now on, denote \textit{a polynomial \(F\) of the \(n^{\mathit{th}}\) degree in \(\sigma\) and of the \(m^{\mathit{th}}\) degree in \(z\)} by \(F(\overset{n}{\sigma}, \overset{m}{z})\), then \(s\) is a root of the equation \(F(\overset{n}{s}, \overset{m}{z})=0\).

The function \(F\) is a power of an irreducible function---that is, a function that cannot be represented as a product of polynomials in \(\sigma\) and \(z\). This is because every polynomial factor of \(F(\sigma, z)\), since it must vanish for some of the roots \(s_1, s_2, \Wdots{3}\, s_n\), gives, for \(\sigma=s\), a function of \(z\) that vanishes on part of the surface \(T\) and must therefore be 0 over the whole surface, since it is connected. But two irreducible factors of \(F(\sigma, z)\) could vanish together only for a finite number of pairs of values, unless one could be obtained from the other by multiplying by a constant. Hence \(F\) must be a power of an irreducible function.

If the exponent \(\nu\) of this power is \(>1\), then the pattern of branching of the function \(s\) is represented not by the surface \(T\), but by a surface \(\tau\) spread \(\frac{n}{\nu}\)-fold everywhere over the \(z\)-plane, over which the surface \(T\) is spread \(\nu\)\,times everywhere. We can still take \(s\) to be branched like \(T\), but not, conversely, \(T\) to be branched like \(s\).

The function \(\frac{d\omega}{dz}\), like \(s\), is also discontinuous only at isolated points of \(T\). For this function takes the same value on both sides of the cross-cuts and of the lines \(l\), since the difference between the two values of \(\omega\) on these lines is constant along them; it can become infinite only where \(\omega\) becomes infinite and at the branch points of the surface, and it is continuous everywhere else, since the derivative of a function that remains single-valued and finite likewise remains single-valued and finite.

Thus all the functions \(\omega\) are algebraic functions of \(z\) branched like \(T\), or integrals of such functions. This system of functions is determined once the surface \(T\) is given and depends only on the positions of its branch points.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0126}{VI}{110}\WHead{L}{110}{VI. Theory of Abelian functions.}}%
\Folio{R-0126}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0126}{110}}%
\begin{center}6.\end{center}

Suppose now that the irreducible equation \(F(\overset{n}{s}, \overset{m}{z})=0\) is given and that we are to determine the branching of the function \(s\), or of the surface \(T\) representing it. If, for a value \(\beta\) of \(z\), \(\mu\) branches of the function are connected, so that one of these branches continues into itself only after \(\mu\) circuits of \(z\) around \(\beta\), then these \(\mu\) branches of the function can be represented (as is easily proved by following \textls{Cauchy} or by using the \textls{Fourier} series) by a series in ascending rational powers of \(z-\beta\) whose exponents have least common denominator \(\mu\), and conversely.

A point of the surface \(T\) at which only two branches of a function are connected, so that around this point the first continues into the second and the second into the first, will be called a \textit{simple branch point}.

A point of the surface about which it winds \((\mu+1)\) times can then be thought of as \(\mu\) simple branch points that have coalesced (or are infinitely close together).

To show this, let \(s_1, s_2, \Wdots{3}\, s_{\mu+1}\) be single-valued branches of the function \(s\) in a piece of the \(z\)-plane surrounding this point, and let \(a_1, a_2, \Wdots{3}, a_\mu\) be simple branch points on its boundary, following one another in that order as we go around it in the positive direction. Suppose a positive circuit around \(a_1\) interchanges \(s_1\) and \(s_2\), one around \(a_2\) interchanges \(s_1\) and \(s_3\), \Wdots{3}, and one around \(a_\mu\) interchanges \(s_1\) and \(s_{\mu+1}\). Then after a positive circuit around a domain containing all these points (and no other branch point) we have
\[
\begin{array}{r@{\ }l}
 & s_1,\ s_2,\ \Wdots{3},\ s_\mu,\ s_{\mu+1}\\
\text{pass into} & s_2,\ s_3,\ \Wdots{3},\ s_{\mu+1},\ s_1,\ \text{},
\end{array}
\]
and so when they coalesce, a winding point of order \(\mu\) is formed.

The properties of the functions \(\omega\) depend essentially on the order of connectivity of the surface \(T\). To settle this, we will first determine the number of simple branch points of the function \(s\).

At a branch point the branches of the function that are connected there take the same value, and so two or more roots of the equation
\[
F(s)=a_0\,s^n+a_1\,s^{n-1}+\cdots+a_n=0
\]
become equal. This can happen only when%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0127}{VI}{111}\WHead{R}{111}{VI. Theory of Abelian functions.}}%
\Folio{R-0127}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0127}{111}}%
\[
F'(s)=a_0\,ns^{n-1}+a_1\,\overline{n-1}\,s^{n-2}+\cdots+a_{n-1}
\]
or the single-valued function of \(z\), \(F'(s_1)F'(s_2)\Wdots{3}F'(s_n)\), vanishes. For finite values of \(z\), this function becomes infinite only when \(s=\infty\), that is, when \(a_0=0\), and to remain finite it must be multiplied by \({a_0}^{n-2}\). It then becomes a single-valued function of \(z\), finite for finite \(z\), which at \(z=\infty\) becomes infinite of order \(2m(n-1)\) and is therefore a polynomial of degree \(2m(n-1)\). The values of \(z\) for which \(F'(s)\) and \(F(s)\) vanish simultaneously are therefore the roots of the equation of degree \(2m(n-1)\)
\[
\begin{array}{l}
Q(z)={a_0}^{n-2}\Wprod\limits_{i}F'(s_i)=0\ \text{or also, since}\ F'(s_i)=a_0\Wprod\limits_{i'}(s_i-s_{i'}),\ (i\gtrless i'),\\
\qquad={a_0}^{2(n-1)}\Wprod\limits_{i,\,i'}(s_i-s_{i'})=0,\ (i\gtrless i'),
\end{array}
\]
which can be formed by eliminating \(s\) from \(F'(s)=0\) and \(F(s)=0\).

If \(F(s, z)=0\) at \(s=\alpha\), \(z=\beta\), then
\[
\begin{aligned}
F(s, z)&=\frac{\partial F}{\partial s}(s-\alpha)+\frac{\partial F}{\partial z}(z-\beta)\\
&\qquad+\tfrac{1}{2}\left\{\frac{\partial^2F}{\partial s^2}(s-\alpha)^2+2\,\frac{\partial^2F}{\partial s\partial z}(s-\alpha)(z-\beta)+\frac{\partial^2F}{\partial z^2}(z-\beta)^2\right\}\\
&\qquad+\ \Wcdots{17},\\
F'(s)&=\frac{\partial F}{\partial s}+\frac{\partial^2F}{\partial s^2}(s-\alpha)+\frac{\partial^2F}{\partial s\partial z}(z-\beta)+\cdots.
\end{aligned}
\]
Thus if, at \((s=\alpha, z=\beta)\), \(\frac{\partial F}{\partial s}=0\) while \(\frac{\partial F}{\partial z}, \frac{\partial^2F}{\partial s^2}\) do not then vanish, \(s-\alpha\) becomes infinitely small like \((z-\beta)^{\frac{1}{2}}\), and there is therefore a simple branch point. At the same time, two factors in the product \(\Wprod\limits_{i}F'(s_i)\) become infinitely small like \((z-\beta)^{\frac{1}{2}}\), and \(Q(z)\) thus acquires the factor \((z-\beta)\). If \(\frac{\partial F}{\partial z}\) and \(\frac{\partial^2F}{\partial s^2}\) never vanish when \(F=0\) and \(\frac{\partial F}{\partial s}=0\) simultaneously, then \textit{one} simple branch point corresponds to each linear factor of \(Q(z)\), and so the number of these points is \(=2m(n-1)\).

The positions of the branch points depend on the coefficients of the powers of \(z\) in the functions \(a\), and vary continuously with them.

If these coefficients take values for which two simple branch points belonging to the same pair of branches%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0128}{VI}{112}\WHead{L}{112}{VI. Theory of Abelian functions.}}%
\Folio{R-0128}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0128}{112}}%
coincide, the two cancel one another, and two roots of \(F(s)\) become equal without any branching. If around each of them \(s_1\) continues into \(s_2\) and \(s_2\) into \(s_1\), then on a circuit around a piece of the \(z\)-plane containing both, \(s_1\) passes into \(s_1\) and \(s_2\) into \(s_2\), and both branches become single-valued when the points coincide. Their derivative \(\frac{ds}{dz}\) then also remains single-valued and finite, and consequently \(\frac{\partial F}{\partial z} = -\frac{ds}{dz}\,\frac{\partial F}{\partial s} = 0\).

If \(F = \frac{\partial F}{\partial s} = \frac{\partial F}{\partial z} = 0\) for \(s = \alpha\), \(z = \beta\), then the next three terms in the expansion of \(F(s, z)\) give two values for \(\frac{s-\alpha}{z-\beta} = \frac{ds}{dz}\), \((s = \alpha,\ z = \beta)\). If these values are unequal and finite, the two branches of the function \(s\) to which they belong can neither be connected nor branch there. Then for both, \(\frac{\partial F}{\partial s}\) becomes infinitely small like \(z - \beta\), and \(Q(z)\) thus acquires the factor \((z - \beta)^2\); hence only two simple branch points coincide.

Whenever several roots of the equation \(F(s) = 0\) become equal to \(\alpha\) for \(z = \beta\), to decide how many simple branch points coincide at \((s = \alpha,\ z = \beta)\) and how many of them cancel one another, we must expand these roots (following the method of \textls{Lagrange}\WMark{*)}\PrintNote{R-0128-1}{112}{\WMark{*)}\, Lagrange, Nouvelle méthode pour résoudre les équations littérales par le moyen des séries. Mém. de l’Académie de Berlin XXIV 1780, Oeuvres de Lagrange, vol. III, p.~5. \hfill W.}) in ascending powers of \(z - \beta\) until the expansions are all different from one another. This gives the branchings that still actually occur. And we must then examine the order to which \(F'(s)\) becomes infinitely small for each of these roots, to determine the number of linear factors of \(Q(z)\) that belong to them, or the number of simple branch points that have coincided at \((s = \alpha,\ z = \beta)\).

If the number \(\varrho\) denotes how many times the surface \(T\) winds around the point \((s, z)\), then at the point \((z)\), \(F'(s)\) becomes infinitely small of the first order as many times as simple branch points coincide there, \(dz^{1-\frac{1}{\varrho}}\) as many times as actually occur, and consequently \(F'(s)\,dz^{\frac{1}{\varrho}-1}\) as many times as cancel one another.

If the number of simple branchings that actually occur is \(\mathrm{w}\) and the number that cancel one another is \(2r\), then
\[ \mathrm{w} + 2r = 2\,(n-1)\,m. \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0129}{VI}{113}\WHead{R}{113}{VI. Theory of Abelian functions.}\WSig{\textsc{Riemann}'s collected mathematical works.}{8}}%
\Folio{R-0129}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0129}{113}}%
\noindent If we assume that the branch points coalesce only in pairs and cancel one another when they do, then for \(r\) pairs of values \((s = \gamma_\varrho,\ z = \delta_\varrho)\) we have
\[ F = \frac{\partial F}{\partial s} = \frac{\partial F}{\partial z} = 0 \quad\text{and}\quad \frac{\partial^2 F}{\partial z^2}\,\frac{\partial^2 F}{\partial s^2} - \left(\frac{\partial^2 F}{\partial s\,\partial z}\right)^2 \]
not zero, and for \(\mathrm{w}\) pairs of values of \(s\) and \(z\) we have \(F = 0\), \(\frac{\partial F}{\partial s} = 0\), while \(\frac{\partial F}{\partial z}\) is not zero and \(\frac{\partial^2 F}{\partial s^2}\) is not zero.

We will mostly confine ourselves to this case, since the results can easily be extended to the others as limiting cases of it, and we can all the more readily do so here because we have based the theory of these functions on a foundation independent of the form of expression and subject to no exceptional cases.

\begin{center}7.\end{center}

Now for a simply connected surface spread over a finite part of the \(z\)-plane, the number of its simple branch points and the number of turns made by the direction of its boundary line are related in that the latter exceeds the former by one; and from this, for a multiply connected surface, we get a relation between these numbers and the number of cross-cuts that make it simply connected. For the surface \(T\) we can\Sic{17} derive this relation, which is essentially independent of metric relations and belongs to \textit{analysis situs}, as follows.

By \textls{Dirichlet's} principle we can choose the function \(\log\zeta\) of \(z\) in the simply connected surface \(T'\) so that \(\zeta\) becomes infinitely small of the first order at an arbitrary point in its interior and \(\log\zeta\), along any line from that point to the boundary that does not intersect itself, is greater by \(-2\pi i\) on the positive side than on the negative, but otherwise is continuous everywhere and is purely imaginary along the boundary of \(T'\). The function \(\zeta\) then takes each value whose modulus is \(< 1\) once; the aggregate of its values is therefore represented by a single-sheeted surface spread over a circle in the \(\zeta\)-plane. To every point of \(T'\) there corresponds one point of the circle, and conversely. Therefore at any point of the surface where \(z = z'\), \(\zeta = \zeta'\), the function \(\zeta - \zeta'\) becomes infinitely small of the first order, and consequently at that point, if the surface \(T'\) winds \((\mu + 1)\) times around it, for finite \(z'\)%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0130}{VI}{114}\WHead{L}{114}{VI. Theory of Abelian functions.}}%
\Folio{R-0130}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0130}{114}}%
\[ (\mu + 1)\,\frac{z - z'}{(\zeta - \zeta')^{\mu+1}} = \frac{dz}{d\zeta\,(\zeta - \zeta')^{\mu}}, \]
but for infinite \(z'\),
\[ (\mu + 1)\,\frac{z^{-1}}{(\zeta - \zeta')^{\mu+1}} = -\,\frac{dz}{zz\,d\zeta\,(\zeta - \zeta')^{\mu}}, \]
is finite. The integral \(\int d\log\frac{dz}{d\zeta}\), taken positively around the whole circle, equals the sum of the integrals around the points where \(\frac{dz}{d\zeta}\) becomes infinite or zero, and is thus \(= 2\pi i(\mathrm{w} - 2n)\). If \(s\) denotes a portion of the boundary of \(T'\) from one and the same fixed point to a variable point on the boundary, and \(\sigma\) the corresponding portion of the circumference of the circle, then
\[ \log\frac{dz}{d\zeta} = \log\frac{dz}{ds} + \log\frac{ds}{d\sigma} - \log\frac{d\zeta}{d\sigma}, \]
and, with the integrals extended over the whole boundary,
\[ \int d\log\frac{dz}{ds} = (2p - 1)\,2\pi i,\ \int d\log\frac{ds}{d\sigma} = 0,\ -\int d\log\frac{d\zeta}{d\sigma} = -\,2\pi i, \]
so that
\[ \int d\log\frac{dz}{d\zeta} = (2p - 2)\,2\pi i. \]
It follows that \(\mathrm{w} - 2n = 2\,(p - 1)\). Now since
\[ \mathrm{w} = 2\,((n - 1)\,m - r), \]
we have
\[ p = (n - 1)\,(m - 1) - r.\ \WMark{(\textsuperscript{2})}. \]

\begin{center}8.\end{center}

By what precedes, the general expression for the functions \(s'\) of \(z\) branched like \(T\) that become infinite of the first order at \(m'\) arbitrarily given points of \(T\) and otherwise remain continuous contains \(m' - p + 1\) arbitrary constants and is a linear function of them (§~5). If, then, as we are now to show, rational expressions in \(s\) and \(z\) can be formed that become infinite of the first order at \(m'\) arbitrarily given pairs of values of \(s\) and \(z\) satisfying the equation \(F = 0\) and are linear functions of \(m' - p + 1\) arbitrary constants, then every function \(s'\) can be represented by these expressions.

For the quotient of two polynomials \(\chi(s, z)\) and \(\psi(s, z)\) to take arbitrary finite values at \(s = \infty\) and \(z = \infty\), both must be of the same degree. The expression that is to represent%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0131}{VI}{115}\WHead{R}{115}{VI. Theory of Abelian functions.}\WSig{}{8*}}%
\Folio{R-0131}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0131}{115}}%
\(s'\) should therefore have the form \(\frac{\psi(\overset{\nu}{s},\,\overset{\mu}{z})}{\chi(\overset{\nu}{s},\,\overset{\mu}{z})}\), and in addition let \(\nu \geqq n - 1\), \(\mu \geqq m - 1\). If two branches of the function \(s\) become equal without being connected, so that \(z = \delta\) and \(s = \gamma\)\Sic{18} at two distinct points of the surface \(T\), then, generally speaking, \(s'\) will take different values at these two points. Thus if \(\psi - s'\chi\) is to be \(= 0\) everywhere, we must have \(\psi(\gamma, \delta) - s'\,\chi(\gamma, \delta) = 0\) for two different values of \(s'\), and consequently \(\chi(\gamma, \delta) = 0\) and \(\psi(\gamma, \delta) = 0\). The functions \(\chi\) and \(\psi\) must therefore vanish for the \(r\) pairs of values \(s = \gamma_\varrho\), \(z = \delta_\varrho\) (p.~112)\WMark{*)}\PrintNote{R-0131-1}{115}{\WMark{*)}\, As already noted, we are considering here only the case in which the branch points of the function \(s\) coalesce only in pairs and cancel one another. In general, at a point of \(T\) where, in the sense of §~6, branch points that cancel one another coalesce, \(\chi\) and \(\psi\) must, if \(T\) winds \(\varrho\) times about the point, become infinitely small like \(F'(s)\,dz^{\frac{1}{\varrho}-1}\), so that the first terms in the expansion of the function to be represented in integer powers of \((\varDelta z)^{\frac{1}{\varrho}}\) can take arbitrary values.}.

The function \(\chi\) vanishes at a value of \(z\) for which
\[ K(z) = a_0^{\,\nu}\,\chi(s_1)\,\chi(s_2)\Wdots{3}\chi(s_n) = 0 \]
holds, the function on the left being single-valued and, for finite \(z\), a finite function of \(z\); this function becomes infinite of order \(m\nu + n\mu\) for infinite \(z\) and is therefore a polynomial of degree \((m\nu + n\mu)\). Since for the pairs of values \((\gamma, \delta)\) two factors of the product \(\Wprod\limits_{i}\chi(s_i)\) become infinitely small of the first order, so that \(K(z)\) becomes infinitely small of the second order, \(\chi\) also becomes infinitely small of the first order at another
\[ i = m\nu + n\mu - 2r \]
pairs of values of \(s\) and \(z\), or points of \(T\).

If \(\nu > n - 1\), \(\mu > m - 1\), the value of the function \(\chi\) is unchanged if we put
\[ \chi(\overset{\nu}{s},\,\overset{\mu}{z}) + \varrho(\overset{\nu-n}{s},\,\overset{\mu-m}{z})\,F(\overset{n}{s},\,\overset{m}{z}), \]
where \(\varrho\) is arbitrary, in place of \(\chi(\overset{\nu}{s},\,\overset{\mu}{z})\); thus
\[ (\nu - n + 1)\,(\mu - m + 1) \]
of the coefficients of this expression can be chosen arbitrarily. If, of the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0132}{VI}{116}\WHead{L}{116}{VI. Theory of Abelian functions.}}%
\Folio{R-0132}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0132}{116}}%
\[
(\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1)
\]
still left, \(r\) are now determined as linear functions of the others so that \(\chi\) vanishes for the \(r\) pairs of values \((\gamma, \delta)\), the function \(\chi\) still contains
\[
\begin{aligned}
\varepsilon &= (\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1) - r\\
&= n\mu + m\nu - (n - 1)(m - 1) - r + 1
\end{aligned}
\]
arbitrary constants. Thus
\[
i - \varepsilon = (n - 1)(m - 1) - r - 1 = p - 1.
\]

Take \(\mu\) and \(\nu\) so that \(\varepsilon > m'\); then \(\chi\) can be chosen to become infinitely small of the first order at \(m'\) arbitrarily given pairs of values, and then, if \(m' > p\), \(\psi\) can be chosen so that \(\frac{\psi}{\chi}\) remains finite for all the other values. In fact, \(\psi\) is also a homogeneous linear function of \(\varepsilon\) arbitrary constants, so if \(\varepsilon - i + m' > 1\), \(i - m'\) of them can be chosen as linear functions of the others so that \(\psi\) also vanishes at the \(i - m'\) remaining pairs of values of \(s\) and \(z\) at which \(\chi\) becomes infinitely small of the first order. The function \(\psi\) thus contains \(\varepsilon - i + m' = m' - p + 1\) arbitrary constants, and \(\frac{\psi}{\chi}\) can therefore represent every function \(s'\).

\begin{center}
9.
\end{center}

Since the functions \(\frac{d\omega}{dz}\) are algebraic functions of \(z\) branched like \(s\) (§ 5), the theorem just proved lets us express them rationally in \(s\) and \(z\), and all the functions \(\omega\) as integrals of rational functions of \(s\) and \(z\).

If \(w\) is a function \(\omega\) that is finite everywhere, then \(\frac{dw}{dz}\) becomes infinite of the first order at every simple branch point of the surface \(T\), since \(dw\) and \((dz)^{\frac{1}{2}}\) become infinitely small of the first order there, but otherwise it remains continuous everywhere and becomes infinitely small of the second order for \(z = \infty\). Conversely, the integral of a function that behaves in this way remains finite everywhere.

To express this function \(\frac{dw}{dz}\) as the quotient of two polynomials in \(s\) and \(z\), we must take for the denominator (by §~8) a function that vanishes at the branch points and for the \(r\) pairs of values \((\gamma, \delta)\). The simplest way to meet this condition is with a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0133}{VI}{117}\WHead{R}{117}{VI. Theory of Abelian functions.}}%
\Folio{R-0133}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0133}{117}}%
function that is 0 only for these values. One such function is
\[
\frac{\partial F}{\partial s} = a_0 n s^{n-1} + a_1 (n - 1) s^{n-2} + \cdots + a_{n-1}.
\]
It becomes infinite of the \((n - 2)\)th order when \(s\) is infinite (since \(a_0\) then becomes infinitely small of the first order), and of the \(m\)th order when \(z\) is infinite. So for \(\frac{dw}{dz}\) to remain finite except at the branch points and become infinitely small of the second order when \(z\) is infinite, the numerator must be a polynomial \(\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\) that vanishes for the \(r\) pairs of values \((\gamma, \delta)\) (p. 112). Accordingly,
\[
w = \int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,dz}{\dfrac{\partial F}{\partial s}} = -\int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,ds}{\dfrac{\partial F}{\partial z}},
\]
in which \(\varphi = 0\) for \(s = \gamma_\varrho\), \(z = \delta_\varrho\), \(\varrho = 1, 2, \Wdots{3}, r\).

The function \(\varphi\) contains \((n - 1)(m - 1)\) constant coefficients, and if \(r\) of them are determined as linear functions\Sic{19} of the others so that \(\varphi = 0\) for the \(r\) pairs of values \(s = \gamma\), \(z = \delta\), then \((m - 1)(n - 1) - r\) or \(p\) are still arbitrary, and \(\varphi\) takes the form
\[
\alpha_1\varphi_1 + \alpha_2\varphi_2 + \cdots + \alpha_p\varphi_p,
\]
where \(\varphi_1, \varphi_2, \Wdots{3}, \varphi_p\) are particular functions \(\varphi\), none of which is a linear function of the others, and \(\alpha_1, \alpha_2, \Wdots{4}\ \alpha_p\) are arbitrary constants. For the general expression for \(w\) we find, as we did above by a different route,
\[
\alpha_1 w_1 + \alpha_2 w_2\Sic{20} + \cdots + \alpha_p w_p + \text{const.}
\]

The functions \(\omega\) that do not remain finite everywhere, and thus the integrals of the second and third kinds, can be expressed rationally in \(s\) and \(z\) by the same principles. We will not linger over this here, however, since the general rules of the preceding section need no further explanation and it is only the theory of \(\vartheta\)-functions that gives us occasion to consider particular forms of these integrals.

\begin{center}
10.
\end{center}

Apart from the \(r\) pairs of values \((\gamma, \delta)\), the function \(\varphi\) also becomes infinitely small of the first order for \(m(n - 2) + n(m - 2) - 2r\) or \(2(p - 1)\) pairs of values of \(s\) and \(z\) satisfying the equation \(F = 0\). Now if
\[
\varphi^{(1)} = \alpha_1{}^{(1)}\varphi_1 + \alpha_2{}^{(1)}\varphi_2 + \cdots + \alpha_p{}^{(1)}\varphi_p
\]
and
\[
\varphi^{(2)} = \alpha_1{}^{(2)}\varphi_1 + \alpha_2{}^{(2)}\varphi_2 + \cdots + \alpha_p{}^{(2)}\varphi_p
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0134}{VI}{118}\WHead{L}{118}{VI. Theory of Abelian functions.}}%
\Folio{R-0134}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0134}{118}}%
\noindent are any two functions \(\varphi\), we can choose the denominator in the expression \(\frac{\varphi^{(2)}}{\varphi^{(1)}}\) so that it becomes zero for \(p - 1\) arbitrarily given pairs of values satisfying the equation \(F = 0\), and then choose the numerator so that it likewise vanishes for \(p - 2\) of the remaining pairs of values for which \(\varphi^{(1)}\) becomes 0. It is then still a linear function of two arbitrary constants and hence a general expression for a function that becomes infinite of the first order at only \(p\) points of the surface \(T\). A function that becomes infinite at fewer than \(p\) points is a special case of this function; thus all functions that become infinite of the first order at fewer than \(p + 1\) points of the surface \(T\) can be represented in the form \(\frac{\varphi^{(2)}}{\varphi^{(1)}}\) or in the form \(\frac{dw^{(2)}}{dw^{(1)}}\), if \(w^{(1)}\) and \(w^{(2)}\) are two everywhere finite integrals of rational functions of \(s\) and \(z\).

\begin{center}
11.
\end{center}

By what precedes (p. 108), a function \(z_1\) of \(z\) branched like \(T\) that becomes infinite of the first order at \(n_1\) points of this surface is the root of an equation of the form
\[
G(\overset{n}{z_1},\ \overset{n_1}{z}) = 0
\]
and therefore takes each value at \(n_1\) points of the surface \(T\). If, then, we imagine each point of \(T\) mapped to a point of a plane geometrically representing the value of \(z_1\) at that point, the aggregate of these points forms a surface \(T_1\) spread everywhere \(n_1\)-fold over the \(z_1\)-plane and giving a mapping of the surface \(T\)---the two being, as is well known, similar to one another in their smallest parts. To every point of either surface there then corresponds \textit{one} point of the other. Thus, when we introduce \(z_1\) in place of \(z\) as the independently variable quantity, the functions \(\omega\), or the integrals of functions of \(z\) branched like \(T\), become functions that have \textit{one} definite value everywhere on the surface \(T_1\) and the same discontinuities as the functions \(\omega\) at the corresponding points of \(T\), and that consequently are integrals of functions of \(z_1\) branched like \(T_1\).

Let \(s_1\) denote any other function of \(z\) branched like \(T\) that becomes infinite of the first order at \(m_1\) points of \(T\), and thus also of \(T_1\). Then (§ 5) \(s_1\) and \(z_1\) satisfy an equation of the form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0135}{VI}{119}\WHead{R}{119}{VI. Theory of Abelian functions.}}%
\Folio{R-0135}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0135}{119}}%
\[
F_1(\overset{n_1}{s_1},\ \overset{m_1}{z_1}) = 0,
\]
where \(F_1\) is a power of an irreducible polynomial in \(s_1\) and \(z_1\); if it is the first power, all functions of \(z_1\) branched like \(T_1\), and hence all rational functions of \(s\) and \(z\), can be expressed rationally in \(s_1\) and \(z_1\) (§ 8).

Thus the equation \(F(\overset{n}{s},\ \overset{m}{z}) = 0\) can be transformed by a rational substitution into \(F_1\Sic{21}(\overset{n_1}{s_1},\ \overset{m_1}{z_1}) = 0\), and the latter into the former.

The domains of quantities \((s, z)\) and \((s_1, z_1)\) have the same order of connectivity, since to each point of one there corresponds \textit{one} point of the other. If, then, \(r_1\) denotes the number of cases in which \(s_1\) and \(z_1\) each take the same value at two distinct points of the domain of quantities \((s_1, z_1)\), and consequently \(F_1\), \(\frac{\partial F_1}{\partial s_1}\) and \(\frac{\partial F_1}{\partial z_1}\) are simultaneously equal to 0 and
\[
\frac{\partial^2 F_1}{\partial s_1{}^2}\,\frac{\partial^2 F_1}{\partial z_1{}^2} - \left(\frac{\partial^2 F_1}{\partial s_1\,\partial z_1}\right)^2
\]
is not zero, then we must have
\[
(n_1 - 1)(m_1 - 1) - r_1 = p = (n - 1)(m - 1) - r.
\]

\begin{center}
12.
\end{center}

Let us now count as belonging to one \textit{class} \textit{all irreducible algebraic equations between two variable quantities that can be transformed into one another by rational substitutions}, so that \(F(s, z) = 0\) and \(F_1(s_1, z_1) = 0\) belong to the same class if rational functions of \(s_1\) and \(z_1\) can be substituted for \(s\) and \(z\) in such a way that \(F(s, z) = 0\) goes over into \(F_1(s_1, z_1) = 0\) and at the same time \(s_1\) and \(z_1\) are rational functions of \(s\) and \(z\).

The rational functions of \(s\) and \(z\), viewed as functions of any one of them \(\zeta\), form a system of algebraic functions branched alike. In this way each equation obviously leads to a class of systems of algebraic functions branched alike that can be transformed into one another by introducing a function of the system as the independently variable quantity. Thus all equations of one class lead to the same class of systems of algebraic functions, and conversely (§ 11) each class of such systems leads to one class of equations.

If the domain of quantities \((s, z)\) is \((2p + 1)\)-ply connected and%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0136}{VI}{120}\WHead{L}{120}{VI. Theory of Abelian functions.}}%
\Folio{R-0136}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0136}{120}}%
the function \(\zeta\) becomes infinite of the first order at \(\mu\) points of it, then the number of branch values of the functions of \(\zeta\) branched alike that are formed by the other rational functions of \(s\) and \(z\) is \(2(\mu+p-1)\), and the number of arbitrary constants in the function \(\zeta\) is \(2\mu-p+1\) (§ 5). These constants can be chosen so that \(2\mu-p+1\) branch values take given values, if those branch values are mutually independent functions of the constants, and this can be done in only finitely many ways, since the equations of condition are algebraic. In each class of systems of \((2p+1)\)-ply connected functions branched alike there are therefore finitely many systems of \(\mu\)-valued functions in which \(2\mu-p+1\) branch values take given values. If, on the other hand, the \(2(\mu+p-1)\) branch points of a \((2p+1)\)-ply connected surface covering the \(\zeta\)-plane everywhere \(\mu\)-fold are given arbitrarily, there is always (§§ 3--5) a system of algebraic functions of \(\zeta\) branched like this surface. Thus the \(3p-3\) remaining branch values in those systems of \(\mu\)-valued functions branched alike can take arbitrary values; and so a class of systems of \((2p+1)\)-ply connected functions branched alike, and its associated class of algebraic equations, depend on \(3p-3\) continuously variable quantities, which will be called the moduli of this class.

This determination of the number of moduli of a class of \((2p+1)\)-ply connected algebraic functions holds, however, only on the assumption that there are \(2\mu-p+1\) branch values that are mutually independent functions of the arbitrary constants in the function \(\zeta\). This assumption is met only when \(p>1\), and only then is the number of moduli \(=3p-3\); for \(p=1\), however, it is \(=1\). But studying them directly is difficult because of the way the arbitrary constants enter \(\zeta\). So, to determine the number of moduli, let us introduce into a system of \((2p+1)\)-ply connected functions branched alike, as the independently variable quantity, not one of these functions but an everywhere finite integral of such a function.

The values that the function \(w\) of \(z\) takes within the surface \(T'\) are represented geometrically by a surface, to be denoted by \(S\), that covers a finite part of the \(w\)-plane in one or more sheets and gives a mapping of the surface \(T'\) (the two being similar to one another in their smallest parts). Since \(w\) is greater on the positive side of the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0137}{VI}{121}\WHead{R}{121}{VI. Theory of Abelian functions.}}%
\Folio{R-0137}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0137}{121}}%
\(\nu\)th cross-cut by the constant \(k^{(\nu)}\) than on the negative side, the boundary of \(S\) consists of pairs of parallel curves that represent the same part of the system of cuts bounding \(T'\), and the displacement between corresponding points on the parallel parts of the boundary of \(S\) representing the \(\nu\)th cross-cut is expressed by the complex quantity \(k^{(\nu)}\). The number of simple branch points of the surface \(S\) is \(2p-2\), since \(dw\) becomes infinitely small of the second order at \(2p-2\) points of the surface \(T\). The rational functions of \(s\) and \(z\) are then functions of \(w\) that have at each point of \(S\) one definite value, varying continuously where they do not become infinite, and take the same value at corresponding points on parallel parts of the boundary. They therefore form a system of \(2p\)-fold periodic functions of \(w\) branched alike. Now it can be shown (in much the same way as in §§ 3--5) that, if the \(2p-2\) branch points and the \(2p\) displacements between parallel parts of the boundary of the surface \(S\) are assumed to be given arbitrarily, there is always a system of functions branched like this surface that take the same value at corresponding points on parallel parts of the boundary and are thus \(2p\)-fold periodic, and that, viewed as functions of one of their number, form a system of \((2p+1)\)-ply connected algebraic functions branched alike and hence lead to a class of \((2p+1)\)-ply connected algebraic functions. Indeed, by \textls{Dirichlet's} principle, a function of \(w\) on the surface \(S\) is determined up to an additive constant by the conditions that in the interior of \(S\) it have arbitrarily given discontinuities of the same form as those of \(\omega\) in \(T'\), and that its values at corresponding points on parallel parts of the boundary differ by constants whose real parts are given. From this we conclude, much as in § 5, that there can be functions that become discontinuous only at isolated points of \(S\) and take the same value at corresponding points on parallel parts of the boundary. If such a function \(z\) becomes infinite of the first order at \(n\) points of \(S\) and is not otherwise discontinuous, then it takes every complex value at \(n\) points of \(S\); for if \(a\) is an arbitrary constant, then the integral \(\int d\log(z-a)\), extended around \(S\), is \(=0\), since the integrations along parallel parts of the boundary cancel one another, and so \(z-a\) becomes infinitely small of the first order in \(S\) as often as it becomes infinite of the first order. The values that \(z\) takes are therefore represented by a surface spread everywhere \(n\)-fold over the \(z\)-plane, and the other functions of \(w\), likewise%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0138}{VI}{122}\WHead{L}{122}{VI. Theory of Abelian functions.}}%
\Folio{R-0138}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0138}{122}}%
branched and periodic, therefore form a system of \((2p+1)\)-ply connected algebraic functions of \(z\) branched like this surface, as was to be shown.

Now for any given class of \((2p+1)\)-ply connected algebraic functions, in
\[
w=\alpha_1w_1+\alpha_2w_2+\Wcdots{3}+\alpha_pw_p+c,
\]
which we are to introduce as the independently variable quantity, we can choose the quantities \(\alpha\) so that \(p\) of the \(2p\) moduli of periodicity take given values, and, if \(p>1\), choose \(c\) so that one of the \(2p-2\) branch values of the periodic functions of \(w\) takes a given value. This completely determines \(w\), and so it also determines the \(3p-3\) remaining quantities on which the branching and periodicity of those functions of \(w\) depend; and since to any values of these \(3p-3\) quantities there corresponds a class of \((2p+1)\)-ply connected algebraic functions, such a class depends on \(3p-3\) independently variable quantities.

If \(p=1\), there is no branch point, and in
\[
w=\alpha_1w_1+c
\]
the quantity \(\alpha_1\) can be chosen so that \textit{one} modulus of periodicity takes a given value, which fixes the other modulus of periodicity. Thus the number of moduli of a class is then \(=1\).

\begin{center}
13.
\end{center}

By the principles of transformation developed above (in § 11), to transform an arbitrarily given equation \(F(s,z)=0\) by a rational substitution into an equation of the same class
\[
F_1(\overset{n_1}{s_1},\overset{m_1}{z_1})=0
\]
of as low a degree as possible, we must first choose for \(z_1\) a rational expression in \(s\) and \(z\), \(r(s,z)\), so that \(n_1\) is as small as possible, and then set \(s_1\) equal to another rational expression \(r'(s,z)\) so that \(m_1\) is as small as possible and, at the same time, the values of \(s_1\) belonging to an arbitrary value of \(z_1\) do not fall into groups of mutually equal values, so that \(F_1(\overset{n_1}{s_1},\overset{m_1}{z_1})\) cannot be a higher power of an irreducible function.

If the domain of quantities \((s,z)\) is \((2p+1)\)-ply connected, then the least value \(n_1\) can take, generally speaking, is%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0139}{VI}{123}\WHead{R}{123}{VI. Theory of Abelian functions.}}%
\Folio{R-0139}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0139}{123}}%
\(\geqq\frac{p}{2}+1\) (§ 5), and the number of cases in which \(s_1\) and \(z_1\) each take the same value at two distinct points of the domain of quantities is
\[
=(n_1-1)(m_1-1)-p.
\]

Thus in a class of algebraic equations between two variable quantities, if their moduli satisfy no special equations of condition, the equations of lowest degree have the following form:
\[
\begin{array}{@{}l@{\qquad}l@{\ \ }l@{\quad}l@{\quad}l@{}}
 & \text{for} & p=1, & F(\overset{2}{s},\overset{2}{z})=0, & r=0\\[1ex]
 & & p=2, & F(\overset{2}{s},\overset{3}{z})=0, & r=0\\[1ex]
 & & p=2\mu-3, & F(\overset{\mu}{s},\overset{\mu}{z})=0, & r=(\mu-2)^2\\[-.6ex]
p>2 & & & & \\[-.6ex]
 & & p=2\mu-2, & F(\overset{\mu}{s},\overset{\mu}{z})=0, & r=(\mu-1)(\mu-3).
\end{array}
\]

Of the coefficients of the powers of \(s\) and \(z\) in the polynomials \(F\), \(r\) must be chosen as homogeneous linear functions of the others so that \(\dfrac{\partial F}{\partial s}\) and \(\dfrac{\partial F}{\partial z}\) vanish simultaneously at \(r\) pairs of values satisfying the equation \(F=0\). The rational functions of \(s\) and \(z\), viewed as functions of one of them, then represent all systems of \((2p+1)\)-ply connected algebraic functions.

\begin{center}
14.
\end{center}

Following \textls{Jacobi} (Journ. f. Math. vol. 9, no. 32, § 8\WMark{*)}\PrintNote{R-0139-1}{123}{\WMark{*)}\, Jacobi’s gesammelte Werke vol. II, p. 15.\hfill W.}), I now use \textls{Abel's} addition theorem to integrate a system of differential equations; I will confine myself here to what is needed later in this paper.

If, in an everywhere finite integral \(w\) of a rational function of \(s\) and \(z\), we introduce as the independently variable quantity a rational function of \(s\) and \(z\), \(\zeta\), that becomes infinite of the first order for \(m\) pairs of values of \(s\) and \(z\), then \(\dfrac{dw}{d\zeta}\Sic{22}\) is an \(m\)-valued function of \(\zeta\). If we denote the \(m\) values of \(w\) for the same \(\zeta\) by \(w^{(1)}\), \(w^{(2)}\), \Wdots{3}, \(w^{(m)}\), then
\[
\frac{dw^{(1)}}{d\zeta}+\frac{dw^{(2)}}{d\zeta}+\Wcdots{3}+\frac{dw^{(m)}}{d\zeta}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0140}{VI}{124}\WHead{L}{124}{VI. Theory of Abelian functions.}}%
\Folio{R-0140}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0140}{124}}%
\noindent is a single-valued function of \(\zeta\) whose integral remains finite everywhere, and consequently \(\int d\,(w^{(1)} + w^{(2)} + \Wcdots{3} + w^{(m)})\) is also everywhere single-valued and finite, and hence constant. Similarly, if \(\omega^{(1)}, \omega^{(2)}, \Wdots{3}, \omega^{(m)}\) denote the values of any integral \(\omega\) of a rational function of \(s\) and \(z\) corresponding to the same \(\zeta\), we can find \(\int d(\omega^{(1)} + \omega^{(2)} + \Wcdots{3} + \omega^{(m)})\) from the discontinuities of \(\omega\) up to an additive constant, as the sum of a rational function and logarithms of rational functions of \(\zeta\) with constant coefficients.

With this theorem, as will now be shown, we can integrate in general, or completely (complete), the following \(p\) simultaneous differential equations between the \(p + 1\) pairs of values of \(s\) and \(z\) that satisfy the equation \(F(s, z) = 0\), \((s_1, z_1), (s_2, z_2), \Wdots{3}, (s_{p+1}, z_{p+1})\):
\[
\frac{\varphi_\pi(s_1, z_1)\,dz_1}{\dfrac{\partial F(s_1, z_1)}{\partial s_1}} + \frac{\varphi_\pi(s_2, z_2)\,dz_2}{\dfrac{\partial F(s_2, z_2)}{\partial s_2}} + \Wcdots{3} + \frac{\varphi_\pi(s_{p+1}, z_{p+1})\,dz_{p+1}}{\dfrac{\partial F(s_{p+1}, z_{p+1})}{\partial s_{p+1}}} = 0
\]
for \(\pi = 1, 2, \Wdots{3}, p\).

These differential equations completely determine \(p\) of the pairs of quantities \((s_\mu, z_\mu)\) as functions of the one that remains, if for an arbitrary value of the latter the values of the others are given. Thus, if we choose these \(p + 1\) pairs of quantities as functions of \textit{one} variable quantity \(\zeta\) so that for the same value 0 of this quantity they take \textit{arbitrarily} given initial values \((s_1^0, z_1^0), (s_2^0, z_2^0), \Wdots{3}, (s_{p+1}^0, z_{p+1}^0)\) and satisfy the differential equations, we will have integrated the differential equations in full generality. Now the quantity \(\frac{1}{\zeta}\) can always be chosen as a single-valued and consequently rational function of \((s, z)\) that becomes infinite only at all or some of the \(p + 1\) pairs of values \((s_\mu^0, z_\mu^0)\), and at these only of the first order, since in the expression
\[
\sum_{\mu=1}^{\mu=p+1} \beta_\mu t(s_\mu^0, z_\mu^0) + \sum_{\mu=1}^{\mu=p} \alpha_\mu w_\mu + \text{const.}
\]
the ratios of the quantities \(\alpha\) and \(\beta\) can always be chosen so that all the moduli of periodicity become 0. Then, if in no case do we have \(\beta = 0\), the differential equations to be solved are satisfied by the \(p + 1\) branches of the \((p + 1)\)-valued functions \(s\) and \(z\) of \(\zeta\) branched alike, \((s_1, z_1), (s_2, z_2), \Wdots{3}, (s_{p+1}, z_{p+1})\), that for \(\zeta = 0\) take the values \((s_1^0, z_1^0), (s_2^0, z_2^0), \Wdots{3}, (s_{p+1}^0, z_{p+1}^0)\). If, however,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0141}{VI}{125}\WHead{R}{125}{VI. Theory of Abelian functions.}}%
\Folio{R-0141}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0141}{125}}%
some of the quantities \(\beta\), say the last \(p + 1 - m\), become equal to 0, the differential equations to be solved are satisfied by the \(m\) branches of the \(m\)-valued functions \(s\) and \(z\) of \(\zeta\), \((s_1, z_1), (s_2, z_2), \Wdots{3}, (s_m, z_m)\), which for \(\zeta = 0\) become equal to \((s_1^0, z_1^0), (s_2^0, z_2^0), \Wdots{3}, (s_m^0, z_m^0)\), and by constant values of the quantities \(s_{m+1}, z_{m+1}; \Wdots{3}; s_{p+1}, z_{p+1}\), equal, accordingly, to their initial values \(s_{m+1}^0, \Wdots{3}, z_{p+1}^0\). In the latter case, of the \(p\) homogeneous linear equations
\[
\sum_{\mu=1}^{\mu=m} \frac{\varphi_\pi(s_\mu, z_\mu)\,dz_\mu}{\dfrac{\partial F(s_\mu, z_\mu)}{\partial s_\mu}} = 0
\]
for \(\pi = 1, 2, \Wdots{3}, p\) among the quantities \(\dfrac{dz_\mu}{\dfrac{\partial F(s_\mu, z_\mu)}{\partial s_\mu}}\), \(p + 1 - m\) follow from the others; this yields \(p + 1 - m\) equations of condition that must hold, for this case to occur, among the functions \((s_1, z_1), \Wdots{3}, (s_m, z_m)\) and thus also among their initial values \((s_1^0, z_1^0), \Wdots{3}, (s_m^0, z_m^0)\), of which, therefore, as we found above (§ 5), only \(2m - p - 1\) can be given arbitrarily.

\begin{center}
15.
\end{center}

Let
\[
\int \frac{\varphi_\pi(s, z)\,dz}{\dfrac{\partial F(s, z)}{\partial s}} + \text{const.},
\]
integrated through the interior of \(T'\), be equal to \(w_\pi\), and let the modulus of periodicity of \(w_\pi\) for the \(\nu\)th cross-cut be \(k_\pi^{(\nu)}\), so that the functions \(w_1, w_2, \Wdots{3}, w_p\) of the pair of quantities \((s, z)\) change simultaneously by \(k_1^{(\nu)}, k_2^{(\nu)}, \Wdots{3}, k_p^{(\nu)}\) when the point \((s, z)\) passes from the negative to the positive side of the \(\nu\)th cross-cut. For brevity, let a system of \(p\) quantities \((b_1, b_2, \Wdots{3}, b_p)\) be called \textit{congruent modulo 2\(p\) systems of associated moduli} to another \((a_1, a_2, \Wdots{3}, a_p)\) if we can get it from the latter by changing all the quantities simultaneously by associated moduli. If the modulus of the \(\pi\)th quantity in the \(\nu\)th system is \(= k_\pi^{(\nu)}\), we therefore write
\[
(b_1, b_2, \Wdots{3}, b_p) \equiv (a_1, a_2, \Wdots{3}, a_p),
\]
if
\[
b_\pi = a_\pi + \sum_{\nu=1}^{\nu=2p} m_\nu k_\pi^{(\nu)}
\]
for \(\pi = 1, 2, \Wdots{3}, p\) and \(m_1, m_2, \Wdots{3}, m_{2p}\) are integers.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0142}{VI}{126}\WHead{L}{126}{VI. Theory of Abelian functions.}}%
\Folio{R-0142}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0142}{126}}%
Since \(p\) arbitrary quantities \(a_1, a_2, \Wdots{3}, a_p\) can always be written, and can be written in only one way, in the form \(a_\pi = \Wsum\limits_{\nu=1}^{\nu=2p} \xi_\nu k_\pi^{(\nu)}\) with the \(2p\) quantities \(\xi\) real, and since changing these quantities \(\xi\) by integers gives all congruent systems and only these, we get one and only one from each set of congruent systems by letting each quantity \(\xi\) in these expressions run continuously through all values from an arbitrary value to one greater by 1, with one of the two limiting values included.

With this understood, the differential equations above, or the \(p\) equations
\[
\sum_{\mu=1}^{\mu=p+1} dw_\pi^{(\mu)} = 0\ \text{ for }\ \pi = 1, 2, \Wdots{3}, p,
\]
give, on integration,
\[
(\Wsum w_1^{(\mu)}, \Wsum w_2^{(\mu)}, \Wdots{3}, \Wsum w_p^{(\mu)}) \equiv (c_1, c_2, \Wdots{3}, c_p),
\]
where \(c_1, c_2, \Wdots{3}, c_p\) are constant quantities that depend on the values \((s^0, z^0)\).

\begin{center}
16.
\end{center}

If we express \(\zeta\) as the quotient of two polynomials in \(s\) and \(z\), \(\frac{\chi}{\psi}\), then the pairs of quantities \((s_1, z_1), \Wdots{3}, (s_m, z_m)\) are the common roots of the equations \(F = 0\) and \(\frac{\chi}{\psi} = \zeta\). Since the polynomial
\[
\chi - \zeta\psi = f(s, z)
\]
also vanishes, whatever \(\zeta\) may be, for all pairs of values for which both \(\chi\) and \(\psi\) vanish, the pairs of quantities \((s_1, z_1), \Wdots{3}, (s_m, z_m)\) can also be defined as common roots of the equation \(F = 0\) and an equation \(f(s, z) = 0\) whose coefficients vary so that all the other common roots stay constant. If \(m < p + 1\), \(\zeta\) can be represented in the form \(\frac{\varphi^{(1)}}{\varphi^{(2)}}\) (§ 10), and \(f\) in the form
\[
\varphi^{(1)} - \zeta\varphi^{(2)} = \varphi^{(3)}.
\]
The most general values of the pairs of functions \((s_1, z_1), \Wdots{3}, (s_p, z_p)\) satisfying the \(p\) equations
\[
\sum_{\mu=1}^{\mu=p} dw_\pi^{(\mu)} = 0\ \text{ for }\ \pi = 1, 2, \Wdots{3}, p
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0143}{VI}{127}\WHead{R}{127}{VI. Theory of Abelian functions.}}%
\Folio{R-0143}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0143}{127}}%
\noindent are therefore given by \(p\) common roots of the equations \(F = 0\) and \(\varphi = 0\) that vary in such a way that the other common roots stay constant. From this the theorem needed later follows easily: the problem of determining \(p - 1\) of the \(2p - 2\) pairs of quantities \((s_1, z_1), \Wdots{3}, (s_{2p-2}, z_{2p-2})\) as functions of the remaining \(p - 1\) so that the \(p\) equations
\[
\sum_{\mu=1}^{\mu=2p-2} dw_\pi^{(\mu)} = 0\ \text{ for }\ \pi = 1, 2, \Wdots{3}, p
\]
are satisfied is solved in full generality if we take for these \(2p - 2\) pairs of quantities the common roots of the equations \(F = 0\) and \(\varphi = 0\) other than the \(r\) roots \(s = \gamma_\varrho\), \(z = \delta_\varrho\) (§ 6), or the \(2p - 2\) pairs of values for which \(dw\) becomes infinitely small of the second order; hence this problem admits only \textit{one} solution. Such pairs of quantities will be called \textit{linked by the equation \(\varphi = 0\)}. By the equations
\[
\sum_1^{2p-2} dw_\pi^{(\mu)} = 0\ \text{ the system }\ \Bigl(\sum_1^{2p-2} w_1^{(\mu)}, \ \sum_1^{2p-2} w_2^{(\mu)}, \Wdots{3}, \ \sum_1^{2p-2} w_p^{(\mu)}\Bigr),
\]
with the sum taken over such pairs of quantities, is congruent to a constant system of quantities \((c_1, c_2, \Wdots{3}, c_p)\), where \(c_\pi\) depends only on the additive constant in the function \(w_\pi\) or on the initial value of the integral that expresses it.

\begin{center}
\textbf{Second part.}
\end{center}

\begin{center}
17.
\end{center}

For the investigations that follow into integrals of algebraic, \((2p + 1)\)-ply connected functions, it is very useful to consider a \(p\)-fold infinite \(\vartheta\)-series, that is, a \(p\)-fold infinite series in which the logarithm of the general term is a polynomial of the second degree in the indices. In this function, for a term whose indices are \(m_1, m_2, \Wdots{3}, m_p\), let the coefficient of the square \(m_\mu^2\) be \(a_{\mu, \mu}\), that of twice the product \(m_\mu m_{\mu'}\) be \(a_{\mu, \mu'} = a_{\mu', \mu}\), that of twice the quantity \(m_\mu\) be \(v_\mu\), and the constant term \(= 0\). Let the sum of the series, extended over all positive or negative integer values of the quantities \(m\), be taken as a function of the \(p\) quantities \(v\) and denoted by \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\), so that%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0144}{VI}{128}\WHead{L}{128}{VI. Theory of Abelian functions.}}%
\Folio{R-0144}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0144}{128}}%
\[
\vartheta(v_1, v_2, \Wdots{3}, v_p) = \left(\sum_{-\infty}^{\infty}\right)^{p} e^{\left(\Wsum\limits_{1}^{p}\right)^{2} a_{\mu,\mu'} m_\mu m_{\mu'} + 2 \Wsum\limits_{1}^{p} v_\mu m_\mu} ,
\tag*{(1.)}
\]

\noindent where the sums in the exponent run over \(\mu\) and \(\mu'\) and the outer sums over \(m_1, m_2, \Wdots{3}, m_p\). For this series to converge, the real part of \(\left(\Wsum\limits_{1}^{p}\right)^{2} a_{\mu,\mu'} m_\mu m_{\mu'}\) must be essentially negative or, when written as a sum of positive or negative squares of independent real linear functions of the quantities \(m\), must consist of \(p\) negative squares.

The function \(\vartheta\) has the property that there are systems of simultaneous changes of the \(p\) quantities \(v\) under which \(\log\vartheta\) changes only by a linear function of the quantities \(v\), and indeed \(2p\) independent systems (that is, none of them follows from the others). For, omitting the quantities \(v\) that remain unchanged from the notation for the function \(\vartheta\), we have for \(\mu = 1, 2, \Wdots{3}, p\)
\[
\vartheta = \vartheta(v_\mu + \pi i) \quad\text{and}
\tag*{(2.)}
\]

\[
\vartheta = e^{2 v_\mu + a_{\mu,\mu}} \vartheta(v_1 + a_{1,\mu}, v_2 + a_{2,\mu}, \Wdots{3}, v_p + a_{p,\mu}),
\tag*{(3.)}
\]

\noindent as is clear at once if in the series for \(\vartheta\) we replace the index \(m_\mu\) by \(m_\mu + 1\): the series retains its value as it goes over into the expression on the right.

These relations, together with the property of remaining finite everywhere, determine the function \(\vartheta\) up to a constant factor. For by this last property and relations (2.), it is a single-valued function of \(e^{2 v_1}, e^{2 v_2}, \Wdots{3}, e^{2 v_p}\Sic{23}\), finite for finite \(v\), and can therefore be expanded in a \(p\)-fold infinite series of the form
\[
\left(\sum_{-\infty}^{\infty}\right)^{p} A_{m_1, m_2, \Wdots{3}, m_p}\, e^{2 \Wsum\limits_{1}^{p} v_\mu m_\mu}
\]

\noindent with the constant coefficients \(A\). But relations (3.) give
\[
A_{m_1, \Wdots{3}, m_\nu + 1, \Wdots{3}, m_p} = A_{m_1, \Wdots{3}, m_\nu, \Wdots{3}, m_p}\, e^{2 \Wsum\limits_{1}^{p} a_{\mu,\nu} m_\mu + a_{\nu,\nu}},
\]

\noindent hence
\[
A_{m_1, \Wdots{3}, m_p} = \text{const.}\, e^{\left(\Wsum\limits_{1}^{p}\right)^{2} a_{\mu,\mu'} m_\mu m_{\mu'}} , \quad\text{as was to be proved.}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0145}{VI}{129}\WHead{R}{129}{VI. Theory of Abelian functions.}\WSig{\textsc{Riemann}'s collected mathematical works.}{9}}%
\Folio{R-0145}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0145}{129}}%
We can therefore use these properties of the function to define it. The systems of simultaneous changes of the quantities \(v\) under which \(\log\vartheta\) changes only by a linear function of them will be called \textit{systems of associated moduli of periodicity of the independently variable quantities} in this \(\vartheta\)-function.

\begin{center}
18.
\end{center}

I now substitute for the \(p\) quantities \(v_1, v_2, \Wdots{3}, v_p\) the \(p\) always finite integrals \(u_1, u_2, \Wdots{3}, u_p\) of rational functions of a variable quantity \(z\) and of a \((2p + 1)\)-ply connected algebraic function \(s\) of this quantity, and for the associated moduli of periodicity of the quantities \(v\) the associated moduli of periodicity of these integrals (that is, those at the same cross-cut), so that \(\log\vartheta\) becomes a function of \textit{one} variable \(z\) that, when \(s\) and \(z\) return to their former values after an arbitrary continuous variation of \(z\), changes by linear functions of the quantities \(u\).

First we are to show that such a substitution is possible for every \((2p + 1)\)-ply connected function \(s\). To this end the surface \(T\) must be cut by \(2p\) cuts that close on themselves, \(a_1, a_2, \Wdots{3}, a_p, b_1, b_2, \Wdots{3}, b_p\), so that the following conditions hold. If \(u_1, u_2, \Wdots{3}, u_p\) are chosen so that the modulus of periodicity of \(u_\mu\) at the cut \(a_\mu\) is \(\pi i\) and at the other cuts \(a\) is 0, and if we denote the modulus of periodicity of \(u_\mu\) at the cut \(b_\nu\) by \(a_{\mu,\nu}\), then \(a_{\mu,\nu} = a_{\nu,\mu}\) must hold, and the real part of \(\Wsum\limits_{\mu,\mu'} a_{\mu,\mu'} m_\mu m_{\mu'}\) must be negative for all real (integer) values of the \(p\) quantities \(m\).

\begin{center}
19.
\end{center}

Rather than cutting the surface \(T\) as before, using only cross-cuts that close on themselves, let us proceed as follows. First make a cut \(a_1\) that closes on itself and does not separate the surface, and then make a cross-cut \(b_1\) from the positive side of \(a_1\) back to the starting point on the negative side, after which the boundary will consist of \textit{one} piece. Consequently a third cross-cut that does not separate the surface can be drawn (if the surface is not yet simply connected) from an arbitrary point of this boundary to an arbitrary boundary point, and thus also to a point previously reached by this cross-cut%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0146}{VI}{130}\WHead{L}{130}{VI. Theory of Abelian functions.}}%
\Folio{R-0146}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0146}{130}}%
. Let us do the latter, so that this cross-cut consists of a line \(a_2\) that closes on itself and of a part \(c_1\) that precedes this line and connects the earlier system of cuts to it. Draw the next cross-cut \(b_2\) from the positive side of \(a_2\) back to the starting point on the negative side, after which the boundary again consists of \textit{one} piece. Thus, if necessary, the cutting can continue, once again with two cuts \(a_3\) and \(b_3\) that begin and end at the same point and a line \(c_2\) that connects the system of lines \(a_2\) and \(b_2\) to them. If we continue in this way until the surface is simply connected, we get a network of cuts consisting of \(p\) pairs of two lines that begin and end at one and the same point, \(a_1\) and \(b_1\), \(a_2\) and \(b_2\), \Wdots{3}, \(a_p\) and \(b_p\), and of \(p - 1\) lines \(c_1, c_2, \Wdots{3}, c_{p-1}\) that connect each pair to the next. Let \(c_\nu\) run from a point of \(b_\nu\) to a point of \(a_{\nu+1}\). We think of the network of cuts as having been formed so that the \((2\nu - 1)\)th cross-cut consists of \(c_{\nu-1}\) and the line \(a_\nu\) drawn from the endpoint of \(c_{\nu-1}\) back to it, and the \(2\nu\)th is formed by the line \(b_\nu\) drawn from the \textit{positive} to the \textit{negative} side of \(a_\nu\). With this way of cutting, the boundary of the surface, after an even number of cuts, consists of \textit{one} piece, and after an odd number, of two pieces.

An everywhere finite integral \(w\) of a rational function of \(s\) and \(z\) then takes the same value on both sides of a line \(c\). For the entire boundary formed earlier consists of \textit{one} piece, and when we integrate along it from one side of the line \(c\) to the other, \(\int dw\) is taken twice over each element of the earlier cuts, in opposite directions. Such a function is therefore continuous everywhere in \(T\) except along the lines \(a\) and \(b\). Let the surface \(T\) cut along these lines be denoted by \(T''\).

\begin{center}
20.
\end{center}

Now let \(w_1, w_2, \Wdots{3}, w_p\) be independent functions of this sort, and let the modulus of periodicity of \(w_\mu\) at the cross-cut \(a_\nu\) be \(A_\mu^{(\nu)}\), and at the cross-cut \(b_\nu\), \(B_\mu^{(\nu)}\). Then the integral \(\int w_\mu dw_{\mu'}\), taken positively around the surface \(T''\), is \(= 0\), since the function under the integral sign is finite everywhere. In this integration each of the lines \(a\) and \(b\) is traversed twice, once in the positive direction and once in the negative, and%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0147}{VI}{131}\WHead{R}{131}{VI. Theory of Abelian functions.}\WSig{}{9*}}%
\Folio{R-0147}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0147}{131}}%
in the former integration, when the line serves as the boundary of the domain on its positive side, we must take for \(w_\mu\) the value on the positive side, or \(w_\mu{}^{+}\), and in the latter the value on the negative side, or \(w_\mu{}^{-}\). So this integral equals the sum of all the integrals \(\int(w_\mu{}^{+} - w_\mu{}^{-}) dw_{\mu'}\) along the lines \(a\) and \(b\). The lines \(b\) run from the positive to the negative side of the lines \(a\), and therefore the lines \(a\) from the negative to the positive side of the lines \(b\). The integral along the line \(a_\nu\) is therefore
\[
\int A_\mu^{(\nu)} dw_{\mu'} = A_\mu^{(\nu)} \int dw_{\mu'} = A_\mu^{(\nu)} B_{\mu'}^{(\nu)},
\]

\noindent and the integral along the line \(b_\nu\)
\[
= \int B_\mu^{(\nu)} dw_{\mu'} = - B_\mu^{(\nu)} A_{\mu'}^{(\nu)}.
\]

\noindent The integral \(\int w_\mu dw_{\mu'}\), taken positively around the surface \(T''\), is therefore
\[
= \sum_{\nu} (A_\mu^{(\nu)} B_{\mu'}^{(\nu)} - B_\mu^{(\nu)} A_{\mu'}^{(\nu)}),
\]

\noindent and this sum is consequently \(= 0\). This equation holds for any two of the functions \(w_1, w_2, \Wdots{3}, w_p\) and thus gives \(\frac{p(p - 1)}{1 \pdot 2}\) relations between their moduli of periodicity.

If we take the functions \(u\) for the functions \(w\), or choose them so that \(A_\mu^{(\nu)}\) is 0 for any \(\nu\) different from \(\mu\), and \(A_\nu^{(\nu)} = \pi i\), these relations become \(B_{\mu'}^{(\mu)} \pi i - B_\mu^{(\mu')} \pi i = 0\) or \(a_{\mu,\mu'} = a_{\mu',\mu}\).

\begin{center}
21.
\end{center}

It remains to show that the quantities \(a\) have the second property found necessary above.

Set \(w = \mu + \nu i\) and let the modulus of periodicity of this function at the cut \(a_\nu\) be \(A^{(\nu)} = \alpha_\nu + \gamma_\nu i\) and at the cut \(b_\nu\) be \(B^{(\nu)} = \beta_\nu + \delta_\nu i\). The integral
\[
\int \left( \left(\frac{\partial \mu}{\partial x}\right)^{2} + \left(\frac{\partial \mu}{\partial y}\right)^{2} \right) dT
\]

\noindent or
\[
\int \left( \frac{\partial \mu}{\partial x} \frac{\partial \nu}{\partial y} - \frac{\partial \mu}{\partial y} \frac{\partial \nu}{\partial x} \right) dT \WMark{*)},
\]
\PrintNote{R-0147-1}{131}{\WMark{*)}\, This integral gives the area of the surface that represents on the \(w\)-plane the aggregate of the values that \(w\) takes inside \(T''\).}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0148}{VI}{132}\WHead{L}{132}{VI. Theory of Abelian functions.}}%
\Folio{R-0148}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0148}{132}}%
taken over the surface \(T''\), is then equal to the boundary integral \(\int\mu\,d\nu\) taken positively around \(T''\), and hence to the sum of the integrals \(\int(\mu^{+}-\mu^{-})\,d\nu\) along the lines \(a\) and \(b\). The integral along the line \(a_\nu\) is \(=\alpha_\nu\int d\nu=\alpha_\nu\delta_\nu\), the integral along the line \(b_\nu\) is \(=\beta_\nu\int d\nu=-\beta_\nu\gamma_\nu\), and consequently
\[\int\left(\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right)dT=\sum_{\nu=1}^{\nu=p}(\alpha_\nu\delta_\nu-\beta_\nu\gamma_\nu).\]
This sum is therefore always positive.

This gives the property of the quantities \(a\) that we set out to prove if we take \(w\) to be \(u_1m_1+u_2m_2+\cdots+u_pm_p\). For then \(A^{(\nu)}=m_\nu\pi i\), \(B^{(\nu)}=\Wsum\limits_{\mu}a_{\mu,\nu}m_\mu\), and hence \(\alpha_\nu\) is always \(=0\) and
\[\int\left(\left(\frac{\partial\mu}{\partial x}\right)^{2}+\left(\frac{\partial\mu}{\partial y}\right)^{2}\right)dT=-\Wsum\beta_\nu\gamma_\nu=-\pi\Wsum m_\nu\beta_\nu,\]
or in other words the integral is equal to the real part of \(-\pi\Wsum\limits_{\mu,\nu}a_{\mu,\nu}m_\mu m_\nu\), which is therefore positive for all real values of the quantities \(m\).

\begin{center}
22.
\end{center}

Now if in the \(\vartheta\)-series (1) § 17 we substitute for \(a_{\mu,\mu'}\) the modulus of periodicity of the function \(u_\mu\) at the cut \(b_{\mu'}\), and, denoting by \(e_1\), \(e_2\), \ldots, \(e_p\) arbitrary constants, substitute \(u_\mu-e_\mu\) for \(v_\mu\), we get a function of \(z\) whose value is uniquely determined at each point of \(T\),
\[\vartheta(u_1-e_1,\ u_2-e_2,\ \ldots,\ u_p-e_p),\]
which is continuous and finite except along the lines \(b\), and on the positive side of the line \(b_\nu\) is \(\bigl(e^{-2(u_\nu-e_\nu)}\bigr)\) times as large as on the negative side, if we assign to the functions \(u\) on the lines \(b\) themselves the mean of their values on the two sides. At how many points of \(T'\), or for how many pairs of values of \(s\) and \(z\), this function becomes infinitely small of the first order can be found by considering the boundary integral \(\int d\log\vartheta\) taken positively around \(T'\); for this integral equals the number of these points multiplied by \(2\pi i\). On the other hand, this integral equals the sum of the integrals \(\int(d\log\vartheta^{+}-d\log\vartheta^{-})\) along all the lines of cut \(a\), \(b\) and \(c\). The integrals along the lines \(a\) and \(c\) are \(=0\), but the integral along \(b_\nu\) equals \(-2\int du_\nu=2\pi i\), and so the sum of them all is \(=p2\pi i\). Thus the function \(\vartheta\) becomes infinitely small of the first order at \(p\) points of the surface \(T'\), which we will denote by \(\eta_1, \eta_2, \ldots, \eta_p\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0149}{VI}{133}\WHead{R}{133}{VI. Theory of Abelian functions.}}%
\Folio{R-0149}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0149}{133}}%
On a positive circuit of the point \((s, z)\) around one of these points, \(\log\vartheta\) increases by \(2\pi i\); on a positive circuit around the pair of cuts \(a_\nu\) and \(b_\nu\), it increases by \(-2\pi i\). To determine the function \(\log\vartheta\) uniquely everywhere, then, draw a cut from each point \(\eta\) through the interior to one of the pairs of lines, from \(\eta_\nu\) the cut \(l_\nu\) to \(a_\nu\) and \(b_\nu\), more precisely to their common starting and ending point, and take the function to be continuous everywhere in the resulting surface \(T^{*}\). It is then greater on the positive side of the lines \(l\) by \(-2\pi i\), on the positive side of the line \(a_\nu\) by \(g_\nu 2\pi i\), and on the positive side of the line \(b_\nu\) by \(-2(u_\nu-e_\nu)-h_\nu 2\pi i\), than on the negative, where \(g_\nu\) and \(h_\nu\) denote integers.

The positions of the points \(\eta\) and the values of the numbers \(g\) and \(h\) depend on the quantities \(e\), and we can determine this dependence more closely as follows. The integral \(\int\log\vartheta\,du_\mu\), taken positively around \(T^{*}\), is \(=0\), since the function \(\log\vartheta\) remains continuous in \(T^{*}\). But this integral is also equal to the sum of the integrals \(\int(\log\vartheta^{+}-\log\vartheta^{-})\,du_\mu\) along all the cuts \(l\), \(a\), \(b\), and \(c\); if we denote the value of \(u_\mu\) at the point \(\eta_\nu\) by \(\alpha_\mu^{(\nu)}\), we find
\[=2\pi i\left(\sum_{\nu}\alpha_\mu^{(\nu)}+h_\mu\pi i+\sum_{\nu}g_\nu a_{\nu,\mu}-e_\mu+k_\mu\right),\]
where \(k_\mu\) is independent of the quantities \(e\), \(g\), \(h\) and of the positions of the points \(\eta\). This expression is therefore \(=0\).

The quantity \(k_\mu\) depends on the choice of the function \(u_\mu\), which is determined only up to an additive constant by the condition that it have modulus of periodicity \(\pi i\) at the cut \(a_\mu\) and modulus of periodicity \(0\) at the other cuts \(a\). If we increase the function \(u_\mu\) by the constant \(c_\mu\) and at the same time increase \(e_\mu\) by \(c_\mu\), the function \(\vartheta\), and hence the points \(\eta\) and the quantities \(g\), \(h\), remain unchanged, but the value of \(u_\mu\) at the point \(\eta_\nu\) becomes \(\alpha_\mu^{(\nu)}+c_\mu\). Thus \(k_\mu\) becomes \(k_\mu-(p-1)c_\mu\), and vanishes if we take \(c_\mu=\dfrac{k_\mu}{p-1}\).

We can therefore choose the additive constants in the functions \(u\), or the initial values in the integrals expressing them, as we shall do in what follows, so that substituting \(u_\mu-\Wsum\alpha_\mu^{(\nu)}\) for \(v_\mu\) in \(\log\vartheta(v_1, \ldots, v_p)\) gives a function that becomes logarithmically infinite at the points \(\eta\) and, when continued continuously through \(T^{*}\), is greater on the positive side of the lines \(l\) by \(-2\pi i\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0150}{VI}{134}\WHead{L}{134}{VI. Theory of Abelian functions.}}%
\Folio{R-0150}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0150}{134}}%
on the positive side of the lines \(a\) by \(0\), and on the positive side of the line \(b_\nu\) by \(-2(u_\nu-\Wsum\limits_{1}^{p}\alpha_\nu^{(\mu)})\), than on the negative. Later we will have easier ways to determine these initial values than by using the integral expression above for \(k_\mu\).

\begin{center}
23.
\end{center}

If we set \((u_1, u_2, \ldots, u_p)\equiv(\alpha_1^{(p)}, \alpha_2^{(p)}, \ldots, \alpha_p^{(p)})\) modulo the \(2p\) systems of moduli of the functions \(u\) (§ 15), so that
\[(v_1, v_2, \ldots, v_p)\equiv\left(-\sum_{1}^{p-1}\alpha_1^{(\nu)}, -\sum_{1}^{p-1}\alpha_2^{(\nu)}, \ldots, -\sum_{1}^{p-1}\alpha_p^{(\nu)}\right),\]
then \(\vartheta=0\). Conversely, if \(\vartheta=0\) for \(v_\mu=r_\mu\), then \((r_1, r_2, \ldots, r_p)\) is congruent to a system of quantities of the form
\[\left(-\sum_{1}^{p-1}\alpha_1^{(\nu)}, -\sum_{1}^{p-1}\alpha_2^{(\nu)}, \ldots, -\sum_{1}^{p-1}\alpha_p^{(\nu)}\right).\]
For if we set \(v_\mu=u_\mu-\alpha_\mu^{(p)}+r_\mu\), choosing \(\eta_p\) arbitrarily, the function \(\vartheta\) becomes infinitely small of the first order not only at \(\eta_p\) but also at \(p-1\) other points, and if we denote these by \(\eta_1, \eta_2, \ldots, \eta_{p-1}\), then
\[\left(-\sum_{1}^{p-1}\alpha_1^{(\nu)}, -\sum_{1}^{p-1}\alpha_2^{(\nu)}, \ldots, -\sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\equiv(r_1, r_2, \ldots, r_p).\ \WMark{*)}.\]
\PrintNote{R-0150-1}{134}{\WMark{*)}\, On this, cf. paper XI.\hfill W.}

The function \(\vartheta\) remains unchanged if the signs of all the quantities \(v\) are reversed; for if in the series for \(\vartheta(v_1, v_2, \ldots, v_p)\) we reverse the signs of all the indices \(m\), which leaves the value of the series unchanged since \(-m_\nu\) runs through the same values as \(m_\nu\), then \(\vartheta(v_1, v_2, \ldots, v_p)\) goes over into \(\vartheta(-v_1, -v_2, \ldots, -v_p)\).

Now if we choose the points \(\eta_1, \eta_2, \ldots, \eta_{p-1}\) arbitrarily, then \(\vartheta(-\Wsum\limits_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, -\Wsum\limits_{1}^{p-1}\alpha_p^{(\nu)})=0\), and hence, since the function \(\vartheta\) is even as just noted, also \(\vartheta(\Wsum\limits_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, \Wsum\limits_{1}^{p-1}\alpha_p^{(\nu)})=0\). We can therefore choose the \(p-1\) points \(\eta_p, \eta_{p+1}\Sic{24}, \ldots, \eta_{2p-2}\) so that
\[\left(\sum_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, \sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\equiv\left(-\sum_{p}^{2p-2}\alpha_1^{(\nu)}, \ldots, -\sum_{p}^{2p-2}\alpha_p^{(\nu)}\right)\]
and consequently%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0151}{VI}{135}\WHead{R}{135}{VI. Theory of Abelian functions.}}%
\Folio{R-0151}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0151}{135}}%
\[\left(\sum_{1}^{2p-2}\alpha_1^{(\nu)}, \ldots, \sum_{1}^{2p-2}\alpha_p^{(\nu)}\right)\equiv(0, \Wdots{6}, 0).\]
The positions of the last \(p-1\) points then depend on those of the first \(p-1\) in such a way that for any continuous change in the latter, \(\Wsum\limits_{1}^{2p-2}d\alpha_\pi^{(\nu)}=0\) for \(\pi=1, 2, \ldots, p\). Consequently (§ 16) the points \(\eta\) are \(2p-2\) points at which some \(dw\) becomes infinitely small of the second order; or, if we denote the value of the pair of quantities \((s, z)\) at the point \(\eta_\nu\) by \((\sigma_\nu, \zeta_\nu)\), then \((\sigma_1, \zeta_1), \ldots, (\sigma_{2p-2}, \zeta_{2p-2})\) are pairs of values linked by the equation \(\varphi=0\) (§ 16).

\textit{Thus, with the initial values of the integrals \(u\) chosen here,}
\[\left(\sum_{1}^{2p-2}u_1^{(\nu)}, \ldots, \sum_{1}^{2p-2}u_p^{(\nu)}\right)\equiv(0, \ldots, 0),\]
\textit{if, leaving out the pairs of quantities} \((\gamma_\varrho, \delta_\varrho)\) (§ 6), \textit{we extend the sums over all the other common roots of the equation \(F=0\) and the equation \(c_1\varphi_1+c_2\varphi_2+\cdots+c_p\varphi_p=0\), with the constant quantities \(c\) arbitrary.}

If \(\varepsilon_1, \varepsilon_2, \ldots, \varepsilon_m\) are \(m\) points at which a rational function \(\xi\) of \(s\) and \(z\) that becomes infinite of the first order \(m\) times takes the same value, and \(u_\pi^{(\mu)}\), \(s_\mu\), \(z_\mu\) are the values of \(u_\pi\), \(s\), \(z\) at the point \(\varepsilon_\mu\), then (§ 15) \((\Wsum\limits_{1}^{m}u_1^{(\mu)}, \Wsum\limits_{1}^{m}u_2^{(\mu)}, \ldots, \Wsum\limits_{1}^{m}u_p^{(\mu)})\) is congruent to a constant system of quantities \((b_1, b_2, \ldots, b_p)\), that is, one independent of the value of the quantity \(\xi\), and for any position of one point \(\varepsilon\) the positions of the others can then be chosen so that
\[\left(\sum_{1}^{m}u_1^{(\mu)}, \ldots, \sum_{1}^{m}u_p^{(\mu)}\right)\equiv(b_1, \ldots, b_p).\]
We can therefore put, if \(m=p\), \((u_1-b_1, \ldots, u_p-b_p)\) and, if \(m<p\),
\[(u_1-\sum_{1}^{p-m}\alpha_1^{(\nu)}-b_1, \ldots, u_p-\sum_{1}^{p-m}\alpha_p^{(\nu)}-b_p)\]
in the form \((-\Wsum\limits_{1}^{p-1}\alpha_1^{(\nu)}, \ldots, -\Wsum\limits_{1}^{p-1}\alpha_p^{(\nu)})\) for any position of the point \((s, z)\) and of the \(p-m\) points \(\eta\), by letting one of the points \(\varepsilon\) coincide with \((s, z)\). Accordingly,
\[\vartheta(u_1-\sum_{1}^{p-m}\alpha_1^{(\nu)}-b_1, \ldots, u_p-\sum_{1}^{p-m}\alpha_p^{(\nu)}-b_p)\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0152}{VI}{136}\WHead{L}{136}{VI. Theory of Abelian functions.}}%
\Folio{R-0152}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0152}{136}}%
\noindent is equal to 0 for every value of the pair of quantities \((s, z)\) and of the \(p-m\) pairs of quantities \((\sigma_\nu, \zeta_\nu)\).

\begin{center}24.\end{center}

As a corollary of the investigation in § 22, an arbitrarily given system of quantities \((e_1, \Wdots{3}, e_p)\) is always congruent to one and only one system of quantities of the form \((\Wsum\limits_1^p\alpha_1^{(\nu)}, \Wdots{3}, \Wsum\limits_1^p\alpha_p^{(\nu)})\) if the function \(\vartheta(u_1-e_1, \Wdots{3}, u_p-e_p)\) does not vanish identically; for the points \(\eta\) must then be the \(p\) points at which this function becomes 0. But if \(\vartheta(u_1^{(p)}-e_1, \Wdots{3}, u_p^{(p)}-e_p)\) vanishes for every value of \((s_p, z_p)\), then we can set
\[(u_1^{(p)}-e_1, \Wdots{3}, u_p^{(p)}-e_p)\equiv\left(-\sum_1^{p-1}u_1^{(\nu)}, \Wdots{3}, -\sum_1^{p-1}u_p^{(\nu)}\right)\]
(§ 23), and thus for every value of the pair of quantities \((s_p, z_p)\) we can choose the pairs of quantities \((s_1, z_1), \Wdots{3}, (s_{p-1}, z_{p-1})\) so that
\[\left(\sum_1^p u_1^{(\nu)}, \Wdots{3}, \sum_1^p u_p^{(\nu)}\right)\equiv(e_1, \Wdots{3}, e_p),\]
and consequently, as \((s_p, z_p)\) varies continuously, \(\Wsum\limits_1^p du_\pi^{(\nu)}=0\) for \(\pi = 1, 2, \Wdots{3}, p\). The \(p\) pairs of quantities \((s_\nu, z_\nu)\) are therefore \(p\) roots, distinct from the pairs of quantities \((\gamma_\varrho, \delta_\varrho)\), of an equation \(\varphi=0\) whose coefficients vary so that the other \(p-2\) roots stay constant. If we denote the values of \(u_\pi\) for these \(p-2\) pairs of values of \(s\) and \(z\) by \(u_\pi^{(p+1)}, u_\pi^{(p+2)}, \Wdots{3}, u_\pi^{(2p-2)}\), then
\[\left(\sum_1^{2p-2}u_1^{(\nu)}, \Wdots{3}, \sum_1^{2p-2}u_p^{(\nu)}\right)\equiv(0, \Wdots{5}, 0)\]
and consequently
\[(e_1, \Wdots{3}, e_p)\equiv\left(-\sum_{p+1}^{2p-2}u_1^{(\nu)}, \Wdots{3}, -\sum_{p+1}^{2p-2}u_p^{(\nu)}\right).\]
Conversely, if this congruence holds, then
\[\vartheta(u_1^{(p)}-e_1, \Wdots{3}, u_p^{(p)}-e_p)=\vartheta\left(\sum_p^{2p-2}u_1^{(\nu)}, \Wdots{3}, \sum_p^{2p-2}u_p^{(\nu)}\right)=0.\]

\textit{An arbitrarily given system of quantities} \((e_1, \Wdots{3}, e_p)\) \textit{is therefore congruent to only one system of quantities of the form} \((\Wsum\limits_1^p\alpha_1^{(\nu)}, \Wdots{3}, \Wsum\limits_1^p\alpha_p^{(\nu)})\) \textit{if it is}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0153}{VI}{137}\WHead{R}{137}{VI. Theory of Abelian functions.}}%
\Folio{R-0153}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0153}{137}}%
\textit{\textls{not} congruent to a system of quantities of the form} \((-\Wsum\limits_1^{p-2}\alpha_1^{(\nu)}, \Wdots{3}, -\Wsum\limits_1^{p-2}\alpha_p^{(\nu)})\)\textit{, and to infinitely many if such a congruence does hold.}

Since \(\vartheta(u_1-\Wsum\limits_1^p\alpha_1^{(\mu)}, \Wdots{3}, u_p-\Wsum\limits_1^p\alpha_p^{(\mu)})=\vartheta(\Wsum\limits_1^p\alpha_1^{(\mu)}-u_1, \Wdots{3}, \Wsum\limits_1^p\alpha_p^{(\mu)}-u_p)\), \(\vartheta\) depends on each of the \(p\) pairs of quantities \((\sigma_\mu, \zeta_\mu)\) in much the same way as on \((s, z)\). This function of \((\sigma_\mu, \zeta_\mu)\) becomes \(=0\) at the pair of values \((s, z)\) and at the \(p-1\) points linked by the equation \(\varphi=0\) to the other \(p-1\) pairs of quantities \((\sigma, \zeta)\). For if we denote the value of \(u_\pi\) at these points by \(\beta_\pi^{(1)}, \beta_\pi^{(2)}, \Wdots{3}, \beta_\pi^{(p-1)}\), then
\[\left(\sum_1^p\alpha_1^{(\mu)}, \Wdots{3}, \sum_1^p\alpha_p^{(\mu)}\right)\equiv\left(\alpha_1^{(\mu)}-\sum_1^{p-1}\beta_1^{(\nu)}, \Wdots{3}, \alpha_p^{(\mu)}-\sum_1^{p-1}\beta_p^{(\nu)}\right),\]
and consequently \(\vartheta=0\) when \(\eta_\mu\) coincides with one of these points or with the point \((s, z)\).

\begin{center}25.\end{center}

The properties of the function \(\vartheta\) developed so far give the expression for \(\log\vartheta\) in terms of integrals of algebraic functions of \((s, z), (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\).

The quantity \(\log\vartheta(u_1^{(2)}-\Wsum\limits_1^p\alpha_1^{(\mu)}, \Wdots{3})-\log\vartheta(u_1^{(1)}-\Wsum\limits_1^p\alpha_1^{(\mu)}, \Wdots{3})\), viewed as a function of \((\sigma_\mu, \zeta_\mu)\), is a function of the position of the point \(\eta_\mu\) that becomes discontinuous at the point \(\varepsilon_1\) like \(-\log(\zeta_\mu-z_1)\) and at the point \(\varepsilon_2\) like \(\log(\zeta_\mu-z_2)\); it is greater on the positive side of a line to be drawn from \(\varepsilon_1\) to \(\varepsilon_2\) by \(2\pi i\), and on the positive side of the line \(b_\nu\) by \(2(u_\nu^{(1)}-u_\nu^{(2)})\), than on the negative side, but it remains continuous everywhere except along the lines \(b\) and the line connecting \(\varepsilon_1\) and \(\varepsilon_2\). Now if \(\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) denotes any function of \((\sigma_\mu, \zeta_\mu)\) that has the same discontinuities apart from the lines \(b\) and is likewise greater by a constant on one side of each such line than on the other, it differs from this function (§ 3) only by a quantity independent of \((\sigma_\mu, \zeta_\mu)\); consequently this function differs from \(\Wsum\limits_1^p\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) only by a quantity independent of all the quantities \((\sigma, \zeta)\) and thus dependent only on \((s_1, z_1)\) and \((s_2, z_2)\). The notation \(\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) gives the value, for \((s, z)=(\sigma_\mu, \zeta_\mu)\), of a function \(\varpi(\varepsilon_1, \varepsilon_2)\) of § 4 whose moduli of periodicity at the cuts \(a\) are 0. If we change this function by the constant \(c\), then \(\Wsum\limits_1^p\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\) changes by \(pc\); we can therefore, as we will%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0154}{VI}{138}\WHead{L}{138}{VI. Theory of Abelian functions.}}%
\Folio{R-0154}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0154}{138}}%
do in what follows, choose the additive constant in the function \(\varpi(\varepsilon_1, \varepsilon_2)\), or the initial value in the integral of the third kind representing it, so that \(\log\vartheta^{(2)}-\log\vartheta^{(1)}=\Wsum\limits_1^p\varpi^{(\mu)}(\varepsilon_1, \varepsilon_2)\). Since \(\vartheta\) depends on each of the pairs of quantities \((\sigma, \zeta)\) in much the same way as on \((s, z)\), the change in \(\log\vartheta\) when any one of the pairs of quantities \((s, z), (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) undergoes a finite change while the others remain constant can be expressed as a sum of functions \(\varpi\). Obviously, then, by changing the individual pairs of quantities \((s, z), (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) one after the other, we can express \(\log\vartheta\) by a sum of functions \(\varpi\) and
\[\log\vartheta(0, 0, \Wdots{3}, 0)\]
or the value of \(\log\vartheta\) for any other system of values. Determining \(\log\vartheta(0, 0, \Wdots{3}, 0)\) as a function of the \(3p-3\) moduli of the system of rational functions of \(s\) and \(z\) (§ 12) calls for considerations like those that \textls{Jacobi} used in his work on elliptic functions to determine \(\varTheta(0)\). We can do this by using the equations
\[4\,\frac{\partial\vartheta}{\partial a_{\mu,\mu}}=\frac{\partial^2\vartheta}{\partial v_\mu^2}\ \text{ and }\ 2\,\frac{\partial\vartheta}{\partial a_{\mu,\mu'}}=\frac{\partial^2\vartheta}{\partial v_\mu\,\partial v_{\mu'}},\]
when \(\mu\) is different from \(\mu'\), to express the derivatives of \(\log\vartheta\) with respect to the quantities \(a\) in
\[d\log\vartheta=\sum\frac{\partial\log\vartheta}{\partial a_{\mu,\mu'}}\,da_{\mu,\mu'}\]
as integrals of algebraic functions. To carry out this calculation, however, it seems we need a fuller theory of functions that satisfy a linear differential equation with algebraic coefficients, which I intend to give before long, following the principles applied here.

If \((s_2, z_2)\) differs infinitely little from \((s_1, z_1)\), then \(\varpi(\varepsilon_1, \varepsilon_2)\) becomes \(dz_1\,t(\varepsilon_1)\), where \(t(\varepsilon_1)\) is an integral of the second kind of a rational function of \(s\) and \(z\), discontinuous at \(\varepsilon_1\) like \(\dfrac{1}{z-z_1}\) and with modulus of periodicity 0 at the cuts \(a\). We find that the modulus of periodicity of such an integral at the cut \(b_\nu\) is \(2\,\dfrac{du_\nu^{(1)}}{dz_1}\) and that the constant of integration can be chosen so that the sum of the values of \(t(\varepsilon_1)\) at the \(p\) pairs of values \((\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\) equals \(\dfrac{\partial\log\vartheta^{(1)}}{\partial z_1}\). Then%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0155}{VI}{139}\WHead{R}{139}{VI. Theory of Abelian functions.}}%
\Folio{R-0155}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0155}{139}}%
\(\dfrac{\partial\log\vartheta^{(1)}}{\partial\zeta_\mu}\) equals the sum of the values of \(t(\eta_\mu)\) for the \(p-1\) pairs of values linked by the equation \(\varphi=0\) to the \(p-1\) pairs of quantities \((\sigma, \zeta)\) other than \((\sigma_\mu, \zeta_\mu)\), and for the pair of values \((s, z)\), and for
\[\frac{\partial\log\vartheta^{(1)}}{\partial z_1}\,dz_1+\sum_1^p\frac{\partial\log\vartheta^{(1)}}{\partial\zeta_\mu}\,d\zeta_\mu=d\log\vartheta^{(1)},\]
we get an expression that \textls{Weierstrass} gave for the case in which \(s\) is only a two-valued function of \(z\) (Journ. für Mathem. vol. 47 p. 300 formula 35).

The properties of \(\varpi(\varepsilon_1, \varepsilon_2)\) and \(t(\varepsilon_1)\) as functions of \((s_1, z_1)\) and \((s_2, z_2)\) follow from the equations
\[\varpi(\varepsilon_1, \varepsilon_2)=\frac{1}{p}\Bigl(\log\vartheta(u_1^{(2)}-pu_1, \Wdots{3})-\log\vartheta(u_1^{(1)}-pu_1, \Wdots{3})\Bigr)\]
and
\[t(\varepsilon_1)=\frac{1}{p}\,\frac{\partial\log\vartheta(u_1^{(1)}-pu_1, \Wdots{3})}{\partial z_1},\]
which are included as special cases in the expressions above for \(\log\vartheta^{(2)}-\log\vartheta^{(1)}\) and \(\dfrac{\partial\log\vartheta^{(1)}}{\partial z_1}\). \WMark{(\textsuperscript{3})}

\begin{center}26.\end{center}

We will now consider the problem of representing algebraic functions of \(z\) as quotients of two products made up of equal numbers of functions \(\vartheta(u_1-e_1, \Wdots{3})\), together with powers of the quantities \(e^u\).

Such an expression acquires constant factors when \((s, z)\) passes over the cross-cuts, and these must be roots of unity if it is to depend algebraically on \(z\) and thus take only a finite number of values for the same \(z\) when continued continuously. If all these factors are \(\mu\)th roots of unity, then the \(\mu\)th power of the expression is a single-valued and consequently rational function of \(s\) and \(z\).

Conversely, it is easy to show that every algebraic function \(r\) of \(z\) that, when continued continuously throughout the surface \(T'\), takes only \textit{one} definite value everywhere and acquires a constant factor on crossing a cross-cut can be expressed in many ways as a quotient of two products of \(\vartheta\)-functions and powers of the quantities \(e^u\). Denote a value of \(u_\mu\) for \(r=\infty\) by \(\beta_\mu\) and one for \(r=0\) by \(\gamma_\mu\); from each point where \(r\) becomes infinite of the first order draw a line through the interior of \(T'\) to a point where it becomes infinitely small%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0156}{VI}{140}\WHead{L}{140}{VI. Theory of Abelian functions.}}%
\Folio{R-0156}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0156}{140}}%
of the first order, and take \(\log r\) to be continuous throughout \(T'\) except along these lines. Now if \(\log r\) is greater on the positive side of the line \(b_\nu\) by \(g_\nu 2\pi i\) and on the positive side of the line \(a_\nu\) by \(-h_\nu 2\pi i\) than on the negative side, then by considering the boundary integral \(\int\log r\,du_\mu\) we get
\[
\Wsum\gamma_\mu-\Wsum\beta_\mu=g_\mu\pi i+\Wsum\limits_\nu h_\nu a_{\mu,\nu}
\]
for \(\mu=1, 2, \Wdots{3}, p\), where \(g_\nu\) and \(h_\nu\), as noted above, must be rational numbers, and the sums on the left-hand side of the equation are to be extended over all points where \(r\) becomes infinitely small or infinitely great of the first order, counting a point at which \(r\) becomes infinitely small or infinitely great of a higher order as made up of several such points (§ 2). When these points are given except for \(p\) of them, these \(p\) can always be chosen, and generally in only one way, so that the \(2p\) factors \(e^{g_\nu 2\pi i}\), \(e^{-h_\nu 2\pi i}\) take given values (§§ 15, 24).

Now take the expression
\[
\frac{P}{Q}\,e^{-2\Wsum h_\nu u_\nu},
\]
in which \(P\) and \(Q\) are products of equal numbers of functions \(\vartheta\,(u_1-\Wsum\alpha_1^{(\pi)}, \Wdots{3})\) with the same \((s, z)\) and different \((\sigma, \zeta)\). If we substitute the pairs of values of \(s\) and \(z\) for which \(r\) becomes infinite for pairs of quantities \((\sigma, \zeta)\) in the \(\vartheta\)-functions in the denominator, and the pairs of values for which \(r\) vanishes for pairs of quantities \((\sigma, \zeta)\) in the \(\vartheta\)-functions in the numerator, and take the remaining pairs of quantities \((\sigma, \zeta)\) in the denominator and numerator to be the same, then the logarithm of this expression agrees with \(\log r\) in its discontinuities in the interior of \(T'\), and like \(\log r\) it changes on crossing the lines \(a\) and \(b\) only by purely imaginary quantities that are constant along these lines. So by \textls{Dirichlet's} principle it differs from \(\log r\) only by a constant, and the expression itself differs from \(r\) only by a constant factor. In making these substitutions, of course, none of the \(\vartheta\)-functions may vanish identically, for every value of \(z\). This would happen (§ 23) if all the pairs of values for which a single-valued function of \((s, z)\) vanishes were substituted for pairs of quantities \((\sigma, \zeta)\) in one and the same \(\vartheta\)-function.

\begin{center}
27.
\end{center}

A single-valued or rational function%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0157}{VI}{141}\WHead{R}{141}{VI. Theory of Abelian functions.}}%
\Folio{R-0157}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0157}{141}}%
of \((s, z)\) therefore cannot be represented as the quotient of \textit{two} \(\vartheta\)-functions multiplied by powers of the quantities \(e^u\). But all functions \(r\) that take several values for the same pair of values of \(s\) and \(z\) and become infinite of the first order for only \(p\) or fewer pairs of values can be represented in this form, and they comprise all algebraic functions of \(z\) that can be represented in this form. Apart from a constant factor, we get every one of them, and each only once, if in
\[
\frac{\vartheta\,(v_1-g_1\pi i-\Wsum\limits_\nu h_\nu a_{1,\nu}, \Wdots{3})}{\vartheta\,(v_1, \Wdots{3}, v_p)}\,e^{-2\Wsum\limits_\nu v_\nu h_\nu}
\]
we substitute proper rational fractions for \(h_\nu\) and \(g_\nu\) and \(u_\nu-\Wsum\limits_1^p\alpha_\nu^{(\mu)}\) for \(v_\nu\).

This quantity is at the same time an algebraic function of each of the quantities \(\zeta\), and the principles developed (in the preceding section) are quite sufficient to express it algebraically in terms of the quantities \(z, \zeta_1, \Wdots{3}, \zeta_p\).

Indeed: as a function of \((s, z)\), when continued continuously throughout the surface \(T'\), it takes only \textit{one} definite value everywhere, becomes infinite of the first order at the pairs of values \((\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\), and acquires at the cut \(a_\nu\), when passing from the positive to the negative side, the factor \(e^{h_\nu 2\pi i}\), and at the cut \(b_\nu\) the factor \(e^{-g_\nu 2\pi i}\); and any other function of \((s, z)\) satisfying the same conditions differs from it only by a factor independent of \((s, z)\). As a function of \((\sigma_\mu, \zeta_\mu)\), when continued continuously throughout the surface \(T'\), it takes only \textit{one} definite value everywhere, becomes infinite of the first order at the pair of values \((s, z)\) and at the \(p-1\) pairs of values \((\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\) linked by the equation \(\varphi=0\) to the remaining \(p-1\) pairs of quantities \((\sigma, \zeta)\), and acquires at the cut \(a_\nu\) the factor \(e^{-h_\nu 2\pi i}\) and at the cut \(b_\nu\) the factor \(e^{g_\nu 2\pi i}\); and any other function of \((\sigma_\mu, \zeta_\mu)\) satisfying the same conditions differs from it only by a factor independent of \((\sigma_\mu, \zeta_\mu)\). If, then, we choose an algebraic function of \(z, \zeta_1, \Wdots{3}, \zeta_p\),
\[
f\bigl((s, z); (\sigma_1, \zeta_1), \Wdots{3}, (\sigma_p, \zeta_p)\bigr),
\]
so that as a function of each of these quantities it has the same properties, the quantity in question differs from it only by a factor independent of all the quantities \(z, \zeta_1, \Wdots{3}, \zeta_p\), and is thus \(=Af\), if \(A\) denotes this factor. To determine this factor, express in \(f\) the pairs of quantities \((\sigma, \zeta)\) other than \((\sigma_\mu, \zeta_\mu)\) in terms of \((\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\), so that it goes over into%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0158}{VI}{142}\WHead{L}{142}{VI. Theory of Abelian functions.}}%
\Folio{R-0158}{Works\enspace / \enspace VI}{rie-contents}{\PrintNumber{R-0158}{142}}%
\[
g\bigl((\sigma_\mu, \zeta_\mu); (s, z), (\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\bigr);
\]
obviously we then get the reciprocal value of the function to be represented, and thus an expression that must be \(=\frac{1}{Af}\), if in \(Ag\) we substitute the pair of quantities \((s, z)\) for \((\sigma_\mu, \zeta_\mu)\) and, for the pairs of quantities \((s, z), (\sigma_1^{(\mu)}, \zeta_1^{(\mu)}), \Wdots{3}, (\sigma_{p-1}^{(\mu)}, \zeta_{p-1}^{(\mu)})\), substitute the pairs of values of \((s, z)\) for which the function to be represented vanishes and thus \(f=0\). This gives \(A^2\) and thus \(A\) up to the sign, which can be found by looking directly at the \(\vartheta\)-series in the expression to be represented. \WMark{(\textsuperscript{4})}

\WRule%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0159,level=1]{Notes to VI}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0159}{VI-Notes}{143}\WHead{N}{}{}}%
\Folio{R-0159}{Works\enspace / \enspace VI, notes}{rie-contents}{\PrintNumber{R-0159}{143}}%
\begin{center}\large\textls{Notes.}\end{center}

(1) (On page 92.) The theorem stated here needs some qualification and a more precise formulation, as Tonelli has pointed out (Atti della R. accademia dei Lincei, ser. II, vol. 2, 1875; an abstract in the Nachrichten der Gesellschaft der Wissenschaften zu Göttingen, 1875).

Suppose the system of curves \(a\) completely bounds a part of the surface \(F\) both when taken with the system of curves \(b\) and when taken with a second system of curves \(c\). Then for the systems of curves \(b\) and \(c\), taken together, likewise to bound a part of the surface, in general there must not already be \textls{a part} of the curves \(a\) that, together with \(b\) or with \(c\), bounds a part of the surface.

The part of the surface bounded by the systems of curves \(b\), \(c\) can consist of several separate pieces even if the parts bounded by \(a\), \(b\) and \(a\), \(c\) are each in one piece. Tonelli describes it as follows: It consists of the parts of the surface bounded by \(a\), \(b\) and \(a\), \(c\) taken together, with those of their \textls{common} pieces that are bounded by curves \(a\) removed.

The example Tonelli chose, a closed, five-ply connected double-ring surface bounded by a point, explains and illustrates these relations.

These remarks do not affect Riemann's application of this theorem to the definition of \((n+1)\)-fold connectivity, in which the system previously denoted by \(a\) always consists of only \textls{one} curve, namely the curve \(a\) that is replaced by \(b\).

(2) (On page 114.) If we set \(dz=ds\,e^{i\varphi}\), then \(\varphi\) is the angle the direction of the element \(ds\) of the boundary line makes with the \(x\)-axis, so the integral
\[
\frac{1}{2\pi i}\int d\log\frac{dz}{ds}=\frac{1}{2\pi}\int d\varphi
\]
is equal to the number of turns the direction of the boundary line makes as we traverse it in the positive sense. Each cross-cut is traversed twice in opposite senses, so these parts of the turning cancel, and only the turns due to the \(2p-1\) junctions in the network of cross-cuts (§ 3) remain, each turn amounting to \(2\pi\). This gives the relation \(\mathrm{w}-2n=2\,(p-1)\), which expresses the theorem stated at the beginning of § 7.

C. Neumann has given a proof of this theorem that makes no use of Dirichlet's principle and dispenses entirely with metric relations (Vorlesungen über Riemann's Theorie der Abel'schen Integrale, chap. 7, § 8, 2nd ed., Leipzig 1884).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0160}{VI-Notes}{144}\WHead{L}{144}{Notes.}}%
\Folio{R-0160}{Works\enspace / \enspace VI, notes}{rie-contents}{\PrintNumber{R-0160}{144}}%
(3) (On page 139.) The line of thought suggested in § 25 was pursued further by J. Thomae (Journal für Mathematik vols. 66, 71, 75), Fuchs (ibid. vol. 73), and F. Klein (Mathematische Annalen vol. 36).

(4) (On page 142.) A few more remarks on the form of the algebraic function \(f\) may be in order. If \(n\) is the least common denominator of the quantities \(h_\nu\) and \(g_\nu\), then the \(n\)th power of \(f\) is a single-valued function both of \((s, z)\) and of all the pairs of quantities \((\sigma, \zeta)\), and hence \(f\) is the \(n\)th root of a rational function. This rational function must be determined, as a function of \((s, z)\), in such a way that it becomes infinite of the \(n\)th order at the \(p\) pairs of quantities \((\sigma, \zeta)\) and that the \(np\) points at which it becomes infinitely small likewise coincide in groups of \(n\).

If \(l\) is any function of \((s, z)\) that acquires the same factors at the cross-cuts as \(f\), and \(\lambda_\mu\) denotes the value of this function for the pair of values \((\sigma_\mu, \zeta_\mu)\), then \(f\cdot l^{-1}\,\lambda_1\,\lambda_2\,\Wdots{3}\,\lambda_p\) is a rational function \(\varrho\) of \((s, z)\) and all the quantities \((\sigma, \zeta)\); thus:
\[
f=\frac{\varrho l}{\lambda_1\,\lambda_2\,\Wdots{3}\,\lambda_p}\pdot.
\]

[A remark from the drafts for the preceding paper found among the papers Riemann left.]
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0161,level=1]{VII. On the number of primes less than a given magnitude}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0161}{VII}{145}\WHead{N}{}{}\WSig{\textsc{Riemann}'s collected mathematical works.}{10}}%
\Folio{R-0161}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0161}{145}}%
\begin{center}
{\Large\textbf{VII.}\par}

\medskip
{\Large On the number of prime numbers less than a\\ given magnitude.\par}

\medskip
{\small (Monatsberichte der Berliner Akademie, November 1859)\par}
\end{center}

I believe the best way to show my thanks for the honor the Academy has conferred on me in admitting me among its correspondents is to make use as soon as possible of the permission this has given me, by communicating an investigation into the frequency of prime numbers; a subject which, given the interest that \textls{Gauss} and \textls{Dirichlet} took in it for so long, may perhaps not seem altogether unworthy of such a communication.

My starting point in this investigation was \textls{Euler's} remark that for the product we have
\[
\WRprod \frac{1}{1-\frac{1}{p^s}} = \Wsum \frac{1}{n^s},
\]
when all the prime numbers are substituted for \(p\) and all the integers for \(n\). I denote by \(\zeta(s)\) the function of the complex variable \(s\) that these two expressions represent as long as they converge. Both converge only as long as the real part of \(s\) is greater than 1; it is easy, however, to find an expression for the function that always remains valid. Using the equation
\[
\int\limits_0^\infty e^{-nx}\,x^{s-1}\,dx = \frac{\varPi(s-1)}{n^s},
\]
we first get
\[
\varPi(s-1)\,\zeta(s) = \int\limits_0^\infty \frac{x^{s-1}\,dx}{e^x-1}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0162}{VII}{146}\WHead{L}{146}{VII. On the Number of Prime Numbers}}%
\Folio{R-0162}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0162}{146}}%
\noindent If we now consider the integral
\[
\int \frac{(-x)^{s-1}\,dx}{e^x-1},
\]
taken from \(+\infty\) to \(+\infty\) positively around a domain of quantities that contains in its interior the value 0 but no other value of discontinuity of the function under the integral sign, we see easily that it equals
\[
(e^{-\pi si}-e^{\pi si})\int\limits_0^\infty \frac{x^{s-1}\,dx}{e^x-1},
\]
provided that in the many-valued function \((-x)^{s-1}=e^{(s-1)\log(-x)}\) the logarithm of \(-x\) has been chosen to be real for a negative \(x\). We therefore have
\[
2\sin\pi s\,\varPi(s-1)\,\zeta(s) = i\int\limits_\infty^\infty \frac{(-x)^{s-1}\,dx}{e^x-1},
\]
with the integral understood in the sense just specified.

This equation now gives the value of the function \(\zeta(s)\) for any complex \(s\) and shows that it is single-valued and finite for all finite values of \(s\) except 1, and also that it vanishes if \(s\) equals a negative even integer. \WMark{(\textsuperscript{1})}

If the real part of \(s\) is negative, the integral can be taken, instead of positively around the specified domain of quantities, negatively around the domain of quantities containing all the other complex quantities, since the integral over values of infinitely large modulus is then infinitely small. But in the interior of this domain of quantities the function under the integral sign becomes discontinuous only when \(x\) is an integer multiple of \(\pm 2\pi i\), so the integral is the sum of the integrals taken negatively around these values. The integral around the value \(n\,2\pi i\), however, is \(=(-n\,2\pi i)^{s-1}(-2\pi i)\), so we get
\[
2\sin\pi s\,\varPi(s-1)\,\zeta(s) = (2\pi)^s\,\Wsum n^{s-1}\bigl((-i)^{s-1}+i^{s-1}\bigr),
\]
and thus a relation between \(\zeta(s)\) and \(\zeta(1-s)\), which, using known properties of the function \(\varPi\), can also be expressed as follows:
\[
\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}}\,\zeta(s)
\]
remains unchanged when \(s\) is replaced by \(1-s\).

This property of the function led me to introduce the integral \(\varPi\Bigl(\frac{s}{2}-1\Bigr)\) in place of \(\varPi(s-1)\) in the general term of the series \(\displaystyle\sum\frac{1}{n^s}\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0163}{VII}{147}\WHead{R}{147}{Less than a Given Magnitude.}\WSig{}{10*}}%
\Folio{R-0163}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0163}{147}}%
which gives a very convenient expression for the function \(\zeta(s)\). In fact we have
\[
\frac{1}{n^s}\,\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}} = \int\limits_0^\infty e^{-nn\pi x}x^{\frac{s}{2}-1}\,dx,
\]
so that, if we set
\[
\sum_1^\infty e^{-nn\pi x} = \psi(x),
\]
we have
\[
\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}}\,\zeta(s) = \int\limits_0^\infty \psi(x)\,x^{\frac{s}{2}-1}\,dx,
\]
or, since
\[
2\psi(x)+1 = x^{-\frac{1}{2}}\Bigl(2\psi\Bigl(\frac{1}{x}\Bigr)+1\Bigr),\ \text{(Jacobi, Fund. p. 184)}\ \WMark{*)},
\]
\PrintNote{R-0163-1}{147}{\WMark{*)}\, Jacobi's gesammelte Werke vol. I. p. 235. \hfill W.}
\[
\begin{gathered}
\varPi\Bigl(\frac{s}{2}-1\Bigr)\pi^{-\frac{s}{2}}\,\zeta(s) = \int\limits_1^\infty \psi(x)\,x^{\frac{s}{2}-1}\,dx + \int\limits_0^1 \psi\Bigl(\frac{1}{x}\Bigr)x^{\frac{s-3}{2}}\,dx\\
+\tfrac{1}{2}\int\limits_0^1\Bigl(x^{\frac{s-3}{2}}-x^{\frac{s}{2}-1}\Bigr)dx\\
= \frac{1}{s(s-1)} + \int\limits_1^\infty \psi(x)\Bigl(x^{\frac{s}{2}-1}+x^{-\frac{1+s}{2}}\Bigr)dx.
\end{gathered}
\]

I now set \(s=\tfrac{1}{2}+ti\) and
\[
\varPi\Bigl(\frac{s}{2}\Bigr)(s-1)\,\pi^{-\frac{s}{2}}\,\zeta(s) = \xi(t),
\]
so that
\[
\xi(t) = \tfrac{1}{2}-(tt+\tfrac{1}{4})\int\limits_1^\infty \psi(x)\,x^{-\frac{3}{4}}\cos(\tfrac{1}{2}t\log x)\,dx,
\]
or again
\[
\xi(t) = 4\int\limits_1^\infty \frac{d(x^{\frac{3}{2}}\psi'(x))}{dx}\,x^{-\frac{1}{4}}\cos(\tfrac{1}{2}t\log x)\,dx.
\]

This function is finite for all finite values of \(t\) and can be expanded in a very rapidly convergent series in powers of \(tt\). Since for a value of \(s\) whose real part is greater than 1, \(\log\zeta(s)=-\Wsum\log(1-p^{-s})\) remains finite, and the same holds for the logarithms of the other factors of \(\xi(t)\), the function \(\xi(t)\) can vanish only if the imaginary part of \(t\) lies between \(\tfrac{1}{2}i\) and \(-\tfrac{1}{2}i\). The number of roots of \(\xi(t)=0\) whose real part lies between 0 and \(T\) is approximately%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0164}{VII}{148}\WHead{L}{148}{VII. On the Number of Prime Numbers}}%
\Folio{R-0164}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0164}{148}}%
\[
= \frac{T}{2\pi}\log\frac{T}{2\pi}-\frac{T}{2\pi},
\]
for the integral \(\int d\log\xi(t)\), taken positively around the aggregate of the values of \(t\) whose imaginary part lies between \(\tfrac{1}{2}i\) and \(-\tfrac{1}{2}i\) and whose real part lies between 0 and \(T\), is (up to a fraction of the order of the quantity \(\frac{1}{T}\)) equal to \(\Bigl(T\log\frac{T}{2\pi}-T\Bigr)i\); but this integral equals the number of roots of \(\xi(t)=0\) lying in this domain, multiplied by \(2\pi i\). Now one does in fact find about that many real roots within these limits, and it is very probable that all the roots are real. A rigorous proof of this would certainly be desirable; but after a few quick attempts that came to nothing I have put the search for one aside for the time being, since I did not seem to need it for the immediate purpose of my investigation.

If we denote each root of the equation \(\xi(\alpha)=0\) by \(\alpha\), we can express \(\log\xi(t)\) by
\[
\Wsum\log\Bigl(1-\frac{tt}{\alpha\alpha}\Bigr)+\log\xi(0);
\]
for since the density of the roots of size \(t\) grows with \(t\) only like \(\log\frac{t}{2\pi}\), this expression converges and, for an infinite \(t\), becomes infinite only like \(t\log t\). It therefore differs from \(\log\xi(t)\) by a function of \(tt\) that remains continuous and finite for finite \(t\), and that, when divided by \(tt\), becomes infinitely small for an infinite \(t\). This difference is therefore a constant, whose value can be found by substituting \(t=0\).

With these tools we can now determine the number of primes less than \(x\).

Let \(F(x)\) equal this number when \(x\) is not itself a prime number, but be greater by \(\tfrac{1}{2}\) when \(x\) is a prime number, so that for an \(x\) at which \(F(x)\) has a jump,
\[
F(x) = \frac{F(x+0)+F(x-0)}{2}.
\]

If in
\[
\log\zeta(s) = -\Wsum\log(1-p^{-s}) = \Wsum p^{-s}+\tfrac{1}{2}\Wsum p^{-2s}+\tfrac{1}{3}\Wsum p^{-3s}+\Wcdots{3}
\]
we now replace
\[
p^{-s}\ \text{by}\ s\int\limits_p^\infty x^{-s-1}\,dx,\ p^{-2s}\ \text{by}\ s\int\limits_{p^2}^\infty x^{-s-1}\,dx,\ \Wdots{3},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0165}{VII}{149}\WHead{R}{149}{Less than a Given Magnitude.}}%
\Folio{R-0165}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0165}{149}}%
\noindent we get
\[
\frac{\log\zeta(s)}{s} = \int\limits_1^\infty f(x)\,x^{-s-1}\,dx,
\]
if we denote
\[
F(x)+\tfrac{1}{2}F(x^{\frac{1}{2}})+\tfrac{1}{3}F(x^{\frac{1}{3}})+\Wcdots{3}
\]
by \(f(x)\).

This equation holds for every complex value \(a+bi\) of \(s\) when \(a>1\). But if in this range the equation
\[
g(s) = \int\limits_0^\infty h(x)\,x^{-s}\,d\log x
\]
holds, we can use \textls{Fourier's} theorem to express the function \(h\) in terms of the function \(g\). If \(h(x)\) is real and
\[
g(a+bi) = g_1(b)+ig_2(b),
\]
the equation splits into the following two:
\[
g_1(b) = \int\limits_0^\infty h(x)\,x^{-a}\cos(b\log x)\,d\log x,
\]

\[
ig_2(b) = -i\int\limits_0^\infty h(x)\,x^{-a}\sin(b\log x)\,d\log x.
\]

If we multiply both equations by
\[
\bigl(\cos(b\log y)+i\sin(b\log y)\bigr)\,db
\]
and integrate from \(-\infty\) to \(+\infty\), then by \textls{Fourier's} theorem we get \(\pi h(y)y^{-a}\) on the right-hand side of each. Adding the two equations and multiplying by \(iy^a\), we therefore get
\[
2\pi ih(y) = \int\limits_{a-\infty i}^{a+\infty i} g(s)\,y^s\,ds,
\]
where the integration is to be carried out with the real part of \(s\) held constant. \WMark{(\textsuperscript{2})}

For a value of \(y\) at which the function \(h(y)\) has a jump, the integral represents the mean of the values of the function \(h\) on the two sides of the jump. Under the definition assumed here for the function \(f(x)\), it has the same property, and so we have quite generally%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0166}{VII}{150}\WHead{L}{150}{VII. On the Number of Prime Numbers}}%
\Folio{R-0166}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0166}{150}}%
\[
f(y)=\frac{1}{2\pi i}\int\limits_{a-\infty i}^{a+\infty i}\frac{\log\zeta(s)}{s}\,y^{s}\,ds\,.
\]

For \(\log\zeta\) we can now substitute the expression found above,
\[
\frac{s}{2}\log\pi-\log(s-1)-\log\varPi\Bigl(\frac{s}{2}\Bigr)+\Wsum\nolimits^{\alpha}\log\Bigl(1+\frac{(s-\tfrac{1}{2})^{2}}{\alpha\alpha}\Bigr)+\log\xi(0);
\]
but the integrals of the individual terms of this expression would not then converge if extended to infinity, so it is convenient first to use integration by parts to put the equation in the form
\[
f(x)=-\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{d\,\frac{\log\zeta(s)}{s}}{ds}\,x^{s}\,ds.
\]

Since
\[
-\log\varPi\Bigl(\frac{s}{2}\Bigr)=\lim\biggl(\sum\limits_{n=1}^{n=m}\log\Bigl(1+\frac{s}{2n}\Bigr)-\frac{s}{2}\log m\biggr),
\]
for \(m=\infty\), and therefore
\[
-\frac{d\,\frac{1}{s}\log\varPi\left(\frac{s}{2}\right)}{ds}=\sum\limits_{1}^{\infty}\frac{d\,\frac{1}{s}\log\left(1+\frac{s}{2n}\right)}{ds}\,,
\]
all the terms of the expression for \(f(x)\), except for
\[
\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{1}{ss}\log\xi(0)\,x^{s}\,ds=\log\xi(0),
\]
then take the form
\[
\pm\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{d\left(\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)\right)}{ds}\,x^{s}\,ds\,.
\]

But now
\[
\frac{d\left(\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)\right)}{d\beta}=\frac{1}{(\beta-s)\,\beta}\,,
\]
and, if the real part of \(s\) is greater than the real part of \(\beta\),
\[
-\frac{1}{2\pi i}\int\limits_{a-\infty i}^{a+\infty i}\frac{x^{s}\,ds}{(\beta-s)\,\beta}=\frac{x^{\beta}}{\beta}=\int\limits_{\infty}^{x}x^{\beta-1}\,dx\,,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0167}{VII}{151}\WHead{R}{151}{Less than a Given Magnitude.}}%
\Folio{R-0167}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0167}{151}}%
\noindent or
\[
=\int\limits_{0}^{x}x^{\beta-1}\,dx\,,
\]
according as the real part of \(\beta\) is negative or positive. We therefore have
\[
\begin{aligned}
&\frac{1}{2\pi i}\,\frac{1}{\log x}\int\limits_{a-\infty i}^{a+\infty i}\frac{d\left(\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)\right)}{ds}\,x^{s}\,ds\\
&\qquad=-\frac{1}{2\pi i}\int\limits_{a-\infty i}^{a+\infty i}\frac{1}{s}\log\left(1-\frac{s}{\beta}\right)x^{s}\,ds\\
&\qquad=\int\limits_{\infty}^{x}\frac{x^{\beta-1}}{\log x}\,dx+\text{const. in the first}
\end{aligned}
\]
and
\[
=\int\limits_{0}^{x}\frac{x^{\beta-1}}{\log x}\,dx+\text{const. in the second case.}
\]

In the first case, the constant of integration is determined by letting the real part of \(\beta\) tend to negative infinity. In the second case, the integral from 0 to \(x\) takes values differing by \(2\pi i\), according as the integration proceeds through complex values with positive or negative argument, and, taken along the former path, it becomes infinitely small as the coefficient of \(i\) in the value of \(\beta\) tends to positive infinity, and along the latter, as that coefficient tends to negative infinity. This shows how to choose \(\log\left(1-\frac{s}{\beta}\right)\) on the left-hand side so that the constant of integration drops out.

Substituting these values into the expression for \(f(x)\) gives
\[
\begin{aligned}
f(x)=\mathit{Li}(x)-\Wsum\nolimits^{\alpha}\Bigl(\mathit{Li}\bigl(x^{\frac{1}{2}+\alpha i}\bigr)+\mathit{Li}\bigl(x^{\frac{1}{2}-\alpha i}\bigr)\Bigr)&\\
+\int\limits_{x}^{\infty}\frac{1}{x^{2}-1}\,\frac{dx}{x\log x}+\log\xi(0),\ \WMark{(\textsuperscript{3})}&,
\end{aligned}
\]
when in \(\Wsum^{\alpha}\) we take for \(\alpha\) all the positive roots (or those with a positive real part) of the equation \(\xi(\alpha)=0\), ordered by size. With the help of a closer examination of the function \(\xi\) it is easy to show that, in this order, the value of the series%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0168}{VII}{152}\WHead{L}{152}{VII. On the Number of Prime Numbers}}%
\Folio{R-0168}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0168}{152}}%
\[
\Wsum\Bigl(\mathit{Li}\bigl(x^{\frac{1}{2}+\alpha i}\bigr)+\mathit{Li}\bigl(x^{\frac{1}{2}-\alpha i}\bigr)\Bigr)\log x
\]
agrees with the limit to which
\[
\frac{1}{2\pi i}\int\limits_{a-bi}^{a+bi}\frac{d\,\frac{1}{s}\Wsum\log\left(1+\frac{(s-\frac{1}{2})^{2}}{\alpha\alpha}\right)}{ds}\,x^{s}\,ds
\]
converges as the quantity \(b\) increases without bound; with a different ordering, however, the series could take any real value.

From \(f(x)\) we find \(F(x)\) by inverting the relation
\[
f(x)=\Wsum\frac{1}{n}\,F\Bigl(x^{\frac{1}{n}}\Bigr),
\]
which gives the equation
\[
F(x)=\Wsum(-1)^{\mu}\,\frac{1}{m}\,f\Bigl(x^{\frac{1}{m}}\Bigr),
\]
where for \(m\) we take in succession the numbers divisible by no square other than 1, and \(\mu\) denotes the number of prime factors of \(m\).

If we restrict \(\Wsum^{\alpha}\) to a finite number of terms, then the derivative of the expression for \(f(x)\), or, apart from a part that decreases very rapidly as \(x\) increases,
\[
\frac{1}{\log x}-2\Wsum\nolimits^{\alpha}\frac{\cos(\alpha\log x)\,x^{-\frac{1}{2}}}{\log x},
\]
gives an approximate expression for the density of prime numbers \(+\) half the density of squares of primes \(+\ \frac{1}{3}\) of the density of cubes of primes, and so on, at size \(x\).

Thus the familiar approximation formula \(F(x)=\mathit{Li}(x)\) is accurate only up to quantities of order \(x^{\frac{1}{2}}\) and gives a value that is somewhat too large; for the nonperiodic terms in the expression for \(F(x)\), apart from quantities that do not grow to infinity with \(x\), are
\[
\begin{gathered}
\mathit{Li}(x)-\tfrac{1}{2}\,\mathit{Li}(x^{\frac{1}{2}})-\tfrac{1}{3}\,\mathit{Li}(x^{\frac{1}{3}})-\tfrac{1}{5}\,\mathit{Li}(x^{\frac{1}{5}})+\tfrac{1}{6}\,\mathit{Li}(x^{\frac{1}{6}})\\
-\tfrac{1}{7}\,\mathit{Li}(x^{\frac{1}{7}})+\Wcdots{3}.
\end{gathered}
\]

Indeed, in the comparison of \(\mathit{Li}(x)\) with the number of primes below \(x\) that \textls{Gauss} and \textls{Goldschmidt} made and carried as far as \(x=\) three million, that number proved to be consistently smaller than \(\mathit{Li}(x)\) from the very first hundred thousand onward, and%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0169}{VII}{153}\WHead{R}{153}{Less than a Given Magnitude.}}%
\Folio{R-0169}{Works\enspace / \enspace VII}{rie-contents}{\PrintNumber{R-0169}{153}}%
the difference, with some oscillations, gradually grows with \(x\). But the local increases and decreases in the density of the primes that depend on the periodic terms had already attracted attention in the counts as well, though no regular pattern had been noticed in them. If another count were made, it would be interesting to trace the influence of the individual periodic terms in the expression for the density of prime numbers. The function \(f(x)\) would vary more regularly than \(F(x)\); even in the first hundred it can be seen very clearly to agree on average with \(\mathit{Li}(x)+\log\xi(0)\).

\WRule%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0170,level=1]{Notes to VII}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0170}{VII-Notes}{154}\WHead{N}{}{}}%
\Folio{R-0170}{Works\enspace / \enspace VII, notes}{rie-contents}{\PrintNumber{R-0170}{154}}%
\begin{center}\large\textls{Notes.}\end{center}

In a letter whose draft is among the papers he left, the following remark appears after the result of the paper has been stated:

“I have not yet worked out the proof completely, and in connection with it I would like \Wdots{2} to add the remark that the two theorems I only stated there,

that between 0 and \(T\) there are about \(\displaystyle\frac{T}{2\pi}\log\frac{T}{2\pi}-\frac{T}{2\pi}\) real roots of the equation \(\xi(\alpha)=0\), and

that the series \(\Wsum^{\alpha}\Bigl(Li\bigl(x^{\frac{1}{2}+\alpha i}\bigr)+Li\bigl(x^{\frac{1}{2}-\alpha i}\bigr)\Bigr)\), when the terms are arranged in order of increasing \(\alpha\), converges to the same limiting value as
\[
\frac{1}{2\pi i\log x}\int\limits_{a-bi}^{a+bi}\frac{d\,\frac{1}{s}\log\frac{\xi((s-\frac{1}{2})i)}{\xi(0)}}{ds}\,x^{s}\,ds\text{ with indefinite increase of the quantity }b,
\]
follow from a new expansion of the function \(\xi\), which, however, I had not yet simplified enough to communicate.”

Despite many later investigations (Scheibner, Pilz, Stieltjes), the obscurities of this paper have not yet been fully cleared up.

(1) (On page 146.) This behavior of the function \(\zeta(s)\) follows from the second form of this function
\[
2\,\zeta(s)=\frac{i}{\pi}\Sic{25}\,\varPi(-s)\int\limits_{\infty}^{\infty}\frac{(-x)^{s-1}\,dx}{e^{x}-1}
\]
and from the fact that \(\displaystyle\frac{1}{e^{x}-1}+\frac{1}{2}\), when expanded in ascending powers of \(x\), contains only odd powers.

(2) (On page 149.) This theorem is not stated quite accurately. Treated separately in the way indicated, the two equations give, if the limits of integration 0, \(\infty\) are taken with respect to \(\log x\), \(\displaystyle\pi y^{-\alpha}\left(h(y)\pm h\left(\frac{1}{y}\right)\right)\); only their sum, therefore, gives the formula in the text.

(3) (On page 151.) For real values of \(x\) greater than 1, the function \(Li(x)\) is to be defined by the integral \(\displaystyle\int\limits_{0}^{x}\frac{dx}{\log x}\pm\pi i\), with the upper or lower sign according as the integration passes through complex%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0171}{VII-Notes}{155}\WHead{R}{155}{Notes.}}%
\Folio{R-0171}{Works\enspace / \enspace VII, notes}{rie-contents}{\PrintNumber{R-0171}{155}}%
values with positive or negative argument. From this we readily derive the expansion given by Scheibner (Schlömilch's Zeitschrift vol. V):
\[
Li(x)=\log\log x-\varGamma'(1)+\sum\limits_{1,\,\infty}^{n}\Sic{26}\frac{(\log x)^{n}}{n\pdot n!}\,,
\]
which holds for all values of \(x\) and gives a discontinuity for negative real values. (Cf. the Gauss-Bessel correspondence.)

If we follow the calculation indicated by Riemann, we find \(\log\dfrac{1}{2}\) in the formula instead of \(\log\xi(0)\). It may be no more than a slip of the pen or a misprint, \(\log\xi(0)\) in place of \(\log\zeta(0)\), since \(\zeta(0)=\dfrac{1}{2}\).

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0172,level=1]{VIII. The propagation of plane air waves of finite amplitude}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0172}{VIII}{156}\WHead{N}{}{}}%
\Folio{R-0172}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0172}{156}}%
\begin{center}
{\Large VIII.}

\medskip
{\large On the propagation of plane air waves of finite amplitude.}

\medskip
{\small\textbf{(From the eighth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1860.)}}
\end{center}

Although the differential equations that govern the motion of gases were established long ago, they have been integrated almost exclusively for the case in which the differences in pressure can be regarded as infinitely small fractions of the total pressure, and until very recently one was content to take account only of the first powers of these fractions. Only quite recently did \textls{Helmholtz} include the second-order terms in the calculation as well, and use them to explain the objective production of combination tones. Yet when the initial motion is everywhere in the same direction and the velocity and pressure are constant in each plane perpendicular to that direction, the exact differential equations can be integrated completely; and although the treatment used so far is quite sufficient to explain the phenomena established by experiment up to now, the results of this more exact calculation might perhaps, given the great advances that \textls{Helmholtz} has lately made in the experimental treatment of acoustic questions as well, offer experimental research some guidance before too long. This, apart from the theoretical interest of treating nonlinear partial differential equations, may justify communicating them.

For the dependence of pressure on density, we would have to assume \textls{Boyle's} law if the differences in temperature caused by changes in pressure evened out so quickly that the temperature of the gas could be taken as constant. But the exchange of heat can probably be entirely%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0173}{VIII}{157}\WHead{R}{157}{VIII. On the Propagation of Plane Air Waves etc.}}%
\Folio{R-0173}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0173}{157}}%
neglected, and so we must base this dependence on the law by which the pressure of the gas changes with its density when it neither absorbs nor gives off heat.

According to \textls{Boyle's} and \textls{Gay-Lussac's} laws, if \(v\) denotes the volume of a unit weight, \(p\) the pressure, and \(T\) the temperature measured from \(-\,273^{0}\)C, then
\[
\log p + \log v = \log T + \text{const.}
\]

If we take \(T\) here as a function of \(p\) and \(v\) and denote the specific heat at constant pressure by \(c\) and at constant volume by \(c'\), both referred to unit weight, then when \(p\) and \(v\) change by \(dp\) and \(dv\), the amount of heat absorbed by this unit weight is
\[
c\,\frac{\partial T}{\partial v}\,dv + c'\,\frac{\partial T}{\partial p}\,dp
\]
or, since \(\frac{\partial\log T}{\partial\log v} = \frac{\partial\log T}{\partial\log p} = 1\),
\[
T(c\,d\log v + c'\,d\log p).
\]
If, then, no heat is absorbed, \(d\log p = -\,\frac{c}{c'}\,d\log v\), and so, if we assume with \textls{Poisson} that the ratio of the two specific heats \(\frac{c}{c'} = k\) is independent of temperature and pressure,
\[
\log p = -\,k\log v + \text{const.}
\]

According to more recent experiments by \textls{Regnault}, \textls{Joule}, and \textls{W. Thomson}, these statements probably hold very nearly for oxygen, nitrogen, and hydrogen and their mixtures at all attainable pressures and temperatures.

For these gases \textls{Regnault} has established that they conform very closely to \textls{Boyle's} and \textls{Gay-Lussac's} laws and that the specific heat \(c\) is independent of temperature and pressure:

For atmospheric air \textls{Regnault} found \begin{center} \begin{tabular}{@{}c@{\ \ }c@{\,}r@{\ \ }c@{\ \ }c@{\,}r@{\ \ }l@{}} between & \(-\) & \(30^{0}\)C & and & \(+\) & \(10^{0}\)C & \(c = 0{,}2377\)\\ ” & \(+\) & \(10^{0}\)C & ” & \(+\) & \(100^{0}\)C & \(c = 0{,}2379\)\\ ” & \(+\) & \(100^{0}\)C & ” & \(+\) & \(215^{0}\)C & \(c = 0{,}2376.\) \end{tabular} \end{center} \noindent Likewise, for pressures from 1 to 10 atmospheres there was no appreciable difference in specific heat.

Experiments by \textls{Regnault} and \textls{Joule} further suggest that \textls{Mayer's} assumption, adopted by \textls{Clausius}, is very nearly correct for these gases: a gas expanding at constant temperature absorbs only as much heat as is required to do the external%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0174}{VIII}{158}\WHead{L}{158}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0174}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0174}{158}}%
work. If the volume of the gas changes by \(dv\) while the temperature remains constant, then \(d\log p = -\,d\log v\), the heat absorbed is \(T(c - c')\,d\log v\), and the work done is \(pdv\). This hypothesis therefore gives, if \(A\) denotes the mechanical equivalent of heat,
\[
AT(c - c')\,d\log v = pdv
\]
or
\[
c - c' = \frac{pv}{AT},
\]
so that the difference is independent of pressure and temperature.

Thus \(k = \frac{c}{c'}\) too is independent of pressure and temperature, and comes out to 1.4101 if we take \(c = 0{,}237733\), \(A\) according to \textls{Joule} \(= 424{,}55\) kilogram-meters, and, for the temperature \(0^{0}\)C or \(T = \frac{100^{0}\mathrm{C}}{0{,}3665}\), \(pv\) according to \textls{Regnault} \(= 7990^{\mathrm{m}}{,}267\). The speed of sound in dry air at \(0^{0}\)C is, per second,
\[
\sqrt{7990^{\mathrm{m}}{,}267 \pdot 9^{\mathrm{m}}{,}8088\,k}\,,
\]
and so with this value of \(k\) it would be found to be \(332^{\mathrm{m}}{,}440\), whereas the two most complete series of experiments by \textls{Moll} and \textls{van Beek} give \(332^{\mathrm{m}}{,}528\) and \(331^{\mathrm{m}}{,}867\) when calculated separately and \(332^{\mathrm{m}}{,}271\) when taken together, and the experiments of \textls{Martins} and \textls{A. Bravais} give \(332^{\mathrm{m}}{,}37\) by their own calculation.

\begin{center}
1.
\end{center}

For the moment we need make no definite assumption about the dependence of pressure on density; we therefore assume that at density \(\varrho\) the pressure is \(\varphi(\varrho)\), and for now leave the function \(\varphi\) undetermined.

Now imagine rectangular coordinates \(x\), \(y\), \(z\), with the \(x\)-axis in the direction of the motion, and denote by \(\varrho\) the density, by \(p\) the pressure, by \(u\) the velocity at coordinate \(x\) at time \(t\), and by \(\omega\) an element of the plane whose coordinate is \(x\).

The volume of the right cylinder standing on the element \(\omega\) and of height \(dx\) is then \(\omega dx\), and the mass it contains is \(\omega\varrho dx\). The change in this mass during the element of time \(dt\), or the quantity \(\omega\,\frac{\partial\varrho}{\partial t}\,dt\,dx\), is determined by the mass flowing into it, which we find to be \(= -\,\omega\,\frac{\partial\varrho u}{\partial x}\,dx\,dt\). Its acceleration is%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0175}{VIII}{159}\WHead{R}{159}{of Finite Amplitude.}}%
\Folio{R-0175}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0175}{159}}%
\(\frac{\partial u}{\partial t} + u\,\frac{\partial u}{\partial x}\), and the force driving it in the direction of the positive \(x\)-axis is \(= -\,\frac{\partial p}{\partial x}\,\omega\,dx = -\,\varphi'(\varrho)\,\frac{\partial\varrho}{\partial x}\,\omega\,dx\), where \(\varphi'(\varrho)\) denotes the derivative of \(\varphi(\varrho)\). Thus we have the two differential equations for \(\varrho\) and \(u\):
\[
\frac{\partial\varrho}{\partial t} = -\,\frac{\partial\varrho u}{\partial x}\ \text{ and }\ \varrho\left(\frac{\partial u}{\partial t} + u\,\frac{\partial u}{\partial x}\right) = -\,\varphi'(\varrho)\,\frac{\partial\varrho}{\partial x}\ \text{ or}
\]

\[
\frac{\partial u}{\partial t} + u\,\frac{\partial u}{\partial x} = -\,\varphi'(\varrho)\,\frac{\partial\log\varrho}{\partial x}
\]

\[
\text{and }\ \frac{\partial\log\varrho}{\partial t} + u\,\frac{\partial\log\varrho}{\partial x} = -\,\frac{\partial u}{\partial x}.
\]

If we multiply the second equation by \(\pm\sqrt{\varphi'(\varrho)}\) and add it to the first, and set, for brevity,
\[
\int\sqrt{\varphi'(\varrho)}\,d\log\varrho = f(\varrho)\ \text{ and}
\tag*{(1)}
\]

\[
f(\varrho) + u = 2r,\ f(\varrho) - u = 2s,
\tag*{(2)}
\]
the equations take the simpler form
\[
\frac{\partial r}{\partial t} = -\,(u + \surd\varphi'(\varrho))\,\frac{\partial r}{\partial x},\quad
\frac{\partial s}{\partial t} = -\,(u - \surd\varphi'(\varrho))\,\frac{\partial s}{\partial x},
\tag*{(3)}
\]
where \(u\) and \(\varrho\) are functions of \(r\) and \(s\) determined by equations (2). From them we get
\[
dr = \frac{\partial r}{\partial x}\,(dx - (u + \surd\varphi'(\varrho))\,dt)
\tag*{(4)}
\]
and
\[
ds = \frac{\partial s}{\partial x}\,(dx - (u - \surd\varphi'(\varrho))\,dt).
\tag*{(5)}
\]

On the assumption, which always holds in reality, that \(\varphi'(\varrho)\) is positive, these equations say that \(r\) remains constant when \(x\) varies with \(t\) so that \(dx = (u + \surd\varphi'(\varrho))\,dt\), and that \(s\) remains constant when \(x\) varies with \(t\) so that \(dx = (u - \surd\varphi'(\varrho))\,dt\).

Thus a definite value of \(r\), or of \(f(\varrho) + u\), advances toward larger values of \(x\) with velocity \(\surd\varphi'(\varrho) + u\), and a definite value of \(s\), or of \(f(\varrho) - u\), toward smaller values of \(x\) with velocity \(\sqrt{\varphi'(\varrho)} - u\).

A definite value of \(r\) will thus meet, one by one, every value of \(s\) ahead of it, and at each instant its velocity of advance will depend on the value of \(s\) it meets.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0176}{VIII}{160}\WHead{L}{160}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0176}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0176}{160}}%
\begin{center}2.\end{center}

Analysis now gives us, first of all, the means to answer the question where and when a value \(r'\) of \(r\) meets a value \(s'\) of \(s\) ahead of it, that is, to determine \(x\) and \(t\) as functions of \(r\) and \(s\). Indeed, if in equations (3) of the preceding article we introduce \(r\) and \(s\) as independent variables, these equations become linear differential equations for \(x\) and \(t\) and can therefore be integrated by known methods. To reduce the differential equations to a single linear equation, it is best to put equations (4) and (5) of the preceding article in the form:
\begin{multline*}
\tag*{(1)}dr=\frac{\partial r}{\partial x}\Bigl\{d\,(x-(u+\surd\varphi'(\varrho))\,t)+\Bigl[dr\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}+1\Bigr)\\
+ds\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\Bigr]\,t\Bigr\}
\end{multline*}

\begin{multline*}
\tag*{(2)}ds=\frac{\partial s}{\partial x}\Bigl\{d\,(x-(u-\surd\varphi'(\varrho))\,t)-\Bigl[ds\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}+1\Bigr)\\
+dr\,\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\Bigr]\,t\Bigr\}.
\end{multline*}

If we now take \(s\) and \(r\) as independent variables, we get the two linear differential equations for \(x\) and \(t\):
\begin{align*}
\frac{\partial\,(x-(u+\surd\varphi'(\varrho))\,t)}{\partial s}&=-t\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\\
\frac{\partial\,(x-(u-\surd\varphi'(\varrho))\,t)}{\partial r}&=\phantom{-}\;t\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr).
\end{align*}
It follows that
\[
(x-(u+\surd\varphi'(\varrho))\,t)\,dr-(x-(u-\surd\varphi'(\varrho))\,t)\,ds\tag*{(3)}
\]
is an exact differential, whose integral \(w\) satisfies the equation
\[
\frac{\partial^2 w}{\partial r\,\partial s}=-t\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)=m\Bigl(\frac{\partial w}{\partial r}+\frac{\partial w}{\partial s}\Bigr),
\]
where \(m=\frac{1}{2\surd\varphi'(\varrho)}\Bigl(\frac{d\log\surd\varphi'(\varrho)}{d\log\varrho}-1\Bigr)\), and so is a function of \(r+s\). If we set \(f(\varrho)=r+s=\sigma\), then \(\surd\varphi'(\varrho)=\frac{d\sigma}{d\log\varrho}\), and consequently \(m=-\tfrac{1}{2}\,\dfrac{d\log\frac{d\varrho}{d\sigma}}{d\sigma}\).

With \textls{Poisson's} assumption \(\varphi(\varrho)=aa\varrho^k\), we have
\[
f(\varrho)=\frac{2a\surd k}{k-1}\,\varrho^{\frac{k-1}{2}}+\text{const.}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0177}{VIII}{161}\WHead{R}{161}{of Finite Amplitude.}\WSig{\textsc{Riemann}'s collected mathematical works.}{11}}%
\Folio{R-0177}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0177}{161}}%
\noindent and if we choose zero for the arbitrary constant,
\begin{gather*}
\sqrt{\varphi'(\varrho)}+u=\frac{k+1}{2}\,r+\frac{k-3}{2}\,s,\ \sqrt{\varphi'(\varrho)}-u=\frac{k-3}{2}\,r+\frac{k+1}{2}\,s\\
m=\Bigl(\tfrac{1}{2}-\frac{1}{k-1}\Bigr)\frac{1}{\sigma}=\frac{k-3}{2\,(k-1)\,(r+s)}.
\end{gather*}
Assuming \textls{Boyle's} law \(\varphi(\varrho)=aa\varrho\), we get
\begin{gather*}
f(\varrho)=a\log\varrho\\
\sqrt{\varphi'(\varrho)}+u=r-s+a,\ \sqrt{\varphi'(\varrho)}-u=s-r+a\\
m=-\frac{1}{2a},
\end{gather*}
values that follow from those above if we subtract the constant \(\frac{2a\surd k}{k-1}\) from \(f(\varrho)\), and thus \(\frac{a\surd k}{k-1}\) from \(r\) and \(s\), and then set \(k=1\).

We can introduce \(r\) and \(s\) as independently variable quantities, however, only when the determinant of these functions of \(x\) and \(t\), which is \(=2\sqrt{\varphi'(\varrho)}\,\frac{\partial r}{\partial x}\,\frac{\partial s}{\partial x}\), does not vanish, that is, only when \(\frac{\partial r}{\partial x}\) and \(\frac{\partial s}{\partial x}\) are both different from zero.

If \(\frac{\partial r}{\partial x}=0\), it follows from (1) that \(dr=0\), and from (2) that \(x-(u-\surd\varphi'(\varrho))\,t\) is \(=\) a function of \(s\). Thus even then the expression (3) is an exact differential, and \(w\) is a function of \(s\) alone.

For similar reasons, if \(\frac{\partial s}{\partial x}=0\), then \(s\) is constant in \(t\) as well, and \(x-(u+\surd\varphi'(\varrho))\,t\) and \(w\) are functions of \(r\).

Finally, if \(\frac{\partial r}{\partial x}\) and \(\frac{\partial s}{\partial x}\) are both \(=0\), then by the differential equations \(r\), \(s\), and \(w\) are constants.

\begin{center}3.\end{center}

To solve the problem, we must now first determine \(w\) as a function of \(r\) and \(s\) so that it satisfies the differential equation
\[
\frac{\partial^2 w}{\partial r\,\partial s}-m\Bigl(\frac{\partial w}{\partial r}+\frac{\partial w}{\partial s}\Bigr)=0\tag*{(1)}
\]
and the initial conditions. This determines it up to a constant, which can obviously be added to it arbitrarily.

Where and when a definite value of \(r\) meets a definite value of \(s\) is then given by the equation%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0178}{VIII}{162}\WHead{L}{162}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0178}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0178}{162}}%
\[
(x-(u+\sqrt{\varphi'(\varrho)})\,t)\,dr-(x-(u-\sqrt{\varphi'(\varrho)})\,t)\,ds=dw,\tag*{(2)}
\]
and from there we finally find \(u\) and \(\varrho\) as functions of \(x\) and \(t\) by also using the equations
\[
f(\varrho)+u=2r,\quad f(\varrho)-u=2s.\tag*{(3)}
\]

In fact, unless \(dr\) or \(ds\) is zero over a finite interval, so that \(r\) or \(s\) is constant, the equations
\begin{align*}
x-(u+\sqrt{\varphi'(\varrho)})\,t&=\frac{\partial w}{\partial r},\tag*{(4)}\\
x-(u-\sqrt{\varphi'(\varrho)})\,t&=-\frac{\partial w}{\partial s},\tag*{(5)}
\end{align*}
follow from (2), and combining them with (3) gives \(u\) and \(\varrho\) expressed in terms of \(x\) and \(t\).

But if \(r\) initially has the same value \(r'\) over a finite interval, that interval gradually advances toward larger values of \(x\). Within this domain, where \(r=r'\), we cannot then deduce the value of \(x-(u+\sqrt{\varphi'(\varrho)})\,t\) from equation (2), since \(dr=0\); and indeed the question where and when this value \(r'\) meets a definite value of \(s\) then admits no definite answer. Equation (4) then holds only at the limits of this domain and tells us between which values of \(x\) the constant value \(r'\) of \(r\) occurs at a given time, or for what length of time \(r\) retains this value at a given place. Between these limits \(u\) and \(\varrho\) are determined as functions of \(x\) and \(t\) by equations (3) and (5). We find these functions in much the same way when \(s\) has the value \(s'\) in a finite domain while \(r\) varies, and also when \(r\) and \(s\) are both constant. In the latter case they take constant values given by (3) between certain limits determined by (4) and (5).

\begin{center}4.\end{center}

Before we undertake to integrate equation (1) of the preceding article, it seems best to set out a few considerations that do not depend on carrying out this integration. The only assumption we need here about the function \(\varphi(\varrho)\) is that its derivative does not decrease as \(\varrho\) increases, which is surely always the case in reality; and we note at once a fact that we will use several times in the next article, namely that under this assumption%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0179}{VIII}{163}\WHead{R}{163}{of Finite Amplitude.}\WSig{}{11*}}%
\Folio{R-0179}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0179}{163}}%
\[
\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}=\int\limits_0^1\varphi'(\alpha\varrho_1+(1-\alpha)\varrho_2)\,d\alpha,
\]
when only one of the quantities \(\varrho_1\) and \(\varrho_2\) changes, either remains constant or increases and decreases with that quantity. It also follows that the value of this expression always lies between \(\varphi'(\varrho_1)\) and \(\varphi'(\varrho_2)\).

We first consider the case where the initial disturbance of equilibrium is confined to a finite domain bounded by the inequalities \(a<x<b\), so that outside it \(u\) and \(\varrho\), and hence also \(r\) and \(s\), are constant; let us denote the values of these quantities for \(x<a\) by appending the subscript 1, and those for \(x>b\) by appending the subscript 2. By Art.~1 the domain in which \(r\) varies moves gradually forward, its rear boundary moving at the velocity \(\sqrt{\varphi'(\varrho_1)}+u_1\), while the front boundary of the domain in which \(s\) varies moves backward at the velocity \(\sqrt{\varphi'(\varrho_2)}-u_2\). After a time
\[
\frac{b-a}{\sqrt{\varphi'(\varrho_1)}+\sqrt{\varphi'(\varrho_2)}+u_1-u_2}
\]
the two domains therefore separate, and a space forms between them in which \(s=s_2\) and \(r=r_1\), so that the gas particles are again in equilibrium. Thus two waves traveling in opposite directions issue from the place first disturbed. In the forward-moving wave \(s=s_2\); thus a definite value \(\varrho\) of the density is always associated with the velocity \(u=f(\varrho)-2s_2\), and the two values advance at the constant velocity
\[
\sqrt{\varphi'(\varrho)}+u=\sqrt{\varphi'(\varrho)}+f(\varrho)-2s_2.
\]
In the backward-moving wave, by contrast, the velocity \(-f(\varrho)+2r_1\) is associated with the density \(\varrho\), and the two values move backward at the velocity \(\sqrt{\varphi'(\varrho)}+f(\varrho)-2r_1\). The velocity of propagation is greater for greater densities, since both \(\surd\varphi'(\varrho)\) and \(f(\varrho)\) increase with \(\varrho\).

If we picture \(\varrho\) as the ordinate of a curve with abscissa \(x\), every point of this curve moves parallel to the axis of abscissas at a constant velocity, and the greater its ordinate, the greater that velocity. It is easy to see that under this law points with greater ordinates would eventually overtake points ahead of them with smaller ordinates, so that more than one value of \(\varrho\) would correspond to a single value of \(x\). Since in reality%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0180}{VIII}{164}\WHead{L}{164}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0180}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0180}{164}}%
this cannot happen, something must intervene to make this law cease to hold. Indeed, the differential equations were derived on the assumption that \(u\) and \(\varrho\) are continuous functions of \(x\) and have finite derivatives; but this assumption ceases to be satisfied as soon as the density curve becomes perpendicular to the axis of abscissas at any point, and from that instant on a discontinuity appears in this curve, so that a greater value of \(\varrho\) follows immediately after a smaller one. This case will be considered in the next article.

Thus as they advance the compression waves, that is, the parts of the wave in which the density decreases in the direction of propagation, grow narrower and narrower and finally turn into compression shocks; the width of the rarefaction waves, on the other hand, keeps increasing in proportion to time.

At least if we assume \textls{Poisson's} (or \textls{Boyle's}) law, it is easy to show that even when the initial disturbance of equilibrium is not confined to a finite domain, compression shocks must always form in the course of the motion, apart from quite special cases. On this assumption the velocity at which a value of \(r\) advances is
\[
\frac{k+1}{2}\,r+\frac{k-3}{2}\,s;
\]
greater values will therefore move at greater velocities on average, and a greater value \(r'\) must eventually catch up with a smaller value \(r''\) ahead of it, unless the value of \(s\) that \(r''\) meets is on average less by
\[
(r'-r'')\,\frac{1+k}{3-k}
\]
than the value that \(r'\) meets at the same time. In that case \(s\) would become negatively infinite for a positively infinite \(x\), and so for \(x=+\infty\) the velocity would become \(u=+\infty\) (or, with \textls{Boyle's} law, the density might instead become infinitely small). Except in special cases, then, a value of \(r\) greater by a finite quantity must always end up immediately behind a smaller one; consequently, as \(\frac{\partial r}{\partial x}\) becomes infinite, the differential equations must cease to hold and forward-moving compression shocks must form. In the same way, backward-moving compression shocks will almost always form as \(\frac{\partial s}{\partial x}\) becomes infinite.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0181}{VIII}{165}\WHead{R}{165}{of Finite Amplitude.}}%
\Folio{R-0181}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0181}{165}}%
To determine the times and places at which \(\frac{\partial r}{\partial x}\) or \(\frac{\partial s}{\partial x}\) becomes infinite and sudden compressions begin, we introduce the function \(w\) into equations (1) and (2) of Art. 2 and get
\[
\begin{aligned}
&\frac{\partial r}{\partial x}\biggl(\frac{\partial^2 w}{\partial r^2}+\biggl(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho}+1\biggr)\,t\biggr)=1,\\
&\frac{\partial s}{\partial x}\biggl(-\frac{\partial^2 w}{\partial s^2}-\biggl(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho}+1\biggr)\,t\biggr)=1.
\end{aligned}
\]

\begin{center}
5.
\end{center}

Since sudden compressions almost always occur even when density and velocity initially vary continuously everywhere, we must now find the laws that govern the advance of compression shocks.

Suppose that at time \(t\) there is a jump in \(u\) and \(\varrho\) at \(x=\xi\). To denote the values of these quantities and of those that depend on them at \(x=\xi-0\) we append the index 1, and at \(x=\xi+0\) the index 2. Let \(v_1\) and \(v_2\) denote the relative velocities with which the gas moves with respect to the place of discontinuity, \(u_1-\frac{d\xi}{dt}\), \(u_2-\frac{d\xi}{dt}\). The mass that passes in the positive direction through an element \(\omega\) of the plane where \(x=\xi\) in the element of time \(dt\) is then \(=v_1\varrho_1\omega\,dt=v_2\varrho_2\omega\,dt\); the force impressed on it is \((\varphi(\varrho_1)-\varphi(\varrho_2))\,\omega\,dt\), and the resulting increase in velocity is \(v_2-v_1\). We therefore have
\[
(\varphi(\varrho_1)-\varphi(\varrho_2))\,\omega\,dt=(v_2-v_1)\,v_1\,\varrho_1\,\omega\,dt\quad\text{and}\quad v_1\varrho_1=v_2\varrho_2,
\]
from which it follows that \(v_1=\mp\sqrt{\frac{\varrho_2}{\varrho_1}\,\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}}\), and so
\[
\frac{d\xi}{dt}=u_1\pm\sqrt{\frac{\varrho_2}{\varrho_1}\,\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}}=u_2\pm\sqrt{\frac{\varrho_1}{\varrho_2}\,\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}}.\tag*{(1)}
\]

For a compression shock, \(\varrho_2-\varrho_1\) must have the same sign as \(v_1\) and \(v_2\), negative for a forward-moving shock and positive for a backward-moving one. In the former case the upper signs apply and \(\varrho_1\) is greater than \(\varrho_2\); therefore, on the assumption about the function \(\varphi(\varrho)\) made at the beginning of the preceding article,
\[
u_1+\sqrt{\varphi'(\varrho_1)}>\frac{d\xi}{dt}>u_2+\sqrt{\varphi'(\varrho_2)},\tag*{(2)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0182}{VIII}{166}\WHead{L}{166}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0182}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0182}{166}}%
\noindent and so the place of discontinuity advances more slowly than the values of \(r\) that follow it and faster than those ahead of it. Thus at each instant \(r_1\) and \(r_2\) are determined by the differential equations that hold on the two sides of the place of discontinuity. Since the values of \(s\) move backward at the velocity \(\sqrt{\varphi'(\varrho)}-u\), the same holds for \(s_2\), and hence for \(\varrho_2\) and \(u_2\), but not for \(s_1\). The values of \(s_1\) and \(\frac{d\xi}{dt}\) are uniquely determined from \(r_1\), \(\varrho_2\), and \(u_2\) by equations (1). Indeed, only one value of \(\varrho_1\) satisfies the equation
\[
2\,(r_1-r_2)=f(\varrho_1)-f(\varrho_2)+\sqrt{\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2}};\tag*{(3)}
\]
for as \(\varrho_1\) increases from \(\varrho_2\) to infinity, the right-hand side takes each positive value just once, since \(f(\varrho_1)\) and the two factors
\[
\sqrt{\frac{\varrho_1}{\varrho_2}}-\sqrt{\frac{\varrho_2}{\varrho_1}}\quad\text{and}\quad\sqrt{\frac{\varphi(\varrho_1)-\varphi(\varrho_2)}{\varrho_1-\varrho_2}},
\]
into which the last term can be split all increase throughout, except that the latter factor alone may remain constant. But once \(\varrho_1\) is determined, equations (1) obviously give completely determined values for \(u_1\) and \(\frac{d\xi}{dt}\).

Much the same holds for a backward-moving compression shock.

\begin{center}
6.
\end{center}

We have just found that in a traveling compression shock the values of \(u\) and \(\varrho\) on the two sides always satisfy the equation
\[
(u_1-u_2)^2=\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\varrho_2}.
\]
The question now is what happens when, at a given time and at a given place, arbitrarily given discontinuities are present. Then, depending on the values of \(u_1\), \(\varrho_1\), \(u_2\), \(\varrho_2\), there may issue from this place either two compression shocks traveling in opposite directions, or one traveling forward, or one traveling backward, or finally no compression shock, in which case the motion proceeds according to the differential equations.

If we mark with a prime the values that \(u\) and \(\varrho\) take behind or between the compression shocks at the first instant of their advance, then in the first case \(\varrho'>\varrho_1\) and \(>\varrho_2\), and we have%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0183}{VIII}{167}\WHead{R}{167}{of Finite Amplitude.}}%
\Folio{R-0183}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0183}{167}}%
\[
\begin{aligned}
u_1-u'&=\sqrt{\frac{(\varrho'-\varrho_1)\,(\varphi(\varrho')-\varphi(\varrho_1))}{\varrho'\varrho_1}},\\
u'-u_2&=\sqrt{\frac{(\varrho'-\varrho_2)\,(\varphi(\varrho')-\varphi(\varrho_2))}{\varrho'\varrho_2}},
\end{aligned}\tag*{(1)}
\]

\[
\begin{aligned}
u_1-u_2&=\sqrt{\frac{(\varrho'-\varrho_1)\,(\varphi(\varrho')-\varphi(\varrho_1))}{\varrho'\varrho_1}}\\
&{}+\sqrt{\frac{(\varrho'-\varrho_2)\,(\varphi(\varrho')-\varphi(\varrho_2))}{\varrho'\varrho_2}}.
\end{aligned}\tag*{(2)}
\]
Since both terms on the right-hand side of (2) increase as \(\varrho'\) increases, \(u_1-u_2\) must therefore be positive and
\[
(u_1-u_2)^2>\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2};
\]
conversely, if these conditions hold, there is always one and only one pair of values of \(u'\) and \(\varrho'\) satisfying equations (1).

For the last case to occur, and thus for the motion to be determined according to the differential equations, it is necessary and sufficient that \(r_1\leqq r_2\) and \(s_1\geqq s_2\), hence that \(u_1-u_2\) be negative and \((u_1-u_2)^2\geqq(f(\varrho_1)-f(\varrho_2))^2\). The values \(r_1\) and \(r_2\), \(s_1\) and \(s_2\), then separate as they advance, since the value ahead advances at a greater velocity, so that the discontinuity disappears.

If neither the former conditions nor the latter are satisfied, \textls{one} compression shock satisfies the initial values, traveling forward or backward according as \(\varrho_1\) is greater or less than \(\varrho_2\).

In fact, if \(\varrho_1>\varrho_2\), then
\[
2\,(r_1-r_2)\quad\text{or}\quad f(\varrho_1)-f(\varrho_2)+u_1-u_2
\]
is positive---because \((u_1-u_2)^2<(f(\varrho_1)-f(\varrho_2))^2\)---and at the same time
\[
\leqq f(\varrho_1)-f(\varrho_2)+\sqrt{\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2}},
\]
because
\[
(u_1-u_2)^2\leqq\frac{(\varrho_1-\varrho_2)\,(\varphi(\varrho_1)-\varphi(\varrho_2))}{\varrho_1\,\varrho_2};
\]
so for the density \(\varrho'\) behind the compression shock we can find a value satisfying condition (3) of the preceding article, and this value is \(\leqq\varrho_1\). Consequently, since \(s'=f(\varrho')-r_1\), \(s_1=f(\varrho_1)-r_1\), we also have \(s'\leqq s_1\), so that the motion behind the compression shock can proceed according to the differential equations.

The other case, when \(\varrho_1<\varrho_2\), is obviously not essentially different from this one.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0184}{VIII}{168}\WHead{L}{168}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0184}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0184}{168}}%
\begin{center}7.\end{center}

To illustrate what we have done so far with a simple example in which we can determine the motion by the means we already have, let us assume that pressure and density are related by \textls{Boyle's} law and that initially the density and velocity change by a jump at \(x = 0\), but are constant on both sides of that point.

From what precedes we must then distinguish four cases.

I. If \(u_1 - u_2 > 0\), so that the two masses of gas move toward one another, and \(\left(\frac{u_1 - u_2}{a}\right)^2 > \frac{(\varrho_1 - \varrho_2)^2}{\varrho_1\,\varrho_2}\), then two compression shocks running in opposite directions form. By Art. 6 (1), if we denote \(\sqrt[4]{\frac{\varrho_1}{\varrho_2}}\) by \(\alpha\) and the positive root of the equation
\[ \frac{u_1 - u_2}{a\left(\alpha + \frac{1}{\alpha}\right)} = \theta - \frac{1}{\theta} \]
by \(\theta\), the density between the compression shocks is \(\varrho' = \theta\theta\sqrt{\varrho_1\varrho_2}\), and by Art. 5 (1) we have for the forward-moving compression shock
\[ \frac{d\xi}{dt} = u_2 + a\alpha\theta = u' + \frac{a}{\alpha\theta}; \]
for the backward-moving one,
\[ \frac{d\xi}{dt} = u_1 - a\,\frac{\theta}{\alpha} = u' - a\,\frac{\alpha}{\theta}. \]
Thus after time \(t\) has elapsed, if
\[ \left(u_1 - a\,\frac{\theta}{\alpha}\right) t < x < (u_2 + a\alpha\theta)\, t, \]
the values of the velocity and density are \(u'\) and \(\varrho'\), for a smaller \(x\) they are \(u_1\) and \(\varrho_1\), and for a larger one \(u_2\) and \(\varrho_2\).

II. If \(u_1 - u_2 < 0\), so that the masses of gas move apart, and at the same time
\[ \left(\frac{u_1 - u_2}{a}\right)^2 \geqq \left(\log\frac{\varrho_1}{\varrho_2}\right)^2, \]
two gradually widening rarefaction waves issue from the boundary in opposite directions. By Art. 4, between them \(r = r_1\), \(s = s_2\), \(u = r_1 - s_2\). In the forward-moving wave, \(s = s_2\) and \(x - (u + a)\, t\) is a function of \(r\), whose value from the initial values \(t = 0\), \(x = 0\) comes out to be \(= 0\); for the backward-moving wave, by contrast, we have \(r = r_1\) and \(x - (u - a)\, t = 0\). Thus the first equation for determining \(u\) and \(\varrho\) is as follows: if%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0185}{VIII}{169}\WHead{R}{169}{of Finite Amplitude.}}%
\Folio{R-0185}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0185}{169}}%
\[ (r_1 - s_2 + a)\, t < x < (u_2 + a)\, t,\quad u = -a + \frac{x}{t}; \]
for smaller values of \(x\), \(r = r_1\), and for larger ones \(r = r_2\). For the other equation: if
\[ (u_1 - a)\, t < x < (r_1 - s_2 - a)\, t,\quad u = a + \frac{x}{t}; \]
for a smaller \(x\), \(s = s_1\), and for a larger one \(s = s_2\).

III. If neither of these two cases occurs and \(\varrho_1 > \varrho_2\), a backward-moving rarefaction wave and a forward-moving compression shock form. For the latter we find from Art. 5 (3), if \(\theta\) denotes the root of the equation
\[ \frac{2\,(r_1 - r_2)}{a} = 2\log\theta + \theta - \frac{1}{\theta}, \]
that \(\varrho' = \theta\theta\varrho_2\), and from Art. 5 (1) that
\[ \frac{d\xi}{dt} = u_2 + a\theta = u' + \frac{a}{\theta}. \]
Thus after time \(t\) has elapsed, ahead of the compression shock, that is, if \(x > (u_2 + a\theta)\, t\), we have \(u = u_2\), \(\varrho = \varrho_2\); behind the compression shock, however, we have \(r = r_1\) and in addition, if
\[ (u_1 - a)\, t < x < (u' - a)\, t,\quad u = a + \frac{x}{t}; \]
for a smaller \(x\), \(u = u_1\), and for a larger one \(u = u'\).

IV. Finally, if neither of the first two cases occurs and \(\varrho_1 < \varrho_2\), the motion proceeds just as in III, only in the opposite direction.

\begin{center}8.\end{center}

To solve our problem in general, we must, by Art. 3, determine the function \(w\) so that it satisfies the differential equation
\[ \tag*{(1)} \frac{\partial^2 w}{\partial r\,\partial s} - m\left(\frac{\partial w}{\partial r} + \frac{\partial w}{\partial s}\right) = 0 \]
and the initial conditions.

If we rule out the occurrence of discontinuities, then by Art. 1 the place and time, or the values of \(x\) and \(t\) for which a definite value \(r'\) of \(r\) meets a definite value \(s'\) of \(s\), are obviously completely determined if the initial values of \(r\) and \(s\) are given over the interval between the positions with the two values \(r'\) of \(r\) and \(s'\) of \(s\), and if equations (3) of Art. 1 hold everywhere in the domain of quantities \((S)\), which for each value of \(t\) comprises the values of \(x\) lying between the two at which \(r = r'\) and \(s = s'\). Thus the value%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0186}{VIII}{170}\WHead{L}{170}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0186}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0186}{170}}%
of \(w\) for \(r = r'\), \(s = s'\) is also completely determined if \(w\) satisfies differential equation (1) everywhere in the domain of quantities \((S)\), if for the initial values of \(r\) and \(s\) the values of \(\frac{\partial w}{\partial r}\) and \(\frac{\partial w}{\partial s}\), and so, up to an additive constant, those of \(w\) as well, are given, and if that constant has been chosen arbitrarily. For these conditions are equivalent to those above. From Art. 3 it also follows that although \(\frac{\partial w}{\partial r}\) takes different values on the two sides of a value \(r''\) of \(r\) when this value occurs over a finite interval, it varies continuously with \(s\) everywhere; likewise \(\frac{\partial w}{\partial s}\) varies continuously with \(r\), while the function \(w\) itself varies continuously everywhere both with \(r\) and with \(s\).

With these preparations we can now turn to solving our problem, to finding the value of \(w\) for two arbitrary values, \(r'\) and \(s'\), of \(r\) and \(s\).

To picture this, think of \(x\) and \(t\) as the abscissa and ordinate of a point in a plane, and draw in this plane the curves on which \(r\) has constant values and those on which \(s\) has constant values. Let the former curves be denoted by \((r)\) and the latter by \((s)\), and take the direction in which \(t\) increases as positive on them. The domain of quantities \((S)\) is then represented by a portion of the plane bounded by the curve \((r')\), the curve \((s')\), and the part of the axis of abscissas lying between them; the problem is to determine the value of \(w\) at the intersection of the first two from the values given on the last line. Let us generalize the problem a little further and assume that, instead of being bounded by this last line, the domain of quantities \((S)\) is bounded by an arbitrary curve \(c\) that intersects none of the curves \((r)\) and \((s)\) more than once, and that for the pairs of values of \(r\) and \(s\) belonging to this curve the values of \(\frac{\partial w}{\partial r}\) and \(\frac{\partial w}{\partial s}\) are given. As the solution will show, even then these values of \(\frac{\partial w}{\partial r}\) and \(\frac{\partial w}{\partial s}\) are subject only to the condition that they vary continuously with position on the curve, but can otherwise be chosen arbitrarily, whereas these values would not be independent of one another if the curve \(c\) intersected one of the curves \((r)\) or \((s)\) more than once.

To determine functions that are to satisfy linear partial differential equations and linear boundary conditions, we can use much the same procedure as when, to solve%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0187}{VIII}{171}\WHead{R}{171}{of Finite Amplitude.}}%
\Folio{R-0187}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0187}{171}}%
a system of linear equations, we multiply all the equations by undetermined factors, add them, and then choose the factors so that all but one of the unknown quantities drop out of the sum.

Imagine the portion \((S)\) of the plane cut by the curves \((r)\) and \((s)\) into infinitely small parallelograms, and denote by \(\delta r\) and \(\delta s\) the changes in the quantities \(r\) and \(s\) when the elements of the curves that form the sides of these parallelograms are traversed in the positive direction; let \(v\) further denote an arbitrary function of \(r\) and \(s\), continuous everywhere and with continuous derivatives. In consequence of equation (1) we then have
\[ \tag*{(2)} 0 = \int v\left(\frac{\partial^2 w}{\partial r\,\partial s} - m\left(\frac{\partial w}{\partial r} + \frac{\partial w}{\partial s}\right)\right)\delta r\,\delta s \]
with the integral taken over the whole domain of quantities \((S)\). We must now collect the terms on the right-hand side of this equation according to the unknowns, that is, here, transform the integral by integration by parts so that besides known quantities it contains only the function sought, not its derivatives. When we carry out this operation, the integral first splits into the integral over \((S)\)
\[ \int w\left(\frac{\partial^2 v}{\partial r\,\partial s} + \frac{\partial mv}{\partial r} + \frac{\partial mv}{\partial s}\right)\delta r\,\delta s \]
and a single integral which, since \(\frac{\partial w}{\partial r}\) varies continuously with \(s\), \(\frac{\partial w}{\partial s}\) with \(r\), and \(w\) with both quantities, extends only over the boundary of \((S)\). If \(dr\) and \(ds\) denote the changes in \(r\) and \(s\) along an element of the boundary when the boundary is traversed in a direction that stands to the inward direction as the positive direction on the curves \((r)\) stands to the positive direction on the curves \((s)\), then for this boundary integral we have
\[ = -\int\left(v\left(\frac{\partial w}{\partial s} - mw\right) ds + w\left(\frac{\partial v}{\partial r} + mv\right) dr\right). \]

The integral along the whole boundary of \(S\) is the sum of the integrals along the curves \(c\), \((s')\), \((r')\) that form this boundary, that is, if their points of intersection are denoted by \((c,\, r')\), \((c,\, s')\), \((r',\, s')\),
\[ = \int\limits_{c,\,r'}^{c,\,s'} + \int\limits_{c,\,s'}^{r',\,s'} + \int\limits_{s',\,r'}^{c,\,r'}. \]
Of these three parts, the first contains only known quantities apart from the function \(v\); the second, since \(ds = 0\) there, contains only%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0188}{VIII}{172}\WHead{L}{172}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0188}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0188}{172}}%
the unknown function \(w\) itself, not its derivatives; but the third part can be transformed by integration by parts into
\[
(vw)_{r',s'} - (vw)_{c,r'} + \int\limits_{s',r'}^{c,r'} w\left(\frac{\partial v}{\partial s} + mv\right) ds,
\]
so that it too contains only the function \(w\) sought.

After these transformations, equation (2) obviously gives the value of the function \(w\) at the point \((r', s')\) in terms of known quantities if we determine the function \(v\) by the following conditions:
\[
\tag*{(3)}
\begin{array}{@{}l@{\ }l@{}}
\text{1) everywhere in }S\text{:} & \dfrac{\partial^2 v}{\partial r\,\partial s} + \dfrac{\partial mv}{\partial r} + \dfrac{\partial mv}{\partial s} = 0\\[2.5ex]
\text{2) for }r = r'\text{:} & \dfrac{\partial v}{\partial s} + mv = 0\\[2.5ex]
\text{3) for }s = s'\text{:} & \dfrac{\partial v}{\partial r} + mv = 0\\[2.5ex]
\multicolumn{2}{@{}l@{}}{\text{4) for }r = r',\ s = s'\text{: }v = 1.}
\end{array}
\]
We then have
\[
\tag*{(4)}
w_{r',s'} = (vw)_{c,r'} + \int\limits_{c,r'}^{c,s'}\left(v\left(\frac{\partial w}{\partial s} - mw\right) ds + w\left(\frac{\partial v}{\partial r} + mv\right) dr\right).
\]

\begin{center}
9.
\end{center}

By the procedure we have just used, the problem of finding a function \(w\) that satisfies a linear differential equation and linear boundary conditions is reduced to a similar but much simpler problem for another function \(v\); the easiest way to find this function is usually to treat a special case of the first problem by \textls{Fourier's} method. Here we must content ourselves with merely sketching this calculation and proving the result in another way. \WMark{(\textsuperscript{1})}

If in equation (1) of the preceding article we introduce \(\sigma = r + s\) and \(u = r - s\) as independently variable quantities in place of \(r\) and \(s\), and choose for the curve \(c\) a curve on which \(\sigma\) is constant, we can treat the problem by \textls{Fourier's} rules. Comparing the result with equation (4) of the preceding article, and setting \(r' + s' = \sigma'\), \(r' - s' = u'\), we find%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0189}{VIII}{173}\WHead{R}{173}{of Finite Amplitude.}}%
\Folio{R-0189}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0189}{173}}%
\[
v = \frac{2}{\pi}\int\limits_0^\infty \cos\mu\,(u - u')\,\frac{d\varrho}{d\sigma}\,\bigl(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma)\bigr)\,d\mu,
\]
where \(\psi_1(\sigma)\) and \(\psi_2(\sigma)\) denote two particular solutions of the differential equation \(\psi'' - 2m\psi' + \mu\mu\psi = 0\) chosen so that
\[
\psi_1\psi_2' - \psi_2\psi_1' = \frac{d\sigma}{d\varrho}.
\]

Assuming \textls{Poisson's} law, for which \(m = \left(\frac{1}{2} - \frac{1}{k-1}\right)\frac{1}{\sigma}\), we can express \(\psi_1\) and \(\psi_2\) by definite integrals, so that we get a triple integral for \(v\), which reduces to
\[
v = \left(\frac{r' + s'}{r + s}\right)^{\frac{1}{2} - \frac{1}{k-1}} F\left(\frac{3}{2} - \frac{1}{k-1},\ \frac{1}{k-1} - \frac{1}{2},\ 1,\ -\frac{(r - r')\,(s - s')}{(r + s)\,(r' + s')}\right).
\]

It is now easy to prove this expression correct by showing that it does indeed satisfy conditions (3) of the preceding article.

If we set \(v = e^{-\int\limits_{\sigma'}^{\sigma} m\,d\sigma}\,y\), these conditions become, for \(y\),
\[
\frac{\partial^2 y}{\partial r\,\partial s} + \left(\frac{dm}{d\sigma} - mm\right) y = 0
\]
and \(y = 1\) both for \(r = r'\) and for \(s = s'\). Now with \textls{Poisson's} assumption we can satisfy these conditions by taking \(y\) to be a function of \(z = -\frac{(r - r')\,(s - s')}{(r + s)\,(r' + s')}\). For if we denote \(\frac{1}{2} - \frac{1}{k-1}\) by \(\lambda\), then \(m = \frac{\lambda}{\sigma}\), so that \(\frac{dm}{d\sigma} - mm = -\frac{\lambda + \lambda^2}{\sigma^2}\) and
\[
\frac{\partial^2 y}{\partial s\,\partial r} = \frac{1}{\sigma^2}\left(\frac{d^2 y}{d\log z^2}\left(1 - \frac{1}{z}\right) + \frac{dy}{d\log z}\right).
\]
Hence \(v = \left(\frac{\sigma'}{\sigma}\right)^{\lambda} y\), and \(y\) is a solution of the differential equation
\[
(1 - z)\,\frac{d^2 y}{d\log z^2} - z\,\frac{dy}{d\log z} + (\lambda + \lambda^2)\,zy = 0,
\]
or, in the notation introduced in my paper on \textls{Gauss's} series, a function
\[
P\left(\begin{matrix} 0 & -\lambda & 0\\ 0 & 1 + \lambda & 0 \end{matrix}\;\; z\right),
\]
specifically the particular solution that equals 1 for \(z = 0\).

By the principles of transformation developed in that paper, \(y\) can be expressed not only in terms of the functions \(P(0, 2\lambda + 1, 0)\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0190}{VIII}{174}\WHead{L}{174}{VIII. On the Propagation of Plane Air Waves}}%
\Folio{R-0190}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0190}{174}}%
but also in terms of the functions \(P(\frac{1}{2}, 0, \lambda + \frac{1}{2})\), \(P(0, \lambda + \frac{1}{2}, \lambda + \frac{1}{2})\); we thus get a great many representations of \(y\) by hypergeometric series and definite integrals, of which we record here only the following
\[
\begin{aligned}
&y = F(1 + \lambda, -\lambda, 1, z) = (1 - z)^{\lambda}\,F\left(-\lambda, -\lambda, 1, \frac{z}{z - 1}\right)\\
&\qquad\qquad\quad = (1 - z)^{-1-\lambda}\,F\left(1 + \lambda, 1 + \lambda, 1, \frac{z}{z - 1}\right),
\end{aligned}
\]
which suffice in all cases.

To derive the results for \textls{Boyle's} law from these results for \textls{Poisson's} law, we must, by Art. 2, subtract \(\frac{a\sqrt{k}}{k-1}\) from the quantities \(r\), \(s\), \(r'\), \(s'\) and then let \(k\) become 1. This gives \(m = -\frac{1}{2a}\) and
\[
v = e^{\frac{1}{2a}(r - r' + s - s')}\sum_0^\infty \frac{(r - r')^n\,(s - s')^n}{n!\;n!\;(2a)^{2n}}.
\]

\begin{center}
10.
\end{center}

If we substitute the expression for \(v\) found in the preceding article into equation (4) of Art. 8, we get the value of \(w\) for \(r = r'\), \(s = s'\) expressed in terms of the values of \(w\), \(\frac{\partial w}{\partial r}\), and \(\frac{\partial w}{\partial s}\) on the curve \(c\); but since in our problem only \(\frac{\partial w}{\partial r}\) and \(\frac{\partial w}{\partial s}\) are ever given directly on this curve, and \(w\) would first have to be found from them by a quadrature, it is best to rewrite the expression for \(w_{r',s'}\) so that only the derivatives of \(w\) occur under the integral sign.

Denote the integrals of the expressions \(-mvds + \left(\frac{\partial v}{\partial r} + mv\right) dr\) and \(\left(\frac{\partial v}{\partial s} + mv\right) ds - mvdr\), which are exact differentials by the equation
\[
\frac{\partial^2 v}{\partial r\,\partial s} + \frac{\partial mv}{\partial r} + \frac{\partial mv}{\partial s} = 0,
\]
by \(P\) and \(\varSigma\), and denote by \(\omega\) the integral of \(Pdr + \varSigma ds\), which is also an exact differential since \(\frac{\partial P}{\partial s} = -mv = \frac{\partial \varSigma}{\partial r}\).

Now if we fix the constants of integration in these integrals so that \(\omega\), \(\frac{\partial\omega}{\partial r}\), and \(\frac{\partial\omega}{\partial s}\) vanish for \(r = r'\), \(s = s'\), then \(\omega\) satisfies the equations \(\frac{\partial\omega}{\partial r} + \frac{\partial\omega}{\partial s} + 1 = v\), \(\frac{\partial^2\omega}{\partial r\,\partial s} = -mv\) and, both for%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0191}{VIII}{175}\WHead{R}{175}{of Finite Amplitude.}}%
\Folio{R-0191}{Works\enspace / \enspace VIII}{rie-contents}{\PrintNumber{R-0191}{175}}%
\(r = r'\) and for \(s = s'\), the equation \(\omega = 0\); incidentally, it is completely determined by this boundary condition and the differential equation
\[
\frac{\partial^2\omega}{\partial r\,\partial s} + m\left(\frac{\partial\omega}{\partial r} + \frac{\partial\omega}{\partial s} + 1\right) = 0.
\]

If we now introduce the function \(\omega\) in place of \(v\) in the expression for \(w_{r',s'}\), we can use integration by parts to put it in the form
\[
\tag*{(1)}
w_{r',s'} = w_{c,r'} + \int\limits_{c,r'}^{c,s'}\left(\left(\frac{\partial\omega}{\partial s} + 1\right)\frac{\partial w}{\partial s}\,ds - \frac{\partial\omega}{\partial r}\,\frac{\partial w}{\partial r}\,dr\right).
\]

To determine the motion of the gas from its initial state, we must take for \(c\) the curve on which \(t = 0\); on this curve we then have \(\frac{\partial w}{\partial r} = x\), \(\frac{\partial w}{\partial s} = -x\), and one more integration by parts gives
\[
w_{r',s'} = w_{c,r'} + \int\limits_{c,r'}^{c,s'}(\omega\,dx - x\,ds),
\]
and hence, by Art. 3, (4) and (5),
\[
\tag*{(2)}
\begin{aligned}
\left(x - \left(\sqrt{\varphi'(\varrho)} + u\right) t\right)_{r',s'} &= x_{r'} + \int\limits_{x_{r'}}^{x_{s'}}\Sic{27}\frac{\partial\omega}{\partial r'}\,dx\\[1ex]
\left(x + \left(\sqrt{\varphi'(\varrho)} - u\right) t\right)_{r',s'} &= x_{s'} - \int\limits_{x_{r'}}^{x_{s'}}\frac{\partial\omega}{\partial s'}\,dx.
\end{aligned}
\]
But these equations (2) express the motion only so long as \(\frac{\partial^2 w}{\partial r^2} + \left(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho} + 1\right) t\) and \(\frac{\partial^2 w}{\partial s^2} + \left(\frac{d\log\sqrt{\varphi'(\varrho)}}{d\log\varrho} + 1\right) t\) remain different from zero. As soon as either of these quantities vanishes, a compression shock forms, and equation (1) then holds only within domains of quantities that lie entirely on one and the same side of this compression shock. The principles developed here are then not sufficient, at least in general, to determine the motion from the initial state; but with the help of equation (1) and the equations that hold for the compression shock according to Art. 5, we can indeed determine the motion if the place of the compression shock at time \(t\), and so \(\xi\) as a function of \(t\), is given. We will not pursue this any further, however, and we likewise leave aside the case where the air is bounded by a fixed wall, since the calculation presents no difficulties and it is not yet possible to compare the results with experience.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0192,level=1]{IX. Riemann's notice of paper VIII}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0192}{IX}{176}\WHead{N}{}{}}%
\Folio{R-0192}{Works\enspace / \enspace IX}{rie-contents}{\PrintNumber{R-0192}{176}}%
\begin{center}
{\Large IX.}

\bigskip
{\large Author's notice of the preceding paper.}

\medskip
{\small (Göttinger Nachrichten, 1859, No. 19.)}
\end{center}

This investigation makes no claim to yield results useful to experimental research; the author wishes it to be considered only as a contribution to the theory of nonlinear partial differential equations. Just as the most fruitful methods for integrating linear partial differential equations were found not by developing the general concept of this problem but rather by treating special physical problems, so the theory of nonlinear partial differential equations seems most likely to be advanced by a thorough treatment of special physical problems that takes all the subsidiary conditions into account; and indeed, solving the very special problem that is the subject of this paper has required new methods and points of view, and has led to results that will probably also play a part in more general problems.

The complete solution of this problem has probably brought to a clear resolution the questions that the English mathematicians \textls{Challis}, \textls{Airy}, and \textls{Stokes} debated so vigorously some time ago\WMark{*)}\PrintNote{R-0192-1}{176}{\WMark{*)}\, Phil. mag. vols. 33, 34, and 35.}, so far as \textls{Stokes}\WMark{**)}\PrintNote{R-0192-2}{176}{\WMark{**)}\, Phil. mag. vol. 33, p. 349.} has not already done so, as well as the dispute over another question on the same subject, which was conducted in the Imperial and Royal Society of Sciences in Vienna between Messrs. \textls{Petzval}, \textls{Doppler}, and \textls{A. von Ettingshausen}\Sic{28}\WMark{***)}\PrintNote{R-0192-3}{176}{\WMark{***)}\, Sitzungsberichte der K. K. Ges. d. W. for Jan. 15, May 21, and June 1, 1852.}.

The only empirical law that, apart from the general laws of motion, this investigation%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0193}{IX}{177}\WHead{R}{177}{IX. Author's Notice of the Preceding Paper.}\WSig{\textsc{Riemann}'s collected mathematical works.}{12}}%
\Folio{R-0193}{Works\enspace / \enspace IX}{rie-contents}{\PrintNumber{R-0193}{177}}%
had to assume is the law by which the pressure of a gas changes with its density when it neither absorbs nor gives off heat. The assumption, already made by \textls{Poisson} but resting at that time on a very uncertain foundation, that the pressure at density \(\varrho\) varies in proportion to \(\varrho^{k}\) when \(k\) denotes the ratio of the specific heat at constant pressure to that at constant volume, can now be justified by \textls{Regnault's} experiments on the specific heats of gases and a principle of the mechanical theory of heat; and since this justification of \textls{Poisson's} law still seems little known, it seemed necessary to give it first in the introduction. The value of \(k\) is thus found to be \(=1{,}4101\), whereas the velocity of sound at \(0^{0}\)\,C. in dry air, according to the experiments of Martins and A. Bravais\WMark{*)}\PrintNote{R-0193-1}{177}{\WMark{*)}\, Ann. de chim. et de phys. Ser. III, vol. XIII, p. 5.}, came out \(=\frac{332^{\mathrm{m}}{,}37}{1''}\) and would give \(k\) the value \(1{,}4095\).

Although it is very difficult to compare the results of our investigation with experience by means of experiments and observations, and this will hardly be possible at present, we will nevertheless report them here as far as we can without going on at length.

The paper deals with the motion of air or of a gas only in the case where initially, and hence afterward as well, the motion is everywhere in the same direction, and velocity and density are constant in each plane perpendicular to that direction. When the initial disturbance of equilibrium is confined to a finite interval, the usual assumption that the differences in pressure are infinitely small fractions of the total pressure is known to give the following result: two waves issue from the place disturbed, in each of which the velocity is a definite function of the density, and travel in opposite directions at the velocity \(\sqrt{\varphi'(\varrho)}\), which is constant under this assumption, if \(\varphi(\varrho)\) denotes the pressure at density \(\varrho\) and \(\varphi'(\varrho)\) the derivative of this function. Something quite similar holds in this case even when the differences in pressure are finite. The place where equilibrium is disturbed likewise splits after a finite time into two waves traveling in opposite directions. In these waves the velocity, measured in the direction of propagation, is a definite function \(\int\sqrt{\varphi'(\varrho)}\,d\log\varrho\) of the density, though the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0194}{IX}{178}\WHead{L}{178}{IX. Author's Notice of the Preceding Paper.}}%
\Folio{R-0194}{Works\enspace / \enspace IX}{rie-contents}{\PrintNumber{R-0194}{178}}%
constant of integration may be different in the two; thus in each wave the same value of the density is always associated with the same value of the velocity, and a greater value of the density with an algebraically greater value of the velocity. The two values advance at a constant velocity. Their velocity of propagation in the gas is \(\sqrt{\varphi'(\varrho)}\), but in space it is greater by the velocity of the gas measured in the direction of propagation. On the assumption, which holds in reality, that \(\varphi'(\varrho)\) does not decrease as \(\varrho\) increases, greater densities therefore advance at greater velocities, and it follows that the rarefaction waves, that is, the parts of the wave in which the density increases in the direction of propagation, increase in width in proportion to time, whereas the compression waves decrease in width in the same way and must finally turn into compression shocks. The laws that hold before the two waves separate or when the disturbance of equilibrium extends throughout space, as well as the laws that govern the advance of compression shocks, cannot be given here because they would require longer formulas.

For acoustics, then, this investigation gives the result that when the differences in pressure cannot be regarded as infinitely small, the shape of the sound waves, and hence the timbre, changes during propagation. It seems very difficult, however, to test this result by experiment, despite the advances that \textls{Helmholtz} and others have recently made in analyzing timbre; for at shorter distances a change in timbre is not noticeable, and at longer distances it will be difficult to separate the various causes that can alter timbre. An application to meteorology is probably out of the question, since the motions of air investigated here are motions that propagate at the velocity of sound, while by all appearances flows in the atmosphere advance at a much lower velocity.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0195,level=1]{Notes to VIII}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0195}{VIII-Notes}{179}\WHead{N}{}{}\WSig{}{12*}}%
\Folio{R-0195}{Works\enspace / \enspace VIII, notes}{rie-contents}{\PrintNumber{R-0195}{179}}%
\begin{center}
\textls{Notes.}
\end{center}

(1) (On page 172.) The following remarks are meant to make these very brief indications easier to understand.

The function \(v\) defined by conditions (3) of Art. 8 no longer contains anything that depends on the particular boundary conditions for the function \(w\). But if we can determine \(w\) under a special assumption, formula (4) in turn gives \(v\) in a way that holds for all other cases as well. It does not matter here whether the chosen boundary conditions for \(w\) fit the mechanical problem; \(w\) and its two derivatives may be chosen arbitrarily on the curve \(c\).

For \(c\) we therefore take a curve on which \(\sigma\) has a constant value, and on this line we set \(w = 0\), but take \(\dfrac{dw}{d\sigma}\) equal to an arbitrary function of \(u\).

When we introduce \(u\) and \(\sigma\), differential equation (1) of Art. 8 is transformed into
\[
\frac{\partial^2 w}{\partial\sigma^2} - \frac{\partial^2 w}{\partial u^2} - 2m\,\frac{\partial w}{\partial\sigma} = 0
\tag*{(1)}
\]
and gives the particular solutions
\[
\psi\cos\mu u\,,\qquad \psi\sin\mu u\,,
\]
if \(\mu\) is an arbitrary parameter and \(\psi\) as a function of \(\sigma\) is determined by the differential equation
\[
\frac{d^2\psi}{d\sigma^2} - 2m\,\frac{d\psi}{d\sigma} + \mu^2\psi = 0.
\tag*{(2)}
\]
If \(\psi_1\) and \(\psi_2\) are two particular solutions of this equation, then by a familiar theorem
\[
\psi_1\,\frac{d\psi_2}{d\sigma} - \psi_2\,\frac{d\psi_1}{d\sigma} = \text{Const.}\; e^{\int 2m\,d\sigma},
\]
and since (by Art. 2) \(2m = -\dfrac{d\log\frac{d\varrho}{d\sigma}}{d\sigma}\), we can choose the particular solutions \(\psi_1\), \(\psi_2\) so that
\[
\psi_1\,\frac{d\psi_2}{d\sigma} - \psi_2\,\frac{d\psi_1}{d\sigma} = \frac{d\sigma}{d\varrho}\,,
\tag*{(3)}
\]
as required in the text.

If we write the constant value that \(\sigma\) has on the line \(c\) without an index, and denote an arbitrary value of \(\sigma\) by \(\sigma'\), then a \(w\) satisfying the boundary condition \(w = 0\) for \(\sigma' = \sigma\) is given by the expression
\[
w_{\sigma',\,u} = \frac{1}{\pi}\int\limits_0^\infty (A\cos\mu u + B\sin\mu u)\,(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma))\,d\mu\,,
\tag*{(4)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0196}{VIII-Notes}{180}\WHead{L}{180}{Notes.}}%
\Folio{R-0196}{Works\enspace / \enspace VIII, notes}{rie-contents}{\PrintNumber{R-0196}{180}}%
\noindent if \(A\), \(B\) are arbitrary functions of \(\mu\). Differentiating with respect to \(\sigma'\) and then setting \(\sigma' = \sigma\) gives
\[
\left(\frac{\partial w}{\partial\sigma'}\right)_{\sigma,\,u} = \frac{-1}{\pi}\int\limits_0^\infty (A\cos\mu u + B\sin\mu u)\,\frac{d\sigma}{d\varrho}\,d\mu\,.
\]

Now by Fourier's theorem, if \(\varphi(u)\) is an arbitrary function of \(u\),
\[
\varphi(u') = \frac{1}{\pi}\int\limits_0^\infty d\mu\int\limits_{-\infty}^{+\infty} du\;\varphi(u)\cos\mu\,(u-u')\,,
\]
so we get
\[
A\cos\mu u' + B\sin\mu u' = -\frac{d\varrho}{d\sigma}\int\limits_{-\infty}^{+\infty} du\,\frac{dw}{d\sigma}\cos\mu\,(u-u')\,.
\]

Substituting this into (4) gives
\[
w_{\sigma',\,u'} = -\frac{1}{\pi}\int\limits_{-\infty}^{+\infty} du\,\frac{\partial w}{\partial\sigma}\int\limits_0^\infty d\mu\cos\mu\,(u-u')\,\frac{d\varrho}{d\sigma}\,(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma))\,.
\tag*{(5)}
\]

Now under our present assumptions formula (4) of Art. 8 gives
\[
w_{\sigma',\,u'} = -\frac{1}{2}\int\limits_{u'-\sigma+\sigma'}^{u'+\sigma-\sigma'}\frac{\partial w}{\partial\sigma}\,v\,du\,.
\tag*{(6)}
\]

If we take \(\dfrac{dw}{d\sigma}\) to be nonzero only on a segment within the interval from \(u' - \sigma + \sigma'\) to \(u' + \sigma - \sigma'\), and \(= 0\) outside this segment, as we are free to do, comparing (5) and (6) gives the formula in the text directly:
\[
v = \frac{2}{\pi}\int\limits_0^\infty \cos\mu\,(u-u')\,\frac{d\varrho}{d\sigma}\,(\psi_1(\sigma')\,\psi_2(\sigma) - \psi_2(\sigma')\,\psi_1(\sigma))\,d\mu\,.
\]

On the assumption of Poisson's law, differential equation (2) becomes
\[
\frac{d^2\psi}{d\sigma^2} - \frac{2}{\sigma}\left(\frac{1}{2} - \frac{1}{k-1}\right)\frac{d\psi}{d\sigma} + \mu^2\psi = 0\,.
\]

If we integrate it by power series, we get two particular integrals of the form
\[
\sum^{n}\frac{\left(-\left(\frac{\sigma\mu}{2}\right)^{2}\right)^{n}\Sic{29}}{\varPi(n)\,\varPi\left(n+\frac{1}{k-1}-1\right)\Sic{30}}\,,
\]
by letting \(n\) increase indefinitely in steps of one, starting from zero in the first case and from \(1 - \dfrac{1}{k-1}\) in the other.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0197}{VIII-Notes}{181}\WHead{R}{181}{Notes.}}%
\Folio{R-0197}{Works\enspace / \enspace VIII, notes}{rie-contents}{\PrintNumber{R-0197}{181}}%
By applying the formula
\[
\frac{1}{2i\pi}\int e^{x}\,x^{\alpha-1}\,dx = \frac{1}{\varPi(-\alpha)}
\]
we can sum these series and get, omitting the factor \(\dfrac{1}{2\pi i}\), the two particular integrals
\[
\left(\frac{\sigma\mu}{2}\right)^{\frac{1}{k-1}}\int e^{\frac{\sigma\mu}{2}\left(x-\frac{1}{x}\right)}\,x^{\frac{1}{k-1}-1}\,dx\,,
\]
and
\[
\left(\frac{\sigma\mu}{2}\right)^{1-\frac{3}{k-1}}\int e^{\frac{\sigma\mu}{2}\left(x-\frac{1}{x}\right)}\,x^{1-\frac{1}{k-1}}\,dx\,,
\]
where the integrations are to be taken along a complex path from \(-\infty\) to \(-\infty\) around the origin. These formulas are at least indicated in Riemann's papers.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0198,level=1]{X. The motion of a homogeneous fluid ellipsoid}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0198}{X}{182}\WHead{N}{}{}}%
\Folio{R-0198}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0198}{182}}%
\begin{center}
{\Large X.}
\end{center}

\begin{center}
{\large A contribution to the investigations on the motion of a homogeneous fluid ellipsoid.}
\end{center}

\begin{center}
{\small (From the ninth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen. 1861.)}
\end{center}

In his last work, edited by \textls{Dedekind}, \textls{Dirichlet} opened an unexpected new path for investigations into the motion of a homogeneous fluid ellipsoid whose elements attract one another according to the law of gravitation. Following up this beautiful discovery has a special appeal for the mathematician, quite apart from the question of what accounts for the shape of celestial bodies, which prompted these investigations. \textls{Dirichlet} himself carried the solution of his problem to completion only in the simplest cases. To carry the investigation further, it is best to give the differential equations for the motion of the fluid mass a form independent of the choice of initial instant. This can be done, for example, by finding the laws according to which the lengths of the principal axes of the ellipsoid and the motion of the fluid mass relative to them change. In treating the problem in this way we will assume familiarity with \textls{Dirichlet's} paper, but to prevent confusion we must say at the outset that it has not been possible to keep the notation used there unchanged.

\begin{center}
1.
\end{center}

We denote by \(a\), \(b\), \(c\) the principal axes of the ellipsoid at time \(t\), and by \(x\), \(y\), \(z\) the coordinates of an element of the fluid mass at time \(t\); we denote the initial values of these quantities by appending the subscript 0, and assume that at the initial instant the principal axes of the ellipsoid coincide with the coordinate axes.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0199}{X}{183}\WHead{R}{183}{X. A Contribution to the Investigations on the Motion etc.}}%
\Folio{R-0199}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0199}{183}}%
The starting point of \textls{Dirichlet's} investigation is, as is well known, the observation that the differential equations for the motion of the fluid particles can be satisfied by setting the coordinates \(x\), \(y\), \(z\) equal to linear expressions in their initial values, with coefficients that are functions of time alone. We put these expressions in the form
\begin{align*}
x &= l\;\frac{x_0}{a_0} + m\;\frac{y_0}{b_0} + n\;\frac{z_0}{c_0}\\
y &= l'\,\frac{x_0}{a_0} + m'\,\frac{y_0}{b_0} + n'\,\frac{z_0}{c_0} \tag*{(1)}\\
z &= l''\frac{x_0}{a_0} + m''\frac{y_0}{b_0} + n''\frac{z_0}{c_0}.
\end{align*}

\noindent Now if we denote by \(\xi\), \(\eta\), \(\zeta\) the coordinates of the point \((x, y, z)\) in a moving coordinate system whose axes coincide at every instant with the principal axes of the ellipsoid, then, as is well known, \(\xi\), \(\eta\), \(\zeta\) are given by linear expressions in \(x\), \(y\), \(z\):
\begin{align*}
\xi &= \alpha x\; + \beta y\; + \gamma z\\
\eta &= \alpha' x + \beta' y + \gamma' z \tag*{(2)}\\
\zeta &= \alpha'' x + \beta'' y + \gamma'' z,
\end{align*}

\noindent where the coefficients are the cosines of the angles that the axes of one system make with those of the other, \(\alpha = \cos\xi x\), \(\beta = \cos\xi y\), etc. These coefficients satisfy six equations of condition, which we can derive from the requirement that after substituting these expressions,
\[
\xi^2 + \eta^2 + \zeta^2 = x^2 + y^2 + z^2
\]

\noindent must hold.

Since the surface is always formed by the same fluid particles,
\[
\frac{\xi^2}{a^2} + \frac{\eta^2}{b^2} + \frac{\zeta^2}{c^2} = \frac{{x_0}^2}{{a_0}^2} + \frac{{y_0}^2}{{b_0}^2} + \frac{{z_0}^2}{{c_0}^2}
\]

\noindent must hold. If, then, we set
\begin{align*}
\frac{\xi}{a} &= \alpha_{,}\,\frac{x_0}{a_0} + \beta_{,}\,\frac{y_0}{b_0} + \gamma_{,}\,\frac{z_0}{c_0}\\
\frac{\eta}{b} &= \alpha_{,}'\,\frac{x_0}{a_0} + \beta_{,}'\,\frac{y_0}{b_0} + \gamma_{,}'\,\frac{z_0}{c_0} \tag*{(3)}\\
\frac{\zeta}{c} &= \alpha_{,}''\frac{x_0}{a_0} + \beta_{,}''\frac{y_0}{b_0} + \gamma_{,}''\frac{z_0}{c_0},
\end{align*}

\noindent that is, if we denote by \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\) the coefficients in the expressions for \(\frac{\xi}{a}\), \(\frac{\eta}{b}\), \(\frac{\zeta}{c}\) in terms of \(\frac{x_0}{a_0}\), \(\frac{y_0}{b_0}\), \(\frac{z_0}{c_0}\) that we get by substituting the values (1) into equations (2),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0200}{X}{184}\WHead{L}{184}{X. A Contribution to the Investigations}}%
\Folio{R-0200}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0200}{184}}%
then the quantities \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\) likewise form the coefficients of an orthogonal coordinate transformation. They can be taken as the cosines of the angles that the axes of a moving coordinate system of \(\xi_{,}\), \(\eta_{,}\), \(\zeta_{,}\) make with the axes of the fixed coordinate system of \(x\), \(y\), \(z\). If, with the help of equations (2) and (3), we express \(x\), \(y\), \(z\) in terms of \(\frac{x_0}{a_0}\), \(\frac{y_0}{b_0}\), \(\frac{z_0}{c_0}\), we get
\begin{align*}
l &= a\alpha\alpha_{,} + b\alpha'\alpha_{,}' + c\alpha''\alpha_{,}''\\
m &= a\alpha\beta_{,} + b\alpha'\beta_{,}' + c\alpha''\beta_{,}''\\
n &= a\alpha\gamma_{,} + b\alpha'\gamma_{,}' + c\alpha''\gamma_{,}''\\[1ex]
l' &= a\beta\alpha_{,} + b\beta'\alpha_{,}' + c\beta''\alpha_{,}''\\
m' &= a\beta\beta_{,} + b\beta'\beta_{,}' + c\beta''\beta_{,}'' \tag*{(4)}\\
n' &= a\beta\gamma_{,} + b\beta'\gamma_{,}' + c\beta''\gamma_{,}''\\[1ex]
l'' &= a\gamma\alpha_{,} + b\gamma'\alpha_{,}' + c\gamma''\alpha_{,}''\\
m'' &= a\gamma\beta_{,} + b\gamma'\beta_{,}' + c\gamma''\beta_{,}''\\
n'' &= a\gamma\gamma_{,} + b\gamma'\gamma_{,}' + c\gamma''\gamma_{,}''.
\end{align*}

\noindent We can therefore regard the positions of the fluid particles, or the values of the quantities \(l\), \(m\), \Wdots{3}, \(n''\) at time \(t\), as dependent on the quantities \(a\), \(b\), \(c\) and on the orientation of two moving coordinate systems. We can note at the same time that interchanging these two coordinate systems interchanges the rows and columns in the system of quantities \(l\), \(m\), \(n\), so that \(l\), \(m'\), \(n''\) remain unchanged, while in each of the pairs \(m\) and \(l'\), \(n\) and \(l''\), \(n'\) and \(m''\) the two quantities exchange places. Our next task is to derive the differential equations for the changes in the principal axes and the motion of these two coordinate systems from the fundamental equations for the motion of the fluid particles given in \textls{Dirichlet's} paper (§ 1, 1).

\begin{center}
2.
\end{center}

Obviously, in those equations we may replace the derivatives with respect to the initial values of the quantities \(x\), \(y\), \(z\), denoted there by \(a\), \(b\), \(c\), by the derivatives with respect to the quantities \(\xi\), \(\eta\), \(\zeta\); for the equations formed in this way can be expressed as combinations of the former, and vice versa. On substituting the values of \(\frac{\partial x}{\partial\xi}\), \(\frac{\partial y}{\partial\eta}\), \Wdots{3}, \(\frac{\partial z}{\partial\zeta}\), we then get%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0201}{X}{185}\WHead{R}{185}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0201}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0201}{185}}%
\begin{align*}
\frac{\partial^2 x}{\partial t^2}\,\alpha\; + \frac{\partial^2 y}{\partial t^2}\,\beta\; + \frac{\partial^2 z}{\partial t^2}\,\gamma\; &= \varepsilon\,\frac{\partial V}{\partial\xi} - \frac{\partial P}{\partial\xi}\\
\frac{\partial^2 x}{\partial t^2}\,\alpha' + \frac{\partial^2 y}{\partial t^2}\,\beta' + \frac{\partial^2 z}{\partial t^2}\,\gamma' &= \varepsilon\,\frac{\partial V}{\partial\eta} - \frac{\partial P}{\partial\eta} \tag*{(1)}\\
\frac{\partial^2 x}{\partial t^2}\,\alpha'' + \frac{\partial^2 y}{\partial t^2}\,\beta'' + \frac{\partial^2 z}{\partial t^2}\,\gamma'' &= \varepsilon\,\frac{\partial V}{\partial\zeta} - \frac{\partial P}{\partial\zeta},
\end{align*}

\noindent where \(V\) denotes the potential, \(P\) the pressure at the point \(x\), \(y\), \(z\) at time \(t\), and \(\varepsilon\) the constant that expresses the attraction between two unit masses at unit distance.

Our first task now is to put the quantities on the left of the equals sign in the form of linear functions of the quantities \(\xi\), \(\eta\), \(\zeta\), which takes a little preparation.

Differentiating equations (2), and setting for brevity
\begin{align*}
\frac{\partial x}{\partial t}\,\alpha\; + \frac{\partial y}{\partial t}\,\beta\; + \frac{\partial z}{\partial t}\,\gamma\; &= \xi'\\
\frac{\partial x}{\partial t}\,\alpha' + \frac{\partial y}{\partial t}\,\beta' + \frac{\partial z}{\partial t}\,\gamma' &= \eta' \tag*{(2)}\\
\frac{\partial x}{\partial t}\,\alpha'' + \frac{\partial y}{\partial t}\,\beta'' + \frac{\partial z}{\partial t}\,\gamma'' &= \zeta',
\end{align*}

\noindent we get
\begin{align*}
\frac{\partial\xi}{\partial t} &= \frac{d\alpha}{dt}\,x + \frac{d\beta}{dt}\,y + \frac{d\gamma}{dt}\,z + \xi'\\
\frac{\partial\eta}{\partial t} &= \frac{d\alpha'}{dt}\,x + \frac{d\beta'}{dt}\,y + \frac{d\gamma'}{dt}\,z + \eta'\\
\frac{\partial\zeta}{\partial t} &= \frac{d\alpha''}{dt}\,x + \frac{d\beta''}{dt}\,y + \frac{d\gamma''}{dt}\,z + \zeta',
\end{align*}

\noindent and if we express \(x\), \(y\), \(z\) here once more in terms of \(\xi\), \(\eta\), \(\zeta\),
\begin{align*}
\frac{\partial\xi}{\partial t} &= \Bigl(\frac{d\alpha}{dt}\,\alpha + \frac{d\beta}{dt}\,\beta + \frac{d\gamma}{dt}\,\gamma\Bigr)\,\xi + \Bigl(\frac{d\alpha}{dt}\,\alpha' + \frac{d\beta}{dt}\,\beta' + \frac{d\gamma}{dt}\,\gamma'\Bigr)\,\eta\\
&\qquad + \Bigl(\frac{d\alpha}{dt}\,\alpha'' + \frac{d\beta}{dt}\,\beta'' + \frac{d\gamma}{dt}\,\gamma''\Bigr)\,\zeta + \xi'\\
\frac{\partial\eta}{\partial t} &= \Bigl(\frac{d\alpha'}{dt}\,\alpha + \frac{d\beta'}{dt}\,\beta + \frac{d\gamma'}{dt}\,\gamma\Bigr)\,\xi + \Bigl(\frac{d\alpha'}{dt}\,\alpha' + \frac{d\beta'}{dt}\,\beta' + \frac{d\gamma'}{dt}\,\gamma'\Bigr)\,\eta\\
&\qquad + \Bigl(\frac{d\alpha'}{dt}\,\alpha'' + \frac{d\beta'}{dt}\,\beta'' + \frac{d\gamma'}{dt}\,\gamma''\Bigr)\,\zeta + \eta'\\
\frac{\partial\zeta}{\partial t} &= \Bigl(\frac{d\alpha''}{dt}\,\alpha + \frac{d\beta''}{dt}\,\beta + \frac{d\gamma''}{dt}\,\gamma\Bigr)\,\xi + \Bigl(\frac{d\alpha''}{dt}\,\alpha' + \frac{d\beta''}{dt}\,\beta' + \frac{d\gamma''}{dt}\,\gamma'\Bigr)\,\eta\\
&\qquad + \Bigl(\frac{d\alpha''}{dt}\,\alpha'' + \frac{d\beta''}{dt}\,\beta'' + \frac{d\gamma''}{dt}\,\gamma''\Bigr)\,\zeta + \zeta'.
\end{align*}

But differentiating the familiar equations \(\alpha^2 + \beta^2 + \gamma^2 = 1\), \(\alpha\alpha' + \beta\beta' + \gamma\gamma' = 0\), etc., gives%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0202}{X}{186}\WHead{L}{186}{X. A Contribution to the Investigations}}%
\Folio{R-0202}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0202}{186}}%
\[
\begin{gathered}
\alpha\frac{d\alpha}{dt}+\beta\frac{d\beta}{dt}+\gamma\frac{d\gamma}{dt}=0\qquad
\alpha'\frac{d\alpha'}{dt}+\beta'\frac{d\beta'}{dt}+\gamma'\frac{d\gamma'}{dt}=0\\
\alpha''\frac{d\alpha''}{dt}+\beta''\frac{d\beta''}{dt}+\gamma''\frac{d\gamma''}{dt}=0
\end{gathered}
\]
and
\[
\begin{aligned}
\frac{d\alpha'}{dt}\alpha''+\frac{d\beta'}{dt}\beta''+\frac{d\gamma'}{dt}\gamma''&=-\left(\frac{d\alpha''}{dt}\alpha'+\frac{d\beta''}{dt}\beta'+\frac{d\gamma''}{dt}\gamma'\right)\\
\frac{d\alpha''}{dt}\alpha+\frac{d\beta''}{dt}\beta+\frac{d\gamma''}{dt}\gamma&=-\left(\frac{d\alpha}{dt}\alpha''+\frac{d\beta}{dt}\beta''+\frac{d\gamma}{dt}\gamma''\right)\\
\frac{d\alpha}{dt}\alpha'+\frac{d\beta}{dt}\beta'+\frac{d\gamma}{dt}\gamma'&=-\left(\frac{d\alpha'}{dt}\alpha+\frac{d\beta'}{dt}\beta+\frac{d\gamma'}{dt}\gamma\right).
\end{aligned}
\tag*{(3)}
\]
Thus if we denote these last three quantities by \(p\), \(q\), \(r\), we have
\[
\begin{aligned}
\xi'&=\frac{\partial\xi}{\partial t}-r\eta+q\zeta\\[1ex]
\eta'&=r\xi+\frac{\partial\eta}{\partial t}-p\zeta\\[1ex]
\zeta'&=-q\xi+p\eta+\frac{\partial\zeta}{\partial t}.
\end{aligned}
\tag*{(4)}
\]
In much the same way, equations (2) give
\[
\begin{aligned}
\frac{\partial^2x}{\partial t^2}\alpha+\frac{\partial^2y}{\partial t^2}\beta+\frac{\partial^2z}{\partial t^2}\gamma&=\frac{\partial\xi'}{\partial t}-r\eta'+q\zeta'\\
\frac{\partial^2x}{\partial t^2}\alpha'+\frac{\partial^2y}{\partial t^2}\beta'+\frac{\partial^2z}{\partial t^2}\gamma'&=r\xi'+\frac{\partial\eta'}{\partial t}\Sic{31}-p\zeta'\\
\frac{\partial^2x}{\partial t^2}\alpha''+\frac{\partial^2y}{\partial t^2}\beta''+\frac{\partial^2z}{\partial t^2}\gamma''&=-q\xi'+p\eta'+\frac{\partial\zeta'}{\partial t},
\end{aligned}
\tag*{(5)}
\]
and from equations (3) of Art. 1, if \(p_{,}\), \(q_{,}\), \(r_{,}\) denote the quantities that depend on the functions \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\) in the same way that the quantities \(p\), \(q\), \(r\) depend on the functions \(\alpha\), \(\beta\), \Wdots{3}, \(\gamma''\), we get
\[
\begin{aligned}
\frac{\partial\frac{\xi}{a}}{\partial t}&=r_{,}\frac{\eta}{b}-q_{,}\frac{\zeta}{c}\\[1.5ex]
\frac{\partial\frac{\eta}{b}}{\partial t}&=p_{,}\frac{\zeta}{c}-r_{,}\frac{\xi}{a}\\[1.5ex]
\frac{\partial\frac{\zeta}{c}}{\partial t}&=q_{,}\frac{\xi}{a}-p_{,}\frac{\eta}{b}.
\end{aligned}
\tag*{(6)}
\]
Substituting the values of \(\frac{\partial\xi}{\partial t}\), \(\frac{\partial\eta}{\partial t}\), \(\frac{\partial\zeta}{\partial t}\) from (6) into (4), we find%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0203}{X}{187}\WHead{R}{187}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0203}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0203}{187}}%
\[
\begin{aligned}
\xi'&=\frac{da}{dt}\frac{\xi}{a}+(ar_{,}-br)\frac{\eta}{b}+(cq-aq_{,})\frac{\zeta}{c}\\
\eta'&=(ar-br_{,})\frac{\xi}{a}+\frac{db}{dt}\frac{\eta}{b}+(bp_{,}-cp)\frac{\zeta}{c}\\
\zeta'&=(cq_{,}-aq)\frac{\xi}{a}+(bp-cp_{,})\frac{\eta}{b}+\frac{dc}{dt}\frac{\zeta}{c}.
\end{aligned}
\tag*{(7)}
\]
As for the geometric meaning of these quantities, it is easy to see that \(\xi'\), \(\eta'\), \(\zeta'\) are the components of the velocity of the point \(x, y, z\) of the fluid mass parallel to the axes \(\xi, \eta, \zeta\); \(\frac{\partial\xi}{\partial t}, \frac{\partial\eta}{\partial t}, \frac{\partial\zeta}{\partial t}\) are the velocities relative to the coordinate system of \(\xi\), \(\eta\), \(\zeta\), resolved in the same way. In equations (1), the quantities on the left-hand side are the accelerations, and those on the right-hand side the accelerating forces, parallel to these axes. Finally, \(p, q, r\) are the instantaneous rotations of the coordinate system of \(\xi, \eta, \zeta\) about its axes, and \(p_{,}\), \(q_{,}\), \(r_{,}\) have the same meaning for the coordinate system of \(\xi_{,}\), \(\eta_{,}\), \(\zeta_{,}\).

\begin{center}
3.
\end{center}

If we now substitute the values of the quantities \(\xi'\), \(\eta'\), \(\zeta'\) from (7) into equations (5) and use equations (6) to express the derivatives of \(\frac{\xi}{a}\), \(\frac{\eta}{b}\), \(\frac{\zeta}{c}\) again in terms of the quantities \(\xi\), \(\eta\), \(\zeta\), then the quantities on the left-hand sides of equations (1) take the form of linear expressions in the quantities \(\xi\), \(\eta\), \(\zeta\). On the right-hand side \(V\) has the form
\[
H-A\xi^2-B\eta^2-C\zeta^2,
\]
where \(H\), \(A\), \(B\), \(C\) depend in a known way on the quantities \(a\), \(b\), \(c\). Thus, if the pressure at the surface has the constant value \(Q\), we satisfy the equations by setting
\[
P=Q+\sigma\left(1-\frac{\xi^2}{a^2}-\frac{\eta^2}{b^2}-\frac{\zeta^2}{c^2}\right)
\]
and determining the ten functions of time \(a\), \(b\), \(c\); \(p\), \(q\), \(r\); \(p_{,}\), \(q_{,}\), \(r_{,}\) and \(\sigma\) so that the nine coefficients of the quantities \(\xi\), \(\eta\), \(\zeta\) on the two sides are equal and at the same time the equation of condition \(abc=a_0b_0c_0\) that follows from incompressibility is satisfied. Equating the coefficients of \(\frac{\xi}{a}\), \(\frac{\eta}{b}\) in the first equation and of \(\frac{\xi}{a}\) in the second gives%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0204}{X}{188}\WHead{L}{188}{X. A Contribution to the Investigations}}%
\Folio{R-0204}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0204}{188}}%
\[
\begin{aligned}
&\frac{d^2a}{dt^2}+2brr_{,}+2cqq_{,}-a(r^2+r_{,}^2+q^2+q_{,}^2)=2\frac{\sigma}{a}-2\varepsilon aA\\
&a\frac{dr}{dt}-b\frac{dr_{,}}{dt}+2\frac{da}{dt}r-2\frac{db}{dt}r_{,}+apq+bp_{,}q_{,}-2cpq_{,}=0\\
&a\frac{dr_{,}}{dt}-b\frac{dr}{dt}+2\frac{da}{dt}r_{,}-2\frac{db}{dt}r+ap_{,}q_{,}+bpq-2cp_{,}q=0.
\end{aligned}
\]
From these equations we get the other six by cyclic permutation of the axes, or by arbitrary permutations as well, provided only that we bear in mind that interchanging two axes not only interchanges the corresponding quantities but also reverses the signs of the six quantities \(p\), \(q\), \Wdots{3}, \(r_{,}\).

We can give these equations a form more convenient for further investigation if we take as the unknown functions, in place of the quantities \(p, p_{,}\); \(q, q_{,}\); \(r, r_{,}\), their half-sums and half-differences
\[
\begin{gathered}
u=\frac{p+p_{,}}{2}\qquad v=\frac{q+q_{,}}{2}\qquad w=\frac{r+r_{,}}{2}\\[1ex]
u'=\frac{p-p_{,}}{2}\qquad v'=\frac{q-q_{,}}{2}\qquad w'=\frac{r-r_{,}}{2}.
\end{gathered}
\]

The system of equations that the ten unknown functions of time must satisfy then becomes
\[
\left\{
\begin{array}{@{}l@{}}
\displaystyle(a-c)v^2+(a+c)v'^2+(a-b)w^2+(a+b)w'^2-\tfrac{1}{2}\frac{d^2a}{dt^2}=\varepsilon aA-\frac{\sigma}{a}\\[1ex]
\displaystyle(b-a)w^2+(b+a)w'^2+(b-c)u^2+(b+c)u'^2-\tfrac{1}{2}\frac{d^2b}{dt^2}=\varepsilon bB-\frac{\sigma}{b}\\[1ex]
\displaystyle(c-b)u^2+(c+b)u'^2+(c-a)v^2+(c+a)v'^2-\tfrac{1}{2}\frac{d^2c}{dt^2}=\varepsilon cC-\frac{\sigma}{c}\\[1ex]
\displaystyle(b-c)\frac{du}{dt}+2\frac{d(b-c)}{dt}u+(b+c-2a)vw+(b+c+2a)v'w'=0\\[1ex]
\displaystyle(b+c)\frac{du'}{dt}+2\frac{d(b+c)}{dt}u'+(b-c+2a)vw'+(b-c-2a)v'w=0\\[1ex]
\displaystyle(c-a)\frac{dv}{dt}+2\frac{d(c-a)}{dt}v+(c+a-2b)wu+(c+a+2b)w'u'=0\\[1ex]
\displaystyle(c+a)\frac{dv'}{dt}+2\frac{d(c+a)}{dt}v'+(c-a+2b)wu'+(c-a-2b)w'u=0\\[1ex]
\displaystyle(a-b)\frac{dw}{dt}+2\frac{d(a-b)}{dt}w+(a+b-2c)uv+(a+b+2c)u'v'=0\\[1ex]
\displaystyle(a+b)\frac{dw'}{dt}+2\frac{d(a+b)}{dt}w'+(a-b+2c)uv'+(a-b-2c)u'v=0\\[1ex]
\multicolumn{1}{c}{abc=a_0b_0c_0.}
\end{array}
\right.
\tag*{(\(\alpha\))}
\]
The values of \(A\), \(B\), \(C\) follow from the familiar expression for \(V\):%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0205}{X}{189}\WHead{R}{189}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0205}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0205}{189}}%
\[
V=H-A\xi^2-B\eta^2-C\zeta^2=\pi\int\limits_0^\infty\frac{ds}{\Delta}\left(1-\frac{\xi^2}{a^2+s}-\frac{\eta^2}{b^2+s}-\frac{\zeta^2}{c^2+s}\right),
\]
in which
\[
\Delta=\sqrt{\left(1+\frac{s}{a^2}\right)\left(1+\frac{s}{b^2}\right)\left(1+\frac{s}{c^2}\right)}.
\]

Once we have integrated these differential equations, to determine the functions \(\alpha\), \(\beta\), \Wdots{3}, \(\gamma''\) we still have to find the general solution \(\theta\), \(\theta'\), \(\theta''\) of the differential equations
\[
\frac{d\theta}{dt}=r\theta'-q\theta'',\qquad\frac{d\theta'}{dt}=-r\theta+p\theta'',\qquad\frac{d\theta''}{dt}=q\theta-p\theta'
\tag*{(\(\beta\))}
\]
--- of which, as follows from Art. 2, (3), \(\alpha\), \(\alpha'\), \(\alpha''\); \(\beta\), \(\beta'\), \(\beta''\); \(\gamma\), \(\gamma'\), \(\gamma''\) are the three particular solutions with values 1, 0, 0; 0, 1, 0; 0, 0, 1 at \(t=0\)---and, to determine the functions \(\alpha_{,}\), \(\beta_{,}\), \Wdots{3}, \(\gamma_{,}''\), the general solution of the simultaneous differential equations
\[
\frac{d\theta_{,}}{dt}=r_{,}\theta_{,}'-q_{,}\theta_{,}'',\qquad\frac{d\theta_{,}'}{dt}=-r_{,}\theta_{,}+p_{,}\theta_{,}'',\qquad\frac{d\theta_{,}''}{dt}=q_{,}\theta_{,}-p_{,}\theta_{,}'.
\tag*{(\(\gamma\))}
\]

\begin{center}
4.
\end{center}

The question now is what help in integrating these differential equations (\(\alpha\)), (\(\beta\)), (\(\gamma\)) the general hydrodynamic principles can give us, the principles from which \textls{Dirichlet} drew seven integrals\Sic{32} of the first order of the differential equations (§ 1. (a)) that the functions \(l, m, \Wdots{3}, n''\) must satisfy. The equations that follow from these principles can easily be derived with the help of the expressions given above for \(\xi'\), \(\eta'\), \(\zeta'\).

The theorem of conservation of areas gives
\[
\begin{aligned}
(b-c)^2u+(b+c)^2u'&=g=\alpha g^0+\beta h^0+\gamma k^0\\
(c-a)^2v+(c+a)^2v'&=h=\alpha'g^0+\beta'h^0+\gamma'k^0\\
(a-b)^2w+(a+b)^2w'&=k=\alpha''g^0+\beta''h^0+\gamma''k^0,
\end{aligned}
\tag*{(1)}
\]
where the constants \(g^0\), \(h^0\), \(k^0\), the initial values of \(g\), \(h\), \(k\), agree with the constants \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}''\) in \textls{Dirichlet's} paper. Thus it gives the result, easily checked from the last six differential equations (\(\alpha\)), that \(\theta=g\), \(\theta'=h\), \(\theta''=k\) is a solution of the differential equations (\(\beta\)).

From \textls{Helmholtz's} principle of conservation of rotation we get the equations%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0206}{X}{190}\WHead{L}{190}{X. A Contribution to the Investigations}}%
\Folio{R-0206}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0206}{190}}%
\[
\begin{aligned}
(b-c)^2u-(b+c)^2u' &= g_{,}=\alpha_{,}\,g_{,}^{0}+\beta_{,}\,h_{,}^{0}+\gamma_{,}\,k_{,}^{0}\\
(c-a)^2v-(c+a)^2v' &= h_{,}=\alpha_{,}'\,g_{,}^{0}+\beta_{,}'\,h_{,}^{0}+\gamma_{,}'\,k_{,}^{0}\\
(a-b)^2w-(a+b)^2w' &= k_{,}=\alpha_{,}''g_{,}^{0}+\beta_{,}''h_{,}^{0}+\gamma_{,}''k_{,}^{0},
\end{aligned}
\tag*{(2)}
\]
in which the constants \(g_{,}^{0}\), \(h_{,}^{0}\), \(k_{,}^{0}\) are equal to the quantities \(BC\mathfrak{A}\), \(CA\mathfrak{B}\), \(AB\mathfrak{C}\) in the paper just mentioned.

Finally, the theorem of conservation of vis viva gives an integral of the first order of the differential equations (\(\alpha\)):
\[
\left\{
\begin{array}{l}
\tfrac{1}{2}\left(\left(\frac{da}{dt}\right)^2+\left(\frac{db}{dt}\right)^2+\left(\frac{dc}{dt}\right)^2\right)\\
+(b-c)^2u^2+(c-a)^2v^2+(a-b)^2w^2\\
+(b+c)^2u'^2+(c+a)^2v'^2+(a+b)^2w'^2
\end{array}
\right\}=2\,\varepsilon H+\text{const.}
\tag*{(I)}
\]

From equations (1) and (2) we get, first of all, two further integrals of equations (\(\alpha\)):
\begin{align*}
g^2+h^2+k^2 &= \text{const.}=\omega^2 \tag*{(II)}\\
g_{,}^2+h_{,}^2+k_{,}^2 &= \text{const.}=\omega_{,}^2. \tag*{(III)}
\end{align*}

We can give two further integrals of equations (\(\beta\)),
\begin{align*}
\theta^2+\theta'^2+\theta''^2 &= \text{const.} \tag*{(IV)}\\
\theta g+\theta'h+\theta''k &= \text{const.}, \tag*{(V)}
\end{align*}
which reduce their integration, \textit{in general}, to a quadrature. But since the equations are linear and homogeneous, to write down their general solution we need only find two more \textit{particular} solutions distinct from the solution \(g\), \(h\), \(k\); for this purpose we can choose the arbitrary constants in these two integral equations so as to simplify the calculation. If we give both the value zero, we have
\[
\theta'h+\theta''k=-\,g\theta,
\tag*{(3)}
\]
and if we square this equation and add to it the equation
\[
-\,\theta'^2-\theta''^2=\theta^2
\]
multiplied by \(h^2+k^2\), we get further
\[
-\,(\theta'k-\theta''h)^2=\omega^2\theta^2,
\]
and hence
\[
\theta'k-\theta''h=\omega i\theta.
\tag*{(4)}
\]

Solving these two linear equations (3) and (4) gives%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0207}{X}{191}\WHead{R}{191}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0207}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0207}{191}}%
\begin{align*}
\theta' &= \frac{-\,gh+k\omega i}{h^2+k^2}\,\theta \tag*{(5)}\\
\theta'' &= \frac{-\,gk-h\omega i}{h^2+k^2}\,\theta, \tag*{(6)}
\end{align*}
and on substituting these values into the first of equations (\(\beta\)), we get
\[
\frac{1}{\theta}\,\frac{d\theta}{dt}=\frac{-\,g\,\frac{dg}{dt}}{h^2+k^2}+\frac{rk+qh}{h^2+k^2}\,\omega i,
\]

\[
\log\theta=\tfrac{1}{2}\log(h^2+k^2)+\omega i\int\frac{qh+rk}{h^2+k^2}\,dt+\text{const.}
\tag*{(7)}
\]

From this solution of the differential equations (\(\beta\)), given in (5), (6), and (7), we get a third by replacing \(\sqrt{-1}\) everywhere by \(-\sqrt{-1}\), and it is then easy to use the three particular solutions we have found to form the expressions for the functions \(\alpha, \beta, \Wdots{3}, \gamma''\).

The geometric meaning of each real solution of the differential equations (\(\beta\)) is that, when multiplied by a suitable constant factor, it gives the cosines of the angles that the \(\xi\), \(\eta\), \(\zeta\) axes make at time \(t\) with a fixed line. For the first of the three solutions just found, this fixed line is the normal to the invariable plane of the whole moving mass; for the real and imaginary parts of the other two, the corresponding lines lie in this plane and are perpendicular to one another. The cosines of the angles between the axes and this normal are therefore \(\frac{g}{\omega}\), \(\frac{h}{\omega}\), \(\frac{k}{\omega}\); once equations (\(\alpha\)) have been solved, we thus know the orientation of the axes relative to this normal without further integration, and a single quadrature suffices to determine their orientation completely, for example the integration \(\displaystyle\omega\int\limits_{0}^{t}\frac{qh+rk}{h^2+k^2}\,dt\), which gives the rotation about the normal of the plane through the normal and the \(\xi\) axis.

Much the same holds for the differential equations (\(\gamma\)). In the same way we can use the two integrals
\begin{align*}
\theta_{,}^2+\theta_{,}'^2+\theta_{,}''^2 &= \text{const.} \tag*{(VI)}\\
\theta_{,}g_{,}+\theta_{,}'h_{,}+\theta_{,}''k_{,} &= \text{const.} \tag*{(VII)}
\end{align*}
to derive their general solution and hence also the values of the quantities \(\alpha_{,}, \beta_{,}, \Wdots{3}, \gamma_{,}''\) at time \(t\), and only a single quadrature is needed. Finally the position of an%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0208}{X}{192}\WHead{L}{192}{X. A Contribution to the Investigations}}%
\Folio{R-0208}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0208}{192}}%
arbitrary fluid particle at time \(t\) then follows from the expressions given above (Art. 1, (1) and (4)) for the quantities \(x\), \(y\), \(z\) and the functions \(l, m, \Wdots{3}, n''\).

\begin{center}
5.
\end{center}

Let us now take stock of what we have gained for the work of integration by reducing the differential equations between the functions \(l, m, \Wdots{3}, n''\) (the differential equations (a) in § 1 of \textls{Dirichlet's} paper) to our differential equations. The system of differential equations (a) is of the sixteenth order, and seven integrals of the first order are known for it, reducing it to a system of the ninth order. The system (\(\alpha\)) is only of the tenth order, and for it we still know three integrals of the first order. Recasting the differential equations as we have done thus lowers by two the order of the system of differential equations still to be integrated, and in its place we have only two quadratures to carry out at the end. This change of form thus does as much as finding two integrals of the first order.

We point out expressly, however, that this gives our form of the differential equations an advantage only for integrating them and actually determining the motion. For the most general investigations of this motion, on the other hand, this form of the differential equations is less suitable, not only because it is less simple to derive, but also because the case of two equal axes calls for special consideration. When two axes are equal, the peculiarity is that their orientation is not completely determined by the shape of the fluid mass; it then depends in general on the motion at the instant in question as well, and remains arbitrary only if this motion is such that the axes stay equal to one another throughout. It is true that this case is always easy to investigate and so needs no further treatment, but the investigation can in turn take particular forms in special cases. The general investigations, such as the general proof that the motion is possible (§ 2 in \textls{Dirichlet's} paper), would therefore become rather lengthy because of the number of cases that would have to be treated separately.

Before we go on to special cases in which the differential equations (\(\alpha\)) can be integrated, it is useful to note that in a solution of these differential equations,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0209}{X}{193}\WHead{R}{193}{on the Motion of a Homogeneous Fluid Ellipsoid.}\WSig{\textsc{Riemann}'s collected mathematical works.}{13}}%
\Folio{R-0209}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0209}{193}}%
as follows immediately from their form, any change of sign of the functions \(u, v, \Wdots{3}, w'\) is allowed that leaves \(uvw\), \(uv'w'\), \(u'vw'\), \(u'v'w\) unchanged. First, then, we may change the signs of the functions \(u'\), \(v'\), \(w'\) all at once, and this interchanges the quantities \(\alpha, \beta, \Wdots{3}, \gamma''\) with the quantities \(\alpha_{,}, \beta_{,}, \Wdots{3}, \gamma_{,}''\), thus interchanging rows and columns in the system of quantities \(l, m, \Wdots{3}, n''\). Second, we may simultaneously reverse the signs in two of the pairs of quantities \(u, u'\); \(v, v'\); \(w, w'\), and this amounts to changing the sign of a coordinate axis, which carries the motion into its mirror image. This remark contains the reciprocity theorem found by \textls{Dedekind}.

\begin{center}
6.
\end{center}

We will now investigate the case in which one of the pairs of quantities \(u, u'\); \(v, v'\); \(w, w'\) is zero throughout, for example \(u=u'=0\); geometrically this assumption means that the principal axis always lies in the invariable plane of the whole moving mass and that the instantaneous axis of rotation is perpendicular to this principal axis.

The last six differential equations (\(\alpha\)) show at once that in this case the quantities
\[
(c-a)^2v,\ (c+a)^2v',\ (a-b)^2w,\ (a+b)^2w'
\tag*{(\(\mu\))}
\]
are constant and that the equations
\[
\begin{aligned}
(b+c-2a)\,vw+(b+c+2a)\,v'w' &= 0\\
(b-c+2a)\,vw'+(b-c-2a)\,v'w &= 0
\end{aligned}
\tag*{(\(\nu\))}
\]
must hold.

In going further we must distinguish whether a second of the three pairs of quantities is also zero or not. In general, all we can add is that, in consequence of equations (\(\mu\)), the quantities \(h\), \(k\), \(h_{,}\), \(k_{,}\) are constant, and hence so are the angles between the principal axes and the invariable plane of the whole moving mass, and that from the differential equations (\(\beta\)) and (\(\gamma\)) the proportions
\[
\begin{aligned}
g:h:k &= p:q:r\\
g_{,}:h_{,}:k_{,} &= p_{,}:q_{,}:r_{,}
\end{aligned}
\]
then follow as well, which simplify the solutions of these equations.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0210}{X}{194}\WHead{L}{194}{X. A Contribution to the Investigations}}%
\Folio{R-0210}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0210}{194}}%
\textit{\textls{First case.} Only one of the three pairs of quantities \(u, u'\); \(v, v'\); \(w, w'\) is equal to zero.}

If \(v\) and \(v'\) are not both zero, and neither are \(w\) and \(w'\), then equations \((\mu)\) and \((\nu)\) give
\[
\begin{aligned}
&\frac{v'^{2}}{v^{2}}=\frac{(2a-b-c)\,(2a+b-c)}{(2a+b+c)\,(2a-b+c)}=\left(\frac{a-c}{a+c}\right)^{4}\text{const.}\\
&\frac{w'^{2}}{w^{2}}=\frac{(2a-b-c)\,(2a-b+c)}{(2a+b+c)\,(2a+b-c)}=\left(\frac{a-b}{a+b}\right)^{4}\text{const.},
\end{aligned}
\tag*{(1)}
\]
and this, together with
\[
abc=\text{const.},
\]
shows that \(a\), \(b\), \(c\) and hence also \(v\), \(v'\), \(w\), \(w'\) are constant.

If we now set
\[
\begin{aligned}
&\frac{v^{2}}{(2a+b+c)\,(2a-b+c)}=\frac{v'^{2}}{(2a-b-c)\,(2a+b-c)}=S\\
&\frac{w^{2}}{(2a+b+c)\,(2a+b-c)}=\frac{w'^{2}}{(2a-b-c)\,(2a-b+c)}=T,
\end{aligned}
\tag*{(2)}
\]
the first three differential equations \((\alpha)\) give the three equations
\[
(4a^{2}-b^{2}-3c^{2})\,S+(4a^{2}-3b^{2}-c^{2})\,T=\frac{\varepsilon A}{2}-\frac{\sigma}{2a^{2}}
\tag*{(3)}
\]
and
\[
\left\{
\begin{aligned}
(b^{2}-c^{2})\,T&=\frac{\varepsilon B}{2}-\frac{\sigma}{2b^{2}}\\
(c^{2}-b^{2})\,S&=\frac{\varepsilon C}{2}-\frac{\sigma}{2c^{2}}.
\end{aligned}
\right.
\tag*{(4)}
\]
To find the values of \(S\), \(T\), and \(\sigma\) from these, form the equations
\[
b^{2}T+c^{2}S=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(b^{2}+s)\,(c^{2}+s)}
\]
and
\[
T+S=\frac{\sigma}{2b^{2}c^{2}}-\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{ds}{\Delta\,(b^{2}+s)\,(c^{2}+s)},
\]
from equations (4), and substitute these values into equation (3),
\[
(4a^{2}-b^{2}-c^{2})\,(T+S)-2\,(b^{2}T+c^{2}S)=\frac{\varepsilon A}{2}-\frac{\sigma}{2a^{2}}.
\]
This gives
\[
\frac{D\sigma}{2a^{2}b^{2}c^{2}}=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{ds}{\Delta}\left(\frac{2s+4a^{2}-b^{2}-c^{2}}{(b^{2}+s)\,(c^{2}+s)}+\frac{1}{a^{2}+s}\right),
\tag*{(5)}
\]
if for brevity we set
\[
4a^{4}-a^{2}\,(b^{2}+c^{2})+b^{2}c^{2}=D.
\tag*{(6)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0211}{X}{195}\WHead{R}{195}{on the Motion of a Homogeneous Fluid Ellipsoid.}\WSig{}{13*}}%
\Folio{R-0211}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0211}{195}}%
Substituting the value of \(\sigma\) into equations (4) then gives
\[
\frac{b^{2}-c^{2}}{b^{2}-a^{2}}\,DS=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(b^{2}+s)}\left(\frac{4a^{2}-c^{2}+b^{2}}{c^{2}+s}-\frac{b^{2}}{a^{2}+s}\right)
\tag*{(7)}
\]
and
\[
\frac{c^{2}-b^{2}}{c^{2}-a^{2}}\,DT=\frac{\varepsilon\pi}{2}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(c^{2}+s)}\left(\frac{4a^{2}-b^{2}+c^{2}}{b^{2}+s}-\frac{c^{2}}{a^{2}+s}\right).
\tag*{(8)}
\]

It remains to investigate what conditions \(a\), \(b\), \(c\) must satisfy for equations (7) and (8) together with equations (2) to give real values for \(v\), \(v'\), \(w\), \(w'\).

For \(\left(\frac{v'}{v}\right)^{2}\) and \(\left(\frac{w'}{w}\right)^{2}\) to be nonnegative, it is necessary and sufficient that
\[
(4a^{2}-(b+c)^{2})\,(4a^{2}-(b-c)^{2})\geqq 0.
\]
Thus \(a^{2}\) must be either \(\geqq\left(\frac{b+c}{2}\right)^{2}\) or \(\leqq\left(\frac{b-c}{2}\right)^{2}\).

If \(a\geqq\frac{b+c}{2}\), the quantities \(S\) and \(T\) must both be \(\geqq 0\) for equations (2) to give real values for \(v\), \(v'\), \(w\), \(w'\). But it is easy to show that when \(a\geqq\frac{b+c}{2}\), \(D\) and the two integrals on the right-hand sides of equations (7) and (8) are always positive. All we need do is put \(D\) in the form
\[
a^{2}\,(4a^{2}-(b+c)^{2})+bc\,(2a^{2}+bc)
\]
and the integral in (7) in the form
\[
\frac{\varepsilon\pi}{2a^{2}b^{2}c^{2}}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta^{3}}\,((4a^{2}-c^{2})\,s+a^{2}\,(4a^{2}+b^{2}-c^{2})-b^{2}c^{2}),
\]
and then note that \(a\geqq\frac{b+c}{2}\) gives the following inequalities: \(4a^{2}-(b+c)^{2}\geqq 0\), \(4a^{2}-c^{2}>0\), and further
\[
4a^{2}+b^{2}-c^{2}\geqq(b+c)^{2}+b^{2}-c^{2}=2b\,(b+c),
\]
and consequently
\[
a^{2}\,(4a^{2}+b^{2}-c^{2})\geqq 2b\,(b+c)\,a^{2}\geqq\tfrac{1}{2}\,b\,(b+c)^{3}>b^{2}c^{2}.
\]
From these inequalities it follows that both \(D\) and the integral in question have only positive terms, and the same holds for the integral on the right-hand side of equation (8), which we get from the first by interchanging \(b\) and \(c\). If we%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0212}{X}{196}\WHead{L}{196}{X. A Contribution to the Investigations}}%
\Folio{R-0212}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0212}{196}}%
now let \(a\) run from \(\frac{b+c}{2}\) to \(\infty\), then, if \(b>c\), \(T\) remains positive throughout, but \(S\) only as long as \(a<b\). The conditions for this case, with \(b\) denoting the larger of the two axes \(b\) and \(c\), are therefore
\[
\frac{b+c}{2}\leqq a\leqq b.
\tag*{(I)}
\]

To investigate the second case, when \(a^{2}\leqq\left(\frac{b-c}{2}\right)^{2}\), we will assume that \(b\) is the larger of the two axes \(b\) and \(c\), so that \(a\leqq\frac{b-c}{2}\). For \(v\), \(v'\), \(w\), \(w'\) to be real, we must then have \(S\leqq 0\) and \(T\geqq 0\). Since the inequalities
\[
b^{2}\geqq(2a+c)^{2}>4a^{2}+c^{2}
\]
show that in our case the integral on the right-hand side of equation (8) is always negative, the latter condition \(T\geqq 0\) will be satisfied only if \(D\,(c^{2}-a^{2})\geqq 0\), that is, if \(c^{2}\) is either \(<\frac{a^{2}\,(b^{2}-4a^{2})}{b^{2}-a^{2}}\) or \(\geqq a^{2}\). This case thus splits again into two cases, and since \(\frac{a^{2}\,(b^{2}-4a^{2})}{b^{2}-a^{2}}<a^{2}\), these are separated by a finite interval, so that there is no continuous transition from one to the other. Since the integral in equation (7), as long as \(c^{2}\leqq a^{2}\), can only be positive by the two inequalities \(c^{2}+s\leqq a^{2}+s\), \(4a^{2}-c^{2}+b^{2}>b^{2}\), the conditions to be satisfied in the first of these cases reduce to \(a\leqq\frac{b-c}{2}\) or
\[
c\leqq b-2a\quad\text{and}\quad c^{2}<\frac{a^{2}\,(b^{2}-4a^{2})}{b^{2}-a^{2}},
\tag*{(II)}
\]
and in the second to
\[
a\leqq\frac{b-c}{2}\quad\text{and}\int\limits_{0}^{\infty}\frac{s\,ds}{\Delta\,(b^{2}+s)}\left(\frac{4a^{2}-c^{2}+b^{2}}{c^{2}+s}-\frac{b^{2}}{a^{2}+s}\right)\leqq 0.
\tag*{(III)}
\]
It is easy to see that as \(a\) runs through the values from 0 to \(c\), the integral on the left-hand side of the last inequality remains negative as long as \(a\leqq\frac{c}{2}\), whereas it takes a positive value for \(a=c\); as we see, though, to determine precisely the limits within which this inequality is satisfied we have to solve a transcendental equation.

As for the sign of \(\sigma\), which, as is well known, decides whether the motion is possible without external pressure, we can note that the value found above for this quantity can be put in the form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0213}{X}{197}\WHead{R}{197}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0213}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0213}{197}}%
\[
\frac{\varepsilon\pi}{D}\int\limits_{0}^{\infty}\frac{3s^{2}+6a^{2}s+D}{\Delta^{3}}\,ds,
\]
and so is certainly positive in cases I and III, where \(D>0\), but becomes negative for a negative value of \(D\), at least as long as its absolute value is below a certain limit.

\begin{center}
7.
\end{center}

\textit{\textls{Second case.} Two of the pairs of quantities \(u, u'\); \(v, v'\); \(w, w'\) are zero.}

We still have to consider the case in which two of the pairs of quantities \(u\), \(u'\); \(v\), \(v'\); \(w\), \(w'\) remain zero throughout, so that rotation takes place about only one principal axis.

If, besides \(u\) and \(u'\), \(v\) and \(v'\) are also zero throughout, the equations \((\mu)\) and \((\nu)\) reduce to
\[
(a-b)^{2}w=\text{const.}=\tau\qquad\qquad(a+b)^{2}w'=\text{const.}=\tau',
\]
and the first three differential equations \((\alpha)\) therefore give
\[
\begin{aligned}
\frac{\tau^{2}}{(a-b)^{3}}+\frac{\tau'^{2}}{(a+b)^{3}}-\tfrac{1}{2}\,\frac{d^{2}a}{dt^{2}}&=\varepsilon aA-\frac{\sigma}{a}\\
\frac{\tau^{2}}{(b-a)^{3}}+\frac{\tau'^{2}}{(b+a)^{3}}-\tfrac{1}{2}\,\frac{d^{2}b}{dt^{2}}&=\varepsilon bB-\frac{\sigma}{b}\\
-\tfrac{1}{2}\,\frac{d^{2}c}{dt^{2}}&=\varepsilon cC-\frac{\sigma}{c},
\end{aligned}
\tag*{(1)}
\]
which together with
\[
abc=a_{0}b_{0}c_{0}
\]
determine the quantities \(a\), \(b\), \(c\), and \(\sigma\) as functions of time. The principle of conservation of vis viva gives the first integral
\[
\tfrac{1}{2}\left(\left(\frac{da}{dt}\right)^{2}+\left(\frac{db}{dt}\right)^{2}+\left(\frac{dc}{dt}\right)^{2}\right)+\frac{\tau^{2}}{(a-b)^{2}}+\frac{\tau'^{2}}{(a+b)^{2}}=2\varepsilon H+\text{const.},
\tag*{(2)}
\]
for these differential equations, from which it follows at once that if \(\tau\) is not zero, the principal axes \(a\) and \(b\) can never become equal.

Apart from the cases already investigated by \textls{Maclaurin} and \textls{Dirichlet}, in which \(a=b\), there is one more case in which the motion can be determined in closed form: when the quantities \(a\), \(b\), \(c\) are constant. In this case, eliminating \(\sigma\) from (1) gives the two equations%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0214}{X}{198}\WHead{L}{198}{X. A Contribution to the Investigations}}%
\Folio{R-0214}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0214}{198}}%
\[
\begin{gathered}
\frac{\tau'^2}{(b+a)^3}+\frac{\tau^2}{(b-a)^3}=\frac{\varepsilon\pi}{b}\int\limits_0^\infty\frac{ds}{\Delta}\,\frac{(b^2-c^2)s}{(b^2+s)(c^2+s)}=K\\[1ex]
\frac{\tau'^2}{(b+a)^3}-\frac{\tau^2}{(b-a)^3}=\frac{\varepsilon\pi}{a}\int\limits_0^\infty\frac{ds}{\Delta}\,\frac{(a^2-c^2)s}{(a^2+s)(c^2+s)}=L,
\end{gathered}
\tag*{(3)}
\]

\noindent where we may denote the integrals on the right by \(K\) and \(L\); the equations can also be written in the form
\[
w'^2=\frac{\tau'^2}{(b+a)^4}=\frac{\varepsilon\pi}{2}\int\limits_0^\infty\frac{ds}{\Delta}\left(\frac{s+ab}{(a^2+s)(b^2+s)}-\frac{c^2}{ab(c^2+s)}\right)
\tag*{(4)}
\]
and
\[
w^2=\frac{\tau^2}{(b-a)^4}=\frac{\varepsilon\pi}{2}\int\limits_0^\infty\frac{ds}{\Delta}\left(\frac{s-ab}{(a^2+s)(b^2+s)}+\frac{c^2}{ab(c^2+s)}\right).
\tag*{(5)}
\]

If, as in the cases considered earlier, we take \(b\) to denote the larger of the two axes \(a\) and \(b\), then these two equations give positive values for \(\tau^2\) and \(\tau'^2\) if and only if \(K\) is positive and greater in absolute value than \(L\); and it is clear that the first condition is met as long as \(c<b\). The second condition is met when \(c=a\), so that \(L=0\), and therefore, since \(K\) and \(L\) vary continuously with \(c\), throughout a finite domain on both sides of this value as well. But this domain does not extend to the values \(b\) and 0; for at \(c=b\), \(\tau'^2\) would become negative, and for an infinitely small \(c\), \(\tau^2\) would become negative, since then
\[
\frac{K}{c}=\varepsilon\pi\int\limits_0^\infty\frac{ds}{s^{\frac{1}{2}}(1+s)^{\frac{3}{2}}(1+\frac{b^2}{a^2}s)^{\frac{1}{2}}},\qquad
\frac{L}{c}=\varepsilon\pi\int\limits_0^\infty\frac{ds}{s^{\frac{1}{2}}(1+s)^{\frac{3}{2}}(1+\frac{a^2}{b^2}s)^{\frac{1}{2}}}
\]

\noindent and consequently \(L>K\). If \(b\) increases to infinity while \(a\) and \(c\) remain finite, then \(L\) can remain less than \(K\) only if \(a^2-c^2\) at the same time decreases indefinitely; both limits for \(c\) thus differ from \(a\) by only an infinitely small amount. If, on the other hand, \(b\) comes infinitely close to its lower limit \(a\), then the upper limit for \(c\), where \(\tau'^2=0\), converges to \(a\), and the lower limit converges to a value for which the integral on the right-hand side of (5) vanishes. To find this value, we set \(\frac{c}{a}=\sin\psi\) and get the equation
\[
(-5+2\cos 2\psi+\cos 4\psi)(\pi-2\psi)+10\sin 2\psi+2\sin 4\psi=0,
\]

\noindent which has only one root between \(\psi=0\) and \(\psi=\frac{\pi}{2}\); this root gives%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0215}{X}{199}\WHead{R}{199}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0215}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0215}{199}}%
\[
\frac{c}{a}=0{,}303327\Wdots{2}.
\]

\noindent Of course, for \(b=a\), \(c\) can take any value between 0 and \(b\), since \(\tau^2\) is then always zero because of the factor \(b-a\). This gives the case investigated by \textls{Maclaurin}, whereas for \(w^2=w'^2\) we get the two cases found by \textls{Jacobi} and \textls{Dedekind}.

The case we have just treated coincides, for \(b=a\), with case (I) of the preceding article and, when
\[
\frac{w^2}{(b+c+2a)(b-c+2a)}=\frac{w'^2}{(b+c-2a)(b-c-2a)},
\]

\noindent with case (III). Thus of the four cases we have found so far in which the fluid ellipsoid does not change its shape during the motion, these three are continuously connected with one another, while case (II) remains isolated.

\begin{center}8.\end{center}

If we ask whether there are any other cases besides these four in which the principal axes remain constant during the motion, we are led to a rather lengthy calculation, which we will only sketch briefly, since it gives only a negative result.

From the assumption that \(a\), \(b\), \(c\) are constant, we can easily conclude first of all that \(\sigma\) is constant by multiplying the first three differential equations \((\alpha)\) by \(a\), \(b\), \(c\), adding them, and then using integral equation I, Art. 4, that is, the theorem of conservation of vis viva.

Differentiating these three equations and substituting the values of \(\frac{du}{dt}\), \(\frac{du'}{dt}\), \Wdots{3}, \(\frac{dw'}{dt}\) from the last six differential equations \((\alpha)\) then gives the three equations
\[
\begin{aligned}
&(b-c)u(vw-v'w')+(b+c)u'(v'w-vw')=0\\
&(c-a)v(wu-w'u')+(c+a)v'(w'u-wu')=0\\
&(a-b)w(uv-u'v')+(a+b)w'(u'v-uv')=0,
\end{aligned}
\tag*{(1)}
\]

\noindent one of which follows from the other two.

I. If none of the six quantities \(u\), \(u'\), \Wdots{3}, \(w'\) is zero, these equations tell us that the quantities in each of the following three pairs are equal. Let us denote their common values by \(2a'\), \(2b'\), \(2c'\):
\[
\begin{aligned}
&(a-c)\frac{v}{v'}+(a+c)\frac{v'}{v}=(a-b)\frac{w}{w'}+(a+b)\frac{w'}{w}=2a'\\
&(b-a)\frac{w}{w'}+(b+a)\frac{w'}{w}=(b-c)\frac{u}{u'}+(b+c)\frac{u'}{u}=2b'\\
&(c-b)\frac{u}{u'}+(c+b)\frac{u'}{u}=(c-a)\frac{v}{v'}+(c+a)\frac{v'}{v}=2c'.
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0216}{X}{200}\WHead{L}{200}{X. A Contribution to the Investigations}}%
\Folio{R-0216}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0216}{200}}%
\noindent We then find \(a'^2-b'^2=a^2-b^2\), \(b'^2-c'^2=b^2-c^2\), so that we can set
\[
aa-a'a'=bb-b'b'=cc-c'c'=\theta
\]

\noindent and get from the first three differential equations \((\alpha)\)
\[
2\pi a'=\text{const.},\qquad 2\chi b'=\text{const.},\qquad 2\varrho c'=\text{const.},
\]

\noindent if for brevity we denote \(vv'+ww'\), \(ww'+uu'\), \(uu'+vv'\) by \(\pi\), \(\chi\), \(\varrho\). From these equations and the equation
\[
\begin{gathered}
(a^2-b^2)(a^2-c^2)\pi+(b^2-a^2)(b^2-c^2)\chi+(c^2-a^2)(c^2-b^2)\varrho\\
=\tfrac{1}{4}(\omega^2-\omega_{,}^2),
\end{gathered}
\]

\noindent which is easily derived from integral equations II and III, it follows, unless \(a=b=c\), that \(\theta\) and consequently \(u\), \(u'\), \Wdots{3}, \(w'\) must be constant. But it is easy to see that the last six differential equations \((\alpha)\) then cannot be satisfied; this proves, unless all three axes are equal, that the assumption that \(u\), \(u'\), \Wdots{3}, \(w'\) are all nonzero is inadmissible.

The assumption \(a=b=c\) would lead to the case of a sphere at rest; \(u'\), \(v'\), \(w'\) all come out \(=0\), but \(u\), \(v\), \(w\) remain entirely arbitrary, since the position of the axes can be changed at will at any instant.

II. The only assumption left, then, is that one of the quantities \(u\), \(u'\), \Wdots{3}, \(w'\) is zero, and this, as we shall see in a moment, always entails the assumption investigated earlier, that one of the three pairs of quantities \(u\), \(u'\); \(v\), \(v'\); \(w\), \(w'\) vanishes.

1. If one of the quantities \(u'\), \(v'\), \(w'\) is zero, if for example \(u'=0\), equations (1) give
\[
(b-c)uvw=0,\qquad (b-c)uv'w'=0,
\]

\noindent and these admit only one of the following assumptions: first, the assumption investigated earlier; second, \(b=c\); third, \(v=0\) and \(w'=0\), or \(v'=0\) and \(w=0\), which is not essentially different.

If \(b=c\), \(u\) remains entirely arbitrary, so it can also be set \(=0\), which brings us back to the case investigated earlier.

If \(v=0\) and \(w'=0\), the differential equations \((\alpha)\) give
\[
(b-c-2a)uv'w=0,\ (c+a-2b)uv'w=0,\ (a-b+2c)uv'w=0,
\]

\noindent and if we add the first of these equations to the second we get
\[
-(a+b)uv'w=0;
\]

\noindent so besides the quantities \(u'\), \(v\), \(w'\), one of the quantities \(u\), \(v'\), \(w\) must also be zero, which again brings us back to the case investigated earlier.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0217}{X}{201}\WHead{R}{201}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0217}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0217}{201}}%
2. Finally, if one of the quantities \(u\), \(v\), \(w\) is zero, if for example \(u=0\), equations (1) give
\[
u'v'w=0,\qquad u'vw'=0,
\]

\noindent and these equations lead either to our earlier assumption, or to the assumption \(u=v'=w'=0\), which is not essentially different from the one just investigated, \(u'=v=w'=0\), or, finally, to the assumption \(u=v=w=0\). Under this assumption, however, the differential equations \((\alpha)\) give \(v'w'=w'u'=u'v'=0\), so two of the quantities \(u'\), \(v'\), \(w'\) must also be zero, which again gives the case treated earlier.

We have thus found that constancy of shape is necessarily accompanied by constancy of the state of motion, that is, whenever the fluid mass continues to form the same body, the relative motion of all parts of this body also remains the same throughout. In this case we can picture the absolute motion in space as composed of two simpler motions, by imagining that we impart first to the fluid mass an internal motion in which the fluid particles move in similar, parallel ellipses perpendicular to a principal section, and then to the whole system a uniform rotation about an axis lying in this principal section. If, as assumed above, this principal section is perpendicular to the principal axis \(a\), then the cosines of the angles between the axis of rotation and the principal axes are 0, \(\frac{h}{\omega}\), \(\frac{k}{\omega}\), and the period of rotation is \(\frac{2\pi}{\sqrt{q^2+r^2}}\). Further, 0, \(b\,\frac{h_{,}}{\omega_{,}}\), \(c\,\frac{k_{,}}{\omega_{,}}\) are the coordinates of the endpoint of the instantaneous axis of rotation referred to the principal axes, and in the internal motion the elliptical paths of the fluid particles are parallel to the plane tangent to the ellipsoid at this point, with their centers lying on this axis of rotation. The particles move in these paths so that the radius vectors drawn to the centers sweep out equal areas in equal times, and they go around them in the time \(\frac{2\pi}{\sqrt{q_{,}^2+r_{,}^2}}\).

\begin{center}9.\end{center}

We now return to the motion of the fluid mass when \(u\), \(u'\); \(v\), \(v'\) are zero throughout, so that rotation takes place about only one principal axis, and first note that equations (1) of Art. 7, according to which%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0218}{X}{202}\WHead{L}{202}{X. A Contribution to the Investigations}}%
\Folio{R-0218}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0218}{202}}%
the principal axes change in this case, can be given another mechanical interpretation that is easier to picture. We can in fact regard them as the equations for the motion of a material point \((a, b, c)\) of mass 1, constrained to remain on a surface defined by the equation \(abc = \text{const.}\) and driven by forces whose potential function is equal in magnitude and opposite in sign to the quantity
\[\frac{\tau^2}{(a-b)^2} + \frac{\tau'^2}{(a+b)^2} - 2\varepsilon H.\]

If we denote this quantity by \(G\), the equations for both motions can be put in the form
\[\frac{d^2 a}{dt^2}\,\delta a + \frac{d^2 b}{dt^2}\,\delta b + \frac{d^2 c}{dt^2}\,\delta c + \delta G = 0 \tag*{(1)}\]
for all infinitely small values of \(\delta a\), \(\delta b\), \(\delta c\) that satisfy the condition \(abc = \text{const.}\); and the theorem of conservation of mechanical energy gives
\[\tfrac12\left(\left(\frac{da}{dt}\right)^2 + \left(\frac{db}{dt}\right)^2 + \left(\frac{dc}{dt}\right)^2\right) + G = \text{const.},\]
so that the part of the mechanical energy independent of the change of shape of the fluid mass is \(= G\).

For \(a\), \(b\), \(c\), and hence the shape and state of motion of the fluid ellipsoid, to remain constant when \(\frac{da}{dt}\), \(\frac{db}{dt}\), \(\frac{dc}{dt}\) are zero, it is obviously necessary and sufficient that the first-order variation of the function \(G\) in the variable quantities \(a\), \(b\), \(c\), subject to the condition \(abc = \text{const.}\), vanish, which leads to equations (3) or (4) and (5) of Art. 7. But if the value of the function is not a minimum, the constancy of the state of motion is only an unstable one; we can then always specify arbitrarily small changes in the state of the fluid mass that bring about a complete change in that state.

To examine the second-order variation directly when the first-order variation of the function \(G\) vanishes would be very involved; but the question whether the function has a minimum value in this case can be settled as follows.

First, it is easy to show that whatever values \(\tau^2\), \(\tau'^2\), and \(a\), \(b\), \(c\) may have, the function must always have a minimum for some system of values of the independently variable quantities. This obviously follows from three facts: first, in the limiting case where the axes become infinitely small or%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0219}{X}{203}\WHead{R}{203}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0219}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0219}{203}}%
infinitely large, the function \(G\) approaches a limiting value that is not negative; second, values of \(a\), \(b\), \(c\) can always be specified for which \(G\) becomes negative; and third, \(G\) can never become negatively infinite. Now these three properties of the function \(G\) follow from known properties of the function \(H\). The function \(H\) takes its greatest value when the fluid mass takes the shape of a sphere, namely the value \(2\pi\varrho^2\), where \(\varrho\) denotes the radius of this sphere, that is, \(\sqrt[3]{abc}\); further, \(H\) becomes infinitely small when one of the axes becomes infinitely large and hence at least one other becomes infinitely small, but in such a way that when \(b\) increases to infinity, \(Hb\) does not become infinitely small, and so in the function \(G\), unless \(a\) also increases to infinity, the negative part always eventually outweighs the positive part.

If \(\tau^2\) is not zero, the values of \(a\), \(b\), \(c\) satisfying \(b > a\) must already include a system of values at which the function attains a minimum; for the three conditions above from which the existence of a minimum follows are satisfied already in this domain of quantities, since \(G\) does not become negative in the limiting case \(a = b\) either.

We can now go on to ask how many solutions equations (3) of Art. 7 admit, which give the condition for the first-order variation to vanish. It is easy to carry out this investigation if we also consider the values taken by the resulting expressions for \(\tau^2\) and \(\tau'^2\) at complex values of the quantities \(a\), \(b\), \(c\). We cannot, however, include this investigation in the present paper and must content ourselves with stating the result we will need later.

If \(\tau^2\) is not zero, equations (3) admit only one solution on each side of \(b = a\); thus on each side of this equation the first-order variation vanishes for only one system of values, and for this system the function \(G\) must attain its minimum, which we will denote by \(G^*\).

If \(\tau^2\) is zero, the first-order variation always vanishes for \(b = a\) and a value of \(c\) that for \(\tau'^2 = 0\) is equal to \(a\) and decreases steadily as \(\tau'^2\) increases. For this system of values the second-order variation can easily be written as a sum of multiples of \((\delta a + \delta b)^2\) and \((\delta a - \delta b)^2\), and the coefficient of \((\delta a + \delta b)^2\) is always positive, since, as we know from the earlier investigations, the function here takes its least value among all the values it can take for \(b = a\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0220}{X}{204}\WHead{L}{204}{X. A Contribution to the Investigations}}%
\Folio{R-0220}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0220}{204}}%
But the coefficient of \((\delta a - \delta b)^2\) is
\[\frac{\varepsilon\pi}{2}\int\limits_0^\infty \frac{ds}{\Delta}\left(\frac{s - ab}{(a^2+s)\,(b^2+s)} + \frac{c^2}{ab\,(c^2+s)}\right),\]
so it is positive only if \(\frac{c}{a} > 0{,}303327\Wdots{3}\) and consequently \(\tau'^2 < \varepsilon\pi\varrho^4 \pdot 8{,}64004\Wdots{3}\), but negative if \(\tau'^2\Sic{33}\) exceeds this value.

Thus the function \(G\) has a minimum \((G^*)\) for this system of values only in the first case, and examining equations (3) shows that the first-order variation then vanishes only for this system of values. In the latter case, however, it has a saddle value; it must then necessarily have a minimum \((G^*)\) for two further systems of values, and examining equations (3) shows that the first-order variation vanishes for only two further systems of values, one obtained from the other by interchanging \(b\) and \(a\).

This investigation thus shows that in the case known since \textls{Maclaurin}, in which an oblate ellipsoid of revolution rotates about its shorter axis, the state of motion has only an unstable constancy once the ratio of the shorter axis to the others is less than \(0{,}303327\) \Wdots{3}; in this case, at the slightest difference between the other two axes, the fluid mass would change its shape and state of motion completely and begin to oscillate without end about the state corresponding to the minimum of the function \(G\). This state consists of a uniform rotation of an ellipsoid with unequal axes about its shortest axis, combined with an internal motion in the same direction, in which the particles move in ellipses similar to one another and perpendicular to the axis of rotation. The period of revolution is equal to the period of rotation, so that each particle returns to its initial position after just half a rotation of the ellipsoid.

\begin{center}
10.
\end{center}

If the mechanical energy of the system,
\[\tfrac12\left(\left(\frac{da}{dt}\right)_0^2 + \left(\frac{db}{dt}\right)_0^2 + \left(\frac{dc}{dt}\right)_0^2\right) + G_0 = \varOmega,\]
which obviously cannot be less than \(G^*\), is negative, the shape of the ellipsoid can go on oscillating only within a finite domain bounded by the inequality \(G \leqq \varOmega\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0221}{X}{205}\WHead{R}{205}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0221}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0221}{205}}%
When \(\varOmega - G^*\) can be treated as infinitely small, we can easily investigate these oscillations.

If we substitute in the function \(G\) for \(c\) the value given by the equation \(abc = a_0 b_0 c_0\), then equation (1) of the preceding article gives
\[\frac{d^2 a}{dt^2} - \frac{c}{a}\,\frac{d^2 c}{dt^2} + \frac{\partial G}{\partial a} = 0, \quad \frac{d^2 b}{dt^2} - \frac{c}{b}\,\frac{d^2 c}{dt^2} + \frac{\partial G}{\partial b} = 0.\]
The values of \(a\), \(b\), \(c\) can now at all times differ only infinitely little from the values that correspond to the minimum of \(G\), and if we denote the deviations at time \(t\) by \(\delta a\), \(\delta b\), \(\delta c\) and neglect the higher-order terms, we get the equations
\begin{gather*}
\frac{\delta a}{a} + \frac{\delta b}{b} + \frac{\delta c}{c} = 0\\
\frac{d^2\delta a}{dt^2} - \frac{c}{a}\,\frac{d^2\delta c}{dt^2} + \frac{\partial^2 G}{\partial a^2}\,\delta a + \frac{\partial^2 G}{\partial a\partial b}\,\delta b = 0 \tag*{(1)}\\
\frac{d^2\delta b}{dt^2} - \frac{c}{b}\,\frac{d^2\delta c}{dt^2} + \frac{\partial^2 G}{\partial b^2}\,\delta b + \frac{\partial^2 G}{\partial a\partial b}\,\delta a = 0,
\end{gather*}
between them. As is well known, these can be satisfied by setting \(\frac{d^2\delta a}{dt^2} = -\mu\mu\delta a\), \(\frac{d^2\delta b}{dt^2} = -\mu\mu\delta b\), and hence \(\frac{d^2\delta c}{dt^2} = -\mu\mu\delta c\) as well, and then determining the constant \(\mu\mu\) so that one of the equations is a consequence of the others. This last condition on \(\mu\mu\) is equivalent to requiring that the expression of the second degree in the quantities \(\delta a\), \(\delta b\)
\[2\delta^2 G - \mu\mu\,(\delta a^2 + \delta b^2 + \delta c^2)\]
become the square of a linear expression in these quantities; and since \(\delta^2 G\) and \(\delta a^2 + \delta b^2 + \delta c^2\) are essentially positive, this condition is always satisfied by two positive values of \(\mu\mu\), which become equal when \(\delta^2 G\) and \(\delta a^2 + \delta b^2 + \delta c^2\) differ only by a constant factor. These two values of \(\mu\mu\) give two solutions of the differential equations (1) in which \(\delta a\), \(\delta b\), \(\delta c\) vary in proportion to a periodic function of time of the form \(\sin(\mu t + \text{const.})\), and from which their general solution can be put together.

Taken separately, each gives periodic, infinitely small oscillations of the shape and state of motion. To be sure, this would only show that there are two kinds of oscillations that come closer to being periodic the smaller they are; the existence of finite periodic oscillations, however, follows from the following consideration.

If \(\varOmega\) is negative, \(a\) must obviously take one and the same value%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0222}{X}{206}\WHead{L}{206}{X. A Contribution to the Investigations}}%
\Folio{R-0222}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0222}{206}}%
more than once. If we consider the motion from the instant when \(a\) first takes such a value, the motion will be completely determined by the initial values of \(\frac{da}{dt}\), \(\frac{db}{dt}\), and \(b\); and so the values that these quantities take when \(a\) later takes this value again are functions of their initial values. We will denote these functions collectively by \(\chi\). The motion will be periodic if their values are equal to the initial values. But by the equation \(abc = {}\)const. and the theorem of vis viva, when \(b\) and \(\frac{da}{dt}\) return to their initial values, \(c\), \(\frac{db}{dt}\), and \(\frac{dc}{dt}\) must also return to their initial values. Thus there are only two conditions to satisfy; and by forming the derivatives of the functions \(\chi\) for the case of infinitely small oscillations, we can show that these equations of condition do not contradict one another and have real roots within a finite domain.

For these periodic oscillations the quantities \(a\), \(b\), \(c\) can be expressed as functions of time by \textls{Fourier} series, though all the constants can be determined only approximately, except in the case treated by \textls{Dirichlet}. This can be done, for example, by extending to higher-order terms the expansion made above for the case of infinitely small oscillations.

It seemed to us worth the trouble to give these motions at least a cursory examination, since in simplicity they come next to the motions in which the shape and state of motion are constant. We will now extend the investigation that we carried out in the preceding article for the case in which rotation takes place about only one principal axis to all motions satisfying \textls{Dirichlet's} assumption.

\begin{center}
11.
\end{center}

To put the differential equations (\(\alpha\)) into a form easier to take in for this purpose, let us replace the quantities \(u\), \(v\), \(\Wdots{3}\), \(w'\) by \(g\), \(h\), \(\Wdots{3}\), \(k_{,}\), and extend the meaning of \(G\) so that it denotes the expression
\[
\tfrac{1}{4}\left\{\begin{array}{l}
\left(\dfrac{g+g_{,}}{b-c}\right)^{2}+\left(\dfrac{h+h_{,}}{c-a}\right)^{2}+\left(\dfrac{k+k_{,}}{a-b}\right)^{2}+\\[1ex]
\left(\dfrac{g-g_{,}}{b+c}\right)^{2}+\left(\dfrac{h-h_{,}}{c+a}\right)^{2}+\left(\dfrac{k-k_{,}}{a+b}\right)^{2}
\end{array}\right\}-2\varepsilon\pi\int\limits_{0}^{\infty}\frac{a_{0}\,b_{0}\,c_{0}\,ds}{\sqrt{(a^{2}+s)\,(b^{2}+s)\,(c^{2}+s)}},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0223}{X}{207}\WHead{R}{207}{on the Motion of a Homogeneous Fluid Ellipsoid.}}%
\Folio{R-0223}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0223}{207}}%
\noindent and thus again the part of the mechanical energy independent of the change of shape.

We then have
\[
\begin{aligned}
p &= \frac{\partial G}{\partial g},\ q = \frac{\partial G}{\partial h},\ r = \frac{\partial G}{\partial k}\\
p_{,} &= \frac{\partial G}{\partial g_{,}},\ q_{,} = \frac{\partial G}{\partial h_{,}},\ r_{,} = \frac{\partial G}{\partial k_{,}},
\end{aligned}
\]
so the last six differential equations (\(\alpha\)) can be written in the form
\[
\begin{aligned}
\frac{dg}{dt} &= h\,\frac{\partial G}{\partial k} - k\,\frac{\partial G}{\partial h}, & \frac{dg_{,}}{dt} &= h_{,}\,\frac{\partial G}{\partial k_{,}} - k_{,}\,\frac{\partial G}{\partial h_{,}}\\
\frac{dh}{dt} &= k\,\frac{\partial G}{\partial g} - g\,\frac{\partial G}{\partial k}, & \frac{dh_{,}}{dt} &= k_{,}\,\frac{\partial G}{\partial g_{,}} - g_{,}\,\frac{\partial G}{\partial k_{,}}\\
\frac{dk}{dt} &= g\,\frac{\partial G}{\partial h} - h\,\frac{\partial G}{\partial g}, & \frac{dk_{,}}{dt} &= g_{,}\,\frac{\partial G}{\partial h_{,}} - h_{,}\,\frac{\partial G}{\partial g_{,}},
\end{aligned}
\tag*{(1)}
\]
while the first three become
\[
\frac{d^{2}a}{dt^{2}}+\frac{\partial G}{\partial a}-2\,\frac{\sigma}{a}=0,\ \frac{d^{2}b}{dt^{2}}+\frac{\partial G}{\partial b}-2\,\frac{\sigma}{b}=0,\ \frac{d^{2}c}{dt^{2}}+\frac{\partial G}{\partial c}-2\,\frac{\sigma}{c}=0.
\tag*{(2)}
\]
We note at the same time that if \(\omega = 0\), three integral equations, \(g = 0\), \(h = 0\), \(k = 0\), follow from integral equation II; that is, these quantities always remain zero if they are zero at the outset. The same holds, of course, for the quantities \(g_{,}\), \(h_{,}\), \(k_{,}\).

It is now easy to see from the differential equations (1) and (2) that the vanishing of the first-order variation of the function \(G\) in the nine variable quantities \(a\), \(b\), \Wdots{3}, \(k_{,}\), which are subject to the three conditions
\[
abc = \text{const.},\quad g^{2}+h^{2}+k^{2}=\omega^{2},\quad g_{,}^{2}+h_{,}^{2}+k_{,}^{2}=\omega_{,}^{2},
\]
is necessary and sufficient for
\[
\frac{d^{2}a}{dt^{2}},\ \frac{d^{2}b}{dt^{2}},\ \frac{d^{2}c}{dt^{2}},\ \frac{dg}{dt},\ \Wdots{3},\ \frac{dk_{,}}{dt}
\]
to become zero, and hence for the shape and state of motion of the ellipsoid to remain constant when \(\frac{da}{dt}\), \(\frac{db}{dt}\), \(\frac{dc}{dt}\) are zero. We have already discussed in full the cases in which this happens. But here again it is easy to see that the function \(G\) must have a minimum for at least one system of values of the independently variable quantities, since in the sole limiting case, when the axes become infinitely large or infinitely small, it converges to a limiting value that is not negative, and, as we have already seen, always becomes negative for certain values of the independently variable quantities without ever becoming negatively infinite. For the constant state of motion corresponding to such a minimum,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0224}{X}{208}\WHead{L}{208}{X. A Contribution to the Investigations}}%
\Folio{R-0224}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0224}{208}}%
it follows from the theorem of conservation of vis viva that any infinitely small deviation from it that satisfies \textls{Dirichlet's} assumption results in only infinitely small oscillations, whereas in any other case the constancy of the shape and state of motion is only an unstable one. Finding the states of motion that correspond to a minimum of \(G\) is important not only for determining the possible stable shapes of a moving fluid mass subject to gravity, but would also have to form the basis for integrating our differential equations by infinite series; so we will now investigate in which of the cases where its first-order variation vanishes the function \(G\) has a minimum. From each of the cases found earlier in which the ellipsoid retains its shape, we do indeed get several systems of values of the quantities \(a\), \(b\), \Wdots{3}, \(k_{,}\) by interchanging the axes and changing the signs of the quantities \(g\), \(h\), \Wdots{3}, \(k_{,}\), all of which make the first-order variation of the function \(G\) vanish; but we can group them together here, since the function \(G\) has the same value for all of them and the same holds for all of them as far as our question is concerned.

Before considering the individual cases, we must also note that the investigation takes a special, simpler form if \(\omega\) or \(\omega_{,}\) is zero, since \(g\), \(h\), \(k\) or \(g_{,}\), \(h_{,}\), \(k_{,}\) then drop out of the function \(G\) entirely. The earlier investigation of the constant states of motion gives only two essentially different cases in which one of these two quantities becomes zero. In the case treated in Art. 6 this can happen only if
\[
\frac{w'^{2}}{w^{2}}=\frac{(2a-b-c)\,(2a-b+c)}{(2a+b+c)\,(2a+b-c)}=\left(\frac{a-b}{a+b}\right)^{4},
\]
and hence if the expression
\[
b^{2}c^{2}+a^{2}b^{2}+a^{2}c^{2}-3a^{4},
\tag*{(3)}
\]
which we will denote by \(E\), is zero; and then indeed either \(\omega\) or \(\omega_{,}\) turns out to be zero. But when solved for \(a\), the equation \(E = 0\) gives only one positive root, which lies between \(\frac{b+c}{2}\) and \(b\), so it can be satisfied only in case (I). Besides this case, the case investigated in Art. 7 also gives \(\omega\) or \(\omega_{,}\) equal to zero when \(\tau^{2}=\tau'^{2}\).

We can first show that in cases (I), (II), and (III) the function \(G\) cannot have a minimum value, because it is always possible, while \(a\), \(b\), \(c\) remain constant, to vary the quantities \(g\), \(h\), \Wdots{3}, \(k_{,}\) so that the value of the function decreases still further. Since%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0225}{X}{209}\WHead{R}{209}{on the Motion of a Homogeneous Fluid Ellipsoid.}\WSig{\textsc{Riemann}'s collected mathematical works.}{14}}%
\Folio{R-0225}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0225}{209}}%
\(g\) and \(g_{,}\) are zero, and \(h, h_{,}, k, k_{,}\), except in the case \(E=0\), are nonzero, the variations of these quantities are subject to the conditions
\[
\delta g^2+2h\delta h+2k\delta k=0,\qquad \delta g_{,}^2+2h_{,}\delta h_{,}+2k_{,}\delta k_{,}=0,
\]
and the variation of \(G\) is
\[
\tfrac{1}{4}\left(\left(\frac{\delta g+\delta g_{,}}{b-c}\right)^2+\left(\frac{\delta g-\delta g_{,}}{b+c}\right)^2\right)+\frac{\partial G}{\partial h}\,\delta h+\frac{\partial G}{\partial k}\,\delta k+\frac{\partial G}{\partial h_{,}}\,\delta h_{,}+\frac{\partial G}{\partial k_{,}}\,\delta k_{,},
\]
or, since
\[
\frac{\partial G}{\partial h}:\frac{\partial G}{\partial k}=h:k,\quad \frac{\partial G}{\partial h_{,}}:\frac{\partial G}{\partial k_{,}}=h_{,}:k_{,},
\]

\[
\delta G=\tfrac{1}{4}\left(\left(\frac{\delta g+\delta g_{,}}{b-c}\right)^2+\left(\frac{\delta g-\delta g_{,}}{b+c}\right)^2\right)-\frac{1}{2h}\,\frac{\partial G}{\partial h}\,\delta g^2-\frac{1}{2h_{,}}\,\frac{\partial G}{\partial h_{,}}\,\delta g_{,}^2. \tag*{(4)}
\]

If we form the determinant of this expression of the second degree in \(\delta g\) and \(\delta g_{,}\) and substitute in it the values that follow from Art. 6 (1),
\[
\begin{aligned}
\frac{2h}{q}&=b^2+c^2-2a^2\pm\surd\bigl(4a^2-(b+c)^2\bigr)\,\bigl(4a^2-(b-c)^2\bigr)\\
\frac{2h_{,}}{q_{,}}&=b^2+c^2-2a^2\mp\surd\bigl(4a^2-(b+c)^2\bigr)\,\bigl(4a^2-(b-c)^2\bigr),
\end{aligned} \tag*{(5)}
\]
and hence \(\frac{hh_{,}}{qq_{,}}=E\), we find for this determinant
\[
=\frac{3\,(a^2-b^2)\,(a^2-c^2)}{4\,E\,(b^2-c^2)^2}\,.
\]
It is thus positive in case (I) when \(E<0\), and in case (III), but negative in case (I) when \(E>0\Sic{34}\), and in case (II). In the first two cases the expression (4) can therefore take both positive and negative values, but in the other two either only positive or only negative values. But for \(\delta g_{,}=-\delta g\) it takes the value
\[
\delta g^2\left(\frac{1}{(b+c)^2}-\frac{b^2+c^2-2a^2}{2E}\right),
\]
which is always negative under the assumptions that hold in these cases, as is easy to see if we put it in the form
\[
-\frac{(b^2+c^2-2a^2)\,(b^2+4bc+c^2+2a^2)+(4a^2-(b+c)^2)\,(4a^2-(b-c)^2)}{4\,(b+c)^2E}\,\delta g^2
\]
and note that \(b^2+c^2-2a^2\) is always positive when \(E\geq 0\).

If one of the two quantities \(\omega\) or \(\omega_{,}\) is zero, if for example \(\omega_{,}=0\), the equation of condition relating \(\delta g_{,}\), \(\delta h_{,}\), \(\delta k_{,}\) becomes
\[
\delta g_{,}^2\Sic{35}+\delta h_{,}^2+\delta k_{,}^2=0;
\]
the expression for the variation of \(G\) therefore reduces to%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0226}{X}{210}\WHead{L}{210}{X. A Contribution to the Investigations}}%
\Folio{R-0226}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0226}{210}}%
\[
\delta G=\tfrac{1}{2}\left(\frac{b^2+c^2}{(b^2-c^2)^2}-\frac{q}{h}\right)\delta g^2,
\]
and from (5), since \(\frac{2h_{,}}{q_{,}}=0\), we get
\[
\frac{h}{q}=b^2+c^2-2a^2.
\]
Substituting this value gives
\[
\delta G=-\frac{(b^2+c^2)\,(4a^2-(b+c)^2)+(b-c)^2\,(b^2+4bc+c^2)}{4\,(b^2-c^2)^2\,(b^2+c^2-2a^2)}\Sic{36}\,\delta g^2,
\]
so the variation is negative, since \(b^2+c^2-2a^2\) and \(4a^2-(b+c)^2\) are positive in this case.

So in none of these cases does the function \(G\) take a minimum value, and we now have only the case of Art. 7 to consider, where we can rule out altogether the singular case in which \(b=a\) and \(\tau'^2>\varepsilon\pi\varrho^4\cdot 8{,}64004\,\Wdots{3}\). If either \(\omega^2\) or \(\omega_{,}^2\) is zero, this case gives, for each given value of the other quantity, only one constant state of motion, for which \(\tau^2=\tau'^2\), and for this state the function \(G\) must attain its minimum. But for any two given nonzero values of \(\omega^2\) and \(\omega_{,}^2\), this case gives two constant states of motion of the fluid mass that go over into one another when we interchange \(\tau^2\) and \(\tau'^2\); for to determine \(\tau^2\) and \(\tau'^2\) from \(\omega^2\) and \(\omega_{,}^2\), we can set
\[
\tau=\frac{\omega+\omega_{,}}{2},\quad \tau'=\frac{\omega-\omega_{,}}{2}
\]
and choose the signs of \(\omega\) and \(\omega_{,}\) arbitrarily.

But it is easy to show that in one of these cases, when \(\omega\) and \(\omega_{,}\) have the same sign and \(\tau^2\) therefore has the larger value, \(G\) has no minimum. The conditions on the variations of the quantities \(g, h, \Wdots{3}, k_{,}\) are now
\[
\delta g^2+\delta h^2+2k\delta k=0,\qquad \delta g_{,}^2+\delta h_{,}^2+2k_{,}\delta k_{,}=0,
\]
and the variation of \(G\) is therefore
\[
\tfrac{1}{4}\left\{\begin{array}{@{}l@{}}
\left(\dfrac{\delta g+\delta g_{,}}{b-c}\right)^2+\left(\dfrac{\delta h+\delta h_{,}}{c-a}\right)^2+\\[2ex]
\left(\dfrac{\delta g-\delta g_{,}}{b+c}\right)^2+\left(\dfrac{\delta h-\delta h_{,}}{c+a}\right)^2
\end{array}\right\}-\tfrac{1}{4}\left\{\begin{array}{@{}l@{}}
\left(\dfrac{1+\frac{\omega_{,}}{\omega}}{(a-b)^2}+\dfrac{1-\frac{\omega_{,}}{\omega}}{(a+b)^2}\right)\Sic{37}(\delta g^2+\delta h^2)+\\[2ex]
\left(\dfrac{1+\frac{\omega}{\omega_{,}}}{(a-b)^2}+\dfrac{1-\frac{\omega}{\omega_{,}}}{(a+b)^2}\right)(\delta g_{,}^2+\delta h_{,}^2)
\end{array}\right\}.
\]
But this takes a negative value if \(\omega\) and \(\omega_{,}\) have the same sign and we take \(\delta h=\delta h_{,}=0\), \(\delta g_{,}=-\delta g\); for this gives
\[
\delta G=\left\{\frac{1}{(b+c)^2}-\frac{1}{(b+a)^2}+\left(\frac{1}{(b+a)^2}-\frac{1}{(b-a)^2}\right)\frac{(\omega+\omega_{,})^2}{4\,\omega\,\omega_{,}}\right\}\delta g^2,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0227}{X}{211}\WHead{R}{211}{on the Motion of a Homogeneous Fluid Ellipsoid.}\WSig{}{14*}}%
\Folio{R-0227}{Works\enspace / \enspace X}{rie-contents}{\PrintNumber{R-0227}{211}}%
\noindent and here \(\frac{1}{(b+a)^2}<\frac{1}{(b-a)^2}\) and also \(\frac{1}{(b+c)^2}<\frac{1}{(b+a)^2}\), since for \(c\leqq a\), by Art. 7 (3), \(\frac{\tau'^2}{(b+a)^3}\geqq\frac{\tau^2}{(b-a)^3}\), so that \(\tau'^2>\tau^2\), and thus \(\tau^2\) can be greater than \(\tau'^2\) only if \(c>a\).

So the function has no minimum in this case either, and must therefore attain its minimum in the only case left.

The minimum thus occurs for the motion considered in Art. 7 when \(\tau^2\leqq\tau'^2\) (apart from the singular case specified above); in this case, therefore, whereas in all other cases the shape and state of motion are constant only in an unstable sense, every infinitely small change in the shape and state of motion of the fluid mass that satisfies \textls{Dirichlet's} assumption would result in only infinitely small oscillations. This does not, of course, imply that the state of the fluid mass is stable in this case. We could probably use known methods to investigate the conditions under which it is stable, since this leads to linear differential equations. But we must leave this question aside in the present paper, which is devoted only to developing further the beautiful idea with which \textls{Dirichlet} crowned his scientific work.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0228,level=1]{XI. The vanishing of the theta functions}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0228}{XI}{212}\WHead{N}{}{}}%
\Folio{R-0228}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0228}{212}}%
\begin{center}
{\Large XI.}

\bigskip
{\large On the vanishing of the theta functions.}

\medskip
{\small (From Borchardt's Journal für reine und angewandte Mathematik, Vol. 65. 1865.)}
\end{center}

The second part of my theory of \textls{Abelian} functions, published in volume 54 of the mathematical journal, contains the proof of a theorem on the vanishing of the \(\vartheta\)-functions, which I will state again in a moment, assuming that the reader knows the notation used in that paper. Everything that follows in the paper consists of brief indications of how to apply this theorem, which, as is easy to see, must form the foundation of the theory of \textls{Abelian} functions in our method, based as it is on determining functions from their discontinuities and the way they become infinite. But in the theorem itself and in its proof, too little account was taken of the fact that, when integrals of algebraic functions of a single variable are substituted into the \(\vartheta\)-function, it can vanish identically, that is, for every value of that variable. This short paper is meant to remedy that omission.

In presenting investigations of \(\vartheta\)-functions with an unspecified number of variables, one needs a shorter notation for a list such as
\[
v_1,\ v_2,\ \Wdots{3},\ v_m
\]
as soon as the expression for \(v_\nu\) in terms of \(\nu\) becomes complicated. One could make this sign just like the summation and product signs; but such a notation would take up too much space and be awkward to set in type inside the function symbol. I therefore prefer to denote
\[
v_1,\ v_2,\ \Wdots{3},\ v_m\ \text{by}\ \left(\begin{array}{@{}l@{}} m\\ \nu\;(v_\nu)\\ 1\end{array}\right),
\]
and thus
\[
\vartheta(v_1,\ v_2,\ \Wdots{3},\ v_p)\quad\text{by}\quad\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(v_\nu)\\ 1\end{array}\right).
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0229}{XI}{213}\WHead{R}{213}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0229}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0229}{213}}%
\begin{center}
1.
\end{center}

If, in the function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\), we substitute for the \(p\) variables \(v\) the \(p\) integrals \(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p\) of algebraic functions of \(z\) branched like the surface \(T\), we get a function of \(z\) that varies continuously throughout the surface \(T\) except along the lines \(b\), but acquires the factor \(e^{-u_\nu{}^{+} - u_\nu{}^{-} + 2e_\nu}\) on crossing from the negative to the positive side of the line \(b_\nu\). As was proved in §~22, if this function does not vanish for all values of \(z\), it becomes infinitely small of the first order at only \(p\) points of the surface \(T\). These points were denoted by \(\eta_1, \eta_2, \Wdots{3}, \eta_p\), and the value of the function \(u_\nu\) at the point \(\eta_\mu\) by \(\alpha_\nu^{(\mu)}\). We then found, with respect to the \(2p\) systems of moduli of the \(\vartheta\)-function, the congruence
\[
\tag*{(1)}
(e_1, e_2, \Wdots{3}, e_p) \equiv \left(\sum_1^p \alpha_1^{(\mu)} + K_1, \sum_1^p \alpha_2^{(\mu)} + K_2, \Wdots{3}, \sum_1^p \alpha_p^{(\mu)} + K_p\right),
\]
in which the quantities \(K\) depended on the additive constants in the functions \(u\), which up to then were still arbitrary, but were independent of the quantities \(e\) and the points \(\eta\).

Carrying out the calculation indicated there, we find
\[
\tag*{(2)}
2K_\nu = \sum \frac{1}{\pi i}\int (u_\nu{}^{+} + u_\nu{}^{-})\,du_{\nu'} - \varepsilon_\nu \pi i - \sum_{\mu=1}^{\mu=p} \varepsilon'_\mu a_{\mu,\nu}.
\]
In this expression the integral \(\int(u_\nu{}^{+} + u_\nu{}^{-})\,du_{\nu'}\) is to be taken along \(b_{\nu'}\) in the positive direction, and in the sum \(\nu'\) is to take all the values from 1 to \(p\) except \(\nu\); \(\varepsilon_\nu = \pm 1\) depending on whether the endpoint of \(l_\nu\) lies on the positive or the negative side of \(a_\nu\), and \(\varepsilon'_\nu = \pm 1\) depending on whether that same endpoint lies on the positive or the negative side of \(b_\nu\). The signs, incidentally, need to be fixed only if the quantities \(e\) are to be determined completely from the discontinuities of \(\log\vartheta\) by the equations given in §~22; the congruence (1) above is still valid whichever signs we choose.

For now we keep the simplifying assumption made there, that the additive constants in the functions \(u\) are fixed so that the quantities \(K\) are all zero. To free the results we get in this way from that restrictive assumption at the end, we plainly need only add \(-K_1, -K_2, \Wdots{3}, -K_p\) to the arguments in all the \(\vartheta\)-functions.

If, then, the function \(\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)\) vanishes at the \(p\) points \(\eta_1, \eta_2, \Wdots{3}, \eta_p\) \textit{and does not vanish identically for every value of \(z\)}, then%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0230}{XI}{214}\WHead{L}{214}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0230}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0230}{214}}%
\[
(e_1, e_2, \Wdots{3}, e_p) \equiv \left(\sum_1^p \alpha_1^{(\mu)}, \sum_1^p \alpha_2^{(\mu)}, \Wdots{3}, \sum_1^p \alpha_p^{(\mu)}\right).
\]

This theorem holds for quite arbitrary values of the quantities \(e\), and by letting the point \((s, z)\) coincide with the point \(\eta_p\) we concluded from it that
\[
\vartheta\left(-\sum_1^{p-1} \alpha_1^{(\mu)}, -\sum_1^{p-1} \alpha_2^{(\mu)}, \Wdots{3}, -\sum_1^{p-1} \alpha_p^{(\mu)}\right) = 0,
\]
or, since the \(\vartheta\)-function is even,
\[
\vartheta\left(\sum_1^{p-1} \alpha_1^{(\mu)}, \sum_1^{p-1} \alpha_2^{(\mu)}, \Wdots{3}, \sum_1^{p-1} \alpha_p^{(\mu)}\right) = 0,
\]
whatever the points \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-1}\) may be.

\begin{center}
2.
\end{center}

The proof of this theorem, however, needs to be completed, because the function
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
can vanish identically (as in fact happens for certain values of the quantities \(e\) in every system of algebraic functions with the same branching).

Because of this, we must at first be content to show that the theorem still holds as the points \(\eta\) vary their positions independently within finite limits. That it holds in general then follows from the principle that a function of a complex quantity cannot be zero in a finite domain without being zero everywhere.

For a given \(z\), the quantities \(e_1, e_2, \Wdots{3}, e_p\) can always be chosen so that
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
does not vanish; for otherwise the function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) would have to vanish for every choice of values of the quantities \(v\), and consequently all the coefficients in its expansion in integer powers of \(e^{2v_1}, e^{2v_2}, \Wdots{3}, e^{2v_p}\) would have to be zero, which is not the case. The quantities \(e\) can then vary independently of one another within finite domains of quantities without the function
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
vanishing for this value of \(z\). In other words, we can always specify a domain of quantities \(E\) of \(2p\) dimensions,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0231}{XI}{215}\WHead{R}{215}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0231}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0231}{215}}%
within which the system of quantities \(e\) can vary without the function
\[
\vartheta(u_1 - e_1, u_2 - e_2, \Wdots{3}, u_p - e_p)
\]
vanishing for this value of \(z\). Thus it becomes infinitely small of the first order at only \(p\) positions of \((s, z)\), and if we denote these points by \(\eta_1, \eta_2, \Wdots{3}, \eta_p\), we have
\[
\tag*{(1)}
(e_1, e_2, \Wdots{3}, e_p) \equiv \left(\sum_1^p \alpha_1^{(\mu)}, \sum_1^p \alpha_2^{(\mu)}, \Wdots{3}, \sum_1^p \alpha_p^{(\mu)}\right).
\]
To each mode of determination of the system of quantities \(e\) within \(E\), or to each point of \(E\), there corresponds a mode of determination of the points \(\eta\); taken together, these form a domain of quantities \(H\) corresponding to the domain of quantities \(E\). But by equation (1), each point of \(H\) in turn corresponds to only one point of \(E\); so if \(H\) had only \(2p - 1\) dimensions or fewer, \(E\) could not have \(2p\) dimensions. Thus \(H\) has \(2p\) dimensions. The reasoning on which our theorem rests therefore still applies to arbitrary positions of the points \(\eta\) within finite domains, and the equation
\[
\vartheta\left(-\sum_1^{p-1} \alpha_1^{(\mu)}, -\sum_1^{p-1} \alpha_2^{(\mu)}, \Wdots{3}, -\sum_1^{p-1} \alpha_p^{(\mu)}\right) = 0
\]
holds for arbitrary positions of the points \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-1}\) within finite domains, and therefore in general.

\begin{center}
3.
\end{center}

It follows that if \(\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu - e_\nu)\\ 1\end{array}\right)\) does not vanish for every value of \(z\), the system of quantities \((e_1, e_2, \Wdots{3}, e_p)\) can always be set congruent to an expression of the form \(\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^p \alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right)\) in one and only one way; for if there were more than one way of choosing the points \(\eta_1, \eta_2, \Wdots{3}, \eta_p\) so as to satisfy the congruence
\[
\left(\begin{array}{@{}l@{}} p\\ \nu\;(e_\nu)\\ 1\end{array}\right) \equiv \left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^p \alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right),
\]
the theorem just proved would imply that the function \(\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu - e_\nu)\\ 1\end{array}\right)\) vanishes at more than \(p\) points without being identically zero, which is impossible.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0232}{XI}{216}\WHead{L}{216}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0232}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0232}{216}}%
If \(\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu - e_\nu)\\ 1\end{array}\right)\) vanishes identically, then to put \(\left(\begin{array}{@{}l@{}} p\\ \nu\;(e_\nu)\\ 1\end{array}\right)\) in the above form we must consider
\[
\vartheta\left(\begin{array}{@{}l@{}} p\\ \nu\;(u_\nu + \alpha_\nu^{(1)} - u_\nu^{(1)} - e_\nu)\\ 1\end{array}\right),
\]
and if this function vanishes identically for every value of \(z, \zeta_1, z_1\), we must consider the function
\[
\vartheta\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(u_\nu + \sum_1^2 \alpha_\nu^{(\mu)} - \sum_1^2 u_\nu^{(\mu)} - e_\nu\right)\\ 1\end{array}\right).
\]

\[
\tag*{(1)}
\left\{
\begin{array}{@{}l@{}}
\text{We assume that}\\[1ex]
\vartheta\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{m} \alpha_\nu^{(p+2-\mu)} - \sum_1^{m-1} u_\nu^{(p-\mu)} - e_\nu\right)\\ 1\end{array}\right)\\[1ex]
\text{vanishes identically,}\\[1ex]
\vartheta\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{m+1} \alpha_\nu^{(p+2-\mu)} - \sum_1^{m} u_\nu^{(p-\mu)} - e_\nu\right)\\ 1\end{array}\right)\\[1ex]
\text{but does not vanish identically.}
\end{array}
\right.
\]
This last function, considered as a function of \(\zeta_{p+1}\), then vanishes at \(\varepsilon_{p-1}\), \(\varepsilon_{p-2}\), \Wdots{3}, \(\varepsilon_{p-m}\), and hence at another \(p - m\) points as well. If we denote these by \(\eta_1\), \(\eta_2\), \Wdots{3}, \(\eta_{p-m}\), then
\[
\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(-\sum_{p-m+1}^{p} \alpha_\nu^{(\mu)} + e_\nu\right)\\ 1\end{array}\right) \equiv \left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{p-m} \alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right),
\]
and there is only one way to choose the points \(\eta_1\), \(\eta_2\), \Wdots{3}, \(\eta_{p-m}\) so as to satisfy this congruence, since the function would otherwise vanish at more than \(p\) points. The same function, considered as a function of \(z_{p-1}\), vanishes at
\[
\eta_{p+1}, \eta_p, \Wdots{3}, \eta_{p-m+1}
\]
and at \(p - m - 1\) other points. If we denote these by
\[
\varepsilon_1, \varepsilon_2, \Wdots{3}, \varepsilon_{p-m-1},
\]
then
\[
\left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(-\sum_{p-m}^{p-2} u_\nu^{(\mu)} - e_\nu\right)\\ 1\end{array}\right) \equiv \left(\begin{array}{@{}l@{}} p\\ \displaystyle\nu\;\left(\sum_1^{p-m-1} u_\nu^{(\mu)}\right)\\ 1\end{array}\right),
\]
and the points \(\varepsilon_1\), \(\varepsilon_2\), \Wdots{3}, \(\varepsilon_{p-m-1}\) are fully determined by this congruence.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0233}{XI}{217}\WHead{R}{217}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0233}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0233}{217}}%
Under assumption (1), then, to satisfy the congruences
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(e_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p}\alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right)\tag*{(2)}
\]
and
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(-e_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p-2}u_\nu^{(\mu)}\right)\\ 1\end{array}\right),\tag*{(3)}
\]
\(m\) of the points \(\eta\) and \(m-1\) of the points \(\varepsilon\) can be chosen arbitrarily, but their choice determines the rest. These theorems obviously hold in reverse as well; that is, the function vanishes if either of these conditions is satisfied. Thus if congruence (2) can be solved in more than one way, congruence (3) can be solved as well, and if \(m\), but no more, of the points \(\eta\) can be chosen arbitrarily, then \(m-1\) of the points \(\varepsilon\) can be chosen arbitrarily and their choice determines the rest, and conversely.

In much the same way we find that if
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)=0,
\]
the congruences
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p-1}\alpha_\nu^{(\mu)}\right)\\ 1\end{array}\right),\tag*{(4)}
\]
and
\[
\left(\begin{array}{@{}l@{}}p\\ \nu\,(-r_\nu)\\ 1\end{array}\right)\equiv\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{p-1}u_\nu^{(\mu)}\right)\\ 1\end{array}\right)\tag*{(5)}
\]
can always be solved. In fact, \(m\) of the points \(\eta\) as well as \(m\) of the points \(\varepsilon\) can be chosen arbitrarily, and this determines the remaining \(p-1-m\), if
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\right)\\ 1\end{array}\right)
\]
is identically zero but
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{m+1}u_\nu^{(\mu)}-\sum_{1}^{m+1}\alpha_\nu^{(\mu)}+r_\nu\right)\\ 1\end{array}\right)
\]
is not identically zero; the case \(m=0\) is not excluded. The converse of this theorem holds as well. If, then, \(m\) and no more of the points \(\eta\) can be chosen arbitrarily,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0234}{XI}{218}\WHead{L}{218}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0234}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0234}{218}}%
the assumption of the theorem is satisfied; so \(m\) and no more of the points \(\varepsilon\) can be chosen arbitrarily as well.

\begin{center}4.\end{center}

\[
\left\{\parbox{.84\linewidth}{\hspace*{2em}Let us denote the derivative of\par\centerline{\(\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\)}\noindent with respect to \(v_\nu\) by \(\vartheta'_{\nu}\), the second derivative with respect to \(v_\nu\) and \(v_\mu\) by \(\vartheta''_{\nu,\,\mu}\), and so forth,}\right.\tag*{(1)}
\]
then, if
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)
\]
vanishes identically for every value of \(z_1\) and \(\zeta_1\), all the functions \(\vartheta'\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\) are zero. Indeed, when \(s_1\) and \(z_1\) differ infinitely little from \(\sigma_1\) and \(\zeta_1\), the equation
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)=0,
\]
becomes
\[
\sum_{1}^{p}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)d\alpha_\mu^{(1)}=0.
\]
If we assume that
\[
du_\mu=\frac{\varphi_\mu(s,\,z)\,dz}{\frac{\partial F}{\partial s}},
\]
then, on dropping the factor \(\frac{d\zeta_1}{\frac{\partial F(\sigma_1,\,\zeta_1)}{\partial\sigma_1}}\), this equation becomes
\[
\sum_{1}^{p}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(\sigma_1,\,\zeta_1)=0;
\]
and since there is no linear equation with constant coefficients among the functions \(\varphi\), it follows that all the first derivatives of \(\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\) must vanish at \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=r_\nu)\).

To prove the converse, let us assume that \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=r_\nu)\) and \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=t_\nu)\) are two systems of values for which the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0235}{XI}{219}\WHead{R}{219}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0235}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0235}{219}}%
function \(\vartheta\) vanishes without vanishing identically for \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\) and \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=u_\nu^{(1)}-\alpha_\nu^{(1)}+t_\nu)\), and form the expression
\[
\frac{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)}{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)}.\tag*{(2)}
\]

If we consider this expression as a function of \(z_1\), we see that it is an algebraic function of \(z_1\), and specifically a rational function of \(s_1\) and \(z_1\), since numerator and denominator are continuous in \(T''\) and acquire the same factors at the cross-cuts. For \(z_1=\zeta_1\) and \(s_1=\sigma_1\) the numerator and denominator become infinitely small of the second order, so that the function remains finite; but the other values for which the numerator or denominator vanishes are, as proved above, completely determined by the values of the quantities \(r\) and of the quantities \(t\), and so are entirely independent of \(\zeta_1\). Now since an algebraic function is determined, up to a constant factor, by the values for which it is zero and becomes infinite, the expression is equal to a rational function of \(s_1\) and \(z_1\) independent of \(\zeta_1\), \(\chi(s_1,\,z_1)\), multiplied by a constant, that is, a quantity independent of \(z_1\). Since the expression is symmetric in the systems of quantities \((s_1,\,z_1)\) and \((\sigma_1,\,\zeta_1)\), this constant is equal to \(\chi(\sigma_1,\,\zeta_1)\) multiplied by a quantity \(A\) independent of \(\zeta_1\) as well. If we now put
\[
\sqrt{A}\,\chi(s,\,z)=\varrho(s,\,z),
\]
our expression (2) takes the value
\[
\varrho(s_1,\,z_1)\,\varrho(\sigma_1,\,\zeta_1),\tag*{(3)}
\]
where \(\varrho(s,\,z)\) is a rational function of \(s\) and \(z\).

To determine it, we need only let \(\zeta_1=z_1\) and \(\sigma_1=s_1\); this gives
\[
(\varrho(s_1,\,z_1))^2=\left\{\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)du_\mu^{(1)}}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)du_\mu^{(1)}}\right\}^2,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0236}{XI}{220}\WHead{L}{220}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0236}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0236}{220}}%
\noindent or, taking the square root and canceling the factor \(\frac{dz_1}{\frac{\partial F(s_1,\,z_1)}{\partial s_1}}\),
\[
\varrho(s_1,\,z_1)=\pm\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}.\tag*{(4)}
\]
From (3) and (4) we therefore have the equation
\[
\left\{\begin{array}{@{}l@{}}
\displaystyle\quad\frac{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)}{\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(\alpha_\nu^{(1)}-u_\nu^{(1)}+t_\nu)\\ 1\end{array}\right)}\\[4ex]
\displaystyle=\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)\varphi_\mu(s_1,\,z_1)}\cdot\frac{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(r_\nu)\\ 1\end{array}\right)\varphi_\mu(\sigma_1,\,\zeta_1)}{\displaystyle\sum_{\mu}\vartheta'_\mu\left(\begin{array}{@{}l@{}}p\\ \nu\,(t_\nu)\\ 1\end{array}\right)\varphi_\mu(\sigma_1,\,\zeta_1)}.
\end{array}\right.\tag*{(5)}
\]

It follows from this equation that
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \nu\,(u_\nu^{(1)}-\alpha_\nu^{(1)}+r_\nu)\\ 1\end{array}\right)
\]
must be zero for every value of \(z_1\) and \(\zeta_1\) if the first derivatives of the function \(\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\) all vanish at \(\begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}(v_\nu=r_\nu)\).

\begin{center}5.\end{center}

If
\[
\vartheta\left(\begin{array}{@{}l@{}}p\\ \displaystyle\nu\left(\sum_{1}^{m}\alpha_\nu^{(\mu)}-\sum_{1}^{m}u_\nu^{(\mu)}+r_\nu\right)\\ 1\end{array}\right)\tag*{(1)}
\]
vanishes identically, that is, for any values whatever of \(\begin{array}{@{}c@{}}m\\ \mu\\ 1\end{array}(\sigma_\mu,\,\zeta_\mu)\) and \(\begin{array}{@{}c@{}}m\\ \mu\\ 1\end{array}(s_\mu,\,z_\mu)\), then, following the method given above, we first find by letting \(\zeta_m=z_m\), \(\sigma_m=s_m\) that the first derivatives of the function
\[
\vartheta(v_1,\,v_2,\,\Wdots{3},\,v_p)\ \text{for}\ \begin{array}{@{}c@{}}p\\ \nu\\ 1\end{array}\left(v_\nu=\sum_{1}^{m-1}\alpha_\nu^{(\mu)}-\sum_{1}^{m-1}u_\nu^{(\mu)}+r_\nu\right)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0237}{XI}{221}\WHead{R}{221}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0237}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0237}{221}}%
\noindent all vanish; next, by letting \(\zeta_{m-1}-z_{m-1}\), \(\sigma_{m-1}-s_{m-1}\) become infinitely small, we find that at
\[
\overset{p}{\underset{1}{\nu}}\left(v_\nu=\sum_{1}^{m-2}\alpha_\nu^{(\mu)}-\sum_{1}^{m-2}u_\nu^{(\mu)}+r_\nu\right)
\]
the second derivatives all vanish as well. And clearly we find in general that the derivatives of order \(n\) all vanish at
\[
\overset{p}{\underset{1}{\nu}}\left(v_\nu=\sum_{1}^{m-n}\alpha_\nu^{(\mu)}-\sum_{1}^{m-n}u_\nu^{(\mu)}+r_\nu\right),
\]
whatever values the quantities \(z\) and the quantities \(\zeta\) may have.

It follows that under the present assumption (1), at \(\overset{p}{\underset{1}{\nu}}(v_\nu=r_\nu)\) the first through \(m\)th derivatives of the function
\[
\vartheta(v_1, v_2, \Wdots{3}, v_p)
\]
are all zero.

To show that this theorem also holds in reverse, we first prove that if
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m-1}\alpha_\nu^{(\mu)}-\sum_{1}^{m-1}u_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
vanishes identically and the quantities \(\vartheta^{(m)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) are all zero, then
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}\alpha_\nu^{(\mu)}-\sum_{1}^{m}u_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
must also vanish identically; to do this we generalize equation § 4, (5).

We assume that
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m-1}u_\nu^{(\mu)}-\sum_{1}^{m-1}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
vanishes identically but that
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
does not vanish identically, keep our earlier assumption about the quantities \(t\), and consider the expression%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0238}{XI}{222}\WHead{L}{222}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0238}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0238}{222}}%
\[
\dfrac{\left\{\begin{array}{l}
\displaystyle\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}\alpha_\nu^{(\mu)}-\sum_{1}^{m}u_\nu^{(\mu)}+r_\nu\Bigr)\right)\times\\[1ex]
\displaystyle\qquad\WRprod_{\varrho,\,\varrho'}\vartheta\left(\overset{p}{\underset{1}{\nu}}(u_\nu^{(\varrho)}-u_\nu^{(\varrho')}+t_\nu)\right)\vartheta\left(\overset{p}{\underset{1}{\nu}}(\alpha_\nu^{(\varrho)}-\alpha_\nu^{(\varrho')}+t_\nu)\right)
\end{array}\right\}}{\left(\WRprod_{1}^{m}\right)^{2}\vartheta\left(\overset{p}{\underset{1}{\nu}}(u_\nu^{(\varrho)}-\alpha_\nu^{(\varrho')}+t_\nu)\right)\vartheta\left(\overset{p}{\underset{1}{\nu}}(\alpha_\nu^{(\varrho)}-u_\nu^{(\varrho')}+t_\nu)\right)}.\tag*{(2)}
\]
In this expression both \(\varrho\) and \(\varrho'\) are to take all values from 1 to \(m\) under the product signs, except that in the numerator we leave out the cases where \(\varrho=\varrho'\).

If we consider this expression as a function of \(z_1\), we find that at the cross-cuts it acquires the factor 1 and is therefore an algebraic function of \(z_1\). For \(z_1=\zeta_\varrho\) and \(s_1=\sigma_\varrho\) the denominator and numerator become infinitely small of the second order, so the quotient remains finite; but the other values for which the numerator and denominator vanish are, as was proved above (§ 3), completely determined by the quantities \(\overset{m}{\underset{2}{\mu}}(s_\mu, z_\mu)\), the quantities \(r\), and the quantities \(t\), and so are entirely independent of the quantities \(\zeta\). Now since the expression is a symmetric function of the quantities \(z\), the same holds for any \(z_\mu\): it is an algebraic function of \(z_\mu\), and the values of this quantity for which it becomes infinitely large or infinitely small are independent of the quantities \(\zeta\). So it is equal to an algebraic function of the quantities \(z\) independent of the quantities \(\zeta\), \(\chi(z_1, z_2, \Wdots{3}, z_m)\), multiplied by a factor independent of the quantities \(z\). But since it is unchanged when the quantities \(z\) and the quantities \(\zeta\) are interchanged, this factor is equal to \(\chi(\zeta_1, \zeta_2, \Wdots{3}, \zeta_m)\) multiplied by a constant \(A\) independent of the quantities \(z\) and the quantities \(\zeta\); and so, if we put \(\sqrt{A}\,\chi(z_1, z_2, \Wdots{3}, z_m)=\psi(z_1, z_2, \Wdots{3}, z_m)\), we can give our expression (2) the form
\[
\psi(z_1, z_2, \Wdots{3}, z_m)\,\psi(\zeta_1, \zeta_2, \Wdots{3}, \zeta_m),\tag*{(3)}
\]
where \(\psi(z_1, z_2, \Wdots{3}, z_m)\) is an algebraic function of the quantities \(z\) independent of the quantities \(\zeta\), whose branching is such that it must be expressible as a rational function of \(\overset{m}{\underset{1}{\mu}}(s_\mu, z_\mu)\). If we now let the points \(\eta\) coincide with the points \(\varepsilon\), so that the quantities \(\zeta_\mu-z_\mu\) and the quantities \(\sigma_\mu-s_\mu\) all become infinitely%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\rightskip=0pt plus .36em\relax%
\PrintInfo{\WPage{R}{0239}{XI}{223}\WHead{R}{223}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0239}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0239}{223}}%
small, then, using the notation above (§ 4, (1)) for the derivatives of \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\), we find
\[
\psi(z_1, z_2, \Wdots{3}, z_m)=\pm\dfrac{\biggl(\sum_{1}^{p}\biggr)^{m}\vartheta^{(m)}_{\nu_1, \nu_2, \Wdots{3}, \nu_m}\left(\overset{p}{\underset{1}{\varrho}}(r_\varrho)\right)du_{\nu_1}^{(1)}\,du_{\nu_2}^{(2)}\,\Wdots{3}\,du_{\nu_m}^{(m)}}{\WRprod_{\mu=1}^{\mu=m}\sum_{\nu=1}^{\nu=p}\vartheta'_\nu\left(\overset{p}{\underset{1}{\varrho}}(t_\varrho)\right)\Sic{38}du_\nu^{(\mu)}},\tag*{(4)}
\]
where the sums in the numerator are over \(\nu_1, \nu_2, \Wdots{3}, \nu_m\). It hardly needs saying that the choice of sign makes no difference, since it has no effect on the value of \(\psi(z_1, z_2, \Wdots{3}, z_m)\,\psi(\zeta_1, \zeta_2, \Wdots{3}, \zeta_m)\), and that in place of the quantities \(du_1^{(\mu)}\), \(du_2^{(\mu)}\), \(\Wdots{3}\), \(du_p^{(\mu)}\) we can also use the quantities \(\varphi_1(s_\mu, z_\mu)\), \(\varphi_2(s_\mu, z_\mu)\), \(\Wdots{3}\), \(\varphi_p(s_\mu, z_\mu)\) proportional to them, making the substitution in numerator and denominator at the same time.

From the equation contained in (2), (3), and (4), which was proved for the case in which
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m-1}u_\nu^{(\mu)}-\sum_{1}^{m-1}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
is zero and
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
is nonzero, it follows that
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{m}u_\nu^{(\mu)}-\sum_{1}^{m}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)
\]
cannot be nonzero if the functions \(\vartheta^{(m)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) are all zero.

Thus if the functions \(\vartheta^{(m+1)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) are all zero, the equation
\[
\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum_{1}^{n}u_\nu^{(\mu)}-\sum_{1}^{n}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)=0,
\]
if it holds for \(n=m\), also holds for \(n=m+1\). So if the equation holds for \(n=0\), that is, if \(\vartheta\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)=0\), and if the first through%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0240}{XI}{224}\WHead{L}{224}{XI. On the Vanishing of Theta Functions.}}%
\Folio{R-0240}{Works\enspace / \enspace XI}{rie-contents}{\PrintNumber{R-0240}{224}}%
\(m\)th derivatives of the function \(\vartheta\left(\overset{p}{\underset{1}{\nu}}(v_\nu)\right)\) all vanish for \(\overset{p}{\underset{1}{\nu}}(v_\nu=r_\nu)\) but the \((m+1)\)th do not all vanish, then the equation holds for every higher value of \(n\) up to \(n=m\), but not for \(n=m+1\); for from \(\vartheta\left(\overset{p}{\underset{1}{\nu}}\Bigl(\sum\limits_{1}^{m+1}u_\nu^{(\mu)}-\sum\limits_{1}^{m+1}\alpha_\nu^{(\mu)}+r_\nu\Bigr)\right)=0\) it would follow, as we found before, that the quantities \(\vartheta^{(m+1)}\left(\overset{p}{\underset{1}{\nu}}(r_\nu)\right)\) must all vanish.

\begin{center}
6.
\end{center}

Putting what we have just proved together with what came before, we get the following result:

If \(\vartheta(r_1, r_2, \Wdots{3}, r_p)=0\), then \((p-1)\) points \(\eta_1, \eta_2, \Wdots{3}, \eta_{p-1}\) can be found such that
\[
(r_1, r_2, \Wdots{3}, r_p)\equiv\left(\sum_{1}^{p-1}\alpha_1^{(\mu)},\ \sum_{1}^{p-1}\alpha_2^{(\mu)},\ \Wdots{3},\ \sum_{1}^{p-1}\alpha_p^{(\mu)}\right);
\]
and conversely.

If the function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) and all its first through \(m\)th derivatives are zero at \(v_1=r_1\), \(v_2=r_2\), \Wdots{3}, \(v_p=r_p\), but its \((m+1)\)th derivatives are not all zero, then \(m\) of these points \(\eta\) can be chosen arbitrarily without changing the quantities \(r\), and this completely determines the remaining \(p-1-m\).

And conversely:

If \(m\) and no more of the points \(\eta\) can be chosen arbitrarily without changing the quantities \(r\), then the function \(\vartheta(v_1, v_2, \Wdots{3}, v_p)\) and all its first through \(m\)th derivatives are zero at \(v_1=r_1\), \(v_2=r_2\), \Wdots{3}, \(v_p=r_p\), but its \((m+1)\)th derivatives are not all zero.

A complete investigation of all the special cases that can arise when a \(\vartheta\)-function vanishes was needed less for the sake of the particular systems of algebraic functions with the same branching in which these cases arise than because, without this investigation, there would be gaps in the proof of the theorems based on our theorem on the vanishing of a \(\vartheta\)-function.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0241,level=1]{Second division}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0241}{Div2}{225}\WHead{N}{}{}\WSig{\textsc{Riemann}'s collected mathematical works.}{15}}%
\PrintInfo{\WPage{R}{0242}{Div2}{226}\WHead{N}{}{}}%
\Folio{R-0241}{Works\enspace / \enspace Second division}{rie-contents}{\PrintNumber{R-0241}{225}--\PrintNumber{R-0242}{226}}%
\begin{center}
{\Large Second Division.}
\end{center}

\WRule[.08\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0243,level=1]{XII. Representation by a trigonometric series}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0243}{XII}{227}\WHead{N}{}{}\WSig{}{15*}}%
\Folio{R-0243}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0243}{227}}%
\begin{center}
{\Large XII.\par}

\medskip
{\large On the representability of a function by a trigonometric series.\par}

\medskip
{\small (From the thirteenth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)\WMark{*)}\PrintNote{R-0243-1}{227}{\WMark{*)}\, The author submitted this paper to the Faculty of Philosophy in 1854 for his habilitation at the University of Göttingen. He does not seem to have meant it for publication. Still, publishing it here without any change at all should appear sufficiently justified, both by the great interest of the subject itself and by the way in which the paper treats the most important principles of infinitesimal analysis.\par Brunswick, July 1867.\hfill R. \textls{Dedekind}.}\par}
\end{center}

The following essay on trigonometric series consists of two essentially different parts. The first part gives a history of investigations and views on arbitrary (graphically given) functions and their representability by trigonometric series. In putting it together I had the good fortune to draw on a few suggestions from the famous mathematician to whom we owe the first thorough work on the subject. In the second part I give an investigation of the representability of a function by a trigonometric series that also covers the cases still unsettled. It was necessary to precede it with a short essay on the concept of a definite integral and the scope of its validity.

\begin{center}
\RDest{hist-6290}\textbf{History of the question of the representability of an arbitrarily given function by a trigonometric series.}

\medskip
\RDest{hist-6293}1.
\end{center}

The series that \textls{Fourier} called trigonometric series, that is, series of the form
\[
\begin{aligned}
a_1 \sin x + a_2 \sin 2x + a_3 \sin 3x + \cdots\\
{}+ \tfrac{1}{2} b_0 + b_1 \cos x + b_2 \cos 2x + b_3 \cos 3x + \cdots,
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0244}{XII}{228}\WHead{L}{228}{XII. On the Representability of a Function}}%
\Folio{R-0244}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0244}{228}}%
\noindent play a considerable role in that part of mathematics in which completely arbitrary functions occur; indeed, there is good reason to say that the most substantial advances in this part of mathematics, so important for physics, have depended on a clearer insight into the nature of these series. The question whether such a completely arbitrary function could be expressed by a series of the above form came up in the very first mathematical investigations that led to the study of arbitrary functions.

This happened in the middle of the last century, in the course of the investigations of vibrating strings that occupied the most famous mathematicians of the day. Their views on our subject can hardly be set out without going into this problem.

Under certain assumptions, which hold approximately in reality, the shape of a stretched string oscillating in a plane—if \(x\) is the distance of an unspecified point on it from its starting point and \(y\) its displacement from its position of rest at time \(t\)—is determined, as we know, by the partial differential equation
\[
\frac{\partial^2 y}{\partial t^2} = \alpha\alpha \frac{\partial^2 y}{\partial x^2},
\]
where \(\alpha\) is independent of \(t\) and, for a string of uniform thickness, of \(x\).

The first to give a general solution of this differential equation was d'\textls{Alembert}.

He showed\WMark{*)}\PrintNote{R-0244-1}{228}{\WMark{*)}\, Mémoires de l'académie de Berlin. 1747. p. 214.} that every function of \(x\) and \(t\) that makes the equation an identity when substituted for \(y\) must be of the form
\[
f(x + \alpha t) + \varphi(x - \alpha t),
\]
as we see by introducing the independently variable quantities \(x + \alpha t\), \(x - \alpha t\) in place of \(x\), \(t\), turning
\[
\frac{\partial^2 y}{\partial x^2} - \frac{1}{\alpha\alpha}\frac{\partial^2 y}{\partial t^2} \quad\text{into}\quad 4\,\frac{\partial\frac{\partial y}{\partial(x + \alpha t)}}{\partial(x - \alpha t)}.
\]

Besides satisfying this partial differential equation, which follows from the general laws of motion, \(y\) must also be \(= 0\) at all times at the points where the string is fixed. Thus if \(x = 0\) at one of these points and \(x = l\) at the other, we have%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0245}{XII}{229}\WHead{R}{229}{by a Trigonometric Series.}}%
\Folio{R-0245}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0245}{229}}%
\[
f(\alpha t) = -\varphi(-\alpha t),\quad f(l + \alpha t) = -\varphi(l - \alpha t),
\]
and consequently
\[
\begin{gathered}
f(z) = -\varphi(-z) = -\varphi(l - (l + z)) = f(2l + z),\\
y = f(\alpha t + x) - f(\alpha t - x).
\end{gathered}
\]

Having done this for the general solution of the problem, d'\textls{Alembert} goes on in a continuation\WMark{*)}\PrintNote{R-0245-1}{229}{\WMark{*)}\, Ibid. p. 220.} of his paper to consider the equation \(f(z) = f(2l + z)\); that is, he looks for analytical expressions that remain unchanged when \(z\) increases by \(2l\).

It was a real achievement of \textls{Euler's}, who gave a new account of these papers by d'\textls{Alembert} in the following year's volume of the Berlin papers\WMark{**)}\PrintNote{R-0245-2}{229}{\WMark{**)}\, Mémoires de l'académie de Berlin. 1748. p. 69.}, to see more clearly the nature of the conditions that the function \(f(z)\) must satisfy. He noted that, given the nature of the problem, the motion of the string was completely determined if for any one instant we were given the shape of the string and the velocity of each point \(\Bigl(\)that is, \(y\) and \(\frac{\partial y}{\partial t}\Bigr)\), and he showed that if we think of these two functions as given by arbitrarily drawn curves, we can always find d'\textls{Alembert's} function \(f(z)\) from them by a simple geometrical construction. In fact, if we assume that
\[
t = 0,\ y = g(x)\ \text{ and }\ \frac{\partial y}{\partial t} = h(x),
\]
then for values of \(x\) between \(0\) and \(l\) we have
\[
f(x) - f(-x) = g(x),\quad f(x) + f(-x) = \frac{1}{\alpha}\int h(x)\,dx,
\]
and so we have the function \(f(z)\) between \(-l\) and \(l\); its value for every other value of \(z\) then follows from the equation
\[
f(z) = f(2l + z).
\]
This, in terms of concepts that are abstract but now generally familiar, is how \textls{Euler} determines the function \(f(z)\).

But d'\textls{Alembert} objected at once\WMark{***)}\PrintNote{R-0245-3}{229}{\WMark{***)}\, Mémoires de l'académie de Berlin. 1750. p. 358. En effet on ne peut ce me semble exprimer \(y\) analytiquement d'une manière plus générale, qu'en la supposant une fonction de \(t\) et de \(x\). Mais dans cette supposition on ne trouve la solution du problème que pour les cas où les différentes figures de la corde vibrante peuvent être renfermées dans une seule et même équation.} to this extension of his method by \textls{Euler}, on the grounds that his method necessarily assumed that \(y\) could be expressed analytically in terms of \(t\) and \(x\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0246}{XII}{230}\WHead{L}{230}{XII. On the Representability of a Function}}%
\Folio{R-0246}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0246}{230}}%
Before \textls{Euler} replied to this, Daniel \textls{Bernoulli}\WMark{*)}\PrintNote{R-0246-1}{230}{\WMark{*)}\, Mémoires de l'académie de Berlin. 1753. p. 147.} published a third treatment of the subject, entirely different from the other two. Even before d'\textls{Alembert}, \textls{Taylor}\WMark{**)}\PrintNote{R-0246-2}{230}{\WMark{**)}\, Taylor de methodo incrementorum.} had seen that \(\frac{\partial^2 y}{\partial t^2} = \alpha\alpha\frac{\partial^2 y}{\partial x^2}\) and that \(y\) is also always \(0\) for \(x = 0\) and for \(x = l\) if we put \(y = \sin\frac{n\pi x}{l}\cos\frac{n\pi\alpha t}{l}\) and take \(n\) to be an integer in this expression. From this he explained the physical fact that, besides its own fundamental tone, a string can also sound the fundamental tone of a string \(\frac{1}{2}\), \(\frac{1}{3}\), \(\frac{1}{4}\), \Wdots{3} as long (but otherwise of the same kind), and he took his particular solution to be general; that is, he believed that the oscillation of the string would always be expressed by the equation, at least very nearly, if the integer \(n\) was chosen to match the pitch. The observation that a string can sound its different tones at the same time then led \textls{Bernoulli} to point out that the string could also oscillate (in theory) according to the equation
\[
y = \Wsum a_n \sin\frac{n\pi x}{l}\cos\frac{n\pi\alpha}{l}(t - \beta_n),
\]
and since this equation accounted for all the observed variations of the phenomenon, he took it to be the most general\WMark{***)}\PrintNote{R-0246-3}{230}{\WMark{***)}\, l. c. p. 157. art. XIII.}. To support this view he investigated the oscillations of a massless stretched thread loaded at individual points with finite masses, and showed that its oscillations can always be decomposed into as many oscillations as there are points, each of which takes the same time for all the masses.

These papers of \textls{Bernoulli's} prompted a new essay by \textls{Euler}, printed immediately after them among the papers of the Berlin Academy\WMark{\textdagger)}\PrintNote{R-0246-4}{230}{\WMark{\textdagger)}\, Mémoires de l'académie de Berlin. 1753. p. 196.}. Against d'\textls{Alembert} he maintains in it\WMark{\textdagger\textdagger)}\PrintNote{R-0246-5}{230}{\WMark{\textdagger\textdagger)}\, l. c. p. 214.} that the function \(f(z)\) can be completely arbitrary between the limits \(-l\) and \(l\), and points out\WMark{\textdagger\textdagger\textdagger)}\PrintNote{R-0246-6}{230}{\WMark{\textdagger\textdagger\textdagger)}\, l. c. art. III--X.} that \textls{Bernoulli's} solution (which he himself had already given as a particular solution) is general if, and indeed only if, the series
\[
\begin{aligned}
a_1 \sin\frac{x\pi}{l} + a_2 \sin\frac{2x\pi}{l} + \cdots\\
{}+ \tfrac{1}{2} b_0 + b_1 \cos\frac{x\pi}{l} + b_2 \cos\frac{2x\pi}{l} + \cdots
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0247}{XII}{231}\WHead{R}{231}{by a Trigonometric Series.}}%
\Folio{R-0247}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0247}{231}}%
\noindent can give, at the abscissa \(x\), the ordinate of a completely arbitrary curve between the abscissas \(0\) and \(l\). Now at the time no one doubted that all the transformations one could make in an analytical expression—finite or infinite—would be valid for every value of the undetermined quantities, or at any rate would fail to apply only in quite special cases. It therefore seemed impossible to represent an algebraic curve, or indeed any nonperiodic curve given analytically, by the expression above, and so \textls{Euler} thought he had to decide the question against \textls{Bernoulli}.

The dispute between \textls{Euler} and \textls{d'Alembert}, however, was still unsettled. This led a young mathematician, \textls{Lagrange}, then little known, to try to solve the problem in an entirely new way, by which he reached \textls{Euler's} results. He undertook\WMark{*)}\PrintNote{R-0247-1}{231}{\WMark{*)}\, Miscellanea Taurinensia. vol. I. Recherches sur la nature et la propagation du son.} to determine the oscillations of a massless thread loaded with an unspecified finite number of equal masses at equal intervals, and then investigated how these oscillations change as the number of masses increases to infinity. But for all the skill and all the analytical ingenuity with which he carried out the first part of this investigation, the passage from the finite to the infinite still left much to be desired, so that in a paper he placed at the head of his opuscules mathématiques, \textls{d'Alembert} could go on claiming for \textls{his} solution the distinction of being the most general. The views of the famous mathematicians of the day were and remained divided on this question; for even in later work each kept essentially to the same position.

To sum up, then, the views they developed in connection with this problem about arbitrary functions and their representability by a trigonometric series: \textls{Euler} was the first to introduce these functions into analysis, and, guided by geometrical intuition, he applied the infinitesimal calculus to them. \textls{Lagrange}\WMark{**)}\PrintNote{R-0247-2}{231}{\WMark{**)}\, Miscellanea Taurinensia. vol. II. Pars math. p. 18.} took \textls{Euler's} results (his geometrical construction of the course of the oscillation) to be correct; but \textls{Euler's} geometrical treatment of these%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0248}{XII}{232}\WHead{L}{232}{XII. On the Representability of a Function}}%
\Folio{R-0248}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0248}{232}}%
functions did not satisfy him. \textls{D'Alembert}\WMark{*)}\PrintNote{R-0248-1}{232}{\WMark{*)}\, Opuscules mathématiques by d'Alembert. vol. I. 1761. p. 16. art. VII---XX.}, on the other hand, went along with \textls{Euler's} interpretation of the differential equation and confined himself to questioning the correctness of Euler's results, since with completely arbitrary functions one cannot know whether their derivatives are continuous. As for \textls{Bernoulli's} solution, all three agreed in not taking it to be general; but whereas \textls{d'Alembert}\WMark{**)}\PrintNote{R-0248-2}{232}{\WMark{**)}\, Opuscules mathématiques. vol. I. p. 42. art. XXIV.}, in order to declare \textls{Bernoulli's} solution less general than his own, had to maintain that even an analytically given periodic function could not always be represented by a trigonometric series, \textls{Lagrange}\WMark{***)}\PrintNote{R-0248-3}{232}{\WMark{***)}\, Misc. Taur. vol. III. Pars math. p. 221. art. XXV.} believed he could prove that this was possible.

\begin{center}\RDest{hist-6400}2.\end{center}

Almost fifty years went by without any real progress on the question whether arbitrary functions can be represented analytically. Then a remark of \textls{Fourier's} threw new light on the subject; a new era began in the development of this part of mathematics, and it soon showed itself outwardly as well in great extensions of mathematical physics. \textls{Fourier} noticed that in the trigonometric series
\[
f(x)=\left\{\begin{array}{r}
a_1\sin x+a_2\sin 2x+\Wcdots{3}\\
+\frac{1}{2}\,b_0+b_1\cos x+b_2\cos 2x+\Wcdots{3}
\end{array}\right.
\]
the coefficients can be determined by the formulas
\[
a_n=\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(x)\sin nxdx,\quad b_n=\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(x)\cos nxdx.
\]
He saw that this way of determining them still applies when the function \(f(x)\) is given quite arbitrarily; he took \(f(x)\) to be what is called a discontinuous function (the ordinate of a broken line at the abscissa \(x\)), and in this way got a series that did in fact always give the value of the function.

When \textls{Fourier}, in one of his first papers on heat, which he presented to the French Academy\WMark{\dag)}\PrintNote{R-0248-4}{232}{\WMark{\dag)}\, Bulletin des sciences p. la soc. philomatique. vol. I. p. 112.} (Dec. 21, 1807), first stated the theorem that a completely arbitrary (graphically given) function can be expressed by a trigonometric series,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0249}{XII}{233}\WHead{R}{233}{by a Trigonometric Series.}}%
\Folio{R-0249}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0249}{233}}%
this claim was so unexpected to the elderly \textls{Lagrange} that he opposed it in the strongest terms. A document about this is said\WMark{*)}\PrintNote{R-0249-1}{233}{\WMark{*)}\, According to an oral communication from Professor Dirichlet.} to survive in the archives of the Paris Academy. Nevertheless, whenever \textls{Poisson} uses trigonometric series to represent arbitrary functions, he refers\WMark{**)}\PrintNote{R-0249-2}{233}{\WMark{**)}\, Among other places, in the widely circulated Traité de mécanique No. 323. p. 638.} to a passage in \textls{Lagrange's} papers on vibrating strings where this way of representing them is supposed to be found. To refute this claim, which can only be explained by the well-known rivalry between \textls{Fourier} and \textls{Poisson}\WMark{***)}\PrintNote{R-0249-3}{233}{\WMark{***)}\, The report in the bulletin des sciences on the paper Fourier presented to the Academy is by Poisson.}, we are obliged to return once more to \textls{Lagrange's} paper; for nothing has been published about what took place at the Academy.

At the place cited by \textls{Poisson}\WMark{\dag)}\PrintNote{R-0249-4}{233}{\WMark{\dag)}\, Misc. Taur. Tom. III. Pars math. p. 261.} we do indeed find the formula:
\[
\begin{array}{r}
\text{“}y=2{\textstyle\int}Y\sin X\pi\,dX\times\sin x\pi+2{\textstyle\int}Y\sin 2X\pi\,dX\times\sin 2x\pi\\
+2{\textstyle\int}Y\sin 3X\pi\,dX\times\sin 3x\pi+\text{etc.}+2{\textstyle\int}Y\sin nX\pi\,dX\times\sin nx\pi,
\end{array}
\]
de sorte que, lorsque \(x=X\), on aura \(y=Y\), \(Y\) étant l'ordonnée qui répond à l'abscisse \(X\).”

Now this formula does look just like \textls{Fourier's} series, so that at a glance the two can easily be confused; but this appearance comes solely from \textls{Lagrange's} use of the sign \(\int dX\) where today he would have used the sign \(\Wsum\Delta X\). It solves the problem of finding the finite sine series
\[
a_1\sin x\pi+a_2\sin 2x\pi+\Wcdots{3}+a_n\sin nx\pi
\]
that takes prescribed values at the values
\[
\frac{1}{n+1},\ \frac{2}{n+1},\ \Wcdots{3},\ \frac{n}{n+1}
\]
of \(x\), which \textls{Lagrange} denotes generically by \(X\). Had \textls{Lagrange} let \(n\) grow infinitely large in this formula, he would indeed have arrived at \textls{Fourier's} result. But on reading his paper one sees that he is far from believing that a completely arbitrary function can really be represented by an infinite sine series. Rather, he had undertaken the whole work precisely because he believed that these arbitrary functions could not be expressed by a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0250}{XII}{234}\WHead{L}{234}{XII. On the Representability of a Function}}%
\Folio{R-0250}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0250}{234}}%
formula, and what he believed of the trigonometric series was that it could represent any analytically given periodic function. To us now it hardly seems conceivable, to be sure, that \textls{Lagrange} should not have gone from his summation formula to \textls{Fourier's} series; but the dispute between \textls{Euler} and \textls{d'Alembert} had already given him a settled view of the course he should take. He thought he had to finish the problem of oscillation for an unspecified finite number of masses before applying his reasoning about the limit. This reasoning required a fairly extensive investigation\WMark{*)}\PrintNote{R-0250-1}{234}{\WMark{*)}\, Misc. Taur. vol. III. Pars math. p. 251.} that would have been unnecessary if he had known \textls{Fourier's} series.

Through \textls{Fourier}, then, the nature of trigonometric series had indeed been understood quite correctly\WMark{**)}\PrintNote{R-0250-2}{234}{\WMark{**)}\, Bulletin d. sc. vol. I. p. 115. Les coefficients \(a\), \(a'\), \(a''\), \Wdots{3}, étant ainsi déterminés etc. [The coefficients \(a\), \(a'\), \(a''\), \Wdots{3}, being thus determined, etc.]}; from then on they were widely used in mathematical physics to represent arbitrary functions, and in each individual case one could easily see that \textls{Fourier's} series really did converge to the value of the function; but it was a long time before this important theorem was proved in general.

The proof \textls{Cauchy} gave in a paper read to the Paris Academy on Feb. 27, 1826\WMark{***)}\PrintNote{R-0250-3}{234}{\WMark{***)}\, Mémoires de l'ac. d. sc. de Paris. vol. VI. p. 603.}, is inadequate, as \textls{Dirichlet} has shown\WMark{\dag)}\PrintNote{R-0250-4}{234}{\WMark{\dag)}\, Crelle Journal für die Mathematik. vol. IV. pp. 157 \& 158.}. \textls{Cauchy} assumes that if a complex argument \(x+yi\) is substituted for \(x\) in the arbitrarily given periodic function \(f(x)\), the function is finite for every value of \(y\). But this is the case \textls{only} if the function is equal to a constant quantity. It is easy to see, though, that this assumption is not necessary for the steps that follow. It is enough that there be a function \(\varphi(x+yi)\) that is finite for all positive values of \(y\) and whose real part for \(y=0\) equals the given periodic function \(f(x)\). If we are willing to assume this theorem, which is in fact true\WMark{\dag\dag)}\PrintNote{R-0250-5}{234}{\WMark{\dag\dag)}\, The proof is in the author's inaugural dissertation.}, then the course \textls{Cauchy} took does lead to the goal, just as, conversely, this theorem can be derived from \textls{Fourier's} series.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0251}{XII}{235}\WHead{R}{235}{by a Trigonometric Series.}}%
\Folio{R-0251}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0251}{235}}%
\begin{center}\RDest{hist-6457}3.\end{center}

It was not until January 1829 that a paper by \textls{Dirichlet} appeared in \textls{Crelle's} journal\WMark{*)}\PrintNote{R-0251-1}{235}{\WMark{*)}\, vol. IV. p. 157.} in which the question of representability by trigonometric series was settled with complete rigor for functions that admit of integration throughout and do not have infinitely many maxima and minima.

He found the way to solve this problem through the insight that infinite series fall into two essentially different classes, according as they remain convergent or not when all their terms are made positive. In the first class the terms can be rearranged arbitrarily, while the value of a series in the second depends on the order of its terms. In fact, if in a series of the second class we denote the positive terms in order by
\[
a_1,\ a_2,\ a_3,\ \Wdots{3},
\]
and the negative terms by
\[
-b_1,\ -b_2,\ -b_3,\ \Wdots{3},
\]
it is clear that both \(\Wsum a\) and \(\Wsum b\) must be infinite; for if both were finite, the series would converge even after the signs were made the same; but if \textls{one} were infinite, the series would diverge. Now it is obvious that by arranging the terms suitably we can give the series any prescribed value \(C\). For if we take, alternately, positive terms of the series until its value is greater than \(C\), and negative terms until it is less than \(C\), the deviation from \(C\) will never exceed the size of the term immediately preceding the last change of sign. Now since both the quantities \(a\) and the quantities \(b\) ultimately become infinitely small as the index increases, the deviations from \(C\) will become arbitrarily small too, once we go far enough in the series; that is, the series will converge to \(C\).

Only to series of the first class do the laws of finite sums apply; only they can really be regarded as the aggregate of their terms, not series of the second class. This was overlooked by the mathematicians of the last century, probably chiefly because series that go in ascending powers of a variable quantity generally belong to the first class (that is, apart from individual values of that quantity).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0252}{XII}{236}\WHead{L}{236}{XII. On the Representability of a Function}}%
\Folio{R-0252}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0252}{236}}%
Now \textls{Fourier's} series obviously does not necessarily belong to the first class; its convergence therefore could not be deduced, as \textls{Cauchy} tried in vain\WMark{*)}\PrintNote{R-0252-1}{236}{\WMark{*)}\, Dirichlet in Crelle's Journal. vol. IV. p. 158. Quoi qu'il en soit de cette première observation, \Wdots{3} à mesure que \(n\) croît. [Whatever may be the case with this first observation, \Wdots{3} as \(n\) increases.]} to do, from the law by which the terms decrease. Instead, it had to be shown that the finite series
\begin{gather*}
\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\sin\alpha d\alpha\sin x+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\sin 2\alpha d\alpha\sin 2x+\Wcdots{3}\\
+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\sin n\alpha d\alpha\sin nx\\
+\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}f(\alpha)d\alpha+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\cos\alpha d\alpha\cos x+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\cos 2\alpha d\alpha\cos 2x+\Wcdots{3}\\
+\frac{1}{\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\cos n\alpha d\alpha\cos nx,
\end{gather*}
or, what amounts to the same thing, the integral
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\,\frac{\sin\dfrac{2n+1}{2}\,(x-\alpha)}{\sin\dfrac{x-\alpha}{2}}\,d\alpha,
\]
approaches the value \(f(x)\) infinitely closely as \(n\) increases to infinity.

\textls{Dirichlet} bases this proof on two theorems:

\noindent 1)\quad If \(0<c\mathrel{\overset{=}{<}}\frac{\pi}{2}\), then as \(n\) increases, \(\displaystyle\int\limits_{0}^{c}\varphi(\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\,d\beta\) ultimately comes infinitely close to the value \(\frac{\pi}{2}\,\varphi(0)\);

\noindent 2)\quad if \(0<b<c\mathrel{\overset{=}{<}}\frac{\pi}{2}\), then as \(n\) increases, \(\displaystyle\int\limits_{b}^{c}\varphi(\beta)\,\frac{\sin(2n+1)\beta}{\sin\beta}\,d\beta\) ultimately comes infinitely close to the value 0,

\noindent provided that the function \(\varphi(\beta)\) either always decreases or always increases between the limits of these integrals.

With the help of these two theorems, if the function \(f\) does not change infinitely often from increasing to decreasing or from decreasing to increasing, the integral%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0253}{XII}{237}\WHead{R}{237}{by a Trigonometric Series.}}%
\Folio{R-0253}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0253}{237}}%
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}f(\alpha)\,\frac{\sin\dfrac{2n+1}{2}\,(x-\alpha)}{\sin\dfrac{x-\alpha}{2}}\,d\alpha
\]
can obviously be split into a \textls{finite} number of terms, one\WMark{*)}\PrintNote{R-0253-1}{237}{\WMark{*)}\, It is not hard to prove that the value of a function \(f\) that does not have infinitely many maxima and minima must always, both as the value of the argument decreases to \(x\) and as it increases to \(x\), either approach fixed limiting values \(f(x+0)\) and \(f(x-0)\) (in Dirichlet's notation in Dove's Repertorium der Physik. vol. 1. p. 170) or become infinitely large. \WMark{(\textsuperscript{1})}} converging to \(\frac{1}{2}f(x+0)\), another to \(\frac{1}{2}f(x-0)\), and the others to 0 as \(n\) increases to infinity.

It follows that a trigonometric series can represent \textls{every} function that repeats with period \(2\pi\) and that

1) admits of integration throughout,

2) does not have infinitely many maxima and minima, and

3) at any jump in its value takes the mean of the limiting values on the two sides.

A function that has the first two properties but not the third plainly cannot be represented by a trigonometric series; for the trigonometric series that represents it away from the discontinuities would differ from it at the points of discontinuity themselves. But this investigation leaves undecided whether, and when, a function that does not satisfy the first two conditions can be represented by a trigonometric series.

\textls{Dirichlet's} work gave a firm foundation to a great many important analytical investigations. By bringing the point at which \textls{Euler} was mistaken fully to light, he had succeeded in settling a question that had occupied so many distinguished mathematicians for more than seventy years (since 1753). In fact, it was settled completely for all the cases that arise in nature, the only ones at issue; for however great our ignorance of how the forces and states of matter vary with place and time on an infinitely small scale, we can safely assume that the functions to which \textls{Dirichlet's} investigation does not extend do not occur in nature.

Even so, there seem to be two reasons to pay attention to these cases that \textls{Dirichlet} left unsettled.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0254}{XII}{238}\WHead{L}{238}{XII. On the Representability of a Function}}%
\Folio{R-0254}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0254}{238}}%
First, as \textls{Dirichlet} himself remarks at the end of his paper, this subject is very closely connected with the principles of the infinitesimal calculus and can serve to make those principles clearer and more definite. In this respect it is of interest in its own right to take up the subject.

Second, the uses of \textls{Fourier's} series are not confined to investigations in physics; the series have now been applied successfully in a domain of pure mathematics as well, number theory, and here it is precisely the functions whose representability by a trigonometric series \textls{Dirichlet} did not investigate that seem to be important.

At the end of his paper \textls{Dirichlet} does indeed promise to return to these cases later, but that promise has so far gone unfulfilled. Nor do the papers by \textls{Dirksen} and \textls{Bessel} on cosine and sine series supply what is missing; rather, they fall short of \textls{Dirichlet's} in rigor and generality. \textls{Dirksen's} essay\WMark{*)}\PrintNote{R-0254-1}{238}{\WMark{*)}\, Crelle's Journal. vol. IV. p. 170.}, almost exactly contemporary with that paper and plainly written without knowledge of it, does take the right course in general, but it contains some inaccuracies in detail. For apart from getting the wrong sum for the series in one particular case\WMark{**)}\PrintNote{R-0254-2}{238}{\WMark{**)}\, l. c. formula 22.}, he relies in a subsidiary argument on an expansion in a series that is possible only in special cases\WMark{***)}\PrintNote{R-0254-3}{238}{\WMark{***)}\, l. c. Art. 3.}, so that his proof is complete only for functions with finite first derivatives everywhere. \textls{Bessel}\WMark{\dag)}\PrintNote{R-0254-4}{238}{\WMark{\dag)}\, Schumacher. Astronomische Nachrichten. No. 374 (vol. 16. p. 229)} tries to simplify \textls{Dirichlet's} proof. But the changes do not substantially simplify the reasoning in this proof; at most they put it in more familiar terms, while its rigor and generality suffer considerably.

So far, then, the question of the representability of a function by a trigonometric series has been settled only under the two assumptions that the function admits of integration throughout and does not have infinitely many maxima and minima. If the latter assumption is not made, \textls{Dirichlet's} two integral theorems are not enough to settle the question; but if the former is dropped, even \textls{Fourier's}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0255}{XII}{239}\WHead{R}{239}{by a Trigonometric Series.}}%
\Folio{R-0255}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0255}{239}}%
method of finding the coefficients no longer applies. As we shall see, this dictates the course taken below, where the question is to be investigated without special assumptions about the nature of the function; given the nature of the problem, a course as direct as \textls{Dirichlet's} is not possible.

\begin{center}
\RDest{hist-6542}\textbf{On the concept of a definite integral and the extent of its validity.}
\end{center}

\begin{center}
\RDest{hist-6545}4.
\end{center}

The lack of precision that remains on some fundamental points in the theory of definite integrals obliges us to say something first about the concept of a definite integral and the scope of its validity.

First, then: What are we to understand by \(\int\limits_a^b f(x)\,dx\)?

To make this precise, take a sequence of values \(x_1, x_2, \Wdots{3}, x_{n-1}\) between \(a\) and \(b\) in increasing order, and for brevity denote \(x_1 - a\) by \(\delta_1\), \(x_2 - x_1\) by \(\delta_2, \Wdots{3}, b - x_{n-1}\) by \(\delta_n\), and a positive proper fraction by \(\varepsilon\). The value of the sum
\[
\begin{aligned}
S &= \delta_1 f(a + \varepsilon_1\delta_1) + \delta_2 f(x_1 + \varepsilon_2\delta_2) + \delta_3 f(x_2 + \varepsilon_3\delta_3) + \Wcdots{3}\\
&\qquad\qquad\qquad\qquad + \delta_n f(x_{n-1} + \varepsilon_n\delta_n)
\end{aligned}
\]
will then depend on how we choose the intervals \(\delta\) and the quantities \(\varepsilon\). If, however \(\delta\) and \(\varepsilon\) are chosen, the sum has the property of coming infinitely close to a fixed limit \(A\) as soon as all the \(\delta\) become infinitely small, then this value is called \(\int\limits_a^b f(x)\,dx\).

If it does not have this property, then \(\int\limits_a^b f(x)\,dx\) has no meaning. In several cases, however, attempts have been made to give this sign a meaning even then, and among these extensions of the concept of a definite integral there is \textls{one} that all mathematicians have accepted. For if the function \(f(x)\) becomes infinitely large as the argument approaches a single value \(c\) in the interval \((a, b)\), the sum \(S\) can obviously take any%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0256}{XII}{240}\WHead{L}{240}{XII. On the Representability of a Function}}%
\Folio{R-0256}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0256}{240}}%
value we please, however small we require the \(\delta\) to be; it therefore has no limiting value, and under the definition above \(\int\limits_a^b f(x)\,dx\) would have no meaning. If, however, in this case
\[
\int\limits_a^{c-\alpha_1} f(x)\,dx + \int\limits_{c+\alpha_2}^b f(x)\,dx
\]
approaches a fixed limit as \(\alpha_1\) and \(\alpha_2\) become infinitely small, we take this limit to be what is meant by \(\int\limits_a^b f(x)\,dx\).

Other conventions of \textls{Cauchy's} about the concept of a definite integral, for cases in which there is none under the basic definition, may be useful for particular classes of investigations; they have not, however, come into general use and seem hardly suited to it, if only because they are so arbitrary.

\begin{center}
\RDest{hist-6576}5.
\end{center}

Let us now investigate, second, the scope of this concept, or the question: in which cases does a function admit of integration, and in which does it not?

We first consider the concept of the integral in the narrower sense; that is, we assume that the sum \(S\) converges as all the \(\delta\) become infinitely small. If, then, we denote the greatest oscillation of the function between \(a\) and \(x_1\), that is, the difference between its greatest and least values in that interval, by \(D_1\), the oscillation between \(x_1\) and \(x_2\) by \(D_2 \Wdots{3}\), and the oscillation between \(x_{n-1}\) and \(b\) by \(D_n\), then
\[
\delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n
\]
must become infinitely small with the quantities \(\delta\). Let us further assume that as long as all the \(\delta\) remain smaller than \(d\), the greatest value this sum can take is \(\Delta\); then \(\Delta\) will be a function of \(d\) that always decreases with \(d\) and becomes infinitely small with it. Now if the total length of the intervals in which the oscillations are greater than \(\sigma\) is \(= s\), the contribution of these intervals to the sum \(\delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n\) is obviously \(\geqq \sigma s\). We therefore have
\[
\sigma s \mathrel{\overset{=}{<}} \delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n \mathrel{\overset{=}{<}} \Delta, \text{ consequently } s \mathrel{\overset{=}{<}} \frac{\Delta}{\sigma}.
\]
Now for a given \(\sigma\), \(\frac{\Delta}{\sigma}\) can always be made arbitrarily small by suitably choosing%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0257}{XII}{241}\WHead{R}{241}{by a Trigonometric Series.}\WSig{\textsc{Riemann}'s collected mathematical works.}{16}}%
\Folio{R-0257}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0257}{241}}%
\(d\); the same therefore holds for \(s\), and so we find:

For the sum \(S\) to converge as all the \(\delta\) become infinitely small, the function \(f(x)\) must be bounded, and in addition it must be possible, whatever \(\sigma\) may be, to make the total length of the intervals in which the oscillations are \(> \sigma\) arbitrarily small by a suitable choice of \(d\).

The converse of this theorem holds as well:

If the function \(f(x)\) is bounded, and as all the quantities \(\delta\) decrease to zero the total length \(s\) of the intervals in which the oscillations of the function \(f(x)\) are greater than a given quantity \(\sigma\) always ultimately becomes infinitely small, then the sum \(S\) converges as all the \(\delta\) become infinitely small.

For the intervals in which the oscillations are \(> \sigma\) contribute to the sum \(\delta_1 D_1 + \delta_2 D_2 + \Wcdots{3} + \delta_n D_n\) less than \(s\) times the greatest oscillation of the function between \(a\) and \(b\), which is finite (by assumption); the other intervals contribute \(< \sigma\,(b - a)\). We can obviously choose \(\sigma\) arbitrarily small first and then still choose the lengths of the intervals (by assumption) so that \(s\) too becomes arbitrarily small. In this way the sum \(\delta_1 D_1 + \Wcdots{3} + \delta_n D_n\) can be made as small as we please, and the value of the sum \(S\) can consequently be confined within arbitrarily narrow limits.

We have thus found necessary and sufficient conditions for the sum \(S\) to converge as the quantities \(\delta\) decrease to zero, and hence for us to be able to speak, in the narrower sense, of an integral of the function \(f(x)\) between \(a\) and \(b\). \WMark{(\textsuperscript{2})}

Now if the concept of the integral is extended as above, the latter of the two conditions we found is obviously still necessary for integration to be possible throughout; but the condition that the function always remain bounded is replaced by the condition that it become infinite \textls{only} as the argument approaches \textls{isolated} values, and that there be a definite limiting value when the limits of integration are brought infinitely close to these values.

\begin{center}
\RDest{hist-6610}6.
\end{center}

Now that we have investigated the conditions for a definite integral to be possible in general, that is, without special assumptions about the nature of the function to be integrated, we will in part apply this investigation to particular cases and in part%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0258}{XII}{242}\WHead{L}{242}{XII. On the Representability of a Function}}%
\Folio{R-0258}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0258}{242}}%
carry it further, first for functions that are discontinuous infinitely often between any two limits, however close.

Since these functions have not yet been considered anywhere, it will be well to start from a particular example. For brevity, denote by \((x)\) the excess of \(x\) over the nearest integer or, if \(x\) is halfway between two and the choice is ambiguous, the mean of the two values \(\tfrac{1}{2}\) and \(-\tfrac{1}{2}\), that is, zero. Further, let \(n\) be an integer and \(p\) an odd number, and then form the series
\[
f(x) = \frac{(x)}{1} + \frac{(2x)}{4} + \frac{(3x)}{9} + \Wcdots{3} = \sum_{1,\,\infty} \frac{(nx)}{nn}.
\]
As is easy to see, this series converges for every value of \(x\); its value always approaches a fixed limiting value whether the value of the argument decreases continuously to \(x\) or increases continuously to \(x\), and in fact, if \(x = \frac{p}{2n}\) (where \(p\), \(n\) are relatively prime numbers), we have
\[
\begin{aligned}
f(x+0) &= f(x) - \frac{1}{2nn}\,(1 + \tfrac{1}{9} + \tfrac{1}{25} + \Wcdots{3}) = f(x) - \frac{\pi\pi}{16nn},\\
f(x-0) &= f(x) + \frac{1}{2nn}\,(1 + \tfrac{1}{9} + \tfrac{1}{25} + \Wcdots{3}) = f(x) + \frac{\pi\pi}{16nn},
\end{aligned}
\]
but everywhere else \(f(x+0) = f(x)\), \(f(x-0) = f(x)\).

Thus the function is discontinuous at every rational value of \(x\) that, written as a fraction in lowest terms, has an even denominator, and so is discontinuous infinitely often between any two limits, however close, but in such a way that there are always only finitely many jumps larger than a given quantity. It admits of integration throughout. In fact, for this it is enough, besides its boundedness, that it have limiting values \(f(x+0)\) and \(f(x-0)\) on the two sides for every value of \(x\), and that the number of jumps greater than or equal to a given quantity \(\sigma\) always be finite. For if we apply our investigation above, it is clear that because of these two properties \(d\) can always be chosen so small that the oscillations in all intervals not containing these jumps are smaller than \(\sigma\), and that the total length of the intervals containing these jumps becomes arbitrarily small.

Notice that functions that do not have infinitely many maxima and minima (and the one just considered is not among them), wherever they do not become infinite, always have%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0259}{XII}{243}\WHead{R}{243}{by a Trigonometric Series.}\WSig{}{16*}}%
\Folio{R-0259}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0259}{243}}%
these two properties and so admit of integration wherever they do not become infinite, as is also easy to show directly. \WMark{(\textsuperscript{3})}

To look more closely now at the case in which the function \(f(x)\) to be integrated becomes infinitely large at a single value, let us assume that this happens for \(x=0\), so that as positive \(x\) decreases, the value of the function ultimately grows beyond every given limit.

It is then easy to show that as \(x\) decreases from a finite limit \(a\), \(x\,f(x)\) cannot remain greater than a finite quantity \(c\). For then we would have
\[
\int\limits_{x}^{a}f(x)\,dx>c\int\limits_{x}^{a}\frac{dx}{x}\,,
\]
so the integral would be greater than \(c\left(\log\frac{1}{x}-\log\frac{1}{a}\right)\), a quantity that ultimately grows to infinity as \(x\) decreases. Thus if this function does not have infinitely many maxima and minima near \(x=0\), then \(x\,f(x)\) must become infinitely small with \(x\) if \(f(x)\) is to admit of integration. If, on the other hand,
\[
f(x)\,x^{\alpha}=\frac{f(x)\,dx\,(1-\alpha)}{d\,(x^{1-\alpha})}
\]
becomes infinitely small with \(x\) for some value of \(\alpha<1\), then it is clear that the integral converges as its lower limit decreases to zero.

In the same way we find that if the integral converges, the functions
\begin{gather*}
f(x)\,x\log\frac{1}{x}=\frac{f(x)\,dx}{-d\log\log\frac{1}{x}}\,,\,f(x)\,x\log\frac{1}{x}\log\log\frac{1}{x}=\frac{f(x)\,dx}{-d\log\log\log\frac{1}{x}}\quad\Wcdots{3}\,,\\
f(x)\,x\log\frac{1}{x}\log\log\frac{1}{x}\Wcdots{3}\log^{n-1}\frac{1}{x}\log^{n}\frac{1}{x}=\frac{f(x)\,dx}{-d\log^{1+n}\frac{1}{x}}
\end{gather*}
cannot stay greater than a finite quantity as \(x\) decreases from some finite limit on, and consequently, if they do not have infinitely many maxima and minima, they must become infinitely small with \(x\); on the other hand, the integral \(\int f(x)\,dx\) converges as its lower limit decreases to zero as soon as
\[
f(x)\,x\log\frac{1}{x}\Wcdots{3}\log^{n-1}\frac{1}{x}\left(\log^{n}\frac{1}{x}\right)^{\alpha}=\frac{f(x)\,dx\,(1-\alpha)}{-d\left(\log^{n}\frac{1}{x}\right)^{1-\alpha}}
\]
becomes infinitely small with \(x\) for \(\alpha>1\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0260}{XII}{244}\WHead{L}{244}{XII. On the Representability of a Function}}%
\Folio{R-0260}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0260}{244}}%
But if the function \(f(x)\) has infinitely many maxima and minima, nothing can be determined about the order of its growth to infinity. In fact, suppose the function is given in absolute value, which alone determines the order of its growth to infinity. Then by a suitable choice of sign one can always make the integral \(\int f(x)\,dx\) converge as its lower limit decreases to zero. As an example of such a function that becomes infinite, and does so in such a way that its order (taking the order of \(\frac{1}{x}\) as the unit) is infinitely large, we may take the function
\[
\frac{d\left(x\cos e^{\frac{1}{x}}\right)}{dx}=\cos e^{\frac{1}{x}}+\frac{1}{x}\,e^{\frac{1}{x}}\sin e^{\frac{1}{x}}.
\]

That should suffice for this subject, which really belongs in another domain; we now turn to our task proper, a general investigation of the representability of a function by a trigonometric series.

\begin{center}
\RDest{hist-6681}\textbf{Investigation of the representability of a function by a trigonometric series without special assumptions concerning the nature of the function.}
\end{center}

\begin{center}
\RDest{hist-6684}7.
\end{center}

The earlier work on this subject aimed to prove \textls{Fourier's} series for the cases that occur in nature; the proof could therefore begin with a function assumed to be completely arbitrary, and arbitrary restrictions could be imposed later on the behavior of the function for the sake of the proof, as long as they did not interfere with that purpose. For our purpose, its behavior may be subject only to the conditions necessary for representability; we must therefore first look for conditions necessary for representability and then select from among these the conditions that are sufficient for it. Thus while the earlier work showed that if a function has such and such properties, it is representable by \textls{Fourier's} series, we must start from the converse question: If a function is representable by a trigonometric series, what follows about its behavior, about the way its value changes as the argument changes continuously?%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0261}{XII}{245}\WHead{R}{245}{by a Trigonometric Series.}}%
\Folio{R-0261}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0261}{245}}%
Accordingly, we take as given the series
\[
\begin{array}{r}
a_1\sin x+a_2\sin 2x+\Wcdots{3}\\
+\frac{1}{2}\,b_0+b_1\cos x+b_2\cos 2x+\Wcdots{3},
\end{array}
\]
or, if for brevity we set
\[
\tfrac{1}{2}\,b_0=A_0,\ a_1\sin x+b_1\cos x=A_1,\ a_2\sin 2x+b_2\cos 2x=A_2,\ \Wdots{3},
\]
the series
\[
A_0+A_1+A_2+\Wcdots{3}.
\]
We denote this expression by \(\varOmega\) and its value by \(f(x)\), so that this function exists only for those values of \(x\) at which the series converges.

For a series to converge, its terms must ultimately become infinitely small. If the coefficients \(a_n\), \(b_n\) tend to zero as \(n\) increases, the terms of the series \(\varOmega\) ultimately become infinitely small for every value of \(x\); otherwise this can happen only for particular values of \(x\). The two cases have to be treated separately.

\begin{center}
\RDest{hist-6713}8.
\end{center}

We assume first, then, that the terms of the series \(\varOmega\) ultimately become infinitely small for every value of \(x\).

Under this assumption the series
\[
C+C'x+A_0\frac{xx}{2}-A_1-\frac{A_2}{4}-\frac{A_3}{9}\Wcdots{3}=F(x)\,,
\]
which we get from \(\varOmega\) by integrating each term twice with respect to \(x\), converges for every value of \(x\). Its value \(F(x)\) varies continuously with \(x\), and so this function \(F\) of \(x\) admits of integration everywhere.

To see both things—the convergence of the series and the continuity of the function \(F(x)\)—denote the sum of the terms up to and including \(-\frac{A_n}{nn}\) by \(N\), the remainder of the series, that is, the series
\[
-\frac{A_{n+1}}{(n+1)^2}-\frac{A_{n+2}}{(n+2)^2}-\Wcdots{3},
\]
by \(R\), and the greatest value of \(A_m\) for \(m>n\) by \(\varepsilon\). Then, however far the series is carried, the value of \(R\), apart from its sign, is obviously
\[
<\varepsilon\left(\frac{1}{(n+1)^2}+\frac{1}{(n+2)^2}+\Wcdots{3}\right)<\frac{\varepsilon}{n},
\]
and so can be confined within arbitrarily small bounds by taking \(n\) large enough; consequently the series converges.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0262}{XII}{246}\WHead{L}{246}{XII. On the Representability of a Function}}%
\Folio{R-0262}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0262}{246}}%
Moreover, the function \(F(x)\) is continuous; that is, its change can be made as small as we please if we require the corresponding change in \(x\) to be small enough. For the change in \(F(x)\) is made up of the change in \(R\) and that in \(N\); plainly we can first take \(n\) large enough that \(R\), whatever \(x\) may be, and consequently the change in \(R\) for any change in \(x\), becomes arbitrarily small, and then take the change in \(x\) small enough that the change in \(N\) too becomes arbitrarily small.

It will be helpful to state in advance a few theorems about this function \(F(x)\) whose proofs would break the thread of the investigation.

Theorem 1. If the series \(\varOmega\) converges, then
\[
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\,\alpha\beta}\,,
\]
converges to the same value as the series when \(\alpha\) and \(\beta\) become infinitely small in such a way that their ratio remains finite.

Indeed, we have
\begin{gather*}
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\,\alpha\beta}\\
=A_0+A_1\frac{\sin\alpha}{\alpha}\,\frac{\sin\beta}{\beta}+A_2\frac{\sin 2\,\alpha}{2\,\alpha}\,\frac{\sin 2\,\beta}{2\beta}+A_3\frac{\sin 3\,\alpha}{3\,\alpha}\Sic{39}\,\frac{\sin 3\,\beta}{3\,\beta}+\Wcdots{3},
\end{gather*}
or, to deal first with the simpler case in which \(\beta=\alpha\),
\[
\frac{F(x+2\alpha)-2F(x)+F(x-2\alpha)}{4\,\alpha\alpha}=A_0+A_1\left(\frac{\sin\alpha}{\alpha}\right)^2+A_2\left(\frac{\sin 2\,\alpha}{2\,\alpha}\right)^2+\Wcdots{3}.
\]
If we have for the infinite series
\[
A_0+A_1+A_2+\cdot\ \ \cdot=f(x)\,,
\]
and for the partial sum
\[
A_0+A_1+\Wcdots{3}+A_{n-1}=f(x)+\varepsilon_n\,,
\]
then for any given quantity \(\delta\) it must be possible to specify a value \(m\) of \(n\) such that when \(n>m\), \(\varepsilon_n<\delta\). Let us now take \(\alpha\) so small that \(m\alpha<\pi\), use the substitution
\[
A_n=\varepsilon_{n+1}-\varepsilon_n\,,
\]
to put \(\displaystyle\sum_{0,\,\infty}\left(\frac{\sin n\alpha}{n\alpha}\right)^2A_n\) in the form
\[
f(x)+\sum_{1,\,\infty}\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\},
\]
and split this last infinite series into three parts by grouping together \begin{itemize} \item[1)] the terms with indices from 1 to \(m\) inclusive, \item[2)] those from \(m+1\) to the greatest integer below \(\frac{\pi}{\alpha}\), which we will call \(s\), \item[3)] those from \(s+1\) to infinity. \end{itemize}%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0263}{XII}{247}\WHead{R}{247}{by a Trigonometric Series.}}%
\Folio{R-0263}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0263}{247}}%
The first part then consists of a finite number of terms that vary continuously and can therefore be brought as close as we please to their limiting value 0 by taking \(\alpha\) small enough; the second part, since the factor of \(\varepsilon_n\) is always positive, is obviously, apart from its sign,
\[
<\delta\left\{\left(\frac{\sin m\alpha}{m\alpha}\right)^2-\left(\frac{\sin s\alpha}{s\alpha}\right)^2\right\};
\]
finally, to bound the third part, split its general term into
\[
\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2\Sic{40}-\left(\frac{\sin(n-1)\,\alpha}{n\alpha}\right)^2\right\}
\]
and
\[
\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{n\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}=-\,\varepsilon_n\,\frac{\sin(2n-1)\,\alpha\,\sin\alpha}{(n\alpha)^2}.
\]
It is then clear that this term is
\[
<\delta\left\{\frac{1}{(n-1)^2\alpha\alpha}-\frac{1}{nn\alpha\alpha}\right\}+\delta\,\frac{1}{nn\alpha},
\]
and consequently that the sum from \(n=s+1\) to \(n=\infty\) is
\[
<\delta\left\{\frac{1}{(s\alpha)^2}+\frac{1}{s\alpha}\right\},
\]
which for infinitely small \(\alpha\) becomes
\[
\delta\left\{\frac{1}{\pi\pi}+\frac{1}{\pi}\right\}\quad\text{.}
\]

As \(\alpha\) decreases, the series
\[
\sum\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}
\]
therefore approaches a limit that cannot be greater than
\[
\delta\left\{1+\frac{1}{\pi}+\frac{1}{\pi\pi}\right\},
\]
so the limit must be zero. Consequently
\[
\frac{F(x+2\alpha)-2F(x)+F(x-2\alpha)}{4\alpha\alpha},
\]
for which we have
\[
=f(x)+\sum\varepsilon_n\left\{\left(\frac{\sin(n-1)\,\alpha}{(n-1)\,\alpha}\right)^2-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\},
\]
converges to \(f(x)\) as \(\alpha\) decreases indefinitely, proving our theorem for the case \(\beta=\alpha\).

To prove it in general, let
\begin{align*}
F(x+\alpha+\beta)-2F(x)+F(x-\alpha-\beta)&=(\alpha+\beta)^2\,(f(x)+\delta_1)\\
F(x+\alpha-\beta)-2F(x)+F(x-\alpha+\beta)&=(\alpha-\beta)^2\,(f(x)+\delta_2),
\end{align*}
from which it follows that%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0264}{XII}{248}\WHead{L}{248}{XII. On the Representability of a Function}}%
\Folio{R-0264}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0264}{248}}%
\begin{gather*}
F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)\\
=4\alpha\beta\,f(x)+(\alpha+\beta)^2\,\delta_1-(\alpha-\beta)^2\,\delta_2\,.
\end{gather*}
By what we have just proved, \(\delta_1\) and \(\delta_2\) now become infinitely small as soon as \(\alpha\) and \(\beta\) become infinitely small. So
\[
\frac{(\alpha+\beta)^2}{4\alpha\beta}\,\delta_1-\frac{(\alpha-\beta)^2}{4\alpha\beta}\,\delta_2
\]
also becomes infinitely small if the coefficients of \(\delta_1\) and \(\delta_2\) do not become infinitely large, which they do not if \(\frac{\beta}{\alpha}\) remains finite at the same time. In that case, then,
\[
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\alpha\beta}
\]
converges to \(f(x)\), as we were to show.

Theorem 2.
\[
\frac{F(x+2\alpha)+F(x-2\alpha)-2F(x)}{2\alpha}
\]
always becomes infinitely small with \(\alpha\).

To prove this, divide the series
\[
\sum A_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2
\]
into three groups. The first contains all terms up to a fixed index \(m\) from which on \(A_n\) always remains smaller than \(\varepsilon\); the second contains all the following terms for which \(n\alpha\mathrel{\overset{=}{<}}\) a fixed quantity \(c\); and the third comprises the rest of the series. It is then easy to see that as \(\alpha\) decreases to zero, the sum of the first, finite group remains finite, that is, \(<\) a fixed quantity \(Q\); that of the second is \(<\varepsilon\,\frac{c}{\alpha}\), and that of the third
\[
<\varepsilon\sum_{c\,<\,n\alpha}\frac{1}{nn\alpha\alpha}<\frac{\varepsilon}{\alpha c}.
\]
Consequently we have
\begin{gather*}
\frac{F(x+2\alpha)+F(x-2\alpha)-2F(x)}{2\alpha},\ \text{which is}=2\alpha\sum A_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2,\\
<2\left(Q\alpha+\varepsilon\,(c+\frac{1}{c})\right),
\end{gather*}
from which the theorem to be proved follows.

Theorem 3. If we denote two arbitrary constants by \(b\) and \(c\), the greater by \(c\), and denote by \(\lambda(x)\) a function such that it and its first derivative are always continuous between \(b\) and \(c\) and vanish at the limits, and such that its second derivative does not have infinitely many maxima and minima, then the integral%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0265}{XII}{249}\WHead{R}{249}{by a Trigonometric Series.}}%
\Folio{R-0265}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0265}{249}}%
\[
\mu\mu\int\limits_b^c F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx,
\]
ultimately becomes smaller than any given quantity as \(\mu\) increases to infinity.

Substituting the series for \(F(x)\), we get for
\[
\mu\mu\int\limits_b^c F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx
\]
the series \((\varPhi)\)
\begin{gather*}
\mu\mu\int\limits_b^c\left(C+C'x+A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a)\,\lambda(x)\,dx\\
-\sum_{1,\,\infty}\frac{\mu\mu}{nn}\int\limits_b^c A_n\cos\mu\,(x-a)\,\lambda(x)\,dx\,.
\end{gather*}

Now \(A_n\cos\mu\,(x-a)\) can obviously be expressed as a combination of \(\cos(\mu+n)(x-a)\), \(\sin(\mu+n)(x-a)\), \(\cos(\mu-n)(x-a)\), \(\sin(\mu-n)(x-a)\). If we denote the sum of the first two terms by \(B_{\mu+n}\) and that of the last two by \(B_{\mu-n}\), then \(\cos\mu\,(x-a)\,A_n=B_{\mu+n}+B_{\mu-n}\),
\[
\frac{d^2B_{\mu+n}}{dx^2}=-\,(\mu+n)^2\,B_{\mu+n},\quad\frac{d^2B_{\mu-n}}{dx^2}=-\,(\mu-n)^2\,B_{\mu-n},
\]
and \(B_{\mu+n}\) and \(B_{\mu-n}\) ultimately become infinitely small as \(n\) increases, whatever \(x\) may be.

Thus for the general term of the series \((\varPhi)\),
\[
-\,\frac{\mu\mu}{nn}\int\limits_b^c A_n\cos\mu\,(x-a)\,\lambda(x)\,dx,
\]
we have
\[
=\frac{\mu^2}{n^2(\mu+n)^2}\int\limits_b^c\frac{d^2B_{\mu+n}}{dx^2}\,\lambda(x)\,dx+\frac{\mu^2}{n^2(\mu-n)^2}\int\limits_b^c\frac{d^2B_{\mu-n}}{dx^2}\,\lambda(x)\,dx,
\]
or, integrating twice by parts, holding first \(\lambda(x)\) and then \(\lambda'(x)\) constant,
\[
=\frac{\mu^2}{n^2(\mu+n)^2}\int\limits_b^c B_{\mu+n}\,\lambda''(x)\,dx+\frac{\mu^2}{n^2(\mu-n)^2}\int\limits_b^c B_{\mu-n}\,\lambda''(x)\,dx,
\]
since \(\lambda(x)\) and \(\lambda'(x)\), and hence the terms that come out from under the integral sign, become \(=0\) at the limits.

It is now easy to see that \(\int\limits_b^c B_{\mu\pm n}\,\lambda''(x)\,dx\) becomes infinitely small as \(\mu\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0266}{XII}{250}\WHead{L}{250}{XII. On the Representability of a Function}}%
\Folio{R-0266}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0266}{250}}%
increases to infinity, whatever \(n\) may be; for this expression is an aggregate of the integrals
\[
\int\limits_b^c\cos(\mu\pm n)\,(x-a)\,\lambda''(x)\,dx,\quad\int\limits_b^c\sin(\mu\pm n)\,(x-a)\Sic{41}\,\lambda''(x)\,dx,
\]
and if \(\mu\pm n\) becomes infinitely large, these integrals become infinitely small, while if not, their coefficients in this expression become infinitely small, because then \(n\) becomes infinitely large.

To prove our theorem, then, it is plainly enough to show that the sum
\[
\sum\frac{\mu^2}{(\mu-n)^2\,n^2},
\]
taken over all integer values of \(n\) satisfying the conditions \(n<-\,c'\), \(c''<n<\mu-c'''\), \(\mu+c^{IV}<n\), for some positive values of the quantities \(c\), stays bounded as \(\mu\) increases to infinity. For apart from the terms for which \(-\,c'<n<c''\), \(\mu-c'''<n<\mu+c^{IV}\), which obviously become infinitely small and of which there are only finitely many, the series \((\varPhi)\) is plainly smaller than this sum times the greatest value of \(\int\limits_b^c B_{\mu\pm n}\,\lambda''(x)\,dx\), which becomes infinitely small.

Now, with the quantities \(c>1\), the sum
\[
\sum\frac{\mu^2}{(\mu-n)^2\,n^2}=\frac{1}{\mu}\sum\frac{\frac{1}{\mu}}{\left(1-\frac{n}{\mu}\right)^2\left(\frac{n}{\mu}\right)^2},
\]
over the above ranges is less than
\[
\frac{1}{\mu}\int\frac{dx}{(1-x)^2\,x^2},
\]
taken over the intervals
\[
-\infty\text{ to }-\frac{c'-1}{\mu},\ \frac{c''-1}{\mu}\text{ to }1-\frac{c'''-1}{\mu},\ 1+\frac{c^{IV}-1}{\mu}\text{ to }\infty;
\]
for if we divide the whole interval from \(-\infty\) to \(+\infty\), starting at zero, into intervals of length \(\frac{1}{\mu}\), and in each interval replace the function under the integral sign by its least value there, then, since this function has no maximum anywhere between the limits of integration, we get all the terms of the series.

Carrying out the integration gives
\[
\frac{1}{\mu}\int\frac{dx}{x^2\,(1-x)^2}=\frac{1}{\mu}\left(-\,\frac{1}{x}+\frac{1}{1-x}+2\log x-2\log(1-x)\right)+\text{const.},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0267}{XII}{251}\WHead{R}{251}{by a Trigonometric Series.}}%
\Folio{R-0267}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0267}{251}}%
\noindent and consequently, between the limits given above, a value that does not become infinitely large as \(\mu\) increases. \WMark{(\textsuperscript{4})}

\begin{center}
\RDest{hist-6958}9.
\end{center}

With these theorems we can establish the following about the representability of a function by a trigonometric series whose terms ultimately become infinitely small for every value of the argument:

I. If a function \(f(x)\) that repeats periodically after the interval \(2\pi\) is to be representable by a trigonometric series whose terms ultimately become infinitely small for every value of \(x\), there must be a continuous function \(F(x)\), on which \(f(x)\) depends in such a way that
\[
\frac{F(x+\alpha+\beta)-F(x+\alpha-\beta)-F(x-\alpha+\beta)+F(x-\alpha-\beta)}{4\alpha\beta},
\]
as \(\alpha\) and \(\beta\) become infinitely small and their ratio remains finite, converges to \(f(x)\).

Moreover,
\[
\mu\mu\int\limits_{b}^{c}F(x)\cos\mu(x-a)\,\lambda(x)\,dx,
\]
must ultimately become infinitely small as \(\mu\) increases, if \(\lambda(x)\) and \(\lambda'(x)\) are \(=0\) at the limits of the integral and always continuous between them, and \(\lambda''(x)\) does not have infinitely many maxima and minima.

II. If, conversely, these two conditions are satisfied, there is a trigonometric series in which the coefficients ultimately become infinitely small and which represents the function wherever it converges.

For if we determine the quantities \(C'\), \(A_0\) so that
\[
F(x)-C'x-A_0\,\frac{xx}{2}
\]
is a function that repeats with period \(2\pi\), and expand it by \textls{Fourier's} method into the trigonometric series
\[
C-\frac{A_1}{1}-\frac{A_2}{4}-\frac{A_3}{9}-\Wcdots{3},
\]
by setting
\begin{gather*}
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)dt=C,\\
\frac{1}{\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\cos n(x-t)\,dt=-\frac{A_n}{nn},
\end{gather*}
then by assumption%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0268}{XII}{252}\WHead{L}{252}{XII. On the Representability of a Function}}%
\Folio{R-0268}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0268}{252}}%
\noindent \[
A_n=-\frac{nn}{\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\cos n(x-t)\,dt
\]
must ultimately become infinitely small as \(n\) increases. It follows from Theorem 1 of the preceding article that the series
\[
A_0+A_1+A_2+\Wcdots{3}
\]
converges to \(f(x)\) wherever it converges. \WMark{(\textsuperscript{5})}

III. Let \(b<x<c\), and let \(\varrho(t)\) be a function such that \(\varrho(t)\) and \(\varrho'(t)\) have the value 0 for \(t=b\) and \(t=c\) and vary continuously between those endpoints, \(\varrho''(t)\) does not have infinitely many maxima and minima, and, further, for \(t=x\), \(\varrho(t)=1\), \(\varrho'(t)=0\), \(\varrho''(t)=0\), while \(\varrho'''(t)\) and \(\varrho^{IV}(t)\) are finite and continuous. Then the difference between the series
\[
A_0+A_1+\Wcdots{3}+A_n
\]
and the integral
\[
\frac{1}{2\pi}\int\limits_{b}^{c}F(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{(x-t)}{2}}}{dt^2}\,\varrho(t)\,dt
\]
ultimately becomes infinitely small as \(n\) increases. The series
\[
A_0+A_1+A_2+\Wcdots{3}
\]
will therefore converge or not according as
\[
\frac{1}{2\pi}\int\limits_{b}^{c}F(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\varrho(t)\,dt
\]
ultimately approaches a fixed limit as \(n\) increases or fails to do so.

Indeed, we have
\[
A_1+A_2+\Wcdots{3}+A_n\Sic{42}=\frac{1}{\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\sum_{1,\,n}-nn\cos n(x-t)\,dt,
\]
or, since
\[
2\sum_{1,\,n}-nn\cos n(x-t)=2\sum_{1,\,n}\frac{d^2\cos n(x-t)}{dt^2}=\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2},
\]%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0269}{XII}{253}\WHead{R}{253}{by a Trigonometric Series.}}%
\Folio{R-0269}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0269}{253}}%
\[
=\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,dt.
\]
But by Theorem 3 of the preceding article,
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{\pi}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\lambda(t)\,dt
\]
becomes infinitely small as \(n\) increases indefinitely if \(\lambda(t)\) and its first derivative are continuous, \(\lambda''(t)\) does not have infinitely many maxima and minima, and for \(t=x\), \(\lambda(t)=0\), \(\lambda'(t)=0\), \(\lambda''(t)=0\), while \(\lambda'''(t)\) and \(\lambda^{IV}(t)\) are finite and continuous. \WMark{(\textsuperscript{6})}

If in this last expression we set \(\lambda(t)\) equal to 1 outside the limits \(b\), \(c\) and \(=1-\varrho(t)\) between them, as we are obviously allowed to do, it follows that the difference between the series \(A_1+\Wcdots{3}+A_n\) and the integral
\[
\frac{1}{2\pi}\int\limits_{b}^{c}\Bigl(F(t)-C't-A_0\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\varrho(t)\,dt
\]
ultimately becomes infinitely small as \(n\) increases. But we can easily see by integrating by parts that
\[
\frac{1}{2\pi}\int\limits_{b}^{c}\Bigl(C't+A_0\Sic{43}\,\frac{tt}{2}\Bigr)\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\varrho(t)\,dt,
\]
converges to \(A_0\) as \(n\) becomes infinitely large, which gives the theorem stated above.

\begin{center}
\RDest{hist-7057}10.
\end{center}

This investigation has thus shown that if the coefficients of the series \(\varOmega\) ultimately become infinitely small, then the convergence of the series for a given value of \(x\) depends only on the behavior of the function \(f(x)\) in the immediate neighborhood of that value.

Now whether the coefficients of the series ultimately become infinitely small%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0270}{XII}{254}\WHead{L}{254}{XII. On the Representability of a Function}}%
\Folio{R-0270}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0270}{254}}%
will in many cases have to be decided not from their expression in terms of definite integrals but in some other way. One case, however, deserves to be singled out, in which this can be decided directly from the nature of the function, namely when the function \(f(x)\) remains bounded throughout and admits of integration.

In this case, if we divide the entire interval from \(-\pi\) to \(\pi\) into successive pieces of lengths
\[
\delta_1,\ \delta_2,\ \delta_3,\ \Wdots{3}
\]
and denote the greatest oscillation of the function in the first by \(D_1\), in the second by \(D_2\), and so on, then
\[
\delta_1D_1+\delta_2D_2+\delta_3D_3+\Wcdots{3}
\]
must become infinitely small as soon as all the \(\delta\) become infinitely small.

But if we split the integral \(\int\limits_{-\pi}^{\pi}f(x)\sin n(x-a)\,dx\), the form in which the coefficients of the series are expressed apart from the factor \(\frac{1}{\pi}\), or, what is the same thing, \(\int\limits_{a}^{a+2\pi}f(x)\sin n(x-a)\,dx\), into integrals over intervals of length \(\frac{2\pi}{n}\), starting at \(x=a\), then each of them contributes to the sum less than \(\frac{2}{n}\) times the greatest oscillation on its interval, and their sum is therefore less than a quantity that, by assumption, must become infinitely small with \(\frac{2\pi}{n}\).

In fact, these integrals have the form
\[
\int\limits_{a+\frac{s}{n}2\pi}^{a+\frac{s+1}{n}2\pi}f(x)\sin n(x-a)\,dx.
\]
The sine is positive in the first half and negative in the second. So if we denote the greatest value of \(f(x)\) on the interval of integration by \(M\) and the least by \(m\), it is clear that we increase the integral by replacing \(f(x)\) in the first half by \(M\) and in the second by \(m\), but decrease it by replacing \(f(x)\) in the first half by \(m\) and in the second by \(M\). Now the first case gives the value \(\frac{2}{n}(M-m)\), the second the value \(\frac{2}{n}(m-M)\). Thus this%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0271}{XII}{255}\WHead{R}{255}{by a Trigonometric Series.}}%
\Folio{R-0271}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0271}{255}}%
integral, apart from its sign, is less than \(\frac{2}{n}\,(M-m)\), and the integral
\[\int\limits_{a}^{a+2\pi} f(x)\sin n\,(x-a)\,dx\]
is less than
\[\frac{2}{n}\,(M_1-m_1)+\frac{2}{n}\,(M_2-m_2)+\frac{2}{n}\,(M_3-m_3)+\cdots,\]
if \(M_s\) denotes the greatest and \(m_s\) the least value of \(f(x)\) in the \(s\)th interval. But this sum, if \(f(x)\) admits of integration, must become infinitely small as soon as \(n\) becomes infinitely large and so the length of the intervals \(\frac{2\pi}{n}\) becomes infinitely small.

So in the case we have assumed, the coefficients of the series become infinitely small.

\begin{center}\RDest{hist-7101}11.\end{center}

There remains the case in which the terms of the series \(\varOmega\) ultimately become infinitely small at the argument value \(x\) without doing so at every argument value. This case can be reduced to the preceding one.

For if we add the series for the argument values \(x+t\) and \(x-t\) term by term, we get the series
\[2A_0+2A_1\cos t+2A_2\cos 2t+\cdots,\]
in which the terms ultimately become infinitely small for every value of \(t\), and to which the preceding investigation can therefore be applied.

To this end, let us denote the value of the infinite series
\[C+C'x+A_0\,\frac{xx}{2}+A_0\,\frac{tt}{2}-A_1\,\frac{\cos t}{1}-A_2\,\frac{\cos 2t}{4}-A_3\,\frac{\cos 3t}{9}-\cdots\]
by \(G(t)\), so that \(\frac{F(x+t)+F(x-t)}{2}\) is \(=G(t)\) wherever the series for \(F(x+t)\) and \(F(x-t)\) converge. We then find the following:

I. If the terms of the series \(\varOmega\) ultimately become infinitely small at the argument value \(x\), then
\[\mu\mu\int\limits_{b}^{c} G(t)\cos\mu\,(t-a)\,\lambda(t)\,dt,\]
if \(\lambda\) denotes a function as above (Art.~9), must ultimately become infinitely small as%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0272}{XII}{256}\WHead{L}{256}{XII. On the Representability of a Function}}%
\Folio{R-0272}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0272}{256}}%
\(\mu\) increases. The value of this integral is made up of the two components
\[\mu\mu\int\limits_{b}^{c}\frac{F(x+t)}{2}\cos\mu\,(t-a)\,\lambda(t)\,dt\ \text{ and }\ \mu\mu\int\limits_{b}^{c}\frac{F(x-t)}{2}\cos\mu\,(t-a)\,\lambda(t)\,dt,\]
if these expressions have a value. It is therefore the behavior of the function \(F\) at two places symmetrically situated on either side of \(x\) that makes the integral become infinitely small. But notice that there must be places where each component on its own does not become infinitely small; otherwise the terms of the series would ultimately become infinitely small for every value of the argument. So the contributions of the places that lie symmetrically on either side of \(x\) must cancel one another, so that their sum for an infinite \(\mu\) becomes infinitely small. It follows that the series \(\varOmega\) can converge only for values of the quantity \(x\) about which the places where
\[\mu\mu\int\limits_{b}^{c}F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx\]
does not become infinitely small for an infinite \(\mu\) lie symmetrically. Plainly, then, it is only when the number of these places is infinitely large that a trigonometric series with coefficients that do not tend to zero can converge for infinitely many values of the argument.

Conversely,
\[A_n=-\,nn\,\frac{2}{\pi}\int\limits_{0}^{\pi}\Bigl(G(t)-A_0\,\frac{tt}{2}\Bigr)\cos nt\,dt,\]
so it ultimately becomes infinitely small as \(n\) increases if
\[\mu\mu\int\limits_{b}^{c}G(t)\cos\mu\,(t-a)\,\lambda(t)\,dt\]
always becomes infinitely small as \(\mu\) becomes infinite.

II. If the terms of the series \(\varOmega\) ultimately become infinitely small at the argument value \(x\), whether the series converges or not depends only on the behavior of the function \(G(t)\) for an infinitely small \(t\), and in fact the difference between
\[A_0+A_1+\cdots+A_n\]
and the integral%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0273}{XII}{257}\WHead{R}{257}{by a Trigonometric Series.}\WSig{\textsc{Riemann}'s collected mathematical works.}{17}}%
\Folio{R-0273}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0273}{257}}%
\[\frac{1}{\pi}\int\limits_{0}^{b}G(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}\,t}{\sin\dfrac{t}{2}}}{dt^{2}}\,\varrho(t)\,dt\]
ultimately becomes infinitely small as \(n\) increases, if \(b\) is an arbitrarily small constant between \(0\) and \(\pi\), and \(\varrho(t)\) denotes a function such that \(\varrho(t)\) and \(\varrho'(t)\) are always continuous and are zero for \(t=b\), \(\varrho''(t)\) does not have infinitely many maxima and minima, and for \(t=0\), \(\varrho(t)=1\), \(\varrho'(t)=0\), \(\varrho''(t)=0\), while \(\varrho'''(t)\) and \(\varrho''''(t)\) are finite and continuous.

\begin{center}\RDest{hist-7144}12.\end{center}

The conditions for the representability of a function by a trigonometric series can, to be sure, be reduced a little further, and our investigations can thus be carried a little further without special assumptions about the nature of the function. For example, in the theorem just established the condition that \(\varrho''(0)=0\) can be dropped if in the integral
\[\frac{1}{\pi}\int\limits_{0}^{b}G(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}\,t}{\sin\dfrac{t}{2}}}{dt^{2}}\,\varrho(t)\,dt\]
we replace \(G(t)\) by \(G(t)-G(0)\). But this gains us nothing substantial.

Turning, then, to particular cases, we will first take a function that does not have infinitely many maxima and minima, and try to complete the investigation of it as far as there is still room to do so after \textls{Dirichlet's} work.

It was remarked above that such a function can be integrated wherever it does not become infinite, and it is obvious that it can become infinite for only finitely many values of the argument. And \textls{Dirichlet's} proof that, in the integral expression for the \(n\)th term of the series and for the sum of its first \(n\) terms, the contribution from all intervals except those where the function becomes infinite and those infinitely close to the argument value of the series ultimately becomes infinitely small as \(n\) increases, and that%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0274}{XII}{258}\WHead{L}{258}{XII. On the Representability of a Function}}%
\Folio{R-0274}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0274}{258}}%
\[\int\limits_{x}^{x+b} f(t)\,\frac{\sin\dfrac{2n+1}{2}\,(x-t)}{\sin\dfrac{x-t}{2}}\,dt,\]
if \(0<b<\pi\) and \(f(t)\) does not become infinite between the limits of the integral, converges, for an infinite \(n\), to \(\pi f(x+0)\), does in fact leave nothing to be desired once we drop the unnecessary assumption that the function is continuous. So all that remains to be investigated is in what cases, in these integral expressions, the contribution from the places where the function becomes infinite ultimately becomes infinitely small as \(n\) increases. This investigation has not yet been completed; \textls{Dirichlet} merely showed in passing that this occurs under the assumption that the function to be represented admits of integration, an assumption that is not necessary.

We saw above that if the terms of the series \(\varOmega\) ultimately become infinitely small for every value of \(x\), then the function \(F(x)\), whose second derivative is \(f(x)\), must be finite and continuous, and
\[\frac{F(x+\alpha)-2\,F(x)+F(x-\alpha)}{\alpha}\]
always becomes infinitely small with \(\alpha\). Now if \(F'(x+t)-F'(x-t)\) does not have infinitely many maxima and minima, then as \(t\) goes to zero it must converge to a fixed limit \(L\) or become infinitely large. Obviously
\[\frac{1}{\alpha}\int\limits_{0}^{\alpha}(F'(x+t)-F'(x-t))\,dt=\frac{F(x+\alpha)-2\,F(x)+F(x-\alpha)}{\alpha}\]
must then also converge to \(L\) or to \(\infty\), and so it can become infinitely small only if \(F'(x+t)-F'(x-t)\) converges to zero. Therefore, even if \(f(x)\) becomes infinitely large at \(x=a\), it must always be possible to integrate \(f(a+t)+f(a-t)\) down to \(t=0\). This is enough for
\[\biggl(\int\limits_{b}^{a-\varepsilon}+\int\limits_{a+\varepsilon}^{c}\biggr)dx\,(f(x)\cos n\,(x-a))\]
to converge as \(\varepsilon\) decreases and to become infinitely small as \(n\) increases. Further, because the function \(F(x)\) is finite and continuous, \(F'(x)\) must admit of integration as far as \(x=a\), and \((x-a)\,F'(x)\) must become infinitely small with \((x-a)\) if this function does not have infinitely many maxima and minima. It follows that
\[\frac{d\,(x-a)\,F'(x)}{dx}=(x-a)\,f(x)+F'(x)\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0275}{XII}{259}\WHead{R}{259}{by a Trigonometric Series.}\WSig{}{17*}}%
\Folio{R-0275}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0275}{259}}%
\noindent and hence also \((x-a)\,f(x)\) can be integrated as far as \(x=a\). So \(\int f(x)\sin n\,(x-a)\,dx\) can be integrated as far as \(x=a\) as well, and to make the coefficients of the series ultimately become infinitely small all we obviously still need is for
\[ \int\limits_{b}^{c} f(x)\sin n\,(x-a)\,dx,\ \text{ where }\ b<a<c, \]
ultimately to become infinitely small as \(n\) increases. If we set
\[ f(x)\,(x-a)=\varphi(x), \]
then, if this function does not have infinitely many maxima and minima, for an infinite \(n\) we have
\[ \int\limits_{b}^{c} f(x)\sin n\,(x-a)\,dx=\int\limits_{b}^{c}\frac{\varphi(x)}{x-a}\sin n\,(x-a)\,dx=\pi\,\frac{\varphi(a+0)+\varphi(a-0)}{2}, \]
as \textls{Dirichlet} has shown. It follows that
\[ \varphi(a+t)+\varphi(a-t)=f(a+t)\,t-f(a-t)\,t \]
must become infinitely small with \(t\); and since
\[ f(a+t)+f(a-t) \]
can be integrated down to \(t=0\) and consequently
\[ f(a+t)\,t+f(a-t)\,t \]
also becomes infinitely small with \(t\), both \(f(a+t)\,t\) and \(f(a-t)\,t\) must ultimately become infinitely small as \(t\) decreases. Setting aside functions with infinitely many maxima and minima, then, a necessary and sufficient condition for the representability of the function \(f(x)\) by a trigonometric series with coefficients tending to zero is that whenever it becomes infinite at \(x=a\), \(f(a+t)\,t\) and \(f(a-t)\,t\) become infinitely small with \(t\) and \(f(a+t)+f(a-t)\) can be integrated down to \(t=0\).

A function \(f(x)\) that does not have infinitely many maxima and minima can be represented by a trigonometric series whose coefficients do not ultimately become infinitely small only at finitely many values of the argument, since it is only at finitely many places that
\[ \mu\mu\int\limits_{b}^{c} F(x)\cos\mu\,(x-a)\,\lambda(x)\,dx \]
fails to become infinitely small for an infinite \(\mu\); there is no need to dwell on this any longer.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0276}{XII}{260}\WHead{L}{260}{XII. On the Representability of a Function}}%
\Folio{R-0276}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0276}{260}}%
\begin{center}\RDest{hist-7197}13.\end{center}

As for functions with infinitely many maxima and minima, it is perhaps not superfluous to point out that a function \(f(x)\) with infinitely many maxima and minima can admit of integration throughout without being representable by the \textls{Fourier} series. \WMark{(\textsuperscript{7})} This happens, for example, if between 0 and \(2\pi\) the function \(f(x)\) is equal to
\[ \frac{d\left(x^{\nu}\cos\frac{1}{x}\right)}{dx},\ \text{ and }\ 0<\nu<\tfrac{1}{2}. \]
For as \(n\) increases, the contribution to the integral \(\int\limits_{0}^{2\pi} f(x)\cos n\,(x-a)\,dx\) from the place where \(x\) is nearly \(=\sqrt{\frac{1}{n}}\) ultimately becomes infinitely large, generally speaking, so that the ratio of this integral to
\[ \tfrac{1}{2}\sin\left(2\sqrt{n}-n\,a+\frac{\pi}{4}\right)\sqrt{\pi}\,n^{\frac{1-2\nu}{4}} \]
converges to 1, as we will find by the method about to be described. To generalize the example and so bring out the nature of the matter more clearly, set
\[ \int f(x)\,dx=\varphi(x)\cos\psi(x) \]
and assume that as \(x\) becomes infinitely small, \(\varphi(x)\) becomes infinitely small and \(\psi(x)\) infinitely large, but that otherwise these functions, together with their derivatives, are continuous and do not have infinitely many maxima and minima. Then
\[ f(x)=\varphi'(x)\cos\psi(x)-\varphi(x)\,\psi'(x)\sin\psi(x), \]
and
\[ \int f(x)\cos n\,(x-a)\,dx \]
is the sum of the four integrals
\begin{gather*}
\tfrac{1}{2}\int\varphi'(x)\cos\bigl(\psi(x)\pm n(x-a)\bigr)\,dx,\\
-\tfrac{1}{2}\int\varphi(x)\,\psi'(x)\sin\bigl(\psi(x)\pm n(x-a)\bigr)\,dx.
\end{gather*}
Now, taking \(\psi(x)\) to be positive, consider the term
\[ -\tfrac{1}{2}\int\varphi(x)\,\psi'(x)\sin\bigl(\psi(x)+n\,(x-a)\bigr)\,dx \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0277}{XII}{261}\WHead{R}{261}{by a Trigonometric Series.}}%
\Folio{R-0277}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0277}{261}}%
\noindent and investigate the place in this integral where the changes of sign of the sine follow one another most slowly. If we set
\[ \psi(x)+n\,(x-a)=y, \]
this happens where \(\frac{dy}{dx}=0\), and hence, on setting
\[ \psi'(\alpha)+n=0, \]
at \(x=\alpha\). So let us investigate the behavior of the integral
\[ -\tfrac{1}{2}\int\limits_{\alpha-\varepsilon}^{\alpha+\varepsilon}\varphi(x)\,\psi'(x)\sin y\,dx \]
when \(\varepsilon\) becomes infinitely small for an infinite \(n\), and to do so introduce \(y\) as the variable. If we set
\[ \psi(\alpha)+n\,(\alpha-a)=\beta, \]
then for a sufficiently small \(\varepsilon\) we have
\[ y=\beta+\psi''(\alpha)\,\frac{(x-\alpha)^2}{2}+\Wcdots{3}, \]
with \(\psi''(\alpha)\) positive, since \(\psi(x)\) becomes positively infinite for an infinitely small \(x\). Further, we have
\[ \frac{dy}{dx}=\psi''(\alpha)\,(x-\alpha)=\pm\sqrt{2\psi''(\alpha)\,(y-\beta)}, \]
according as \(x-\alpha\gtrless 0\), and
\begin{gather*}
-\tfrac{1}{2}\int\limits_{\alpha-\varepsilon}^{\alpha+\varepsilon}\varphi(x)\,\psi'(x)\sin y\,dx\\
=\tfrac{1}{2}\Biggl(\int\limits_{\beta+\psi''(\alpha)\frac{\varepsilon\varepsilon}{2}}^{\beta}-\int\limits_{\beta}^{\beta+\psi''(\alpha)\frac{\varepsilon\varepsilon}{2}}\Biggr)\left(\sin y\,\frac{dy}{\sqrt{y-\beta}}\right)\frac{\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\,\psi''(\alpha)}}\\
=-\int\limits_{0}^{\psi''(\alpha)\frac{\varepsilon\varepsilon}{2}}\sin(y+\beta)\,\frac{dy}{\sqrt{y}}\,\frac{\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\,\psi''(\alpha)}}\Sic{44}.
\end{gather*}
If, then, as \(n\) increases we let the quantity \(\varepsilon\) decrease in such a way that \(\psi''(\alpha)\varepsilon\varepsilon\) becomes infinitely large, then, provided
\[ \int\limits_{0}^{\infty}\sin(y+\beta)\,\frac{dy}{\sqrt{y}}, \]
which as we know equals \(\sin\left(\beta+\frac{\pi}{4}\right)\sqrt{\pi}\), is not zero, we have, apart from quantities of lower order,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0278}{XII}{262}\WHead{L}{262}{XII. On the Representability of a Function}}%
\Folio{R-0278}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0278}{262}}%
\[ -\tfrac{1}{2}\int\limits_{\alpha-\varepsilon}^{\alpha+\varepsilon}\varphi(x)\psi'(x)\sin(\psi(x)+n(x-a))dx=-\sin\left(\beta+\frac{\pi}{4}\right)\frac{\sqrt{\pi}\,\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\,\psi''(\alpha)}}. \]
Thus, if this quantity does not become infinitely small, the ratio of
\[ \int\limits_{0}^{2\pi} f(x)\cos n(x-a)\,dx \]
to it will converge to 1 as \(n\) increases indefinitely, since the other components of the integral become infinitely small.

If we assume that for infinitely small \(x\), \(\varphi(x)\) and \(\psi'(x)\) are of the same order as powers of \(x\), namely \(\varphi(x)\) as \(x^{\nu}\) and \(\psi'(x)\) as \(x^{-\mu-1}\), so that \(\nu>0\) and \(\mu\geqq 0\) must hold, then for an infinite \(n\),
\[ \frac{\varphi(\alpha)\,\psi'(\alpha)}{\sqrt{2\psi''(\alpha)}} \]
will be of the same order as \(\alpha^{\nu-\frac{\mu}{2}}\) and will therefore not become infinitely small if \(\mu\geqq 2\nu\). More generally, however, if \(x\psi'(x)\), or, what amounts to the same thing, \(\frac{\psi(x)}{\log x}\), becomes infinitely large for an infinitely small \(x\), then it will always be possible to choose \(\varphi(x)\) so that for infinitely small \(x\), \(\varphi(x)\) becomes infinitely small but
\[ \varphi(x)\,\frac{\psi'(x)}{\sqrt{2\,\psi''(x)}}=\frac{\varphi(x)}{\sqrt{-2\,\frac{d}{dx}\,\frac{1}{\psi'(x)}}}=\frac{\varphi(x)}{\sqrt{-2\lim\frac{1}{x\,\psi'(x)}}} \]
becomes infinitely large. Consequently \(\int\limits_{x} f(x)\,dx\) can be extended as far as \(x=0\), while
\[ \int\limits_{0}^{2\pi} f(x)\cos n\,(x-a)\,dx \]
does not become infinitely small for an infinite \(n\). As we see, as \(x\) decreases indefinitely, the increments of the integral \(\int\limits_{x} f(x)\,dx\), though their ratio to the changes in \(x\) grows very rapidly, cancel one another because the function \(f(x)\) changes sign so rapidly; but adding the factor \(\cos n\,(x-a)\) makes these increments add up.

But just as, from what we have just seen, \textls{Fourier's} series for a function may fail to converge and even its terms may ultimately become infinitely large in spite of the possibility of integrating the function throughout,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0279}{XII}{263}\WHead{R}{263}{by a Trigonometric Series.}}%
\Folio{R-0279}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0279}{263}}%
—so too, in spite of the impossibility of integrating \(f(x)\) anywhere, there may be, between any two values however close, infinitely many values of \(x\) for which the series \(\varOmega\) converges.

We have an example, with \((nx)\) taken in the sense used above (Art. 6.), in the function given by the series
\[
\sum_{1,\,\infty}\frac{(nx)}{n}.
\]
It exists for every rational value of \(x\) and can be represented by the trigonometric series
\[
\sum_{1,\,\infty}\frac{{}^{n}\Sigma^{\theta}-(-1)^{\theta}}{n\pi}\sin 2nx\pi,\quad\WMark{(\textsuperscript{8})},
\]
where \(\theta\) is to run over all the divisors of \(n\); but it is not confined within finite bounds in any interval of values, however small, and therefore nowhere admits of integration.

We get another example if in the series
\[
\sum_{0,\,\infty}c_n\cos nnx,\qquad\sum_{1,\,\infty}c_n\sin nnx
\]
we take \(c_0\), \(c_1\), \(c_2\), \Wdots{3} to be positive quantities that always decrease and ultimately become infinitely small, while \(\Wsum\limits_{1,\,n}^{s}c_s\) grows to infinity with \(n\). For if the ratio of \(x\) to \(2\pi\) is rational and in lowest terms is a fraction with denominator \(m\), these series will obviously converge or grow to infinity according as
\[
\sum_{0,\,m-1}\cos nnx,\qquad\sum_{0,\,m-1}\sin nnx
\]
are zero or not. But according to a well-known theorem of cyclotomy\WMark{*)}\PrintNote{R-0279-1}{263}{\WMark{*)}\, Disquis. ar. p. 636 art. 356. (\textls{Gauss} Werke vol. I. p. 442.)}, both cases occur for infinitely many values of \(x\) between any two limits, however close.

The series \(\varOmega\) can converge just as widely even when the value of the series
\[
C'+A_0x-\sum\frac{1}{nn}\frac{dA_n}{dx},
\]
formed by integrating each term of \(\varOmega\), cannot be integrated over any interval of values, however small.

If, for example, the expression%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0280}{XII}{264}\WHead{L}{264}{XII. On the Representability of a Function etc.}}%
\Folio{R-0280}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0280}{264}}%
\[
\sum_{1,\,\infty}\frac{1}{n^{3}}(1-q^{n})\log\left(\frac{-\log(1-q^{n})}{q^{n}}\right),
\]
where the logarithms are to be taken so that they vanish for \(q=0\), is expanded in ascending powers of \(q\) and \(q=e^{xi}\) is then substituted in the expansion, the imaginary part forms a trigonometric series which, when differentiated twice with respect to \(x\), converges infinitely often in every interval of values, while its first derivative becomes infinite infinitely often.

To the same extent, that is, infinitely often between any two values of the argument however close, the trigonometric series can converge even if its coefficients do not ultimately become infinitely small. A simple example of such a series is the infinite series \(\Wsum\limits_{1,\,\infty}\sin(n!\,x\pi)\), where, as usual, \(n!\)
\[
=1\pdot 2\pdot 3\Wdots{3}n.
\]
It converges not only for every rational value of \(x\), since it then becomes a finite series, but also for infinitely many irrational values, the simplest of which are \(\sin 1\), \(\cos 1\), \(\frac{2}{e}\) and their multiples, odd multiples of \(e\), \(\dfrac{e-\dfrac{1}{e}}{4}\), and so on. \WMark{(\textsuperscript{9})}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0281}{XII}{265}\WHead{N}{}{Contents.}}%
\Folio{R-0281}{Works\enspace / \enspace XII}{rie-contents}{\PrintNumber{R-0281}{265}}%
\noindent\begin{tabular}{@{}p{4.6em}@{}p{\dimexpr\linewidth-4.6em\relax}@{}}
\multicolumn{2}{@{}r@{}}{\scriptsize Page}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1em\hangafter=1\relax \RJump{hist-6290}{History of the question of the representability of a function by a trigonometric series.}}\\
\RJump{hist-6293}{\hspace*{1.4em}§~1.} & \RJump{hist-6293}{From \textls{Euler} to \textls{Fourier}.}\\
 & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6293}{Origin of the question in the dispute about the scope of d'\textls{Alembert}'s and \textls{Bernoulli}'s solutions of the problem of vibrating strings, 1753. Views of \textls{Euler}, d'\textls{Alembert}, \textls{Lagrange} }\RDots\makebox[2.2em][r]{\RNum{hist-6293}{227}}\\
\RJump{hist-6400}{\hspace*{1.4em}§~2.} & \RJump{hist-6400}{From \textls{Fourier} to \textls{Dirichlet}.}\\
 & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6400}{\textls{Fourier}'s correct view, contested by \textls{Lagrange}. 1807. \textls{Cauchy}. 1826 }\RDots\makebox[2.2em][r]{\RNum{hist-6400}{232}}\\
\RJump{hist-6457}{\hspace*{1.4em}§~3.} & \RJump{hist-6457}{Since \textls{Dirichlet}.}\\
 & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6457}{The question settled by \textls{Dirichlet} for the functions that occur in nature. 1829. \textls{Dirksen}. \textls{Bessel}. 1839. }\RDots\makebox[2.2em][r]{\RNum{hist-6457}{235}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1em\hangafter=1\relax \RJump{hist-6542}{On the concept of a definite integral and the extent of its validity.}}\\
\RJump{hist-6545}{\hspace*{1.4em}§~4.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6545}{Definition of a definite integral }\RDots\makebox[2.2em][r]{\RNum{hist-6545}{239}}\\
\RJump{hist-6576}{\hspace*{1.4em}§~5.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6576}{Conditions for the possibility of a definite integral }\RDots\makebox[2.2em][r]{\RNum{hist-6576}{240}}\\
\RJump{hist-6610}{\hspace*{1.4em}§~6.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6610}{Special cases }\RDots\makebox[2.2em][r]{\RNum{hist-6610}{241}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1em\hangafter=1\relax \RJump{hist-6681}{Investigation of the representability of a function by a trigonometric series without special assumptions concerning the nature of the function.}}\\
\RJump{hist-6684}{\hspace*{1.4em}§~7.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6684}{Plan of the investigation }\RDots\makebox[2.2em][r]{\RNum{hist-6684}{244}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1.9em\hangafter=1\relax \RJump{hist-6713}{\makebox[1.9em][l]{\hspace*{.3em}I.}On the representability of a function by a trigonometric series whose coefficients ultimately become infinitely small.}}\\
\RJump{hist-6713}{\hspace*{1.4em}§~8.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6713}{Proofs of some theorems important for this investigation }\RDots\makebox[2.2em][r]{\RNum{hist-6713}{245}}\\
\RJump{hist-6958}{\hspace*{1.4em}§~9.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-6958}{Conditions for the representability of a function by a trigonometric series whose coefficients tend to zero }\hfill\makebox[2.2em][r]{\RNum{hist-6958}{251}}\\
\RJump{hist-7057}{\hspace*{1.4em}§~10.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7057}{The coefficients of \textls{Fourier}'s series ultimately become infinitely small if the function to be represented remains finite throughout and can be integrated }\RDots\makebox[2.2em][r]{\RNum{hist-7057}{253}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\hangindent=1.9em\hangafter=1\relax \RJump{hist-7101}{\makebox[1.9em][l]{II.}On the representability of a function by a trigonometric series whose coefficients do not tend to zero.}}\\
\RJump{hist-7101}{\hspace*{1.4em}§~11.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7101}{Reduction of this case to the previous one }\RDots\makebox[2.2em][r]{\RNum{hist-7101}{255}}\\
\multicolumn{2}{@{}p{\linewidth}@{}}{\rightskip=2.2em\relax \RJump{hist-7144}{Special cases considered.}}\\
\RJump{hist-7144}{\hspace*{1.4em}§~12.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7144}{Functions that do not have infinitely many maxima and minima }\hfill\makebox[2.2em][r]{\RNum{hist-7144}{257}}\\
\RJump{hist-7197}{\hspace*{1.4em}§~13.} & \rightskip=2.2em\parfillskip=-2.2em\relax \RJump{hist-7197}{Functions that have infinitely many maxima and minima }\RDots\makebox[2.2em][r]{\RNum{hist-7197}{260}}\\
\end{tabular}

\WRule[.14\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0282,level=1]{Notes to XII}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0282}{XII-Notes}{266}\WHead{N}{}{}}%
\Folio{R-0282}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0282}{266}}%
\begin{center}\large\textls{Notes.}\end{center}

(1) (On page 237, note.) Suppose that the function \(f(x)\) does not increase in the interval \(\Delta\) between \(x\) and \(x_1 > x\), and let \(g\) be the least upper bound of the values that \(f(x+\xi)\) takes for \(0<\xi<\Delta\), that is, a value that none of the values of the function exceeds but that they approach as closely as we please. Then \(g - f(x+\xi)\) can never decrease as \(\xi\) increases, and yet it must become arbitrarily small; that is, \(\mathop{\mathrm{Lim}}\limits_{\xi=0}\,(g - f(x+\xi)) = 0\), \(g = f(x+0)\). The theorem that a system of real numbers \(\mathfrak{S}\), whose members \(s\), whether finite or infinite in number, do not exceed a finite numerical value, has a least upper bound was probably first stated precisely and proved by Weierstrass (cf. O. Biermann, Theorie der analytischen Functionen § 16. Leipzig, Teubner, 1884). The proof is very simple if we start from Dedekind's conception of irrational numbers (Stetigkeit und irrationale Zahlen, Braunschweig, Vieweg, 1872). Indeed, if we divide the real number line into two parts \(A\) and \(B\) so that every number \(a\) in \(A\) is exceeded by numbers of the system \(\mathfrak{S}\) and no number \(b\) in \(B\) is exceeded by them, then there is a number separating these two parts \(A\) and \(B\), a number \(g\) that clearly has the characteristic\Sic{45} properties of the least upper bound of \(\mathfrak{S}\).

(2) (On page 241.) There is a fragmentary handwritten remark on this point by Riemann, which we will try to reconstruct as follows, since it is needed to complete the proof that the vanishing of \(\Delta\) with \(d\) is also a sufficient condition for the convergence of \(S\). It might seem that, even if for two different partitions the intervals \(\delta'\), \(\delta''\) are smaller than \(d\) and consequently the difference between the greatest and least values (least upper and greatest lower bounds) of the sum \(S\), denoted for the two partitions by \(S'\), \(S''\), is smaller than a given quantity \(\varepsilon\), the sums \(S'\), \(S''\) themselves could still differ by a finite amount. To see that this is impossible, form a third partition \(\delta\), with corresponding sum \(S\), by carrying out \(\delta'\) and \(\delta''\) at the same time. Now each element \(\delta'\) consists of a whole number of elements \(\delta\), so, for any value of \(S\), the sum of the terms of \(S\) corresponding to these elements \(\delta\) lies between the greatest and least values of the term of \(S'\) corresponding to the element \(\delta'\). Hence the whole sum \(S\) lies between the greatest and least values of \(S'\), and likewise between the greatest and least values of \(S''\). Thus \(S\), \(S'\), \(S''\) cannot differ from one another by more than \(\varepsilon\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0283}{XII-Notes}{267}\WHead{R}{267}{Notes.}}%
\Folio{R-0283}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0283}{267}}%
(3) (On page 243.) Here is a proof that every finite function \(f(x)\) that does not increase between the limits \(a\) and \(b\) can be integrated, and hence so can every function that does not have infinitely many maxima and minima.

Let
\[
\begin{gathered}
a = x_1 < x_2 < x_3 \Wcdots{3} < x_n = b,\\
\delta_1 = x_2 - x_1,\ \ \delta_2 = x_3 - x_2,\ \Wcdots{3}\ \delta_{n-1} = x_n - x_{n-1},\\
D_1 = f(x_1) - f(x_2),\ \ D_2 = f(x_2) - f(x_3),\ \Wcdots{3}\ D_{n-1} = f\bigl(x_{n-1}\bigr) - f\bigl(x_n\bigr),\\
D_1 + D_2 + \Wcdots{3} + D_{n-1} = f(a) - f(b).
\end{gathered}
\]
Since by assumption \(f(x)\) does not increase, the quantities \(D_1, D_2, \Wcdots{3}\ D_{n-1}\) are the greatest oscillations in the intervals \(\delta_1, \delta_2 \Wdots{3}, \delta_{n-1}\) and are all positive, or at least none of them is negative. If \(m\) is the number of intervals in which \(D > \sigma\), then \(m\sigma < f(a) - f(b)\), or
\[
m < \frac{f(a) - f(b)}{\sigma}.
\]
So if all the intervals \(\delta\) are smaller than \(d\), the total length of the intervals in which the greatest oscillation is greater than \(\sigma\) is \(\displaystyle < \frac{f(a) - f(b)}{\sigma}\, d\), and so, as we were to show, it becomes infinitely small with \(d\).

(4) (On page 251.) The quantities \(B_{\mu\pm n}\) used here have the form
\begin{align*}
B_{\mu+n} &= \tfrac{1}{2}\cos(\mu+n)(x-a)\bigl(a_n\sin na + b_n\cos na\bigr)\\
&\quad + \tfrac{1}{2}\sin(\mu+n)(x-a)\bigl(a_n\cos na - b_n\sin na\bigr),\\
B_{\mu-n} &= \tfrac{1}{2}\cos(\mu-n)(x-a)\bigl(a_n\sin na + b_n\cos na\bigr)\\
&\quad - \tfrac{1}{2}\sin(\mu-n)(x-a)\bigl(a_n\cos na - b_n\sin na\bigr).
\end{align*}
To complete the proof we still have to show that
\[
\mu\mu\int\limits_b^c \left(C + C'x + A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a)\,\lambda\,(x)\,dx
\]
also has limiting value 0. Perhaps the simplest way is to set
\[
\begin{gathered}
\left(C + C'x + A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a) = -\,\frac{1}{\mu\mu}\,\frac{d^2B}{dx^2},\\
B = \left(C - \frac{3A_0}{\mu\mu} + C'x + A_0\,\frac{xx}{2}\right)\cos\mu\,(x-a) - 2\left(C' + A_0x\right)\frac{\sin\mu\,(x-a)}{\mu}\Sic{46}
\end{gathered}
\]
and integrate twice by parts. That integrals such as
\[
\int\limits_b^c \cos\mu\,(x-a)\,\lambda''\,(x)\,dx, \qquad \int\limits_b^c \sin\mu\,(x-a)\,\lambda''\,(x)\,dx
\]
vanish as \(\mu\) increases indefinitely can be proved either by Dirichlet's method or, more simply, by du Bois-Reymond's mean value theorem: if \(\varphi\,(x)\) is a function that does not increase or does not decrease between the limits \(b\) and \(c\), then for some value \(\xi\) lying between \(b\) and \(c\),
\[
\int\limits_b^c f(x)\,\varphi\,(x)\,dx = \varphi\,(b)\int\limits_b^\xi f(x)\,dx + \varphi\,(c)\int\limits_\xi^c f(x)\,dx.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0284}{XII-Notes}{268}\WHead{L}{268}{Notes.}}%
\Folio{R-0284}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0284}{268}}%
(5) (On page 252.) The theorems stated under II need some explanation:

Since the function \(f(x)\) is assumed to be periodic with period \(2\pi\),
\[
F(x+2\pi) - F(x) = \varphi\,(x)
\]
must have the property that
\[
\frac{\varphi\,(x+\alpha+\beta) - \varphi\,(x+\alpha-\beta) - \varphi\,(x-\alpha+\beta) + \varphi\,(x-\alpha-\beta)}{4\alpha\beta}
\]
approaches the limit 0 as \(\alpha\) and \(\beta\) tend to zero under the assumption made in the text. Hence \(\varphi\,(x)\) is a linear function of \(x\), and the constants \(C'\), \(A_0\) can therefore be chosen so that
\[
\varPhi\,(x) = F(x) - C'x - A_0\,\frac{xx}{2}
\]
is a function of \(x\) with period \(2\pi\).

Now the further assumption about the function \(F(x)\) is that for arbitrary limits \(b\), \(c\),
\[
\mu\mu\int\limits_b^c F(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx
\]
approaches the limit 0 as \(\mu\) increases indefinitely, if \(\lambda\,(x)\) satisfies the conditions given in the text. It follows that under the same conditions
\[
\mu\mu\int\limits_b^c \varPhi\,(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx
\]
approaches the limit 0.

Now let \(b < -\pi\), \(c > \pi\), and take, as we may, \(\lambda\,(x)\) on the interval from \(-\pi\) to \(+\pi\) to be \(= 1\). Then the following also has limit 0:
\[
\begin{gathered}
\mu\mu\int\limits_b^{-\pi} \varPhi\,(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx + \mu\mu\int\limits_\pi^c \varPhi\,(x)\cos\mu\,(x-a)\,\lambda\,(x)\,dx\\
+\,\mu\mu\int\limits_{-\pi}^{+\pi} \varPhi\,(x)\cos\mu\,(x-a)\,dx.
\end{gathered}
\]
Now when \(\mu\) is an integer \(n\), we can use the periodicity of \(\varPhi\,(x)\) to write this sum as
\[
nn\int\limits_{b+2\pi}^c \varPhi\,(x)\cos n\,(x-a)\,\lambda_1\,(x)\,dx + nn\int\limits_{-\pi}^{+\pi} \varPhi\,(x)\cos n\,(x-a)\,dx,
\]
if on the interval from \(b+2\pi\) to \(\pi\) we have \(\lambda_1\,(x) = \lambda\,(x-2\pi)\) and on the interval from \(\pi\) to \(c\) we have \(\lambda_1\,(x) = \lambda\,(x)\), so that \(\lambda_1\,(x)\) satisfies the assumptions on the function \(\lambda\,(x)\) between the limits \(b+2\pi\) and \(c\). The first term of the sum above thus has limiting value 0 on its own, and consequently the limiting value of
\[
\mu\mu\int\limits_{-\pi}^{+\pi} \varPhi\,(x)\cos\mu\,(x-a)\,dx
\]
is also zero.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0285}{XII-Notes}{269}\WHead{R}{269}{Notes.}}%
\Folio{R-0285}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0285}{269}}%
(6) (On page 253.) It seems necessary to add here the condition that the function \(\lambda(x)\) repeat with period \(2\pi\) (a condition compatible with the assumption made later). Indeed, the integral in question would not approach the limit 0 if, for example, we set \(F(t)-C't-A_0\,\dfrac{tt}{2}=\text{const.}\) and \(\lambda(t)=(x-t)^3\). Assuming that \(\lambda(x)\) is periodic, on the other hand, we can easily show that the integral vanishes by carrying out the differentiation
\[
\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2},
\]
applying Theorem 3 of Art. 8, and proceeding much as in note (5).

Ascoli has raised several objections to notes (5) and (6), numbered (1) and (2) in the first edition of these collected works, in a paper on trigonometric series (Accademia dei Lincei 1880). They will nevertheless remain unchanged here; I would only add what follows.

The proof of the theorem that the function denoted in note (5) by \(\varphi(x)\) must be linear (for which I refer to a paper by G. Cantor in Crelle's Journal vol. 72, p. 141) does indeed assume that the function \(f(x)\) exists for every value of \(x\) (and is therefore finite as well). But it seems to me that items I and II of Art. 9 are fully intelligible only if this existence is assumed, even if, as Ascoli would have us do, we add to the conditions on the function \(F(x)\) the requirement that adding an expression \(-C'x-A_0\,\dfrac{xx}{2}\) turn it into a periodic function. If we drop the assumption that \(f(x)\) exists everywhere, there can be infinitely\Sic{47} many different functions \(F(x)\) that do not differ from one another merely by linear expressions. Art. 9, III, does, however, still make sense if we do not assume that \(f(x)\) exists everywhere but instead define \(F(x)\), as in Art. 8, by the series \(C-\dfrac{A_1}{1}-\dfrac{A_2}{4}-\dfrac{A_3}{9}\Wcdots{3}\).

As for note (6), it must be granted that, since the function \(\lambda(t)\) occurs in the formulas of the text only in the interval from \(-\pi\) to \(+\pi\), it is enough to assume, not the periodicity of \(\lambda(t)\) and \(\lambda'(t)\), but only the formulas \(\lambda(\pi)=\lambda(-\pi)\), \(\lambda'(\pi)=\lambda'(-\pi)\): thus not periodicity as such, but the possibility of a continuous periodic extension. However, since the function \(F(t)-C't-\dfrac{A_0}{2}\,t^2\) on page 251 is defined by the series \(C-\dfrac{A_1}{1}-\dfrac{A_2}{4}-\dfrac{A_3}{9}\Wcdots{3}\), and not, as Ascoli assumes, by \(-\dfrac{A_1}{1}-\dfrac{A_2}{4}-\dfrac{A_3}{9}\Wcdots{3}\), the assumption in the example that \(F(t)-C't\Sic{48}-\dfrac{A_0}{2}\,t^2\) is a nonzero constant is quite permissible.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0286}{XII-Notes}{270}\WHead{L}{270}{Notes.}}%
\Folio{R-0286}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0286}{270}}%
I must also explain a little more precisely the procedure I used, following the pattern of note (5), to prove that the integral
\[
\frac{1}{2\pi}\int\limits_{-\pi}^{+\pi}\Phi(t)\,\frac{dd\,\dfrac{\sin\dfrac{2n+1}{2}(x-t)}{\sin\dfrac{x-t}{2}}}{dt^2}\,\lambda(t)\,dt
\]
vanishes.

If we carry out the differentiation under the integral sign, we get an expression with several terms, one of which, on setting \(\dfrac{2n+1}{2}=\mu\) for brevity, is
\[
-\mu^2\int\limits_{-\pi}^{+\pi}\Phi(t)\,\frac{\lambda(t)}{\sin\dfrac{x-t}{2}}\,\sin\mu\,(x-t)\,dt\,,
\]
or, if we set \(\lambda(t)=\lambda_1(t)\,\sin\dfrac{x-t}{2}\) and \(x=a+\pi\),
\[
(-1)^{n+1}\Sic{49}\,\mu^2\int\limits_{-\pi}^{+\pi}\Phi(t)\,\lambda_1(t)\,\cos\mu\,(a-t)\,dt\,.
\]

Now choose \(b\), \(c\) so that the interval from \(b\) to \(c\) contains the interval from \(-\pi\) to \(+\pi\). On the first interval choose a function \(\lambda(t)\) so that between \(-\pi\) and \(+\pi\) we have \(\lambda(t)=\lambda_1(t)\), but at the limits \(\lambda(t)\) and \(\lambda'(t)\) vanish. Choose also a function \(\lambda_2(t)\) on the interval from \(b+2\pi\) to \(c\) so that between \(b+2\pi\) and \(\pi\) we have \(\lambda_2(t)=-\lambda(t-2\pi)\) and between \(\pi\) and \(c\) we have \(\lambda_2(t)=\lambda(t)\), which therefore assumes that \(\lambda_2(\pi)=-\lambda_1(-\pi)\), \(\lambda_2'(\pi)=-\Sic{50}\lambda_1'(-\pi)\). Then, as in note (5), we have
\begin{multline*}
\mu^2\int\limits_{-\pi}^{+\pi}\Phi(t)\,\lambda_1(t)\,\cos\mu\,(a-t)\,dt=\mu^2\int\limits_{b}^{c}\Phi(t)\,\lambda(t)\,\cos\mu\,(a-t)\,dt\\
-\mu^2\int\limits_{b+2\pi}^{c}\Phi(t)\,\lambda_2(t)\,\cos\mu\,(a-t)\,dt,
\end{multline*}
and the two terms on the right vanish as \(\mu\) increases indefinitely by Theorem 3, Art. 8. The remaining terms of the integral in question are treated in the same way.

(7) (On page 260.) I would point here to the papers of P. du Bois-Reymond, which carried the theory of trigonometric series considerably further after Riemann. Examples there show that there are even functions that are finite and continuous throughout, with infinitely many maxima and minima, that admit no representation by trigonometric series.

(8) (On page 263.) The symbol \(\Wsum^{\Theta}-(-1)^{\Theta}\) is to be understood as a sum of positive and negative units, so that each even divisor of \(n\) gives a negative term and each odd divisor a positive one. We can find%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0287}{XII-Notes}{271}\WHead{R}{271}{Notes.}}%
\Folio{R-0287}{Works\enspace / \enspace XII, notes}{rie-contents}{\PrintNumber{R-0287}{271}}%
this expansion (though by a procedure not entirely free from objections) by expressing the function \((x)\) by the familiar formula
\[
-\sum_{1,\infty}^{m}(-1)^m\,\frac{\sin 2m\,\pi x}{m\pi},
\]
substituting it in the sum \(\Wsum\dfrac{(nx)}{n}\), and interchanging the order of summation.

(9) (On page 264.) The value \(x=\tfrac{1}{4}\left(e-\dfrac{1}{e}\right)\) is not among the values of \(x\) for which the series \(\displaystyle\sum_{1,\infty}\sin(n!\,x\pi)\) converges, as \textls{Genocchi}\Sic{51} remarks in an essay on these examples (Intorno ad alcune serie, Torino 1875). But the series does not converge for \(x=\tfrac{1}{2}\left(e-\dfrac{1}{e}\right)\) either, contrary to what \textls{Genocchi}\Sic{52} states.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0288,level=1]{XIII. The hypotheses underlying geometry}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0288}{XIII}{272}\WHead{N}{}{}}%
\Folio{R-0288}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0288}{272}}%
\begin{center}
{\Large XIII.}

\medskip
{\large On the hypotheses which lie at the foundations of geometry.}

\medskip
{\small (From the thirteenth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.)\WMark{*)}\PrintNote{R-0288-1}{272}{\WMark{*)}\, The author read this paper on June 10, 1854, at the colloquium with the Faculty of Philosophy in Göttingen that was held for his habilitation. This explains the form of the presentation, in which the analytic investigations could only be hinted at. Some of them are worked out in his answer to the Paris prize question and in the notes to it.}}

\medskip
\RDest{hist-7526}\textbf{\textls{Plan of the investigation.}}
\end{center}

As we know, geometry takes both the concept of space and the first fundamental concepts for constructions in space as given. It gives only nominal definitions of them, while what really determines them appears in the form of axioms. How these assumptions are related is left in the dark; we do not see whether, and how far, their connection is necessary, nor, a priori, whether it is possible.

Nor was this obscurity cleared up between \textls{Euclid} and \textls{Legendre}, to name the most famous of the more recent writers on geometry, either by the mathematicians or by the philosophers who concerned themselves with it. The reason was probably that no work had been done at all on the general concept of multiply extended magnitudes, under which spatial magnitudes fall. I have therefore set myself the task, first of all, of constructing the concept of a multiply extended magnitude from general concepts of magnitude. It will turn out that a multiply extended magnitude admits of different metric relations, and that space therefore forms only a special case of a triply extended magnitude. But a necessary consequence is that the propositions of%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0289}{XIII}{273}\WHead{R}{273}{XIII. On the Hypotheses Which Underlie Geometry.}\WSig{\textsc{Riemann}'s collected mathematical works.}{18}}%
\Folio{R-0289}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0289}{273}}%
geometry cannot be derived from general concepts of magnitude, and that those properties by which space differs from other conceivable triply extended magnitudes can be learned only from experience. This gives rise to the task of looking for the simplest facts from which the metric relations of space can be determined—a task that by its nature is not entirely determinate; for several systems of simple facts can be given that suffice to determine the metric relations of space, and the most important for our present purpose is the one that \textls{Euclid} took as his basis. Like all facts, these facts are not necessary, but only empirically certain; they are hypotheses; so we can investigate their probability, which within the limits of observation is admittedly very high, and judge from it whether they may be extended beyond the limits of observation, toward the immeasurably large as well as toward the immeasurably small.

\begin{center}
\RDest{hist-7539}\textbf{I. Concept of an \(n\)-fold extended magnitude.}
\end{center}

In now attempting to solve the first of these problems, that of developing the concept of multiply extended magnitudes, I think I have all the more reason to ask for a lenient judgment, since I have had little practice in work of this philosophical kind, where the difficulties lie more in the concepts than in the construction, and since I could draw on no earlier work at all apart from a few very brief indications that Mr. \textls{Gauss}, Privy Court Councilor, gave on the subject in his second paper on biquadratic residues, in the Göttingische gelehrte Anzeigen, and in his anniversary paper, and a few of \textls{Herbart's} philosophical investigations.

\begin{center}
\RDest{hist-7545}1.
\end{center}

Concepts of magnitude are possible only where there is a general concept that admits of different modes of determination. These modes of determination form a continuous or a discrete manifold according as there is or is not a continuous transition from one to another; the individual modes of determination are called points of the manifold in the former case, elements in the latter. Concepts whose modes of determination form a discrete manifold are so common that, whatever things we are given, we can always find, at least%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0290}{XIII}{274}\WHead{L}{274}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0290}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0290}{274}}%
in the more developed languages, a concept under which they fall (so mathematicians could begin the theory of discrete magnitudes without hesitation by requiring that given things be treated as of the same kind). By contrast, occasions for forming concepts whose modes of determination form a continuous manifold are so rare in ordinary life that colors and the positions of objects of sense are probably the only simple concepts whose modes of determination form a multiply extended manifold. It is only in higher mathematics that there is more frequent occasion to create and develop these concepts.

Definite parts of a manifold, distinguished by a feature or a boundary, are called quanta. They are compared as to quantity by counting in the case of discrete magnitudes, by measurement in the case of continuous ones. Measuring consists in laying the magnitudes to be compared one upon the other; to measure, then, we need a means of carrying one magnitude from place to place as a standard for the other. If this is lacking, we can compare two magnitudes only if one is part of the other, and even then we can tell only which is greater or smaller, not by how much. The investigations that can be made of them in this case form a general part of the theory of magnitudes, independent of metric determinations, in which magnitudes are considered not as existing independently of position or as expressible in terms of a unit, but as domains in a manifold. Such investigations have become necessary for several parts of mathematics, especially for the treatment of many-valued analytic functions, and the lack of them is probably one of the main reasons why \textls{Abel's} famous theorem and what \textls{Lagrange}, \textls{Pfaff}, and \textls{Jacobi} achieved for the general theory of differential equations remained unfruitful for so long. For the present purpose it is enough to single out two points from this general part of the theory of extended magnitudes, where nothing more is assumed than is already contained in their concept. The first concerns how the concept of a multiply extended manifold is formed; the second concerns how determining position in a given manifold is reduced to determining quantities, and will bring out the essential feature of \(n\)-fold extension.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0291}{XIII}{275}\WHead{R}{275}{XIII. On the Hypotheses Which Underlie Geometry.}\WSig{}{18*}}%
\Folio{R-0291}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0291}{275}}%
\begin{center}
\RDest{hist-7564}2.
\end{center}

If, in a concept whose modes of determination form a continuous manifold, we pass in a definite way from one mode of determination to another, the modes of determination we pass through form a singly extended manifold. Its essential feature is that from a point in it we can proceed continuously in only two directions, forward or backward. Now imagine this manifold passing in turn into another, wholly distinct from it, again in a definite way, that is, so that each point passes into a definite point of the other. All the modes of determination reached in this way form a doubly extended manifold. Similarly, we get a triply extended manifold by imagining a doubly extended one passing in a definite way into a wholly distinct one, and it is easy to see how the construction can be continued. If, instead of regarding the concept as something that can be determined, we regard its object as something that can vary, the construction can be described as composing a variability of \(n+1\) dimensions out of a variability of \(n\) dimensions and a variability of one dimension.

\begin{center}
\RDest{hist-7570}3.
\end{center}

I will now show how, conversely, a variability whose domain is given can be decomposed into a variability of one dimension and a variability of fewer dimensions. For this purpose, imagine a variable piece of a manifold of one dimension—reckoned from a fixed starting point, so that its values can be compared with one another—which at each point of the given manifold has a definite value that varies continuously with the point; in other words, take a continuous function of position in the given manifold, one that is not constant along any part of it. Each system of points at which the function has a constant value then forms a continuous manifold of fewer dimensions than the given one. These manifolds pass continuously into one another as the function varies; we may therefore assume that the others arise from one of them, and that this can happen, generally speaking, in such a way that each point passes into a definite point of each of the others. The exceptional cases, which it is important to%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0292}{XIII}{276}\WHead{L}{276}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0292}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0292}{276}}%
investigate, can be left aside here. Thus determining position in the given manifold is reduced to determining a magnitude and determining position in a manifold of lower dimension. It is now easy to show that this manifold has \(n-1\) dimensions if the given manifold is \(n\)-fold extended. By repeating the procedure \(n\) times, then, we reduce the determination of position in an \(n\)-fold extended manifold to determining \(n\) magnitudes, and so reduce the determination of position in a given manifold, if this is possible, to a finite number of determinations of quantity. There are, however, manifolds in which determining position requires not a finite number but either an infinite sequence or a continuous manifold of determinations of magnitude. Such manifolds are formed, for example, by the possible determinations of a function for a given domain, the possible shapes of a spatial\Sic{53} figure, and so on.

\begin{center}
\RDest{hist-7582}\textbf{II. Metric relations of which a manifold of \(n\) dimensions is capable, on the assumption that lines possess a length independent of position, and hence that every line is measurable by every other.}
\end{center}

Now that we have constructed the concept of an \(n\)-fold extended manifold and found that its essential feature is that determining position in it can be reduced to determining \(n\) magnitudes, we come to the second of the problems set out above: to investigate the metric relations that such a manifold can admit and the conditions that suffice to determine them. These metric relations can be investigated only in terms of abstract concepts of magnitude, and can be represented as a whole only by formulas. Under certain assumptions, however, we can resolve them into relations that can each be represented geometrically, and so it becomes possible to express the results of the calculation geometrically. To get a firm footing, then, an abstract investigation in formulas cannot be avoided, but its results can be presented in geometric dress. The foundations for both are in the famous paper by Mr. \textls{Gauss}, Privy Court Councilor, on curved surfaces.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0293}{XIII}{277}\WHead{R}{277}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0293}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0293}{277}}%
\begin{center}
\RDest{hist-7593}1.
\end{center}

Metric determinations require magnitudes to be independent of position, and there is more than one way this can happen. The assumption that suggests itself first, and that I will pursue here, is probably that the length of lines is independent of their position, so that any line can be measured by any line. If determining position is reduced to determining magnitudes, so that the position of a point in the given \(n\)-fold extended manifold is expressed by \(n\) variable magnitudes \(x_1\), \(x_2\), \(x_3\), and so on up to \(x_n\), then to determine a line is to give the magnitudes \(x\) as functions of a single variable. The problem then is to find a mathematical expression for the length of lines, and for this the magnitudes \(x\) must be regarded as expressible in units. I will treat this problem only under certain restrictions, and will restrict myself first to lines in which the ratios among the magnitudes \(dx\)—the corresponding changes in the magnitudes \(x\)—vary continuously. We can then think of the lines as divided into elements within which the ratios among the magnitudes \(dx\) can be taken as constant, and the problem comes down to finding, for each point, a general expression for the line element \(ds\) issuing from it, which will therefore contain the magnitudes \(x\) and the magnitudes \(dx\). Secondly, I now assume that, apart from magnitudes of the second order, the length of the line element remains unchanged when all its points undergo the same infinitely small change of position. This also entails that if all the magnitudes \(dx\) increase in the same ratio, the line element changes in that ratio too. Under these assumptions the line element can be any homogeneous function of the first degree in the magnitudes \(dx\) that remains unchanged when all the magnitudes \(dx\) change sign and whose arbitrary constants are continuous functions of the magnitudes \(x\). To find the simplest cases, I first look for an expression for the \((n-1)\)-fold extended manifolds that lie everywhere at the same distance from the starting point of the line element, that is, for a continuous function of position that distinguishes them from one another. From the starting point it must either decrease in all directions or increase in all directions; I will assume that it increases in all directions and thus has a minimum at that point. If its first and second derivatives are finite, the differential%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0294}{XIII}{278}\WHead{L}{278}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0294}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0294}{278}}%
of the first order must then vanish, and that of the second order must never be negative; I assume that it always remains positive. This differential expression of the second order then remains constant when \(ds\) remains constant, and, when the magnitudes \(dx\), and hence \(ds\), all change by the same factor, it grows by the square of that factor. It is therefore \(=\mathrm{const.}\,ds^2\), and consequently \(ds=\) the square root of an everywhere positive homogeneous polynomial of the second degree in the magnitudes \(dx\), whose coefficients are continuous functions of the magnitudes \(x\). For space, if we express the positions of the points in rectangular coordinates, \(ds=\sqrt{\Wsum(dx)^2}\); space therefore falls within this simplest case. The next simplest case would probably encompass the manifolds in which the line element can be expressed as the fourth root of a differential expression of the fourth degree. Investigating this more general kind would not call for essentially different principles, but it would take rather a long time and shed comparatively little new light on the theory of space, especially since the results cannot be expressed geometrically. I therefore restrict myself to the manifolds in which the line element is expressed by the square root of a differential expression of the second degree. Such an expression can be transformed into another like it by replacing the \(n\) independent variables with functions of \(n\) new independent variables. We cannot, however, transform just any expression into any other in this way; for the expression contains \(n\frac{n+1}{2}\) coefficients, which are arbitrary functions of the independent variables, but by introducing new variables we can satisfy only \(n\) relations and thus set only \(n\) of the coefficients equal to given magnitudes. The remaining \(n\frac{n-1}{2}\) are then already entirely determined by the nature of the manifold to be represented, and so \(n\frac{n-1}{2}\) functions of position are required to determine its metric relations. The manifolds in which the line element can be brought to the form \(\sqrt{\Wsum dx^2}\), as in the plane and in space, therefore form only a special case of the manifolds to be investigated here. They would seem to deserve a name of their own, so I will call these manifolds flat when the square of the line element can be brought to a sum of squares of independent differentials. Now, to see what the essential differences are among all the manifolds%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0295}{XIII}{279}\WHead{R}{279}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0295}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0295}{279}}%
that can be represented in the assumed form, we must eliminate the differences due to the way they are represented, which we can do by choosing the variable magnitudes according to a definite principle.

\begin{center}
\RDest{hist-7611}2.
\end{center}

For this purpose, imagine constructing, from an arbitrary point, the system of shortest lines that issue from it. The position of an unspecified point can then be determined by the initial direction of the shortest line on which it lies and by its distance along that line from the starting point. It can therefore be expressed by the ratios of the magnitudes \(dx^0\), that is, of the magnitudes \(dx\) at the start of this shortest line, and by the length \(s\) of the line. Now replace \(dx^0\) with linear expressions \(d\alpha\) formed from them, chosen so that the initial value of the square of the line element equals the sum of the squares of these expressions. The independent variables are then the magnitude \(s\) and the ratios among the magnitudes \(d\alpha\). Finally replace \(d\alpha\) with magnitudes \(x_1, x_2, \Wdots{3}, x_n\) proportional to them, with the sum of their squares \(=s^2\). When these magnitudes are introduced, for infinitely small values of \(x\) we have the square of the line element \(=\Wsum dx^2\), while its term of the next order equals a homogeneous expression of the second degree in the \(n\frac{n-1}{2}\) magnitudes \((x_1\,dx_2-x_2\,dx_1)\), \((x_1\,dx_3-x_3\,dx_1)\), \(\Wdots{3}\), and is therefore an infinitely small magnitude of the fourth dimension. Thus we get a finite magnitude by dividing it by the square of the area of the infinitely small triangle at whose vertices the variables have the values \((0, 0, 0, \Wdots{3})\), \((x_1, x_2, x_3, \Wdots{3})\), \((dx_1, dx_2, dx_3, \Wdots{4})\). This magnitude retains the same value as long as the magnitudes \(x\) and \(dx\) are contained in the same binary linear forms, or as long as the two shortest lines from the values 0 to the values \(x\) and from the values 0 to the values \(dx\) remain in the same surface element, and so depends only on the position and direction of that element. It is obviously \(=0\) if the manifold represented is flat, that is, if the square of the line element can be reduced to \(\Wsum dx^2\), and so it can be taken as a measure of how far the manifold departs from flatness at that point in that surface direction. When multiplied by \(-\frac{3}{4}\), it equals the magnitude that Mr. \textls{Gauss}, Privy Court Councilor, called the measure of curvature of a surface. To determine the metric relations of an \(n\)-fold extended manifold representable in the assumed form, we found above that \(n\frac{n-1}{2}\) functions of position were needed.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0296}{XIII}{280}\WHead{L}{280}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0296}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0296}{280}}%
If, then, the measure of curvature at each point is given in \(n\frac{n-1}{2}\) surface directions, we can determine the metric relations of the manifold from these values, provided only that no relations hold identically among them, as indeed, generally speaking, none do. The metric relations of these manifolds, in which the line element is represented by the square root of a differential expression of the second degree, can thus be expressed in a way wholly independent of the choice of variable magnitudes. Much the same path can lead to this end for manifolds in which the line element is expressed in a less simple form, for example as the fourth root of a differential expression of the fourth degree. In that case, generally speaking, it would no longer be possible to bring the line element to the form of the square root of a sum of squares of differential expressions, and so in the expression for the square of the line element the departure from flatness would be an infinitely small magnitude of the second dimension, whereas for the manifolds considered earlier it was an infinitely small magnitude of the fourth dimension. This peculiarity of the latter manifolds might therefore be called flatness in the smallest parts. But for our present purpose, the most important peculiarity of these manifolds, and the reason they alone have been investigated here, is that the relations of doubly extended manifolds can be represented geometrically by surfaces, and those of multiply extended manifolds can be reduced to the relations of the surfaces they contain. This calls for a short discussion now.

\begin{center}
\RDest{hist-7623}3.
\end{center}

In thinking about surfaces, we always mix in, besides their intrinsic metric relations, for which only the length of paths on them matters, their position relative to points outside them. But we can abstract from these external relations by changing the surfaces in ways that leave the lengths of lines on them unchanged, that is, by imagining them bent arbitrarily—without stretching—and treating all surfaces that arise from one another in this way as of the same kind. Thus, for example, any cylindrical or conical surfaces count as equivalent to a plane, since they can be formed from it by bending alone, which leaves the intrinsic metric relations unchanged and all the propositions about them—all of plane geometry—still valid. By contrast, they count%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0297}{XIII}{281}\WHead{R}{281}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0297}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0297}{281}}%
as essentially different from the sphere, which cannot be turned into a plane without stretching. According to the preceding investigation, the intrinsic metric relations of a doubly extended magnitude are characterized at each point by the measure of curvature, if the line element can be expressed by the square root of a differential expression of the second degree, as it can for surfaces. For surfaces we can give this magnitude a visual meaning: it is the product of the two curvatures of the surface at the point, or, again, its product with the area of an infinitely small triangle formed by shortest lines equals half the excess of the sum of its angles over two right angles, measured in radians. The first definition would presuppose the proposition that the product of the two radii of curvature remains unchanged when a surface is merely bent; the second, that at the same place the excess of the sum of the angles of an infinitely small triangle over two right angles is proportional to its area. To give a tangible meaning to the measure of curvature of an \(n\)-fold extended manifold at a given point and in a given surface direction through it, we must start from the fact that a shortest line issuing from a point is completely determined once its initial direction is given. We therefore get a definite surface if we extend into shortest lines all the initial directions that issue from the given point and lie in the given surface element. This surface has a definite measure of curvature at the given point, which is at the same time the measure of curvature of the \(n\)-fold extended manifold at the given point and in the given surface direction.

\begin{center}
\RDest{hist-7635}4.
\end{center}

Now, before we apply this to space, a few considerations about flat manifolds in general are still needed, that is, about manifolds in which the square of the line element can be represented as a sum of squares of exact differentials.

In a flat \(n\)-fold extended manifold the measure of curvature is zero at every point in every direction. But according to the earlier investigation, to determine the metric relations it is enough to know that at every point, in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0298}{XIII}{282}\WHead{L}{282}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0298}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0298}{282}}%
\(n\frac{n-1}{2}\) surface directions whose measures of curvature are independent of one another, it is zero. Manifolds whose measure of curvature is everywhere \(=0\) can be regarded as a special case of those whose measure of curvature is constant throughout. Another way to express the common character of these manifolds of constant measure of curvature is to say that figures can be moved in them without stretching. For obviously the figures could not be shifted and rotated arbitrarily in them if the measure of curvature were not the same at every point in every direction. But on the other hand the measure of curvature completely determines the metric relations; around one point, then, the metric relations in all directions are exactly the same as around another, and so the same constructions can be carried out from it. Hence in manifolds with constant measure of curvature we can give figures any position whatever. The metric relations of these manifolds depend only on the value of the measure of curvature, and as for their analytic representation, we may note that, if we denote this value by \(\alpha\), the expression for the line element can be put in the form
\[
\frac{1}{1+\frac{\alpha}{4}\Wsum x^2}\sqrt{\Wsum dx^2}.
\]

\begin{center}
\RDest{hist-7653}5.
\end{center}

To illustrate this geometrically, we can consider \textls{surfaces} of constant measure of curvature. It is easy to see that surfaces whose measure of curvature is positive can always be wrapped onto a sphere whose radius equals one divided by the square root of the measure of curvature. But to survey the whole variety of these surfaces, give one of them the shape of a sphere and the others the shape of surfaces of revolution touching it at the equator. Surfaces with a greater measure of curvature than this sphere will then touch the sphere from within and take a shape like the outer part of the surface of a ring, the part facing away from the axis. They could be wrapped around zones of spheres of smaller radius, but would go around more than once. We get the surfaces with a smaller positive measure of curvature by cutting out of spherical surfaces of greater radius a piece bounded by two great semicircles and joining the cut edges. The surface with%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0299}{XIII}{283}\WHead{R}{283}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0299}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0299}{283}}%
measure of curvature zero will be a cylindrical surface standing on the equator; the surfaces with negative measure of curvature, on the other hand, will touch this cylinder from the outside and be shaped like the inner part of the surface of a ring, the part facing the axis. If we imagine these surfaces as places for pieces of surface to move in, as space is for bodies, then pieces of surface can move without stretching in all these surfaces. The surfaces whose measure of curvature is positive can always be shaped so that the pieces of surface can be moved arbitrarily without bending either, namely into spherical surfaces; those with negative measure of curvature cannot. Besides this independence of pieces of surface from position, the surface whose measure of curvature is zero also has an independence of direction from position that the other surfaces do not have.

\begin{center}
\RDest{hist-7665}\textbf{III. Application to space.}
\end{center}

\begin{center}
\RDest{hist-7669}1.
\end{center}

After these investigations into how the metric relations of an \(n\)-fold extended magnitude are determined, we can now give the conditions that are sufficient and necessary to determine the metric relations of space, if we assume that lines are independent of position and that the line element can be represented by the square root of a differential expression of the second degree, hence that there is flatness in the smallest parts.

First, we can express them as follows: at every point in three surface directions the measure of curvature \(=0\), and so the metric relations of space are determined if the sum of the angles of a triangle is everywhere equal to two right angles.

But if, secondly, like \textls{Euclid}, we assume not only that lines exist independently of position but that bodies do as well, it follows that the measure of curvature is constant throughout. The sum of the angles is then determined in every triangle once it is determined in one.

Finally, thirdly, instead of assuming that the length of lines is independent of position and direction, we might assume that both their length and their direction are independent of position. On this view, changes or differences of position are complex magnitudes expressible in three independent units.

\begin{center}
\RDest{hist-7681}2.
\end{center}

In the preceding considerations we first separated relations of extension, or of domain, from metric relations,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0300}{XIII}{284}\WHead{L}{284}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0300}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0300}{284}}%
and found that different metric relations are conceivable for the same relations of extension. We then looked for systems of simple metric determinations that completely determine the metric relations of space and from which all propositions about them follow necessarily. It remains to ask how, to what degree, and over what range experience warrants these assumptions. In this respect there is an essential difference between mere relations of extension and metric relations. With the former, where the possible cases form a discrete manifold, the statements of experience are never entirely certain, but are not imprecise; with the latter, where the possible cases form a continuous manifold, every determination from experience always remains imprecise, however great the probability that it is nearly right. This becomes important when we extend these empirical determinations beyond the limits of observation into the immeasurably large and the immeasurably small; for the latter determinations can obviously become more and more imprecise beyond the limits of observation, but the former cannot.

In extending spatial constructions into the immeasurably large, we must distinguish unboundedness from infinity: the former belongs to relations of extension, the latter to metric relations. That space is an unbounded triply extended manifold is an assumption used in every conception of the external world. It is by this assumption that at every moment we fill out the domain of actual perceptions and construct the possible positions of an object we are looking for, and in these uses it is continually confirmed. The unboundedness of space therefore has greater empirical certainty than any external experience. But its infinity by no means follows. Indeed, if we assume that bodies are independent of position and thus ascribe a constant measure of curvature to space, space would necessarily be finite if this measure of curvature had a positive value, however small. If we extended the initial directions lying in a surface element into shortest lines, we would get an unbounded surface with a constant positive measure of curvature, thus a surface that in a flat triply extended manifold would take the shape of a spherical surface, and that is therefore finite.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0301}{XIII}{285}\WHead{R}{285}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0301}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0301}{285}}%
\begin{center}\RDest{hist-7700}3.\end{center}

For the explanation of nature, questions about the immeasurably large are idle questions. With questions about the immeasurably small it is different. Our knowledge of the causal connection of phenomena depends essentially on the precision with which we follow them into the infinitely small. The advances of the last few centuries in our knowledge of nature on its mechanical side have depended almost entirely on the precision of construction made possible by the invention of the analysis of the infinite and by the simple fundamental concepts discovered by \textls{Archimedes}, \textls{Galileo}, and \textls{Newton}, which physics uses today. In \textls{those} natural sciences, however, in which the simple fundamental concepts needed for such constructions are still lacking, we follow the phenomena into the spatially small, as far as the microscope will let us, in order to recognize their causal connection. Questions about the metric relations of space in the immeasurably small, then, are not among the idle questions.

If we assume that bodies exist independently of position, the measure of curvature is constant everywhere, and it then follows from astronomical measurements that it cannot differ from zero. In any case its reciprocal would have to be an area in comparison with which the domain accessible to our telescopes would vanish. But if bodies are not independent of position in this way, we cannot infer metric relations in the infinitely small from metric relations on the large scale. In that case the measure of curvature at each point in three directions can take any value, provided only that the total curvature of every measurable part of space does not differ appreciably from zero. Still more complicated relations can arise if, contrary to our assumption, a line element cannot be represented by the square root of a differential expression of the second degree. But the empirical concepts on which spatial metric determinations rest, the concept of a rigid body and that of a ray of light, seem to lose their validity in the infinitely small. It is therefore quite conceivable that the metric relations of space in the infinitely small are not in accord with the assumptions of geometry, and we would indeed have to assume this as soon as it allowed us to explain the phenomena more simply.

The question of whether the assumptions of geometry hold in the infinitely small is connected with the question of the inner ground of the metric relations of space. To this question, which%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0302}{XIII}{286}\WHead{L}{286}{XIII. On the Hypotheses Which Underlie Geometry.}}%
\Folio{R-0302}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0302}{286}}%
can probably still be counted as part of the theory of space, the earlier remark applies: for a discrete manifold the principle of its metric relations is already contained in the concept of the manifold, but for a continuous manifold it must come from elsewhere. Thus either the reality underlying space must form a discrete manifold, or the ground of the metric relations must be sought outside it, in binding forces acting on it.

These questions can be settled only by starting from the conception of phenomena that has so far stood the test of experience, for which \textls{Newton} laid the foundation, and gradually recasting it under the pressure of facts it cannot explain. Investigations such as the one carried out here, which start from general concepts, can serve only to keep the narrowness of our concepts from obstructing that work and inherited prejudices from holding back progress in understanding how things are connected.

This leads us across into the domain of another science, the domain of physics, which the nature of today's occasion hardly allows us to enter.

\WRule

\begin{center}\large\textls{Outline}.\end{center}

\noindent\begin{tabular}{@{}b{.9\linewidth}@{\hspace{.02\linewidth}}r@{}}
 & {\scriptsize Page}\\
\RJump{hist-7526}{Plan of the investigation}\dotfill & \RNum{hist-7526}{272}\\
\hangindent=2em\RJump{hist-7539}{\makebox[2em][l]{I.}Concept of an \(n\)-fold extended magnitude\WMark{*)}}\dotfill & \RNum{hist-7539}{273}\\
\hangindent=3.2em\RJump{hist-7545}{\makebox[3.2em][l]{\hspace*{.6em}§~1.}Continuous and discrete manifolds. Definite parts of a manifold are called quanta. Division of the theory of continuous magnitudes into the theory} & \\
\hangindent=5.3em\RJump{hist-7545}{\makebox[5.3em][l]{\hspace*{4.1em}1)}of mere relations of domain, which does not assume that magnitudes are independent of position,} & \\
\hangindent=5.3em\RJump{hist-7545}{\makebox[5.3em][l]{\hspace*{4.1em}2)}of metric relations, which must assume that they are}\dotfill & \RNum{hist-7545}{273}\\
\hangindent=3.2em\RJump{hist-7564}{\makebox[3.2em][l]{\hspace*{.6em}§~2.}Generation of the concept of a simply, doubly, \Wdots{3}, \(n\)-fold extended manifold}\dotfill & \RNum{hist-7564}{275}\\
\hangindent=3.2em\RJump{hist-7570}{\makebox[3.2em][l]{\hspace*{.6em}§~3.}The determination of position in a given manifold reduced to determinations of quantity. The essential characteristic of an \(n\)-fold extended manifold}\dotfill & \RNum{hist-7570}{275}\\
\hangindent=2em\RJump{hist-7582}{\makebox[2em][l]{II.}Metric relations of which a manifold of \(n\) dimensions} & \\
\end{tabular}\PrintNote{R-0302-1}{286}{\WMark{*)}\, Art.~I. is at the same time the groundwork for contributions to analysis situs.}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0303}{XIII}{287}\WHead{R}{287}{Outline.}}%
\Folio{R-0303}{Works\enspace / \enspace XIII}{rie-contents}{\PrintNumber{R-0303}{287}}%
\noindent\begin{tabular}{@{}b{.9\linewidth}@{\hspace{.02\linewidth}}r@{}}
 & {\scriptsize Page}\\
\hangindent=2em\leavevmode\RJump{hist-7582}{\hspace*{2em}is capable\WMark{*)}, on the assumption that lines have a length independent of their position, so that every line can be measured by every other}\dotfill & \RNum{hist-7582}{276}\\
\hangindent=3.2em\RJump{hist-7593}{\makebox[3.2em][l]{\hspace*{.6em}§~1.}Expression for the line element. Manifolds are regarded as flat if the line element in them can be expressed as the root of a sum of squares of exact differentials}\dotfill & \RNum{hist-7593}{277}\\
\hangindent=3.2em\RJump{hist-7611}{\makebox[3.2em][l]{\hspace*{.6em}§~2.}Investigation of the \(n\)-fold extended manifolds in which the line element can be represented as the square root of a differential expression of the second degree. Measure of their deviation from flatness (measure of curvature) at a given point and in a given surface direction. To determine their metric relations it is (under certain restrictions) permissible and sufficient to give the measure of curvature arbitrarily at every point in \(n\,\dfrac{n-1}{2}\) surface directions}\dotfill & \RNum{hist-7611}{279}\\
\hangindent=3.2em\RJump{hist-7623}{\makebox[3.2em][l]{\hspace*{.6em}§~3.}Geometric explanation}\dotfill & \RNum{hist-7623}{280}\\
\hangindent=3.2em\RJump{hist-7635}{\makebox[3.2em][l]{\hspace*{.6em}§~4.}Flat manifolds (in which the measure of curvature is \(=0\) everywhere) can be regarded as a special case of the manifolds with constant measure of curvature. These can also be defined by the property that in them \(n\)-fold extended magnitudes are independent of position (they can be moved without being stretched)}\dotfill & \RNum{hist-7635}{281}\\
\hangindent=3.2em\RJump{hist-7653}{\makebox[3.2em][l]{\hspace*{.6em}§~5.}Surfaces with constant measure of curvature}\dotfill & \RNum{hist-7653}{282}\\
\hangindent=2em\RJump{hist-7665}{\makebox[2em][l]{III.}Application to space}\dotfill & \RNum{hist-7665}{283}\\
\hangindent=3.2em\RJump{hist-7669}{\makebox[3.2em][l]{\hspace*{.6em}§~1.}Systems of facts that are sufficient to determine the metric relations of space as geometry assumes them}\dotfill & \RNum{hist-7669}{283}\\
\hangindent=3.2em\RJump{hist-7681}{\makebox[3.2em][l]{\hspace*{.6em}§~2.}How far is it probable that these empirical determinations are valid beyond the limits of observation, in the immeasurably large?} & \RNum{hist-7681}{283}\\
\hangindent=3.2em\RJump{hist-7700}{\makebox[3.2em][l]{\hspace*{.6em}§~3.}How far in the infinitely small? Connection of this question with the explanation of nature\WMark{**)}}\dotfill & \RNum{hist-7700}{285}\\
\end{tabular}\PrintNote{R-0303-1}{287}{\WMark{*)}\, The investigation of the metric determinations that are possible in an \(n\)-fold extended manifold is very incomplete, but probably sufficient for the present purpose.}\PrintNote{R-0303-2}{287}{\WMark{**)}\, §~3 of Art.~III still has to be reworked and carried further.\newline\hspace*{1.5em}(Remarks by Riemann.)}
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0304,level=1]{XIV. A contribution to electrodynamics}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0304}{XIV}{288}\WHead{N}{}{}}%
\Folio{R-0304}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0304}{288}}%
\begin{center}
{\large XIV.}

{\large A contribution to electrodynamics.}

{\small (From Poggendorff's Annalen der Physik und Chemie, vol. CXXXI.)}
\end{center}

I take the liberty of communicating to the Royal Society a remark that brings the theory of electricity and magnetism into close connection with that of light and radiant heat. I have found that the electrodynamic effects of galvanic currents can be explained if we assume that the action of an electric mass on the others does not take place instantaneously, but propagates to them with a constant velocity (equal to the velocity of light within the limits of observational error). On this assumption the differential equation for the propagation of electric force becomes the same as that for the propagation of light and radiant heat.

Let \(S\) and \(S'\) be two conductors carrying constant galvanic currents and not moving relative to one another. Let \(\varepsilon\) be an electric mass particle in the conductor \(S\), located at time \(t\) at the point \((x, y, z)\), and let \(\varepsilon'\) be an electric mass particle in \(S'\), located at time \(t\) at the point \((x', y', z')\). As for the motion of the electric mass particles, which is in opposite directions for the positive and negative particles in each element of a conductor, I assume that at every instant they are distributed in such a way that the sums
\[
\Wsum\varepsilon f(x, y, z),\ \Wsum\varepsilon' f(x', y', z'),
\]
taken over all mass particles of the conductors, may be neglected in comparison with the same sums taken only over the positive electric mass particles or only over the negative electric mass particles, provided the function \(f\) and its derivatives are continuous.

This assumption can be met in a great variety of ways. Suppose, for example, that the conductors are crystalline in their smallest parts, so that the same relative distribution of the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0305}{XIV}{289}\WHead{R}{289}{XIV. A Contribution to Electrodynamics.}\WSig{\textsc{Riemann}'s collected mathematical works.}{19}}%
\Folio{R-0305}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0305}{289}}%
electricities recurs periodically at intervals infinitely small in comparison with the dimensions of the conductors. Then, if \(\beta\) denotes the length of such a period, those sums are infinitely small, of order \(c\beta^n\), if \(f\) and its derivatives through order \((n-1)\) are continuous, and infinitely small, of order \(e^{-\frac{c}{\beta}}\), if they are all continuous.

\begin{center}
\textbf{Empirical law of electrodynamic effects.}
\end{center}

If, at time \(t\), the specific current intensities at the point \((x, y, z)\) are \(u, v, w\) along the three axes in mechanical measure, and at the point \((x', y', z')\) are \(u', v', w'\), and if \(r\) denotes the distance between the two points and \(c\) the constant determined by \textls{Kohlrausch} and \textls{Weber}, then according to experiment the potential of the forces exerted by \(S\) on \(S'\) is
\[
-\frac{2}{cc}\int\!\int\frac{uu'+vv'+ww'}{r}\,dS\,dS',
\]
with the integral taken over all elements \(dS\) and \(dS'\) of the conductors \(S\) and \(S'\). If we replace the specific current intensities with the products of the velocities and the specific densities, and then replace the products of these densities and the volume elements with the masses contained in those elements, the expression becomes
\[
\Wsum\Wsum\frac{\varepsilon\varepsilon'}{cc}\,\frac{1}{r}\,\frac{dd'(r^2)}{dt\,dt},
\]
if the change in \(r^2\) during the time \(dt\) due to the motion of \(\varepsilon\) is denoted by \(d\) and that due to the motion of \(\varepsilon'\) by \(d'\).

By subtracting
\[
\frac{d\Wsum\Wsum\dfrac{\varepsilon\varepsilon'}{cc}\,\dfrac{1}{r}\,\dfrac{d'(r^2)}{dt}}{dt},
\]
which vanishes on summing over \(\varepsilon\), we can turn this expression into
\[
-\Wsum\Wsum\frac{\varepsilon\varepsilon'}{cc}\,\frac{d\left(\dfrac{1}{r}\right)}{dt}\,\frac{d'(r^2)}{dt},
\]
and by adding
\[
\frac{d'\Wsum\Wsum\dfrac{\varepsilon\varepsilon'}{cc}\,rr\,\dfrac{d\left(\dfrac{1}{r}\right)}{dt}}{dt},
\]
which becomes zero on summing over \(\varepsilon'\), turn that into%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0306}{XIV}{290}\WHead{L}{290}{XIV. A Contribution to Electrodynamics.}}%
\Folio{R-0306}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0306}{290}}%
\[
\Wsum\Wsum\varepsilon\varepsilon'\frac{rr}{cc}\,\frac{dd'\left(\dfrac{1}{r}\right)}{dt\,dt}.
\]

\begin{center}
\textbf{Derivation of this law from the new theory.}
\end{center}

On the assumption used until now for electrostatic action, the potential function \(U\) of arbitrarily distributed electric masses, with \(\varrho\) denoting their density at the point \((x, y, z)\), is determined by the condition
\[
\frac{\partial^2 U}{\partial x^2}+\frac{\partial^2 U}{\partial y^2}+\frac{\partial^2 U}{\partial z^2}-4\pi\varrho=0,
\]
and by the condition that \(U\) be continuous and have a constant value at an infinite distance from the acting masses. A particular integral of the equation
\[
\frac{\partial^2 U}{\partial x^2}+\frac{\partial^2 U}{\partial y^2}+\frac{\partial^2 U}{\partial z^2}=0,
\]
that remains continuous everywhere except at the point \((x', y', z')\) is
\[
\frac{f(t)}{r},
\]
and this function is the potential function produced by the point \((x', y', z')\) if at time \(t\) the mass \(-f(t)\) is situated there.

Instead I now assume that the potential function \(U\) is determined by the condition
\[
\frac{\partial^2 U}{\partial t^2}-\alpha\alpha\left(\frac{\partial^2 U}{\partial x^2}+\frac{\partial^2 U}{\partial y^2}+\frac{\partial^2 U}{\partial z^2}\right)+\alpha\alpha 4\pi\varrho=0,
\]
so that the potential function produced by the point \((x', y', z')\), when the mass \(-f(t)\) is there at time \(t\), becomes
\[
=\frac{f\left(t-\dfrac{r}{\alpha}\right)}{r}.
\]

If we denote the coordinates of the mass \(\varepsilon\) at time \(t\) by \(x_t, y_t, z_t\), and those of the mass \(\varepsilon'\) at time \(t'\) by \(x'_{t'}, y'_{t'}, z'_{t'}\), and set for brevity
\[
\bigl((x_t-x'_{t'})^2+(y_t-y'_{t'})^2+(z_t-z'_{t'})^2\bigr)^{-\frac{1}{2}}=\frac{1}{r(t, t')}=F(t, t'),
\]
then on this assumption the potential of \(\varepsilon\) acting on \(\varepsilon'\) at time \(t\) becomes
\[
=-\varepsilon\varepsilon' F\left(t-\frac{r}{\alpha}, t\right).
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0307}{XIV}{291}\WHead{R}{291}{XIV. A Contribution to Electrodynamics.}\WSig{}{19*}}%
\Folio{R-0307}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0307}{291}}%
The potential of the forces exerted by all the masses \(\varepsilon\) of conductor \(S\) on the masses \(\varepsilon'\) of conductor \(S'\) from time 0 to time \(t\) is therefore
\[
P = -\int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' F\left(\tau - \frac{r}{\alpha}, \tau\right)\Sic{54} d\tau,
\]
with the sums extending over all the masses in both conductors.

Since the motion in each element of a conductor is opposite for masses of opposite electricity, differentiating the function \(F(t, t')\) with respect to \(t\) makes it change sign with \(\varepsilon\), and differentiating with respect to \(t'\) makes it change sign with \(\varepsilon'\). With the assumed distribution of the electricities, if derivatives with respect to \(t\) are denoted by upper primes and those with respect to \(t'\) by lower primes, then \(\Wsum\Wsum\varepsilon\varepsilon' F_{n'}^{(n)}(\tau, \tau)\), taken over all electric masses, can fail to be infinitely small in comparison with the sum taken over the electric masses of a single kind only if \(n\) and \(n'\) are both odd.

Now assume that the electric masses travel only a very short distance during the time of propagation of the force from one conductor to the other, and consider the effect over a period compared with which the time of propagation is negligible. In the expression for \(P\) we can then first replace
\[
F\left(\tau - \frac{r}{\alpha}, \tau\right)
\]
by
\[
F\left(\tau - \frac{r}{\alpha}, \tau\right) - F(\tau, \tau) = -\int\limits_{0}^{\frac{r}{\alpha}} F'(\tau - \sigma, \tau)\, d\sigma,
\]
since \(\Wsum\Wsum\varepsilon\varepsilon' F(\tau, \tau)\) can be neglected. This gives
\[
P = \int\limits_{0}^{t} d\tau \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} F'(\tau - \sigma, \tau)\, d\sigma,
\]
or, if we reverse the order of integration and put \(\tau + \sigma\) in place of \(\tau\),
\[
P = \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} d\sigma \int\limits_{-\sigma}^{t-\sigma} d\tau F'(\tau, \tau + \sigma).
\]

If we change the limits of the inner integral to 0 and \(t\), then at the upper limit we add the expression%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0308}{XIV}{292}\WHead{L}{292}{XIV. A Contribution to Electrodynamics.}}%
\Folio{R-0308}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0308}{292}}%
\[
H(t) = \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} d\sigma \int\limits_{-\sigma}^{0} d\tau F'(t + \tau, t + \tau + \sigma),
\]
and at the lower limit we subtract the value of this expression at \(t = 0\). Thus we have
\[
P = \int\limits_{0}^{t} d\tau \Wsum\Wsum\varepsilon\varepsilon' \int\limits_{0}^{\frac{r}{\alpha}} d\sigma F'(\tau, \tau + \sigma) - H(t) + H(0).
\]

In this expression we can replace \(F'(\tau, \tau+\sigma)\) by \(F'(\tau, \tau+\sigma)-F'(\tau, \tau)\), since
\[
\Wsum\Wsum\varepsilon\varepsilon' \frac{r}{\alpha} F'(\tau, \tau)
\]
may be neglected. This gives, as the factor of \(\varepsilon\varepsilon'\), an expression that changes sign both with \(\varepsilon\) and with \(\varepsilon'\), so that the terms do not cancel in the summations and infinitely small fractions of the individual terms can be neglected. Thus, replacing
\[
F'(\tau, \tau + \sigma) - F'(\tau, \tau)\ \text{ by }\ \sigma\, \frac{d d'\left(\frac{1}{r}\right)}{d\tau\, d\tau}
\]
and integrating with respect to \(\sigma\), we get, apart from a negligible fraction,
\[
P = \int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' \frac{rr}{2\alpha\alpha} \frac{d d'\left(\frac{1}{r}\right)}{d\tau\, d\tau}\, d\tau - H(t) + H(0).
\]

It is easy to see that \(H(t)\) and \(H(0)\) may be neglected; for
\[
F'(t + \tau, t + \tau + \sigma) = \frac{d\left(\frac{1}{r}\right)}{dt} + \frac{d^{2}\left(\frac{1}{r}\right)}{dt^{2}}\tau + \frac{d d'\left(\frac{1}{r}\right)}{dt\, dt}(\tau + \sigma) + \Wcdots{3},
\]
and consequently
\[
H(t) = \Wsum\Wsum\varepsilon\varepsilon' \left(\frac{rr}{2\alpha\alpha} \frac{d\left(\frac{1}{r}\right)}{dt} - \frac{r^{3}}{6\alpha^{3}} \frac{d^{2}\left(\frac{1}{r}\right)}{dt^{2}} + \frac{r^{3}}{6\alpha^{3}} \frac{d d'\left(\frac{1}{r}\right)}{dt\, dt} + \Wcdots{3}\right).
\]
Of the terms in the factor of \(\varepsilon\varepsilon'\) here, however, only the first is of the same order as the factor in the first part of \(P\), and on account of the summation with respect to \(\varepsilon'\) it yields only a negligible fraction of the latter.

The value of \(P\) given by our theory agrees with the empirical value%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0309}{XIV}{293}\WHead{R}{293}{XIV. A Contribution to Electrodynamics.}}%
\Folio{R-0309}{Works\enspace / \enspace XIV}{rie-contents}{\PrintNumber{R-0309}{293}}%
\[
P = \int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' \frac{rr}{cc} \frac{d d'\left(\frac{1}{r}\right)}{d\tau\, d\tau}\, d\tau
\]
if we assume \(\alpha\alpha = \frac{1}{2}cc\).

According to the determination by \textls{Weber} and \textls{Kohlrausch},
\[
c = 439450\cdot 10^{6}\, \frac{\text{millimeters}}{\text{second}},
\]
which gives \(\alpha\) as 41949 geographical miles per second. For the velocity of light, on the other hand, \textls{Busch} found 41994 miles from \textls{Bradley's} observations of aberration, and \textls{Fizeau} found 41882 miles by direct measurement.

\WRule

\begingroup\small
\textls{Riemann} submitted this essay to the Royal Society of Sciences at Göttingen on February 10, 1858, as a remark added to the title of the manuscript by the Society's secretary at the time shows, but later withdrew it. After the essay was published following \textls{Riemann's} death, \textls{Clausius} criticized it (Poggendorff's Annalen, vol. CXXXV, p. 606); his principal objection is as follows:

Under the assumptions, the sum
\[
P = -\int\limits_{0}^{t} \Wsum\Wsum\varepsilon\varepsilon' F\left(\tau - \frac{r}{\alpha}, \tau\right) d\tau
\]
has a vanishingly small value. The operation by which a value that is not vanishingly small is later found for it must therefore contain an error, which \textls{Clausius} locates in an unjustified reversal of the order of integration.

The objection seems to me well founded, and I agree with \textls{Clausius} in thinking that \textls{Riemann} saw the same objection himself and for that reason withdrew the work before publication.

Although this would invalidate the most essential part of \textls{Riemann's} deduction, I have nevertheless decided to include the essay in the present collection, because I did not venture to decide whether it might not still contain the seeds of further fruitful ideas on this most interesting question. \hfill W.
\par\endgroup

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0310,level=1]{XV. Periods of a single-valued function}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0310}{XV}{294}\WHead{N}{}{}}%
\Folio{R-0310}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0310}{294}}%
\begin{center}
{\Large XV.}

\bigskip
{\large Proof of the theorem that a single-valued function of \(n\) variables with more than \(2n\) periods is impossible.}

\medskip
{\small (Extract from a letter from \textls{Riemann} to Mr. \textls{Weierstrass}.)}

{\small (From Borchardt's Journal für reine und angewandte Mathematik, vol. 71.)}
\end{center}

\Wdots{3} I probably did not express quite clearly in conversation the proof of the theorem you turned the discussion to the other day, that a single-valued function cannot be more than \(2n\)-fold periodic in \(n\) variables; I gave only the main ideas, too. So I will set it out for you again here.

Let \(f\) be a \(2n\)-fold periodic function of \(n\) variables \(x_1, x_2, \Wdots{3}, x_n\), and—I trust I may use my terms, which you know—let the modulus of periodicity of \(x_\nu\) for the \(\mu\)th period be \(a_\mu^\nu\). As we know, the quantities \(x\) can then be written in the form
\[ x_\nu = \sum_{\mu=1}^{\mu=2n} a_\mu^\nu \xi_\mu \ \text{ for }\ \nu = 1, 2, \Wdots{3}, n \]
\WMark{*)}\PrintNote{R-0310-1}{294}{\WMark{*)}\, This is not always the case, but only when the \(2n\) equations that determine the quantities \(\xi\) are independent of one another; the exceptions, however, are easy to deal with.}, with the quantities \(\xi\) real. If we now let the quantities \(\xi\) run through the values from 0 to 1, excluding one of these limiting values, the \(2n\)-fold extended domain of quantities that results has the property that every system of values of the \(n\) variables is congruent, with respect to the \(2n\) systems of moduli, to one and only one system of values in this domain of quantities. To be able to put it more briefly later, I will call this domain “the domain of quantities periodically repeated for these \(2n\) systems of moduli.”

If the function now has in addition a \((2n+1)\)st system of moduli that cannot be composed from the first \(2n\) systems of moduli, then%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0311}{XV}{295}\WHead{R}{295}{XV. Proof of the Theorem that a Single-Valued etc.}}%
\Folio{R-0311}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0311}{295}}%
we can reduce the systems of quantities congruent to a given system with respect to this system of moduli to systems lying in this domain and congruent to them with respect to the first \(2n\) systems of moduli. Clearly we can thus get arbitrarily many systems of quantities lying in this domain and congruent to one another with respect to the \(2n+1\) systems of moduli, unless two of the systems of quantities congruent with respect to the \((2n+1)\)st system of moduli are also congruent with respect to the first \(2n\) systems of moduli. In that case the \(2n+1\) systems of moduli would satisfy \(n\) equations of the form
\[ \sum_{\mu=1}^{\mu=2n+1} a_\mu^\nu m_\mu = 0, \]
in which the quantities \(m\) would be integers, and consequently, as I will show later, the \(2n+1\) systems of moduli could be composed from \(2n\) systems of moduli.

Now divide the interval from 0 to 1 for each of the quantities \(\xi\) into \(q\) equal parts. This divides the domain periodically repeated for the first \(2n\) systems of moduli into \(q^{2n}\) domains, in each of which the quantities \(\xi\) vary by only \(\frac{1}{q}\). Clearly, then, among more than \(q^{2n}\) systems of quantities that lie in that domain and are congruent to one another with respect to the \(2n+1\) systems of moduli, two must fall in the same subdomain, so that the values of the same quantity \(\xi\) in the two systems cannot differ by more than \(\frac{1}{q}\). The function therefore remains unchanged while none of the quantities \(\xi\) is changed by more than \(\frac{1}{q}\), and consequently, since \(q\) can be taken arbitrarily large, if it is continuous it is a function of fewer than \(n\) linear expressions in the quantities \(x\).

It remains to show that \(2n+1\) systems of moduli related by the \(n\) equations
\[ \sum_{\mu=1}^{\mu=2n+1} a_\mu^\nu m_\mu = 0 \]
can be formed from \(2n\) systems of moduli.

We can first easily prove that for a system of moduli
\[ \sum_{\mu=1}^{\mu=2n} a_\mu^\nu m_\mu = b_1^\nu, \]
in which the quantities \(m\) are integers with no common divisor, we can always find \(2n-1\) other systems of moduli \(b_2, b_3, \Wdots{3}, b_{2n}\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0312}{XV}{296}\WHead{L}{296}{XV. Proof of the Theorem that a Single-Valued etc.}}%
\Folio{R-0312}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0312}{296}}%
such that congruence with respect to the systems of moduli \(a\) is identical with congruence with respect to the systems of moduli \(b\). Let \(\theta_1\) be the greatest common divisor of \(m_1\) and \(m_2\), and let \(\alpha, \beta\) be two integers satisfying the equation
\[ \beta m_1 - \alpha m_2 = \theta_1. \]
If we then set
\[ a_1^\nu m_1 + a_2^\nu m_2 = c_1^\nu \theta_1 \]
and
\[ \alpha a_1^\nu + \beta a_2^\nu = b_{2n}^\nu, \]
we have
\[ a_1^\nu = \beta c_1^\nu - \tfrac{m_2}{\theta_1} b_{2n}^\nu, \quad a_2^\nu = -\alpha c_1^\nu + \tfrac{m_1}{\theta_1} b_{2n}^\nu . \]
So conversely the systems of moduli \(a_1\) and \(a_2\) can also be formed from the systems of moduli \(b_{2n}\) and \(c_1\), and consequently congruence with respect to the former amounts to the same thing as congruence with respect to the latter. We can therefore replace the systems of moduli \(a_1\) and \(a_2\) by the systems of moduli \(c_1\) and \(b_{2n}\). In the same way, if \(\theta_2\) is the greatest common divisor of \(\theta_1\) and \(m_3\Sic{55}\), we can now replace the systems of moduli \(c_1\) and \(a_3\) by the system of moduli
\[ \tfrac{1}{\theta_2}(\theta_1 c_1^\nu + m_3 a_3^\nu) = c_2^\nu \]
and by a system of moduli \(b_{2n-1}\). By continuing in this way we plainly get the theorem to be proved. The measure of the periodically repeated domain is the same for the new systems of moduli \(b\) as for the old ones.

With the help of this theorem, in the \(n\) equations
\[ \sum_{1}^{2n+1} a_\mu^\nu m_\mu = 0 \]
we can replace the first \(2n\) systems of moduli with \(2n\) new ones \(b_1, b_2, \Wdots{3}, b_{2n}\) so that the equations take the form
\[ p b_1^\nu - q a_{2n+1}^\nu = 0, \]
in which \(p\) and \(q\) are integers with no common divisor. Now if \(\gamma, \delta\) are two integers satisfying the equation
\[ p\delta + q\gamma = 1, \]
the two systems of moduli \(b_1\) and \(a_{2n+1}\) can obviously be replaced by the one system of moduli
\[ \gamma b_1^\nu + \delta a_{2n+1}^\nu = \frac{a_{2n+1}^\nu}{p} = \frac{b_1^\nu}{q}. \]
Thus all the systems of moduli that can be composed from the systems of moduli%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0313}{XV}{297}\WHead{R}{297}{XV. Proof of the Theorem that a Single-Valued etc.}}%
\Folio{R-0313}{Works\enspace / \enspace XV}{rie-contents}{\PrintNumber{R-0313}{297}}%
\(a_1, a_2, \Wdots{3}, a_{2n+1}\) can also be composed from the \(2n\) systems of moduli \(\frac{b_1}{q}, b_2, b_3, \Wdots{3}, b_{2n}\), and conversely. The measure of the periodically repeated domain for these \(2n\) systems of moduli is only \(\frac{1}{q}\) of the measure for the first \(2n\) systems of moduli \(a\). If besides these systems of moduli the function has another related to them by similar equations with integer coefficients, we can again find \(2n\) new systems of moduli from which all these systems of moduli can be composed, and the measure of the periodically repeated domain is again reduced to an aliquot part. If this domain becomes infinitely small, the function becomes a function of fewer than \(n\) linear expressions in the variables, namely of \(n-1\), \(n-2\), or \(n-m\), according as just one or two or \(m\) dimensions of this domain of quantities become infinitely small. But if this is not to happen, the operation must eventually stop, and we will then arrive at \(2n\) systems of moduli from which all the systems of moduli of the function can be composed.

\hspace*{1.5em}Göttingen, October 26, 1859.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0314,level=1]{XVI. Letter to Enrico Betti}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0314}{XVI}{298}\WHead{N}{}{}}%
\Folio{R-0314}{Works\enspace / \enspace XVI}{rie-contents}{\PrintNumber{R-0314}{298}}%
\begin{center}
{\Large XVI.}

\medskip
{\large Extract from a letter written in Italian on January 21, 1864, to Professor Enrico Betti.}

\medskip
{\small\textbf{(Annali di Matematica, Ser. 1, T. VII.)}}
\end{center}

\hspace*{2em}Dearest Friend

\Wdots{3} To find the attraction of any homogeneous right elliptical cylinder, I introduce rectangular coordinates \(x\), \(y\), \(z\) and consider the infinite cylinder bounded by the inequality
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}>0
\]
and filled with matter of constant density \(+1\) if \(z<0\), and of density \(-1\) if \(z>0\). Then if, as usual, we denote the potential at the point \(x\), \(y\), \(z\) by \(V\) and put
\[
\frac{\partial V}{\partial x}=X,\quad \frac{\partial V}{\partial y}=Y,\quad \frac{\partial V}{\partial z}=Z,
\]
for \(z=0\) we have \(V=0\), \(X=0\), \(Y=0\).

\(Z\) is equal to the potential of the ellipse
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}>0
\]
with density 2, and we find it by \textls{Dirichlet's} method if we write \(\sigma\) for the largest root of the equation
\[
1-\frac{x^2}{a^2+s}-\frac{y^2}{b^2+s}-\frac{z^2}{s}=F=0,
\]
and denote
\[
\sqrt{\Bigl(1+\frac{s}{a^2}\Bigr)\Bigl(1+\frac{s}{b^2}\Bigr)s}
\]
by \(D\):
\[
4\int\limits_{\sigma}^{\infty}\frac{\sqrt{F}\,ds}{D}.
\]
\(X\) and \(Y\) can be determined from the equations
\[
\frac{\partial X}{\partial z}=\frac{\partial Z}{\partial x},\quad \frac{\partial Y}{\partial z}=\frac{\partial Z}{\partial y}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0315}{XVI}{299}\WHead{R}{299}{XVI. Extract from a letter written in Italian etc.}}%
\Folio{R-0315}{Works\enspace / \enspace XVI}{rie-contents}{\PrintNumber{R-0315}{299}}%
\noindent and from the conditions
\[
X=0,\ \ Y=0
\]
for \(z=0\).

To find them, it is convenient to replace \(\displaystyle 4\int\limits_{\sigma}^{\infty}\) by \(\displaystyle 2\int\limits_{\infty}^{\infty}\), taken over the whole boundary of a part of the \(s\)-plane that contains the value \(\sigma\) without containing any other branch value or value of discontinuity of the integrand. If we denote the roots of \(F=0\) in descending order by \(\sigma\), \(\sigma'\), \(\sigma''\), the values in question are all real and come in the order
\[
\sigma, 0, \sigma', -b^2, \sigma'', -a^2,
\]
so that
\[
\sigma>0>\sigma'>-b^2>\sigma''>-a^2.
\]
Putting
\[
F=t-\frac{z^2}{s},
\]
we have
\[
Z=2\int\limits_{\infty}^{\infty}\frac{\sqrt{ts-z^2}}{D\sqrt{s}}\,ds,
\]

\[
\frac{\partial X}{\partial z}=\frac{\partial Z}{\partial x}=\int\limits_{\infty}^{\infty}\frac{s\dfrac{\partial t}{\partial x}(ts-z^2)^{-\frac{1}{2}}}{D\sqrt{s}}\,ds;
\]
but
\[
\int\limits_{0}^{z}(ts-z^2)^{-\frac{1}{2}}\,dz=\int\limits_{0}^{\frac{z}{\sqrt{ts}}}(1-\xi^2)^{-\frac{1}{2}}\,d\xi=\int\limits_{0}^{\frac{z}{\sqrt{ts}}}\Bigl(\frac{1}{\xi^2}-1\Bigr)^{-\frac{1}{2}}d\log\xi,
\]
and
\[
\frac{s\dfrac{\partial t}{\partial x}\,ds}{D\sqrt{s}}=-2abx(a^2+s)^{-\frac{3}{2}}(b^2+s)^{-\frac{1}{2}}ds=\frac{4abx}{b^2-a^2}\,d\sqrt{\frac{b^2+s}{a^2+s}}.
\]
Thus, integrating by parts, we find
\[
X=\frac{2abxz}{b^2-a^2}\int\limits_{\infty}^{\infty}\sqrt{\frac{b^2+s}{a^2+s}}\,(ts-z^2)^{-\frac{1}{2}}\,d\log ts.
\]
If we take the path of integration as in the expression for \(Z\), the value of the integral always satisfies the condition
\[
\frac{\partial X}{\partial z}=\frac{\partial Z}{\partial x},
\]
but it can differ by functions of \(x\) and \(y\), since the integrand is also discontinuous at \(t=0\). We must therefore specify the path of integration further.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0316}{XVI}{300}\WHead{L}{300}{XVI. Extract from a letters written in Italian etc.}}%
\Folio{R-0316}{Works\enspace / \enspace XVI}{rie-contents}{\PrintNumber{R-0316}{300}}%
In the expression for \(\dfrac{\partial X}{\partial z}=\dfrac{\partial Z}{\partial x}\), the integrand is continuous at \(s=0\); so the part of the \(s\)-plane around whose boundary the integral is taken must contain \(s=\sigma\) and may or may not contain \(s=0\), but must contain none of the other values noted above. In the expression for \(X\) this part must be chosen so that \(X\) is \(=0\) for \(z=0\); and for this to happen, since it must contain \(s=\sigma\), it must also contain the largest root of \(ts=0\) (which is the largest root of \(t=0\) if
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}<0,
\]
and is \(=0\) if
\[
1-\frac{x^2}{a^2}-\frac{y^2}{b^2}>0),
\]
but no other root of \(ts=0\). For at \(z=0\) the roots of \(F=0\) coincide with the roots of \(ts=0\), and if the path of integration passed between two values of discontinuity that coincide at \(z=0\), it would have to pass through this value at \(z=0\), so that the integral in the expression for \(X\) would become infinite and the value would remain finite despite the factor \(z\). -{}-

\begin{flushright}
Your aff\textsuperscript{te} friend \textls{Riemann}.\hspace*{2em}
\end{flushright}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0317,level=1]{XVII. The surface of least area with a given boundary}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0317}{XVII}{301}\WHead{N}{}{}}%
\Folio{R-0317}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0317}{301}}%
\begin{center}
{\Large XVII.}
\end{center}

\begin{center}
{\Large On the surface of least area with a given boundary. \WMark{*)}\PrintNote{R-0317-1}{301}{\WMark{*)}\, This paper is based on a manuscript of \textls{Riemann}'s that, by the author's own account, was written in 1860 and 1861. The manuscript is very condensed and contains only the formulas and no text. \textls{Riemann} entrusted it to me in April 1866 to work out. The result was the paper that I submitted to the Royal Society of Sciences in Göttingen on January 6, 1867, and that is printed in the 13th volume of the Society's Abhandlungen. It appears here in print for the second time, carefully revised.\hfill K. \textls{Hattendorff}.}}
\end{center}

\begin{center}
1.
\end{center}

In analytic geometry a surface can be represented by giving the rectangular coordinates \(x\), \(y\), \(z\) of a point moving on it as single-valued functions of two independently variable quantities \(p\) and \(q\). When \(p\) and \(q\) take definite constant values, only one point of the surface ever corresponds to this one combination. The independent variables \(p\) and \(q\) can be chosen in a great variety of ways. For a simply connected surface it is convenient to proceed as follows. Let the surface shrink along its whole boundary by a strip of surface whose width is everywhere infinitely small of the same order. Repeating this process keeps reducing the surface until it becomes a point. The boundary curves that appear in succession are closed lines, separate from one another. We can distinguish them by assigning to the quantity \(p\) a particular constant value on each curve, which increases or decreases by an infinitesimal according as we pass to the neighboring curve that encloses it or to the one it encloses. The function \(p\) then has a constant maximum value on the boundary of the surface and a minimum value at the one point in the interior to which the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0318}{XVII}{302}\WHead{L}{302}{XVII. On the Surface of Least Area}}%
\Folio{R-0318}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0318}{302}}%
gradually diminishing surface finally shrinks. We can think of the passage from one boundary of the diminishing surface to the next as made by letting each point on the curve \((p)\) pass into a definite infinitely near point on the curve \((p+dp)\). The paths of the individual points then form a second system of curves, radiating from the point where \(p\) takes its minimum value to the boundary of the surface. On each of these curves we assign \(q\) a particular constant value. It is smallest on an arbitrarily chosen starting curve, and grows continuously from there as we pass from one curve of the second system to another by following any curve \((p)\) in a definite direction. In passing from the last curve \((q)\) to the starting curve, \(q\) changes by a jump of a finite constant.

To treat a multiply connected surface in the same way, we can first cut it along cross-cuts to make it simply connected.

Any point of the surface can thus be viewed as the intersection of a definite curve of the system \((p)\) with a definite curve of the system \((q)\). The normal drawn at the point \((p, q)\) extends from the surface in two opposite directions, positive and negative. To distinguish them, we must specify how the direction of increase along the positive normal lies relative to the directions of increasing \(p\) and \(q\). Unless otherwise specified, when viewed from the positive \(x\)-axis, let the shortest rotation taking the positive \(y\)-axis into the positive \(z\)-axis be from right to left. And let the direction of increase along the positive normal stand in the same relation to the directions of increasing \(p\) and increasing \(q\) as the positive \(x\)-axis does to the positive \(y\)-axis and the positive \(z\)-axis. The side of the surface on which the positive normal lies is to be called the positive side of the surface.

\begin{center}
2.
\end{center}

Over the domain of the surface, let us take an integral whose element is the element \(dpdq\) multiplied by a functional determinant, that is,
\[ \int\!\!\int\Bigl(\frac{\partial f}{\partial p}\frac{\partial g}{\partial q}-\frac{\partial f}{\partial q}\frac{\partial g}{\partial p}\Bigr)dpdq, \]
for which we will write for short
\[ \textstyle\int\!\!\int(df\,dg). \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0319}{XVII}{303}\WHead{R}{303}{for a Given Boundary.}}%
\Folio{R-0319}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0319}{303}}%
If we imagine \(f\) and \(g\) introduced as independent variables, the integral becomes \(\int\!\!\int df\,dg\), and we can integrate with respect to \(f\) or \(g\). Actually substituting\Sic{56} \(f\) and \(g\) as independent variables, however, causes difficulties, or at least requires a lengthy distinction of cases, when the same combination of values of \(f\) and \(g\) occurs at several points of the surface or along a line. It is altogether impossible if \(f\) and \(g\) are complex.

To integrate with respect to \(f\) or \(g\), it is therefore convenient to use the procedure of \textls{Jacobi} (Crelle's Journal, vol. 27, p. 208), in which \(p\) and \(q\) are kept as independent variables. To integrate with respect to \(f\), we put the functional determinant in the form
\[ \frac{\partial\left(f\frac{\partial g}{\partial q}\right)}{\partial p}-\frac{\partial\left(f\frac{\partial g}{\partial p}\right)}{\partial q} \]
and first get
\[ \int\frac{\partial\left(f\frac{\partial g}{\partial p}\right)}{\partial q}dq=0, \]
since the integration is taken along a closed line. On the other hand,
\[ \int\frac{\partial\left(f\frac{\partial g}{\partial q}\right)}{\partial p}dp \]
is to be taken in the direction of increasing \(p\), that is, from the point of minimum in the interior along a curve \((q)\) to the boundary. This gives \(f\frac{\partial g}{\partial q}\), specifically the value of this expression at the boundary, since \(\frac{\partial g}{\partial q}=0\) at the lower limit of the integral. Hence
\[ \int\!\!\int(df\,dg)=\int f\frac{\partial g}{\partial q}dq=\int f\,dg, \]
and the single integral on the right is taken along the boundary in the direction of increasing \(q\). On the other hand, by the notation introduced, \((df\,dg)=-(dg\,df)\), and so
\[ \textstyle\int\!\!\int(df\,dg)=-\int\!\!\int(dg\,df)=-\int g\,df, \]
with the single integral on the right again taken along the boundary of the surface in the direction of increasing \(q\).%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0320}{XVII}{304}\WHead{L}{304}{XVII. On the Surface of Least Area}}%
\Folio{R-0320}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0320}{304}}%
\begin{center}
3.
\end{center}

The surface whose points are specified by the systems of curves \((p)\), \((q)\) is to be mapped onto a sphere of radius 1 in the following way. At the point \((p, q)\) on the surface, whose rectangular coordinates are \(x\), \(y\), \(z\), draw the positive normal and draw a parallel to it through the center of the sphere. The endpoint of this parallel on the surface of the sphere is the image of the point \((x, y, z)\). If the point \((x, y, z)\) traces a connected line on the continuously curved surface, the image of that line on the sphere will also be a connected line. In the same way, a piece of surface maps to a piece of surface, and the whole surface to a surface that covers the sphere or a part of it once or several times.

Choose as pole the point on the sphere that gives the direction of the positive \(x\)-axis, and draw the initial meridian through the point corresponding to the positive \(y\)-axis. The image of the point \((x, y, z)\) is then specified on the sphere by its polar distance \(r\) and the angle \(\varphi\) that its meridian makes with the initial meridian. We fix the sign of \(\varphi\) by requiring the point corresponding to the positive \(z\)-axis to have coordinates \(r=\frac{\pi}{2}\), \(\varphi=+\frac{\pi}{2}\).

\begin{center}
4.
\end{center}

This gives us the differential equation of the surface:
\[ \cos r\,dx+\sin r\cos\varphi\,dy+\sin r\sin\varphi\,dz=0. \tag*{(1)} \]

If \(y\) and \(z\) are the independent variables, the equations for \(r\) and \(\varphi\) are
\[ \begin{aligned}
\cos r&=\frac{1}{\pm\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}},\\
\sin r\cos\varphi&=\frac{\frac{\partial x}{\partial y}}{\mp\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}},\\
\sin r\sin\varphi&=\frac{\frac{\partial x}{\partial z}}{\mp\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}},
\end{aligned} \]
with either all the upper signs or all the lower signs taken together.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0321}{XVII}{305}\WHead{R}{305}{for a Given Boundary.}\WSig{\textsc{Riemann}'s collected mathematical works.}{20}}%
\Folio{R-0321}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0321}{305}}%
A parallelogram on the positive side of the surface, bounded by the curves \((p)\) and \((p+dp)\), \((q)\) and \((q+dq)\), projects onto the \(yz\)-plane as a surface element of area equal to the absolute value of \((dy\,dz)\). The sign of this functional determinant depends on whether the positive normal drawn at the point \((p, q)\) makes an acute or obtuse angle with the positive \(x\)-axis. For in the first case the projections of \(dp\) and \(dq\) in the \(yz\)-plane lie relative to one another as the positive \(y\)-axis does to the positive \(z\)-axis; in the second case, the other way around. Hence the functional determinant is positive in the first case, negative in the second. And the expression
\[ \frac{1}{\cos r}(dy\,dz) \]
is always positive. It gives the area of the infinitely small parallelogram on the surface. To find the area of the surface itself, then, we take the double integral
\[ S=\int\!\!\int\frac{1}{\cos r}(dy\,dz) \]
over the whole surface.

If this area is to be a minimum, we must set the first variation of the double integral \(=0\). We get
\[ \int\!\!\int\frac{\frac{\partial x}{\partial y}\frac{\partial\delta x}{\partial y}+\frac{\partial x}{\partial z}\frac{\partial\delta x}{\partial z}}{\pm\sqrt{1+\left(\frac{\partial x}{\partial y}\right)^2+\left(\frac{\partial x}{\partial z}\right)^2}}(dy\,dz)=0, \]
with the upper or the lower sign before the root according as \((dy\,dz)\) is positive or negative. The left-hand side can be written as
\[ \begin{aligned}
&\int\!\!\int\frac{\partial}{\partial y}(-\sin r\cos\varphi\,\delta x)(dy\,dz)\\
+{}&\int\!\!\int\frac{\partial}{\partial z}(-\sin r\sin\varphi\,\delta x)(dy\,dz)\\
-{}&\int\!\!\int\delta x\frac{\partial}{\partial y}(-\sin r\cos\varphi)(dy\,dz)\\
-{}&\int\!\!\int\delta x\frac{\partial}{\partial z}(-\sin r\sin\varphi)(dy\,dz).
\end{aligned} \]
The first two integrals reduce to single integrals to be taken along the boundary of the surface in the direction of increasing \(q\), namely
\[ \textstyle\int\delta x(-\sin r\cos\varphi\,dz+\sin r\sin\varphi\,dy). \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0322}{XVII}{306}\WHead{L}{306}{XVII. On the Surface of Least Area}}%
\Folio{R-0322}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0322}{306}}%
\noindent The value is $=0$, since $\delta x=0$ on the boundary. The condition for a minimum is therefore
\[
\int\int\delta x\left(\frac{\partial\,(\sin r\cos\varphi)}{\partial y}+\frac{\partial\,(\sin r\sin\varphi)}{\partial z}\right)(dy\,dz)=0.
\]
It is satisfied if the following is an exact differential:
\[
-\sin r\sin\varphi\,dy+\sin r\cos\varphi\,dz=d\mathfrak{x}.\tag*{(2)}
\]

\begin{center}5.\end{center}

The coordinates $r$ and $\varphi$ on the sphere can be replaced by a complex quantity $\eta=\mathrm{tg}\,\frac{r}{2}\,e^{\varphi i}$ whose geometric meaning is easy to see. Draw a tangent plane to the sphere at the pole, with its positive side facing away from the sphere, and draw a straight line from the opposite pole through the point $(r,\ \varphi)$. It meets the tangent plane at a point representing the complex quantity $2\eta$. The pole corresponds to $\eta=0$, the opposite pole to $\eta=\infty$. For the points giving the directions of the positive $y$-axis and the positive $z$-axis, we have $\eta=+1$ and $=+i$, respectively.

If we also introduce the complex quantities
\[
\eta'=\mathrm{tg}\,\tfrac{r}{2}\,e^{-\varphi i},\ s=y+zi,\ s'=y-zi,
\]
equations (1) and (2) become
\begin{align*}
&(1-\eta\eta')\,dx+\eta'\,ds+\eta\,ds'=0,\tag*{(1*)}\\
&(1+\eta\eta')\,d\mathfrak{x}\,i-\eta'\,ds+\eta\,ds'=0.\tag*{(2*)}
\end{align*}
These can be combined by addition and subtraction. In doing so, set
\[
x+\mathfrak{x}i=2X,\quad x-\mathfrak{x}i=2X',
\]
so that conversely $x=X+X'$. The problem then takes its analytic form in the two equations
\begin{align*}
&ds-\eta\,dX+\frac{1}{\eta'}\,dX'=0,\tag*{(3)}\\[1ex]
&ds'+\frac{1}{\eta}\,dX-\eta'\,dX'=0.\tag*{(4)}
\end{align*}

If we take $X$ and $X'$ as independent variables and write down the conditions for\Sic{57} $ds$ and $ds'$ to be exact differentials, we find
\[
\frac{\partial\eta}{\partial X'}=0,\ \frac{\partial\eta'}{\partial X}=0,
\]
that is, $\eta$ depends only on $X$ and $\eta'$ only on $X'$, and so conversely $X$ is a function only of $\eta$ and $X'$ a function only of $\eta'$.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0323}{XVII}{307}\WHead{R}{307}{for a Given Boundary.}\WSig{}{20*}}%
\Folio{R-0323}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0323}{307}}%
The problem is thus reduced to determining $\eta$ as a function of the complex variable $X$, or conversely $X$ as a function of the complex variable $\eta$, in such a way that the boundary conditions are met as well. Once we know $\eta$ as a function of $X$, we get $\eta'$ by replacing each complex number in the expression for $\eta$ by its conjugate. We then need only integrate equations (3) and (4) to get the expressions for $s$ and $s'$. Finally, by eliminating $\mathfrak{x}$ from them, we get an equation relating $x$, $y$, $z$, the equation of the minimal surface.

\begin{center}6.\end{center}

Once equations (3) and (4) have been integrated, it is also easy to give the area of the minimal surface itself, namely
\[
S=\int\int\frac{1}{\cos r}\,(dy\,dz)=\int\int\frac{1+\eta\eta'}{1-\eta\eta'}\,(dy\,dz).
\]
The functional determinant $(dy\,dz)$ can be rewritten as follows:
\begin{align*}
(dy\,dz)&=\left(\frac{\partial y}{\partial s}\frac{\partial z}{\partial s'}-\frac{\partial y}{\partial s'}\frac{\partial z}{\partial s}\right)(ds\,ds')\\
&=\frac{i}{2}\,(ds\,ds')\\
&=\frac{i}{2}\left(\eta\eta'-\frac{1}{\eta\eta'}\right)\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}\,(d\eta\,d\eta').
\end{align*}
This gives
\begin{align*}
2iS&=\int\int\left(2+\eta\eta'+\frac{1}{\eta\eta'}\right)\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}\,(d\eta\,d\eta')\\
&=\int\int\left(2\,\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}+\frac{\partial s}{\partial\eta}\frac{\partial s'}{\partial\eta'}+\frac{\partial s}{\partial\eta'}\frac{\partial s'}{\partial\eta}\right)(d\eta\,d\eta')\\
&=2\int\int\left(\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}+\frac{\partial y}{\partial\eta}\frac{\partial y}{\partial\eta'}+\frac{\partial z}{\partial\eta}\frac{\partial z}{\partial\eta'}\right)(d\eta\,d\eta').
\end{align*}

To rewrite this expression further, we can put together $y$ from $Y$ and $Y'$ and $z$ from $Z$ and $Z'$ in the same way as $x$ from $X$ and $X'$, so that the equations
\begin{align*}
X&=\int\frac{\partial x}{\partial\eta}\,d\eta,\ X'=\int\frac{\partial x}{\partial\eta'}\,d\eta',\\
Y&=\int\frac{\partial y}{\partial\eta}\,d\eta,\ Y'=\int\frac{\partial y}{\partial\eta'}\,d\eta',\\
Z&=\int\frac{\partial z}{\partial\eta}\,d\eta,\ Z'=\int\frac{\partial z}{\partial\eta'}\,d\eta'.\\
x&=X+X',\ \mathfrak{x}i=X-X',\\
y&=Y+Y',\ \mathfrak{y}i=Y-Y',\\
z&=Z+Z',\ \mathfrak{z}i=Z-Z'.\ \WMark{(\textsuperscript{1})}
\end{align*}
hold.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0324}{XVII}{308}\WHead{L}{308}{XVII. On the Surface of Least Area}}%
\Folio{R-0324}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0324}{308}}%
\noindent We then get, finally,
\begin{align*}
S&=-i{\textstyle\int\int}[(dX\,dX')+(dY\,dY')+(dZ\,dZ')]\tag*{(5)}\\
&=\tfrac{1}{2}{\textstyle\int\int}[(dx\,d\mathfrak{x})+(dy\,d\mathfrak{y})+(dz\,d\mathfrak{z})].
\end{align*}

\begin{center}7.\end{center}

The minimal surface and its images on the sphere and in the planes whose points represent the respective complex quantities $\eta$, $X$, $Y$, $Z$ are similar to one another in their smallest parts. We see this at once if we express the square of the line element on these surfaces. It is

\noindent\begin{tabular}{@{}l@{\hspace{5em}}l@{}} on the sphere & $\sin r^2\OldSquare{}\,d\log\eta\,d\log\eta'$,\\[1ex] in the plane of $\eta$ & $d\eta\,d\eta'$\\[1ex] in the plane of $X$ & $\dfrac{\partial x}{\partial\eta}\dfrac{\partial x}{\partial\eta'}\,d\eta\,d\eta'$,\\[1ex] in the plane of $Y$ & $\dfrac{\partial y}{\partial\eta}\dfrac{\partial y}{\partial\eta'}\,d\eta\,d\eta'$,\\[1ex] in the plane of $Z$ & $\dfrac{\partial z}{\partial\eta}\dfrac{\partial z}{\partial\eta'}\,d\eta\,d\eta'$,\\[1ex] \multicolumn{2}{@{}l}{on the minimal surface itself} \end{tabular}
\begin{align*}
dx^2+dy^2+dz^2&=(dX+dX')^2+(dY+dY')^2+(dZ+dZ')^2\\
&=2\,(dX\,dX'+dY\,dY'+dZ\,dZ')\\
&=2\left(\frac{\partial x}{\partial\eta}\frac{\partial x}{\partial\eta'}+\frac{\partial y}{\partial\eta}\frac{\partial y}{\partial\eta'}+\frac{\partial z}{\partial\eta}\frac{\partial z}{\partial\eta'}\right)d\eta\,d\eta'.
\end{align*}
For by equations (3) and (4), if we take $\eta$ and $\eta'$ as independent variables in them, we have
\begin{align*}
\eta\,\frac{dX}{d\eta}&=\frac{\partial s}{\partial\eta}=-\eta^2\frac{\partial s'}{\partial\eta},\\
\eta'\frac{dX'}{d\eta'}&=\frac{\partial s'}{\partial\eta'}=-\eta'^2\frac{\partial s}{\partial\eta'},
\end{align*}
and therefore
\begin{align*}
&dX^2+dY^2+dZ^2=0,\\
&dX'^2+dY'^2+dZ'^2=0.
\end{align*}
The ratio of any two of the squares of line elements above does not depend on $d\eta$ and $d\eta'$, that is, on the direction of the element, and this is what makes the images similar to one another in their smallest parts. Since the linear magnification of the mapping at any point is the same in all directions, the area magnification is equal to the square of the linear magnification. But the square of the line element on the minimal surface is equal%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0325}{XVII}{309}\WHead{R}{309}{for a Given Boundary.}}%
\Folio{R-0325}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0325}{309}}%
to twice the sum of the squares of the corresponding line elements in the planes of $X$, $Y$, and $Z$. So the area element on the minimal surface is also equal to twice the sum of the corresponding area elements in those planes. The same holds for the whole surface and its images in the planes of $X$, $Y$, $Z$.

\begin{center}8.\end{center}

We can draw one more important consequence from the theorem on similarity in the smallest parts if we introduce a new complex variable $\eta_1$ by moving the pole on the sphere to an arbitrary point $(\eta=\alpha)$ and choosing the initial meridian arbitrarily. If $\eta_1$ then has the same meaning for the new coordinate system as $\eta$ for the old, we can now map an infinitely small triangle on the sphere both in the plane of $\eta$ and in the plane of $\eta_1$. The two images are then also images of one another and are similar to one another in their smallest parts. In the case of direct similarity, it follows at once that $\frac{d\eta_1}{d\eta}$ is independent of the direction in which $\eta$ is displaced, that is, that $\eta_1$ is a function of the complex variable $\eta$. The case of inverse (symmetric) similarity can be reduced to the previous one by taking the complex conjugate of $\eta_1$ instead. To express $\eta_1$ as a function of $\eta$, note that $\eta_1=0$ at the point of the sphere for which $\eta=\alpha$, and $\eta_1=\infty$ at the diametrically opposite point, that is, for $\eta=-\frac{1}{\alpha'}\cdot$ It follows that $\eta_1=c\,\frac{\eta-\alpha}{1+\alpha'\eta}\cdot$ To determine the constant $c$, note that if $\eta_1=\beta$ for $\eta=0$, then $\eta_1=-\frac{1}{\beta'}$ for $\eta=\infty$. Thus $\beta=-c\alpha$ and $-\frac{1}{\beta'}=\frac{c}{\alpha'}$, that is, $\beta=-\frac{\alpha}{c'}\cdot$ Hence $cc'=1$ and therefore $c=e^{\theta i}$ for a real $\theta$. The quantities $\alpha$ and $\theta$ can take arbitrary values: $\alpha$ depends on the position of the new pole, $\theta$ on the position of the new initial meridian. The directions of the axes of a new rectangular system correspond to this new coordinate system on the sphere. Let $x_1$, $s_1$, ${s_1}'$ denote the same things in the new system as $x$, $s$, $s'$ in the old. We then get the transformation formulas%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0326}{XVII}{310}\WHead{L}{310}{XVII. On the Surface of Least Area}}%
\Folio{R-0326}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0326}{310}}%
\[
\eta_1=\frac{\eta-\alpha}{1+\alpha'\eta}\,e^{\theta i},
\]

\begin{align*}
(1+\alpha\alpha')\,x_1\qquad &= (1-\alpha\alpha')\,x+\alpha's+\alpha s', \tag*{(6)}\\
(1+\alpha\alpha')\,s_1\,e^{-\theta i} &= \quad-\quad 2\alpha x+\quad s-\alpha^2s',\\
(1+\alpha\alpha')\,s_1'\,e^{\theta i}\; &= \quad-\quad 2\alpha'x-\alpha'^2s+\quad s'.
\end{align*}

\begin{center}9.\end{center}

From the transformation formulas (6) we find
\[
\left(\frac{d\eta_1}{d\eta}\right)^2\,\frac{\partial x_1}{\partial\eta_1}=\frac{\eta_1}{\eta}\,\frac{\partial x}{\partial\eta},
\]

\noindent or
\[
(d\log\eta_1)^2\,\frac{\partial x_1}{\partial\log\eta_1}\Sic{58}=(d\log\eta)^2\,\frac{\partial x}{\partial\log\eta}.
\]

\noindent It is therefore convenient to introduce a new complex quantity \(u\), defined by the equation
\[
u=\int\sqrt{i\,\frac{\partial x}{\partial\log\eta}}\,d\log\eta, \tag*{(7)}
\]

\noindent and independent of the position of the coordinate system \((x,\ y,\ z)\). If we can determine \(u\) as a function of \(\eta\), then we get
\[
x=-\,i\int\left(\frac{du}{d\log\eta}\right)^2 d\log\eta+i\int\left(\frac{du'}{d\log\eta'}\right)^2 d\log\eta'. \tag*{(8)}
\]

\noindent \(x\) is the distance of the point on the minimal surface corresponding to \(\eta\) from a plane through the origin of coordinates perpendicular to the direction \(\eta=0\). We get the distance of the same point on the minimal surface from a plane through the origin of coordinates perpendicular to the direction \(\eta=\alpha\) by substituting in (8) \(\frac{\eta-\alpha}{1+\alpha'\eta}\,e^{\theta i}\) for \(\eta\). In particular, then, for \(\alpha=1\) and \(\alpha=i\), we have
\[
\begin{split}
y={}&-\,\frac{i}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta-\frac{1}{\eta}\right)d\log\eta\\
&+\,\frac{i}{2}\int\left(\frac{du'}{d\log\eta'}\right)^2\left(\eta'-\frac{1}{\eta'}\right)d\log\eta'.
\end{split}\tag*{(9)}
\]
and
\[
\begin{split}
z={}&-\,\frac{1}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta+\frac{1}{\eta}\right)d\log\eta\\
&-\,\frac{1}{2}\int\left(\frac{du'}{d\log\eta'}\right)^2\left(\eta'+\frac{1}{\eta'}\right)d\log\eta'.
\end{split}\tag*{(10)}
\]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0327}{XVII}{311}\WHead{R}{311}{for a Given Boundary.}}%
\Folio{R-0327}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0327}{311}}%
\begin{center}10.\end{center}

We must determine $u$ as a function of $\eta$, that is, as a single-valued function of position on the surface that is spread out over the $\eta$-plane as the image of the minimal surface, similar to it in its smallest parts. What matters first of all, then, are the discontinuities and the branching of this mapping. In investigating them we must distinguish points in the interior of the surface from boundary points.

If we are investigating a point in the interior of the minimal surface, put the origin of the coordinate system $(x,\ y,\ z)$ at that point and place the positive $x$-axis along the positive normal, so that the $yz$-plane is tangent. The expansion of $x$ then has neither a constant term nor terms linear in $y$ and $z$. By choosing the directions of the $y$-axis and the $z$-axis suitably, we can also make the term in $yz$ vanish. Under this assumption, for infinitely small values of $y$ and $z$ the partial differential equation of the minimal surface reduces to $\frac{\partial^2x}{\partial y^2}+\frac{\partial^2x}{\partial z^2}=0$. The measure of curvature is therefore negative, and the principal radii of curvature are equal and opposite. The tangent plane divides the surface into four quadrants if the radii of curvature are not $\infty$. These quadrants lie alternately above and below the tangent plane. If the expansion of $x$ begins only with terms of the $n$th order $(n>2)$, the radii of curvature are $\infty$, and the tangent plane divides the surface into $2n$ sectors that lie alternately above and below that plane and are bisected by the lines of curvature. \WMark{(\textsuperscript{2})}

If we now take \(X\) as a function of the complex variable \(Y\), we find in the case of four sectors
\[
\log X=2\log Y+\text{cont. funct.},
\]

\noindent and in the case of \(2n\) sectors
\[
\log X=n\log Y+\text{c. f.}
\]

\noindent And since by (8) and (9) \(\frac{dX}{dY}=\frac{-2\eta}{1-\eta\eta}\), the expansion of \(\eta\) begins in the first case with the first power of \(Y\), and in the second with the \((n-1)\)st. Conversely, then, if \(Y\) is regarded as a function of \(\eta\), the expansion proceeds in integer powers of \(\eta\) in the first case, and in integer powers of \(\eta^{\frac{1}{n-1}}\) in the second. That is, the mapping onto the \(\eta\)-plane has at that point either no branch point or an \((n-2)\)-fold branch point, according as the first or the second case occurs.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0328}{XVII}{312}\WHead{L}{312}{XVII. On the Surface of Least Area}}%
\Folio{R-0328}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0328}{312}}%
As for \(u\), we find \(\frac{du}{d\log Y}=\frac{du}{d\log\eta}\,\frac{d\log\eta}{d\log Y}\), and hence with the help of equation (9),
\[
\left(\frac{du}{d\log Y}\right)^2=-\,2i\,\frac{dY}{d\eta}\,\frac{\eta^2}{1-\eta^2}\left(\frac{d\eta}{dY}\right)^2\frac{Y^2}{\eta^2}.
\]

\noindent Thus at an \((n-2)\)-fold branch point of the mapping onto the \(\eta\)-plane,
\[
\log\frac{du}{d\log Y}=\frac{n}{2}\log Y+\text{c. f.},
\]

\noindent or
\[
\log\frac{du}{dY}=\left(\frac{n}{2}-1\right)\log Y+\text{c. f.}
\]

\begin{center}11.\end{center}

For now we will restrict the rest of the investigation to the case in which the given boundary consists of straight lines. The mapping of the boundary onto the \(\eta\)-plane can then actually be carried out. The normals drawn at any points of a straight boundary line lie in parallel planes, and so the image on the sphere is an arc of a great circle.

To investigate a point in the interior of a straight boundary line, put the origin of the coordinates at that point as before, and put the positive \(x\)-axis along the positive normal. The whole boundary line then lies in the \(yz\)-plane. Hence all along the boundary line the real part of \(X\) \(=0\). If, then, we go around the origin of the coordinates through the interior of the minimal surface, from a preceding to a following boundary point, the argument of \(X\) must change by \(n\pi\), an integer multiple of \(\pi\). The argument of \(Y\) changes by \(\pi\) at the same time. So, as before, we have
\begin{align*}
\log X &= \;n\log Y+\text{c. f.}\\
\log\eta &= (n-1)\log Y+\text{c. f.}\\
\log\frac{du}{dY} &= \left(\frac{n}{2}-1\right)\log Y+\text{c. f.}
\end{align*}

\noindent The boundary point under consideration corresponds to an \((n-2)\)-fold branch point in the mapping onto the \(\eta\)-plane. In this mapping the piece of boundary following the point makes an angle of \((n-1)\,\pi\) with the piece preceding it.

\begin{center}12.\end{center}

In passing from one boundary line to the next, we must distinguish two cases. Either they meet at%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0329}{XVII}{313}\WHead{R}{313}{for a Given Boundary.}}%
\Folio{R-0329}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0329}{313}}%
a finite point of intersection, or they extend to infinity.

In the first case, let \(\alpha\pi\) be the angle between the two boundary lines that lies in the interior of the minimal surface. If we place the origin of the coordinates at the vertex under consideration and the positive \(x\)-axis along the positive normal, then on both boundary lines the real part of \(X=0\). In passing from the first boundary line to the next, then, the argument of \(X\) changes by \(m\pi\), an integer multiple of \(\pi\), and the argument of \(Y\) changes by \(\alpha\pi\). We therefore have
\begin{gather*}
\frac{\alpha}{m}\,\log X=\log Y+\text{c. f.}\\
\left(1-\frac{\alpha}{m}\right)\log X=\log\eta\;+\text{c. f.}\\
\log\frac{du}{dY}=\left(\frac{m}{2\alpha}-1\right)\log Y+\text{c. f.}
\end{gather*}

If the surface between two successive straight boundary lines extends to infinity, place the positive \(x\)-axis along their shortest connecting line, parallel to the positive normal at infinity. Let \(A\) be the length of the shortest connecting line and \(\alpha\pi\) the angle filled by the projection of the minimal surface in the \(yz\)-plane. The real parts of \(X\) and \(i\log\eta\) then remain finite and continuous at infinity, and take constant values along the bounding straight lines. Hence we have (for \(y=\infty, z=\infty\))
\begin{align*}
X &= -\,\frac{Ai}{2\alpha\pi}\log\eta+\text{c. f.}\\
u &= \sqrt{\frac{A}{2\alpha\pi}}\,\log\eta+\text{c. f.}\\
Y &= -\,\frac{Ai}{4\alpha\pi}\;\frac{1}{\eta}+\text{c. f.}\ \WMark{(\textsuperscript{3})}.
\end{align*}

If we put the \(x_1\)-axis of one coordinate system along a bounding straight line, the \(x_2\)-axis of another system along the second bounding straight line, and so on, then on the first line \(\log\eta_1\), on the second \(\log\eta_2\), and so on, are purely imaginary, since the normal is perpendicular to the corresponding \(x_1\)-axis, \(x_2\)-axis, and so on. Thus \(i\,\frac{\partial x_1}{\partial\log\eta_1}\) is real on the first boundary line, \(i\,\frac{\partial x_2}{\partial\log\eta_2}\) on the second, and so on. But for an arbitrary coordinate system \((x,\ y,\ z)\) we always have
\[
\sqrt{i\,\frac{\partial x}{\partial\log\eta}}\,d\log\eta=\sqrt{i\,\frac{\partial x_1}{\partial\log\eta_1}}\,d\log\eta_1=\sqrt{i\,\frac{\partial x_2}{\partial\log\eta_2}}\,d\log\eta_2\Wdots{3},
\]

\noindent so it follows that on every straight boundary line%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0330}{XVII}{314}\WHead{L}{314}{XVII. On the Surface of Least Area}}%
\Folio{R-0330}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0330}{314}}%
\[
du=\sqrt{i\,\frac{\partial x}{\partial\log\eta}}\,d\log\eta
\]
takes either real or purely imaginary values.

\begin{center}
13.
\end{center}

The minimal surface is determined as soon as we have expressed one of the quantities \(u\), \(\eta\), \(X\), \(Y\), \(Z\) in terms of one of the others. This can be done in many cases. Among them, the ones that deserve particular attention are those in which \(\dfrac{du}{d\log\eta}\) is an algebraic function of \(\eta\). For this it is necessary and sufficient that the image on the sphere and its symmetric and congruent continuations form a closed surface that covers the entire sphere once or several times.

In general, however, it will be difficult to express any of the quantities \(u\), \(\eta\), \(X\), \(Y\), \(Z\) directly in terms of one of the others. Instead, we can determine each of them as a function of a suitably chosen new independent variable. We introduce an independent variable \(t\) such that the image of the surface on the \(t\)-plane covers one half of the infinite plane exactly once, namely the half in which the imaginary part of \(t\) is positive. In fact it is always possible to determine \(t\) as a function of \(u\) (or of any of the other quantities \(\eta\), \(X\), \(Y\), \(Z\)) on the surface so that on the boundary its imaginary part \(=0\) and at an arbitrary boundary point (\(u=b\)) the function becomes infinite of the first order, that is,
\[
t=\frac{\text{const.}}{u-b}+\text{c. f.}\qquad(u=b).
\]
The argument of the factor multiplying \(\dfrac{1}{u-b}\) is fixed by requiring that the imaginary part of \(t\) \(=0\) on the boundary and be positive in the interior of the surface. So only the modulus of this factor and an additive constant remain arbitrary in the expression for \(t\).

Let \(t=a_1\), \(a_2\), \Wdots{2}, at the interior branch points of the mapping onto the \(\eta\)-plane, \(t=b_1\), \(b_2\), \Wdots{3}, at the branch points on the boundary that are not vertices, \(t=c_1\), \(c_2\), \Wdots{3}, at the vertices, and \(t=e_1\), \(e_2\), \Wdots{3}, at the sectors extending to infinity. For simplicity, let us assume that the quantities \(a\), \(b\), \(c\), \(e\) all lie in the finite domain of the \(t\)-plane.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0331}{XVII}{315}\WHead{R}{315}{for a Given Boundary.}}%
\Folio{R-0331}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0331}{315}}%
Then we have
\[
\begin{array}{@{}l@{\quad}l@{\qquad}r@{\;}l@{}}
\text{for} & t=a & \log\dfrac{du}{dt} & {}=\left(\dfrac{n}{2}-1\right)\log(t-a)+\text{c. f.},\\[1ex]
\text{”} & t=b & \log\dfrac{du}{dt} & {}=\left(\dfrac{n}{2}-1\right)\log(t-b)+\text{c. f.},\\[1ex]
\text{”} & t=c & \log\dfrac{du}{dt} & {}=\left(\dfrac{m}{2}-1\right)\log(t-c)+\text{c. f.},\\[1ex]
\text{”} & t=e & u & {}=\sqrt{\dfrac{A\alpha}{2\pi}}\log(t-e)+\text{c. f.}
\end{array}
\]

We can restrict the investigation to the case \(n=3\), \(m=1\), that is, to simple branch points, and derive the general case from it by letting several simple branch points coincide.

To form the expression for \(\dfrac{du}{dt}\), note that along the boundary \(dt\) is real and \(du\) is either real or purely imaginary. Hence \(\left(\dfrac{du}{dt}\right)^2\) is real when \(t\) is real. We can extend this function continuously across the line of real values of \(t\) by requiring the function to take conjugate values at conjugate values \(t\) and \(t'\) of the variable. Then \(\left(\dfrac{du}{dt}\right)^2\) is determined for the whole \(t\)-plane and proves to be single-valued.

Let \(a'_1\), \(a'_2\), \Wdots{3}, be the conjugate values of \(a_1\), \(a_2\), \Wdots{3}, and denote the product \((t-a_1)(t-a_2)\) \Wdots{3} by \(\varPi(t-a)\). Then
\[
u=\text{const.}+\int\sqrt{\frac{\varPi(t-a)\,\varPi(t-a')\,\varPi(t-b)}{\varPi(t-c)}}\,\frac{\text{const.}\,dt}{\varPi(t-e)}\,. \tag*{(11)}
\]

The constants \(a\), \(b\), \(c\), etc., must be chosen so that
\[
t=e\quad u=\sqrt{\frac{A\alpha}{2\pi}}\log(t-e)+\text{c. f.}
\]
holds. For \(u\) to remain finite and continuous for all values of \(t\) other than \(a\), \(b\), \(c\), \(e\), there must be a relation among the numbers of these last values. The difference between the number of vertices and the number of branch points on the boundary must be greater by 4 than twice the difference between the number of interior branch points and the number of sectors extending to infinity. If for brevity we set
\[
\begin{gathered}
\varPi(t-a)\,\varPi(t-a')\,\varPi(t-b)=\varphi(t),\\
\varPi(t-c)\,\varPi(t-e)^2=\chi(t),
\end{gathered}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0332}{XVII}{316}\WHead{L}{316}{XVII. On the Surface of Least Area}}%
\Folio{R-0332}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0332}{316}}%
\noindent that is,
\[
\frac{du}{dt}=\text{const.}\sqrt{\frac{\varphi(t)}{\chi(t)}}\,,
\]
then the polynomial \(\varphi(t)\) is of degree \(\nu-4\) when \(\chi(t)\) is of degree \(\nu\). Here \(\nu\) is the number of vertices plus twice the number of sectors extending to infinity.

\begin{center}
14.
\end{center}

We still have to express \(\eta\) as a function of \(t\). This can be done directly only in the simplest cases. In general we must proceed as follows. Let \(v\) be a function of \(t\), still to be specified more precisely, that we take as known. In equations (8), (9), and (10) the essential quantity is \(\dfrac{du}{d\log\eta}\), for which we can also write \(\dfrac{du}{dv}\,\dfrac{dv}{d\log\eta}\cdot\) The last factor can be regarded as the product of the two factors
\[
k_1=\sqrt{\frac{dv}{d\eta}},\qquad k_2=\eta\sqrt{\frac{dv}{d\eta}}, \tag*{(12)}
\]
which satisfy the first-order differential equation
\[
k_1\,\frac{dk_2}{dv}-k_2\,\frac{dk_1}{dv}=1, \tag*{(13)}
\]
as well as the second-order differential equation
\[
\frac{1}{k_1}\,\frac{d^2k_1}{dv^2}=\frac{1}{k_2}\,\frac{d^2k_2}{dv^2}. \tag*{(14)}
\]

If, then, we can express either side of this last equation as a function of \(t\), we can form a homogeneous linear differential equation of the second order for which \(k_1\) and \(k_2\) are particular integrals. Let \(k\) be the general integral. We replace \(\dfrac{d^2k}{dv^2}\) by its equivalent
\[
\frac{\dfrac{dv}{dt}\,\dfrac{d^2k}{dt^2}-\dfrac{dk}{dt}\,\dfrac{d^2v}{dt^2}}{\left(\dfrac{dv}{dt}\right)^3}
\]
and get the differential equation for \(k\):
\[
\frac{dv}{dt}\,\frac{d^2k}{dt^2}-\frac{d^2v}{dt^2}\,\frac{dk}{dt}-\left(\frac{dv}{dt}\right)^3\left\{\frac{1}{k_1}\,\frac{d^2k_1}{dv^2}\right\}k=0. \tag*{(15)}
\]

Suppose we have found two independent particular integrals \(K_1\) and \(K_2\) of equation (15) whose quotient \(K_2:K_1=H\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0333}{XVII}{317}\WHead{R}{317}{for a Given Boundary.}}%
\Folio{R-0333}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0333}{317}}%
gives an image, bounded by arcs of great circles, of the positive \(t\)-half-plane on the sphere. Then any expression of the form
\[
\eta=e^{\theta i}\,\frac{H-\alpha}{1+\alpha' H}, \tag*{(16)}
\]
does the same, where \(\theta\) is real and \(\alpha\), \(\alpha'\) are conjugate complex quantities.

The function \(v\) must be chosen so that, for finite values of \(t\), the discontinuities of \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) lie nowhere except at the points \(a\), \(a'\), \(b\), \(c\), \(e\).

If we set
\[
\frac{dv}{dt}=\frac{1}{\sqrt{\varphi(t)\,\chi(t)}}=\frac{1}{\sqrt{f(t)}}, \tag*{(17)}
\]
then for finite values the function \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) is discontinuous only at the points \(a\), \(a'\), \(b\), \(c\), and becomes infinite of the first order at each. For at \(t=c\) we get
\[
\begin{aligned}
v-v_c&=\frac{2\sqrt{t-c}}{\sqrt{f'(c)}}\\
\eta-\eta_c&=\text{const.}\,(t-c)^\gamma.
\end{aligned}
\]

Consequently,
\[
k_1=\sqrt{\frac{dv}{d\eta}}=\text{const.}\,(v-v_c)^{\frac12-\gamma},
\]
and from this,
\[
\frac{1}{k}\,\frac{d^2k}{dv^2}=\tfrac14\,\frac{(\gamma\gamma-\frac14)\,f'(c)}{t-c}.
\]
We get corresponding expressions for \(t=a\), \(a'\), \(b\), in which \(c\) is replaced by \(a\), \(a'\), and \(b\) in turn, and \(\gamma\) by 2.

A similar argument shows that the function \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) remains continuous at \(t=e\).

For \(t=\infty\) we find
\[
\frac{1}{k}\,\frac{d^2k}{dv^2}=\left(-\frac{\nu}{2}+2\right)\left(\frac{\nu}{2}-1\right)t^{2\nu-6}.
\]
Thus the expression for \(\dfrac{1}{k}\,\dfrac{d^2k}{dv^2}\) is as follows:
\[
\frac{1}{k}\,\frac{d^2k}{dv^2}=\tfrac14\sum\frac{(\gamma\gamma-\frac14)\,f'(g)}{(t-g)}+F(t).
\]
The sum runs over all the points \(g=a\), \(a'\), \(b\), \(c\), and at \(a\), \(a'\), \(b\) we must put 2 in place of \(\gamma\). \(F(t)\) is a polynomial of degree \((2\nu-6)\), whose first two coefficients are determined as follows. Put \(dv\) in the form%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0334}{XVII}{318}\WHead{L}{318}{XVII. On the Surface of Least Area}}%
\Folio{R-0334}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0334}{318}}%
\[
dv=\frac{t^{-\nu+4}\,\dfrac{dt}{tt}}{\sqrt{f(t)\,t^{-2\nu+4}}}=t^{-\nu+4}\,dv_1,
\]
or more briefly \(=\alpha\,dv_1\).

Differentiation then gives
\[
\frac{d^2}{dv^2}\left[\left(\frac{d\eta}{dv}\right)^{-\frac12}\right]=\alpha^{-\frac32}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]+\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\frac{d^2(\alpha^{\frac12})}{dv^2},
\]
and consequently
\[
\left(\frac{d\eta}{dv}\right)^{\frac12}\frac{d^2}{dv^2}\left[\left(\frac{d\eta}{dv}\right)^{-\frac12}\right]=\alpha^{-2}\left(\frac{d\eta}{dv_1}\right)^{\frac12}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]+\alpha^{-\frac12}\frac{d^2(\alpha^{\frac12})}{dv^2},
\]
or
\[
\left(\frac{d\eta}{dv_1}\right)^{\frac12}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]=t^{-2\nu+8}\,\frac1k\,\frac{d^2k}{dv^2}-\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2},
\]
or
\begin{multline*}
\left(\frac{d\eta}{dv_1}\right)^{\frac12}\frac{d^2}{dv_1^2}\left[\left(\frac{d\eta}{dv_1}\right)^{-\frac12}\right]=t^{-2\nu+8}\,\Wsum\tfrac14\,\frac{(\gamma\gamma-\frac14)\,f'(g)}{t-g}\\
+t^{-2\nu+8}\,F(t)-\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}.
\end{multline*}

The function on the left is finite for \(t=\infty\). Hence on the right, the expansions of \(t^{-2\nu+8}\,F(t)\) and \(\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}\) must have the same coefficient of \(t^2\) and the same coefficient of \(t\). Expanding \(\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}\) gives, after a simple calculation,
\[
\alpha^{\frac32}\frac{d^2(\alpha^{\frac12})}{dv^2}=\tfrac12\left(-\frac{\nu}{2}+2\right)t^{-\nu+5}\,\frac{d\left(t^{-\nu+2}\,f(t)\right)}{dt}.
\]

In \(F(t)\), then, \(2\nu-7\) coefficients remain undetermined. But it is important to note that they must be real, for in § 12 we found that \(du\) is real or purely imaginary on all straight boundary lines of the minimal surface, and hence at every point on the boundary of the images. By equation (17) the same holds for \(dv\). From this we can prove that for real values of \(t\) the function \(\frac1k\,\frac{d^2k}{dv^2}\) necessarily has real values.

To prove this, consider the mapping onto the sphere of radius 1 and take any part of the boundary, that is, an arc of some great circle. At the pole of this great circle draw the tangent plane and call%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0335}{XVII}{319}\WHead{R}{319}{for a Given Boundary.}}%
\Folio{R-0335}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0335}{319}}%
it the plane of \(\eta_1\). The constants \(\alpha_1\), \(\alpha_1'\), \(\theta_1\) can then be determined so that
\[
\eta_1=e^{\theta_1 i}\,\frac{H-\alpha_1}{1+\alpha_1'\,H},
\]
and we get two functions \(k_1'=\sqrt{\frac{dv}{d\eta_1}}\) and \(k_2'=\eta_1\sqrt{\frac{dv}{d\eta_1}}\), which are particular integrals of differential equation (15). Hence we have
\[
\frac1k\,\frac{d^2k}{dv^2}=\frac{1}{k_1'}\Sic{59}\,\frac{d^2k_1'}{dv^2}.
\]

The part of the boundary just considered is mapped in the \(\eta_1\)-plane by the equation
\[
\eta_1=e^{\varphi_1 i},
\]
and if we substitute this into \(k_1'\) it is easy to see that \(\frac{1}{k_1'}\,\frac{d^2k_1'}{dv^2}\) is real on that part of the boundary. Consequently the same holds for \(\frac1k\,\frac{d^2k}{dv^2}\), and since we can make this argument for each individual piece of the boundary, \(\frac1k\,\frac{d^2k}{dv^2}\) is real along the whole boundary.

Now with a real or purely imaginary \(dv\), the function \(\frac{1}{k_1'}\,\frac{d^2k_1'}{dv^2}\) also comes out real if we set, more generally,
\[
\eta_1=\varrho_1\,e^{\varphi_1 i}
\]
and take the modulus \(\varrho_1\) to be constant. So, for the real \(t\)-axis actually to map to arcs of \textls{great} circles on the sphere of radius 1, we must have \(\varrho_1=1\) for every part of the boundary. This gives as many equations of condition as there are individual boundary lines.

This investigation assumes, as in the previous section, that the values \(a\), \(b\), \(c\), \(e\) are all finite. If this is not the case, the argument needs a slight modification.

{\small \textls{Note.} The problem is now fully formulated. In any particular case all we have to do is actually set up and integrate differential equation (15). Incidentally, it is not unimportant to note that the number of arbitrary real constants that appear in the solution is exactly the same as the number of equations of condition that the nature of the task and the data of the problem require us to satisfy. We denote the numbers of points \(a\), \(b\), \(c\), \(e\) by \(A\), \(B\), \(C\), \(E\), respectively, and note that \(2A+B+4=C+2E=\nu\). Differential equation (15) contains \(2A+B+4C+5E-10\) arbitrary real constants, namely: the\par}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0336}{XVII}{320}\WHead{L}{320}{XVII. On the Surface of Least Area}}%
\Folio{R-0336}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0336}{320}}%
{\small\noindent angles \(\gamma\), of which there are \(C\); the \(2\nu-7\) constants of the function \(F(t)\); the real quantities \(b\), \(c\), \(e\), three of which can be given arbitrary values by making a linear substitution with real coefficients for \(t\); the real and imaginary parts of the quantities \(a\). When we integrate, 10 more constants are added to these arbitrary constants, namely, if \(\eta=\frac{\alpha k_1+\beta k_2}{\gamma k_1+\delta k_2}\), the three complex ratios \(\alpha:\beta:\gamma:\delta\), which count as 6 real constants, a (real or purely imaginary) factor of \(du\), and one additive real constant in each of the expressions for \(x\), \(y\), \(z\). But these constants must still be subjected to equations of condition that have to be satisfied if our formulas are actually to represent a minimal surface. Of these equations of condition, \(2A+B\) correspond to the points \(a\), \(a'\), \(b\) and state that no logarithms occur in the expansions of solutions of differential equation (15) valid in the neighborhoods of these points (cf. note (4)); and \(C+E\) state that the pieces of the real \(t\)-axis between the individual points \(c\), \(e\) map onto the sphere of radius 1 as \(C+E\) arcs of great circles. Thus the number of undetermined constants remaining in the solution is \(3C+4E\).

The data of the problem consist of the coordinates of the vertices and the angles that fix the directions of the boundary lines extending to infinity. These data are expressed in \(3C+4E\) equations, and we have just as many constants available to satisfy them. \WMark{(\textsuperscript{4})}\par}

\begin{center}
\textls{Examples.}

15.
\end{center}

Let the boundary consist of two infinite straight lines that do not lie in the same plane. Let their shortest connecting line have length \(A\), and let \(\alpha\pi\) be the angle filled by the projection of the surface onto the plane placed perpendicular to that connecting line.

If we take the shortest connecting line as the \(x\)-axis, then \(x\) has a constant value on each of the two straight boundary lines. Likewise, \(\varphi\) is constant on each of the two straight boundary lines. At an infinite distance the positive normal for one sector is parallel to the positive direction of the \(x\)-axis, and for the other sector to its negative direction. On the sphere the boundary is mapped onto two great circles that pass through the poles \(\eta=0\) and \(\eta=\infty\) and enclose the angle \(\alpha\pi\).

This gives
\[
\begin{aligned}
X&=-\frac{iA}{2\,\alpha\pi}\log\,\eta\\
s&=-\frac{iA}{2\,\alpha\pi}\left(\eta-\frac{1}{\eta'}\right)\\
s'&=-\frac{iA}{2\,\alpha\pi}\left(\frac{1}{\eta}-\eta'\right),
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0337}{XVII}{321}\WHead{R}{321}{for a Given Boundary.}\WSig{\textsc{Riemann}'s collected mathematical works.}{21}}%
\Folio{R-0337}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0337}{321}}%
\noindent and hence
\[
\begin{aligned}
x&=-\,i\,\frac{A}{2\,\alpha\pi}\log\left(\frac{\eta}{\eta'}\right)\\
&=-\,i\,\frac{A}{2\,\alpha\pi}\log\left(-\frac{s}{s'}\right),
\end{aligned}\tag*{(\textit{a})}
\]
in which we recognize the equation of the helicoid.

\begin{center}
16.
\end{center}

Let the boundary consist of three straight lines, two of which intersect, while the third runs parallel to the plane of the first two.

If we put the origin of coordinates at the intersection of the first two lines and take the direction of the negative normal as the positive \(x\)-axis, then that intersection is mapped to the point \(\eta=\infty\) on the sphere. The first two lines are mapped onto great semicircles that run from \(\eta=\infty\) to \(\eta=0\). Let their angle be \(\alpha\pi\). The third line is mapped onto the arc of a great circle that starts at \(\eta=0\), turns back at a certain point, and retraces itself to the point \(\eta=0\). Let this arc make the angles \(-\,\beta\pi\) and \(\gamma\pi\) with the first two great semicircles, so that \(\beta\) and \(\gamma\) are positive numbers and it follows that \(\beta+\gamma=\alpha\). To find the mapping onto the \(t\) half-plane, we stipulate that \(t=\infty\) is to hold for \(\eta=\infty\), that \(t=b\) is to correspond to the infinite sector between the first and third lines, \(t=c\) to the infinite sector between the second and third lines, and \(t=a\) to the point at which the normal reverses its direction of motion on the third line. Here \(a\), \(b\), \(c\) are real and \(c>a>b\). These specifications are met by \(\eta=(t-b)^{\beta}\,(t-c)^{\gamma}\). The value \(a\) depends on \(b\) and \(c\). For we have
\[
\frac{d\log\eta}{dt}=\frac{\beta\,(t-c)+\gamma\,(t-b)}{(t-b)\,(t-c)},
\]
and at the point of reversal this must be \(=0\), so \(a=\frac{c\beta+b\gamma}{\beta+\gamma}\). From Arts. 12 and 13 we further have
\[
du=\sqrt{\frac{A\,(c-b)\,(\beta+\gamma)}{2\,\pi}}\;\frac{(t-a)^{\frac12}\,dt}{(t-b)\,(t-c)},
\]
or, if we take \(c-b=\frac{2\,\pi}{A}\),
\[
\begin{gathered}
du=\sqrt{\beta+\gamma}\;\frac{(t-a)^{\frac12}\,dt}{(t-b)\,(t-c)},\\
\frac{du}{d\log\eta}=\frac{1}{\sqrt{(\beta+\gamma)\,(t-a)}},\\
\left(\frac{du}{d\log\eta}\right)^2 d\log\eta=\frac{dt}{(t-b)\,(t-c)}.
\end{gathered}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0338}{XVII}{322}\WHead{L}{322}{XVII. On the Surface of Least Area}}%
\Folio{R-0338}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0338}{322}}%
\noindent Consequently
\begin{align*}
x &= -\,i\int\frac{dt}{(t-b)\,(t-c)}+i\int\frac{dt'}{(t'-b)\,(t'-c)},\\
y &= -\,\frac{i}{2}\int\frac{(t-b)^{\beta}\,(t-c)^{\gamma}-(t-b)^{-\beta}\,(t-c)^{-\gamma}}{(t-b)\,(t-c)}\,dt\\
&\qquad +\frac{i}{2}\int\frac{(t'-b)^{\beta}\,(t'-c)^{\gamma}-(t'-b)^{-\beta}\,(t'-c)^{-\gamma}}{(t'-b)\,(t'-c)}\Sic{60}\,dt', \tag*{(\textit{b})}\\
z &= -\,\tfrac{1}{2}\int\frac{(t-b)^{\beta}\,(t-c)^{\gamma}+(t-b)^{-\beta}\,(t-c)^{-\gamma}}{(t-b)\,(t-c)}\,dt\\
&\qquad -\tfrac{1}{2}\int\frac{(t'-b)^{\beta}\,(t'-c)^{\gamma}+(t'-b)^{-\beta}\,(t'-c)^{-\gamma}}{(t'-b)\,(t'-c)}\,dt'.
\end{align*}

\begin{center}
17.
\end{center}

Let the boundary consist of three mutually skew straight lines whose shortest distances from one another are \(A\), \(B\), \(C\). Between any two boundary lines the surface extends to infinity. Let \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\) be the angles between the directions in which the boundary lines of the first, second, and third sectors run to infinity. If we stipulate that at infinity in the three sectors of the minimal surface the quantity \(t\) is to be \(=0\), \(\infty\), \(1\), in that order, we get
\[
\frac{du}{dt}=\frac{\sqrt{\varphi(t)}}{t(1-t)}.
\]

\(\varphi(t)\) is a polynomial of degree two. Its coefficients are determined by the requirement that
\begin{flalign*}
&\text{for }t=0 & \frac{du}{d\log t} &= \sqrt{\frac{A\alpha}{2\pi}} &&\\
&\text{for }t=\infty & \frac{du}{d\log t} &= \sqrt{\frac{B\beta}{2\pi}} &&\\
&\text{for }t=1 & \frac{du}{d\log(1-t)} &= \sqrt{\frac{C\gamma}{2\pi}} &&.
\end{flalign*}

This gives
\[
\varphi(t)=\frac{A\alpha}{2\pi}(1-t)+\frac{C\gamma}{2\pi}\,t-\frac{B\beta}{2\pi}\,t(1-t).
\]

According as the roots of the equation \(\varphi(t)=0\) are imaginary or real, the mapping onto the sphere has a branch point in the interior or two points on the boundary at which the normal reverses its direction of motion.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0339}{XVII}{323}\WHead{R}{323}{for a Given Boundary.}\WSig{}{21*}}%
\Folio{R-0339}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0339}{323}}%
The functions \(k_1=\sqrt{\frac{dv}{d\eta}}\) and \(k_2=\eta\sqrt{\frac{dv}{d\eta}}\) are discontinuous only at the three sectors if we take \(\frac{dv}{dt}\Sic{61}=\varphi(t)\). The discontinuity of \(k_1\) is such that
\begin{flalign*}
&\text{for }t=0 & t^{-\frac{1}{2}+\frac{\alpha}{2}}\,k_1&, &&\\
&\text{for }t=\infty & t^{-\frac{3}{2}-\frac{\beta}{2}}\,k_1&, &&\\
&\text{for }t=1 & (1-t)^{-\frac{1}{2}+\frac{\gamma}{2}}\,k_1& &&
\end{flalign*}
is single-valued and different from 0 and \(\infty\) in each case. \(k_1\) and \(k_2\) are particular integrals of a homogeneous linear differential equation of the second order, which we get by expressing \(\frac{1}{k}\,\frac{d^2k}{dv^2}\) as a function of \(t\) from its discontinuities and introducing \(t\) instead of \(v\) as the independent variable in \(\frac{d^2k}{dv^2}\). Once we have found the particular integral \(k_1\), we get \(k_2\) from the first-order differential equation
\[
k_1\,\frac{dk_2}{dt}-k_2\,\frac{dk_1}{dt}=\varphi(t). \tag*{(\textit{c})}
\]

Let the complete integral of the homogeneous linear differential equation of the second order be denoted by
\[
k=Q\left\{\begin{matrix}
\frac{1}{2}-\frac{\alpha}{2} & -\frac{3}{2}-\frac{\beta}{2} & \frac{1}{2}-\frac{\gamma}{2}\\[1ex]
\frac{1}{2}+\frac{\alpha}{2} & -\frac{3}{2}+\frac{\beta}{2} & \frac{1}{2}+\frac{\gamma}{2}
\end{matrix}\;t\right\}. \tag*{(\textit{d})}
\]
This function satisfies essentially the same conditions as those laid down as the definition of the \(P\)-function in the paper on \textls{Gauss's} series \(F(\alpha,\beta,\gamma,x)\)\WMark{*)}\PrintNote{R-0339-1}{323}{\WMark{*)}\, Contributions to the theory of functions representable by the \textls{Gaussian} series \(F(\alpha,\beta,\gamma,x)\). (p.~67 of this collection.)}. It differs from the \(P\)-function in that the sum of the exponents is \(-1\), not \(+1\) as it is for \(P\).

We can express the function Q in terms of a function \(P\) and its first derivative. First, we have
\[
k=t^{\frac{1}{2}-\frac{\alpha}{2}}(1-t)^{\frac{1}{2}-\frac{\gamma}{2}}\,Q\left\{\begin{matrix}
0 & \frac{-\alpha-\beta-\gamma-1}{2} & 0\\[1ex]
\alpha & \frac{-\alpha+\beta-\gamma-1}{2} & \gamma
\end{matrix}\;t\right\}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0340}{XVII}{324}\WHead{L}{324}{XVII. On the Surface of Least Area}}%
\Folio{R-0340}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0340}{324}}%
\noindent If we now set
\[
\sigma=P\left\{\begin{matrix}
0 & \frac{-\alpha-\beta-\gamma+1}{2} & 0\\[1ex]
\alpha & \frac{-\alpha+\beta-\gamma+1}{2} & \gamma
\end{matrix}\;t\right\},
\]
the constants \(a\), \(b\), and \(c\) can be chosen so that
\[
k=t^{\frac{1}{2}-\frac{\alpha}{2}}(1-t)^{\frac{1}{2}-\frac{\gamma}{2}}\Bigl((a+bt)\,\sigma+ct\,(1-t)\,\frac{d\sigma}{dt}\Bigr). \tag*{(\textit{e})}
\]
Indeed, we need only substitute this expression into differential equation (\textit{c}) and use the second-order differential equation for \(\sigma\) to arrive at the equation
\begin{gather*}
\varphi(t)=t^{1-\alpha}(1-t)^{1-\gamma}\Bigl(\sigma_1\,\frac{d\sigma_2}{dt}-\sigma_2\,\frac{d\sigma_1}{dt}\Bigr)F(t),\\
F(t)=a(a+c\alpha)(1-t)+(a+b)(a+b-c\gamma)t\\
-t(1-t)\Bigl(b-\frac{\alpha+\beta+\gamma-1}{2}\,c\Bigr)\Bigl(b-\frac{\alpha-\beta+\gamma-1}{2}\,c\Bigr).
\end{gather*}
The properties of the function \(\sigma\) allow us to set
\[
t^{1-\alpha}(1-t)^{1-\gamma}\Bigl(\sigma_1\,\frac{d\sigma_2}{dt}-\sigma_2\,\frac{d\sigma_1}{dt}\Bigr)=1,
\]
so that \(F(t)=\varphi(t)\) must hold. This gives three equations of condition for \(a\), \(b\), and \(c\) that take a very simple form if we set
\[
a+\frac{\alpha}{2}\,c=p,\quad b-\frac{\alpha+\gamma-1}{2}\,c=q,\quad a+b-\frac{\gamma}{2}\,c=-r.
\]
The equations of condition then read
\begin{align*}
pp-\alpha\alpha(p+q+r)^2&=\frac{A\alpha}{2\pi},\\
qq-\beta\beta(p+q+r)^2&=\frac{B\beta}{2\pi},\\
rr-\gamma\gamma(p+q+r)^2&=\frac{C\gamma}{2\pi}.
\end{align*}

Using the function
\[
\lambda=P\left\{\begin{matrix}
-\frac{\alpha}{2} & -\frac{\beta}{2} & \frac{1}{2}-\frac{\gamma}{2}\\[1ex]
\frac{\alpha}{2} & \frac{\beta}{2} & \frac{1}{2}+\frac{\gamma}{2}
\end{matrix}\;t\right\},
\]
whose branches \(\lambda_1\) and \(\lambda_2\) satisfy the differential equation
\[
\lambda_1\,\frac{d\lambda_2}{d\log t}-\lambda_2\,\frac{d\lambda_1}{d\log t}=1,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0341}{XVII}{325}\WHead{R}{325}{for a Given Boundary.}}%
\Folio{R-0341}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0341}{325}}%
\noindent we can express \(k\) still more simply, namely
\[
k=t^{\frac{1}{2}}\Bigl((p+qt)\,\lambda+ct\,(1-t)\,\frac{d\lambda}{dt}\Bigr). \tag*{(\textit{f})}
\]

It would not be difficult to express the individual branches of the function \(k\) in the form of definite integrals. The way to do this is outlined in Art.~7 of the paper on the function \(P\).

In the special case in which the three straight boundary lines are parallel to the coordinate axes, \(\alpha=\beta=\gamma=\frac{1}{2}\). We then get
\[
\lambda=P\left(\begin{matrix}
-\frac{1}{4} & -\frac{1}{4} & \frac{1}{4}\\
\frac{1}{4} & \frac{1}{4} & \frac{3}{4}
\end{matrix}\;t\right)=\left(\frac{t-1}{t}\right)^{\frac{1}{4}}P\left(\begin{matrix}
0 & -\frac{1}{4} & 0\\
\frac{1}{2} & \frac{1}{4} & \frac{1}{2}
\end{matrix}\;t\right).
\]
The branch \(\lambda_1\) of this function is given by
\[
=\left(\frac{t-1}{t}\right)^{\frac{1}{4}}\sqrt{t^{\frac{1}{2}}+(t-1)^{\frac{1}{2}}}\;\text{const.},
\]
from which we find
\begin{gather*}
k_1=\sqrt{2}\,t^{\frac{1}{4}}(t-1)^{\frac{1}{4}}\sqrt{t^{\frac{1}{2}}+(t-1)^{\frac{1}{2}}}\,\Bigl\{p+qt-\frac{c}{4}-\frac{c}{4}\sqrt{t(t-1)}\Bigr\},\\
k_2=-\sqrt{2}\,t^{\frac{1}{4}}(t-1)^{\frac{1}{4}}\sqrt{t^{\frac{1}{2}}-(t-1)^{\frac{1}{2}}}\,\Bigl\{p+qt-\frac{c}{4}+\frac{c}{4}\sqrt{t(t-1)}\Bigr\}.
\end{gather*}
Using these two functions, we can express \(dX\), \(dY\), and \(dZ\) as follows:
\begin{align*}
dX&=-\,ik_1k_2\,\frac{dt}{t^2(1-t)^2},\\
dY&=-\,\frac{i}{2}\,(k_2^2-k_1^2)\,\frac{dt}{t^2(1-t)^2},\\
dZ&=-\,\frac{1}{2}\,(k_2^2+k_1^2)\,\frac{dt}{t^2(1-t)^2},
\end{align*}

\begin{align*}
iX&=(p+q-r)^2\sqrt{\frac{t}{t-1}}+(-p+q+r)^2\sqrt{\frac{t-1}{t}}\\
&\qquad+\tfrac{1}{2}(p+3q+r)(p-q+r)\log\frac{t^{\frac{1}{2}}+(t-1)^{\frac{1}{2}}}{t^{\frac{1}{2}}-(t-1)^{\frac{1}{2}}},\\
iY&=-(p-q+r)^2\,t^{\frac{1}{2}}-(-p+q+r)^2\,t^{-\frac{1}{2}} \tag*{(\textit{g})}\\
&\qquad-\tfrac{1}{2}(p+q+3r)(p+q-r)\log\frac{1+t^{\frac{1}{2}}}{1-t^{\frac{1}{2}}},\\
iZ&=(p-q+r)^2(1-t)^{\frac{1}{2}}+(p+q-r)^2(1-t)^{-\frac{1}{2}}\\
&\qquad+\tfrac{1}{2}(3p+q+r)(-p+q+r)\log\frac{1+\sqrt{1-t}}{1-\sqrt{1-t}}.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0342}{XVII}{326}\WHead{L}{326}{XVII. On the Surface of Least Area}}%
\Folio{R-0342}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0342}{326}}%
If \(p, q, r\) are real, twice the coefficients of \(i\) in the three quantities on the right give the rectangular coordinates of a point on the surface.

\begin{center}
18.
\end{center}

Let the boundary consist of the four intersecting straight lines obtained by leaving out two nonadjacent edges of an arbitrary tetrahedron. The mapping onto the surface of the sphere gives a spherical quadrilateral whose angles may be denoted by \(\alpha\pi\), \(\beta\pi\), \(\gamma\pi\), \(\delta\pi\). We find
\[
du = \frac{C\,dt}{\sqrt{(t-a)(t-b)(t-c)(t-d)}} = \frac{C\,dt}{\sqrt{\Delta(t)}},
\]
if the real values \(t = a, b, c, d\) denote the points of the \(t\)-plane to which the vertices of the quadrilateral are mapped.

If we are to apply the method developed in § 14 to determine \(\eta\), in this particular case we have \(\varphi(t) = 1\), \(\chi(t) = \Delta(t)\), and hence \(v = \frac{u}{C}\) and
\[
k_1 = \sqrt{\frac{dv}{d\eta}}, \quad k_2 = \eta\sqrt{\frac{dv}{d\eta}}.
\]
The functions \(k_1\) and \(k_2\) satisfy the differential equation
\[
k_1\frac{dk_2}{dv} - k_2\frac{dk_1}{dv} = 1
\]
and are particular integrals of the second-order differential equation
\[
\begin{aligned}
\frac{4}{k}\frac{d^2k}{dv^2} &= \frac{(\alpha\alpha - \frac{1}{4})\Delta'(a)}{t-a} + \frac{(\beta\beta - \frac{1}{4})\Delta'(b)}{t-b}\\
&\quad + \frac{(\gamma\gamma - \frac{1}{4})\Delta'(c)}{t-c} + \frac{(\delta\delta - \frac{1}{4})\Delta'(d)}{t-d} + h.
\end{aligned}
\]
The function \(F(t)\) of § 14 is of the second degree here, but the coefficients of \(t^2\) and \(t\) are zero, so \(h\) is a constant. In the last equation we must introduce \(t\) as the independent variable on the left, and we get
\begin{gather*}
\frac{4}{k}\left(\Delta(t)\frac{d^2k}{dt^2} + \frac{1}{2}\Delta'(t)\frac{dk}{dt}\right) \tag*{(\textit{h})}\\
= \frac{(\alpha\alpha - \frac{1}{4})\Delta'(a)}{t-a} + \frac{(\beta\beta - \frac{1}{4})\Delta'(b)}{t-b} + \frac{(\gamma\gamma - \frac{1}{4})\Delta'(c)}{t-c} + \frac{(\delta\delta - \frac{1}{4})\Delta'(d)}{t-d} + h
\end{gather*}
as the second-order differential equation that \(k\) must satisfy.

Once \(x\), \(y\), and \(z\) have actually been expressed as functions of \(t\), the solution still contains 16 undetermined real constants: the four quantities \(a\), \(b\), \(c\), and \(d\), three of which can be chosen arbitrarily as above, the four quantities \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\), the quantity \(h\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0343}{XVII}{327}\WHead{R}{327}{for a Given Boundary.}}%
\Folio{R-0343}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0343}{327}}%
as well as 6 real constants in the expression for \(\eta\), a constant factor in \(du\), and one additive constant each in \(x\), \(y\), and \(z\). To determine these 16 quantities there are 16 equations of condition: 4 equations stating that the four boundary lines in the \(\eta\)-plane map to great circles on the sphere, and 12 equations stating that \(x\), \(y\), and \(z\) have given values at the 4 vertices.

In the particular case of a regular tetrahedron, the mapping onto the sphere gives a regular quadrilateral in which every angle is \(= \frac{2}{3}\pi\). The diagonals bisect one another and are perpendicular to each other. The points on the surface of the sphere diametrically opposite the vertices are the corners of a congruent quadrilateral. Between the two lie four quadrilaterals also congruent to the original one, each having two vertices in common with the original and two with the opposite one. These six quadrilaterals cover the surface of the sphere once. Thus \(\frac{du}{d\log\eta}\) will be an algebraic function of \(\eta\).

We can extend the minimal surface we are looking for continuously beyond its original boundary by turning it through \(180^0\) about each of its boundary lines as an axis. Along such a boundary line the original surface and its continuation then have the same normals. If we repeat the construction on the new parts of the surface, the original surface can be extended as far as we please. But whichever continuation we consider, it is always mapped onto one of the six congruent quadrilaterals on the sphere. The images of two parts of the surface have a side in common or lie opposite one another, according as the parts of the surface themselves meet along a boundary line or lie along opposite boundary lines of an intervening part of the surface. In the latter case the parts of the surface in question can be brought into coincidence by a translation. Hence \(\left(\frac{du}{d\log\eta}\right)^2\) must remain unchanged when \(\eta\) is replaced by \(-\frac{1}{\eta}\).

If we place the pole \((\eta = 0)\) at the center of a quadrilateral and take the initial meridian through the midpoint of a side, then at the vertices of this quadrilateral we have
\[
\eta = \mathrm{tg}\,\frac{c}{2}\,e^{\pm\frac{\pi i}{4}}, \quad \mathrm{tg}\,\frac{c}{2}\,e^{\pm\frac{3\pi i}{4}}\Sic{62}
\]
and
\[
\mathrm{tg}\,\frac{c}{2} = \frac{\sqrt{3}-1}{\sqrt{2}}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0344}{XVII}{328}\WHead{L}{328}{XVII. On the Surface of Least Area}}%
\Folio{R-0344}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0344}{328}}%
\noindent Points with opposite values of \(\eta\) have the same \(x\)-coordinate. Thus \(\left(\frac{du}{d\log\eta}\right)^2\) must remain unchanged when \(\eta\) is replaced by \(-\eta\). This gives
\[
\left(\frac{du}{d\log\eta}\right)^2 = \frac{C_1}{\sqrt{\eta^4 + \eta^{-4} + 14}}.
\]

The constant \(C_1\) must be real for \(du^2\) to have real values on the boundary.

There is another way to reach the same result. The substitution
\[
\left\{\frac{\eta^2 + \eta^{-2} - 2\sqrt{3}\,i}{\eta^2 + \eta^{-2} + 2\sqrt{3}\,i}\right\}^3 = \left(\frac{t^2-1}{t^2+1}\right)^2
\]
gives a mapping onto a region of the \(t\)-plane bounded by a closed curve with continuous curvature everywhere. The calculation shows that \(d\log t\) is purely imaginary on the boundary. Consequently the image of the boundary in the \(t\)-plane is a circle centered at \(t = 0\). The radius of this circle is \(= 1\). The vertices
\[
\eta = \pm\,\mathrm{tg}\,\frac{c}{2}\,e^{\frac{\pi i}{4}}
\]
correspond to \(t = \pm 1\), and the vertices
\[
\eta = \pm\,\mathrm{tg}\,\frac{c}{2}\,e^{\frac{-\pi i}{4}}
\]
to \(t = \pm i\). If, at any one of these four points, we pass from one boundary line to the next through the interior of the minimal surface, the argument of \(dt\) changes by \(\pi\). Hence, as in § 13, we can set here too
\[
\frac{du}{dt} = \frac{C_2}{\sqrt{(t^2-1)(t^2+1)}},
\]
and \(C_2^2\) must be purely imaginary if \(du^2\) is to be real on the boundary. We find \(C_1 = 3\sqrt{3}\,C_2^2\,i\).

This expression agrees with the one previously given for \(\left(\frac{du}{d\log\eta}\right)^2\)\Sic{63}. To simplify it further, take
\[
\left(\frac{t^2-1}{t^2+1}\right)^2 = \omega^3, \quad \eta^2 + \eta^{-2} = 2\lambda
\]
and note that
\[
\left(\frac{du}{d\log\eta}\right)^2 d\log\eta = \left(\frac{du}{d\lambda}\right)^2\frac{d\lambda}{d\log\eta}\,d\lambda.
\]
A very simple calculation then gives%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0345}{XVII}{329}\WHead{R}{329}{for a Given Boundary.}}%
\Folio{R-0345}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0345}{329}}%
\begin{align*}
X &= -i\int\left(\frac{du}{d\log\eta}\right)^2 d\log\eta = C\int\frac{d\omega}{\sqrt{\omega(1-\varrho\omega)(1-\varrho^2\omega)}},\\
Y &= -\frac{i}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta - \frac{1}{\eta}\right)d\log\eta = C\varrho^2\int\frac{d\omega}{\sqrt{\omega(1-\omega)(1-\varrho^2\omega)}}, \tag*{(\textit{i})}\\
Z &= -\frac{1}{2}\int\left(\frac{du}{d\log\eta}\right)^2\left(\eta + \frac{1}{\eta}\right)d\log\eta = C\varrho\int\frac{d\omega}{\sqrt{\omega(1-\omega)(1-\varrho\omega)}},
\end{align*}
where \(\varrho = -\frac{1}{2}(1 - i\sqrt{3})\) denotes a cube root of unity. The real constant \(C = \frac{1}{8}C_1\) is determined by the given length of the edges of the tetrahedron.

\begin{center}
19.
\end{center}

Finally we shall treat the problem of the minimal surface when the boundary consists of two arbitrary circles lying in parallel planes. In this case we do not know the direction of the normal on the boundary. So the boundary cannot be mapped onto the sphere either. But we reach the solution by assuming that all plane sections parallel to the planes of the boundary circles are circles. And we shall see that under this assumption the minimality condition can be satisfied.

If we take the \(x\)-axis perpendicular to the planes of the boundary circles, then the equation of the curve of intersection in a parallel plane is
\[
F = y^2 + z^2 + 2\alpha y + 2\beta z + \gamma = 0, \tag*{(\textit{k})}
\]
and \(\alpha\), \(\beta\), and \(\gamma\) are to be determined as functions of \(x\). For short, set
\[
\sqrt{\left(\frac{\partial F}{\partial x}\right)^2 + \left(\frac{\partial F}{\partial y}\right)^2 + \left(\frac{\partial F}{\partial z}\right)^2} = \frac{1}{n},
\]
so that
\[
\cos r = n\frac{\partial F}{\partial x},\ \sin r\cos\varphi = n\frac{\partial F}{\partial y},\ \sin r\sin\varphi = n\frac{\partial F}{\partial z}.
\]
The minimality condition can then be put in the form
\[
\frac{\partial\left(n\frac{\partial F}{\partial x}\right)}{\partial x} + \frac{\partial\left(n\frac{\partial F}{\partial y}\right)}{\partial y} + \frac{\partial\left(n\frac{\partial F}{\partial z}\right)}{\partial z} = 0,
\]
or, on carrying out the differentiation,
\begin{gather*}
4\frac{\partial^2F}{\partial x^2}(F + \alpha^2 + \beta^2 - \gamma) + 4\frac{\partial F}{\partial x}\frac{\partial F}{\partial x} - 4\frac{\partial F}{\partial x}\frac{\partial}{\partial x}(F + \alpha^2 + \beta^2 - \gamma)\\
+ 4\cdot 2(F + \alpha^2 + \beta^2 - \gamma) = 0.
\end{gather*}

If we write \(\alpha^2 + \beta^2 - \gamma = -q\) and note that \(F = 0\), the last equation becomes%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0346}{XVII}{330}\WHead{L}{330}{XVII. On the Surface of Least Area}}%
\Folio{R-0346}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0346}{330}}%
\[
q\frac{\partial^2 F}{\partial x^2} - \frac{\partial F}{\partial x}\frac{\partial q}{\partial x} + 2q = 0 \tag*{(\textit{l})}
\]
and, on integrating once, gives
\[
\frac{1}{q}\frac{\partial F}{\partial x} + 2\int\frac{dx}{q} + \text{const.} = 0\,.
\]
The constant of integration is independent of \(x\). If, on the other hand, we take \(\int\frac{dx}{q}\) to be independent of \(y\) and \(z\), the constant of integration must be a linear function of \(y\) and \(z\), since \(\frac{1}{q}\frac{\partial F}{\partial x}\) is such a function. So we have
\[
\frac{1}{q}\frac{\partial F}{\partial x} + 2\int\frac{dx}{q} + 2ay + 2bz + \text{const.} = 0\,.
\]
Comparing this with the result of differentiating \(F\) directly, namely
\[
\frac{\partial F}{\partial x} = 2y\frac{d\alpha}{dx} + 2z\frac{d\beta}{dx} + \frac{d\gamma}{dx},
\]
we find
\[
\frac{d\alpha}{dx} = -aq,\quad \frac{d\beta}{dx} = -bq,
\]
and, on setting \(\int q\,dx = m\), we get
\[
\alpha = -am + d,\quad \beta = -bm + e\,.
\]
We therefore have
\[
\begin{aligned}
\frac{\partial F}{\partial x} &= -2aqy - 2bqz + \frac{d\gamma}{dx},\\
\frac{\partial^2 F}{\partial x^2} &= -2ay\frac{dq}{dx} - 2bz\frac{dq}{dx} + \frac{d^2\gamma}{dx^2},
\end{aligned}
\]
and these expressions are to be substituted into equation (\(l\)). After cancellation we get
\[
q\frac{d^2\gamma}{dx^2} - \frac{dq}{dx}\frac{d\gamma}{dx} + 2q = 0,
\]
an equation that can be simplified further if we note that
\[
\begin{gathered}
\gamma = q + \alpha^2 + \beta^2 = q + f(m) = \frac{dm}{dx} + f(m),\\
f(m) = (a^2 + b^2)m^2 - 2(ad + be)m + d^2 + e^2.
\end{gathered}
\]

Taking \(\frac{d\gamma}{dx}\) and \(\frac{d^2\gamma}{dx^2}\) from this, we find that the differential equation expressing the minimality condition becomes the following:
\[
q\frac{d^2q}{dx^2} - \left(\frac{dq}{dx}\right)^2 + 2q + 2(a^2 + b^2)q^3 = 0\,. \tag*{(\textit{m})}
\]

To carry out the integration, set \(\frac{dq}{dx} = p\) and take%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0347}{XVII}{331}\WHead{R}{331}{for a Given Boundary.}}%
\Folio{R-0347}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0347}{331}}%
\(q\) as the independent variable. This gives a first-order linear differential equation for \(p^2\) as a function of \(q\), namely
\[
\tfrac{1}{2}q\frac{d(p^2)}{dq} - p^2 + 2q + 2(a^2 + b^2)q^3 = 0,
\]
or
\[
\frac{q^2d(p^2) - p^2d(q^2)}{q^4} = -\left(\frac{4}{q^2} + 4(a^2 + b^2)\right)dq.
\]
The integral is
\[
\frac{p^2}{q^2} = \frac{4}{q} - 4(a^2 + b^2)q + 8c. \tag*{(\textit{n})}
\]
Replacing \(p\) here by \(\frac{dq}{dx}\) again gives
\[
\begin{aligned}
dx &= \frac{dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}},\\
dm &= \frac{q\,dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}}.
\end{aligned}
\]
Thus we find
\begin{align*}
x &= \int\frac{dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}},\\
m &= \int\frac{q\,dq}{2\sqrt{q + 2cq^2 - (a^2 + b^2)q^3}}, \tag*{(\textit{o})}\\
y &= am - d + \sqrt{-q}\cos\psi,\\
z &= bm - e + \sqrt{-q}\sin\psi.
\end{align*}
We have now expressed \(x\), \(y\), and \(z\) as functions of two real variables \(q\) and \(\psi\). Apart from algebraic terms, the expressions are elliptic integrals with upper limit \(q\). By the general method developed above, we would have found \(x\), \(y\), and \(z\) as sums of two conjugate functions of two conjugate complex variables. This suggests that, with the help of the addition theorems for elliptic functions, each of these complex expressions can be combined into a single integral expression in the variable \(q\).

And this is easy to confirm. In fact, from the formulas for the direction coordinates \(r\) and \(\varphi\) of the normal, we have
\[
\frac{\eta}{\eta'} = e^{2\varphi i} = \frac{\frac{\partial F}{\partial y} + \frac{\partial F}{\partial z}i}{\frac{\partial F}{\partial y} - \frac{\partial F}{\partial z}i} = \frac{y + zi + \alpha + \beta i}{y - zi + \alpha - \beta i} = e^{2\psi i}.
\]
Combining this with the equation defining \(q\), namely
\[
(y + zi + \alpha + \beta i)(y - zi + \alpha - \beta i) = -q,
\]
gives%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0348}{XVII}{332}\WHead{L}{332}{XVII. On the Surface of Least Area}}%
\Folio{R-0348}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0348}{332}}%
\[
\begin{aligned}
(y + zi) + (\alpha + \beta i) &= (-q)^{\frac{1}{2}}\eta^{\frac{1}{2}}\eta'^{-\frac{1}{2}},\\
(y - zi) + (\alpha - \beta i) &= (-q)^{\frac{1}{2}}\Sic{64}\eta^{-\frac{1}{2}}\eta'^{\frac{1}{2}}.
\end{aligned}
\]

Further, we have
\[
\mathrm{cotg}\,r = \frac{\frac{\partial F}{\partial x}}{\sqrt{\left(\frac{\partial F}{\partial y}\right)^2 + \left(\frac{\partial F}{\partial z}\right)^2}} = \frac{1}{2\sqrt{-q}}\{p - 2aq(y + \alpha) - 2bq(z + \beta)\},
\]
or
\[
\frac{1}{\sqrt{\eta\eta'}} - \sqrt{\eta\eta'} = \frac{\cos\frac{r^2}{2}\OldSquare{} - \sin\frac{r^2}{2}}{\sin\frac{r}{2}\cos\frac{r}{2}} = \frac{1}{\sqrt{-q}}\{p - 2aq(y + \alpha) - 2bq(z + \beta)\}.
\]
On the right we must replace \(y + \alpha\) and \(z + \beta\) by the expressions in \(\eta\) and \(\eta'\) just found. The equation then becomes
\[
\begin{aligned}
\frac{p}{q} = (-q)^{\frac{1}{2}}&\left[(a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} + (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\right]\\
&\qquad + (-q)^{-\frac{1}{2}}\left(\sqrt{\eta\eta'} - \frac{1}{\sqrt{\eta\eta'}}\right).
\end{aligned}
\]
If we square both sides of this equation and substitute for \(\frac{p^2}{q^2}\) its value from (\(n\)), after simplification we get
\[
\begin{aligned}
&(-q)\left[(a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} - (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\right]^2 + \frac{1}{(-q)}\left[\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\right]^2\\
&= 8c - 2(a + bi)\left(\eta' - \frac{1}{\eta}\right) - 2(a - bi)\left(\eta - \frac{1}{\eta'}\right).
\end{aligned}
\tag*{(\textit{p})}
\]
The equation we have thus found, which gives the relation between \(q\), \(\eta\), and \(\eta'\), can be taken as the integral of a differential equation for \(\eta\) and \(\eta'\), with \(q\) as the constant of integration. Direct differentiation gives the differential equation in the following form:
\[
\begin{aligned}
0 = {}&\frac{d\eta}{\eta}\biggl[\frac{1}{\sqrt{-q}}\biggl(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\biggr)\\
&\qquad\qquad - \sqrt{-q}\biggl((a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} - (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\biggr)\biggr]\\
+{}&\frac{d\eta'}{\eta'}\biggl[\frac{1}{\sqrt{-q}}\biggl(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\biggr)\\
&\qquad\qquad + \sqrt{-q}\biggl((a + bi)\left(\frac{\eta'}{\eta}\right)^{\frac{1}{2}} - (a - bi)\left(\frac{\eta}{\eta'}\right)^{\frac{1}{2}}\biggr)\biggr].
\end{aligned}
\]
But with the help of the undifferentiated equation (\(p\)), we can express the factors of \(\frac{d\eta}{\eta}\) and \(\frac{d\eta'}{\eta'}\) in another way. We need only complete the square on the left-hand side%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0349}{XVII}{333}\WHead{R}{333}{for a Given Boundary.}}%
\Folio{R-0349}{Works\enspace / \enspace XVII}{rie-contents}{\PrintNumber{R-0349}{333}}%
of (\(p\)) in two ways, adding the missing double product with a plus sign in one case and a minus sign in the other. This gives
\[
\begin{aligned}
&\frac{1}{\sqrt{-q}}\left(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\right) + \sqrt{-q}\left((a + bi)\sqrt{\frac{\eta'}{\eta}} - (a - bi)\sqrt{\frac{\eta}{\eta'}}\right)\\
&\qquad\qquad = \pm 2\sqrt{\left[2c + (a + bi)\frac{1}{\eta} - (a - bi)\eta\right]},\\
&\frac{1}{\sqrt{-q}}\left(\sqrt{\eta\eta'} + \frac{1}{\sqrt{\eta\eta'}}\right) - \sqrt{-q}\left((a + bi)\sqrt{\frac{\eta'}{\eta}} - (a - bi)\sqrt{\frac{\eta}{\eta'}}\right)\\
&\qquad\qquad = \pm 2\sqrt{\left[2c + (a - bi)\frac{1}{\eta'} - (a + bi)\eta'\right]}.
\end{aligned}
\]
Taking the square roots with the same signs, we put the differential equation in the form
\[
\begin{aligned}
0 = {}&\frac{d\eta}{2\eta\sqrt{2c + (a + bi)\frac{1}{\eta} - (a - bi)\eta}}\\
+{}&\frac{d\eta'}{2\eta'\sqrt{2c + (a - bi)\frac{1}{\eta'} - (a + bi)\eta'}}.
\end{aligned}
\tag*{(\textit{q})}
\]
In algebraic form, its integral is expressed by equation (\(p\)) or, what amounts to the same thing, by the two equations
\begin{align*}
&\begin{aligned}[b]
\frac{1}{\sqrt{-q}}(1 + \eta\eta') &= \sqrt{\eta'[(a + bi) + 2c\eta - (a - bi)\eta^2]}\\
&{}+ \sqrt{\eta[(a - bi) + 2c\eta' - (a + bi)\eta'^2]},
\end{aligned} \tag*{(\textit{r})}\\
&\begin{aligned}[t]
\sqrt{-q}\bigl((a + bi)\eta' - (a - bi)\eta\bigr) &= \sqrt{\eta'[(a + bi) + 2c\eta - (a - bi)\eta^2]}\\
&{}- \sqrt{\eta[(a - bi) + 2c\eta' - (a + bi)\eta'^2]}.
\end{aligned}
\end{align*}
In transcendental form the integral reads
\[
\begin{aligned}
\text{const.} = {}&\int\frac{d\eta}{2\sqrt{\eta[(a + bi) + 2c\eta - (a - bi)\eta^2]}}\\
+{}&\int\frac{d\eta'}{2\sqrt{\eta'[(a - bi) + 2c\eta' - (a + bi)\eta'^2]}},
\end{aligned}
\tag*{(\textit{s})}
\]
and the constant of integration can be expressed as
\[
\text{const.} = \int\frac{dq}{2\sqrt{q[1 + 2cq - (a^2 + b^2)q^2]}},
\]
as follows easily from equation (\(r\)) if we take \(\eta\) or \(\eta'\) to be constant, specifically \(= 0\). We recognize in this the addition theorem for elliptic integrals of the first kind.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0350,level=1]{Notes to XVII}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0350}{XVII-Notes}{334}\WHead{N}{}{}}%
\Folio{R-0350}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0350}{334}}%
\begin{center}
{\large\textls{Notes.}}
\end{center}

The first edition of the paper on surfaces of least area, which Hattendorff published in the Abhandlungen der Gesellschaft der Wissenschaften zu Göttingen for 1867, opened with a historical discussion. This was not by Riemann, so it was left out as early as the first edition of these collected works, with the agreement of Hattendorff, who sadly died young. It has not been included in the second edition either. It should be mentioned, though, that at about the same time as Riemann, Weierstrass carried out investigations on surfaces of least area, the results of which first appeared in the Monatsberichte der Berliner Akademie for October and December 1866. Weierstrass's work prompted the further investigations of H. A. Schwarz, the first account of which was given in the Monatsberichte der Berliner Akademie for April 1865. The prizewinning paper “Bestimmung einer speciellen Minimalfläche” was published in full in 1871. Among other things, it carries the problem treated in Art. 18 of Riemann's paper, that of the minimal surface bounded by a regular skew quadrilateral, as far as actually giving an equation relating the coordinates \(x\), \(y\), \(z\) of the surface. Another prize essay that follows directly on Riemann's work should also be mentioned: Arthur Schondorff's “Ueber die Minimalfläche, deren Begrenzung von einem doppelt-gleichschenkligen räumlichen Viereck gebildet wird,” awarded a prize by the Faculty of Philosophy at Göttingen in 1867.

Riemann's paper is reprinted here, with a few necessary changes, in Hattendorff's last revision. In the notes that follow I give some explanations and additions, for which I have gratefully drawn on communications and suggestions from H. A. Schwarz.

(1) (On page 307.) Here we must bear in mind that, by (3) and (4),
\[
2\frac{dy}{d\eta} = \left(\eta - \frac{1}{\eta}\right)\frac{dX}{d\eta},\quad 2i\frac{dz}{d\eta} = \left(\eta + \frac{1}{\eta}\right)\frac{dX}{d\eta}
\]
are functions of \(\eta\) alone, and that \(Y\) and \(Z\) can therefore also be considered functions of \(\eta\) alone. \(Y'\) and \(Z'\) are then the conjugate functions, which depend only on \(\eta'\).

(2) (On page 311.) For infinitely small values of \(\eta\) (and hence of \(r\) as well), (1) and (2) give
\[
\begin{aligned}
\frac{dx}{dy} &= -\sin r\,\cos\varphi, & \frac{d\mathfrak{x}}{dy} &= -\sin r\,\sin\varphi,\\
\frac{dx}{dz} &= -\sin r\,\sin\varphi, & \frac{d\mathfrak{x}}{dz} &= \sin r\,\cos\varphi,
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0351}{XVII-Notes}{335}\WHead{R}{335}{Notes.}}%
\Folio{R-0351}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0351}{335}}%
\noindent and hence
\[
\begin{gathered}
\frac{dx}{dy} = -\frac{d\mathfrak{x}}{dz},\quad \frac{dx}{dz} = \frac{d\mathfrak{x}}{dy},\\
\frac{d^2x}{dy^2} + \frac{d^2x}{dz^2} = 0\,.
\end{gathered}
\]
It follows that \(2X = x + i\mathfrak{x}\) is a function of \(y - iz\); thus \(2Y\) too is a function of \(y - iz\). Now since \(y\) is the real part of \(2Y\), it follows for infinitely small \(\eta\), if a purely imaginary additive constant in \(Y\) is suitably chosen, that
\[
2Y = y - iz.
\]
If we now also choose the purely imaginary additive constant in \(X\) so that \(X\) vanishes with \(\eta\), we get the expansions used below.

(3) (On page 313.) If the angle \(\alpha = 0\), so that two straight boundary lines become parallel, the following take the place of these expansions:
\[
\begin{aligned}
Y &= -\frac{iA}{2\pi}\log\eta + \text{c. f.},\\
\left(\frac{du}{d\eta}\right)^2 &= -\frac{A}{\pi\eta} + \text{c. f.},\\
X &= -\frac{iA}{\pi}\,\eta + \text{c. f.}
\end{aligned}
\]

(4) (On page 320.) The key to Art. 14 is to be found in the developments in fragment XXVI\Sic{65}. The problem of finding \(\eta\) as a function of \(t\) is one of conformal mapping: a figure in the \(\eta\)-plane bounded by circular arcs is to be mapped onto the positive \(t\)-half-plane.

If we set
\[
y_1 = \sqrt{\frac{dt}{d\eta}},\quad y_2 = \eta\sqrt{\frac{dt}{d\eta}},
\tag*{(1)}
\]
then by the fragment just mentioned
\[
\frac{1}{y_1}\frac{d^2y_1}{dt^2} = \frac{1}{y_2}\frac{d^2y_2}{dt^2} = \sigma
\]
is a rational function of \(t\) that takes real values for real values of \(t\), and \(y_1\) and \(y_2\) are two particular solutions of the linear differential equation
\[
\frac{d^2y}{dt^2} = \sigma y\,;
\tag*{(2)}
\]
\(\eta\) is the quotient of two particular solutions of this equation. We can transform the equation by multiplying \(y_1\) and \(y_2\) by one and the same factor, without losing the property that the quotient of two particular solutions gives the function \(\eta\). If, taking \(f\) for the moment to be an arbitrary function of \(t\), we set
\[
k = yf^{-\frac{1}{4}},
\tag*{(3)}
\]
we get for \(k\) the differential equation
\[
f\frac{d^2k}{dt^2} + \frac{1}{2}f'(t)\,\frac{dk}{dt} = k\,\varPhi(t),
\tag*{(4)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0352}{XVII-Notes}{336}\WHead{L}{336}{Notes.}}%
\Folio{R-0352}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0352}{336}}%
\noindent where
\[
\varPhi(t) = \sigma f - \frac{1}{16f}[4ff''(t) - 3f'(t)^2],
\tag*{(5)}
\]
so that if \(f\) is a rational function of \(t\), the same holds for \(\varPhi\).

We get the formulas of Art. 14 if we take \(f(t)\) to be the polynomial of the \((2\nu - 4)\)th degree
\[
f(t) = \varPi(t-a)\;\varPi(t-a')\;\varPi(t-b)\;\varPi(t-c)\;\varPi(t-e)^2,
\]
and examining the discontinuities gives
\[
\varPhi(t) = \frac{1}{4}\,\Wsum\,\frac{\left(\gamma\gamma - \frac{1}{4}\right)f'(g)}{t-g} + F(t),
\tag*{(6)}
\]
where \(F(t)\) is a polynomial of degree \(2\nu - 6\) with real coefficients. To find the coefficients of the two highest powers in the function \(F(t)\) in a different way from the text, note that if \(t = \infty\) is an ordinary point of the surface, the expansion of \(\dfrac{d\eta}{dt}\) in descending powers of \(t\) begins with \(t^{-2}\), and consequently the expansion of \(k_1\) begins with \(t^{-\frac{\nu}{2}+2}\).

It must therefore be possible to integrate differential equation (4) by a series of the following form:
\[
k = \sum_{0,\infty}^{i} c_i t^{-\frac{\nu}{2}+2-i}.
\]
We must substitute this into (4) to get recursion formulas for calculating the coefficients \(c_i\) successively. If we set
\[
\begin{aligned}
\varPhi(t) &= \sum^{i} h_i t^{2\nu-6-i},\\
f(t) &= \sum^{i} a_i t^{2\nu-4-i},
\end{aligned}
\]
then from (4) we get
\[
\begin{aligned}
&\qquad\sum a_i t^{-i}\,\sum c_i\left(2 - \frac{\nu}{2} - i\right)\left(1 - \frac{\nu}{2} - i\right)t^{-i}\\
&+\frac{1}{2}\sum a_i(2\nu - 4 - i)t^{-i}\,\sum c_i\left(2 - \frac{\nu}{2} - i\right)t^{-i}\\
&=\sum c_i t^{-i}\,\sum h_i t^{-i}.
\end{aligned}
\]
Equating the terms independent of \(t\) gives
\[
h_0 = \left(2 - \frac{\nu}{2}\right)\left(\frac{\nu}{2} - 1\right),
\]
and comparing the terms containing \(t^{-1}\) gives
\[
h_1 = a_1\left(1 - \frac{\nu}{4}\right)(\nu - 3).
\]
\(c_0\) and \(c_1\) cannot be determined, and comparing the higher terms gives the coefficients \(c_2\), \(c_3\), \Wdots{3}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0353}{XVII-Notes}{337}\WHead{R}{337}{Notes.}\WSig{\textsc{Riemann's} collected mathematical works.}{22}}%
\Folio{R-0353}{Works\enspace / \enspace XVII, notes}{rie-contents}{\PrintNumber{R-0353}{337}}%
In much the same way we can also find the equations of condition corresponding to the points \(a, a', b\) mentioned in the note to Art. 14.

In fact, if we set \(\tau = t - a\), \(t - a'\), \(t - b\), it must be possible to integrate differential equation (4) by a series of the form
\[
k = \sum_{0,\infty}^{s} c_s\,\tau^{-\frac{3}{4}+s}.
\]
Now if
\[
\varPhi = \sum l_s\,\tau^{s-1},\quad f = \sum a_s\,\tau^{s+1},
\]
then differential equation (4) gives
\[
\begin{gathered}
\sum a_s\,\tau^s\,\sum c_s\left(s - \frac{3}{4}\right)\left(s - \frac{7}{4}\right)\tau^s + \frac{1}{2}\sum a_s(s+1)\,\tau^s\sum c_s\left(s - \frac{3}{4}\right)\tau^s\\
= \sum c_s\,\tau^s\,\sum l_s\,\tau^s.
\end{gathered}
\tag*{(7)}
\]
Comparing the terms independent of \(\tau\) gives, in agreement with formula (6),
\[
l_0 = \frac{15}{16}\,a_0\Sic{66}\,,
\]
and the next two powers of \(\tau\) give
\[
\begin{gathered}
c_1\left(l_0 + \frac{1}{16}\,a_0\right)\Sic{67} + c_0\left(l_1 - \frac{9}{16}\,a_1\right)\Sic{68} = 0\\
c_1\left(l_1 - \frac{1}{16}\,a_1\right)\Sic{69} + c_0\left(l_2 - \frac{3}{16}\,a_2\right)\Sic{70} = 0\,,
\end{gathered}
\]
from which, by eliminating \(c_0\) and \(c_1\), we get a relation among \(l_0\), \(l_1\), and \(l_2\). \(c_2\) cannot be determined from (7). The higher terms determine the coefficients \(c_{3}\), \(c_4\)\Wdots{3}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0354,level=1]{XVIII. The mechanics of the ear}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0354}{XVIII}{338}\WHead{N}{}{}}%
\Folio{R-0354}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0354}{338}}%
\begin{center}
{\Large XVIII.}

\medskip
{\large Mechanics of the ear.}

(From Henle and Pfeuffer's Zeitschrift für rationelle Medicin, third series, vol. 29.)\WMark{*)}\PrintNote{R-0354-1}{338}{\WMark{*)}\, The great mathematician, whom an early death took from our university and from science, was occupied in the last months of his life with the theory of the organ of hearing; the new theory of the sensations of tone, founded by \textls{Helmholtz}, had led him to it. What was found written on this among his papers, and is published here, admittedly touches only a small and less essential part of the task. But publishing this fragment is undoubtedly justified by the importance of the author, and by the value of what he says and of the example he gives of treating the subject methodically. The author left the first section and most of the second in fair copy. The end of the second, from the last paragraph on p. 348, was put together from scattered sheets and sentences in which R. used to write down his first drafts. The remark in which he declares himself against \textls{Helmholtz}'s theory of the movements of the ear would have become intelligible only once he had worked it out himself. What \textls{Riemann} said in conversation suggests that the difference between their views would not have shown itself until they came to the problem of how the vibrations of sound are transmitted to the organs of the cochlea, and that R. regarded the mathematical problem to be solved there as a hydraulic one. \hfill \textls{Schering. Henle.}}

\medskip
\textbf{1. On the method to be employed in the physiology of the more delicate sense organs.}
\end{center}

Besides the general laws of nature, the physiology of a sense organ needs two foundations of its own: a psychophysical one, in which we establish from experience what the organ does, and an anatomical one, in which we investigate its structure.

There are accordingly two ways to come to know its functions. We can either start from the structure of the organ and try to determine from it the laws by which its parts interact and the effect of external influences,

or we can start from what the organ does and try to explain it.

In the first we infer the effects from given causes; in the second we look for the causes of given effects.

With \textls{Newton} and \textls{Herbart}, we may call the first way synthetic and the second analytic.

\begin{center}
\textls{Synthetic path.}
\end{center}

The first way comes most naturally to the anatomist. As they investigate the individual parts of the organ, they are led%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0355}{XVIII}{339}\WHead{R}{339}{XVIII. Mechanics of the Ear.}\WSig{}{22*}}%
\Folio{R-0355}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0355}{339}}%
to ask, for each part, what influence it might have on the activity of the organ. This way could be followed with as much success in the physiology of the sense organs as in the physiology of the organs of movement, if we could determine the physical properties of the individual parts. But with microscopic objects, determining these properties from observations always remains more or less uncertain and in any case extremely inexact.

We are therefore forced to fill the gaps on grounds of analogy or teleology, and in doing so cannot avoid the greatest arbitrariness. For this reason the synthetic procedure in the physiology of the sense organs seldom leads to correct results, and in any case not to certain ones.

\begin{center}
\textls{Analytic path.}
\end{center}

In the second way we look for an explanation of what the organ does.

The work falls into three parts.

1. Finding a hypothesis that \textls{suffices} to explain what the organ does.

2. Investigating how far it is \textls{necessary} for the explanation.

3. Comparing it with experience in order to confirm or correct it.

I. One has to invent the instrument over again, as it were, and to that extent regard what the organ does as an end, and its creation as the means to that end. But the end is not conjectured; it is given by experience, and if we set aside the making of the organ, we can leave the concept of final causes entirely out of account.

For what the organ actually does we look for the explanation in its structure. In looking for this explanation, we must first analyze the task of the organ; this will bring out a series of secondary tasks, and only after we have satisfied ourselves \textls{that} they \textls{must} be accomplished do we try to infer from the structure of the organ \textls{how} they are accomplished.

II. But once we have arrived at an idea that is sufficient to explain the organ, we must not neglect to investigate how far it is \textls{necessary} for the explanation. We must carefully distinguish which assumptions are necessary without qualification, or rather as a consequence of unquestioned laws of nature, and%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0356}{XVIII}{340}\WHead{L}{340}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0356}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0356}{340}}%
which ways of conceiving things might be replaced by others, and set aside whatever has been added quite arbitrarily. Only in this way can we remove the ill effects of using analogies in the search for the explanation, and in this way we also make it much easier to test the explanation against experience (by formulating questions to be answered).

III. We can test the explanation against experience partly by using the conclusions it yields about what the organ does, and partly by using the physical properties its parts must be assumed to have in this explanation. As for what the organ does, a precise comparison with experience is extremely difficult, and in most cases we must confine the test of the theory to asking whether no result of an experiment or an observation contradicts it. The conclusions about the physical properties of the parts, on the other hand, can be of general significance and lead to advances in our knowledge of the laws of nature, as happened, for example, when \textls{Euler} looked for an explanation of the achromatism of the eye.

\WRule

For the two ways of investigating just contrasted, however, the terms synthetic and analytic apply only a potiori. Strictly speaking, neither a purely synthetic nor a purely analytic investigation is possible. For every synthesis rests on the result of an analysis that precedes it, and every analysis needs a synthesis to follow it if it is to be confirmed or corrected by experience. In the first procedure, the general laws of motion form the assumed result of an earlier analysis.

\WRule

The first, predominantly synthetic procedure must be rejected for the theory of the \textls{more delicate sense organs}, because the assumptions needed for it to apply are met too incompletely, while filling them out here by analogy and teleology remains entirely arbitrary.

In the second, predominantly analytic procedure, we cannot altogether do without the help of teleology and analogy either, but we can avoid arbitrariness in their use if we

1) confine the use of teleology to asking what means the organ uses to do what it \textls{actually} does, rather than asking what use each individual part of the organ has;%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0357}{XVIII}{341}\WHead{R}{341}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0357}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0357}{341}}%
2) do not go as far as \textls{Newton}, who would have us forgo the use of analogies (“inventing hypotheses”) altogether, but afterward single out the conditions that \textls{must} be met to explain what the organ does, and set apart from them the ideas that the use of analogy has suggested but that the explanation does not need.

Following these principles, then, the first thing we must do for our purposes is to establish what the organ of hearing does. With what acuity, delicacy, and fidelity the ear mediates the perception of sound, of its timbre and pitch, its intensity and direction, we must determine by observation and experiment as accurately as we possibly can.

I take these facts as known. In \textls{Helmholtz's} book “die Lehre von den Tonempfindungen als physiologische Grundlage für die Theorie der Musik,” one finds an account of the advances made recently in the exceedingly difficult task of establishing the facts about the perception of tones, advances made chiefly by \textls{Helmholtz} himself.

Since I often have to take issue with the conclusions that \textls{Helmholtz} draws from experiments and observations, I think I have all the more reason to say here at the outset how fully I recognize the great merits of his work on our subject. In my view, however, these lie not in his theories of the motions of the ear, but in his improvement of the empirical foundation for the theory of those motions.

I must likewise take the structure of the ear as known here, and ask the reader, if they will be so kind, to consult an illustrated handbook of anatomy if need be. The results of the latest research on the structure of the cochlea and of the ear as a whole are set out in the recently published third installment of the second volume of \textls{Henle's} Handbuch der Anatomie des Menschen.

My sole task here, as I see it, is to explain those psychophysical facts from these anatomical facts.

The parts of the ear that concern us are the tympanic cavity and the labyrinth, which consists of the vestibule, the semicircular canals, and the cochlea. We now proceed as follows: first we try to infer from the structure of these parts what each may contribute to what the ear does, but then, for each part in turn, we start again from the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0358}{XVIII}{342}\WHead{L}{342}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0358}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0358}{342}}%
task it has to perform and look first for the conditions that must be met for the task to be performed satisfactorily.

\begin{center}
\textbf{2. Tympanic cavity.}
\end{center}

It has long been recognized that the apparatus in the tympanic cavity amplifies the pressure of the air as it transmits it to the labyrinth fluid.

Following the principles developed above, we must now start from what experience tells us the organ does and derive the conditions that must be met in this transmission. They follow chiefly from the delicacy of the ear in perceiving timbre and from its great acuity, especially in the unimpaired ear of the savage and of the desert dweller. If by timbre we mean the quality of sound that is independent of its intensity and direction, then the apparatus plainly conveys it with complete fidelity if it transmits to the labyrinth fluid the \textls{change in air pressure, increased at every instant in a constant ratio}.

There is no harm in taking this to be the purpose of the apparatus, so long as we do not neglect at the same time to determine, from what the ear does, how far experience entitles us, that is, compels us, to assume that this purpose is actually fulfilled.

We shall do this in a moment, but first let us look for a mathematical expression for the character of the change in pressure on which timbre depends. The curve that represents the rate of change of pressure as a function of time completely determines the sound wave apart from its direction, and thus determines both the intensity and the timbre of the sound. Now if we take the logarithm of this rate instead of the rate itself, or, if we prefer, the logarithm of its square, we get a curve whose shape is independent of the direction and intensity of the sound but which completely determines its timbre and may therefore be called the “timbre curve.”

If the apparatus performed its task perfectly, the timbre curves of the labyrinth fluid would agree exactly with those of the air. Now the delicacy of the ear in perceiving timbre seems to us to justify the assumption that transmission alters the timbre curve only very slightly, and that the ratio between the simultaneous changes in pressure in the air and the labyrinth fluid therefore remains \textls{very nearly constant during a sound}.

A slow variation in this ratio is quite%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0359}{XVIII}{343}\WHead{R}{343}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0359}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0359}{343}}%
compatible with this, and is likely. Its only consequence would be that the ear varies in its estimate of sound intensity, an assumption that experience by no means rules out. If the timbre curve were appreciably altered, such delicacy of hearing as we see, for example, in the perception of slight differences in pronunciation seems to me scarcely conceivable. Admittedly, any direct judgment of the delicacy of timbre perception, and especially any estimate of the differences in the timbre curve that correspond to differences in timbre, always remains very subjective.

But a difference in timbre also helps us estimate the distance of the source of a sound. We can determine by calculation the mechanical cause of this difference in timbre, the change in the timbre curve as sound travels through the air.

We cannot pursue this any further here, however, and will ask only that the transmitting apparatus not cause gross distortions of timbre, although we believe its fidelity is much greater than is usually assumed.

I. The apparatus in the tympanic cavity (in its unimpaired state) is a mechanical apparatus whose sensitivity leaves anything we know of in mechanical apparatus miles behind.

Indeed, it is by no means unlikely that it faithfully transmits motions of sound so small that they could not be seen with a microscope.

To be sure, the mechanical energy of the faintest sounds the ear can still perceive can hardly be estimated directly; but from the law by which sound intensity falls off as sound spreads through the air, we can show that the ear perceives sounds whose mechanical energy is millions of times smaller than that of sounds of ordinary intensity.

For want of other observations free from sources of error, I appeal to \textls{Nicholson's} report that the calls of the Portsmouth sentries are clearly heard at night at Ryde on the Isle of Wight, 4 to 5 English miles away. If we consider what apparatus \textls{Colladon} needed to observe the propagation of sound in water, we will grant that there can be no question of any appreciable amplification of sound as it travels through water, and that here the mechanical energy of the sound does in fact decrease in inverse proportion to the square of the distance, and probably faster still. Since a distance of 4 to 5 miles is about 2000 times as great%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0360}{XVIII}{344}\WHead{L}{344}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0360}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0360}{344}}%
as a distance of 8 to 10 feet, the mechanical energy of the sound waves striking the tympanic membrane is here four million times smaller than at a distance of 8 to 10 feet from the sentry, and the motions are 2000 times smaller. We must grant that nothing whatever of ratios such as 1 to 1000 million or 1 to a thousand is perceived in the sensations of sound. On the evidence of more recent investigations into the relation between our mental estimate of sound intensities and the physical or mechanical measure of sound intensity, however, this is no objection at all to the results we have just reached. This dependence is probably of just the same kind as that of our estimate of the brightness or magnitude of the fixed stars on the mechanical energy of the light they send us. Here, as is well known, star gauges have led to the conclusion that the mechanical energy of the light decreases in a geometric progression as the magnitude of the fixed star increases in an arithmetic progression.

If, by analogy, we were to divide the sounds ranging from those of ordinary intensity to those just perceptible into sounds of the first to the eighth magnitude, the mechanical energy of sounds of the second magnitude would be about \({}^1/_{10}\), that of the third \({}^1/_{100}\), \Wdots{4}, and that of the eighth \({}^1/_{10{,}000000}\), one ten-millionth, as great as that of sounds of the first magnitude, and the amplitudes of the motions for sounds of the first, third, fifth, and seventh magnitudes would be in the ratio \(1:{}^1/_{10}:{}^1/_{100}:{}^1/_{1000}\).

In my discussion above of the sound waves that strike the ear, I stopped short of the tympanic membrane because some people assume that stronger sounds are damped (by tension in the tympanic membrane?). I must confess, however, that this opinion strikes me as an entirely arbitrary conjecture. When a loud bang threatens to injure the membranes of the labyrinth, protective devices may indeed come into play; but I find nothing at all in the character of auditory impressions analogous to the degree of illumination of the field of vision in the eye, and I cannot see at all how a continually varying reflex action of the M. tensor tympani could help us take in a piece of music accurately. In my view there is no reason at all to assume a different ratio between the motions of the air in front of the tympanic membrane and the motions of the footplate of the stapes for the sound at 10 feet from the sentry than at a distance of 20,000 feet; but even if we assume quite substantial variation in the tension of the tympanic membrane, this does not affect our conclusions. Now if the motions of the footplate of the stapes%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0361}{XVIII}{345}\WHead{R}{345}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0361}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0361}{345}}%
at a distance of 10 feet from the sentry are probably among those just visible to the naked eye, then at a distance of 20,000 feet the motions will be just perceptible at 2000\,times magnification.

II. If the tympanic apparatus is to transmit faithfully motions as small as experience shows that it does, the solid bodies it consists of must fit together with perfect exactness at the points where they are to act on one another; for plainly one body cannot impart motion to another whenever the distance separating them exceeds the amplitude of the motion.

Moreover, only a small part of the mechanical energy of the motion of sound may be lost to the labyrinth through work of other kinds, such as putting joint capsules and membranes under tension.

A loss of this kind is avoided because the free margin of the membrane of the vestibular window is extremely narrow. If this margin were wider, the oscillations of the footplate of the stapes would be almost entirely offset by oscillations of the margin, and there would be only a slight effect on the membranes of the cochlea and of the cochlear window.

Because this margin of the membrane is so narrow, its effect on the footplate of the stapes will differ greatly for the different positions of the footplate during the motion of sound. If this effect is not to distort timbre, then, we must assume that the elasticity of the membrane is very slight, and that the footplate of the stapes is brought into the right position of equilibrium not by the membrane but by other forces.

III. Since, for the ear to have the acuity that experience shows, the parts of the tympanic apparatus must fit together at all times with more than microscopic precision, devices to compensate for the expansion and contraction of bodies with heat seem quite indispensable. The changes in temperature within the tympanic cavity may be very small; but there can be no doubt that they occur. When the external temperature has been constant for long enough, the distribution of temperature in the human body follows nearly the law that the difference between the temperature at any point of the body and the temperature of the brain is proportional to the difference between the external temperature and the temperature of the brain. This law follows from \textls{Newton's} law and from the assumption that the coefficient of thermal conductivity and the specific heat are constant within the range of temperatures in question, an assumption that%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0362}{XVIII}{346}\WHead{L}{346}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0362}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0362}{346}}%
is probably nearly fulfilled. By this law we can infer the changes in temperature from the difference between the temperature of the tympanic cavity and that of the brain. Now although we cannot determine the temperature difference between the tympanic cavity and the brain, we can still conclude with great probability, on several grounds—the connections with the outside air through the external auditory canal and the auditory tube, and perhaps also the way the tympanic cavity is supplied with blood—that there is an appreciable temperature difference.

The petrous pyramid, on the other hand, since it contains the Can. caroticus, is probably very nearly at the temperature of the brain, and we must therefore assume that the inner lining of the tympanic cavity conducts and radiates heat very poorly.

It can hardly be claimed, to be sure, that the other bones surrounding the tympanic cavity are at as high a temperature as the brain or the pyramid. But they do contain substantial sources of heat in venous sinuses, large arteries and veins, and, like the pyramid, are protected by mucous membrane and periosteum against loss of heat by radiation into the tympanic cavity. We may therefore assume that their temperature is appreciably higher than that of the tympanic cavity.

Now if the external temperature falls, then by the law stated above the difference from the temperature of the brain will increase throughout the body in the same ratio (to twice what it was); as a result the tympanic cavity will cool appreciably while the surrounding bones cool only very slightly, and the auditory ossicles will contract appreciably while the walls of the tympanic cavity remain almost unchanged.

Beyond this—that when the external temperature falls, the auditory ossicles cool and contract much more than the walls of the tympanic cavity—there is probably not much we can establish about the effect of temperature on the tympanic apparatus, given that we know nothing at all about the thermal properties of its parts.

IV. I shall first try to determine what changes take place in the position of the auditory ossicles when the external temperature falls, so that all the parts of the apparatus meant to be in contact continue to fit together exactly. The part of the system of auditory ossicles whose connection to the wall of the tympanic cavity changes least is the incudotympanic articulation. Cooling reduces all distances in solid bodies, and thus also the distance of the incudostapedial joint from this%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0363}{XVIII}{347}\WHead{R}{347}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0363}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0363}{347}}%
articular surface. In the malleus, it is probably the upper end of the handle that allows the least displacement, at least parallel to the tympanic ring. Now since on cooling the distance from the incudotympanic articulation to the point of the upper handle of the malleus that is most fixed in the tympanic membrane remains nearly unchanged, while the distances of these points from the incudomalleolar joint both decrease, the angle at the incudomalleolar joint between the lines to these points must open a little wider.

With these two changes in the position of the auditory ossicles, the malleus turns a little in the direction anterior-medial-posterior and at the same time (to keep the small articular knob of the incus at the same height) very slightly in the direction anterior-superior-posterior. The long process of the malleus would then move upward and medially in the fissure if its position relative to the handle and head of the malleus stayed the same. But cooling makes it curve more and approach the handle of the malleus, so that during the change in temperature it probably moves just a little out of the fissure, and only gradually.

V. We have just set down the conditions that the position of the auditory ossicles probably satisfies so that they continue to fit together exactly without producing any appreciably uneven tension either in the margin of the membrane of the vestibular window or in the tympanic membrane. We now ask by what \textls{means} the auditory ossicles are put in the right position and kept there at all times. (This will usually be done by opposing forces that balance one another when the ossicle is in the right position and would drive it back there if it were moved out of it.)

We would clearly have to look for these means in the two muscles that regulate the position of the auditory ossicles, in the joint capsules, the ligaments, the folds of the mucous membrane, and the two membranes to which the auditory ossicles are joined. In looking for the causes of a given effect on the auditory ossicles, however, we often find that the effect can be produced in several ways, especially if we also take the folds of the mucous membrane into account. To find the most likely of these possibilities, we need first of all to get a rough idea of the elasticity and tension of the ligaments, membranes, etc., from anatomical investigations on fresh specimens, which I am unable to do. Yet we may also hope that by carefully working out the consequences of the various%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0364}{XVIII}{348}\WHead{L}{348}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0364}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0364}{348}}%
hypotheses, we will come across improbabilities in the false ones and thus rule them out.

For the present investigation it is useful to distinguish between the listening ear, adapted for accurate hearing, and the ear that is not listening, and on certain questions between the ear of a newborn and that of an adult. We distinguish the listening ear from the ear that is not listening by whether the pull of the M. tensor tympani presses the footplate of the stapes slightly against the labyrinth fluid, so that the pressure in the labyrinth fluid is a little greater than that in the air of the tympanic cavity; in this way the parts of the solid bodies whose contact is to be assured are pressed slightly against one another. Those, then, who think such a continual tension of the apparatus (with the possible exception of the tympanic membrane) unlikely may assume that as the temperature changes the auditory ossicles change their position through the action of the retaining and articular ligaments and the gradual change in the contraction of the muscles, without being pressed against one another, because we have found that only then is the exact fit of all the parts of the apparatus assured.

Our investigation then remains valid for the listening ear, deliberately set for accurate hearing, though there still remains the possibility that the ear (of someone awake?) is adapted all the time, even if perhaps to a lesser degree.

The apparatus of the auditory ossicles consists of a body made up of two parts (the malleus and incus) and able to rotate about an axis, and a piston (the stapes) that articulates with this body and presses on the fluid at the vestibular window. One end of the axis of rotation, the short process of the incus, is attached to the posterior wall of the tympanic cavity by the incudotympanic articulation; the other end, the long process of the malleus, is surrounded only by soft tissues and projects into a fissure between the upper anterior end of the tympanic ring and the petrous bone, and rests in a groove in this ring. (At least this is how it is in the ear of a newborn.)

It is much easier to determine the position of the auditory ossicles relative to the tympanic cavity if we follow \textls{Henle's} procedure and imagine the tympanic cavity turned so that the axis of rotation runs horizontally from back to front and the vestibular window is vertical.

If the handle of the malleus is driven inward by a rise in the pressure of the air on the tympanic membrane to which it is joined, the base of the stapes is pressed against the membrane of the (oval)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0365}{XVIII}{349}\WHead{R}{349}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0365}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0365}{349}}%
vestibular window, the pressure in the labyrinth fluid rises, and this drives the membrane of the (round) cochlear window outward.

If the apparatus is to transmit the smallest changes in air pressure to the labyrinth fluid, magnified always in the same ratio, then first of all \textls{the pressure of the stapes must act on the labyrinth fluid at all times in exactly the same way}. To this end,

1) the pressure of the base must always be exerted on one and the same surface, and the direction of motion must be invariable;

2) there must be no attachments of the stapes to the wall of the vestibular window, at least\Sic{71} none that could have any appreciable effect on its position and motion;

3) the stapes must never stop pressing against the membrane of the vestibular window.

As a little thought will show, the changes in air pressure would act on the labyrinth fluid either not at all or according to entirely different laws as soon as any one of these conditions was violated.

To make sure that condition 3 is met, the M. tensor tympani, which pulls the handle of the malleus inward, must always keep the pressure against the membrane of the vestibular window so high that it considerably exceeds the greatest changes in pressure to be expected in hearing. Probably some effect of this pressure is sensed at the cochlear or vestibular window, whether it be the tension or the curvature (extension, change of shape) of the membrane, and the M. tensor tympani supplies the pressure best suited to accurate hearing.

The pressure depends only on the position of the handle of the malleus, and to set this handle as required, the pull of the muscle must be just strong enough to balance the effect of the tension of the tympanic membrane at this setting. Whether the tension of the tympanic membrane is greater or smaller makes no difference at all; it need only remain high enough, as we shall now show, for only a very small part of the mechanical energy of the waves striking the ear to be lost to the air inside the tympanic cavity.

When a sound wave strikes a membrane stretched in free air, it sets up an oscillation of the membrane, a reflected wave in the air, and a transmitted (refracted) wave in the air. How the mechanical energy of the sound wave is divided among these three effects depends on the tension of the membrane. If%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0366}{XVIII}{350}\WHead{L}{350}{XVIII. Mechanics of the Ear.}}%
\Folio{R-0366}{Works\enspace / \enspace XVIII}{rie-rest}{\PrintNumber{R-0366}{350}}%
this tension is very slight, the first two effects are very weak, and the sound wave passes on almost unchanged. But if the membrane is stretched so tightly that its motions are very small compared to the oscillations of the air particles in the sound wave that strikes it, it can impart only very small motions to the air on the back side and so can change its pressure only slightly, and nearly the whole change in pressure on the front side goes into tensioning the membrane. In addition, however, a reflected wave arises when the membrane is stretched in \textls{free air}.

So the position of the lenticular bone relative to the vestibular window cannot remain unchanged; but by rotating the incus about its point of attachment (the tympanic articulation), we can make the lenticular bone shift only parallel to the long axis of the vestibular window, so that to keep the footplate of the stapes in place the stapes need only be rotated in this direction about the center of the articular surface of the incus. Now since there is a means (the M. stapedius) of turning the stapes at will about the small articular knob of the incus only in this direction, and none in the perpendicular direction, we may well suppose that the latter means has been made unnecessary precisely by the fact that the small articular knob of the incus is kept at the same height at all times.

VI. The pull of the tendon of the M. tensor tympani is balanced in part by the attachment of the handle of the malleus in the tympanic membrane and of the tympanic membrane in the Sulcus tympanicus. But the attachment of the tympanic membrane to the handle of the malleus extends (according to von \textls{Tröltsch} and \textls{Gerlach}) only slightly higher than the point of insertion of the tendon, and the end of the attachment is itself already higher than the ends of the Sulcus tympanicus.

Plainly, then, the attachment of the tympanic membrane in the S. t. cannot by itself balance the M. tensor tympani. Rather, for the malleus to be in equilibrium, the turning moment acting on the part above the point of insertion must be equal and opposite to that acting on the handle below it. We can look for the force needed to establish this equilibrium

1) either in the connection of the tympanic membrane with the superficial layers of the skin of the external auditory canal,

2) or in the action of the posterior pouch of the tympanic membrane,

3) or perhaps in the joint action of the attachments of the head of the malleus to the wall of the tympanic cavity, on the one hand through the incus and on the other through the Lig. superius \textls{Arnoldi}. These attachments form an angle pointing roughly toward the tip of the short process and, when they are under tension, press this tip against the tympanic membrane.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0367,level=1]{Third division}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0367}{Div3}{351}\WHead{N}{}{}}%
\PrintInfo{\WPage{R}{0368}{Div3}{352}\WHead{N}{}{}}%
\Folio{R-0367}{Works\enspace / \enspace Third division}{rie-rest}{\PrintNumber{R-0367}{351}--\PrintNumber{R-0368}{352}}%
\centering {\LARGE Third Division.}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0369,level=1]{XIX. Integration and differentiation}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0369}{XIX}{353}\WHead{N}{}{}\WSig{\textsc{Riemann}'s collected mathematical works.}{23}}%
\Folio{R-0369}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0369}{353}}%
\begin{center}
{\large XIX.}

\medskip
{\large Attempt at a general conception of integration and\\
differentiation.\WMark{*)}\PrintNote{R-0369-1}{353}{\WMark{*)}\, The manuscript of this paper is dated Jan. 14, 1847, so it comes from Riemann's student days. \textls{Riemann} undoubtedly had no thought of publishing it, and the argument rests on foundations that he would no longer have accepted as sound in later years. Still, the work is characteristic of \textls{Riemann's} development, and the results are remarkable enough to justify including it in this collection. A further justification came later, in the interest that Cayley took in this work of Riemann's. (Cf. Note on Riemann's paper “Versuch \Wdots{3}”. Mathematische Annalen vol. 16, where Cayley points to a related investigation of his own: “On a doubly infinite Series”, Quart. Journ. t.\Sic{72} VI. p. 45--47.)}}
\end{center}

In the following essay an attempt is made to set up a procedure by which we can derive from a given function of one variable another function of the same variable, whose dependence on the original function can be expressed by a number and which, according as this number is a positive integer, a negative integer, or zero, agrees with the derivatives, the integrals, or the original function. The results of differential and integral calculus are indeed taken here as a foundation, but not so as to extend to fractional orders those that hold for all differentials and integrals whose order is expressed by an integer; rather, we are to use them both to justify the procedure just indicated and to guide us in finding it.

With this second aim in view, let us take a closer look at the sequence of derivatives. Clearly we cannot start here from their usual definition, which rests on the recurrence by which they are formed, since it is impossible to reach by that means any terms of the sequence other than those corresponding to integer indices; we must therefore look for%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0370}{XIX}{354}\WHead{L}{354}{XIX. Essay towards a general conception}}%
\Folio{R-0370}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0370}{354}}%
an independent way to specify them. We have a way to do this in the expansion, in positive integer powers of an arbitrary increment, of the function we get from the original one by increasing the variable by that increment. For since the familiar expansion
\[
z_{(x+h)}=\sum_{p=0}^{p=\infty}\frac{1}{1\pdot 2\Wdots{3}p}\,\frac{d^{p}z}{dx^{p}}\,h^{p}
\tag*{(1)}
\]
(where \(z_{(x+h)}\) means what \(z_{(x)}\) becomes when we put \(x+h\) in place of \(x\)) holds for any value whatever of \(h\), its coefficients must have quite definite values; we can therefore use them to define the derivatives. Accordingly we lay down the following definition: the \(n\)th derivative of the function \(z_{(x)}\) is the coefficient of \(h^{n}\) in the expansion of \(z_{(x+h)}\) in positive integer powers of \(h\), multiplied by a factor constant with respect to \(x\) and depending only on \(n\), namely \(1\pdot 2\Wdots{3}n\). This way of looking at derivatives leads very easily to a general operation that includes differentiation and integration, and which we (since in this view it makes no sense to designate and name it as the limit of the quotient of vanishing quantities) shall denote by \(\partial_{x}^{\nu}\) and, following \textls{Lagrange} in his use of the name “fonctions dérivées,” call derivation.

By \(\partial_{x}^{\nu}z\), then, or by the expression “\(\nu\)th derivative of \(z_{(x)}\) with respect to \(x\),” we mean the coefficient of \(h^{\nu}\) in an expansion of \(z_{(x+h)}\) that runs to infinity backward and forward in powers of \(h\) whose exponents differ from one another by an integer, multiplied by a factor constant with respect to \(x\) and depending only on \(\nu\); that is, we define \(\partial_{x}^{\nu}z\) by the equation
\[
z_{(x+h)}=\sum_{\nu=-\infty}^{\nu=+\infty}k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}.
\tag*{(2)}
\]
In this definition, of course, the factor \(k_{\nu}\), which depends on \(\nu\) alone, must be chosen so that when the exponents of \(h\) are integers, series (2) goes over into (1), since only then are the ordinary derivatives really included as special cases among these derivatives; if this proves impossible, the definition would not suit our purpose of establishing an operation that includes differentiation as a special case, and we would have to look for another way of achieving it.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0371}{XIX}{355}\WHead{R}{355}{of integration and differentiation.}\WSig{}{23*}}%
\Folio{R-0371}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0371}{355}}%
But before we try to determine this factor, let us first say a few things about series of the form just described, since, as we see, they are the foundation of this whole attempt at a theory of derivatives.

It has been claimed, to be sure, that one cannot in general draw any reliable conclusions at all from series, and can do so only on condition that the quantities in them are assigned numerical values for which the series converges, that is, for which its value (at least approximately) can be found by actually adding up the numbers. But if, as we always assume here, the coefficients obey a definite law, then we can specify every individual part of the series exactly; it is consequently a quantity delimited exactly in all its parts, and hence determinate; and the fact that the machinery of numerical addition is not enough to find this determinate value of the series gives me no reason not to apply to it the laws that have been proved for numerical quantities as such and to take the results we get in this way as correct.

To show by an example that a value really can be found for a series of the form (2), we shall use a procedure that can serve this purpose in many cases to expand the function \(x^{\mu}\) in a series of successive fractional powers of \((x-b)\), an expansion we will need in the course of the investigation in any case.

Let the series that is to equal \(x^{\mu}\), and that for brevity we denote by \(z\), be
\[
\sum_{\alpha=-\infty}^{\alpha=\infty}c_{\alpha}\,(x-b)^{\alpha}.
\]
If \(z=x^{\mu}\), then
\[
\frac{dz}{dx}=\mu x^{\mu-1},
\]
and consequently
\[
\mu z-x\,\frac{dz}{dx}=0;
\]
so we must also have
\[
\sum\Bigl[(\mu-\alpha)\,c_{\alpha}-b\,(\alpha+1)\,c_{\alpha+1}\Bigr](x-b)^{\alpha}=0.
\]
This condition is plainly met as soon as
\[
(\mu-\alpha)\,c_{\alpha}-b\,(\alpha+1)\,c_{\alpha+1}=0.
\]
But \textls{all} expressions that satisfy this differential equation are included among the different values of \(kx^{\mu}\), so%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0372}{XIX}{356}\WHead{L}{356}{XIX. Essay towards a general conception}}%
\Folio{R-0372}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0372}{356}}%
the series \(z\) in which the law
\[
(\mu-\alpha)\,c_{\alpha}-b\,(\alpha+1)\,c_{\alpha+1}=0
\]
holds must necessarily equal one of these values; to find that value we set
\begin{gather*}
\Wdots{6}\;c_{\alpha-1}\,(x-b)^{\alpha-1}+c_{\alpha}\,(x-b)^{\alpha}=p,\\
p'=c_{\alpha+1}\,(x-b)^{\alpha+1}+c_{\alpha+2}\,(x-b)^{\alpha+2}\;\Wdots{6},
\end{gather*}
so that
\[
p+p'=z=kx^{\mu};
\]
consequently
\[
\mu p-x\frac{dp}{dx}=(\mu-\alpha)\,c_{\alpha}\,(x-b)^{\alpha}=X,\quad \mu p'-x\frac{dp'}{dx}=-X.
\]
The general integral of these differential equations is
\begin{align*}
-\int Xx^{-\mu-1}\,dx&+k_{1}=px^{-\mu}=c_{\alpha}\,(x-b)^{\alpha}\,x^{-\mu}\\
&+c_{\alpha-1}\,(x-b)^{\alpha-1}\,x^{-\mu}\;\Wdots{8}\\
\int Xx^{-\mu-1}\,dx&+k_{2}=p'x^{-\mu}=c_{\alpha+1}\,(x-b)^{\alpha+1}\,x^{-\mu}\\
&+c_{\alpha+2}\,(x-b)^{\alpha+2}\,x^{-\mu}\;\Wdots{7}.
\end{align*}
If in these expressions we replace \(X\) by its value and substitute \(\frac{b}{y}\) for \(x\), we get
\begin{align*}
px^{-\mu}&=c_{\alpha}(\mu-\alpha)\,b^{\alpha-\mu}\int y^{\mu-\alpha-1}\,(1-y)^{\alpha}\,dy+k_{1}\\
&=c_{\alpha}b^{\alpha-\mu}\,(1-y)^{\alpha}\,y^{\mu-\alpha}+c_{\alpha-1}\,b^{\alpha-1-\mu}\,(1-y)^{\alpha-1}\,y^{\mu-\alpha+1}+\Wcdots{2},\\
p'x^{-\mu}&=-c_{\alpha}\,(\mu-\alpha)\,b^{\alpha-\mu}\int y^{\mu-\alpha-1}(1-y)^{\alpha}\,dy+k_{2}\\
&=c_{\alpha+1}\,b^{\alpha+1-\mu}\,(1-y)^{\alpha+1}\,y^{\mu-\alpha-1}\\
&+c_{\alpha+2}\,b^{\alpha+2-\mu}\,(1-y)^{\alpha+2}\,y^{\mu-\alpha-2}+\Wcdots{3}.
\end{align*}
Now when \(\mu>\alpha>-1\), the expressions on the right plainly vanish at \(y=0\) and \(y=1\), in that order, and so the two integrals, the first taken from \(0\) to \(y\) and the second from \(1\) to \(y\), are exactly equal to them if the expressions are continuous between these limits. It might seem that this condition is violated as soon as some or all of the terms of a series grow without bound in the positive or negative direction; but because they can cancel one another, all that would follow from this is that actual addition cannot give a definite value for the series. Now since, in view of what was said above, we do not accept the conclusion that in such a case the series has no definite value at all, the only way for us to find out whether the series \(px^{-\mu}\) and \(p'x^{-\mu}\) are continuous or discontinuous is to consider the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0373}{XIX}{357}\WHead{R}{357}{of integration and differentiation.}}%
\Folio{R-0373}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0373}{357}}%
integrals equal to them\WMark{*)}\PrintNote{R-0373-1}{357}{\WMark{*)}\, If we consider the integrals before substituting \(\frac{b}{y}\) for \(x\), they become discontinuous at \(x=0\). But even in this form we can easily see that the constants belonging to them must have the same values for positive and negative values of \(x\), since the value of the integrals changes continuously as \(x\) passes from \(+\infty\) to \(-\infty\).}. But as we know, an expression can become discontinuous only when its differential becomes infinite; the expression \((1-y)^{\mu-\alpha-1}y^{\alpha}\), however, has a finite value for every finite value of \(y\) if the exponents \(\mu-\alpha-1\) and \(\alpha\) are positive. The integrals then vary continuously, and by considering the singular integrals for \(y=1\) and \(y=0\) we see that this still holds as long as both exponents remain greater than \(-1\). If, then, \(\mu>\alpha>-1\) and \(y\) is finite\WMark{**)}\PrintNote{R-0373-2}{357}{\WMark{**)}\, If \(y=\pm\infty\), and hence \(x=0\), the value of both integrals is \(\infty\); consequently \(k=\infty-\infty\), that is, arbitrary, as is clear from considering this case alone.}, we have
\begin{align*}
k=zx^{-\mu}=px^{-\mu}+p'x^{-\mu}&=(\mu-\alpha)\,c_{\alpha}b^{\alpha-\mu}\int\limits_{0}^{1}(1-y)^{\mu-\alpha-1}y^{\alpha}\,dy\\
&=c_{\alpha}\,b^{\alpha-\mu}\,\frac{\varPi(\alpha)\,\varPi(\mu-\alpha)}{\varPi(\mu)}
\end{align*}
(where \(\varPi\) denotes the familiar definite integral). As we noted, this result holds only when \(\mu>\alpha>-1\); but it can be extended to all values of \(\mu\) and \(\alpha\) if we define \(\varPi\) of a negative number (as we shall always assume in the course of this investigation) by deriving it from its values for positive numbers using the law \(\varPi(n)=\frac{1}{n+1}\,\varPi(n+1)\). For first, by the law we have assumed to hold between the coefficients of the series, it must hold for every value of \(\alpha\) if even one of them is \(\lessgtr{}^{\mu}_{-1}\); hence, if \(\mu\) is positive,
\[
kx^{\mu}=\sum_{\alpha=-\infty}^{\alpha=\infty}k\,\frac{\varPi(\mu)}{\varPi(\alpha)\,\varPi(\mu-\alpha)}\,b^{\mu-\alpha}\,(x-b)^{\alpha},
\]
or
\[
\frac{x^{\mu}}{\varPi(\mu)}=\sum_{\alpha=-\infty}^{\alpha=\infty}\frac{b^{\mu-\alpha}}{\varPi(\mu-\alpha)}\;\frac{(x-b)^{\alpha}}{\varPi(\alpha)}\,;
\]
but differentiating \(n\) times with respect to \(x\) gives
\[
\frac{x^{\mu-n}}{\varPi(\mu-n)}=\sum\frac{b^{\mu-\alpha}}{\varPi(\mu-\alpha)}\,\frac{(x-b)^{\alpha-n}}{\varPi(\alpha-n)}\,,
\]
which proves the law for negative values of \(\mu\) as well.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0374}{XIX}{358}\WHead{L}{358}{XIX. Essay towards a general conception}}%
\Folio{R-0374}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0374}{358}}%
Quite generally, then,
\[
\frac{x^{\mu}}{\varPi(\mu)}=\sum_{\alpha=-\infty}^{\alpha=\infty}\frac{b^{\mu-\alpha}}{\varPi(\mu-\alpha)}\;\frac{(x-b)^{\alpha}}{\varPi(\alpha)}\,.\tag*{(3)}
\]
One thing to note is that this formula gives no series for \(x^{\mu}\) when \(\mu\) is a negative integer, since the expression on the left is then 0; we shall return to this later. We also see that there are series of this form that equal zero or a constant for every value of \(x\).

After this protest against the verdict of condemnation passed on divergent series, let us continue on the path we have taken to establish the concept of derivatives. We see that the aim we set ourselves, that differentiation be included as a special case of derivation, is achieved provided only that the function \(k_{\nu}\) is \(=\frac{1}{1\pdot 2\Wdots{3}\nu}\) for all positive integer values of \(\nu\) and \(=0\) for all negative integer values; for then series (2) goes over into series (1). But plainly infinitely many different functions of \(\nu\) can satisfy this condition; nor can we at all assume that there is only one expansion of the same function in the same powers of \(h\), that is, that only one system of coefficients of a series of a given form yields a given value. On the contrary, we must suppose that infinitely many different systems are possible; thus, without giving up our aim, we have a choice among the different possible functions of \(\nu\) for \(k_{\nu}\) as well as among the different possible systems of coefficients, and it is plainly best, if possible, to make this choice so that the derivatives obey still more laws that under another choice would hold only for derivatives with integer indices.

The following considerations serve this purpose.

Since the expression \(\Wsum k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}\) is \textls{meant} to include \textls{all} possible expansions of \(z_{(x+h)}\) in this form,
\[
\frac{d\,\Wsum k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}}{dh}=\Wsum k_{\nu}\,\nu\,\partial_{x}^{\nu}z\,h^{\nu-1}
\]
must include all possible expansions of \(\frac{dz_{(x+h)}}{dh}\) in this form, and likewise
\[
\frac{d\,\Wsum k_{\nu}\,\partial_{x}^{\nu}z\,h^{\nu}}{dx}=\Wsum k_{\nu}\,\frac{d\partial_{x}^{\nu}z}{dx}\,h^{\nu}
\]
must include%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0375}{XIX}{359}\WHead{R}{359}{of integration and differentiation.}}%
\Folio{R-0375}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0375}{359}}%
\noindent all expansions of \(\frac{dz_{(x+h)}}{dx}\) in this form. Now, as we know, \(\frac{dz_{(x+h)}}{dh}\) and \(\frac{dz_{(x+h)}}{dx}\) are identical; the two expressions therefore include exactly the same series. Thus \(k_{\nu+1}(\nu+1)\,\partial_{x}^{\nu+1}z\) and \(k_{\nu}\frac{d\partial_{x}^{\nu}z}{dx}\) must also have exactly the same values, that is, they are equal. If we now set \(k_{\nu+1}(\nu+1)=k_{\nu}\), which plainly does not conflict with the main condition above, since by virtue of that condition this law must hold for integer values of \(\nu\), we arrange for
\[
\partial_{x}^{\nu+1}z=\frac{d\partial_{x}^{\nu}z}{dx}
\]
to hold for derivatives with fractional indices too, and hence, in general, when \(n\) is an integer, for
\[
\partial_{x}^{\nu+n}z=\frac{d^{n}\partial_{x}^{\nu}z}{dx^{n}}\,.\tag*{(4)}
\]
to hold.

It follows from the law assumed for \(k_{\nu}\) that
\[
\varPi(\nu)\,k_{\nu}=\varPi(\nu+1)\,k_{(\nu+1)};
\]
thus the function \(\varPi(\nu)k_{\nu}\), which we shall denote by \(l_{\nu}\), always has the same value for all values of \(\nu\) that differ from one another by integers. We can therefore no longer draw conclusions about the most suitable choice of the function \(l_{\nu}\) by considering a single form of expansion, but only by combining different ones; accordingly we shall try to see whether we can choose it so that \(\partial_{x}^{\nu}\partial_{x}^{\mu}z=\partial_{x}^{\nu+\mu}z\).

To this end, if we increase \(x\) once more in formula (2) and denote this increment by \(k\), then
\[
(\alpha)\Wdots{2}\,z_{(x+h+k)}=\sum_{\mu=-\infty}^{\mu=\infty}\;\sum_{\nu=-\infty}^{\nu=\infty}l_{\mu}\,l_{\nu}\,\partial_{x}^{\mu}\partial_{x}^{\nu}z\,\frac{k^{\mu}}{\varPi(\mu)}\,\frac{h^{\nu}}{\varPi(\nu)},
\]
and this expression denotes all possible expansions of \(z_{(x+h+k)}\) in these same powers of \(h\) and \(k\). But we also have
\begin{align*}
(\beta)\Wdots{2}\,z_{(x+h+k)}&=\sum_{\mu+\nu=-\infty}^{\mu+\nu=\infty}l_{(\mu+\nu)}\,\partial_{x}^{\mu+\nu}z\,\frac{(h+k)^{\mu+\nu}}{\varPi(\mu+\nu)}\\
&=\sum_{\mu=-\infty}^{\mu=\infty}\;\sum_{\nu=-\infty}^{\nu=\infty}l_{(\mu+\nu)}\,\partial_{x}^{\mu+\nu}z\,\frac{h^{\nu}\,k^{\mu}}{\varPi(\nu)\,\varPi(\mu)}\ \text{[by virtue of (3)].}
\end{align*}
Now the last expression \((\beta)\) does not, it is true, denote all possible expansions of \(z_{(x+h+k)}\) of this form, since equation (3) gives only one%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0376}{XIX}{360}\WHead{L}{360}{XIX. Essay towards a general conception}}%
\Folio{R-0376}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0376}{360}}%
expansion of \(\frac{(h+k)^{\mu+\nu}}{\varPi(\mu+\nu)}\), and this need not be the only possible one; but all the expansions it contains must also be contained in \((\alpha)\). Thus if we stipulate for the function \(l\) the law \(l_{(\mu+\nu)}=l_{\mu}\,l_{\nu}\), all values of \(\partial_{x}^{\mu+\nu}z\) will also be values of \(\partial_{x}^{\mu}\,\partial_{x}^{\nu}z\), although the latter expression can also have other values.

Thus, subject to the stated restriction,
\[
\partial_{x}^{\mu}\,\partial_{x}^{\nu}z=\partial_{x}^{\mu+\nu}z.\tag*{(5)}
\]

But from \(l_{(\mu+\nu)}=l_{(\mu)}\,l_{(\nu)}\) it follows that
\[
l_{(\mu+\nu+\pi)}=l_{(\mu+\nu)}\,l_{\pi}=l_{\mu}\,l_{\nu}\,l_{\pi},
\]
and in general that the product of the \(l\)'s of different numbers equals the \(l\) of their sum. Or, if we take the individual factors to be equal, \(l_{(m\nu)}=l_{(\nu)}^{m}\) whenever \(m\) is an integer; if we now denote \(\frac{m\nu}{n}\) by \(\pi\), then
\[
l_{m\nu}=l_{n\pi}=l_{\nu}^{m}=l_{\pi}^{n}\ \text{ or }\ l_{\left(\frac{m}{n}\,\nu\right)}=l_{\nu}^{\frac{m}{n}}\,.
\]
The law \(l_{\mu\nu}=l_{\nu}^{\mu}\) therefore holds for all rational values of \(\mu\), and hence (by the familiar law of interpolation) holds in general. Now since \(l_{\nu}=1\) must hold for integer values of \(\nu\), we have \(l_{\nu}=1^{\nu}\).

If, then, laws (4) and (5) are to hold for derivatives in general, and differentiation is to be included in derivation as a special case, we must choose the derivatives from among the functions of \(x\) that satisfy the equation
\[
z_{(x+h)}=\sum\frac{1^{\nu}\,h^{\nu}}{\varPi(\nu)}\,\partial_{x}^{\nu}z=\sum\frac{h^{\nu}}{\varPi(\nu)}\,\partial_{x}^{\nu}z.
\]
We do best to choose the ones that lend themselves most readily to calculation; but if we try to expand some functions of \(x+h\) in series running in fractional powers of \(h\), we will see that the easiest\Sic{73} and simplest expansions are in series in which the coefficient of \(\frac{h^{\nu+1}}{\varPi(\nu+1)}\) is the differential of the coefficient of \(\frac{h^{\nu}}{\varPi(\nu)}\). We shall therefore narrow our earlier specification of the derivatives so that the symbol \(\partial_{x}^{\nu}z\) is to denote the coefficient of \(\frac{h^{\nu}}{\varPi(\nu)}\) not in all possible expansions of \(z_{(x+h)}\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0377}{XIX}{361}\WHead{R}{361}{of integration and differentiation.}}%
\Folio{R-0377}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0377}{361}}%
but only in those in which the coefficient of \(\frac{h^{\nu+1}}{\varPi(\nu+1)}\) is the differential of the coefficient of \(\frac{h^{\nu}}{\varPi(\nu)}\)\WMark{*)}\PrintNote{R-0377-1}{361}{\WMark{*)}\, It does indeed follow from (4) that if \(\displaystyle\sum \partial_x^{\nu} z\,\frac{h^{\nu}}{\varPi(\nu)}\) is an expansion of \(z_{(x+h)}\), then \(\displaystyle\sum \frac{d\,\partial_x^{\nu} z}{dx}\,\frac{h^{\nu+1}}{\varPi(\nu+1)}\) is also an expansion of \(z_{(x+h)}\), but not that these two expansions are identical. The assumption we have made also ensures that the derivatives with negative integer indices, which up to this point had no meaning at all, coincide with the integrals, as will be proved below.}.

It follows first that a \textls{single} value of \(\partial_x^{\nu} z\) can belong to only one expansion. For suppose a value of \(\partial_x^{\nu} z\), \(p_{\nu}\), belonged to two expansions, \(a\) and \(b\). These two expansions would have to agree in all subsequent terms, since these are obtained by differentiating \(p_{\nu}\). Now denote the preceding terms in \(a\) by \(p_{\nu-1}, p_{\nu-2}\Wdots{3}\) and those in \(b\) by \(q_{\nu-1}, q_{\nu-2}\Wdots{3}\). Then \(p_{\nu-1}\) and \(q_{\nu-1}\) must both have \(p_{\nu}\) as their derivative; they can therefore differ only by a constant, that is,
\[
q_{\nu-1} = p_{\nu-1} + K_1 ,
\]
and likewise we must have
\[
q_{\nu-2} = p_{\nu-2} + K_1 x + K_2 ,\quad q_{\nu-3} = p_{\nu-3} + K_1 \frac{x^2}{\varPi(2)} + K_2 x + K_3.
\]
The expansion \(b\) is therefore given by
\[
= a + \sum_{m=\infty}^{m=1} K_m \sum_{n=0}^{n=\infty} \frac{x^n}{\varPi(n)}\,\frac{h^{\nu-n-m}}{\varPi(\nu-n-m)} = a + \sum_{m=\infty}^{m=1} K_m \frac{(x+h)^{\nu-m}}{\varPi(\nu-m)};
\]
but we require \(a=b\) for all values of \((x+h)\), which, as we know, can happen only if all the constants are zero. The two expansions are then identical.

If \(p_{\nu}\) is a value of \(\partial_x^{\nu} z\), then \(p_{\nu} + K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\) (where \(n\) is a positive integer and \(K\) a finite constant) is also a value of it; for the series satisfies
\[
\begin{aligned}
\sum \biggl(p_{\nu} + K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\biggr)\frac{h^{\nu}}{\varPi(\nu)} &= \sum p_{\nu}\frac{h^{\nu}}{\varPi(\nu)} + K\frac{(x+h)^{-n}}{\varPi(-n)}\\
&= \sum p_{\nu}\frac{h^{\nu}}{\varPi(\nu)} = z_{(x+h)},
\end{aligned}
\]
and the law
\[
\frac{d\biggl(p_{\nu} + K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\biggr)}{dx}\Sic{74} = p_{\nu+1} + K\frac{x^{-\nu-n-1}}{\varPi(-\nu-n-1)}.
\]
holds in it.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0378}{XIX}{362}\WHead{L}{362}{XIX. Essay towards a general conception}}%
\Folio{R-0378}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0378}{362}}%
\noindent We shall call the aggregate of all values of \(\partial_x^{\nu} z\) that can be derived from one another by adding expressions of the form \(K\frac{x^{-\nu-n}}{\varPi(-\nu-n)}\) a \textls{system} of values; thus all values of \(\partial_x^{\nu} z\) belonging to the same system are included in the expression
\[
p_{\nu} + \sum_{n=\infty}^{n=1} K_n \frac{x^{-\nu-n}}{\varPi(-\nu-n)} \tag*{(6)}
\]
(where \(K_n\) denote finite constants).

Let us now try to determine a value of \(\partial_x^{\nu} z\).

As is well known,
\[
z_{(x)} = z_{(k)} + \Bigl(\frac{dz}{dx}\Bigr)_{(k)}(x-k) + \Bigl(\frac{d^2 z}{dx^2}\Bigr)_{(k)}\frac{(x-k)^2}{1\pdot 2} + \Wcdots{4},
\]
provided \(z_{(x)}\) is continuous between the limits \(x\) and \(k\). If we replace \(x\) here by \(x+h\) and use (3) to expand the terms of the series in powers of \(h\), we get
\[
\begin{aligned}
z_{(x+h)} = \sum_{\mu=-\infty}^{\mu=\infty}\frac{h^{\mu}}{\varPi(\mu)}\biggl(z_{(k)}\frac{(x-k)^{-\mu}}{\varPi(-\mu)} &{}+ \Bigl(\frac{dz}{dx}\Bigr)_{(k)}\frac{(x-k)^{-\mu+1}}{\varPi(-\mu+1)}\\
&{}+ \Bigl(\frac{d^2 z}{dx^2}\Bigr)_{(k)}\frac{(x-k)^{-\mu+2}}{\varPi(-\mu+2)} + \Wcdots{4}\biggr),
\end{aligned}
\]
and in this series the coefficient of \(\frac{h^{\mu}}{\varPi(\mu)}\) is the derivative of the coefficient of \(\frac{h^{\mu-1}}{\varPi(\mu-1)}\); it is therefore a value of \(\partial_x^{\mu} z\), which we will denote by \(p_{\mu}\). Differentiating with respect to \(k\), we get
\[
\frac{dp_{\mu}}{dk} = - z_{(k)}\frac{(x-k)^{-\mu-1}}{\varPi(-\mu-1)},\ \text{consequently}\ p_{\mu} = \int - z_{(k)}\frac{(x-k)^{-\mu-1}}{\varPi(-\mu-1)}\,dk.
\]
Now all the terms of the series above vanish for \(k=x\); the integral taken from \(x\) to \(k\)\Sic{75} will therefore be \(=p_{\mu}\) if it is continuous between the limits. But this is obviously the case, since \(z\) is assumed to be continuous between the limits \(x\) and \(k\) and \(-\mu-1>-1\). Thus
\[
\int\limits_{x}^{k} - z_{(k)}\frac{(x-k)^{-\mu-1}}{\varPi(-\mu-1)}\,dk = \frac{1}{\varPi(-\mu-1)}\int\limits_{k}^{x}(x-t)^{-\mu-1} z_{(t)}\,dt \tag*{(7)}
\]
is a value of \(\partial_x^{\mu} z\) provided \(z\) is continuous between the limits \(x\) and \(k\) and \(\mu\) is negative. The value of \(\partial_x^{\mu-n} z\) belonging to the same expansion\Sic{76} is equal to
\[
\frac{1}{\varPi(-\mu+n-1)}\int\limits_{k}^{x}(x-t)^{-\mu+n-1} z_{(t)}\,dt.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0379}{XIX}{363}\WHead{R}{363}{of integration and differentiation.}}%
\Folio{R-0379}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0379}{363}}%
\noindent It is easy to see that different values assigned to \(k\) yield different expansions of \(z_{(x+h)}\), but that all these expansions belong to the same system. For we plainly pass from the value
\[
\frac{1}{\varPi(-\mu-1)}\int\limits_{k}^{x}(x-t)^{-\mu-1} z_{(t)}\,dt
\]
to the value
\[
\frac{1}{\varPi(-\mu-1)}\int\limits_{k_1}^{x}(x-t)^{-\mu-1} z_{(t)}\,dt
\]
by adding
\[
\frac{1}{\varPi(-\mu-1)}\int\limits_{k_1}^{k}(x-t)^{-\mu-1} z_{(t)}\,dt = \sum_{n=0}^{n=\infty}\frac{x^{-\mu-1-n}}{\varPi(-\mu-1-n)}\int\limits_{k_1}^{k}\frac{(-t)^{n}}{\varPi(n)}\, z_{(t)}\,dt;
\]
and since \(z\) is continuous between \(x\) and \(k_1\), and hence also between \(k\) and \(k_1\), all those integrals are finite quantities, constant with respect to \(x\). The procedure we used, then, will always lead to the same system of values; if we therefore restrict the concept of derivatives to this system of values, we have reduced their determination to known values and can use this definition to derive their properties and their values for particular functions.

Accordingly,
\[
\partial_x^{\nu} z = \frac{1}{\varPi(-\nu-1)}\int\limits_{k}^{x}(x-t)^{-\nu-1} z_{(t)}\,dt + \sum_{n=\infty}^{n=1} K_n \frac{x^{-\nu-n}}{\varPi(-n-\nu)}, \tag*{1.}
\]
if the \(K_n\) are arbitrary finite constants\WMark{*)}\PrintNote{R-0379-1}{363}{\WMark{*)}\, We will denote all these arbitrary functions by \(\varphi_{\nu}\); we note at the same time that (if \(n\) is a positive integer) every function \(\varphi_{\nu}\) is also a function \(\varphi_{\nu-n}\).}, \(\nu\) is negative, and \(z\) is continuous between the limits \(x\) and \(k\); for a value of \(\nu\), however, that is \(>0\), \(\partial_x^{\nu} z\) denotes what results when \(\partial_x^{\nu-m} z\) (where \(m>\nu\)) is differentiated \(m\) times with respect to \(x\)\WMark{**)}\PrintNote{R-0379-2}{363}{\WMark{**)}\, The definition \[ \partial_x^{\nu} z = \sum_{n=0}^{n=\infty}\Bigl(\frac{d^{n} z_{(x)}}{dx^{n}}\Bigr)_{k}\frac{(x-k)^{n-\nu}}{\varPi(n-\nu)} + \varphi_{\nu}, \] which is identical with the one given, would indeed hold for all values of \(\nu\); but we preferred the definition we chose for its greater flexibility.}, a value that must always also satisfy the equation%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0380}{XIX}{364}\WHead{L}{364}{XIX. Essay towards a general conception}}%
\Folio{R-0380}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0380}{364}}%
\[ z_{(x+h)}=\sum_{n=\infty}^{n=1}\frac{h^{\nu-n}}{\varPi(\nu-n)}\int^{(n)}\partial_x^{\nu}z\,dx^n+\frac{h^{\nu}}{\varPi(\nu)}\Sic{77}\,\partial_x^{\nu}z+\sum_{n=1}^{n=\infty}\frac{h^{\nu+n}}{\varPi(\nu+n)}\,\frac{d^n\partial_x^{\nu}z}{dx^n} \tag*{2.} \]
\WMark{*)}\PrintNote{R-0380-1}{364}{\WMark{*)}\, Whether formula 1 above contains all the values that satisfy this equation obviously depends on whether the functions \(\varphi_{\nu}\) are the only ones that make series 2 zero when substituted for \(\partial_x^{\nu}z\). Now it is easy enough to show that no algebraic function of \(x\) not included in \(\varphi_{\nu}\) does this; but as to whether no function at all satisfies this condition, I have so far been unable to reach a conclusion.}. It follows that
\[ \partial_x^{-m}z=\int_k^{x\,(m)}z_{(t)}\,dt^m+\sum_{n=m}^{n=1}K_n\,\frac{x^{-n+m}}{\varPi(-n+m)}, \tag*{3.} \]
and
\[ \partial_x^{0}z=z, \tag*{4.} \]

\[ \partial_x^{m}z=\frac{d^m z}{dx^m}, \tag*{5.} \]
and further that
\[ \partial_x^{\mu}\partial_x^{\nu}z=\partial_x^{\nu+\mu}z+\varphi_{\mu}. \tag*{6.} \]
Thus every value of \(\partial_x^{\nu+\mu}z\) is also a value of \(\partial_x^{\mu}\partial_x^{\nu}z\).

But the converse holds only if \(\mu\) is a positive integer or \(\nu\) a negative integer. In that case the two expressions are therefore identical. It also follows from the definition (with \(c\) denoting a constant) that
\[ \partial_x^{\nu}(p+q)=\partial_x^{\nu}p+\partial_x^{\nu}q, \tag*{7.} \]

\[ \partial_x^{\nu}(cp)=c\,\partial_x^{\nu}p, \tag*{8.} \]

\[ \partial_{x+c}^{\nu}z=\partial_x^{\nu}z, \tag*{9.} \]

\[ \partial_{cx}^{\nu}z=\partial_x^{\nu}z\,c^{-\nu}. \tag*{10.} \]
Two values of \(\partial_x^{\nu}z\) and \(\partial_x^{\mu}z\) in which the constants \(K\), \(K_1\), and so on are all the same are to be called corresponding values. All values belonging to the same expansion of \(z_{(x+h)}\) are corresponding.

We now turn to finding the derivatives of particular functions of \(x\). Here, of course, all we need to find is one value of \textls{one} derivative, since from it the general value follows at once by adding the function \(\varphi\); and if rewriting expression 1. is to be of any use at all, this value will have to be simpler than that expression, and thus an explicit function of \(x\) in finite%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0381}{XIX}{365}\WHead{R}{365}{of integration and differentiation.}}%
\Folio{R-0381}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0381}{365}}%
form. In general, then, the rewriting will consist in trying to get the \(x\) out from under the integral sign.

Let us first consider the function \(x^{\mu}\).

If \(\mu\) is positive, \(x^{\mu}\) is continuous for all values of \(x\), so
\[ \frac{1}{\varPi(-\nu-1)}\int_0^x(x-t)^{-\nu-1}\,t^{\mu}\,dt \]
will always be a value of \(\partial_x^{\nu}(x^{\mu})\); but this integral is given by
\[ =\frac{1}{\varPi(-\nu-1)}\int_0^1 x^{\mu-\nu}(1-y)^{-\nu-1}\,y^{\mu}\,dy=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\Sic{78}\,x^{\mu-\nu}. \]
Since its \(m\)th derivative is \(\frac{\varPi(\mu)}{\varPi(\mu-\nu-m)}\,x^{\mu-\nu-m}=\partial_x^{\nu+m}(x^{\mu})\), by (4), we have, for every value of \(\nu\),
\[ \partial_x^{\nu}(x^{\mu})=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\,x^{\mu-\nu}+\varphi_{\nu}. \]
If, however, \(\mu\) is negative, then \(x^{\mu}\) is discontinuous for \(x=0\) but continuous for all other values. Thus in expression 1, \(x\) and \(k\) must always have the same sign. Now by integrating by parts \(m\) times we get
\begin{gather*}
\frac{1}{\varPi(-\nu-1)}\int_k^x(x-t)^{-\nu-1}\,t^{\mu}\,dt\\
=\frac{\varPi(\mu)}{\varPi(-\nu-1-m)\,\varPi(\mu+m)}\int_k^x(x-t)^{-\nu-1-m}\,t^{\mu+m}\,dt+\varphi_{\nu},
\end{gather*}
as long as \(-\nu-m>0\). In this way, if \(-\nu>-\mu\), we can reduce the integrals in which \(\mu<-1\) to ones with the exponent of \(t\mathrel{\overset{=}{>}}-1\). If it is \(>-1\), then
\[ \int_0^k(x-t)^{-\nu-1-m}\,t^{\mu+m}\,dt \]
belongs to the functions \(\varphi_{\nu}\), and so
\[ \frac{\varPi(\mu)}{\varPi(-\nu-1-m)\,\varPi(\mu+m)}\int_0^x(x-t)^{-\nu-1-m}\,t^{\mu+m}\,dt=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\,x^{\mu-\nu} \]
is a value of \(\partial_x^{\nu}(x^{\mu})\) when \(-\nu>-\mu\), a result that must hold for every \(\nu\) by the law \(\partial_x^{\nu+1}z=\frac{d\,\partial_x^{\nu}z}{dx}\).

If, however, \(\mu+m=-1\), then%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0382}{XIX}{366}\WHead{L}{366}{XIX. Essay towards a general conception, etc.}}%
\Folio{R-0382}{Works\enspace / \enspace XIX}{rie-rest}{\PrintNumber{R-0382}{366}}%
\begin{align*}
\int_k^x(x-t)^{-\nu-1-m}t^{\mu+m}\,dt&=\log x\,x^{\mu-\nu}-\log k\,x^{\mu-\nu}+\int_k^x\frac{(x-t)^{\mu-\nu}-x^{\mu-\nu}}{t}\,dt\\
&=\log x\,x^{\mu-\nu}+\int_0^x\frac{(x-t)^{\mu-\nu}-x^{\mu-\nu}}{t}\,dt+\varphi_{\nu}\\
&=\log x\,x^{\mu-\nu}+x^{\mu-\nu}\int_0^1\frac{y^{\mu-\nu}-1}{1-y}\,dy\Sic{79}\\
&=\log x\,x^{\mu-\nu}-(\varPsi(\mu-\nu)-\varPsi(0))\,x^{\mu-\nu}.
\end{align*}
Extending this result too by differentiation gives the following values for \(\partial_x^{\nu}(x^{\mu})\):
\[ \partial_x^{\nu}(x^{\mu})=\frac{\varPi(\mu)}{\varPi(\mu-\nu)}\,x^{\mu-\nu}, \tag*{11.} \]
if \(\mu\) is not a negative integer, and
\[ \partial_x^{\nu}(x^{\mu})=\frac{\varPi(\mu)}{\varPi(-1)}\,\frac{1}{\varPi(\mu-\nu)}\Bigl[\log x\,x^{\mu-\nu}-(\varPsi(\mu-\nu)-\varPsi(0))\,x^{\mu-\nu}\Bigr], \tag*{12.} \]
if\Sic{80} \(\mu\) is a negative integer.

Notice that formula 11. follows from formula 12. as soon as the constants that in this case take the form \(\frac{\infty}{\infty}\) are dealt with appropriately, as they must be also in the case where \((\mu-\nu)\) and \(\mu\) are both negative integers. It is easy to see that the values given by these formulas for different values of \(\nu\) are corresponding values; this is also why we did not, in 12., absorb the part containing only \(x^{\mu-\nu}\) into the function \(\varphi_{\nu}\), as we could in the case \(\mu=\) a negative integer.

Applying a similar procedure to \(e^x\), we get
\[ \partial_x^{\nu}(e^x)=\frac{1}{\varPi(-\nu-1)}\int_{-\infty}^x e^t(x-t)^{-\nu-1}dt=\frac{1}{\varPi(-\nu-1)}\,e^x\int_0^{\infty}e^{-y}y^{-\nu-1}dy=e^x. \tag*{13.} \]

The derivatives of \(\log x\) follow by the same method, but they follow still more easily, and indeed at once for all values of \(\nu\), from formulas 6 and 12:
\[ \partial_x^{\nu}(\log x)=\partial_x^{\nu}\partial_x^{-1}x^{-1}=\frac{1}{\varPi(-\nu)}\Bigl(\log x\,x^{-\nu}-[\varPsi(-\nu)-\varPsi(0)]\,x^{-\nu}\Bigr). \tag*{14.} \]

Using rules 7 through 10, we can also find from 13 and 14, with the greatest ease, the derivatives of \(\sin x\), \(\cos x\), \(\mathrm{tg}\,x\), and \(\mathrm{arc}\,(\mathrm{tg}=x)\).

Finally, we note that the theory we have set out can with the same certainty also be extended to the case in which the quantities in question are assigned imaginary values.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0383,level=1]{XX. Residual charge in electrical condensers}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0383}{XX}{367}\WHead{N}{}{}}%
\Folio{R-0383}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0383}{367}}%
\begin{center}
XX.

New theory of the residual charge in electrical condensers.\WMark{*)}\PrintNote{R-0383-1}{367}{\WMark{*)}\, This paper dates from 1854. It probably remained unpublished because the author was reluctant to make a change in it that he had been advised to make.}

1.

\textbf{Preliminary remark.}
\end{center}

Professor \textls{Kohlrausch} has succeeded in making precise measurements of the formation of residual charge in electrical condensers and in basing on them a theory of the phenomenon that fits the observations and has been published in \textls{Poggendorff's} Annalen\WMark{**)}\PrintNote{R-0383-2}{367}{\WMark{**)}\, Vol. 91, p. 56.}. The precision of these measurements tempted me to test against them a law for the motion of electricity that seemed probable on other grounds; in the form I gave it for this purpose, it applies to the motion of electricity in all ponderable bodies, but only on the assumption that the ponderable bodies in question are at rest relative to one another and that there are no appreciable thermal or magnetic (or voltaic-inductive) effects or influences. Before it can be applied without restriction, it still needs to be recast and supplemented, which I shall undertake elsewhere.

In the following essay, taken from a letter to Professor \textls{Kohlrausch}, this new theory of residual charge is developed, however, not on its own but in connection with his theory; I sought to derive his theory, rather than the phenomena directly, from the new one. I have therefore expressed the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0384}{XX}{368}\WHead{L}{368}{XX. New theory of residual charge}}%
\Folio{R-0384}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0384}{368}}%
concepts Professor \textls{Kohlrausch} uses in his paper—electric moment of the insulating wall, tension, total charge, available charge, residual charge—throughout in terms of the concepts taken as the basis here, and in several other respects I have also taken account of his way of looking at the matter.

\begin{center}
2.

\textbf{The law on which the calculation is based.}
\end{center}

Let \(t\) denote time, \(x\), \(y\), and \(z\) rectangular coordinates, \(\varrho\) the density of electrostatic charge at time \(t\) at the point \((x,\ y,\ z)\), and \(u\) the \(4\pi\)th part of the (\textls{Gaussian}) potential of all the acting electric masses at the point \((x,\ y,\ z)\) at time \(t\), that is, the quantity
\[
\frac{1}{4\,\pi}\int\frac{\varrho'\,dx'\,dy'\,dz'}{\sqrt{(x-x')^2+(y-y')^2+(z-z')^2}},
\]
where \(\varrho'\,dx'\,dy'\,dz'\) denotes the electrostatic charge of the element \(dx'\,dy'\,dz'\) at time \(t\). We then have
\[
\frac{\partial^2 u}{\partial x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial z^2}\Sic{81}=-\,\varrho.
\]

The laws to be applied here to the motions of electricity within a homogeneous ponderable body under the circumstances mentioned are as follows:

I. The electromotive force at the point \((x,\ y,\ z)\) at time \(t\) is made up of two parts, one in accordance with \textls{Coulomb's} law, whose components are proportional to
\[
-\frac{\partial\,u}{\partial\,x},\ -\frac{\partial\,u}{\partial\,y},\ -\frac{\partial\,u}{\partial\,z},
\]
and another whose components are proportional to
\[
-\frac{\partial\,\varrho}{\partial\,x},\ -\frac{\partial\,\varrho}{\partial\,y},\ -\frac{\partial\,\varrho}{\partial\,z},
\]
so that its components can be set equal to
\[
-\frac{\partial\,u}{\partial\,x}-\beta\beta\frac{\partial\varrho}{\partial\,x},\ -\frac{\partial u}{\partial\,y}-\beta\beta\frac{\partial\varrho}{\partial y},\ -\frac{\partial u}{\partial z}-\beta\beta\frac{\partial\varrho}{\partial z},
\]
where \(\beta\beta\) depends only on the nature of the ponderable body.

II. The current intensity is proportional to the electromotive force, so
\[
-\frac{\partial u}{\partial x}-\beta\beta\frac{\partial\varrho}{\partial x}=\alpha\xi,\ -\frac{\partial u}{\partial y}-\beta\beta\frac{\partial\varrho}{\partial y}=\alpha\eta,\ -\frac{\partial u}{\partial z}-\beta\beta\frac{\partial\varrho}{\partial z}=\alpha\zeta,
\]
where \(\alpha\) is a constant depending on the nature of the ponderable body and \(\xi\), \(\eta\), and \(\zeta\) are the components of the current intensity.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0385}{XX}{369}\WHead{R}{369}{in electrical condensers.}\WSig{\textsc{Riemann}'s collected mathematical works.}{24}}%
\Folio{R-0385}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0385}{369}}%
Using the phoronomic equation
\[
\frac{\partial\,\varrho}{\partial\,t}+\frac{\partial\,\xi}{\partial\,x}+\frac{\partial\,\eta}{\partial\,y}+\frac{\partial\,\zeta}{\partial\,z}=0,
\]
we therefore get for \(u\) the equations
\[
\frac{\partial^2 u}{\partial\,x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial\,z^2}=-\,\varrho
\]
and
\[
\alpha\frac{\partial\,\varrho}{\partial\,t}+\varrho-\beta\beta\left(\frac{\partial^2\varrho}{\partial\,x^2}+\frac{\partial^2\varrho}{\partial\,y^2}+\frac{\partial^2\varrho}{\partial\,z^2}\right)=0\WMark{*)}
\]
\PrintNote{R-0385-1}{369}{\WMark{*)}\, The equations for equilibrium (in a charged insulated conductor) are therefore \[ -\frac{\partial\,u}{\partial\,x}-\beta\beta\frac{\partial\,\varrho}{\partial\,x}=0,\ -\frac{\partial u}{\partial y}-\beta\beta\frac{\partial\varrho}{\partial y}=0,\ -\frac{\partial\,u}{\partial z}-\beta\beta\frac{\partial\varrho}{\partial z}=0, \] or \[ u-\beta\beta\left(\frac{\partial^2 u}{\partial x^2}+\frac{\partial^2 u}{\partial y^2}+\frac{\partial^2 u}{\partial z^2}\right)=\text{const.}, \] and for steady current, or dynamic equilibrium in the external circuit of constant batteries, \[ \frac{\partial\varrho}{\partial t}=0 \] or \[ \varrho-\beta\beta\left(\frac{\partial^2\varrho}{\partial x^2}+\frac{\partial^2\varrho}{\partial y^2}+\frac{\partial^2\varrho}{\partial z^2}\right)=0. \] If the length \(\beta\) is very small compared with the dimensions of the body, then \(u-\mathrm{const.}\) in the former case and \(\varrho\) in the latter fall off very rapidly from the surface and are very small throughout the interior. As long as the radii of curvature of the surface remain very large compared with \(\beta\), these quantities vary with the distance \(p\) from the surface approximately as \(e^{-\frac{p}{\beta}}\). This is the case we shall have to assume for metallic conductors.} or, if we take the length \(\beta\) and the time \(\alpha\) as units, \[ \frac{\partial\varrho}{\partial t}+\varrho-\left(\frac{\partial^2\varrho}{\partial x^2}+\frac{\partial^2\varrho}{\partial y^2}+\frac{\partial^2\varrho}{\partial\,z^2}\right)=0. \]

This gives a partial differential equation for \(u\), of the first order in \(t\) and the fourth in the spatial coordinates; and to determine \(u\) everywhere in the interior of the ponderable body from a given instant onward, we shall need, besides this equation, one condition at each point of the body at the initial time and, thereafter, two conditions at each point on its surface.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0386}{XX}{370}\WHead{L}{370}{XX. New theory of residual charge}}%
\Folio{R-0386}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0386}{370}}%
\begin{center}
3.

\textbf{Plausible interpretation of this law.}
\end{center}

\begingroup\small\setlength{\leftskip}{1.5em}
In the preceding section the law of motion of electricity was expressed in concepts now in use in the theory of electricity. This conception of the law, however, can be recast in a way that seems to give a somewhat more faithful and complete picture of how things are actually connected.

Instead of assuming a cause that drives positive electricity at the point \((x,\ y,\ z)\) in the directions of the three axes with the forces
\[
-\,\beta\beta\frac{\partial\varrho}{\partial\,x},\ -\,\beta\beta\frac{\partial\varrho}{\partial y},\ -\,\beta\beta\frac{\partial\varrho}{\partial z}
\]
and negative electricity with the opposite forces, one can also assume a cause acting at the point \((x,\ y,\ z)\) with intensity \(\beta\beta\,\varrho\), tending to diminish the positive electricity and increase the negative, and one can look for this cause in the resistance of the ponderable substance to holding electrostatic charge, or to being in the electrical state.

In the same way, one can also replace the electromotive force whose components are
\[
-\frac{\partial\,u}{\partial\,x},\ -\frac{\partial\,u}{\partial\,y},\ -\frac{\partial\,u}{\partial\,z}
\]
by a cause of intensity \(u\) at the point \((x,\ y,\ z)\), which tends to diminish the density of electricity of the same sign and increase that of electricity of the opposite sign.

But then, to give the quantity \(\varrho\) a real meaning, we need not assume two kinds of electricity and regard \(\varrho\,dx\,dy\,dz\) as the excess of the positive electricity of the element \(dx\,dy\,dz\) over the negative; rather, we can return in essentials to \textls{Franklin's} conception of electrical phenomena, perhaps most simply by making the following assumption:

The ponderable substance that is the seat of electricity fills space continuously\WMark{*)}\PrintNote{R-0386-1}{370}{\WMark{*)}\, On another sheet there is the following remark on this point: Insofar as this ponderable substance (copper, glass) is considered the seat of electricity and is assigned a definite electric capacity and a definite resistance to conduction, the space it occupies must be taken to be the whole space in which its distinctive character makes itself felt, not merely the places occupied by the copper or glass molecules.} and with a uniform electric capacity, which is inversely proportional to its resistance to conduction and from which the density of the electricity it actually contains always differs by only an imperceptibly small fraction. When there is an excess or a lack of electricity (positive or negative electrostatic charge), the ponderable substance enters a positive or negative electrical state, by virtue of which it tends to diminish or increase the density of the electricity it contains, with a pressure equal to the density of its electrostatic charge, \(\varrho\), multiplied by a factor that depends on the nature of the ponderable substance (its antielectric force). In its turn, when electrostatic charge appears,
\par\endgroup%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0387}{XX}{371}\WHead{R}{371}{in electrical condensers.}\WSig{}{24*}}%
\Folio{R-0387}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0387}{371}}%
\noindent the electricity enters a state, tension, by virtue of which it tends to diminish its density (or to increase it if the tension is negative), and whose magnitude \(u\) depends at each instant on all the masses of electrostatic charge according to the formula
\[
u=\frac{1}{4\pi}\int\frac{\varrho'\,dx'\,dy'\,dz'}{\sqrt{(x-x')^2+(y-y')^2+(z-z')^2}}
\]
or through the law
\[
\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}+\frac{\partial^2u}{\partial z^2}=-\varrho
\]
and the condition that \(u\) remain infinitely small at an infinite distance from electrostatic charge. The electricity moves relative to the ponderable bodies with a velocity that at each instant is equal to the electromotive force arising from these causes.

These laws of the motion of electricity, moreover, must themselves still be modified and recast, as noted above, if its relation to heat and magnetism is to be taken into account, and a different conception of these phenomena will then be needed.\WMark{*)}\PrintNote{R-0387-1}{371}{\WMark{*)}\, This entire section is crossed out in the manuscript, probably only because the author feared that the peculiarity of the conception put forward here, which is bound up most closely with his principles of natural philosophy, would give offense to physicists at the time.}

\begin{center}
4.
\end{center}

\begin{center}
\textbf{Treatment of the problem of the formation of residual charge. Expression of the quantities to be determined in terms of the potential.}
\end{center}

As I now turn to investigate the formation of residual charge, I begin by expressing the quantities to be determined in terms of the potential, or rather, to simplify the calculation, in terms of the function \(u\) proportional to it. To make things easier for physicists less accustomed to considering quantities in the abstract, I have regarded the potential as the measure of a cause, tension, which tends to diminish the density of electricity at the point \((x, y, z)\), and have set its value at the point \((x, y, z)=u\), and hence the components of the electromotive force it produces
\[
=-\frac{\partial u}{\partial x},\ -\frac{\partial u}{\partial y},\ -\frac{\partial u}{\partial z}.
\]
We must then take as the unit of tension the tension produced inside a sphere of radius 1 by electricity distributed over its surface with density 1, or as the unit of electromotive force that produced by the mass \(4\pi\) at%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0388}{XX}{372}\WHead{L}{372}{XX. New theory of residual charge}}%
\Folio{R-0388}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0388}{372}}%
unit distance. To simplify the calculation further, \(\alpha\) has been introduced as the unit of time and \(\beta\) as the unit of length; if the unit of electromotive force is made to depend on the unit of electric mass in the way assumed here, then \(\alpha\) and \(\beta\beta\) are the measures of the resistance to conduction \(\left(=\dfrac{\text{electromotive force}}{\text{intensity of current}}\right)\) and the antielectric force \(\left(=\dfrac{\text{pressure of the ponderable substance}}{\text{density of the electrostatic charge}}\right)\) of the ponderable substance that is the seat of the electricity.

To discuss the observations at hand, it is enough to solve the following problem: determine the changes in electrostatic charge in the interior of a homogeneous wall of uniform thickness when its surfaces are coated with perfect conductors, receive equal quantities of opposite electricity, and have no electromotive force (there is no contact action in them), and when their dimensions may be taken to be infinitely large compared with the thickness of the wall (that is, the effect of the edge and of curvature may be neglected).

If we put the origin of coordinates at the middle of the wall, take the \(x\)-axis perpendicular to its surfaces, and denote its half thickness by \(a\), then the expression for the wall is \(a>x>-a\), \(u\) is a function of \(x\) alone, and
\[
\varrho=-\frac{\partial^2u}{\partial x^2},
\]
hence
\[
\int\limits_{x'}^{x''}\varrho\,\partial x=\left(\frac{\partial u}{\partial x}\right)_{x'}-\left(\frac{\partial u}{\partial x}\right)_{x''}.
\]
Thus the amount of electricity contained between two values of \(x\) per unit area is, in geometrical terms, equal to the difference between the tangents of the inclinations of the tension curve, that is, the curve whose ordinate at abscissa \(x\) is \(u\); this curve is straight where there is no electrostatic charge, convex on its upper side (or toward points with larger ordinates) where positive charge is continuously distributed and on its lower side where negative charge is, and has a corner at a value of \(x\) where a finite amount has accumulated.

Thus the tension produced by charging or destroyed by discharging is always represented by a curve of the form \(A\); that is, if in the coatings it is \(u_a\), \(u_{-a}\) and consequently at the middle
\[
\frac{u_a+u_{-a}}{2}=u_0,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0389}{XX}{373}\WHead{R}{373}{in electrical condensers.}}%
\Folio{R-0389}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0389}{373}}%
\noindent then in the interior it is
\[
=u_0+\frac{x}{a}(u_a-u_0).
\]
As the electricity penetrates into the interior, the tension curve takes the form \(B\). Per unit area, the total amount of the separated electricities is equal to the tangent of the curve's inclination at the middle,
\[
\left(\frac{\partial u}{\partial x}\right)_0,
\]
and the electric moment is given by
\[
\int\limits_{-a}^{+a}\varrho x\,\partial x=u_a-u_{-a}-a\left(\left(\frac{\partial u}{\partial x}\right)_a+\left(\frac{\partial u}{\partial x}\right)_{-a}\right)=u_a-u_{-a},
\]
so it is equal to the difference in tension between the surfaces.

A discharge cancels the tension in the plates. The canceled tension is therefore \(=u_a\), \(u_{-a}\)\Sic{82} in the plates and
\[
=u_0+\frac{x}{a}(u_a-u_0),
\]
in the interior; the available charge per unit area is
\[
=\frac{1}{a}(u_a-u_0);
\]
the remaining tension in the interior is
\[
=u-u_0-\frac{x}{a}(u_a-u_0);
\]
the latent residual charge per unit area is
\[
=\left(\frac{\partial u}{\partial x}\right)_0-\frac{1}{a}(u_a-u_0);
\]
and the quantity of electricity imparted to the surface \((x=a)\) by the discharge is
\[
=-\frac{1}{a}(u_a-u_0).
\]

\begin{center}
\setlength{\unitlength}{2pt}
\begin{picture}(158,58)(0,0)
\put(13.2,54){\makebox(0,0){$A$}}
\put(57.6,54){\makebox(0,0){$B$}}
\put(101.8,54){\makebox(0,0){$C$}}
\put(143.8,54){\makebox(0,0){$D$}}
\linethickness{1.2pt}
\put(2,2){\line(0,1){46}}
\put(28,2){\line(0,1){46}}
\put(44.5,2){\line(0,1){46}}
\put(71.2,2){\line(0,1){46}}
\put(87.2,2){\line(0,1){46}}
\put(113.7,2){\line(0,1){46}}
\put(130.2,2){\line(0,1){46}}
\put(156.5,2){\line(0,1){46}}
\linethickness{.4pt}
\put(5.7,2){\line(0,1){46}}
\put(24.3,2){\line(0,1){46}}
\put(48.5,2){\line(0,1){46}}
\put(67.5,2){\line(0,1){46}}
\put(91,2){\line(0,1){46}}
\put(110,2){\line(0,1){46}}
\put(134.3,2){\line(0,1){46}}
\put(152.5,2){\line(0,1){46}}
\Line(91,14.7)(110,35.3)
\multiput(91,4.2)(1.792,3.755){11}{\Line(0,0)(1.075,2.253)}
\multiput(91,25)(1.2,0){16}{\line(1,0){0.6}}
\multiput(134.3,25)(1.2,0){15}{\line(1,0){0.6}}
\put(110,40){\vector(0,-1){2.5}}
\linethickness{.7pt}
\Line(2,7.5)(5.7,7.5)
\Line(5.7,7.5)(24.3,42.7)
\Line(24.3,42.7)(28,42.7)
\Line(44.5,13.4)(48.5,13.4)
\qbezier(48.5,13.4)(55.5,13.4)(58,25)
\qbezier(58,25)(60.5,36.6)(67.5,36.6)
\Line(67.5,36.6)(71.2,36.6)
\Line(87.2,14.7)(91,14.7)
\qbezier(91,14.7)(97,14.7)(100.5,25)
\qbezier(100.5,25)(104,35.3)(110,35.3)
\Line(110,35.3)(113.7,35.3)
\Line(130.2,25)(134.3,25)
\qbezier(134.3,25)(139,22)(143.5,25)
\qbezier(143.5,25)(148,29.4)(152.5,25)
\Line(152.5,25)(156.5,25)
\put(110.7,44.5){\makebox(0,0)[l]{$\scriptstyle c$}}
\put(110.7,37){\makebox(0,0)[l]{$\scriptstyle b$}}
\put(110.7,25){\makebox(0,0)[l]{$\scriptstyle a$}}
\put(107.8,37){\makebox(0,0){\tiny 1}}
\put(106.5,29.5){\makebox(0,0){\tiny 2}}
\put(146.5,28.8){\makebox(0,0){\tiny 3}}
\end{picture}
\end{center}

\begin{center}
\begin{tabular}{@{}l@{\ }c@{\ }l@{}}
1) & Tension curve & of the total charge\\
2) & ” & of the available charge\\
3) & ” & of the residual charge.\\
\multicolumn{3}{@{}l@{}}{Total charge: = \(ac\), available charge: \(ab\), residual charge: = \(bc\).}
\end{tabular}
\end{center}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0390}{XX}{374}\WHead{L}{374}{XX. New theory of residual charge}}%
\Folio{R-0390}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0390}{374}}%
\begin{center}
5.
\end{center}

\begin{center}
\textbf{Solution of the problem in the simplest case, when there is no outflow or inflow through the surfaces.}
\end{center}

After this overview and geometrical representation of the quantities sought, I turn to calculating them from the stated law. I first consider the case in which there is no free electricity in the interior at the start and a unit of mass per unit area is imparted to the surfaces, but afterward there is no outflow or inflow through the surfaces.

The conditions for determining \(u\) are
\[
\begin{array}{@{}l@{\ }l@{\qquad}l@{}}
\text{for} & t>0,\ a>x>-a & \dfrac{\partial^2u}{\partial x^2}=-\varrho,\ \ \dfrac{\partial\varrho}{\partial t}+\varrho-\dfrac{\partial^2\varrho}{\partial x^2}=0\\[3ex]
 & t=0,\ a>x>-a & \dfrac{\partial u}{\partial x}=1\\[3ex]
 & t>0,\ x=\pm a & \dfrac{\partial u}{\partial x}=0,\ \ \dfrac{\partial u}{\partial x}+\dfrac{\partial\varrho}{\partial x}=0;
\end{array}
\]
the last two say that both the quantities of electricity in the surfaces and the flow through them, and hence the electromotive force, are to be \(=0\).

Two expressions satisfy these conditions, one useful for small values of \(t\), the other for large ones.

If we write
\[
\int\limits_{\lambda}^{\infty}e^{-\lambda\lambda}\,d\lambda=\varphi(\lambda)
\]
and
\[
\int\limits_{\lambda}^{\infty}\varphi(\lambda)\,d\lambda=\tfrac{1}{2}\,e^{-\lambda\lambda}-\lambda\varphi(\lambda)=\psi(\lambda),
\]
for short, then \textls{first}
\[
u-u_0=e^{-t}\left[x+\frac{4\sqrt{t}}{\sqrt{\pi}}\sum_{1,\infty}^{n}(-1)^n\left(\psi\left(\frac{a(2n-1)-x}{2\sqrt{t}}\right)-\psi\left(\frac{a(2n-1)+x}{2\sqrt{t}}\right)\right)\right],
\]
and \textls{second}
\[
u-u_0=e^{-t}\sum\frac{(-1)^{n-1}\,2a}{\pi\pi(n-\frac{1}{2})^2}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t}\sin(n-\tfrac{1}{2})\frac{x\pi}{a}.
\]
satisfy the conditions.

These give the following results:

\noindent for the distribution of electricity\WMark{*)}\PrintNote{R-0390-1}{374}{\WMark{*)}\, Cf. \textls{Jacobi}. Fundamenta nova theoriae functionum ellipticarum. §§ 61, 63.}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0391}{XX}{375}\WHead{R}{375}{in electrical condensers.}}%
\Folio{R-0391}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0391}{375}}%
\begin{align*}
\varrho = -\frac{\partial^2 u}{\partial x^2} &= \frac{e^{-t}}{\sqrt{\pi t}}\sum(-1)^{n-1}\left(e^{-\frac{(a(2n-1)-x)^2}{4t}} - e^{-\frac{(a(2n-1)+x)^2}{4t}}\right)\\
&= \frac{2e^{-t}}{a}\sum(-1)^{n-1}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t}\sin(n-\tfrac{1}{2})\frac{x\pi}{a};
\end{align*}
for the total charge
\begin{align*}
Q_t^* = \left(\frac{\partial u}{\partial x}\right)_0 &= e^{-t}\left(1 + \frac{4}{\sqrt{\pi}}\sum(-1)^n\varphi\left(\frac{(n-\frac{1}{2})a}{\sqrt{t}}\right)\right)\\
&= e^{-t}\sum\frac{(-1)^{n-1}2}{(n-\frac{1}{2})\pi}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t};
\end{align*}
for the available charge
\begin{align*}
L_t^* = \frac{u_a - u_{-a}}{2a} &= e^{-t}\left\{1 - \frac{2\sqrt{t}}{a\sqrt{\pi}}\left(1 + 4\sum(-1)^n\psi\left(\frac{an}{\sqrt{t}}\right)\right)\right\}\\
&= e^{-t}\sum\frac{2}{\pi\pi(n-\frac{1}{2})^2}\,e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t};
\end{align*}
for the residual charge
\begin{gather*}
r_t^* = \left(\frac{\partial u}{\partial x}\right)_0 - \frac{u_a - u_{-a}}{2a}\\
\begin{aligned}
&= \frac{2\sqrt{t}\,e^{-t}}{a\sqrt{\pi}}\left\{1 + 4\sum(-1)^n\left(\psi\left(\frac{an}{\sqrt{t}}\right) + \frac{a}{2\sqrt{t}}\varphi\left(\frac{(n-\frac{1}{2})a}{\sqrt{t}}\right)\right)\right\}\\
&= e^{-t}\sum\frac{2}{\pi(n-\frac{1}{2})}\left((-1)^{n-1} - \frac{1}{\pi(n-\frac{1}{2})}\right)e^{-(n-\frac{1}{2})^2\frac{\pi\pi}{aa}t}.
\end{aligned}
\end{gather*}

\begin{center}
6.

\textbf{Reduction of the general problem to this simplest case.}
\end{center}

To reduce the case in which electricity flows out and in through the surfaces to this simplest case, let \(\chi(t)\) denote the expression for the difference in tension \(u - u_0\) at time \(t\) in this simplest case; for negative values of \(t\), let \(\chi(t) = 0\).

If we now want to determine the tension that arises when the quantities \(\pm\mu\) are imparted to the surfaces \((x = \pm a)\) at time 0, then the quantities \(\pm\mu'\) at time \(t'\), the quantities \(\pm\mu''\) at time \(t''\), \Wdots{3}, we have
\[
u - u_0 = \mu\chi(t) + \mu'\chi(t-t') + \mu''\chi(t-t'') + \Wcdots{3};
\]
for this value satisfies all the conditions given for determining it.

If there is a continuous outflow and inflow of electricity, we get
\[
u - u_0 = \int\limits_0^t\chi(t-\tau)\frac{d\mu}{d\tau}d\tau,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0392}{XX}{376}\WHead{L}{376}{XX. New theory of residual charge}}%
\Folio{R-0392}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0392}{376}}%
\noindent where \(\pm\frac{d\mu}{d\tau}\,d\tau\Sic{83}\) denotes the quantity of electricity flowing inward through the surface \((x = \pm a)\) during the time element \(d\tau\).

The two expressions can be combined in the expression
\[
u - u_0 = \int\limits_0^t\chi(t-\tau)\,d\mu,
\]
if we denote by \(\pm d\mu\) the quantity of electricity added during the time element \(d\tau\) at the surface \((x = \pm a)\); this quantity then has a finite value or is proportional to \(d\tau\), according as there is a sudden charge or discharge or a continuous outflow or inflow.

This expression for the tension gives
\[
Q_t = \int\limits_0^t Q^*_{t-\tau}d\mu,\quad L_t = \int\limits_0^t L^*_{t-\tau}d\mu,\quad r_t = \int\limits_0^t r^*_{t-\tau}d\mu.
\]

In these formulas times are expressed in units of \(\alpha\), and lengths in units of \(\beta\); to introduce familiar units of measure, we need only replace \(a\) and \(x\) by \(\frac{a}{\beta}\) and \(\frac{x}{\beta}\), and \(t\) and \(\tau\) by \(\frac{t}{\alpha}\) and \(\frac{\tau}{\alpha}\).

\begin{center}
7.

\textbf{Comparison of the calculation with the observations.}
\end{center}

Now to compare the formulas we have found with the actual course of the formation of residual charge, as established with such great precision by Professor \textls{Kohlrausch's} measurements published in \textls{Poggendorff's} Annalen, it is probably best to start from the fact that the charge curve comes close to a parabola with a gradually decreasing parameter, that is, that the quantity \(\frac{L_0 - L_t}{\sqrt{t}}\) decreases slowly.

According to the formula derived for \(L_t\), \(L_0 - L_t\) is proportional to \(\sqrt{t}\) for very small values of \(t\), and specifically
\[
\frac{L_0 - L_t}{\sqrt{t}} = L_0\frac{2}{\sqrt{\pi}}\sqrt{\frac{\beta\beta}{aa\alpha}}.
\]
From the measurements we must assume that this proportionality still holds approximately during the observations.

One should therefore be able to determine the time \(\frac{aa}{\beta\beta}\alpha\) to a rough approximation from the observations, and then
\begin{gather*}
\frac{L_0^* - e^{\frac{t}{\alpha}}L_t^*}{\sqrt{t}} =\\
L_0^*\frac{2}{\sqrt{\pi}}\sqrt{\frac{\beta\beta}{aa\alpha}}\left(1 - 4\psi\left(\sqrt{\frac{aa\alpha}{\beta\beta t}}\right) + 4\psi\left(2\sqrt{\frac{aa\alpha}{\beta\beta t}}\right) - 4\psi\left(3\sqrt{\frac{aa\alpha}{\beta\beta t}}\right) + \Wcdots{3}\right)
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0393}{XX}{377}\WHead{R}{377}{in electrical condensers.}}%
\Folio{R-0393}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0393}{377}}%
\noindent is indeed a function that decreases slowly as \(t\) increases. Even so, \(\frac{L_0 - L_t}{\sqrt{t}}\) would increase with \(t\) if one assigned \(\frac{1}{\alpha}\) an appreciable value. The same also seems to follow if one assumes a substantial loss through the air, at least if one takes \textls{Coulomb's} law as the basis for it.

For a first treatment of the observations, one will therefore have to take the time \(\alpha\) (that is, the glass's resistance to conduction for electromotive forces in accordance with \textls{Coulomb's} law) to be infinitely large, neglect the loss through the air, and confine oneself at first to finding how far an appropriate choice of \(\frac{aa}{\beta\beta}\alpha\) can account for the observations.

Once we have made sure that the assumptions of the calculation are approximately right, a closer comparison of the calculation with the observations is wasted work unless we have the chance to look for the sources of the differences between calculation and observation with the help of experiment, so as to make the corrections called for by departures from the assumptions of the calculation. Since I lack the means for an experimental study of the subject, I have had to leave off pursuing it for the time being.

\begin{center}
8.

\textbf{Relation of this problem to electrometry and to the theory\\
of related phenomena.}
\end{center}

The quantity \(\frac{\beta\beta}{aa\alpha}\), about \(\frac{1}{2000}\) for jar \(b\), gives the quotient \(\dfrac{\text{antielectric force}}{\text{resistance to conduction}}\) for the glass of the jar in \textls{absolute} measure, if the thickness of the jar is taken as the unit of length and the second as the unit of time. For this determination it does not matter how the unit of electromotive force is made to depend on the unit of electric mass; but the constants \(\alpha\) and \(\beta\beta\) would give the resistance to conduction and the antielectric force in a measure different from \textls{Weber's}, in which the unit of electromotive force is set by the effects of the unit of mass according to \textls{Ampère's} law.

To compare the case investigated here with the phenomena in good conductors, it may help to consider the steady state%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0394}{XX}{378}\WHead{L}{378}{XX. New theory of residual charge in electrical condensers.}}%
\Folio{R-0394}{Works\enspace / \enspace XX}{rie-rest}{\PrintNumber{R-0394}{378}}%
when the difference in tension between the surfaces is kept constant (or the inflow is constant). For this state we have

the density in the interior: \(\varrho = -\dfrac{\partial^2 u}{\partial x^2} = e^x - e^{-x}\),

the tension: \(u = u_0 - e^x + e^{-x} + x(e^a + e^{-a})\),

the difference in tension between the surfaces:
\[
u_a - u_{-a} = 2\bigl(a(e^a + e^{-a}) - (e^a - e^{-a})\bigr),
\]

the total charge: \(\left(\dfrac{\partial u}{\partial x}\right)_0 = e^a + e^{-a} - 2\),

the residual charge: \(\left(\dfrac{\partial u}{\partial x}\right)_0 - \dfrac{u_a - u_{-a}}{2a} = \dfrac{e^a - e^{-a}}{a} - 2\),

the quantity that flows through in unit time:
\[
= -\Sic{84}\left(\frac{\partial u}{\partial x} + \frac{\partial\varrho}{\partial x}\right) = -(e^a + e^{-a}),
\]
or quantities proportional to these by a common factor; for simplicity, as above, \(\alpha\) is taken as the unit of time, \(\beta\) as the unit of length, and as the unit of tension the tension inside a sphere of radius 1 when electricity is distributed over its surface with density 1.

It seems to me particularly important to test the conjectured law for gases and, if it holds, to determine the constants \(\alpha\) and \(\beta\). The observations of \textls{Riess}\WMark{*)}\PrintNote{R-0394-1}{378}{\WMark{*)}\, Pogg. Ann., vol. 71, p. 359.} and \textls{Kohlrausch}\WMark{**)}\PrintNote{R-0394-2}{378}{\WMark{**)}\, Pogg. Ann., vol. 72, p. 374.}, according to which \textls{Coulomb's} law does not hold for the loss of electricity to the air in an enclosed space, may serve as a starting point for this investigation, and to this end it would probably be desirable to begin with a set of measurements of the loss of electricity inside a reasonably regular enclosed space.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0395,level=1]{XXI. Linear differential equations with algebraic coefficients}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0395}{XXI}{379}\WHead{N}{}{}}%
\Folio{R-0395}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0395}{379}}%
\begin{center}
{\Large XXI.}

\medskip
{\large Two general theorems on linear differential equations\\
with algebraic coefficients.}

\smallskip
{\small\textbf{(Feb. 20, 1857.)}}
\end{center}

Every solution of a homogeneous linear differential equation of the \(n\)th order can, as is well known, be expressed as a linear combination of \(n\) independent particular solutions with constant coefficients. If the coefficients of the differential equation are rational functions of the independent variable \(x\), each branch of the functions that satisfy it, which generally speaking are many-valued, can be expressed linearly with constant coefficients in terms of \(n\) functions defined unambiguously for every value of \(x\), though of course they must then be discontinuous along a certain system of lines. But if the coefficients are algebraic functions of \(x\) that can be expressed rationally in terms of \(x\) and a \(\mu\)-valued algebraic function of \(x\), then to each branch of this \(\mu\)-valued function there corresponds a group of \(n\) independent particular solutions, so that in this case each branch of a solution of the differential equation can be represented as a linear expression in at most \(\mu n\) single-valued functions, but this expression will always contain only \(n\) of them belonging to one group. From these preliminary remarks, since every nonhomogeneous linear differential equation can easily be turned into a homogeneous one of the next higher order, one will see that the following theorems cover all linear differential equations with algebraic coefficients.

Let \(y_1, y_2, \Wdots{3}, y_n\) be functions of \(x\) that are single-valued and finite for all complex values of this quantity except \(a, b, c, \Wdots{3}, g\), and that on a circuit of \(x\) around one of these branch values turn into linear functions of their former values with constant coefficients.

To specify them more closely, divide the aggregate of complex values into two domains by a closed%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0396}{XXI}{380}\WHead{L}{380}{XXI. Two general theorems on linear differential equations}}%
\Folio{R-0396}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0396}{380}}%
line that passes through all the branch values \((g, \Wdots{3}, c, b, a)\) in succession, so that in each of these domains the functions remain completely separate and vary continuously, and take the values of the functions in the domain on the positive side of this line as given. Now on a positive circuit of \(x\) around \(a\), let \(y_1\) go into \(\Wsum\limits_{i=1}^{i=n} A_i^{(1)} y_i\); \(y_2\) into \(\Wsum A_i^{(2)} y_i, \Wdots{3}\); \(y_n\) into \(\Wsum A_i^{(n)} y_i\); and likewise on a positive circuit around \(b\), let \(y_\nu\) go into \(\Wsum B_i^{(\nu)} y_i\), etc., and on a positive circuit around \(g\), let \(y_\nu\) go into \(\Wsum G_i^{(\nu)} y_i\).

If, for brevity, we now denote the system of the \(n\) values \((y_1, y_2, \Wdots{3}, y_n)\) by \((y)\), the system of the \(nn\) coefficients
\[
\begin{array}{llll}
A_1^{(1)} & A_2^{(1)} & \Wdots{3} & A_n^{(1)}\\
A_1^{(2)} & A_2^{(2)} & \Wdots{3} & A_n^{(2)}\\
\multicolumn{4}{c}{\Wrowdots{6}{9em}}\\
A_1^{(n)} & A_2^{(n)} & \Wdots{3} & A_n^{(n)}
\end{array}
\]
by \((A)\), the system of the \(B\) coefficients by \((B)\), \(\Wdots{3}\), that of the \(G\) coefficients by \((G)\), and the values formed from \((y)\) by means of the system of coefficients \((A)\), namely \(\Wsum A_i^{(1)} y_i, \Wsum A_i^{(2)} y_i, \Wdots{3}, \Wsum A_i^{(n)} y_i\), by \((A)(y_1, y_2, \Wdots{2}, y_n) = (A)(y)\), then these systems of coefficients satisfy the equation
\[
(G)(F)\Wdots{3}(B)(A) = (0), \tag*{(1)}
\]
where \((0)\) denotes a system of coefficients that changes nothing, or, in other words, one in which the coefficients on the diagonal running down to the right are \(= 1\) and all the others \(= 0\). In fact, if \(x\) traverses the entire boundary line, moving from each branch value to the next on the positive side but then going around each such branch value in the positive direction, the functions \((y)\) pass in succession into \((G)(y)\), \((G)(F)(y)\), and finally into \((G)(F)\Wdots{2}(B)(A)(y)\). But the effect is the same if \(x\) travels along the negative side of the boundary line, or around the entire boundary of the domain on the negative side; in that case \((y_1, y_2, \Wdots{2}, y_n)\) must return to their former values, since they are single-valued throughout that domain.

We will denote a system of \(n\) functions with the properties just stated by
\[
Q\left(\begin{array}{@{}c@{\;}c@{\;}c@{}} a & b & c\\ A & B & C \end{array}\Wcdots{3}\begin{array}{@{}c@{}} g\\ G \end{array}\,x\right).
\]

Now put in one class all the systems for which the branch values and the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0397}{XXI}{381}\WHead{R}{381}{with algebraic coefficients.}}%
\Folio{R-0397}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0397}{381}}%
substitutions that occur around them have prescribed values satisfying equation (1), as will soon turn out to be the case for infinitely many systems. By a theorem often used by \textls{Jacobi} and easy to prove, any substitution can, generally speaking, be decomposed into three substitutions, the last of which is the inverse of the first, while in the middle one all the coefficients off the diagonal are \(= 0\), so that each quantity to which it is applied is merely multiplied by a factor. Thus, for example, we can write
\[
(A) = (\alpha)\left\{\begin{array}{llll}
\lambda_1, & 0 & \Wdots{2} & 0\\
0, & \lambda_2 & \Wdots{2} & 0\\
. & . & . & .\\
0, & 0 & \Wdots{2} & \lambda_n
\end{array}\right\}(\alpha)^{-1},
\]
where \((\alpha)^{-1}\) denotes the inverse substitution of \((\alpha)\). The quantities \(\lambda\) are then the \(n\) roots of an equation of the \(n\)th degree completely determined by \((A)\). If this equation had equal roots, we would have to give the middle substitution a slightly different form; but for simplicity we will exclude this case for the time being and assume that it does not occur in the decomposition of the substitutions \((A)\), \((B)\), \(\Wdots{3}\), \((G)\). The substitution \((\alpha)\) can be changed into
\[
(\alpha)\left\{\begin{array}{llll}
l_1, & 0, & \Wdots{2} & 0\\
0, & l_2, & \Wdots{2} & 0\\
. & . & . & .\\
0, & 0, & \Wdots{2} & l_n
\end{array}\right\}
\]
by appending a substitution that does nothing but multiply; but as the equations that determine it show, this form includes all its possible values.

On a positive circuit of \(x\) around \(a\), the values of the functions \(y\) pass from \((p_1, p_2, \Wdots{2}, p_n)\) to \((A)(p)\). The values of the functions formed from \((y)\) by the substitution \((\alpha)^{-1}\),
\[
(z_1, z_2, \Wdots{2}, z_n) = (\alpha)^{-1}(y),
\]
therefore pass from \((\alpha)^{-1}(p)\) to
\[
(\alpha)^{-1}(A)(p) = \left\{\begin{array}{llll}
\lambda_1, & 0, & \Wdots{2} & 0\\
0, & \lambda_2, & \Wdots{2} & 0\\
. & . & . & .\\
0, & 0, & \Wdots{2} & \lambda_n
\end{array}\right\}(\alpha)^{-1}(p);
\]
in other words, \((z_1, z_2, \Wdots{2}, z_n)\) passes into \((\lambda_1 z_1, \lambda_2 z_2, \Wdots{2}, \lambda_n z_n)\).

If a function \(z\) acquires the constant factor \(\lambda\) on a positive circuit of \(x\) around \(a\), then multiplying it by a power of \((x - a)\) turns it into a function that is single-valued in the neighborhood of \(a\). In fact, \((x - a)^\mu\) acquires, on%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0398}{XXI}{382}\WHead{L}{382}{XXI. Two general theorems on linear differential equations}}%
\Folio{R-0398}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0398}{382}}%
a positive circuit of \(x\) around \(a\), the factor \(e^{\mu 2\pi i}\); so if we choose \(\mu\) so that \(e^{\mu 2\pi i} = \lambda\), or set \(\mu = \frac{\log\lambda}{2\pi i}\), then \(z(x - a)^{-\mu}\) is a function single-valued at \(x = a\). This function can therefore be expanded in integer powers of \((x - a)\), and \(z\) itself in powers whose exponents differ from \(\mu\) by integers.

Thus \(z_1, z_2, \Wdots{2}, z_n\) can be expanded in powers of \(x - a\) whose exponents are of the forms
\[
\frac{\log\lambda_1}{2\pi i} + m,\quad \frac{\log\lambda_2}{2\pi i} + m, \Wdots{3},\quad \frac{\log\lambda_n}{2\pi i} + m,
\]
where \(m\) denotes an integer. Let us now assume that nowhere do the functions \(y\) become infinite of infinitely high order, so that these series must terminate in the direction of descending powers, and let us denote by \(\mu_1, \mu_2, \Wdots{2}, \mu_n\) the lowest powers in these series, so that
\[
z_1(x - a)^{-\mu_1}, \Wdots{3}, z_n(x - a)^{-\mu_n}
\]
have finite, nonzero values. Obviously the difference between any two of the quantities \(\mu_1, \mu_2, \Wdots{2}, \mu_n\) can never be an integer, since the values of the quantities \(\lambda_1, \lambda_2, \Wdots{2}, \lambda_n\) are all distinct; on the other hand, the values of corresponding exponents in two systems belonging to the same class can differ only by integers, since the quantities \(\lambda_1, \lambda_2, \Wdots{2}, \lambda_n\) are completely determined by \((A)\). These exponents can serve to distinguish the different systems of functions of the same class from one another, or at least to group them, and if the exponents are known, it is enough to give, instead of \((A)\), the substitution \((\alpha)\), since the quantities \(\lambda_1, \lambda_2, \Wdots{2}, \lambda_n\) are already determined by the exponents. So to characterize the system \((y_1, y_2, \Wdots{2}, y_n)\) more precisely, we shall use the expression
\[
Q\left\{\begin{array}{ccccc}
a & b & \Wdots{3} & g & \\
(\alpha) & (\beta) & \Wdots{3} & (\vartheta) & \\
\mu_1 & \nu_1 & \Wdots{3} & \varrho_1 & x\\
\multicolumn{4}{c}{\Wrowdots{5}{8em}} & \\
\mu_n & \nu_n & \Wdots{3} & \varrho_n &
\end{array}\right\},
\]
in which the quantities in the other columns are to have the same meaning for the branch values \(b, \Wdots{2}, g\) as those in the first have for \(a\). It is plain that every system can be considered a special case of another in which some or all of the corresponding exponents are lower.

It is now not hard to prove that between any \(n + 1\) systems belonging to the same class there holds a homogeneous linear%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0399}{XXI}{383}\WHead{R}{383}{with algebraic coefficients.}}%
\Folio{R-0399}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0399}{383}}%
equation with polynomials in \(x\) as coefficients. We distinguish corresponding quantities in these \(n+1\) systems by superscripts. If we suppose that the \(n\) equations
\[
\begin{array}{l}
a_0y_1+a_1y_1^{(1)}+\Wcdots{2}+a_ny_1^{(n)}=0\\
a_0y_2+a_1y_2^{(1)}+\Wcdots{2}+a_ny_2^{(n)}=0\\
\Wrowdots{10}{15em}\\
a_0y_n+a_1y_n^{(1)}+\Wcdots{2}+a_ny_n^{(n)}=0,
\end{array}
\tag*{(2)}
\]
hold between them, then the quantities \(a_0\), \(a_1\), \Wdots{2}, \(a_n\) must be proportional to the determinants of the arrays formed by omitting in turn the 1\,st, 2\,nd, \Wdots{2}, \((n+1)\)\,st columns of the array of the \(n(n+1)\) quantities \(y\). Such a determinant \(\Wsum\pm y_1^{(1)}y_2^{(2)}\Wdots{2}y_n^{(n)}\) acquires the factor Det.\ \((A)\) on a positive circuit of \(x\) around \(a\) and cannot become infinite of infinitely high order at \(x=a\); it can therefore be expanded in powers of \(x-a\) increasing by 1. To find the lowest exponent in this expansion, we can write this determinant in the form
\[
\mathrm{Det.}\,(\alpha)\,\Wsum\pm z_1^{(1)}z_2^{(2)}\Wdots{2}z_n^{(n)}\,.
\]
For the first term in the latter determinant we have
\[
z_1^{(1)}z_2^{(2)}\Wdots{2}z_n^{(n)}=(x-a)^{\mu_1^{(1)}+\mu_2^{(2)}+\Wcdots{2}+\mu_n^{(n)}}
\]
multiplied by a function with a finite, nonzero value at \(x=a\). The lowest exponent in the expansion of this term in powers of \((x-a)\) is therefore
\[
=\mu_1^{(1)}+\mu_2^{(2)}+\Wcdots{2}+\mu_n^{(n)},
\]
and by permuting the superscripts we get from this the lowest exponents in the expansions of the other terms. Clearly the exponent sought is, generally speaking, equal to the least of these values and is in any event no smaller. If we denote the least of these values by \(\bar\mu\), the corresponding value for the second branch value by \(\bar\nu\), \Wdots{3}, and for the last by \(\bar\varrho\), then
\[
\Wsum\pm y_1^{(1)}y_2^{(2)}\Wdots{2}y_n^{(n)}\,(x-a)^{-\bar\mu}\,(x-b)^{-\bar\nu}\Wdots{2}(x-g)^{-\bar\varrho}\Sic{85}
\]
is a function of \(x\) that remains single-valued and finite for all finite complex values and at \(x=\infty\) becomes infinitely large at most of order \(-(\bar\mu+\bar\nu+\Wcdots{2}+\bar\varrho)\), and is therefore a polynomial of degree at most \(-(\bar\mu+\bar\nu+\Wcdots{2}+\bar\varrho)\). This quantity must therefore,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0400}{XXI}{384}\WHead{L}{384}{XXI. Two general theorems on linear differential equations}}%
\Folio{R-0400}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0400}{384}}%
if the function does not vanish identically, be a nonnegative integer.

The minors to which the quantities \(a_0\), \(a_1\), \Wdots{2}, \(a_n\) are proportional are thus in the same ratios as polynomials multiplied by powers of \(x-a\), \(x-b\), \Wdots{2}, \(x-g\), whose exponents differ by integers from one determinant to another. The quantities \(a_0\), \(a_1\), \Wdots{2}, \(a_n\) themselves are therefore in the same ratios as polynomials, and can be replaced by these in equations (2), which proves the theorem.

The derivatives of the functions \(y_1\), \(y_2\), \(\Wdots{2}\), \(y_n\) with respect to \(x\) obviously form a system of the same class; for the derivatives of the functions \((A)\,(y_1, y_2, \Wdots{2}, y_n)\), into which \((y_1, y_2, \Wdots{2}\,y_n)\) passes on a positive circuit of \(x\) around \(a\), are
\[
=(A)\left(\frac{dy_1}{dx},\,\frac{dy_2}{dx},\,\Wdots{2},\,\frac{dy_n}{dx}\right),
\]
since the coefficients in \((A)\) are constant. From this observation and the theorem just proved we get the two corollaries:

“\textit{The functions \(y\) of a system satisfy an \(n\)th-order differential equation whose coefficients are polynomials in \(x\).}”

\noindent and:

“\textit{Every system of the same class can be expressed linearly with rational coefficients in terms of these functions and their first \(n-1\) derivatives.}”

With the help of the latter corollary one could form a general expression for all the systems of a class, from which one would see at once that, as asserted above, the total number of systems is infinite; here, however, the corollary is to be used only to find all the systems in which not only the substitutions but also the exponents are the same. For an arbitrary system \(Y_1\), \(Y_2\), \Wdots{3}, \(Y_n\) with the same substitutions and the same exponents as \(y_1\), \(y_2\), \Wdots{2}, \(y_n\), it gives, if we write the derivatives as \textls{Lagrange} does, \(n\) linear equations of the form
\[
\begin{array}{r@{}l}
c_0Y_1&{}=b_0y_1+b_1y_1'+\Wcdots{2}+b_{n-1}y_1^{(n-1)}\\
c_0Y_2&{}=b_0y_2+b_1y_2'+\Wcdots{2}+b_{n-1}y_2^{(n-1)}\\
\multicolumn{2}{l}{\Wrowdots{13}{20em}}\\
c_0Y_n&{}=b_0y_n+b_1y_n'+\Wcdots{2}+b_{n-1}y_n^{(n-1)},
\end{array}
\]
with polynomials in \(x\) as coefficients. The function \(c_0\) depends only on the functions \(y\), and there is a finite upper bound on the degree of the functions \(b\), so they have only a finite number of coefficients. Conversely, if the functions \(Y_1\), \(Y_2\), \Wdots{2}, \(Y_n\) that follow from%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0401}{XXI}{385}\WHead{R}{385}{with algebraic coefficients.}\WSig{\textsc{Riemann}'s collected mathematical works.}{25}}%
\Folio{R-0401}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0401}{385}}%
these equations are to have the required properties, these coefficients must be such that at the branch values the exponents of these functions are no lower than those of the functions \(y\), and that the functions remain finite for all other values of \(x\). These conditions give a system of homogeneous linear equations for the coefficients of the powers of \(x\) in the functions \(b\). Solving these equations gives, if they suffice to determine the coefficients, the value const.\,\((y)\) as the most general value of the functions \((Y)\), but if they do not, an expression of the form
\[
\begin{array}{r@{}l}
Y_1&{}=ky_1+k_1Y_1^{(1)}+\Wcdots{2}+k_mY_1^{(m)}\\
\multicolumn{2}{l}{\Wrowdots{12}{18em}}\\
Y_n&{}=ky_n+k_1Y_n^{(1)}+\Wcdots{1}\quad+k_mY_n^{(m)}
\end{array}
\]
with the arbitrary constants \(k\), \(k_1\), \Wdots{3}, \(k_m\). We can take these arbitrary constants one at a time and determine each as a function of the others so that the leading term in the expansion of one of the functions \((\alpha)^{-1}(Y)\), \((\beta)^{-1}(Y)\), \Wdots{3}, \((\vartheta)^{-1}(Y)\) vanishes, raising the sum of the exponents each time by at least one, so that in the end the sum of the exponents is raised by at least \(m\) and the number of arbitrary constants diminished by as much. In this way, from every system of \(n\) functions one can derive another with higher exponents, which is completely determined by the substitutions and the exponents in its characteristic up to a constant factor common to all the functions. Let this factor too be fixed by setting the coefficient of the lowest power of \(x-a\) in the expansion of the first of the functions \((\alpha)^{-1}\,(y)\) equal to 1, so that the functions \(y\) are uniquely determined.\WMark{*)}\PrintNote{R-0401-1}{385}{\WMark{*)}\, This is as far as a fully worked-out manuscript of \textls{Riemann's} goes. At the point where the words in small print begin, the remark “not correct from here on” stands in the margin. Still, I thought I should not suppress this passage altogether, since it does contain the seeds of a further development of the important theory outlined in it. --- On a few sheets containing drafts of the preceding paper, there is an outline for continuing these investigations, which I give below as nearly unchanged as possible.\hfill W.}

{\small Then we need only grasp precisely how these functions vary as the position of one of the branch values, for example \(a\), changes, to reach the theorem that the quantities \(y\), besides forming a system of functions of \(x\), form a similar system as functions of \(a\), with the branch values \(b\), \(c\), \(d\), \Wdots{3}, \(g\), \(x\) and substitutions compounded from \((A),(B),\Wdots{3},(F)\). In case it is impossible to vary the functions with \(a\) in such a way\par}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0402}{XXI}{386}\WHead{L}{386}{XXI. Two general theorems on linear differential equations}}%
\Folio{R-0402}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0402}{386}}%
{\small\noindent that all the substitutions remain constant---because they contain fewer arbitrary constants than there are conditions to be met for this---one can consider the system a special case of a system with lower exponents, in which, for these particular values of \(a\), \(b\), \Wdots{3}, \(g\), the coefficients of some leading terms in the series for \((\alpha)^{-1}(y)\), \((\beta)^{-1}(y)\), \Wdots{3}, \((\vartheta)^{-1}(y)\) vanish.

By this theorem the quantities \(y_1\), \(y_2\), \Wdots{3}, \(y_n\) are functions of the \(p\) variables \(a\), \(b\), \(\Wdots{3}\), \(g\), \(x\) which, when all the variables return to their former values, either take their former values again or pass into linear expressions in their former values, with a constant system of coefficients compounded in some way from the \(p-2\) arbitrarily given systems \((A)\), \((B)\), \((C)\), \(\Wdots{3}\), \((F)\).

For the present I must forgo any further investigation of these functions of several variables and of the means the last theorem offers for integrating linear differential equations. I will only add that an integral of an algebraic function can be considered a special case of the functions treated here, and that applying these principles to such an integral leads to the functions that the general \(\vartheta\)-series with arbitrary moduli of periodicity represent.\par}

\begin{center}
\textbf{Determination of the form of the differential equation.}
\end{center}

The next task for a theory of linear differential equations based on these principles will be to find the simplest systems of each class, and to that end to determine first the form of the differential equation more closely. If we now follow \textls{Lagrange} and take the functions \(y^{(1)}\), \(y^{(2)},\Wdots{3}, y^{(n)}\) above to mean the successive derivatives of the function \(y\), then equations (2) represent the differential equation they satisfy. The degree of the polynomials that can be used as coefficients is found as follows: each differentiation with respect to \(x\) lowers all the exponents in the characteristic by one, provided that none is an integer. Thus
\[
\sum\pm\,(y_1y_2^{(1)}\Wdots{3}y_n^{(n-1)})\,(x-a)^{-\bar\mu}\,(x-b)^{-\bar\nu}\Wdots{3}(x-g)^{-\bar\varrho}=X_0
\]
remains finite and single-valued everywhere if we set
\[
\bar\mu=\Wsum\nolimits_i\mu_i-\frac{n\pdot n-1}{2}\,;\;\bar\nu=\Wsum\nolimits_i\nu_i-\frac{n\pdot n-1}{2}\,;\Wdots{2};\bar\varrho=\Wsum\nolimits_i\varrho_i-\frac{n\pdot n-1}{2}.
\]
At \(x=\infty\), since the functions \(y\) remain finite and single-valued, \(\Wsum\pm y_1y_2^{(1)}\Wdots{2}y_n^{(n-1)}\) becomes infinitely small of order \(n\,(n-1)\). The degree of the polynomial \(X_0\) is therefore
\[
r=(m-2)\,\frac{n\pdot n-1}{2}-s,
\]
where \(m\) denotes the number of branch values and \(s\) the sum of the exponents in the characteristic.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0403}{XXI}{387}\WHead{R}{387}{with algebraic coefficients.}\WSig{}{25*}}%
\Folio{R-0403}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0403}{387}}%
If, in the system of the \(n\pdot n+1\) quantities \(y\), we leave out the \((n+1-t)\)th column instead of the last, then, generally speaking, the determinant formed from them must be multiplied by powers of \(x-a\), \(x-b,\Wdots{3}, x-g\) higher by \(t\), and in this way it becomes a polynomial of degree \(r+(m-1)t\) [only for \(t=n\) is this degree \(r+(m-2)n\)].

If we denote the product \((x-a)\,(x-b)\Wdots{3}(x-g)\) by \(\omega\), we can therefore put the differential equation in the form
\[X_ny+\omega X_{n-1}y'+\Wcdots{3}+\Sic{86}\omega^n X_0y^{(n)}=0,\]
where the quantities \(X_t\) are polynomials of degree \(r+(m-1)t\). [\(X_n\) of degree \(r+(m-2)n\).]

Now investigate what conditions the coefficients of these functions must satisfy so that branching occurs only at the values \(a, b,\Wdots{3}, g\) and the exponents of discontinuity there have the prescribed values. There is no branching if and only if all solutions of the differential equation can be expanded in integer powers of the increment in \(x\), or, in other words, if the expansion of \(y\) by \textls{Maclaurin's} theorem contains \(n\) arbitrary constants. This is always the case if \(a_n\) is different from 0. Thus we need only investigate the case \(a_n=0\). If we put the differential equation in the form
\[b_0y+b_1\,(x-a)\,y'+b_2(x-a)^2y''+\Wcdots{3}+b_n\,(x-a)^ny^{(n)}=0,\]
then for the function \(y\) to have the prescribed character around \(x=a\), \(\mu_1, \mu_2, \Wdots{2}, \mu_n\) must all be roots of the equation
\[b_0+b_1\,\mu+\Wcdots{3}+b_n\mu\,(\mu-1)\Wdots{3}(\mu-n+1)=0.\]
This gives \(n\) conditions on the functions \(X\) and furthermore requires, since all the quantities \(\mu\) are finite and distinct, that \(b_n\) not be 0 at \(x=a\). The same applies to the other roots \(b, c,\Wdots{3}, g\) of \(\omega=0\). Thus \(X_0=0\) cannot have a root in common with \(\omega=0\).

If now (for a root of \(X_0=0\)) \(a_n=0\) but \(a_{n-1}\) is different from 0, then (at that root) \(y, y',\Wdots{3}, y^{(n-2)}\) can be chosen arbitrarily, but \(y^{(n-1)}\) is then determined by the differential equation
\[a_n\,y^{(n)}+a_{n-1}\,y^{(n-1)}+\Wcdots{3}+a_0\,y=0,\]
so that \(n-1\) arbitrary constants occur in the first \(n-1\) terms of the \textls{Maclaurin} series, while the last constant occurs no earlier than the \((n+1)\)st. Let us suppose that it first appears in the \((n+h)\)th.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0404}{XXI}{388}\WHead{L}{388}{XXI. Two general theorems on linear differential equations}}%
\Folio{R-0404}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0404}{388}}%
Now if in the \(h\)th derivative of the differential equation,
\[a_ny^{(n+h)}+(ha_n'+a_{n-1})y^{(n+h-1)}+\Wcdots{3}=0,\]
we use the preceding derivatives and the differential equation itself to eliminate the quantities \(y^{(n+h-2)},\Wdots{4}, y^{(n-1)}\), then the coefficients of \(y^{(n+h-1)}\), \(y^{(n-2)}\), \(y^{(n-3)}\), \(\Wdots{2}\), \(y\) must all vanish, since these quantities are independent of one another. We thus get
\[ha_n'+a_{n-1}=0,\]
so \(a_n'\) is different from 0; we get \(n-1\) further equations as well, making \(n\) equations of condition for the coefficients of the functions \(X\).

Suppose, second, that \(a_n\) and \(a_{n-1}\) vanish simultaneously while \(a_{n-2}\) remains finite, so that the first \(n-2\) terms of the \textls{Maclaurin} series contain \(n-2\) arbitrary constants, and assume that the next constant first appears in the \((n+h-1)\)th term and the last in the \((n+h'-1)\)th. Then, for \(y^{(n+h-2)}\) and \(y^{(n+h'-2)}\) to be independent of the values of the lower derivatives, we get the equations
\[
\begin{aligned}
a_n'=0,\quad &\frac{h\pdot h-1}{2}\,a_n''+ha_{n-1}'+a_{n-2}=0,\\
&\frac{h'\pdot h'-1}{2}\,a_n''+h'a_{n-1}'+a_{n-2}=0,
\end{aligned}
\]
so that \(a_n''\) and \(a_{n-1}'\) are different from zero, as well as \(2n-3\) further equations. We thus get two linear factors of \(a_n=0\) and \(2n\) conditions for the functions \(X\).

In much the same way, if \(a_n\), \(a_{n-1}\), and \(a_{n-2}\) vanish simultaneously while \(a_{n-3}\) remains finite, and the last three arbitrary constants first appear in the \((n+h-2)\)th, \((n+h'-2)\)th, and \((n+h''-2)\)th terms, we find the conditions
\[
\begin{gathered}
a_n'=0,\quad a_n''=0,\ a_{n-1}'=0,\\
\frac{h\pdot h-1\pdot h-2}{1\pdot 2\pdot 3}\,a_n'''+\frac{h\pdot h-1}{1\pdot 2}\,a_{n-1}''+ha_{n-2}'+a_{n-3}=0
\end{gathered}
\]
for \(h, h', h''\), and \(3n-6\) further equations. Thus \(a_n\) has three and only three equal roots, and \(3n\) conditions must be satisfied. By generalizing these arguments, we see at once that each linear factor of \(X_0\) entails \(n\) conditions among the functions \(X\)\WMark{*)}\PrintNote{R-0404-1}{388}{\WMark{*)}\, \textls{Riemann's} manuscript says nothing about the behavior of the differential equation for infinite values of \(x\); the count of the constants is only sketched. The editor has therefore filled in what follows as well as possible. It was already pointed out in the first edition that moving one of the points of discontinuity to infinity gives a substantial simplification. This simplification, carried out here, also avoids an error in the count of the constants in the first edition, to which Dr. Hilbert drew my attention.\quad W.}.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0405}{XXI}{389}\WHead{R}{389}{with algebraic coefficients.}}%
\Folio{R-0405}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0405}{389}}%
Let us now assume that one of the singular points, say \(g\), lies at infinity, and let \(\omega\) denote the function of degree \((m-1)\) given by
\[\omega=(x-a)\,(x-b)\Wcdots{3}.\]

Let the determinants with \(n\) rows formed from the matrix
\[
\begin{array}{c}
y_1,\ y_1'\Wcdots{3}y_1^{(n)}\\[2pt]
y_2,\ y_2'\Sic{87}\Wcdots{3}y_2^{(n)}\\[2pt]
\Wrowdots{5}{5.5em}\\[2pt]
y_n,\ y_n'\Wcdots{3}y_n^{(n)}
\end{array}
\]
be denoted by \(\Delta_0, \Delta_1, \Wdots{3}, \Delta_n\), so that \(y_1, y_2, \Wdots{3}, y_n\) are particular solutions of the differential equation
\[y\Delta_0+y'\Delta_1+y''\Delta_2+\Wdots{3}+y^{(n)}\Delta_n=0.\]
The function
\[\Delta_k\,(x-a)^{-\Wsum\mu}\;(x-b)^{-\Wsum\nu}\Wdots{3}\omega^{-k+\frac{n\pdot n+1}{2}}=X_{n-k}\]
is then, as already noted above, a polynomial in \(x\) whose degree we can find by considering the singular point \(x=\infty\). Namely, if \(r_t\) denotes the degree of \(X_t\), then
\[r_t=r+(m-2)t,\]
where
\[r=(m-2)\,\frac{n\pdot n-1}{2}-s\]
is the degree of \(X_0\) and
\[s=\Wsum\mu+\Wsum\nu+\Wcdots{2}+\Wsum\varrho\]
is an integer.

The differential equation for \(y\) can now be put in the form
\[\omega^n X_0\,y^{(n)}+\omega^{n-1}X_1y^{(n-1)}+\Wdots{3}+\omega\,X_{n-1}\,y'+X_n\,y=0,\]
and because of the \(r\) zeros of \(X_0\), which are not to be among the singular points, \(rn\) conditions must, by what precedes, hold among the constants in this differential equation.

Thus the number of constants still at our disposal in the differential equation (since one coefficient may be set \(=1\)) is
\[\sum(r_t+1)-1-rn=r+n+(m-2)\,\frac{n\pdot n+1}{2},\]
or, substituting the value of \(r\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0406}{XXI}{390}\WHead{L}{390}{XX. Two general theorems on linear differential equations, etc.}}%
\Folio{R-0406}{Works\enspace / \enspace XXI}{rie-rest}{\PrintNumber{R-0406}{390}}%
\[-s+(m-2)\,n^2+n;\]
and in an arbitrary system of \(n\) particular integrals \(y_1, y_2\Wcdots{3}y_n\), with a further \(n^2\) constants of integration, there are
\[-s+(m-1)n^2+n\]
undetermined constants.

There are \(mn^2\) coefficients in the substitutions \((A)\), \((B)\Wdots{3}(G)\), and so that many conditions would have to be met if these substitutions were prescribed arbitrarily. But these substitutions are subject to condition (1), so that \(n^2\) of the conditions mentioned follow identically from the others. Thus \((m-1)n^2\) conditions remain, and the number of constants still available is \(n-s\). This number must be at least \(=1\), since a factor common to all the \(y\) must remain arbitrary, and from this it follows that
\[s\mathrel{\overset{=}{<}}n-1.\]
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0407,level=1]{XXII. On families of isothermal curves}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0407}{XXII}{391}\WHead{N}{}{}}%
\Folio{R-0407}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0407}{391}}%
\begin{center}
{\Large XXII.}

\bigskip
{\large Mathematical treatise attempting to answer the question\\
proposed by the illustrious Academy of Paris:}
\end{center}

“Trouver quel doit être l'état calorifique d'un corps solide homogène indéfini pour qu'un système de courbes isothermes, à un instant donné, restent isothermes après un temps quelconque, de telle sorte que la température d'un point puisse s'exprimer en fonction du temps et de deux autres variables indépendantes.”\WMark{*)}\PrintNote{R-0407-1}{391}{\WMark{*)}\, This answer to the prize problem set by the Paris Academy in 1858 and withdrawn in 1868 was submitted to the Academy by \textls{Riemann} on July 1, 1861. The answer was not awarded the prize because the methods used to find the results are not given in full. The state of his health kept \textls{Riemann} from carrying out the fuller treatment of the subject that he had planned.} [To find what the state of heat of an unbounded homogeneous solid must be for a system of curves that are isothermal at a given instant to remain isothermal after any length of time, so that the temperature of a point can be expressed as a function of the time and of two other independent variables.]

\begin{flushright}
\small\textbf{And by these principles the way is paved to greater things.}
\end{flushright}

\begin{center}
1.
\end{center}

We will take up the question proposed by the illustrious Academy by first solving the more general question:

{\setlength{\leftskip}{2.5em}\noindent what the properties of the body that govern the motion of heat must be, and how the heat must be distributed, for there to be a system of curves that always remain isothermal,\par}

\noindent then

{\setlength{\leftskip}{2.5em}\noindent selecting from the general solution of this problem the cases in which those properties turn out to be the same everywhere, that is, in which the body is homogeneous.\par}

\begin{center}
\textbf{First part.}
\end{center}

\begin{center}
2.
\end{center}

To take up the first question, we must consider the motion of heat in any body. If \(u\) denotes the temperature at time%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0408}{XXII}{392}\WHead{L}{392}{XXII. Mathematical essay attempting to answer}}%
\Folio{R-0408}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0408}{392}}%
\(t\) at the point \((x_1, x_2, x_3)\), the general equation according to which this function \(u\) varies is known to have the following form:
\[
\begin{aligned}
&\frac{\partial\left(a_{1,1}\frac{\partial u}{\partial x_1}+a_{1,2}\frac{\partial u}{\partial x_2}+a_{1,3}\frac{\partial u}{\partial x_3}\right)}{\partial x_1}\\
+&\frac{\partial\left(a_{2,1}\frac{\partial u}{\partial x_1}+a_{2,2}\frac{\partial u}{\partial x_2}+a_{2,3}\frac{\partial u}{\partial x_3}\right)}{\partial x_2}\\
+&\frac{\partial\left(a_{3,1}\frac{\partial u}{\partial x_1}+a_{3,2}\frac{\partial u}{\partial x_2}+a_{3,3}\frac{\partial u}{\partial x_3}\right)}{\partial x_3}=h\frac{\partial u}{\partial t}.
\end{aligned}
\tag*{(I)}
\]
In this equation the quantities \(a\) denote the resultant conductivities, and \(h\) denotes the specific heat per unit volume, that is, the product of the specific heat and the density; we take them to be arbitrarily given functions of \(x_1\), \(x_2\), \(x_3\). We restrict our investigation to the case in which the conductivity is the same in each pair of opposite directions and the quantities \(a\) therefore satisfy the relation
\[
a_{\iota,\iota'}=a_{\iota',\iota}.
\]
Moreover, since heat moves from a warmer place to a cooler one, the quadratic form
\[
\begin{pmatrix}
a_{1,1},\; a_{2,2},\; a_{3,3}\\
a_{2,3},\; a_{3,1},\; a_{1,2}
\end{pmatrix}
\]
must be positive.

\begin{center}
3.
\end{center}

Now in equation (I), in place of the rectangular coordinates \(x_1, x_2, x_3\), let us introduce any three new independent variables \(s_1\), \(s_2\), \(s_3\).

The easiest way to find this transformation of equation (I) is to note that, with \(\delta u\) denoting any infinitely small variation of \(u\), the equation is the necessary and sufficient condition for the integral
\[
\delta\int\int\int\sum_{\iota,\iota'}a_{\iota,\iota'}\frac{\partial u}{\partial x_\iota}\frac{\partial u}{\partial x_{\iota'}}dx_1\,dx_2\,dx_3+\int\int\int 2h\frac{\partial u}{\partial t}\delta u dx_1 dx_2 dx_3
\tag*{(\textit{A})}
\]
taken over the body to depend only on the value of the variation \(\delta u\) on the surface. When we introduce the new variables, this expression (\(A\)) becomes
\[
\delta\int\int\int\sum_{\iota,\iota'}b_{\iota,\iota'}\frac{\partial u}{\partial s_\iota}\frac{\partial u}{\partial s_{\iota'}}ds_1\,ds_2\,ds_3+\int\int\int 2k\frac{\partial u}{\partial t}\delta u\,ds_1\,ds_2\,ds_3,
\tag*{(\textit{B})}
\]
where for brevity we put
\[
\frac{\displaystyle\sum_{\iota,\iota'}a_{\iota,\iota'}\tfrac{\partial s_\mu}{\partial x_\iota}\tfrac{\partial s_\nu}{\partial x_{\iota'}}}{\displaystyle\sum\pm\tfrac{\partial s_1}{\partial x_1}\tfrac{\partial s_2}{\partial x_2}\tfrac{\partial s_3}{\partial x_3}}=b_{\mu,\nu},\qquad
\frac{h}{\displaystyle\sum\pm\tfrac{\partial s_1}{\partial x_1}\tfrac{\partial s_2}{\partial x_2}\tfrac{\partial s_3}{\partial x_3}}=k.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0409}{XXII}{393}\WHead{R}{393}{the question proposed by the illustrious Academy of Paris.}}%
\Folio{R-0409}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0409}{393}}%
If, then, the quadratic forms
\[
\text{(1)}\quad\begin{pmatrix}
a_{1,1},\; a_{2,2},\; a_{3,3}\\
a_{2,3},\; a_{3,1},\; a_{1,2}
\end{pmatrix}\qquad
\text{(2)}\quad\begin{pmatrix}
b_{1,1},\; b_{2,2},\; b_{3,3}\\
b_{2,3},\; b_{3,1},\; b_{1,2}
\end{pmatrix}
\]
have determinants \(A\), \(B\) and adjoint forms
\[
\text{(3)}\quad\begin{pmatrix}
\alpha_{1,1},\; \alpha_{2,2},\; \alpha_{3,3}\\
\alpha_{2,3},\; \alpha_{3,1},\; \alpha_{1,2}
\end{pmatrix}\qquad
\text{(4)}\quad\begin{pmatrix}
\beta_{1,1},\; \beta_{2,2},\; \beta_{3,3}\\
\beta_{2,3},\; \beta_{3,1},\; \beta_{1,2},
\end{pmatrix}
\]
we find that
\[
A=B\sum\pm\frac{\partial s_1}{\partial x_1}\frac{\partial s_2}{\partial x_2}\frac{\partial s_3}{\partial x_3}
\]
and
\[
\beta_{\mu,\nu}=\sum_{\iota,\iota'}\alpha_{\iota,\iota'}\frac{\partial x_\iota}{\partial s_\mu}\frac{\partial x_{\iota'}}{\partial s_\nu},
\]
and hence that
\[
\sum_{\iota,\iota'}\alpha_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}=\sum_{\iota,\iota'}\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}
\]
and
\[
\frac{h}{A}=\frac{k}{B}.
\]

So it is easy to see that to transform equation (I) we need only transform the expression \(\Wsum\limits_{\iota,\iota'}\alpha_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\).

This being so, we can solve our general problem by first asking what the functions \(b_{\iota,\iota'}\) and \(k\) of \(s_1\), \(s_2\), \(s_3\) must be like so that \(u\) can be independent of one of these quantities. Once we have answered that question, we will be able to form the expression \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\). Then, to find whether, for given values of the quantities \(a_{\iota,\iota'}\) and of the quantity \(h\), \(u\) can become a function of time and only two variables, and in precisely which cases, we must ask whether that expression \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) can be transformed into the given form; and we will see below that this question can be treated by much the same method that \textls{Gauss} used in the theory of curved surfaces.

\begin{center}
4.
\end{center}

First, then, let us ask what the functions \(b_{\iota,\iota'}\) and \(k\) of \(s_1\), \(s_2\), \(s_3\) must be like so that \(u\) can be independent of one of these quantities. To simplify the notation, let us denote the quantities \(s_1, s_2, s_3\) by \(\alpha\), \(\beta\), \(\gamma\) and the form (2) by
\[
\begin{pmatrix}
a,\; b,\; c\\
a',\; b',\; c'.
\end{pmatrix}
\]
If \(u\) is independent of \(\gamma\), the differential\Sic{88} equation will have the form
\[
a\frac{\partial^2u}{\partial\alpha^2}+2c'\frac{\partial^2u}{\partial\alpha\,\partial\beta}+b\frac{\partial^2u}{\partial\beta^2}+e\frac{\partial u}{\partial\alpha}+f\frac{\partial u}{\partial\beta}-k\frac{\partial u}{\partial t}=F=0,
\tag*{(II)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0410}{XXII}{394}\WHead{L}{394}{XXII. Mathematical essay attempting to answer}}%
\Folio{R-0410}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0410}{394}}%
\noindent where
\[
\frac{\partial a}{\partial\alpha}+\frac{\partial c'}{\partial\beta}+\frac{\partial b'}{\partial\gamma}=e,\quad
\frac{\partial b}{\partial\beta}+\frac{\partial c'}{\partial\alpha}+\frac{\partial a'}{\partial\gamma}=f.
\]

By giving \(\gamma\) different fixed values in equation (II), we get different equations among the six derivatives of \(u\), with coefficients that do not depend on \(\gamma\). If \(m\) of these equations are independent of one another, say
\[
F_1=0,\ F_2=0,\Wdots{3},\ F_m=0,
\]
so that all the others follow from them, then for every value of \(\gamma\) the equation \(F=0\) must follow from these \(m\) equations; hence \(F\) must have the form
\[
c_1F_1+c_2F_2+\Wcdots{3}+c_mF_m,
\]
in which only the quantities \(c\) depend on \(\gamma\).

Let us now look a little more closely at each of the cases where \(m\) is \(1, 2, 3, 4\), and try at the same time to simplify the equations independent of \(\gamma\) into which the equation \(F=0\) splits.

First case, \(m=1\).

If \(m=1\), the ratios of the coefficients in equation (II) will not depend on \(\gamma\). But by introducing in place of \(\gamma\) the new variable \(\int k\,d\gamma\), we can always arrange for \(k\) to be \(=1\), so that all the coefficients become independent of \(\gamma\). Further, by introducing new variables in place of \(\alpha\), \(\beta\), we can always make \(a\) and \(b\) vanish. For this will happen if the expression \(b\,d\alpha^2-\Sic{89}2c'\,d\alpha\,d\beta+a\,d\beta^2\) (which cannot be the square of a linear differential expression if (2) is a positive form) is reduced to the form \(m\,d\alpha'\,d\beta'\) and the quantities \(\alpha'\), \(\beta'\) are taken as independent variables.

In this case, then, the differential equation (II) can be reduced to the form
\[
2c'\frac{\partial^2u}{\partial\alpha\,\partial\beta}+e\frac{\partial u}{\partial\alpha}+f\frac{\partial u}{\partial\beta}=\frac{\partial u}{\partial t},
\]
and in the form (2) \(a\), \(b\) will then be \(=0\), \(a'\) and \(b'\) will be linear functions of \(\gamma\), and \(c'\) will be independent of \(\gamma\). It is clear, moreover, that in this case the temperature will always remain independent of \(\gamma\) if the initial temperature is any function of \(\alpha\) and \(\beta\) alone.

Second case, \(m=2\).

If equation (II) splits into two equations independent of \(\gamma\), we can use one to eliminate \(\frac{\partial u}{\partial t}\) from the other. For brevity, let us write the latter as
\[
\varDelta u=0,
\tag*{(1)}
\]
and the former as%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0411}{XXII}{395}\WHead{R}{395}{the question proposed by the illustrious Academy of Paris.}}%
\Folio{R-0411}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0411}{395}}%
\[
\varLambda u=\frac{\partial u}{\partial t},
\tag*{(2)}
\]

\noindent where \(\varDelta\) and \(\varLambda\) denote characteristic expressions formed from \(\partial_\alpha\) and \(\partial_\beta\).

It is easy to see that we can change the independent variables in the first equation so that \(\varDelta\) takes one of the forms
\[
\begin{array}{l}
\text{either}=\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\\[4pt]
\text{or}=\partial_\alpha^2+e\partial_\alpha+f\partial_\beta\\[4pt]
\text{or}=\partial_\alpha,
\end{array}
\]

\noindent without excluding the values \(e=0\), \(f=0\).

Since
\[
0=\partial_t\varDelta u=\varDelta\partial_t u=\varDelta\varLambda u,
\]

\noindent it follows from these two equations (1) and (2) that
\[
\varDelta\varLambda u=0.
\tag*{(3)}
\]

We must now distinguish two cases: either this equation (3) follows from equation (1), (\(\alpha\)), so that
\[
\varDelta\varLambda=\varTheta\varDelta,
\]

\noindent with \(\varTheta\) denoting a new characteristic expression, or it does not follow from it, (\(\beta\)), and gives a new equation independent of \(\varDelta u\).

To examine the first case (\(\alpha\)) for at least one form of \(\varDelta\), let us suppose that
\[
\varDelta=\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta.
\]

\noindent We can then reduce \(\varDelta\varLambda u\), using the equation \(\varDelta u=0\), to an expression that contains only derivatives taken with respect to one variable at a time, and all of whose coefficients must be zero. Since the term containing \(\partial_\alpha\partial_\beta\) can be eliminated using the equation \(\varDelta u=0\), let us put
\[
\varLambda=a\partial_\alpha^2+b\partial_\beta^2+c\partial_\alpha+d\partial_\beta
\]

\noindent and form the expression
\[
\varDelta\varLambda-\varLambda\varDelta.
\]

\noindent Since the coefficients of \(\partial_\alpha^3\), \(\partial_\beta^3\) in this expression must vanish, we find \(\dfrac{\partial a}{\partial\beta}=0\), \(\dfrac{\partial b}{\partial\alpha}=0\). Hence, if we exclude the special cases \(a=0\), \(b=0\), we can change the independent variables so as to make \(a=b=1\). Now, by setting the coefficients of \(\partial_{\alpha}^2\), \(\partial_\beta^2\) in the reduced expression \(\varDelta\varLambda\) equal to zero, we find
\[
\frac{\partial c}{\partial\beta}=2\frac{\partial e}{\partial\alpha},\quad\frac{\partial d}{\partial\alpha}=2\frac{\partial f}{\partial\beta},
\]

\noindent so we can put%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0412}{XXII}{396}\WHead{L}{396}{XXII. Mathematical essay attempting to answer}}%
\Folio{R-0412}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0412}{396}}%
\[
\begin{aligned}
\varDelta&=\partial_\alpha\partial_\beta+\frac{\partial m}{\partial\beta}\partial_\alpha+\frac{\partial n}{\partial\alpha}\partial_\beta\\
\varLambda&=\partial_\alpha^2+\partial_\beta^2+2\frac{\partial m}{\partial\alpha}\partial_\alpha+2\frac{\partial n}{\partial\beta}\partial_\beta,
\end{aligned}
\]

\noindent where \(m\), \(n\) denote functions of \(\alpha\), \(\beta\) that must now satisfy two differential equations for the coefficients of \(\partial_\alpha\), \(\partial_\beta\) in the reduced expression \(\varDelta\varLambda\) to vanish.

In just the same way we find, in the remaining special cases, the simplest forms of \(\varDelta\) and \(\varLambda\) that satisfy the condition
\[
\varDelta\varLambda=\varTheta\varDelta.
\]

\noindent But we will not linger here over an investigation that is more lengthy than difficult.

It is clear, moreover, that in this case the temperature will always remain independent of \(\gamma\) if the initial temperature is any function of \(\alpha\) and \(\beta\) satisfying the equation \(\varDelta u=0\); for from the equations
\[
\begin{gathered}
\varDelta u=0\\
\varLambda u=\frac{\partial u}{\partial t}
\end{gathered}
\]

\noindent it follows that \(0=\varTheta\varDelta u=\varDelta\varLambda u=\varDelta\partial_t u=\dfrac{\partial\varDelta u}{\partial t}\), and so the equation \(\varDelta u=0\) continues to hold if it holds initially and the function \(u\) varies according to the equation \(\varLambda u=\dfrac{\partial u}{\partial t}\). The law of the motion of heat, that is, the equation \(F=0\), is then satisfied.

\begin{center}
5.
\end{center}

There remains the other special case (\(\beta\)), in which \(\varDelta\varLambda u=0\) is independent of \(\varDelta u=0\). To include at the same time the cases that follow, \(m=3\), \(m=4\), let us examine the more general assumption that, besides the equation \(\varDelta u=0\), we have any linear differential equation \(\varTheta u=0\) that does not contain \(\dfrac{\partial u}{\partial t}\) and is independent of \(\varDelta u=0\).

If \(\varDelta\) has the form \(\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\), we can use the equation \(\varDelta u=0\) to eliminate from the expression \(\varTheta\) all derivatives taken with respect to both variables.

Now we must distinguish two cases.

If the derivatives in the expression \(\varTheta\) with respect to one or the other variable, say with respect to \(\beta\), all drop out together, we get a differential equation containing only derivatives with respect to \(\alpha\), of the form
\[
\sum_\nu a_\nu\frac{\partial^\nu u}{\partial\alpha^\nu}=0;
\tag*{(1)}
\]

\noindent otherwise we can always derive a differential equation of the form%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0413}{XXII}{397}\WHead{R}{397}{the question proposed by the illustrious Academy of Paris.}}%
\Folio{R-0413}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0413}{397}}%
\[
\sum_\nu a_\nu\frac{\partial^\nu u}{\partial t^\nu}=0,
\tag*{(2)}
\]

\noindent that is, one containing only derivatives with respect to \(t\).

For in this case the expressions \(\varLambda u\), \(\varLambda^2u\), \(\varLambda^3u\), \Wdots{2}, which are equal to the derivatives of \(u\) with respect to \(t\), can always be transformed using the equations \(\varDelta u=0\), \(\varTheta u=0\) so that they contain only derivatives with respect to one or the other variable, and of no higher order than those in \(\varTheta u\). Since there are only finitely many of these derivatives, it is obvious that we can find an equation of form (2) by elimination. The coefficients \(a_\nu\) of both equations are functions of \(\alpha\), \(\beta\).

We should note that one or the other of these equations always holds, even if \(\varDelta\) is not of the form \(\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\). The special case in which \(\varDelta=\partial_\alpha^2+e\partial_\alpha+f\partial_\beta\) can be treated under either case, since the equation \(\varDelta u=0\) lets us eliminate from both \(\varTheta u\) and \(\varLambda u\) all derivatives with respect to \(\beta\); once this is done, it is easy to derive an equation of each form. If \(f=0\), this case, like the case \(\varDelta=\partial_\alpha\), must be treated under the first case.

Now let us examine the latter case more closely.

It is known that the general solution of the equation
\[
\sum_\nu a_\nu\frac{\partial^\nu u}{\partial t^\nu}=0
\]

\noindent is made up of terms of the form \(f(t)e^{\lambda t}\), where \(f(t)\) denotes a polynomial in \(t\) and \(\lambda\) a quantity independent of \(t\); and it is easy to see that each of these terms must satisfy equation (I). We will now show that \(\lambda\) cannot be a function of \(x_1\), \(x_2\), \(x_3\).

Let \(kt^n\) be the term of highest degree in the function \(f(t)\), and let us distinguish two cases.

1\textsuperscript{0}. When \(\lambda\) is real, or is of the form \(\mu+\nu i\) with \(\mu\), \(\nu\) functions of a single real variable \(\alpha\) that depends on \(x_1\), \(x_2\), \(x_3\), substituting \(u=f(t)e^{\lambda t}\) into the left-hand side of equation (I) gives for the coefficient of \(t^{n+2}e^{\lambda t}\)
\[
=k\left(\frac{\partial\lambda}{\partial\alpha}\right)^2\sum_{\iota,\iota'}a_{\iota,\iota'}\frac{\partial\alpha}{\partial x_\iota}\frac{\partial\alpha}{\partial x_{\iota'}}.
\]

But this quantity cannot vanish unless
\[
\frac{\partial\alpha}{\partial x_1}=\frac{\partial\alpha}{\partial x_2}=\frac{\partial\alpha}{\partial x_3}=0,
\]

\noindent that is, unless \(\alpha=\mathrm{const.}\), since the form
\[
\begin{pmatrix}
a_{1,1}, & a_{2,2}, & a_{3,3}\\
a_{2,3}, & a_{3,1}, & a_{1,2}
\end{pmatrix}
\]

\noindent is positive, as we noted above.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0414}{XXII}{398}\WHead{L}{398}{XXII. Mathematical essay attempting to answer}}%
\Folio{R-0414}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0414}{398}}%
2\textsuperscript{0}. When \(\lambda\) is of the form \(\mu+\nu i\) and \(\mu\), \(\nu\) are independent functions of \(x_1\), \(x_2\), \(x_3\), the quantities \(\mu+\nu i\) and \(\mu-\nu i\) can be taken as independent variables \(\alpha\) and \(\beta\), and \(u\) itself will contain, besides the term \(f(t)e^{\alpha t}\), the complex conjugate term \(\varphi(t)e^{\beta t}\). Now if
\[
\varDelta u=a\frac{\partial^2u}{\partial\alpha^2}+b\frac{\partial^2u}{\partial\alpha\partial\beta}+c\frac{\partial^2u}{\partial\beta^2}+e\frac{\partial u}{\partial\alpha}+f\frac{\partial u}{\partial\beta},
\]

\noindent then by substituting \(u=f(t)e^{\alpha t}\) into the equation \(\varDelta u=0\) and setting the coefficient of \(t^{n+2}e^{\alpha t}\) equal to zero, we get \(a=0\), and likewise \(c=0\) on substituting \(u=\varphi(t)e^{\beta t}\). Hence we can use the equation \(\varDelta u=0\) to transform the equation \(\varLambda u=\dfrac{\partial u}{\partial t}\) so that it contains only derivatives taken with respect to one variable at a time. But on substituting
\[
u=f(t)e^{\alpha t},\quad u=\varphi(t)e^{\beta t},
\]

\noindent we find that the coefficient of the highest derivative with respect to each variable is \(=0\), so all these derivatives in turn must drop out of the equation \(\varLambda u=\dfrac{\partial u}{\partial t}\), which is absurd, since by hypothesis \(u\) is not constant.

In the latter case, then, the function \(u\) is made up of a finite number of terms of the form \(f(t)e^{\lambda t}\), in which \(\lambda\) is constant and \(f(t)\) is a polynomial in \(t\).

In the former case, when we have an equation of the form
\[
\sum a_\nu\frac{\partial^\nu u}{\partial\alpha^\nu}=0,
\tag*{(1)}
\]

\noindent the function \(u\) will have the form
\[
u=\sum_\nu q_\nu p_\nu,
\]

\noindent with \(p_1\), \(p_2\), \Wdots{3} denoting particular solutions of equation (1), and \(q_1\), \(q_2\), \Wdots{2} arbitrary constants, or functions of \(\beta\) and \(t\) alone. If we substitute this expression into the equation
\[
\varLambda u=\frac{\partial u}{\partial t},
\]

\noindent we get an equation of the form
\[
\sum PQ=0,
\]

\noindent in which the quantities \(Q\) are derivatives of the quantities \(q\), and so functions of \(\beta\) and \(t\) alone, while the quantities \(P\) are functions of \(\alpha\) and \(\beta\) alone. But we saw above that if such an equation consists of \(n\) terms, it rests on \(\mu\) linear equations among the functions \(Q\) and \(n-\mu\) equations among the functions \(P\), with coefficients that are functions of \(\beta\) alone, where \(\mu\) denotes any one of the numbers 0, 1, 2, \Wdots{2}, \(n\). We thus get%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0415}{XXII}{399}\WHead{R}{399}{the question proposed by the illustrious Academy of Paris.}}%
\Folio{R-0415}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0415}{399}}%
expressions for the \(\frac{\partial q}{\partial t}\) in terms of derivatives of the \(q\) with respect to \(\beta\), with no dependence on \(\alpha\).

Let us now go through the individual cases of our problem that fall under this case.

When \(m=2\) and \(\varDelta\) is of the form \(\partial_\alpha\partial_\beta+e\partial_\alpha+f\partial_\beta\), the reduced equation \(\varDelta\varLambda u=0\), if it turns out to be free of derivatives with respect to \(\beta\), will take the form
\[\frac{\partial^3u}{\partial\alpha^3}+r\frac{\partial^2u}{\partial\alpha^2}+s\frac{\partial u}{\partial\alpha}=0,\]
so that \(u\) will have the form
\[ap+bq+c,\]
with \(a\), \(b\), \(c\) denoting functions of \(\beta\) and \(t\) alone, and \(p\) and \(q\) functions of \(\alpha\) and \(\beta\) alone. Now in place of \(\alpha\) we can introduce \(q\) as an independent variable. This gives
\[u=ap+b\alpha+c,\]
where only \(p\) is now a function of both variables \(\alpha\) and \(\beta\). By substituting this expression into the equations
\[\varDelta u=0,\qquad\varLambda u=\frac{\partial u}{\partial t}\]
we can easily find the forms of the coefficients.

There remains the case in which one of the equations into which the equation \(F=0\) splits already has form (1), and hence has the form
\[r\frac{\partial^2u}{\partial\alpha^2}+s\frac{\partial u}{\partial\alpha}=0.\]
Then we will have \(u=ap+b\), where \(a\) and \(b\) denote functions of \(\beta\) and \(t\) alone and \(p\) a function of \(\alpha\) and \(\beta\) alone. If in place of \(\alpha\) we introduce \(p\) as an independent variable, we get
\[u=a\,\alpha+b,\qquad\frac{\partial^2u}{\partial\alpha^2}=0.\]

We have found, then, that if \(m\) is \(=2\), that is, if the equation \(F=0\) splits into two equations
\[\begin{aligned}\varDelta u&=0\\ \varLambda u&=\frac{\partial u}{\partial t},\end{aligned}\]
either we have \(\varDelta\varLambda=\varTheta\varDelta\), or the function \(u\) is made up of a finite number of terms of the form \(f(t)e^{\lambda t}\), in which \(\lambda\) is constant and \(f(t)\) is a polynomial in \(t\), or it takes the form
\[\varphi(\beta,t)\,\chi(\alpha,\beta)+\alpha\varphi_1(\beta,t)+\varphi_2(\beta,t).\]
If \(m=3\), the function \(u\) is either made up of a finite number of terms \(f(t)e^{\lambda t}\) or has the form
\[\varphi(\beta,t)\alpha+\varphi_1(\beta,t).\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0416}{XXII}{400}\WHead{L}{400}{XXII. Mathematical essay attempting to answer}}%
\Folio{R-0416}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0416}{400}}%
Finally, the case \(m=4\) can be settled completely without any trouble.

For if, besides the equation \(\varLambda u=\frac{\partial u}{\partial t}\), there are three equations among
\[\frac{\partial^2u}{\partial\alpha^2},\quad\frac{\partial^2u}{\partial\alpha\,\partial\beta},\quad\frac{\partial^2u}{\partial\beta^2},\quad\frac{\partial u}{\partial\alpha},\;\;\frac{\partial u}{\partial\beta},\]
either we get an equation of the form
\[r\frac{\partial u}{\partial\alpha}+s\frac{\partial u}{\partial\beta}=0,\]
so that we can choose the independent variables in such a way that \(u\) becomes a function of only one variable, or
\[\frac{\partial^2u}{\partial\alpha^2},\quad\frac{\partial^2u}{\partial\alpha\,\partial\beta},\quad\frac{\partial^2u}{\partial\beta^2},\]
and hence also \(\varLambda u\), \(\varLambda^2u\), \(\varLambda^3u\), can be expressed in terms of \(\frac{\partial u}{\partial\alpha}\), \(\frac{\partial u}{\partial\beta}\). In that case we get an equation of the form
\[a\frac{\partial^3u}{\partial t^3}+b\frac{\partial^2u}{\partial t^2}+c\frac{\partial u}{\partial t}=0,\]
so \(u\) will have one of the forms
\[pe^{\lambda t}+qe^{\mu t}+r\ \text{or}\ (p+qt)e^{\lambda t}+r,\]
and we know from what precedes that \(\lambda\) and \(\mu\) are constants.

Now if we take \(p\) as the independent variable \(\alpha\) and substitute these expressions into the equation \(\varLambda u=\frac{\partial u}{\partial t}\), we find that \(q\) cannot be a function of \(\alpha\) alone if \(\lambda\) and \(\mu\) are unequal. Thus \(p\) and \(q\) can serve as independent variables. Moreover, from the equation \(\varLambda u=\frac{\partial u}{\partial t}\) we find \(r=\text{const.}\).

In this case, then, \(u\) is either a function of \(t\) and just one variable or takes one of the two forms
\[\alpha e^{\lambda t}+\beta e^{\mu t}+\text{const.},\quad(\alpha+\beta t)e^{\lambda t}+\text{const.},\]
not excluding the value \(\mu=0\).

Once we have found the forms the function \(u\) can take, the equations \(F_\nu=0\), which we chose not to write out for the sake of brevity, are very easy to form. Hence in each case we will know both the form
\[\begin{pmatrix}b_{1,1}, & b_{2,2}, & b_{3,3}\\ b_{2,3}, & b_{3,1}, & b_{1,2}\end{pmatrix}\]
and the adjoint form
\[\begin{pmatrix}\beta_{1,1}, & \beta_{2,2}, & \beta_{3,3}\\ \beta_{2,3}, & \beta_{3,1}, & \beta_{1,2}.\end{pmatrix}\]
If now in the expressions \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) we replace the quantities \(s_1\), \(s_2\), \(s_3\) by arbitrary functions of \(x_1\), \(x_2\), \(x_3\),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0417}{XXII}{401}\WHead{R}{401}{the question proposed by the illustrious Academy of Paris.}\WSig{\textsc{Riemann}'s collected mathematical works.}{26}}%
\Folio{R-0417}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0417}{401}}%
we will plainly get all the cases in which \(u\) can be a function of time and only two variables. We will thus have solved the first question.

It remains to ask when the expression \(\Wsum\beta_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) can be transformed into the given form \(\Wsum\alpha_{\iota,\iota'}\,dx_\iota\Sic{90}\,dx_{\iota'}\).

\begin{center}
\textbf{Second part.}
\end{center}

\begin{center}
\textls{On the transformation of the expression} \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) \textls{into the given form} \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\).
\end{center}

Since the illustrious Academy has restricted the question to homogeneous bodies, in which the resultant conductivities are constant, let us first work out the conditions under which the expression \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) can be transformed, by setting the quantities \(s\) equal to functions of \(x\), into the form \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\) with constant coefficients \(a_{\iota,\iota'}\). Then we will add a few words about transforming it into any given form.

It is well known that the expression \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\), if it is a positive form in the \(dx\), as we assume, can always be reduced to the form \(\sum\limits_\iota dx_\iota^2\). Hence if \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) can be transformed into the form \(\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\), it can also be reduced to the form \(\Wsum\limits_\iota dx_\iota^2\), and vice versa. Let us ask, then, when it can be transformed into the form \(\Wsum\limits_\iota dx_\iota^2\).

Let the determinant be \(\Wsum\pm b_{1,1}\,b_{2,2}\Wdots{3}b_{n,n}=B\) and the cofactors \(=\beta_{\iota,\iota'}\); then we will have \(\sum\limits_\iota\beta_{\iota,\iota'}\,b_{\iota,\iota'}=B\), and \(\Wsum\limits_\iota\beta_{\iota,\iota'}\,b_{\iota,\iota''}=0\) if \(\iota'\gtrless\iota''\).

If \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}=\Wsum\limits_\iota dx_\iota^2\) for any values of the \(dx\), substituting \(d+\delta\) for \(d\) also gives \(\Wsum\limits_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}=\Wsum dx_\iota\,\delta x_\iota\) for any values of the \(dx\) and \(\delta x\).

Hence, if we express the quantities \(ds_\iota\) in terms of the \(dx_\iota\) and the quantities \(\delta x_\iota\) in terms of the \(\delta s_\iota\), it follows that
\[\frac{\partial x_{\nu'}}{\partial s_\nu}=\sum_\iota b_{\nu,\iota}\frac{\partial s_\iota}{\partial x_{\nu'}}\tag*{(1)}\]
and therefore
\[\frac{\partial s_\iota}{\partial x_{\nu'}}=\sum_\nu\frac{\beta_{\nu,\iota}}{B}\,\frac{\partial x_{\nu'}}{\partial s_\nu}.\tag*{(2)}\]
From this, since
\[\sum_\nu\frac{\partial s_\iota}{\partial x_\nu}\,\frac{\partial x_\nu}{\partial s_\iota}=1\ \text{ and }\sum_\nu\frac{\partial s_\iota}{\partial x_\nu}\,\frac{\partial x_\nu}{\partial s_{\iota'}}=0,\ \text{ if }\iota\gtrless\iota',\]
we further deduce%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0418}{XXII}{402}\WHead{L}{402}{XXII. Mathematical essay attempting to answer}}%
\Folio{R-0418}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0418}{402}}%
\[
\sum_{\nu}\frac{\partial x_\nu}{\partial s_\iota}\frac{\partial x_\nu}{\partial s_{\iota'}}=b_{\iota,\iota'},\qquad\text{(4)}\quad\sum_{\nu}\frac{\partial s_\iota}{\partial x_\nu}\frac{\partial s_{\iota'}}{\partial x_\nu}=\frac{\beta_{\iota,\iota'}}{B}
\tag*{(3)}
\]
and, by differentiating formula (3),
\[
\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_\iota\,\partial s_{\iota''}}\frac{\partial x_\nu}{\partial s_{\iota'}}+\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}\frac{\partial x_\nu}{\partial s_\iota}=\frac{\partial b_{\iota,\iota'}}{\partial s_{\iota''}}\Sic{91}.
\tag*{(4)}
\]

Now from these expressions for
\[
\frac{\partial b_{\iota,\iota'}}{\partial s_{\iota''}},\quad\frac{\partial b_{\iota,\iota''}}{\partial s_{\iota'}},\quad\frac{\partial b_{\iota',\iota''}}{\partial s_\iota}
\]
we find
\[
2\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}\frac{\partial x_\nu}{\partial s_\iota}=\frac{\partial b_{\iota,\iota'}}{\partial s_{\iota''}}+\frac{\partial b_{\iota,\iota''}}{\partial s_{\iota'}}-\frac{\partial b_{\iota',\iota''}}{\partial s_\iota},
\tag*{(5)}
\]
and if we denote this quantity by \(p_{\iota,\iota',\iota''}\), we get
\[
2\,\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}=\sum_{\iota}\frac{\partial s_\iota}{\partial x_\nu}\,p_{\iota,\iota',\iota''}.
\tag*{(6)}
\]
Differentiating the quantities \(p_{\iota,\iota',\iota''}\) once more gives
\[
\frac{\partial p_{\iota,\iota',\iota''}}{\partial s_{\iota'''}}-\frac{\partial p_{\iota,\iota',\iota'''}}{\partial s_{\iota''}}=2\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota''}}\,\frac{\partial^2 x_\nu}{\partial s_\iota\,\partial s_{\iota'''}}-2\sum_{\nu}\frac{\partial^2 x_\nu}{\partial s_{\iota'}\,\partial s_{\iota'''}}\,\frac{\partial^2 x_\nu}{\partial s_\iota\,\partial s_{\iota''}}.
\]
Thus, substituting the values just found in formulas (6) and (4), we arrive at
\[
\begin{split}
&\frac{\partial^2 b_{\iota,\iota''}}{\partial s_{\iota'}\,\partial s_{\iota'''}}+\frac{\partial^2 b_{\iota',\iota'''}}{\partial s_\iota\,\partial s_{\iota''}}-\frac{\partial^2 b_{\iota,\iota'''}}{\partial s_{\iota'}\,\partial s_{\iota''}}-\frac{\partial^2 b_{\iota',\iota''}}{\partial s_\iota\,\partial s_{\iota'''}}\\
&+\tfrac{1}{2}\sum_{\nu,\nu'}\bigl(p_{\nu,\iota',\iota'''}\,p_{\nu',\iota,\iota''}-p_{\nu,\iota,\iota'''}\,p_{\nu',\iota',\iota''}\bigr)\,\frac{\beta_{\nu,\nu'}}{B}=0.
\end{split}
\tag*{(I)}
\]

The functions \(b\) must therefore satisfy equations of this kind when \(\Wsum\limits_{\iota,\iota'} b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) can be transformed into the form \(\Wsum\limits_{\iota} dx_\iota^2\). We will denote the left-hand sides of these equations by
\[
(\iota\,\iota',\ \iota''\,\iota''').
\]

To see more clearly the nature of these equations, let us form the expression
\[
\delta\delta\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}-2d\delta\sum b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}+dd\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta s_{\iota'},
\]
choosing the second-order variations \(d^2\), \(d\delta\), \(\delta^2\) so that
\begin{gather*}
\delta'\sum b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}\Sic{92}-\delta\sum b_{\iota,\iota'}\,ds_\iota\,\delta's_{\iota'}-d\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta's_{\iota'}=0\\
\delta'\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}-2d\sum b_{\iota,\iota'}\,ds_\iota\,\delta's_{\iota'}=0\\
\delta'\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta s_{\iota'}-2\delta\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta's_{\iota'}=0,
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0419}{XXII}{403}\WHead{R}{403}{the question proposed by the illustrious Academy of Paris.}\WSig{}{26*}}%
\Folio{R-0419}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0419}{403}}%
\noindent where \(\delta'\) denotes any variation. With this choice we find for this expression
\[
=\sum(\iota\,\iota',\ \iota''\,\iota''')\,(ds_\iota\,\delta s_{\iota'}-ds_{\iota'}\,\delta s_\iota)\,(ds_{\iota''}\,\delta s_{\iota'''}-ds_{\iota'''}\,\delta s_{\iota''}).
\tag*{(II)}
\]

Now the way this expression was formed makes it immediately clear that a change of independent variables transforms it into an expression that depends on the new form of \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) according to the same rule. But if the quantities \(b\) are constant, all the coefficients of expression (II) become equal to zero. So if \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) can be transformed into a similar expression with constant coefficients, expression (II) must vanish identically.

It is just as clear that, if expression (II) does not vanish, the expression
\[
-\tfrac{1}{2}\,\frac{\displaystyle\sum(\iota\,\iota',\ \iota''\,\iota''')\,(ds_\iota\,\delta s_{\iota'}-ds_{\iota'}\,\delta s_\iota)\,(ds_{\iota''}\,\delta s_{\iota'''}-ds_{\iota'''}\,\delta s_{\iota''})}{\displaystyle\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\sum b_{\iota,\iota'}\,\delta s_\iota\,\delta s_{\iota'}-\Bigl(\sum b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}\Bigr)^2}
\tag*{(III)}
\]
does not change when the independent variables are changed, and that it also remains unchanged if we replace the variations \(ds_\iota\), \(\delta s_\iota\) by any independent linear expressions \(\alpha ds_\iota+\beta\delta s_\iota\), \(\gamma ds_\iota+\delta\delta s_\iota\) in them. Now the maximum and minimum values of this function (III) of \(ds_\iota\), \(\delta s_\iota\)\Sic{93} will depend neither on the form of the expression \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) nor on the values of the variations \(ds_\iota\), \(\delta s_\iota\), so from these extreme values we will be able to tell whether two expressions of this kind can be transformed into one another.

A certain geometric interpretation can shed light on these investigations. Though it rests on unfamiliar concepts, it will be useful to point it out in passing.

The expression \(\sqrt{\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}}\) can be viewed as a line element in a more general space of \(n\) dimensions that lies beyond our intuition. Now if we draw in this space from the point \((s_1,\ s_2,\ \Wdots{2}\ s_n)\) all the shortest lines for which, in their initial elements, the variations of the \(s\) are in the ratio \(\alpha ds_1+\beta\delta s_1:\alpha ds_2+\beta\delta s_2:\Wdots{3}:\alpha ds_n+\beta\delta s_n\), with \(\alpha\) and \(\beta\) denoting arbitrary quantities, these lines will form a surface that we can develop into ordinary space, which is accessible to our intuition. Expression (III) will then be the measure of curvature of this surface at the point \((s_1,\ s_2,\ \Wdots{2},\ s_n)\) \WMark{(\textsuperscript{1})}.

If we now return to the case \(n=3\), expression (II) is a quadratic form in
\[
ds_2\,\delta s_3-ds_3\,\delta s_2,\quad ds_3\,\delta s_1-ds_1\,\delta s_3,\quad ds_1\,\delta s_2-ds_2\,\delta s_1,
\]
so in this case we get six equations that the functions \(b\) must satisfy if \(\Wsum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\) is to be transformed into a form with constant%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0420}{XXII}{404}\WHead{L}{404}{XXII. Mathematical essay attempting to answer, etc.}}%
\Folio{R-0420}{Works\enspace / \enspace XXII}{rie-rest}{\PrintNumber{R-0420}{404}}%
coefficients. And with the concepts just set out, it is not difficult to show that these six conditions are sufficient for this to be possible. We should note, however, that only three of them are independent of one another.
\WRule

Now, to give a full answer to the question proposed by the illustrious Academy, we must substitute into these six equations the forms of the functions \(b\) found by the method set out above. This will give all the cases in which the temperature \(u\) in homogeneous bodies can become a function of time and only two variables.

But time did not allow us to write out these calculations. Having explained the methods we used, we must therefore content ourselves with listing the individual solutions to the proposed question.

If for brevity we consider only the simplest case, in which the temperature \(u\) varies according to the law
\[
\frac{\partial^2 u}{\partial x_1^2}+\frac{\partial^2 u}{\partial x_2^2}+\frac{\partial^2 u}{\partial x_3^2}=aa\,\frac{\partial u}{\partial t},
\tag*{(I)}
\]
a case to which, as we know, the others can easily be reduced, the case \(m=1\) can occur only when \(u\) is constant either along parallel straight lines, or along circles or helices so that, with the rectangular coordinates \(z\), \(r\cos\varphi\), \(r\sin\varphi\) suitably chosen, we can put \(\alpha=r\), \(\beta=z+\varphi\pdot\mathrm{const.}\).

The case \(m=2\) will occur if \(u=f(\alpha)+\varphi(\beta)\), the case \(m=3\) if \(u=\alpha e^{\lambda t}+f(\beta)\), with \(\lambda\) denoting a real constant, and finally the case \(m=4\), as we have already found above, if \(u\) is either \(=\alpha e^{\lambda t}+\beta e^{\mu t}+\mathrm{const.}\), or \(=(\alpha+\beta t)e^{\lambda t}+\mathrm{const.}\), or \(=f(\alpha)\).

Now, to know the forms of the function \(u\) completely, we need only note that the temperature \(u\), unless it is of the form \(\alpha e^{\lambda t}\), can be a function of time and a single variable only when it is constant on parallel planes, on cylinders with a common axis, or on concentric spheres. If \(u\) is of the form \(\alpha e^{\lambda t}\), it follows from differential equation (I) that
\[
\frac{\partial^2\alpha}{\partial x_1^2}+\frac{\partial^2\alpha}{\partial x_2^2}+\frac{\partial^2\alpha}{\partial x_3^2}=\lambda aa\alpha,
\]
and likewise in the fourth case we can easily determine the functions \(\alpha\) and \(\beta\) by substituting the values of \(u\) into differential equation (I), provided you keep in mind that in this case \(\alpha e^{\lambda t}\) and \(\beta e^{\mu t}\) can be complex conjugate quantities. \WMark{(\textsuperscript{2})}
\WRule%
\par\endgroup%
\Needspace{.27\textheight}\bigskip%
\bookmark[dest=rie-en-R-0421,level=1]{Notes to XXII}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0421}{XXII-Notes}{405}\WHead{N}{}{}}%
\Folio{R-0421}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0421}{405}}%
{\centering\large\textls{Notes.}\par}

(1) (On page 403.) These investigations give the analytic derivations of the results sketched in the paper “On the hypotheses which lie at the foundations of geometry” (p. 272). The question is what conditions allow a second-order differential expression to be transformed into another, in particular into one with constant coefficients. Since the first appearance of the paper by Riemann just mentioned, this question has been investigated closely by Christoffel and Lipschitz, who reach the same results as Riemann by different routes (Crelle's Journal vols. 70, 71, 72, 82). R. Beez later took up the subject as well (Schlömilch's Zeitschrift vols. 20, 21, 24). In this last work objections were raised to the remarks I added to the first edition on the basis of an earlier (unpublished) investigation by R. Dedekind, with the sole intention of making it easier for the reader to carry out Riemann's directions for the calculation. These objections are probably due only to the rather terse wording of those remarks. I will therefore repeat them here somewhat more fully.

Let the square of the line element in a space of \(n\) dimensions be
\[
ds^2 = \sum_{\iota,\iota'} b_{\iota,\iota'}\, ds_\iota\, ds_{\iota'}.
\]

Then the differential equations for determining the shortest lines are
\[
d\sum_{\iota} b_{\iota,\mu}\frac{ds_\iota}{dr} = \tfrac{1}{2}\, dr\sum_{\iota,\iota'}\frac{\partial b_{\iota,\iota'}}{\partial s_\mu}\,\frac{ds_\iota}{dr}\,\frac{ds_{\iota'}}{dr} \tag*{(1)}
\]
and
\[
\sum_{\iota,\iota'} b_{\iota,\iota'}\,\frac{ds_\iota}{dr}\,\frac{ds_{\iota'}}{dr} = 1,
\]
if
\[
r = \int\sqrt{\Wsum\limits_{\iota,\iota'} b_{\iota,\iota'}\, ds_\iota\, ds_{\iota'}}
\]
denotes the length of the shortest line itself from an arbitrary fixed point 0 to a variable point.

Let point 0 be the one in whose neighborhood we want to study the behavior of the space of \(n\) dimensions. Imagine shortest lines drawn from it in all directions and now introduce a system of new variables by the substitution
\[
x_1 = rc_1,\quad x_2 = rc_2,\ \Wdots{3},\quad x_n = rc_n,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0422}{XXII-Notes}{406}\WHead{L}{406}{Notes.}}%
\Folio{R-0422}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0422}{406}}%
\noindent where the quantities \(c_\iota\) are given by
\[
c_\iota = \left(\frac{ds_\iota}{dr}\right)_0,
\]
so that the relation
\[
\sum_{\iota,\iota'} b^{(0)}_{\iota,\iota'} c_\iota c_{\iota'} = 1,
\]
holds between them and they are constant along each shortest line issuing from point 0. The \(c_\iota\) appear as constants of integration of the differential equations (1), and to express the variables \(x_\iota\) as functions of the original variables \(s_\iota\), we must of course assume that these differential equations have been completely integrated.

What distinguishes these new variables, which we may call the “central coordinates of a variable point \(m\) relative to point 0,” is that they vanish at point 0 and that, as we proceed along a shortest line, their values grow in proportion to the length \(r\) of that shortest line. These properties remain if we replace \(x_1, x_2, \Wdots{2}, x_n\) by a system of \(n\) mutually independent homogeneous linear functions of these variables with constant coefficients. This allows us to arrange that \(r^2 = \Wsum x_\iota^2\), as Riemann requires in the paper on the hypotheses of geometry, II, 2, p. 279. But this is quite inessential and we will not consider it further here.

Now if, expressed in the new variables, the square of the line element is
\[
ds^2 = \sum_{\iota,\iota'} a_{\iota,\iota'} dx_\iota dx_{\iota'},
\]
then by proceeding along a shortest line issuing from 0, and thus setting \(ds^2 = dr^2\), we find at once that
\[
\sum_{\iota,\iota'} a_{\iota,\iota'} c_\iota c_{\iota'} = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'} c_\iota c_{\iota'} = 1. \tag*{(2)}
\]
Expressing the differential equations of the shortest lines in the new variables, we get for the shortest lines issuing from point 0
\[
d\sum_{\iota} a_{\mu,\iota} c_\iota = \tfrac{1}{2}\, dr\sum_{\iota,\iota'}\frac{\partial a_{\iota,\iota'}}{\partial x_\mu}\, c_\iota c_{\iota'},
\]
from which it follows that
\[
\sum_{\iota,\iota'} p_{\mu,\iota,\iota'} x_\iota x_{\iota'} = 0, \tag*{(3)}
\]
where we have set for short (p. 402)
\[
p_{\mu,\iota,\iota'} = \frac{\partial a_{\iota,\mu}}{\partial x_{\iota'}} + \frac{\partial a_{\iota',\mu}}{\partial x_\iota} - \frac{\partial a_{\iota,\iota'}}{\partial x_\mu}.
\]
Equation (3) can also be written
\[
\sum_{\iota,\iota'}\frac{\partial a_{\iota,\iota'}}{\partial x_\mu}\, x_\iota x_{\iota'} = 2\sum_{\iota,\iota'}\frac{\partial a_{\iota,\mu}}{\partial x_{\iota'}}\, x_\iota x_{\iota'}. \tag*{(3$'$)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0423}{XXII-Notes}{407}\WHead{R}{407}{Notes.}}%
\Folio{R-0423}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0423}{407}}%
\noindent Now if we write, for short,
\[
\omega_\mu = \sum_{\iota} a_{\mu,\iota} x_\iota;\ \frac{\partial\omega_\mu}{\partial x_\nu} = a_{\mu,\nu} + \sum_{\iota}\frac{\partial a_{\mu,\iota}}{\partial x_\nu}\, x_\iota,
\]
equation (3\('\)) can be written
\[
\omega_\mu + \sum_{\iota}\frac{\partial\omega_\iota}{\partial x_\mu}\, x_\iota = 2\sum_{\iota}\frac{\partial\omega_\mu}{\partial x_\iota}\, x_\iota.
\]
If we further set
\[
2\omega = \sum_{\iota}\omega_\iota x_\iota;\quad 2\,\frac{\partial\omega}{\partial x_\mu} = \omega_\mu + \sum_{\iota}\frac{\partial\omega_\iota}{\partial x_\mu}\, x_\iota,
\]
we get
\[
\frac{\partial\omega}{\partial x_\mu} = \sum_{\iota}\frac{\partial\omega_\mu}{\partial x_\iota}\, x_\iota;\quad \frac{\partial^2\omega}{\partial x_\mu\,\partial x_\nu} = \frac{\partial\omega_\mu}{\partial x_\nu} + \sum_{\iota}\frac{\partial^2\omega_\mu}{\partial x_\iota\,\partial x_\nu}\, x_\iota,
\]
and from this
\[
\frac{\partial\omega_\mu}{\partial x_\nu} - \frac{\partial\omega_\nu}{\partial x_\mu} + \sum_{\iota}\frac{\partial}{\partial x_\iota}\left(\frac{\partial\omega_\mu}{\partial x_\nu} - \frac{\partial\omega_\nu}{\partial x_\mu}\right) x_\iota = 0,
\]
which shows that the \(\dfrac{\partial\omega_\mu}{\partial x_\nu} - \dfrac{\partial\omega_\nu}{\partial x_\mu}\) are homogeneous functions of order \((-1)\). If we denote such a function by \(f(x_1, x_2, \Wdots{2}, x_n)\), then
\[
f(tx_1, tx_2, \Wdots{2}\, tx_n) = t^{-1} f(x_1, x_2, \Wdots{2}\, x_n).
\]
If, then, we assume that the coefficients \(a_{\iota,\iota'}\) and their derivatives have definite finite values at point 0, it follows, on setting \(t = 0\), that the function \(f\) must vanish identically, so that \(\dfrac{\partial\omega_\mu}{\partial x_\nu} = \dfrac{\partial\omega_\nu}{\partial x_\mu}\). Thus we also have
\[
\sum_{\iota}\frac{\partial a_{\mu,\iota}}{\partial x_\nu}\, x_\iota = \sum_{\iota}\frac{\partial a_{\nu,\iota}}{\partial x_\mu}\, x_\iota,
\]
and from this, using (3\('\)), we get
\[
\sum_{\iota,\iota'}\frac{\partial a_{\mu,\iota}}{\partial x_{\iota'}}\, x_\iota x_{\iota'} = \sum_{\iota,\iota'}\frac{\partial a_{\iota,\iota'}}{\partial x_\mu}\, x_\iota x_{\iota'} = 0,
\]
and by integrating the differential equations of the shortest line we get
\[
\sum_{\iota} a_{\mu,\iota} c_\iota = \sum_{\iota} a^{(0)}_{\mu,\iota} c_\iota, \tag*{(4)}
\]
or, on multiplying by \(r\),
\[
\sum_{\iota} a_{\mu,\iota} x_\iota = \sum_{\iota} a^{(0)}_{\mu,\iota} x_\iota.
\]
These are all identities, that is, they hold for every system of values of the independent variables \(x_\iota\).

Now if \(t_{\iota,\iota'} = t_{\iota',\iota}\) denote arbitrary functions of \(x_1, x_2, \Wdots{2}, x_n\) that, together with their derivatives up to and including the third order, have definite finite values at point 0, and if we have the identity%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0424}{XXII-Notes}{408}\WHead{L}{408}{Notes.}}%
\Folio{R-0424}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0424}{408}}%
\[
\sum_{\iota,\iota'} t_{\iota,\iota'} x_\iota x_{\iota'} = 0,
\]
then differentiating three times and setting \(x_\iota = 0\) after differentiation gives the following equations, which hold at point 0:
\[
t_{\iota,\iota'} = 0;\qquad \frac{\partial t_{\iota,\iota'}}{\partial x_{\iota''}} + \frac{\partial t_{\iota',\iota''}}{\partial x_\iota} + \frac{\partial t_{\iota,\iota''}}{\partial x_{\iota'}} = 0.
\]

If we set \(t_{\iota,\iota'} = p_{\mu,\iota,\iota'}\) here, then at point 0 we get
\[
p_{\iota,\iota',\iota''} = 0;\quad \frac{\partial p_{\iota,\iota',\iota''}}{\partial x_{\iota'''}} + \frac{\partial p_{\iota,\iota'',\iota'''}}{\partial x_{\iota'}} + \frac{\partial p_{\iota,\iota',\iota'''}}{\partial x_{\iota''}} = 0.
\]
From the first of these equations, by adding \(p_{\iota',\iota,\iota''} = 0\), we get
\[
\frac{\partial a_{\iota,\iota'}}{\partial x_{\iota''}} = 0,\quad \text{at point }0, \tag*{(5)}
\]
and from the second,
\[
2\left(\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}} + \frac{\partial^2 a_{\iota,\iota''}}{\partial x_{\iota'''}\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota,\iota'''}}{\partial x_{\iota'}\,\partial x_{\iota''}}\right) = \frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota''',\iota'}}{\partial x_\iota\,\partial x_{\iota''}} + \frac{\partial^2 a_{\iota',\iota''}}{\partial x_\iota\,\partial x_{\iota'''}}.
\]
If we interchange \(\iota\) and \(\iota'\) in this equation, add, and denote by \(S\) the sum of the six derivatives of the form \(\dfrac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\), it follows that
\[
S = 3\left(\frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} - \frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\right),
\]
and since \(S\) does not change when we interchange \(\iota'', \iota'''\) with \(\iota, \iota'\), we have
\[
\frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} = \frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}, \tag*{(6)}
\]

\begin{gather*}
\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}} + \frac{\partial^2 a_{\iota,\iota''}}{\partial x_{\iota'''}\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota,\iota'''}}{\partial x_{\iota'}\,\partial x_{\iota''}} = \frac{\partial^2 a_{\iota'',\iota'''}}{\partial x_\iota\,\partial x_{\iota'}} + \frac{\partial^2 a_{\iota''',\iota'}}{\partial x_\iota\,\partial x_{\iota''}} + \frac{\partial^2 a_{\iota',\iota''}}{\partial x_\iota\,\partial x_{\iota'''}} = 0, \tag*{(7)}\\
\text{at point 0.}
\end{gather*}

Let \(a_{\iota,\iota'}\), \(\dfrac{\partial a_{\iota,\iota'}}{\partial x_{\iota''}}\), and \(\dfrac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\) now mean the values of these quantities at point 0. Under this assumption, for a line element \(ds_0\) issuing from point 0 we have
\[
ds_0^2 = \sum_{\iota,\iota'} a_{\iota,\iota'}\, dx_\iota\, dx_{\iota'},
\]
and for a line element \(ds\) issuing from an infinitely close point with (infinitely small) coordinates \(x_1, x_2, \Wdots{2}, x_n\), we have, through terms of the second order inclusive,
\begin{align*}
ds^2 = {} & \sum_{\iota,\iota'} a_{\iota,\iota'}\, dx_\iota\, dx_{\iota'} + \sum_{\iota,\iota',\iota''}\frac{\partial a_{\iota,\iota'}}{\partial x_{\iota''}}\, x_{\iota''}\, dx_\iota\, dx_{\iota'}\\
& + \tfrac{1}{2}\sum_{\iota,\iota',\iota'',\iota'''}\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\, x_{\iota''}\, x_{\iota'''}\, dx_\iota\, dx_{\iota'}.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0425}{XXII-Notes}{409}\WHead{R}{409}{Notes.}}%
\Folio{R-0425}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0425}{409}}%
\noindent In this expression, the second term vanishes by (5), and the third,
\[
\varTheta=\tfrac{1}{2}\sum_{\iota,\iota',\iota'',\iota'''}\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota''}x_{\iota'''}\,dx_\iota\,dx_{\iota'},
\]
expresses the departure of the given space of \(n\) dimensions from flatness in the\Sic{94} surface direction determined by \(x_\iota\), \(dx_\iota\); for with the help of (6) and (7) we can put it in a form that makes it clear that it depends only on the combinations \(x_\iota\,dx_{\iota'}-x_{\iota'}\,dx_\iota\). Specifically, by permuting the indices, write \(\varTheta\) in the following four forms:
\begin{align*}
\varTheta&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota''}\,x_{\iota'''}\,dx_\iota\,dx_{\iota'}\\
&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota',\iota''}}{\partial x_{\iota}\,\partial x_{\iota'''}}\,x_{\iota}\,x_{\iota'''}\,dx_{\iota'}\,dx_{\iota''}\\
&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'''}}{\partial x_{\iota'}\,\partial x_{\iota''}}\,x_{\iota'}\,x_{\iota''}\,dx_\iota\,dx_{\iota'''}\\
&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota'',\iota'''}}{\partial x_{\iota}\,\partial x_{\iota'}}\,x_{\iota}\,x_{\iota'}\,dx_{\iota''}\,dx_{\iota'''}.
\end{align*}
Apply (6) to the fourth of these expressions and (6) and (7) to the second and third. Permuting the indices once more then gives
\begin{align*}
\varTheta&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota''}\,x_{\iota'''}\,dx_\iota\,dx_{\iota'}\\
\tfrac{1}{2}\varTheta&=-\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota}\,x_{\iota'''}\,dx_{\iota'}\,dx_{\iota''}\\
\tfrac{1}{2}\varTheta&=-\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota'}\,x_{\iota''}\,dx_\iota\,dx_{\iota'''}\\
\varTheta&=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,x_{\iota}\,x_{\iota'}\,dx_{\iota''}\,dx_{\iota'''}.
\end{align*}
Adding these four equations yields
\[
\varTheta=\tfrac{1}{6}\sum_{\iota,\iota'';\,\iota',\iota'''}\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,(x_\iota\,dx_{\iota''}-x_{\iota''}\,dx_\iota)\,(x_{\iota'}\,dx_{\iota'''}-x_{\iota'''}\,dx_{\iota'}). \tag*{(8)}
\]
But this expression for \(\varTheta\) was derived only under the assumption that the variables \(x_\iota\) have the particular meaning of central coordinates. It remains to transform it to arbitrary coordinates. Following Riemann's directions, we do this by putting it in a form that makes its independence of the variables used plain.

Keeping the central coordinates for now, we replace the infinitely small coordinates \(x_1,\ x_2,\ \Wdots{3},\ x_n\) by the differentials \(\delta x_1,\ \delta x_2,\ \Wdots{3},\ \delta x_n\) proportional to them, so that%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0426}{XXII-Notes}{410}\WHead{L}{410}{Notes.}}%
\Folio{R-0426}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0426}{410}}%
\[
\varTheta=\tfrac{1}{2}\sum\frac{\partial^2a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\,dx_\iota\,dx_{\iota'}\,\delta x_{\iota''}\,\delta x_{\iota'''}. \tag*{(9)}
\]
We choose the otherwise quite arbitrary differentials \(dx_\iota\), \(\delta x_\iota\) so that
\[
dd x_\iota=0,\quad d\delta x_\iota=0,\quad \delta d x_\iota=0,\quad \delta\delta x_\iota=0. \tag*{(10)}
\]
We can do this, for example, by taking \(dx_\iota\), \(\delta x_\iota\) constant. It follows that \(d\) and \(\delta\) commute, that is, for any function of position \(\varphi\) we have
\[
d\delta\varphi=\delta d\varphi. \tag*{(I)}
\]
Under this assumption, from (5), (6), (7) we can derive the formula
\[
dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}=\delta\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}=-2\,d\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}
\]
and with its help
\begin{align*}
\varTheta&=\tfrac{1}{2}\,dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}\tag*{(II)}\\
&=\tfrac{1}{6}\biggl\{dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2\,d\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}+\delta\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\biggr\}.
\end{align*}
If \(\delta'\) denotes an arbitrary variation subject only to commuting with \(d\) and \(\delta\), then (5) and (10) give the equations
\begin{align*}
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}&=\sum_{\iota,\iota'}a_{\iota,\iota'}\,d\delta'x_\iota\,\delta x_{\iota'}+\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta\delta'x_{\iota'},\\
d\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta'x_\iota\,\delta x_{\iota'}&=\sum_{\iota,\iota'}a_{\iota,\iota'}\,d\delta'x_\iota\,\delta x_{\iota'},\\
\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta'x_{\iota'}&=\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta\delta'x_{\iota'},
\end{align*}
from which it follows that
\[
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}-d\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta'x_\iota\,\delta x_{\iota'}-\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta'x_{\iota'}=0, \tag*{(III)}
\]
and, on setting \(d=\delta\), that
\begin{align*}
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}-2d\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta'x_{\iota'}&=0\tag*{(IV)}\\
\delta'\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta'x_{\iota'}&=0.\tag*{(V)}
\end{align*}
Now if we replace the variables \(x_\iota\) by other variables \(s_\iota\) that are functions of them, then for completely arbitrary differentials \(d\), \(\delta\) we can make the transformation
\[
\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}=\sum_{\iota,\iota'}b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}
\]
and thus get the transformed expression for \(\varTheta\) by putting \(b_{\iota,\iota'}\), \(s_\iota\) in place of \(a_{\iota,\iota'}\), \(x_\iota\) in (II), or, in other words, by taking the \(x_\iota\) in (II) to be arbitrary coordinates rather than central coordinates. To be sure, conditions (5), (6), (7), (10) will then no longer%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0427}{XXII-Notes}{411}\WHead{R}{411}{Notes.}}%
\Folio{R-0427}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0427}{411}}%
hold, but conditions (I), (III), (IV), (V) will hold for all coordinate systems if they hold for one, such as the system of central coordinates. So if, in further transforming (II), we use only the relations (I), (III), (IV), (V), the results will hold for arbitrary variables. The calculation that follows, though a little long, presents no difficulty at all. When we work out the right-hand side of (II), the third-order differentials cancel simply because the differentials commute. We can eliminate the second-order differentials with the help of the equations that follow from (III), (IV), (V):
\begin{align*}
2\sum_{\iota}a_{\iota,\nu}\Sic{95}\,dd x_\iota&=-\sum_{\iota,\iota'}p_{\nu,\iota,\iota'}\,dx_\iota\,dx_{\iota'},\\
2\sum_{\iota}a_{\iota,\nu}\Sic{96}\,d\delta x_\iota&=-\sum_{\iota,\iota'}p_{\nu,\iota,\iota'}\,dx_\iota\,\delta x_{\iota'},\\
2\sum_{\iota}a_{\iota,\nu}\Sic{97}\,\delta\delta x_\iota&=-\sum_{\iota,\iota'}p_{\nu,\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'},
\end{align*}
where \(p_{\nu,\iota,\iota'}\), as on page 402, has the meaning
\[
p_{\nu,\iota,\iota'}=\frac{\partial a_{\nu,\iota}}{\partial x_{\iota'}}+\frac{\partial a_{\nu,\iota'}}{\partial x_\iota}-\frac{\partial a_{\iota,\iota'}}{\partial x_\nu}.
\]
This gives the expression
\begin{align*}
&dd\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2d\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}+\delta\delta\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\\
&=\sum_{\iota\iota',\iota''\iota'''}(\iota\iota',\iota''\iota''')\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''}),
\end{align*}
where \((\iota\iota',\ \iota''\iota''')\) has the same meaning as in \textls{Riemann's} text (p. 402), and the sum is to be taken so that only one of the two pairs of indices \(\iota\), \(\iota'\) and \(\iota'\), \(\iota\), and likewise only one of the two pairs \(\iota''\), \(\iota'''\) and \(\iota'''\), \(\iota''\), is kept.

From this expression we now get the measure of curvature of our general space. Let
\[
ds=\sqrt{\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}},\qquad \delta s=\sqrt{\Wsum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}}
\]
be two line elements in it, and let
\[
\frac{\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}}{ds\,\delta s}=\cos\vartheta
\]
be the cosine of the angle they enclose.

The area of the infinitely small triangle formed by them is then
\[
\Delta=\tfrac{1}{2}\,ds\,\delta s\sin\vartheta,
\]
and we get
\begin{gather*}
4\,\Delta^2=\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\sum_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-\biggl(\sum_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}\biggr)^2\\
=\sum_{\iota\iota',\iota''\iota'''}(a_{\iota,\iota''}\,a_{\iota',\iota'''}-a_{\iota',\iota''}\,a_{\iota,\iota'''})\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''});
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0428}{XXII-Notes}{412}\WHead{L}{412}{Notes.}}%
\Folio{R-0428}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0428}{412}}%
\noindent
\begin{gather*}
-\tfrac{3}{8}\,\frac{dd\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}}{\Delta^2}\Sic{98}\\
=-\tfrac{1}{2}\,\frac{dd\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-2d\delta\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}+\delta\delta\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}}{\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,\delta x_\iota\,\delta x_{\iota'}-\biggl(\sum\limits_{\iota,\iota'}a_{\iota,\iota'}\,dx_\iota\,\delta x_{\iota'}\biggr)^2}\\
=-\tfrac{1}{2}\,\frac{\sum\limits_{\iota\iota',\iota''\iota'''}(\iota\iota',\iota''\iota''')\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''})}{\sum\limits_{\iota\iota',\iota''\iota'''}(a_{\iota,\iota''}\,a_{\iota',\iota'''}-a_{\iota,\iota'''}\,a_{\iota',\iota''})\,(dx_\iota\,\delta x_{\iota'}-\delta x_\iota\,dx_{\iota'})\,(dx_{\iota''}\,\delta x_{\iota'''}-\delta x_{\iota''}\,dx_{\iota'''})}.
\end{gather*}

It remains to show that this expression agrees with the one \textls{Gauss} gives for the measure of curvature of a surface when we consider a surface formed by those shortest lines for which the variations of the \(x\) in their initial elements are in the ratios
\[
\alpha\,dx_1+\beta\,\delta x_1:\alpha\,dx_2+\beta\,\delta x_2:\Wdots{3}:\alpha\,dx_n+\beta\,\delta x_n,
\]
with \(\alpha\) and \(\beta\) arbitrary quantities.

As above, we set \(x_\iota=r\,c_\iota\), so that the \(c_\iota\) are constant on each shortest line issuing from point 0, and \(r\) denotes the length of that shortest line up to an unspecified point. Then, as shown above,
\[
\sum_{\iota,\iota'}a_{\iota,\iota'}\,c_\iota\,c_{\iota'}=\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,c_{\iota'}=1.
\]
Now take two fixed systems of the quantities \(c_\iota\), \(c^{(0)}_\iota\) and \(c'_{\iota}\)\Sic{99}, and consider a variable system
\[
c_\iota=\alpha\,c^{(0)}_\iota+\beta\,c'_\iota. \tag*{(11)}
\]
We then have
\[
\alpha^2+2\alpha\beta\cos(r^{(0)},r')+\beta^2=1,
\]
which makes the quantities \(c_\iota\) functions of a single variable. We can take this variable to be the angle \(\varphi\) that the initial element of \(r\) makes with the initial element of \(r^{(0)}\), given by the expression
\[
\cos\varphi=\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,c^{(0)}_{\iota'}.
\]

Now if the quantities \(r\), \(c_\iota\) change by the infinitely small quantities \(dr\), \(dc_\iota\), which satisfy the condition
\[
\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,dc_{\iota'}=0,
\]
then using equations (4) we get
\[
\sum_{\iota,\iota'}a_{\iota,\iota'}\,c_\iota\,dc_{\iota'}=\sum_{\iota,\iota'}a^{(0)}_{\iota,\iota'}\,c_\iota\,dc_{\iota'}=0. \tag*{(12)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0429}{XXII-Notes}{413}\WHead{R}{413}{Notes.}}%
\Folio{R-0429}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0429}{413}}%
\noindent We further have
\[ dx_\iota = r\,dc_\iota + c_\iota\,dr, \]
so that
\[ ds^2 = \sum_{\iota,\iota'} a_{\iota,\iota'}\,dx_\iota\,dx_{\iota'} = dr^2 + r^2 \sum_{\iota,\iota'} a_{\iota,\iota'}\,dc_\iota\,dc_{\iota'} = dr^2 + r^2\mu\,d\varphi^2, \]
where we have set
\[ \sum_{\iota,\iota'} a_{\iota,\iota'}\,dc_\iota\,dc_{\iota'} = \mu\,d\varphi^2 \]
for short.

But now we have
\[ \cos\varphi = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,c_\iota\,c^{(0)}_{\iota'},\quad -\sin\varphi\,d\varphi = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,c^{(0)}_\iota\,dc_{\iota'}, \tag*{(13)} \]
and from (11) we get an expression of the form
\[ dc_\iota = a c^{(0)}_\iota + b c_\iota;\quad a = \beta\,d\alpha - \alpha\,d\beta,\quad b = d\beta; \]
then (12) and (13) give
\[ \begin{aligned} -\sin\varphi\,d\varphi &= a + b\cos\varphi,\\ 0 &= a\cos\varphi + b. \end{aligned} \]
Eliminating \(a\) and \(b\) from these gives
\[ \sin\varphi\,dc_\iota = d\varphi\left(c_\iota\cos\varphi - c^{(0)}_\iota\right)\cdot. \]
It follows further that
\[ d\varphi^2 = \sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}, \]
and hence
\[ \mu = \frac{\displaystyle\sum_{\iota,\iota'} a_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}}{\displaystyle\sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}}\cdot. \tag*{(14)} \]
Denoting this expression by \(\frac{m^2}{r^2}\), we get the form that \textls{Gauss} gave the line element on an arbitrary surface, namely
\[ ds^2 = dr^2 + m^2\,d\varphi^2 \]
(Disquisitiones generales circa superficies curvas art. 19), and for the measure of curvature we find
\[ k = -\frac{1}{m}\frac{\partial^2 m}{\partial r^2}\cdot. \]

Now if the surface has continuous curvature at the point \(r = 0\), then at that point
\[ m = 0,\quad \frac{\partial m}{\partial r} = 1,\quad \frac{\partial^2 m}{\partial r^2} = 0, \]
and hence at that point
\[ k = -\frac{\partial^3 m}{\partial r^3}\cdot. \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0430}{XXII-Notes}{414}\WHead{L}{414}{Notes.}}%
\Folio{R-0430}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0430}{414}}%
\noindent For the function \(\mu\) we thus get at the same point
\[ \mu = 1,\quad \frac{\partial\mu}{\partial r} = 0,\quad k = -\tfrac{3}{2}\frac{\partial^2\mu}{\partial r^2}\cdot. \]
The first two of these equations hold by (14) and (5); the third gives
\[ k = -\tfrac{3}{2}\,\frac{\displaystyle\sum_{\iota\iota',\iota''\iota'''}\left(\frac{\partial^2 a_{\iota,\iota'}}{\partial x_{\iota''}\,\partial x_{\iota'''}}\right)_0 c_{\iota''}\,c_{\iota'''}\,dc_\iota\,dc_{\iota'}}{\displaystyle\sum_{\iota,\iota'} a^{(0)}_{\iota,\iota'}\,dc_\iota\,dc_{\iota'}}, \]
which agrees with the expression found above.

If we construct the shortest lines issuing from point 0 whose initial directions\Sic{100} are determined by equations (11), we get a surface in the transcendent space. The coordinates of a point on this surface can be expressed in terms of two independent variables. If we denote them by \(p\), \(q\), the square of the line element on this surface is given by an expression of the form
\[ ds^2\Sic{101} = E\,dp^2 + 2F\,dp\,dq + G\,dq^2, \]
where \(E\), \(F\), \(G\) are functions of \(p\) and \(q\). If we take for \(x\), \(y\), \(z\) a system of particular solutions of the simultaneous partial differential equations
\[ \begin{aligned} \left(\frac{\partial x}{\partial p}\right)^2 + \left(\frac{\partial y}{\partial p}\right)^2 + \left(\frac{\partial z}{\partial p}\right)^2 &= E\\ \frac{\partial x}{\partial p}\frac{\partial x}{\partial q} + \frac{\partial y}{\partial p}\frac{\partial y}{\partial q} + \frac{\partial z}{\partial p}\frac{\partial z}{\partial q} &= F\\ \left(\frac{\partial x}{\partial q}\right)^2 + \left(\frac{\partial y}{\partial q}\right)^2 + \left(\frac{\partial z}{\partial q}\right)^2 &= G, \end{aligned} \]
then
\[ ds^2 = dx^2 + dy^2 + dz^2, \]
and if we take \(x\), \(y\), \(z\) to be the coordinates of a point in our space, we get a surface onto which, in Riemann's words, the surface in the transcendent space can be developed, that is, mapped onto it point for point without changing the line element.

From these formulas we can easily derive the expression for the line element given on page 282 under the assumption of a constant measure of curvature. For if \(k\) has the constant value \(\alpha\), we get
\[ m = \frac{\sin\sqrt{\alpha}\,r}{\sqrt{\alpha}}; \]
and if we suppose that linear combinations of the \(c_\iota\) have been substituted for them so that
\[ \Wsum c_\iota^2 = 1, \]
and hence
\[ d\varphi^2 = \Wsum dc_\iota^2, \]
then for \(ds^2\) we get
\[ ds^2 = dr^2 + \frac{\sin^2\sqrt{\alpha}\,r}{\alpha}\Wsum dc_\iota^2. \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0431}{XXII-Notes}{415}\WHead{R}{415}{Notes.}}%
\Folio{R-0431}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0431}{415}}%
\noindent So if we set (which includes the stereographic projection of the sphere onto the plane as a special case)
\[ x_\iota = \frac{2c_\iota}{\sqrt{\alpha}}\,\mathrm{tang}\,\frac{\sqrt{\alpha}\,r}{2},\qquad \sum x_\iota^2 = \frac{4}{\alpha}\,\mathrm{tg}^2\,\frac{\sqrt{\alpha}}{2}\,r, \]
it follows that
\[ \sum dx_\iota^2 = \frac{dr^2}{\cos^4\frac{\sqrt{\alpha}}{2}\,r} + \frac{4}{\alpha}\,\mathrm{tg}^2\,\frac{\sqrt{\alpha}}{2}\,r\pdot\sum dc_\iota^2 \]
and
\[ \begin{aligned} ds &= \cos^2\frac{\sqrt{\alpha}}{2}\,r\,\sqrt{\sum dx_\iota^2}\\ &= \frac{1}{1 + \frac{\alpha}{4}\sum x_\iota^2}\sqrt{\sum dx_\iota^2}. \end{aligned} \]

(2) (On page 404.) It seems that to verify fully the final results stated here one still needs to carry out some intricate calculations, which I could reconstruct only in part from the very incomplete fragments at hand. I give here what could be deciphered from them, in the hope that it may serve as a basis for a fresh attempt to derive the results in full.

We first answer the question of when the temperature depends on only one variable apart from time. In these cases the differential equation governing the motion of heat has the form
\[ a\frac{\partial^2 u}{\partial\alpha^2} + b\frac{\partial u}{\partial\alpha} = \frac{\partial u}{\partial t}\cdot. \tag*{(1)} \]

Now if the coefficients \(a\), \(b\) are not functions of the single variable \(\alpha\), this differential equation splits into the following two:
\[ a'\frac{\partial^2 u}{\partial\alpha^2} + b'\frac{\partial u}{\partial\alpha} = \frac{\partial u}{\partial t},\quad a''\frac{\partial^2 u}{\partial\alpha^2} + b''\frac{\partial u}{\partial\alpha} = 0, \]
where \(a'\), \(b'\), \(a''\), and \(b''\) depend only on \(\alpha\).

By introducing a new variable in place of \(\alpha\), we can put the second of these equations in the form \(\frac{\partial^2 u}{\partial\alpha^2} = 0\), so that \(u\) takes the form \(u_1\alpha + u_2\), where \(u_1\) and \(u_2\) are functions of time alone. The first of the equations above then takes the form
\[ (c\alpha + c_1)\frac{\partial u}{\partial\alpha} = \frac{\partial u}{\partial t}, \]
where \(c\) and \(c_1\) are constants. It now follows that
\[ cu_1 = \frac{\partial u_1}{\partial t},\qquad 0 = \frac{\partial u_2}{\partial t}, \]
so \(u\) has the form \(\alpha e^{\lambda t} + \mathrm{const}\).

But if the coefficients \(a\), \(b\) in differential equation (1) are already functions of \(\alpha\) alone, we may assume without loss of generality that \(b = 0\) (by introducing a new variable in place of \(\alpha\)); and since differential equation (1) must have come from transforming the equation
\[ \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2} = \frac{\partial u}{\partial t}, \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0432}{XXII-Notes}{416}\WHead{L}{416}{Notes.}}%
\Folio{R-0432}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0432}{416}}%
\noindent our task reduces to the following:

We are to find all functions \(\alpha\) of the coordinates \(x\), \(y\), and \(z\) that satisfy both differential equations
\[ \Delta = \frac{\partial^2\alpha}{\partial x^2} + \frac{\partial^2\alpha}{\partial y^2} + \frac{\partial^2\alpha}{\partial z^2} = 0,\quad D = \left(\frac{\partial\alpha}{\partial x}\right)^2 + \left(\frac{\partial\alpha}{\partial y}\right)^2 + \left(\frac{\partial\alpha}{\partial z}\right)^2 = f(\alpha) \]
at once.

For short, we set
\[ \frac{\partial\alpha}{\partial x} = p,\quad \frac{\partial\alpha}{\partial y} = q,\quad \frac{\partial\alpha}{\partial z} = r,\quad p^2 + q^2 + r^2 = m, \]
and now have four cases to distinguish:

1. If \(p\), \(q\), and \(r\) are independent functions of the coordinates \(x\), \(y\), and \(z\), then \(\alpha\) is a function of \(m\), \(\varphi(m)\), and we can introduce \(p\), \(q\), and \(r\) as independent variables in place of \(x\), \(y\), and \(z\). If we set
\[ s = \alpha - px - qy - rz,\quad ds = -x\,dp - y\,dq - z\,dr, \]
it follows that
\[ \begin{gathered} x = -\frac{\partial s}{\partial p},\quad y = -\frac{\partial s}{\partial q},\quad z = -\frac{\partial s}{\partial r},\\ \alpha = s - p\frac{\partial s}{\partial p} - q\frac{\partial s}{\partial q} - r\frac{\partial s}{\partial r} = \varphi(m). \end{gathered} \]

If we set
\[ s = \psi(m) + t \]
and determine the function \(\psi(m)\) from the differential equation
\[ \psi(m) - 2m\psi'(m) = \varphi(m), \]
we get for \(t\) the first-order partial differential equation
\[ t - p\frac{\partial t}{\partial p} - q\frac{\partial t}{\partial q} - r\frac{\partial t}{\partial r} = 0, \]
whose general solution is
\[ t = p\chi\left(\frac{q}{p},\ \frac{r}{p}\right) = p\chi(\beta,\gamma), \]
where \(\chi\) denotes an arbitrary function and we set, for short,
\[ \beta = \frac{q}{p},\quad \gamma = \frac{r}{p}. \]

Thus we have
\[ \begin{aligned} -x &= \frac{\partial s}{\partial p} = 2p\psi'(m) + \chi - \beta\chi'(\beta) - \gamma\chi'(\gamma)\\ -y &= \frac{\partial s}{\partial q} = 2q\psi'(m) + \chi'(\beta)\\ -z &= \frac{\partial s}{\partial r} = 2r\psi'(m) + \chi'(\gamma). \end{aligned} \tag*{(2)} \]

Now from the equation
\[ \Delta = \frac{\partial p}{\partial x} + \frac{\partial q}{\partial y} + \frac{\partial r}{\partial z} = 0, \]
on introducing \(p\), \(q\), and \(r\) as independent variables, it follows that
\[ \frac{\partial y}{\partial q}\frac{\partial z}{\partial r} - \frac{\partial z}{\partial q}\frac{\partial y}{\partial r} + \frac{\partial z}{\partial r}\frac{\partial x}{\partial p} - \frac{\partial x}{\partial r}\frac{\partial z}{\partial p} + \frac{\partial x}{\partial p}\frac{\partial y}{\partial q} - \frac{\partial y}{\partial p}\frac{\partial x}{\partial q} = 0, \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0433}{XXII-Notes}{417}\WHead{R}{417}{Notes.}\WSig{\textsc{Riemann}'s collected mathematical works.}{27}}%
\Folio{R-0433}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0433}{417}}%
\noindent or, substituting (2), that
\begin{gather*}
m\left(12\,\psi'(m)^2+16\,m\,\psi'(m)\,\psi''(m)\right)\\
+\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)\sqrt{1+\beta^2+\gamma^2}\;\left\{(\beta^2+1)\frac{\partial^2\chi}{\partial\beta^2}+2\,\beta\gamma\,\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}+(\gamma^2+1)\frac{\partial^2\chi}{\partial\gamma^2}\right\}\\
+(1+\beta^2+\gamma^2)^2\left(\frac{\partial^2\chi}{\partial\beta^2}\,\frac{\partial^2\chi}{\partial\gamma^2}-\left(\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}\right)^2\right)=0;
\end{gather*}

\noindent and since \(m\), \(\beta\), and \(\gamma\) are independent variables, this equation splits into the following three:
\begin{gather*}
\frac{\partial^2\chi}{\partial\beta^2}\,\frac{\partial^2\chi}{\partial\gamma^2}-\left(\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}\right)^2=\frac{k}{(1+\beta^2+\gamma^2)^2}, \tag*{(3)}\\
(\beta^2+1)\frac{\partial^2\chi}{\partial\beta^2}+2\,\beta\gamma\,\frac{\partial^2\chi}{\partial\beta\,\partial\gamma}+(\gamma^2+1)\frac{\partial^2\chi}{\partial\gamma^2}=\frac{k_1}{\sqrt{1+\beta^2+\gamma^2}}, \tag*{(4)}\\
m\left(12\,\psi'(m)^2+16\,m\,\psi'(m)\,\psi''(m)\right)+k_1\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)+k=0, \tag*{(5)}
\end{gather*}

\noindent where \(k\) and \(k_1\) denote undetermined constants. If we introduce a new function \(\chi_1\) in place of the function \(\chi\) by the equation
\[
\chi=\tfrac{1}{2}\,k_1\sqrt{1+\beta^2+\gamma^2}+\chi_1,
\]

\noindent equations (3) and (4) become
\begin{gather*}
\frac{\partial^2\chi_1}{\partial\beta^2}\,\frac{\partial^2\chi_1}{\partial\gamma^2}-\left(\frac{\partial^2\chi_1}{\partial\beta\,\partial\gamma}\right)^2=\frac{k'}{(1+\beta^2+\gamma^2)^2}, \tag*{(6)}\\
(\beta^2+1)\frac{\partial^2\chi_1}{\partial\beta^2}+2\,\beta\gamma\,\frac{\partial^2\chi_1}{\partial\beta\,\partial\gamma}+(\gamma^2+1)\frac{\partial^2\chi_1}{\partial\gamma^2}=0. \tag*{(7)}
\end{gather*}

\noindent But these equations can hold simultaneously only if \(\chi_1\) is a linear function of \(\beta\), \(\gamma\), and hence \(k'=0\); for if we take
\[
\chi_1-\beta\,\frac{\partial\chi_1}{\partial\beta}-\gamma\,\frac{\partial\chi_1}{\partial\gamma},\ \ \frac{\partial\chi_1}{\partial\beta},\ \ \frac{\partial\chi_1}{\partial\gamma}
\]

\noindent as rectangular coordinates, then (6) is the differential equation of a surface with constant measure of curvature and (7) that of a minimal surface, two properties that, as we know, occur together only for a plane.

It follows that, with \(a\), \(b\), and \(c\) denoting constants, \(\chi\) has an expression of the form
\[
\chi=a+b\beta+c\gamma+\tfrac{1}{2}\,k_1\sqrt{1+\beta^2+\gamma^2},
\]

\noindent and equations (2) become
\begin{gather*}
x+a=-\frac{\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)}{\sqrt{1+\beta^2+\gamma^2}},\\
y+b=-\frac{\left(\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)\right)\beta}{\sqrt{1+\beta^2+\gamma^2}},\\
z+c=-\frac{\left(\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)\right)\gamma}{\sqrt{1+\beta^2+\gamma^2}},\\
(x+a)^2+(y+b)^2+(z+c)^2=\left(\tfrac{1}{2}\,k_1+2\sqrt{m}\,\psi'(m)\right)^2,
\end{gather*}

\noindent which shows that the surfaces \(\alpha=\text{const.}\) or \(m=\text{const.}\) are concentric spheres.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0434}{XXII-Notes}{418}\WHead{L}{418}{Notes.}}%
\Folio{R-0434}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0434}{418}}%
2. If the variables \(p, q, r\) satisfy an equation independent of the coordinates \(x, y, z\), we can take \(r\) to be a function of \(p\) and \(q\), and we have
\[
dr=a\,dp+b\,dq,
\]

\noindent where we set
\[
a=\frac{\partial r}{\partial p},\quad b=\frac{\partial r}{\partial q},\quad \frac{\partial a}{\partial q}=\frac{\partial b}{\partial p}.
\]

\noindent It follows that
\[
\frac{\partial p}{\partial z}=a\,\frac{\partial p}{\partial x}+b\,\frac{\partial p}{\partial y},\quad \frac{\partial q}{\partial z}=a\,\frac{\partial q}{\partial x}+b\,\frac{\partial q}{\partial y},\quad \frac{\partial r}{\partial z}=a\,\frac{\partial r}{\partial x}+b\,\frac{\partial r}{\partial y}.
\]

\noindent Now if we do not have
\[
p^2+q^2+r^2=\text{const.}, \tag*{(8)}
\]

\noindent then \(\alpha\) will depend on the same two variables as \(p, q, r\), which gives
\[
r=ap+bq,
\]

\noindent and, on differentiating,
\begin{gather*}
p\,\frac{\partial a}{\partial p}+q\,\frac{\partial b}{\partial p}=0;\quad p\,\frac{\partial a}{\partial q}+q\,\frac{\partial b}{\partial q}=0,\\
\frac{\partial a}{\partial p}\,\frac{\partial b}{\partial q}-\frac{\partial a}{\partial q}\,\frac{\partial b}{\partial p}=0. \tag*{(9)}
\end{gather*}

Now, as before, let us set, including in the case where equation (8) holds,
\begin{gather*}
s=\alpha-xp-yq-zr,\\
ds=-x\,dp-y\,dq-z\,dr=-(x+az)\,dp-(y+bz)\,dq.
\end{gather*}

\noindent It follows that \(s\) too depends only on \(p\) and \(q\), and we get
\[
\frac{\partial s}{\partial p}=-(x+az),\quad \frac{\partial s}{\partial q}=-(y+bz). \tag*{(10)}
\]

\noindent If we now introduce \(p\), \(q\), and \(z\) as independent variables in the equation
\[
\frac{\partial p}{\partial x}+\frac{\partial q}{\partial y}+\frac{\partial r}{\partial z}=0,
\]

\noindent we get
\[
\frac{\partial x}{\partial p}+\frac{\partial y}{\partial q}-a\left(\frac{\partial y}{\partial q}\,\frac{\partial x}{\partial z}-\frac{\partial x}{\partial q}\,\frac{\partial y}{\partial z}\right)-b\left(\frac{\partial x}{\partial p}\,\frac{\partial y}{\partial z}-\frac{\partial y}{\partial p}\,\frac{\partial x}{\partial z}\right)=0,
\]

\noindent and from this, using (10),
\begin{gather*}
z\left\{\frac{\partial a}{\partial p}(1+b^2)-ab\left(\frac{\partial a}{\partial q}+\frac{\partial b}{\partial p}\right)+\frac{\partial b}{\partial q}(1+a^2)\right\}\\
+\frac{\partial^2 s}{\partial p^2}(1+b^2)-2ab\,\frac{\partial^2 s}{\partial p\,\partial q}+\frac{\partial^2 s}{\partial q^2}(1+a^2)=0.
\end{gather*}

\noindent Since \(a\), \(b\), and \(s\) are independent of \(z\), this equation splits into the following two:
\begin{gather*}
\frac{\partial^2 s}{\partial p^2}(1+b^2)-2ab\,\frac{\partial^2 s}{\partial p\,\partial q}+\frac{\partial^2 s}{\partial q^2}(1+a^2)=0 \tag*{(11)}\\
\frac{\partial a}{\partial p}(1+b^2)-ab\left(\frac{\partial a}{\partial q}+\frac{\partial b}{\partial p}\right)+\frac{\partial b}{\partial q}(1+a^2)=0. \tag*{(12)}
\end{gather*}

\noindent If we now take \(p\), \(q\), \(r\) as rectangular coordinates, then (12) is the differential equation of a minimal surface that, by (8) or (9), would also have to be%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0435}{XXII-Notes}{419}\WHead{R}{419}{Notes.}\WSig{}{27*}}%
\Folio{R-0435}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0435}{419}}%
a sphere or a surface that can be developed onto a plane. These conditions can hold together only if the surface is a plane, so \(a\), \(b\) are constants that we can take to be zero by choosing the direction of the \(z\)-axis suitably. Thus (11) gives
\[
\frac{\partial^2 s}{\partial p^2}+\frac{\partial^2 s}{\partial q^2}=0, \tag*{(13)}
\]

\noindent and, as in the first case, we further get
\begin{gather*}
s=\psi(m)+p\,\chi\left(\frac{q}{p}\right),\\
m=p^2+q^2,\ \ r=0,\\
-x=\frac{\partial s}{\partial p}=\psi'(m)\,2p+\chi(\beta)-\beta\,\chi'(\beta),\\
-y=\frac{\partial s}{\partial q}=\psi'(m)\,2q+\chi'(\beta),
\end{gather*}

\noindent on setting \(\beta=\dfrac{q}{p}\).

From (13) it therefore follows that
\[
\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)+(1+\beta^2)^{\frac{3}{2}}\chi''(\beta)=0,
\]

\noindent an equation that splits into the following two:
\begin{gather*}
\sqrt{m}\left(4\,\psi'(m)+4\,m\,\psi''(m)\right)=-k,\\
\chi''(\beta)=\frac{k}{\sqrt{1+\beta^2}^{\,3}},
\end{gather*}

\noindent where \(k\) is constant. Integrating the latter equation gives, with \(a\) and \(b\) arbitrary constants,
\[
\chi(\beta)=k\sqrt{1+\beta^2}+a+b\beta.
\]

\noindent We thus have
\begin{gather*}
x+a=-\frac{2\,\psi'(m)\sqrt{m}+k}{\sqrt{1+\beta^2}},\\
y+b=-\frac{\left(2\,\psi'(m)\sqrt{m}+k\right)\beta}{\sqrt{1+\beta^2}},\\
(x+a)^2+(y+b)^2=\left(2\,\psi'(m)\sqrt{m}+k\right)^2.
\end{gather*}

\noindent In this case, then, the isothermal surfaces are cylinders with circular cross section and a common axis.

The third case, in which \(p\), \(q\), and \(r\) are functions of one and the same variable, cannot occur. For if
\[
p=\psi_1(\mu),\quad q=\psi_2(\mu),\quad r=\psi_3(\mu),
\]

\noindent then the equations give
\begin{gather*}
\frac{\partial q}{\partial z}=\frac{\partial r}{\partial y},\ \ \frac{\partial r}{\partial x}=\frac{\partial p}{\partial z},\ \ \frac{\partial p}{\partial y}=\frac{\partial q}{\partial x}:\\
\psi_1{}'(\mu):\psi_2{}'(\mu):\psi_3{}'(\mu)=\frac{\partial\mu}{\partial x}:\frac{\partial\mu}{\partial y}:\frac{\partial\mu}{\partial z},
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0436}{XXII-Notes}{420}\WHead{L}{420}{Notes.}}%
\Folio{R-0436}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0436}{420}}%
\noindent and the equation \(\Delta=0\) gives
\[
\psi_1{}'(\mu)\,\frac{\partial\mu}{\partial x}+\psi_2{}'(\mu)\,\frac{\partial\mu}{\partial y}+\psi_3{}'(\mu)\,\frac{\partial\mu}{\partial z}=0,
\]

\noindent which is plainly a contradiction.

That leaves only the fourth case, in which \(p\), \(q\), and \(r\) are constant, and hence the family of isothermal surfaces consists of parallel planes.

\WRule

The first case of the more general question of when the temperature depends on only two variables besides time, characterized in the text by \(m=1\), can be settled as follows.

In this case we have the quadratic form
\[
\begin{pmatrix}0, & 0, & c\\ a', & b', & c',\end{pmatrix}
\]

\noindent in which \(a'\) and \(b'\) are linear functions of \(\gamma\), while \(c'\) is independent of \(\gamma\). Further, the determinant
\[
\begin{vmatrix}0, & c', & b'\\ c', & 0, & a'\\ b', & a', & c\end{vmatrix}=2a'b'c'-c\,c'c'
\]

\noindent is constant. The adjoint of this form is
\[
-(a'\,d\alpha+b'\,d\beta-c'\,d\gamma)^2+2(2a'b'-cc')\,d\alpha\,d\beta,
\]

\noindent in which \(2a'b'-cc'\) is independent of \(\gamma\).

Now, by introducing in place of \(\gamma\) a new variable that is a linear function of \(\gamma\), we can transform this form into the simpler one
\[
(a\,d\alpha+c\,d\gamma)^2+2m\,d\alpha\,d\beta,
\]

\noindent in which \(a\) is a linear function of \(\gamma\), and \(c\) and \(m\) are independent of \(\gamma\). We now need to find the cases in which this form can be transformed into another with constant coefficients, or, in particular, into the form \(dx^2+dy^2+dz^2\).

To this end we form the equations \((\iota\iota',\iota''\iota''')=0\) (p. 402), which in this case take the form
\begin{gather*}
m\,\frac{\partial^2 c}{\partial\beta^2}-\frac{\partial c}{\partial\beta}\,\frac{\partial m}{\partial\beta}=0, \tag*{(1,1)}\\
mc\left(\frac{\partial^2 c}{\partial\alpha^2}-\frac{\partial^2 a}{\partial\alpha\,\partial\gamma}\right)+\left(\frac{\partial a}{\partial\gamma}-\frac{\partial c}{\partial\alpha}\right)\left(c\,\frac{\partial m}{\partial\alpha}+m\,\frac{\partial a}{\partial\gamma}\right)=0, \tag*{(2,2)}\\
2mc\left(\frac{\partial^2 a^2}{\partial\beta^2}-2\,\frac{\partial^2 m}{\partial\alpha\,\partial\beta}\right)+4c\,\frac{\partial m}{\partial\beta}\left(\frac{\partial m}{\partial\alpha}-a\,\frac{\partial a}{\partial\beta}\right)-\frac{m}{c}\left(\frac{\partial ac}{\partial\beta}\right)^2=0, \tag*{(3,3)}\\
2mc\left(\frac{\partial^2 a^2}{\partial\beta\,\partial\gamma}-\frac{\partial^2 ac}{\partial\alpha\,\partial\beta}\right)+4m\,\frac{\partial c}{\partial\beta}\left(a\,\frac{\partial c}{\partial\alpha}-a\,\frac{\partial a}{\partial\gamma}+c\,\frac{\partial a}{\partial\alpha}\right)\\
+2c\left(c\,\frac{\partial a}{\partial\beta}-a\,\frac{\partial c}{\partial\beta}\right)\left(\frac{\partial m}{\partial\alpha}-a\,\frac{\partial a}{\partial\beta}\right)-2m\,\frac{\partial c}{\partial\alpha}\,\frac{\partial ac}{\partial\beta} \tag*{(2, 3)}\\
+a\,\frac{\partial ac}{\partial\beta}\left(c\,\frac{\partial a}{\partial\beta}-a\,\frac{\partial c}{\partial\beta}\right)=0,
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0437}{XXII-Notes}{421}\WHead{R}{421}{Notes.}}%
\Folio{R-0437}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0437}{421}}%
\[2mc\frac{\partial^2 ac}{\partial\beta^2} - 2c\frac{\partial ac}{\partial\beta}\,\frac{\partial m}{\partial\beta} - 2m\frac{\partial c}{\partial\beta}\,\frac{\partial ac}{\partial\beta} = 0, \tag*{(3,1)}\]

\[2m\left(2c\frac{\partial^2 c}{\partial\alpha\,\partial\beta} - \frac{\partial^2 ac}{\partial\beta\,\partial\gamma}\right) + \left(c\frac{\partial a}{\partial\beta} - a\frac{\partial c}{\partial\beta}\right)^2 = 0. \tag*{(1,2)}\]

\noindent It follows from (1,2) that \(c\frac{\partial a}{\partial\beta} - a\frac{\partial c}{\partial\beta}\), and hence also \(\frac{\partial\frac{a}{c}}{\partial\beta}\), is independent of \(\gamma\). So if we set \(a = a_1 + \gamma a_2\), it follows that \(a_2\) is of the form \(cf(\alpha)\), and \(f(\alpha)\) is independent of \(\beta\).

We therefore have
\[(a\,d\alpha + c\,d\gamma)^2 + 2m\,d\alpha\,d\beta = \bigl(a_1\,d\alpha + c\,(f(\alpha)\,d\alpha + d\gamma)\bigr)^2 + 2m\,d\alpha\,d\beta;\]
so if we introduce a new variable \(\gamma + \int f(\alpha)\,d\alpha\) in place of \(\gamma\), the quadratic form becomes another of the same shape, except that \(a\) is independent of \(\gamma\). On this assumption equation (2,2) takes the form
\[m\frac{\partial^2 c}{\partial\alpha^2} - \frac{\partial c}{\partial\alpha}\,\frac{\partial m}{\partial\alpha} = 0,\]
from which, together with (1,1), we get
\[\frac{\partial\log\frac{\partial c}{\partial\alpha}}{\partial\alpha} = \frac{\partial\log m}{\partial\alpha}, \quad \frac{\partial\log\frac{\partial c}{\partial\beta}}{\partial\beta} = \frac{\partial\log m}{\partial\beta},\]
and hence
\[\frac{\partial c}{\partial\alpha} = m\varphi(\beta), \quad \frac{\partial c}{\partial\beta} = m\psi(\alpha).\]

There are now three cases to distinguish.

1) If \(\varphi(\beta) = \psi(\alpha) = 0\), then \(c = \text{const.}\), and (1,2) gives \(\frac{\partial a}{\partial\beta} = 0\). So by introducing a new variable \(c\gamma + \int a\,d\alpha\) in place of \(\gamma\), we can make \(a = 0\), \(c = 1\) in the quadratic form, and (3,3) then gives
\[\frac{\partial^2\log m}{\partial\alpha\,\partial\beta} = 0, \qquad 2m = \chi(\alpha)\,\vartheta(\beta).\]
If, then, in place of \(\alpha\) and \(\beta\) we introduce the variables \(\int\chi(\alpha)\,d\alpha\) and \(\int\vartheta(\beta)\,d\beta\), we get the quadratic form
\[d\gamma^2 + d\alpha\,d\beta,\]
which the substitution \(\alpha = x + iy\), \(\beta = x - iy\), \(\gamma = z\) turns into
\[dx^2 + dy^2 + dz^2.\]
Thus the isothermal curves \(\alpha = \text{const.}\), \(\beta = \text{const.}\) are parallel straight lines in this case.

2) If \(\varphi(\beta) = 0\) and \(\psi(\alpha)\) is not \(= 0\), then \(c\) is independent of \(\alpha\), and it follows from (1,2) that \(\frac{a}{c}\) is independent of \(\beta\). Much as above, we can now make \(a\) vanish, and further we get
\[\frac{1}{\psi(\alpha)}\,\frac{\partial c}{\partial\beta} = m,\]
which satisfies all the equations (1,1)\,\Wdots{3}\,(1,2). If we introduce%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0438}{XXII-Notes}{422}\WHead{L}{422}{Notes.}}%
\Folio{R-0438}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0438}{422}}%
\(\int\frac{2\,d\alpha}{\psi(\alpha)}\) and \(c\) as new variables in place of \(\alpha\) and \(\beta\), we get the quadratic form \(\beta^2 d\gamma^2 + d\alpha\,d\beta\), which the substitution
\[x + iy = \beta, \quad x - iy = \alpha - \beta\gamma^2, \quad z = \beta\gamma.\]
turns into \(dx^2 + dy^2 + dz^2\). But from this we cannot get any real curves by means of the equations \(\alpha = \text{const.}\), \(\beta = \text{const.}\). The case in which \(\psi(\alpha) = 0\) and \(\varphi(\beta)\) is not \(= 0\) is not essentially different from this one.

3) If neither \(\psi(\alpha)\) nor \(\varphi(\beta)\) vanishes, introduce in place of \(\alpha\) and \(\beta\) the new variables \(\int\frac{d\alpha}{\psi(\alpha)}\) and \(\int\frac{d\beta}{\varphi(\beta)}\), so that
\[\frac{\partial c}{\partial\alpha} = m, \quad \frac{\partial c}{\partial\beta} = m, \quad \frac{\partial c}{\partial\alpha} - \frac{\partial c}{\partial\beta} = 0,\]
and thus \(c = f(\alpha + \beta)\) and \(m = f'(\alpha + \beta)\).

Now from (1, 3) it follows that
\[\frac{\partial\log\frac{\partial ac}{\partial\beta}}{\partial\beta} = \frac{\partial\log cm}{\partial\beta},\]
and from this by integration we get
\[ac = f^2\varphi(\alpha) + \psi(\alpha).\]
Introducing the variable \(\gamma + \int\varphi(\alpha)d\alpha\) in place of \(\gamma\) lets us make \(\varphi(\alpha) = 0\), and hence \(ac = \psi(\alpha)\). It then follows from (1,2) that
\[\frac{f^3 f''}{f'} = -\psi(\alpha)^2.\]

Since one side of this equation depends only on \(\alpha\) and the other only on \(\alpha + \beta\), each must be equal to a constant \(k^2\). This gives the second-order differential equation for the function \(f\):
\[f'' - \frac{k^2 f'}{f^3} = 0,\]
in which case equations (1,1)\,\Wdots{2}\,(1,2) are all satisfied. Integrating this equation once gives, with \(k_1\) denoting a new constant,
\[2f' = k_1^2 - \frac{k^2}{f^2}.\]

Now if we set \(\alpha = x + iy\), \(\beta = x - iy\), and introduce a new variable \(\gamma - ik\int\frac{dx}{f^2}\) in place of \(\gamma\), we get
\[\begin{aligned}
(c\,d\gamma + a\,d\alpha)^2 + 2m\,d\alpha\,d\beta &= \left(f\,d\gamma + \frac{k}{f}\,dy\right)^2 + 2f'(dx^2 + dy^2)\\
&= f^2 d\gamma^2 + 2k\,d\gamma\,dy + 2f'\,dx^2 + k_1^2\,dy^2.
\end{aligned}\]
If we further set
\[2f'\,dx^2 = \frac{df^2}{2f'} = \frac{f^2\,df^2}{k_1^2 f^2 - k^2} = d\xi^2,\]
which gives
\[\xi = \frac{1}{k_1^2}\sqrt{k_1^2 f^2 - k^2}, \qquad f^2 = k_1^2\xi^2 + \frac{k^2}{k_1^2},\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0439}{XXII-Notes}{423}\WHead{R}{423}{Notes.}}%
\Folio{R-0439}{Works\enspace / \enspace XXII, notes}{rie-rest}{\PrintNumber{R-0439}{423}}%
\noindent our quadratic form becomes
\[\left(\frac{k}{k_1}\,d\gamma + k_1\,dy\right)^2 + k_1^2\xi^2 d\gamma^2 + d\xi^2.\]
If we express it in polar coordinates by setting
\[\xi = r, \quad k_1\gamma = \varphi, \quad k_1 y + \frac{k}{k_1}\gamma = z,\]
it takes the form
\[dr^2 + r^2 d\varphi^2 + dz^2.\]

The curves \(\alpha = \text{const.}\), \(\beta = \text{const.}\) are therefore given by
\[r = \text{const.}, \qquad z - \frac{k}{k_1^2}\varphi = \text{const.},\]
where \(k\) can also be \(= 0\); thus they are helices or circles.

In the special case \(k_1 = 0\), we get \(\xi = \frac{if^2}{2k}\), and the quadratic form becomes
\[-2ki\,\xi\,d\gamma^2 + 2k\,d\gamma\,dy + d\xi^2,\]
or, if we write \(\alpha\), \(\beta\), and \(\gamma\) again in place of \(\xi\), \(\frac{2ky}{\sqrt{-2ki}}\), and \(\sqrt{-2ki}\,\gamma\),
\[\alpha\,d\gamma^2 + d\beta\,d\gamma + d\alpha^2,\]
which the substitution
\[\begin{aligned}
x + iy &= \beta + \alpha\gamma - \tfrac{1}{12}\gamma^3,\\
x - iy &= \gamma,\\
z &= \alpha - \tfrac{1}{4}\gamma^2;
\end{aligned}\]
turns into the form \(dx^2 + dy^2 + dz^2\); but no real curves correspond to the resulting equations
\[\begin{gathered}
z + \tfrac{1}{4}(x - iy)^2 = \alpha = \text{const.},\\
(x + iy) - \alpha(x - iy) + \tfrac{1}{12}(x - iy)^3 = \beta = \text{const.}
\end{gathered}\]

In the remaining cases I have not managed to carry the calculation through to the end.\hfill W.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0440,level=1]{XXIII. A continued fraction for a quotient of hypergeometric series}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0440}{XXIII}{424}\WHead{N}{}{}}%
\Folio{R-0440}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0440}{424}}%
\begin{center}
{\Large XXIII.}

{\large On the expansion of the quotient of two hypergeometric series into an infinite continued fraction.\WMark{*)}\PrintNote{R-0440-1}{424}{\WMark{*)}\, This fragment, which was written in October 1863, was prepared for publication by H. A. \textls{Schwarz}.}}

I.
\end{center}

If we have an infinite continued fraction of the form
\[
a + \cfrac{b_1 x}{1 + \cfrac{b_2 x}{1 + \cfrac{b_3 x}{1 + \Wcdots{3}}}},
\]
which converges for sufficiently small values of \(x\) and represents the function \(f(x)\), it is easy to see that the \(m^{\text{th}}\) convergent is equal to the quotient \(\frac{p_m}{q_m}\) of two polynomials \(p_m\) and \(q_m\), both of degree \(n\) if \(m = 2n + 1\), and of degrees \(n\) and \(n - 1\) if \(m = 2n\). If \(x\) is infinitely small, the difference between the convergent and the function \(f(x)\) is infinitely small of the \(m^{\text{th}}\) order. But in order for this to happen, as many conditions must be satisfied as there are arbitrary quantities in the rational function equal to the convergent.

Thus the \(m^{\text{th}}\) convergent can be determined by requiring it to agree with the function to be expanded in the first \(m\) terms of its expansion in powers of \(x\), and by specifying the degrees of the numerator and denominator, which for \(m = 2n + 1\) are both \(n\), and for \(m = 2n\) are \(n\) and \(n - 1\).

\begin{center}
II.
\end{center}

This way of finding the convergent leads directly to the expression for it when we are expanding the quotient of the hypergeometric series
\[
P^{\alpha}\left(\begin{matrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{matrix}\; x\right) = P\ \text{and}\ P^{\alpha}\left(\begin{matrix}\alpha & \beta + 1 & \gamma\\ \alpha' - 1 & \beta' & \gamma'\end{matrix}\; x\right) = Q,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0441}{XXIII}{425}\WHead{R}{425}{XXIII. On the expansion of the quotient of two series, etc.}}%
\Folio{R-0441}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0441}{425}}%
\noindent if we use the characteristic properties set out in the paper [Contributions to the theory of functions representable by the \textls{Gaussian} series \(F(\alpha, \beta, \gamma, x)\)].

Indeed, since for infinitely small \(x\) the difference \(\frac{P}{Q} - \frac{p_m}{q_m}\) becomes\Sic{102} infinitely small of order \(m\), and \(Q q_m\) is of order \(\alpha\), the expression \(q_m P - p_m Q\) becomes infinitely small of order \(m + \alpha\). It is easy to show that this expression has all the characteristic properties of a function that can be expanded in a hypergeometric series, so that
\[
\begin{gathered}
q_{2n+1} P - p_{2n+1} Q\\
{}= P\left(\begin{array}{@{}lll@{}}\alpha + 2n + 1 & \beta - n & \gamma\\ \alpha' - 1 & \beta' - n & \gamma'\end{array},\, x\right) = x^n P\left(\begin{array}{@{}lll@{}}\alpha + n + 1 & \beta & \gamma\\ \alpha' - n - 1 & \beta' & \gamma'\end{array},\, x\right) = x^n P_{n+1}\\
q_{2n} P - p_{2n} Q = P\left(\begin{array}{@{}lll@{}}\alpha + 2n & \beta + 1 - n & \gamma\\ \alpha' - 1 & \beta' - n & \gamma'\end{array},\, x\right) = x^n Q_n,
\end{gathered}
\tag*{(1)}
\]
where \(P_n\), \(Q_n\) denote what \(P\), \(Q\) become when we replace \(\alpha\), \(\alpha'\) by \(\alpha + n\), \(\alpha' - n\). Now if we let \(x\) and the functions of \(x\) vary continuously so that the point representing the complex value \(x\) makes one circuit around the point representing 1, \(q_m\), \(p_m\) return to the same values, while \(P\), \(Q\), \(P_n\), \(Q_n\) pass into other branches of these functions.

Thus, if we denote other corresponding branches of these functions by \(P'\), \(Q'\), \(P'_n\), \(Q'_n\), we also have
\[
\begin{array}{@{}l@{}l}
q_{2n+1} P' - p_{2n+1} Q' & {}= x^n P'_{n+1}\\
q_{2n} P' - p_{2n} Q' & {}= x^n Q'_n.
\end{array}
\tag*{(2)}
\]

From equations (1) and (2) we get
\[
\frac{p_{2n+1}}{q_{2n+1}} = \frac{P P'_{n+1} - P' P_{n+1}}{Q P'_{n+1} - Q' P_{n+1}},\quad \frac{p_{2n}}{q_{2n}} = \frac{P Q'_n - P' Q_n}{Q Q'_n - Q' Q_n}.
\]
Thus, to find for which values of \(x\) the quotients \(\frac{p_{2n}}{q_{2n}}\) and \(\frac{p_{2n+1}}{q_{2n+1}}\) converge to \(\frac{P}{Q}\), we need only ask when \(\frac{P_n}{P'_n}\) and \(\frac{Q_n}{Q'_n}\) converge to zero as \(n\) increases without bound.

\begin{center}
[III.]
\end{center}

For this purpose it is convenient to introduce the expressions for \(P_n\) and \(Q_n\) in terms of definite integrals. Putting
\[
\begin{aligned}
{}[-\alpha' - \beta' - \gamma' &= a\\
-\alpha' - \beta - \gamma &= b\\
-\alpha - \beta' - \gamma &= c],
\end{aligned}
\]
we can express%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0442}{XXIII}{426}\WHead{L}{426}{XXIII. On the expansion of the quotient of two series.}}%
\Folio{R-0442}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0442}{426}}%
\[
P_n\ \text{by}\ \left[x^{\alpha+n}(1 - x)^{\gamma}\int\limits_0^1 s^{a+n}(1 - s)^{b+n}(1 - xs)^{c-n}\,ds\right]
\]
and
\[
Q_n\ \text{by}\ \left[x^{\alpha+n}(1 - x)^{\gamma}\int\limits_0^1 s^{a+1+n}(1 - s)^{b+n}(1 - xs)^{c-n}\,ds\right].
\]

To get the general value of the functions \(P_n\), \(Q_n\), we would have to multiply the integrals by constant factors, but we can substitute the integrals into equations (1), absorbing the constant factors into the polynomials \(p_m\), \(q_m\). As for the values of the integrands, it makes no difference which values we take, provided that we take the same values for \(s^a\), \((1 - s)^b\), \((1 - xs)^c\) in every integral.

[Now the expressions for \(\frac{p_m}{q_m}\) also remain unchanged if, in place of \(P'\), \(Q'\), \(P'_n\), \(Q'_n\), we put the same linear combinations of these quantities and the quantities \(P\), \(Q\), \(P_n\), \(Q_n\): \(AP + BP'\), \(AQ + BQ'\), \(AP_n + BP'_n\), \(AQ_n + BQ'_n\), where \(A\) and \(B\) denote two constants, of which \(B\) is not zero. We get such corresponding functions by taking the integrals above not from 0 to 1, but from any one of the four values 0, 1, \(\frac{1}{x}\), \(\infty\) to any one of these four values, all along the same path.]

Thus for \(P'_n\), \(Q'_n\) we can take the same integrals from one back to one around \(\frac{1}{x}\).

The integrals [that, under the last assumption, express \(P_n\), \(Q_n\), \(P'_n\), \(Q'_n\) keep their value when the path of integration is varied continuously between the stated limits] provided that the path of integration does not pass through the point representing \(\frac{1}{x}\), and we can arrange the path of integration so that it is easier to find the limit to which the value of the integral converges as \(n\) increases.

To this end \(\frac{s(1 - s)}{1 - xs}\;\Wcdots{3}\)

\noindent [The text breaks off here. But from a few hand-drawn sketches and formulas we can reconstruct the reasoning \textls{Riemann} used, roughly as follows.

Put]
\[
\frac{s(1 - s)}{1 - xs} = e^{f(s)}
\]
[and consider in the plane of the complex quantity \(s\) the curves along which the modulus of \(e^{f(s)}\) has a constant value. For%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0443}{XXIII}{427}\WHead{R}{427}{hypergeometric series into an infinite continued fraction.}}%
\Folio{R-0443}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0443}{427}}%
very small values of this modulus these curves surround the points 0 and 1 almost like concentric circles with small radii. For very large values of the modulus these curves surround the point \(s = \frac{1}{x}\) and the point \(s = \infty\). In both cases, then, the curves consist of two separate parts. If we let the modulus increase from small values, the separate parts that surround the points 0 and 1 and correspond to the same value of the modulus will draw closer and closer together until they form a single curve with a double point. At this double point \(f'(s)\) must be equal to zero. A similar argument applies if we let this modulus decrease from very large values.

This gives the following equations:]
\begin{gather*}
f(s) = \log(1 - s) - \log\left(\frac{1}{s} - x\right),\\
f'(s) = -\frac{1}{1 - s} + \frac{1}{\frac{1}{s} - x}\,\frac{1}{ss} = \frac{1 - 2s + xs^2}{s(1 - s)(1 - xs)}.
\end{gather*}
[Thus when \(f'(s) = 0\) we have]
\begin{gather*}
1 - 2s + xs^2 = 0,\ s(1 - xs) = 1 - s,\ 1 - 2s + s^2 = (1 - x)s^2 = (1 - s)^2\\
\frac{1}{s} - 1 = \sqrt{1 - x} = 1 - xs\\
\frac{1 - s}{1 - xs} = s.
\end{gather*}
[Now let \(\sqrt{1 - x}\) denote the value of the square root whose real part is \textls{positive}, excluding from consideration the case in which \(x\) is real and \(\geqq 1\). Further, let \(\sigma\), \(\sigma'\) denote the two roots of the quadratic equation
\begin{gather*}
1 - 2s + xs^2 = 0,\\
\sigma = \frac{1}{1 + \sqrt{1 - x}},\quad \sigma' = \frac{1}{1 - \sqrt{1 - x}},
\end{gather*}
so that the modulus of \(\sigma\) is \textls{smaller} than the modulus of \(\sigma'\).

Then
\[
e^{f(\sigma)} = \sigma^2 = \left(\frac{1}{1 + \sqrt{1 - x}}\right)^2,\qquad e^{f(\sigma')} = \sigma'^2 = \left(\frac{1}{1 - \sqrt{1 - x}}\right)^2.
\]

Now imagine the point \(s = 0\) joined to the point \(s = 1\) by a line that passes through the point \(s = \sigma\) and along which, as we proceed, the modulus of \(e^{f(s)}\) keeps increasing on the way from \(s = 0\) to \(s = \sigma\), but keeps decreasing on the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0444}{XXIII}{428}\WHead{L}{428}{XXIII. On the expansion of the quotient of two series}}%
\Folio{R-0444}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0444}{428}}%
way from \(s=\sigma\) to \(s=1\). Such a line can serve as the path of integration for the integrals extending from \(s=0\) to \(s=1\) that express the functions \(P_n\), \(Q_n\).

For the integrals that take the place of the functions \(P'_n\), \(Q'_n\), on the other hand, we can use a path of integration that leads from the point \(s=1\) first to the point \(s=\sigma'\), then back to the point \(s=1\), and in doing so encloses the point \(s=\frac{1}{x}\). We can choose this path of integration so that the modulus of \(e^{f(s)}\) reaches its maximum on this line only at the point \(s=\sigma'\).

In the figures below, for which sketches in \textls{Riemann's} hand have been found, the paths of integration are marked by dotted lines.

\begin{center}
\setlength{\unitlength}{0.000535\linewidth}
\begin{picture}(1870,610)
\cbezier(466,285)(370,390)(120,490)(125,285)
\cbezier(466,285)(370,185)(120,85)(125,285)
\cbezier(466,285)(520,340)(602,345)(600,285)
\cbezier(466,285)(520,235)(602,230)(600,285)
\put(253,285){\line(1,0){307}}
\put(253,285){\circle*{7}}
\put(560,285){\circle*{7}}
\put(228,285){\makebox(0,0){\small\textbf{0}}}
\put(584,285){\makebox(0,0){\small\textbf{1}}}
\put(466,253){\makebox(0,0){$\sigma$}}
\cbezier(876,285)(790,370)(630,365)(632,285)
\cbezier(876,285)(790,190)(630,180)(632,285)
\qbezier(876,285)(992,400)(1005,590)
\qbezier(876,285)(985,175)(1000,8)
\put(671,283){\circle*{7}}
\put(702,283){\makebox(0,0){$\frac{\mathbf{1}}{\mathbf{x}}$}}
\put(912,285){\makebox(0,0){$\sigma'$}}
\qbezier[10](873,285)(873,350)(827,396)
\qbezier[10](827,396)(781,442)(716,442)
\qbezier[10](716,442)(651,442)(605,396)
\qbezier[10](605,396)(559,350)(559,285)
\qbezier[10](559,285)(559,220)(605,174)
\qbezier[10](605,174)(651,128)(716,128)
\qbezier[10](716,128)(781,128)(827,174)
\qbezier[10](827,174)(873,220)(873,285)
\qbezier(1150,595)(1400,595)(1468,438)
\qbezier(1468,438)(1560,520)(1740,465)
\cbezier(1468,438)(1510,340)(1520,215)(1445,215)
\cbezier(1468,438)(1400,360)(1370,215)(1445,215)
\put(1452,275){\circle*{7}}
\put(1420,265){\makebox(0,0){$\frac{\mathbf{1}}{\mathbf{x}}$}}
\put(1485,472){\makebox(0,0){$\sigma'$}}
\qbezier[14](1555,132)(1600,210)(1590,300)
\qbezier[14](1590,300)(1580,420)(1468,438)
\qbezier[16](1468,438)(1310,440)(1305,300)
\qbezier[16](1305,300)(1300,170)(1440,140)
\qbezier[10](1440,140)(1500,130)(1555,132)
\cbezier(1412,68)(1330,160)(1120,310)(1118,130)
\cbezier(1412,68)(1330,0)(1120,-40)(1118,130)
\cbezier(1412,68)(1480,150)(1640,310)(1645,131)
\cbezier(1412,68)(1480,0)(1650,-10)(1645,131)
\put(1238,128){\circle*{7}}
\put(1555,132){\circle*{7}}
\put(1238,98){\makebox(0,0){\small\textbf{0}}}
\put(1558,101){\makebox(0,0){\small\textbf{1}}}
\put(1412,32){\makebox(0,0){$\sigma$}}
\qbezier[12](1238,128)(1290,60)(1412,68)
\qbezier[12](1412,68)(1520,75)(1555,132)
\end{picture}
\end{center}

We now have to find an expression that represents the value of the integral
\[
\int\limits_0^1 s^{a+n}\,(1-s)^{b+n}\,(1-xs)^{c-n}\,ds
\]
asymptotically for infinitely large values of \(n\).

Put
\[
s^a(1-s)^b\,(1-xs)^c=\varphi\,(s)\,;
\]
we then have to calculate \(\int\limits_0^1 e^{nf(s)}\,\varphi\,(s)\,ds\) for \(n=\infty\).

The parts of the path of integration that are not in the neighborhood of the singular value \(s=\sigma\) make a contribution to the value of the integral that, for infinitely large values of \(n\), not only becomes infinitely small but also---since the real part of \(n\,(f(\sigma)-f(s))\) grows beyond all bounds under the stated assumptions---becomes infinitely small relative%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0445}{XXIII}{429}\WHead{R}{429}{hypergeometric series into an infinite continued fraction.}}%
\Folio{R-0445}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0445}{429}}%
to the part of the integral corresponding to a part of the path of integration in the neighborhood of the value \(s=\sigma\). For this reason, to find an asymptotic expression for the integral in question that holds for \(\lim n=\infty\), it is enough to restrict the summation to a part of the path of integration in the neighborhood of the value \(s=\sigma\). So, with \(h\) denoting a quantity whose modulus is to take only small values, put:]
\begin{gather*}
s=\sigma+h\\
f(s)=f(\sigma)+\tfrac{1}{2}f''(\sigma)\,h^2+(h^3)\\
nf(s)=nf(\sigma)+n\,\frac{f''(\sigma)}{2}\,h^2+n\,(h^3)\\
-n\,\frac{f''(\sigma)}{2}\,h^2=z^2\\
dh=\frac{dz}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\\
e^{nf(s)}=e^{nf(\sigma)}\,e^{-z^2+\left(\frac{z^3}{\sqrt{n}}\right)}\\
e^{nf(s)}\,\varphi\,(s)\,ds=e^{nf(\sigma)}\,\varphi\left(\sigma+\frac{z}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\right)e^{-z^2}\,\frac{dz}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\,.
\end{gather*}
[Now if we take the part of the path of integration in the neighborhood of the point \(s=\sigma\) to be straight and choose it to bisect the right angle formed by the two tangents to the curve
\[
\mathrm{mod}\,e^{f(s)}=\mathrm{mod}\,e^{f(\sigma)}
\]
at the point \(s=\sigma\), then for \(\lim n=\infty\) the lower and upper limits of integration in the variable \(z\) converge to \(-\infty\) and \(+\infty\), and so the contribution made to the value of the integral by the elements of the integral under consideration in the neighborhood of the value \(s=\sigma\) is, for very large values of \(n\), asymptotically equal to
\[
\frac{e^{nf(\sigma)}\,\varphi\,(\sigma)}{\sqrt{-n\,\frac{f''(\sigma)}{2}}}\int\limits_{-\infty}^{+\infty}e^{-z^2}\,dz=\sqrt{\frac{\pi}{-\frac{f''(\sigma)}{2}}}\,\frac{e^{nf(\sigma)}}{\sqrt{n}}\,\varphi\,(\sigma)\,.
\]
Now we have
\begin{gather*}
e^{nf(\sigma)}=\sigma^{2n}=\left(\frac{1}{1+\sqrt{1-x}}\right)^{2n}\\
-\frac{f''(\sigma)}{2}=\frac{1}{\sigma\,(1-\sigma)}=\frac{1}{\sigma^2\sqrt{1-x}}\\
\varphi\,(\sigma)=\sigma^{a+b}\,(1-x)^{\frac{b+c}{2}}\,.
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0446}{XXIII}{430}\WHead{L}{430}{XXIII. On the expansion of the quotient of two series, etc.}}%
\Folio{R-0446}{Works\enspace / \enspace XXIII}{rie-rest}{\PrintNumber{R-0446}{430}}%
\noindent The asymptotic value of \(\int\limits_0^1 e^{nf(s)}\,\varphi\,(s)\,ds\) is therefore
\[
\frac{\sqrt{\pi}}{\sqrt{n}}\left(\frac{1}{1+\sqrt{1-x}}\right)^{2n+a+b+1}(1-x)^{\frac{b+c}{2}+\frac{1}{4}}\,.
\]
By similar reasoning we find the asymptotic value of \(\int\limits_1^1 e^{nf(s)}\,\varphi\,(s)\,ds\) to be
\[
\frac{\sqrt{\pi}}{\sqrt{n}}\left(\frac{1}{1-\sqrt{1-x}}\right)^{2n+a+b+1}(1-x)^{\frac{b+c}{2}+\frac{1}{4}}.
\]

Under the stated assumptions, then, we find the following asymptotic value for the quotient \(P_n:P'_n\):]
\[
\left(\frac{1-\sqrt{1-x}}{1+\sqrt{1-x}}\right)^{2n+a+b+1}.
\]
[Thus for all values of \(x\), except those that are real and greater than 1 and except the value \(x=1\), the quotient \(P_n:P'_n\) converges to zero as \(n\) increases without bound.

If \(a\) is replaced by \(a+1\), the same holds for the quotient \(Q_n:Q'_n\).

This proves that the convergents of the continued fraction of the form given in I., into which the quotient
\[
\frac{P^{\alpha}\left(\begin{smallmatrix}\alpha & \beta & \gamma\\ \alpha' & \beta' & \gamma'\end{smallmatrix}\;x\right)}{P^{\alpha}\left(\begin{smallmatrix}\alpha & \beta+1 & \gamma\\ \alpha'-1 & \beta' & \gamma'\end{smallmatrix}\;x\right)}
\]
can be expanded, converge to the value of this quotient as their index increases, for all values of \(x\) other than those that are both real and \(\geqq 1\).]

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0447,level=1]{XXIV. The potential of a ring}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0447}{XXIV}{431}\WHead{N}{}{}}%
\Folio{R-0447}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0447}{431}}%
\begin{center}
XXIV.

\medskip
On the potential of a ring.
\end{center}

To determine at each point outside a body the effect of that body when its parts exert an attraction or repulsion inversely proportional to the square of the distance, we have, as is well known, to find a function \(V\) of the rectangular coordinates \(x\), \(y\), \(z\) of the point. It is called the potential or potential function of the acting masses, and its derivatives \(\frac{\partial V}{\partial x}\), \(\frac{\partial V}{\partial y}\), \(\frac{\partial V}{\partial z}\) equal the components of the accelerating force at the point \(x\), \(y\), \(z\) or their negatives, according as a unit mass attracts or repels an equal mass at unit distance with unit force. To determine this function, which must satisfy the condition
\[
\frac{\partial^2 V}{\partial x^2}+\frac{\partial^2 V}{\partial y^2}+\frac{\partial^2 V}{\partial z^2}=0, \tag*{(1)}
\]
it is enough to have one more condition at each point of the surface of the body, and the problem often presents itself in a form in which what is given is not the distribution of the masses in the body but certain conditions that their effect is to satisfy on the surface: for example, \(V\) is to equal an arbitrarily given function, so that at each point of the surface the component parallel to it is given, or the component in one given direction is to have a given value at each point. The procedure for solving this problem, as is well known, is to combine particular solutions of differential equation (1)
\[
Q_1,\ Q_2,\ \Wdots{3},\ Q_n,\ \Wdots{3}
\]
into a general expression
\[
a_1 Q_1+a_2 Q_2+\Wcdots{3}+a_n Q_n+\Wcdots{3}=R
\]
with the arbitrary constants \(a_1\), \(a_2\), \Wdots{3}, \(a_n\), \Wdots{3}, which also satisfies differential equation (1), and then to determine these%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0448}{XXIV}{432}\WHead{L}{432}{XXIV. On the Potential of a Ring.}}%
\Folio{R-0448}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0448}{432}}%
constants so that the boundary conditions are met. The expressions \(R\) in general converge only for certain values of the coordinates \(x\), \(y\), \(z\), so that for any given expression the whole of infinite space is divided by a surface \(s\) into two parts, in one of which the expression converges, while in the other, generally speaking (that is, apart from isolated points and lines), it diverges. Thus, for example, the expression
\[
\sum a_n e^{z\sqrt{\alpha_n^2+\beta_n^2}}\cos\alpha_n x\cos\beta_n y
\]
ceases to converge at a certain plane perpendicular to the \(z\)-axis. If we introduce polar coordinates in place of \(x\), \(y\), \(z\) and expand \(V\) in powers of the radius vector, then, as is well known, the coefficients of the \(n\)th power are made up of spherical harmonics of the \(n\)th order multiplied by arbitrary constants, and we get a series that ceases to converge at a certain sphere with the pole as its center. The point to notice is that a given form of the expansion \(R\) already has a definite family of limiting surfaces of convergence corresponding to it (in the first case a family of parallel planes, in the second a family of concentric spheres), while the values of the coefficients determine at which surface of this family divergence begins.

Clearly the expression \(R\) must converge throughout the domain in which the function \(V\) is to be determined, since only then can we substitute this expression into the boundary conditions to determine its arbitrary constants. But on the other hand, it is easy to show that an expression satisfying differential equation (1) can represent an arbitrarily given function only where it ceases to converge. Hence the form of the expression \(R\) must be chosen so that the surface of the body is one of its limiting surfaces of convergence.

We will first solve this problem for a ring with a circular cross section, which may not be unwelcome in some physical investigations.

\begin{center}
1.
\end{center}

If we put the \(z\)-axis along the axis of the ring and the origin of coordinates at the center of the ring, the equation of the ring's surface takes the form
\[
(\sqrt{x^2+y^2}\pm a)^2+z^2=c^2.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0449}{XXIV}{433}\WHead{R}{433}{XXIV. On the Potential of a Ring.}\WSig{\textsc{Riemann}'s Collected Mathematical Works.}{28}}%
\Folio{R-0449}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0449}{433}}%
I first look for variables to replace \(x\), \(y\), \(z\) such that one of them takes a constant value on the surface of the ring and at the same time differential equation (1) retains as simple a form as possible.

If we introduce polar coordinates in the \((x, y)\)-plane by setting
\[
x=r\cos\varphi,\quad y=r\sin\varphi,
\]
differential equation (1) becomes
\[
\frac{\partial^2 V}{\partial r^2}+\frac{\partial V}{r\partial r}+\frac{\partial^2 V}{rr\partial\varphi^2}+\frac{\partial^2 V}{\partial z^2}=0, \tag*{(I)}
\]
while the boundary equation is independent of \(\varphi\), namely
\[
(r+a)^2+z^2=c^2
\]
and
\[
(r-a)^2+z^2=c^2.
\]
Thus in the \((r, z)\)-plane the boundary is formed by two circles of radius \(c\) drawn around the points \((-a, 0)\) and \((a, 0)\).

I now introduce two new variables \(\varrho\) and \(\psi\) in place of \(r\) and \(z\), setting \(r+zi\) equal to a function of a complex quantity \(\varrho e^{\psi i}\),
\[
r+zi=f(\varrho e^{\psi i}),
\]
and determining the quantity \(\varrho e^{\psi i}\) as a function of \(r+zi\) so that its modulus \(\varrho\) takes a constant value on each of the two boundary circles and it remains continuous and finite everywhere outside the two circles.

These conditions are satisfied if we set
\[
r+zi=\frac{\beta+\gamma\varrho e^{\psi i}}{1+\varrho e^{\psi i}}
\]
and
\[
\beta=-\gamma=\sqrt{aa-cc};
\]
for then we get
\[
a+r+zi=\frac{(a+\beta)+(a+\gamma)\varrho e^{\psi i}}{1+\varrho e^{\psi i}}\Sic{103},
\]

\[
(a+r+zi)(a+r-zi)=\frac{\dfrac{a+\beta}{(a+\gamma)\varrho}+e^{\psi i}}{1+\varrho e^{\psi i}}\;\frac{\dfrac{a+\beta}{(a+\gamma)\varrho}+e^{-\psi i}}{1+\varrho e^{-\psi i}}\,(a+\gamma)^2\varrho^2.
\]
This quantity is independent of \(\psi\) if
\[
\frac{a+\beta}{(a+\gamma)\varrho}=\varrho,
\]
and in fact is then given by
\[
=(a+\gamma)^2\varrho^2=(a+\beta)(a+\gamma).
\]
Likewise, the quantity
\[
(-a+r+zi)(-a+r-zi)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0450}{XXIV}{434}\WHead{L}{434}{XXIV. On the Potential of a Ring.}}%
\Folio{R-0450}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0450}{434}}%
\noindent is independent of \(\psi\) and is in fact given by
\[
=(-a+\beta)(-a+\gamma),
\]
if
\[
\varrho\varrho=\frac{-a+\beta}{-a+\gamma}.
\]
Thus to the values
\[
\varrho\varrho=\frac{a+\beta}{a+\gamma},\quad \varrho\varrho=\frac{-a+\beta}{-a+\gamma}
\]
there correspond two circles drawn around the points \((-a, 0)\) and \((a, 0)\) with radii
\[
\sqrt{(a+\beta)(a+\gamma)},\quad \sqrt{(-a+\beta)(-a+\gamma)}.
\]
If both radii are to be \(=c\), then we must have
\[
(a+\beta)(a+\gamma)-(-a+\beta)(-a+\gamma)=2a(\beta+\gamma)=0,
\]
so that \(\gamma=-\beta\), \(aa-\beta\beta=cc\), and hence \(\beta=\sqrt{aa-cc}\).

\begin{center}
2.
\end{center}

We can simplify the transformation of differential equation (1) by setting \(V=r^{\mu}U\), which gives
\begin{align*}
\frac{\partial^2 V}{\partial r^2}+\frac{\partial V}{r\partial r}&=r^{\mu}\frac{\partial^2 U}{\partial r^2}+2\mu r^{\mu-1}\frac{\partial U}{\partial r}+\mu(\mu-1)r^{\mu-2}U\\
&\qquad+r^{\mu-1}\frac{\partial U}{\partial r}+\mu r^{\mu-2}U\\
&=r^{\mu}\frac{\partial^2 U}{\partial r^2}+(2\mu+1)r^{\mu-1}\frac{\partial U}{\partial r}+\mu\mu r^{\mu-2}U,
\end{align*}
and choosing \(\mu\) to make the second term drop out, that is, \(\mu=-\frac{1}{2}\). Differential equation (I) then becomes
\[
rr\left(\frac{\partial^2 U}{\partial r^2}+\frac{\partial^2 U}{\partial z^2}\right)+\frac{\partial^2 U}{\partial\varphi^2}+\tfrac{1}{4}U=0.
\]

If we now denote, for short, the complex quantities \(r+zi\) and \(\varrho e^{\psi i}\) by \(y\) and \(\eta\), and the conjugate quantities by \(y'\) and \(\eta'\), we get
\begin{gather*}
r=\frac{y+y'}{2},\quad zi=\frac{y-y'}{2},\\
\frac{\partial U}{\partial y}=\tfrac{1}{2}\left(\frac{\partial U}{\partial r}-\frac{\partial U}{\partial z}\,i\right),\quad \frac{\partial^2 U}{\partial y\,\partial y'}=\tfrac{1}{4}\left(\frac{\partial^2 U}{\partial r^2}+\frac{\partial^2 U}{\partial z^2}\right),
\end{gather*}
and consequently
\[
rr\left(\frac{\partial^2 U}{\partial r^2}+\frac{\partial^2 U}{\partial z^2}\right)=(y+y')^2\frac{\partial^2 U}{\partial y\,\partial y'};
\]
further,
\begin{gather*}
y=\beta\frac{1-\eta}{1+\eta},\quad y'=\beta\frac{1-\eta'}{1+\eta'},\quad y+y'=2\beta\frac{1-\eta\eta'}{(1+\eta)(1+\eta')},\\
y=\beta\left(-1+\frac{2}{1+\eta}\right),\quad dy=-2\beta\frac{d\eta}{(1+\eta)^2},\quad dy'=-2\beta\frac{d\eta'}{(1+\eta')^2},
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0451}{XXIV}{435}\WHead{R}{435}{XXIV. On the Potential of a Ring.}\WSig{}{28*}}%
\Folio{R-0451}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0451}{435}}%
\[
(y+y')^2\frac{\partial^2 U}{\partial y\,\partial y'}=(1-\eta\eta')^2\frac{\partial^2 U}{\partial\eta\,\partial\eta'}=\frac{(1-\eta\eta')^2}{\eta\eta'}\,\frac{\partial^2 U}{\partial\log\eta\,\partial\log\eta'},
\]
or (since \(\eta\eta'=\varrho^2\), \(\log\eta=\log\varrho+\psi i\), \(\log\eta'=\log\varrho-\psi i\))
\[
=\frac{(1-\varrho^2)^2}{\varrho^2}\,\tfrac{1}{4}\left(\frac{\partial^2 U}{\partial\log\varrho^2}+\frac{\partial^2 U}{\partial\psi^2}\right).
\]
The partial differential equation thus becomes
\[
\left(\frac{\varrho-\frac{1}{\varrho}}{2}\right)^2\left(\frac{\partial^2 U}{\partial\log\varrho^2}+\frac{\partial^2 U}{\partial\psi^2}\right)+\frac{\partial^2 U}{\partial\varphi^2}+\tfrac{1}{4}U=0.
\]

\begin{center}
3.
\end{center}

It is now easy to expand \(U\) in a series of particular integrals of this differential equation that converges or diverges simultaneously for all values of \(\varphi\) and \(\psi\). For this we need only give these particular integrals the form
\[
\genfrac{}{}{0pt}{1}{\cos}{\sin}m\psi\genfrac{}{}{0pt}{1}{\cos}{\sin}n\varphi,
\]
multiplied by a function \(P\) of \(\varrho\) satisfying the differential equation
\[
\left(\frac{\varrho-\frac{1}{\varrho}}{2}\right)^2\left(\frac{d^2P}{d\log\varrho^2}-mmP\right)-(nn-\tfrac{1}{4})P=0.\tag*{(II)}
\]
The arbitrary constants are then found from the \textls{Fourier} series.

If we set
\[
\frac{\varrho-\frac{1}{\varrho}}{2}=t,
\]
then
\begin{gather*}
\frac{dP}{d\log\varrho}=\frac{dP}{dt}\,\frac{\varrho+\frac{1}{\varrho}}{2},\\
\frac{d^2P}{d\log\varrho^2}=\left(\frac{\varrho+\frac{1}{\varrho}}{2}\right)^2\frac{d^2P}{dt^2}+\frac{\varrho-\frac{1}{\varrho}}{2}\,\frac{dP}{dt}=(tt+1)\frac{d^2P}{dt^2}+t\frac{dP}{dt},
\end{gather*}
and differential equation (II) becomes
\[
tt(tt+1)\frac{d^2P}{dt^2}+t^3\frac{dP}{dt}-(mm\,tt+nn-\tfrac{1}{4})P=0.
\]

This differential equation contains only terms of two different degrees in \(t\), and can therefore be integrated by hypergeometric series using the method known since \textls{Euler}. The solution can be expressed in a great many ways by other hypergeometric series, namely by ones%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0452}{XXIV}{436}\WHead{L}{436}{XXIV. On the Potential of a Ring.}}%
\Folio{R-0452}{Works\enspace / \enspace XXIV}{rie-rest}{\PrintNumber{R-0452}{436}}%
whose fourth element has the value, or the reciprocal, of one of the following nine quantities:
\begin{gather*}
-\left(\frac{\varrho-\frac{1}{\varrho}}{2}\right)^2\Sic{104},\ \left(\frac{\varrho+\frac{1}{\varrho}}{2}\right)^2,\ \left(\frac{1-\varrho\varrho}{1+\varrho\varrho}\right)^2;\quad \varrho\varrho,\ 1-\varrho\varrho,\ 1-\frac{1}{\varrho\varrho};\\
\left(\frac{1-\varrho}{1+\varrho}\right)^2,\quad -\frac{(1-\varrho)^2}{4\varrho},\quad \frac{(1+\varrho)^2}{4\varrho}.
\end{gather*}
For each of these eighteen quantities there are four distinct expansions that satisfy the differential equation, though they come in pairs that represent the same particular solution. In general one will expand in the smallest of these quantities. If one expands in one that vanishes at \(\varrho=1\), it turns out that one of the two particular solutions becomes infinite at \(\varrho=1\). Since \(V\) is to remain finite, the coefficient of this particular solution in the value of \(P\) must vanish, and \(P\) must be proportional to the solution that remains finite at \(\varrho=1\). Of the various expressions for this solution I will content myself with giving one and denoting it by \(P^{n,m}\), namely
\[
P^{n,m}=(1-\varrho\varrho)^{n+\frac{1}{2}}\varrho^{\pm m}F(n\pm m+\tfrac{1}{2},\ n+\tfrac{1}{2},\ 2n+1,\ 1-\varrho\varrho).
\]
Since in the values of the \(P^{n,m}\) the first three elements of the hypergeometric series differ only by integers, all the \(P^{n,m}\) can be expressed linearly in terms of two of them, \(P^{0,0}\), \(P^{0,1}\) (Comm. Gott. rec. Vol. II\WMark{*)}\PrintNote{R-0452-1}{436}{\WMark{*)}\, \textls{Gauss}' Werke, vol. III, p. 131.\hfill W.}), which are complete elliptic integrals of the first and second kinds\WMark{**)}\PrintNote{R-0452-2}{436}{\WMark{**)}\, All the \(P^{n,m}\) can be expressed in terms of complete elliptic integrals in the broader sense.} and can perhaps most conveniently be found by the principle of the arithmetic-geometric mean, that is, by repeated transformations of the second order.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0453,level=1]{XXV. The propagation of heat in an ellipsoid}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0453}{XXV}{437}\WHead{N}{}{}}%
\Folio{R-0453}{Works\enspace / \enspace XXV}{rie-rest}{\PrintNumber{R-0453}{437}}%
\begin{center}
{\Large XXV.}\\[1.5ex]
{\large Propagation of heat in the ellipsoid.}
\end{center}

The problem of the motion of heat in a homogeneous isotropic body is, according to \textls{Fourier's} theory, one of integrating the partial differential equation
\[
\frac{\partial u}{\partial t} = a^2\Bigl(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\Bigr), \tag*{(1)}
\]
in which \(a^2\) is a positive constant (the ratio of the conductivity to the product of the density and the specific heat). The function \(u\) is to be determined so that in the interior of a given body it satisfies the differential equation, at \(t = 0\) it passes continuously into a given function of the coordinates (the initial state), and on the surface it satisfies one further condition, for example, that it pass into a given function.

If we are dealing with a body bounded by an ellipsoid of semiaxes \(\sqrt{\alpha}\), \(\sqrt{\beta}\), and \(\sqrt{\gamma}\), we can introduce elliptic coordinates\Sic{105} by taking \(\lambda\), \(\mu\), and \(\nu\) to be the three roots of the cubic equation
\[
\frac{x^2}{\alpha-\lambda} + \frac{y^2}{\beta-\lambda} + \frac{z^2}{\gamma-\lambda} - 1 \equiv f(\lambda) = 0, \tag*{(2)}
\]
with the bounds
\[
-\infty < \lambda < \gamma < \mu < \beta < \nu < \alpha,
\]
so that on the surface of the given ellipsoid \(\lambda = 0\).

The easiest way to transform equation (1) is to use \textls{Jacobi's} method. Differentiating (2) gives
\[
\begin{aligned}
 \frac{2x}{\alpha-\lambda}+f'(\lambda)\,\frac{\partial\lambda}{\partial x}&=0\\
 \frac{2y}{\beta-\lambda}+f'(\lambda)\,\frac{\partial\lambda}{\partial y}&=0\\
 \frac{2z}{\gamma-\lambda}+f'(\lambda)\,\frac{\partial\lambda}{\partial z}&=0,
\end{aligned} \tag*{(3)}
\]

\[
 f'(\lambda)=\frac{x^2}{(\alpha-\lambda)^2}+\frac{y^2}{(\beta-\lambda)^2}+\frac{z^2}{(\gamma-\lambda)^2}
 =\frac{(\lambda-\mu)(\lambda-\nu)}{\theta(\lambda)}, \tag*{(4)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0454}{XXV}{438}\WHead{L}{438}{XXV. Propagation of Heat in the Ellipsoid.}}%
\Folio{R-0454}{Works\enspace / \enspace XXV}{rie-rest}{\PrintNumber{R-0454}{438}}%
\noindent where for short we have set
\[
(\alpha-\lambda)(\beta-\lambda)(\gamma-\lambda) = \theta(\lambda). \tag*{(5)}
\]
Further, from (3) and (4) we get
\[
\Bigl(\frac{\partial\lambda}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial\lambda}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial\lambda}{\partial z}\Bigr)^2 = \frac{4}{f'(\lambda)}. \tag*{(6)}
\]
This gives for the volume element \(d\tau\) in the new coordinates the expression
\[
d\tau = \frac{1}{8}\sqrt{f'(\lambda)\,f'(\mu)\,f'(\nu)}\;d\lambda\,d\mu\,d\nu,
\]
and for the integral taken over an arbitrary region of space the transformation
\begin{gather*}
\int\int\int\Bigl(\Bigl(\frac{\partial u}{\partial x}\Bigr)^2 + \Bigl(\frac{\partial u}{\partial y}\Bigr)^2 + \Bigl(\frac{\partial u}{\partial z}\Bigr)^2\Bigr)\,dx\,dy\,dz\\
=\int\int\int\Bigl(\Bigl(\frac{\partial u}{\partial\lambda}\Bigr)^2\frac{1}{f'(\lambda)} + \Bigl(\frac{\partial u}{\partial\mu}\Bigr)^2\frac{1}{f'(\mu)} + \Bigl(\frac{\partial u}{\partial\nu}\Bigr)^2\frac{1}{f'(\nu)}\Bigr)\frac{1}{2}\sqrt{f'(\lambda)\,f'(\mu)\,f'(\nu)}\,d\lambda\,d\mu\,d\nu.
\end{gather*}
Taking the first variation of this integral in both forms gives the transformation sought,
\begin{gather*}
\Bigl(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\Bigr)\frac{1}{4}\sqrt{f'(\lambda)\,f'(\mu)\,f'(\nu)}\\
= \frac{\partial}{\partial\lambda}\sqrt{\frac{f'(\mu)\,f'(\nu)}{f'(\lambda)}}\,\frac{\partial u}{\partial\lambda} + \frac{\partial}{\partial\mu}\sqrt{\frac{f'(\nu)\,f'(\lambda)}{f'(\mu)}}\,\frac{\partial u}{\partial\mu} + \frac{\partial}{\partial\nu}\sqrt{\frac{f'(\lambda)\,f'(\mu)}{f'(\nu)}}\,\frac{\partial u}{\partial\nu}\Sic{106},
\end{gather*}
and on introducing the notation (4), (5), differential equation (1) becomes
\begin{gather*}
-(\mu-\nu)(\nu-\lambda)(\lambda-\mu)\,\frac{\partial u}{\partial t} \tag*{(7)}\\
= 4a^2\biggl\{(\mu-\nu)\sqrt{\theta(\lambda)}\,\frac{\partial\sqrt{\theta(\lambda)}\,\frac{\partial u}{\partial\lambda}}{\partial\lambda} + (\nu-\lambda)\sqrt{\theta(\mu)}\,\frac{\partial\sqrt{\theta(\mu)}\,\frac{\partial u}{\partial\mu}}{\partial\mu}\\
+ (\lambda-\mu)\sqrt{\theta(\nu)}\,\frac{\partial\sqrt{\theta(\nu)}\,\frac{\partial u}{\partial\nu}}{\partial\nu}\biggr\}.
\end{gather*}
To find particular solutions of this equation, set
\[
u = e^{-4a^2g^2t}\,u_\lambda\,u_\mu\,u_\nu, \tag*{(8)}
\]
where \(g\) is an arbitrary constant, and assume that \(u_\lambda\) depends only on \(\lambda\), \(u_\mu\) only on \(\mu\), and \(u_\nu\) only on \(\nu\). Thus if we set
\[
U_\lambda = \frac{\sqrt{\theta(\lambda)}}{u_\lambda}\,\frac{d\sqrt{\theta(\lambda)}\,\frac{du_\lambda}{d\lambda}}{d\lambda}, \tag*{(9)}
\]
so that \(U_\lambda\) depends only on \(\lambda\), and \(U_\mu\) and \(U_\nu\) have the corresponding meanings, it follows that
\[
g^2(\mu-\nu)(\nu-\lambda)(\lambda-\mu) = (\mu-\nu)\,U_\lambda + (\nu-\lambda)\,U_\mu + (\lambda-\mu)\,U_\nu. \tag*{(10)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0455}{XXV}{439}\WHead{R}{439}{XXV. Propagation of Heat in the Ellipsoid.}}%
\Folio{R-0455}{Works\enspace / \enspace XXV}{rie-rest}{\PrintNumber{R-0455}{439}}%
\noindent Differentiating this equation twice with respect to \(\lambda\) gives
\[
-2g^2 = \frac{d^2U_\lambda}{d\lambda^2},
\]
or
\[
U_\lambda = -g^2\lambda^2 - h\lambda - k,
\]
and similarly
\begin{align*}
U_\nu &= -g^2\nu^2 - h\nu - k\\
U_\mu &= -g^2\mu^2 - h\mu - k,
\end{align*}
where \(h\) and \(k\) are arbitrary constants which must be the same in all three formulas if (10) is to be satisfied. From (9) we thus get a second-order linear differential equation for \(u_\lambda\),
\[
\sqrt{\theta(\lambda)}\,\frac{d\sqrt{\theta(\lambda)}\,\frac{du}{d\lambda}}{d\lambda} + (g^2\lambda^2 + h\lambda + k)\,u = 0,
\]
or, in rational form,
\[
\theta(\lambda)\,\frac{d^2u}{d\lambda^2} + \frac{1}{2}\,\theta'(\lambda)\,\frac{du}{d\lambda} + (g^2\lambda^2 + h\lambda + k)\,u = 0, \tag*{(11)}
\]
and we get the same differential equation for \(u_\mu\) and \(u_\nu\), except that the variable \(\lambda\) is to be replaced by \(\mu\) or \(\nu\).\,\WMark{*)}\PrintNote{R-0455-1}{439}{\WMark{*)}\, This investigation is based on a sheet from the papers Riemann left, dated Easter to Pentecost 1856. Differential equation (11), to which the problem has been reduced here, becomes what is called Lamé's equation if we set \(g = 0\). Here we have an example of a differential equation whose integral, to use an expression that has lately come into use, does not behave regularly at the singular point \(\lambda = \infty\). \hfill W.}
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0456,level=1]{XXVI. Electricity on cylinders and conformal mapping}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0456}{XXVI}{440}\WHead{N}{}{}}%
\Folio{R-0456}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0456}{440}}%
\begin{center}
{\Large XXVI.}

\medskip
{\large Equilibrium of electricity on cylinders with circular\\ cross-section and parallel axes.}

\medskip
{\large Conformal mapping of figures bounded by circles.\WMark{*)}\PrintNote{R-0456-1}{440}{\WMark{*)}\, We have no finished manuscripts by \textls{Riemann} of this paper and the following ones. They were put together from sheets that contain only formulas, apart from a few hints.\par The second part of the title probably conveys the general significance of the fragment better than the special application, which was the only one named in the first edition.\hfill W.}}
\end{center}

The problem of determining the distribution of static electricity or of steady-state temperature in infinite cylindrical conductors with parallel generators, provided that in the first case the inducing forces and in the second the temperatures of the surfaces are constant along straight lines parallel to the generators, is solved as soon as a solution to the following mathematical problem is found:

In a connected, single-sheeted plane surface \(S\) bounded by arbitrary curves, determine a function \(u\) of the rectangular coordinates \(x\), \(y\) so that in the interior of the surface \(S\) it satisfies the differential equation
\[
\frac{\partial^2u}{\partial x^2}+\frac{\partial^2u}{\partial y^2}=0
\]
and at the boundaries takes arbitrarily prescribed values.

This problem can first be reduced to a simpler one:

Find a function \(\zeta=\xi+\eta i\) of the complex argument \(z=x+yi\) that is purely real on all the boundary curves of \(S\), becomes infinite of the first order at one point on each of these boundary curves, and otherwise remains finite and continuous throughout the surface \(S\). For this function it is easy to show%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0457}{XXVI}{441}\WHead{R}{441}{XXVI. Equilibrium of Electricity on Cylinders etc.}}%
\Folio{R-0457}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0457}{441}}%
that it takes any given real value exactly once on each of the boundary curves, and that in the interior of the surface \(S\) it takes every complex value with positive imaginary part \(n\) times, where \(n\) is the number of boundary curves of \(S\), provided that on a positive circuit of one of the boundary curves \(\zeta\) goes from \(-\infty\) to \(+\infty\). By means of this function we get, over the upper half of the plane representing the complex variable \(\zeta\), an \(n\)-sheeted surface \(T\) that gives a conformal image of the surface \(S\) and is bounded by the lines that coincide with the real axis in the \(n\) sheets. Since the surfaces \(S\) and \(T\)\Sic{107} must have the same connectivity, namely \(n\)-fold, \(T\) has \(2n-2\) simple branch points in its interior (cf. Theory of \textls{Abel}ian functions, Art. 7, p. 113), and our problem is reduced to the following:

Find a function of the complex argument \(\zeta\) branched like \(T\), whose real part \(u\) is continuous in the interior of \(T\) and takes arbitrarily prescribed values on the \(n\) boundary lines.

Now if we know a function \(\varpi=h+ig\) of \(\zeta\) branched like \(T\), which becomes logarithmically infinite at an arbitrary point \(\varepsilon\) in the interior of \(T\), and whose imaginary part \(ig\) is continuous in \(T\) except at \(\varepsilon\) and vanishes at the boundary of \(T\), then by \textls{Green's} theorem (Foundations for a general theory of functions of a complex variable, Art. 10, p. 18 f.) we have
\[
u_\varepsilon=-\frac{1}{2\pi}\int u\,\frac{\partial g}{\partial\eta}\,d\xi,
\]
where the integral extends over the \(n\) boundary lines of \(T\).

The function \(g\), however, can be determined as follows. Continue the surface \(T\) over the whole \(\zeta\)-plane by adding the mirror image of the upper half on the lower half (where \(\zeta\) has a negative imaginary part). This gives a surface covering the whole \(\zeta\)-plane \(n\) times, with \(4n-4\) simple branch points, and so belonging to a class of algebraic functions with the number \(p=n-1\) (Theory of \textls{Abel}ian functions, Arts. 7 and 12, pp. 113, 119).

The function \(ig\) is then the imaginary part of an integral of the third kind whose points of discontinuity lie at the point \(\varepsilon\) and at its conjugate \(\varepsilon'\), and whose moduli of periodicity are all real. Such a function is completely determined up to an additive constant, so our problem is solved as soon as we have succeeded in finding the function \(\zeta\) of \(z\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0458}{XXVI}{442}\WHead{L}{442}{XXVI. Equilibrium of Electricity on Cylinders}}%
\Folio{R-0458}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0458}{442}}%
We will pursue this last problem on the assumption that the boundary of \(S\) is formed by \(n\) circles. All the circles may lie outside one another, so that the surface \(S\) extends to infinity, or one circle may enclose all the others, in which case \(S\) remains finite. A mapping by reciprocal radii easily reduces either case to the other.

Once the function \(\zeta\) of \(z\) has been determined in \(S\), it can be extended continuously across the boundary of \(S\) by taking for each point of \(S\) its harmonic pole with respect to each of the boundary circles and assigning the function \(\zeta\) the complex conjugate value at that pole. This enlarges the domain \(S\) for the function \(\zeta\), but its boundary again consists of circles, with which one can proceed in the same way, and this operation can be repeated indefinitely, extending the domain of the function \(\zeta\) farther and farther over the whole \(z\)-plane.

In what follows, to express that two quantities \(a\), \(a'\) are complex conjugates, we use the sign
\[
a\Wconj a';
\]
the relation it expresses between two quantities still holds if complex conjugate quantities are added on the two sides, or if the two sides are multiplied or divided by such quantities; the root can also be taken on both sides if it is properly defined.

Now if \(\zeta\Wconj\zeta'\) and the values \(\zeta\), \(\zeta'\) have corresponding values \(z\), \(z'\), then, if \(r\) is the radius of one of the boundary circles of \(S\) and \(z\) has the value \(p\) at its center, we have
\[
\frac{z-p}{r}\Wconj\frac{r}{z'-p},
\]
from which it follows that
\[
z\Wconj\frac{az'+b}{cz'+\partial},
\]
where \(a\), \(b\), \(c\), and \(\partial\) denote constants. From this we get
\begin{gather*}
\frac{dz}{d\zeta}\Wconj\frac{a\partial-bc}{(cz'+\partial)^2}\,\frac{dz'}{d\zeta'}\\
\frac{1}{\sqrt{\frac{dz}{d\zeta}}}\Wconj\frac{1}{\sqrt{a\partial-bc}}\,\frac{cz'+\partial}{\sqrt{\frac{dz'}{d\zeta'}}}\\
\frac{z}{\sqrt{\frac{dz}{d\zeta}}}\Wconj\frac{1}{\sqrt{a\partial-bc}}\,\frac{az'+b}{\sqrt{\frac{dz'}{d\zeta'}}}.
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0459}{XXVI}{443}\WHead{R}{443}{with Circular Cross-section and Parallel Axes.}}%
\Folio{R-0459}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0459}{443}}%
\noindent If, then, we set
\[
\frac{1}{\sqrt{\frac{dz}{d\zeta}}}=y,\quad\frac{z}{\sqrt{\frac{dz}{d\zeta}}}=y_1
\]
and denote the values that \(y\) and \(y_1\) take at \(\zeta'\) by \(y'\) and \(y'_1\), we get
\[
\begin{gathered}
y\Wconj\frac{cy'_1+\partial y'}{\sqrt{a\partial-bc}}\\
y_1\Wconj\frac{ay'_1+by'}{\sqrt{a\partial-bc}},
\end{gathered}
\tag*{(1)}
\]
from which
\[
\begin{gathered}
\frac{d^2y}{d\zeta^2}\Wconj\frac{c\,\frac{d^2y'_1}{d\zeta'^2}+\partial\,\frac{d^2y'}{d\zeta'^2}}{\sqrt{a\partial-bc}}\\
\frac{d^2y_1}{d\zeta^2}\Wconj\frac{a\,\frac{d^2y'_1}{d\zeta'^2}+b\,\frac{d^2y'}{d\zeta'^2}}{\sqrt{a\partial-bc}}.
\end{gathered}
\tag*{(2)}
\]
follows. Now from
\[
z=\frac{y_1}{y}
\tag*{(3)}
\]
it follows by differentiation that
\begin{gather*}
y\,\frac{dy_1}{d\zeta}-y_1\,\frac{dy}{d\zeta}=1\\
y\,\frac{d^2y_1}{d\zeta^2}-y_1\,\frac{d^2y}{d\zeta^2}=0,
\end{gather*}
or
\[
\frac{1}{y}\,\frac{d^2y}{d\zeta^2}=\frac{1}{y_1}\,\frac{d^2y_1}{d\zeta^2},
\tag*{(4)}
\]
and likewise
\[
\frac{1}{y'}\,\frac{d^2y'}{d\zeta'^2}=\frac{1}{y'_1}\,\frac{d^2y'_1}{d\zeta'^2}.
\tag*{(5)}
\]

From this and from (1), (2) it follows further that
\[
\frac{1}{y}\,\frac{d^{2}y}{d\zeta^2}=\frac{1}{y_1}\,\frac{d^2y_1}{d\zeta^2}\Wconj\frac{1}{y'}\,\frac{d^2y'}{d\zeta'^2}=\frac{1}{y'_1}\,\frac{d^2y'_1}{d\zeta'^2}\Sic{108}.
\tag*{(6)}
\]
So let us set
\[
\frac{d^2y}{d\zeta^2}=sy.
\tag*{(7)}
\]
Then \(s\) is a function of \(\zeta\) that takes complex conjugate values for complex conjugate values of \(\zeta\), and so does not change if, in the surface \(T\) and its symmetric continuation,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0460}{XXVI}{444}\WHead{L}{444}{XXVI. Equilibrium of Electricity on Cylinders etc.}}%
\Folio{R-0460}{Works\enspace / \enspace XXVI}{rie-rest}{\PrintNumber{R-0460}{444}}%
one returns to the starting point along an arbitrary path. Thus \(s\) is an algebraic function of \(\zeta\) branched like \(T\); \(y\) and \(y_1\) are particular solutions of the linear differential equation (7), and \(z\) is their ratio. Conversely, if we choose the algebraic function \(s\) in \(T\) arbitrarily, but so that it takes complex conjugate values at conjugate points and hence is real for real values of \(\zeta\), and if we take any two particular solutions of (7), then the function \(z=\frac{y_1}{y}\) gives a conformal image of the surface \(T\) bounded by circles. The constants left undetermined here must be fixed by requiring that this image be free of singular points in its interior and hence be single-sheeted in the \(z\)-plane, and that the boundary circles have given positions.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0461,level=1]{XXVII. Surfaces of least area}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0461}{XXVII}{445}\WHead{N}{}{}}%
\Folio{R-0461}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0461}{445}}%
\begin{center}
{\large XXVII.}

\medskip
{\large Examples of surfaces of least area with a given boundary.\WMark{*)}\PrintNote{R-0461-1}{445}{\WMark{*)}\, For the first of these examples, the result is stated briefly but completely on a single sheet among the papers \textls{Riemann} left. For the second there is only a remark, which says no more than that a solution is possible. The editor is therefore responsible for working it out. Some special cases of the second problem have been treated by H. A. \textls{Schwarz}. (Bestimmung einer speciellen Minimalfläche. Berlin 1871.)}}

\medskip
I.
\end{center}

We are to find the surface of least area bounded by three straight lines that intersect at two points, so that the surface has two vertices on its boundary and a sector extending to infinity.

Let the angles that the three straight lines make with one another be \(\alpha\pi\), \(\beta\pi\), and \(\gamma\pi\). On the sphere the image of the surface sought is a spherical triangle whose angles are \(\alpha\pi\), \(\beta\pi\), and \(\gamma\pi\), so that \(\alpha + \beta + \gamma > 1\).

Let \(a\), \(b\), and \(c\) denote the points in the plane of the complex variable \(t\) that correspond to the two vertices and the sector extending to infinity. (On the surface of least area, Art. 13, p. 314.) We then have
\[
u = \int\frac{\text{const.}\,dt}{(t-c)\sqrt{(t-a)\,(t-b)}},
\]
or
\[
u = \text{const.}\,\log\frac{\sqrt{\dfrac{t-a}{c-a}} - \sqrt{\dfrac{t-b}{c-b}}}{\sqrt{\dfrac{t-a}{c-a}} + \sqrt{\dfrac{t-b}{c-b}}}\,.
\]
If, as we are free to do, we take \(a=0\), \(b=\infty\), \(c=1\), we get
\[
du = \text{const.}\,\frac{dt}{(1-t)\sqrt{t}}\,;\quad u = \text{const.}\,\log\frac{1-\sqrt{t}}{1+\sqrt{t}},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0462}{XXVII}{446}\WHead{L}{446}{XXVII. Examples of Surfaces of Least Area}}%
\Folio{R-0462}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0462}{446}}%
\noindent and the latter constant has the value \(\sqrt{\frac{\gamma C}{2\pi}}\) if \(C\) denotes the shortest distance between the two lines that do not intersect.

If now, following Art. 14 of the paper mentioned (p. 316), we set
\[
k_1 = \sqrt{\frac{du}{d\eta}}\,, \qquad k_2 = \eta\sqrt{\frac{du}{d\eta}}\,,
\]
then these functions are finite and single-valued at all points of the \(t\)-plane except \(0\), \(\infty\), \(1\); and if we examine the behavior of these functions in the neighborhood of the singular points by the method given there (p. 317), we see that \(k_1\), \(k_2\) are two branches of the function
\[
P\left\{\begin{matrix}
\frac{1}{4} - \frac{\alpha}{2} & \frac{1}{4} - \frac{\beta}{2} & -\frac{\gamma}{2}\\[4pt]
\frac{1}{4} + \frac{\alpha}{2} & \frac{1}{4} + \frac{\beta}{2} & +\frac{\gamma}{2}
\end{matrix}\quad t\right\},
\]
and for \(\eta\) we must take the quotient of two branches of this function.

\begin{center}
II.
\end{center}

Let the surface of least area sought be bounded by two rectilinear polygons lying in parallel planes, each with no reentrant corners and with a single circuit. In this case the surface will be doubly connected and can be made simply connected only by a cross-cut.

The image of the minimal surface on the sphere will be bounded by two systems of arcs of great circles whose planes are perpendicular to those of the boundary polygons and which therefore meet at two diametrically opposite points of the sphere. Each of these two points corresponds to all the vertices of the two boundary polygons. Along each side of a polygon there is one point at which the normal reverses its direction of motion, corresponding to the endpoint of the arc in question. The image of the minimal surface will therefore cover the sphere completely and just once.

If we project the sphere onto its tangent plane at one of the points where the boundary arcs meet, we get, as the image of the minimal surface, a piece of surface \(H\) that fills the plane of the complex variable \(\eta\) completely and is bounded on one side by a system of straight segments running out like a star from the origin to certain points \(C_1\), \(C_2\), \(\Wdots{3}\), \(C_n\), and on the other by a second system of straight segments that run from certain other points \(C'_1\), \(C'_2\), \(\Wdots{2}\), \(C'_m\) to the infinitely\Sic{109} distant%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0463}{XXVII}{447}\WHead{R}{447}{for a Given Boundary.}}%
\Folio{R-0463}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0463}{447}}%
point, and whose extensions therefore meet at the point 0 (where \(n\) and \(m\) denote the numbers of vertices of the two given polygons).

This doubly connected surface is now to be mapped, in the plane of a complex variable \(t\), onto a surface \(T_1\) that covers the upper half-plane \textls{twice}, so that real values of \(t\) correspond to the two boundaries. For this surface to be doubly connected, it must contain two branch points. If we add to the surface \(T_1\) its mirror image in the real axis, we get a surface \(T\) that covers the whole \(t\)-plane twice and whose four branch points correspond to complex conjugate values of \(t\). By introducing a new variable \(t'\) in place of \(t\), related to \(t\) by an equation quadratic in the two variables, we can arrange that the branch points correspond to the values \(t' = \pm i\), \(\pm\frac{i}{k}\), where \(k\) is real and \(<1\), and that, in addition, a real value of \(t\) chosen arbitrarily corresponds to a given real value of \(t'\) on one of the two sheets.

Thus we have to determine \(t\) as a function of the complex variable \(\eta\) so that at each point of the surface \(H\) it has a definite value varying continuously with position, is real on the two boundaries of \(H\), and becomes infinite of the first order at one point on each of the two boundary lines. If we extend this function continuously across the boundary by assigning complex conjugate values to it at points symmetrically placed on the two sides of each boundary segment, then, as one easily sees, the function \(\frac{d\log\eta}{dt}\) itself takes complex conjugate values for complex conjugate values of \(t\). It is therefore single-valued and, apart from isolated points, continuous throughout the surface \(T\), and so must be a rational function of \(t\) and
\[
\varDelta(t) = \sqrt{(1+t^2)\,(1+k^2t^2)}.
\]

Let us denote the real values of \(t\) that correspond to the points \(C_1, C_2, \Wdots{3}, C_n, C'_1, C'_2, \Wdots{3}, C'_m\) by \(c_1\), \(c_2\), \(\Wdots{2}\), \(c_n\), \(c'_1\), \(c'_2\), \(\Wdots{2}\), \(c'_m\), and denote by \(b_1\), \(b_2\), \(\Wdots{2}\), \(b_n\), \(b'_1\), \(b'_2\), \(\Wdots{2}\), \(b'_m\) the likewise real values that correspond to the vertices of the surface \(H\) coinciding with the origin and the point at infinity, respectively. Then \(\frac{d\log\eta}{dt}\) must become infinitely small of the first order for
\[
t = c_1,\ c_2,\ \Wdots{2},\ c_n,\ c'_1,\ c'_2,\ \Wdots{2},\ c'_m,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0464}{XXVII}{448}\WHead{L}{448}{XXVII. Examples of Surfaces of Least Area}}%
\Folio{R-0464}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0464}{448}}%
\noindent and infinitely large of the first order for
\[
t = b_1,\ b_2,\ \Wdots{2},\ b_n,\ b'_1,\ b'_2,\ \Wdots{2},\ b'_m
\]
and at the branch points
\[
t = \pm i,\quad \pm\frac{i}{k}\,.
\]

We can therefore set
\[
\frac{d\log\eta}{dt} = \frac{\varphi(t,\ \varDelta(t))}{\sqrt{(1+t^2)\,(1+k^2t^2)}}\,,
\]
where \(\varphi\) denotes a rational function of \(t\) and \(\varDelta(t)\) that becomes infinitely small at the points \(c\), \(c'\) and infinitely large at the points \(b\), \(b'\), and is thus determined up to a constant real factor. For such a function \(\varphi\) to exist, however, there must be an equation of condition among the points \(c\), \(c'\), \(b\), \(b'\) which determines one of these points from the others. (Theory of \textls{Abel}ian functions, Art. 8, p. 114.) Furthermore, as noted above, one of the points \(c\), \(c'\), \(b\), \(b'\) can be chosen arbitrarily. The additive constant in \(\log\eta\) is determined if the value of \(\eta\) belonging to one of the points \(c\), \(\eta_0\), is given. We then get
\[
\log\eta - \log\eta_0 = \int_c^{t}\frac{\varphi(t,\ \varDelta(t))\,dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}}\,.
\]

After \(\eta_0\) and \(c\) have been fixed, this expression still contains \(2n + 2m\) undetermined constants, namely \(2n + 2m - 2\) of the values \(c\), \(c'\), \(b\), \(b'\), the modulus \(k\), and a real constant factor in \(\varphi\).

There are first two conditions on these constants, which say that the real part of the integral
\[
\int\frac{\varphi(t,\ \varDelta(t))\,dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}}
\]
over a closed line enclosing both branch points \(i\), \(\frac{i}{k}\) is to vanish, and that the imaginary part of this same integral is to have the value \(2\pi i\). For the \(2n + 2m - 2\) remaining constants there are just as many conditions, given by requiring that the given points \(C\), \(C'\) in the \(\eta\)-plane correspond to the points \(c\), \(c'\).

Let us now imagine the \(x\)-axis perpendicular to the planes of the two boundary polygons, and examine the image of the minimal surface in the plane of the complex variable \(X\), after making the surface%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0465}{XXVII}{449}\WHead{R}{449}{for a Given Boundary.}\WSig{\textsc{Riemann}'s Collected Mathematical Works.}{29}}%
\Folio{R-0465}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0465}{449}}%
simply connected by a cut running from one boundary to the other. The real part of \(X\) is then constant on both boundaries and on each section of the surface parallel to them. As we go around such a section the imaginary part keeps increasing, and by a constant quantity in all. It follows that the image of our surface in the \(X\)-plane is bounded by a parallelogram that covers the plane in a single sheet, and of which two sides, corresponding to the boundary of the surface, are parallel to the imaginary axis. The other two sides, which correspond to the banks of the cross-cut, may indeed be curved, but they coincide after a translation parallel to the imaginary axis.

It must be possible to map this parallelogram onto the upper half \(T_1\) of the surface \(T\) so that its two sides parallel to the imaginary axis correspond to the two edges of \(T_1\), and its other two sides to the two banks of a cross-cut of \(T_1\). Such a mapping is therefore given by the function
\[
X = iC\int\frac{dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}} + C',
\]
in which the constant \(C\) is real and \(C'\) can be chosen arbitrarily if we are free to choose the position of the origin on the \(x\)-axis. If \(h\) is the perpendicular distance between the two parallel boundary planes, we find
\[
h = 4C\int\limits_0^i\frac{i\,dt}{\sqrt{(1+t^2)\,(1+k^2t^2)}},
\]
which determines the constant \(C\).

Thus, apart from determining the constants, the problem is solved, for from the formulas on p. 310 we have
\[
\begin{aligned}
Y &= \tfrac{1}{2}\int dX\Bigl(\eta - \tfrac{1}{\eta}\Bigr)\\
Z &= -\,\tfrac{i}{2}\int dX\Bigl(\eta + \tfrac{1}{\eta}\Bigr),
\end{aligned}
\]
which represent the coordinates \(x\), \(y\), \(z\) of the minimal surface as functions of two independent variables.

There are two more conditions on the constants that occur in \(\eta\): the real parts of the integrals expressing \(Y\) and \(Z\), taken over a closed curve in the \(\eta\)-plane enclosing the origin, must have the value 0.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0466}{XXVII}{450}\WHead{L}{450}{XXVII. Examples of Surfaces of Least Area}}%
\Folio{R-0466}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0466}{450}}%
If \(h\) and the directions of the bounding straight lines are taken as given, our expressions, apart from the additive constants in \(X\), \(Y\), \(Z\), depend on \(n+m-2\) undetermined constants, which can be taken from the distances of the points \(C\), \(C'\) from the origin in the \(\eta\)-plane, among which, as we have just noted, two relations must hold. But the number of constants determining the relative positions of the boundary polygons is just as large. For if we hold two sides of the polygons fixed to fix the origin of coordinates, we can still give each of the remaining \(n+m-2\) sides a translation in its plane.

\WRule[.16\linewidth]

The results take simpler forms if we assume certain symmetries in the relations between the bounding polygons. In what follows, let us consider the case in which the two polygons are regular and form the two end faces of a right pyramid with a regular polygonal base, truncated by a plane parallel to the base.

In this case all the points at which the normals reverse their direction of motion lie at the midpoints of the bounding sides, and each pair therefore lies in one plane through the axis of the pyramid.

If we take the \(y\)-axis perpendicular to one of the bounding straight lines, one point \(C\) and one point \(C'\) will lie on the real axis in the \(\eta\)-plane; let their distances from the origin along that axis be \(\eta_0\), \(\eta_0'\). The points \(C\) lie on one of two concentric circles and the points \(C'\) on the other, forming the vertices of a regular polygon on each, with a point \(C\) and a point \(C'\) always on the same radius vector.

Since one point on the boundary of the surface \(T\) can now be chosen arbitrarily, let us stipulate that the point \(C\) on the real axis corresponds to the point \(t=0\) on one of the two sheets of \(T\). It follows from the symmetry that the part of the real axis between \(C\) and \(C'\) in the \(\eta\)-plane corresponds, on the surface \(T\), to a line running along the imaginary axis from the point \(t=0\) on the first sheet to the branch point \(t=i\), and from there back to the point \(t=0\) on the second sheet. Accordingly, the function \(\varphi(t,\, \varDelta(t))\) itself takes purely imaginary values for purely imaginary values of \(t\), and the point \(C'\) corresponds to the value \(t=0\) on the second sheet.

Now the substitution \(\eta\eta' = \eta_0\eta_0'\) maps the surface \(H\) onto a surface \(H'\) congruent to \(H\), in such a way that the points \(C\) go into the points \(C'\) and vice versa (only with their order reversed).%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0467}{XXVII}{451}\WHead{R}{451}{for a Given Boundary.}\WSig{}{29*}}%
\Folio{R-0467}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0467}{451}}%
It follows that the two points \(\eta\) and \(\eta' = \frac{\eta_0\eta_0'}{\eta}\) lying in the surface \(H\) correspond to points lying one above the other on the two sheets of the surface \(T\). And since \(d\log\eta + d\log\eta' = 0\), the function \(\varphi(t,\, \varDelta(t))\) must have the same value at points on the two sheets that lie one above the other. It can therefore be expressed rationally in \(t\) and, by the remark made above, has the form \(t\psi(t^2)\), where \(\psi\) denotes a rational function.

This leads us to map the surface \(T\) onto a surface \(S\) by the substitution
\[
\frac{1+t^2}{1+k^2t^2} = s^2,
\]
so that the upper half of the surface \(T\) corresponds to a sheet covering the \(s\)-plane once, slit along the real axis between the points \(s=1\) and \(s=\frac{1}{k}\) and between the points \(s=-1\) and \(s=-\frac{1}{k}\). The edges of these two slits correspond to the boundaries of the surface \(H\). We then find for \(X\) the expression
\[
X = \frac{h}{4K}\int\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}},
\]
where
\[
K = \int\limits_0^1\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}},
\]
while \(\eta\) can be represented as an algebraic function of \(s\).

For a boundary consisting of squares, we find
\[
\eta = c\sqrt{\frac{(1-ms)\,(1-m's)}{(1+ms)\,(1+m's)}}.
\]
The vertices of the square on one boundary correspond to the points \(s=\frac{1}{m}\), \(s=\frac{1}{m'}\) on both edges of the slit. The points at which the normal reverses its direction of motion correspond to the points \(s=1\), \(s=\frac{1}{k}\), and a point \(s=\frac{1}{n}\) on both edges of the slit, to be determined from the equation \(\frac{d\log\eta}{ds}=0\); and we have
\[
1 > m > n > m' > k.\WMark{*)}
\]
\PrintNote{R-0467-1}{451}{\WMark{*)}\, The preceding argument can be extended to many cases in which the two polygons are not regular. For instance, the expression above for \(\eta\) remains valid when the boundary consists of two rectangles whose centers lie on a line perpendicular to their planes, provided that the modulus of \(\eta\eta'\) has the same value at the points at which the normal reverses its direction of motion. This is the case, for example, when the two rectangles are congruent.}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0468}{XXVII}{452}\WHead{L}{452}{XXVII. Examples of Surfaces of Least Area}}%
\Folio{R-0468}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0468}{452}}%
For a boundary consisting of equilateral triangles, we get
\[ \eta = c\left(\frac{1-ms}{1+ms}\right)^{\frac{2}{3}}\;\left(\frac{1-ks}{1+ks}\right)^{\frac{1}{3}}. \]

To see whether the constants can be determined in this latter case, first set \(s = \pm 1\). This gives
\[ \eta_0 = c\left(\frac{1-m}{1+m}\right)^{\frac{2}{3}}\;\left(\frac{1-k}{1+k}\right)^{\frac{1}{3}};\quad \eta_0' = c\left(\frac{1+m}{1-m}\right)^{\frac{2}{3}}\;\left(\frac{1+k}{1-k}\right)^{\frac{1}{3}}, \]
hence
\[ c = \sqrt{\eta_0\eta_0'},\quad \sqrt{\frac{\eta_0}{\eta_0'}} = \left(\frac{1-m}{1+m}\right)^{\frac{2}{3}}\;\left(\frac{1-k}{1+k}\right)^{\frac{1}{3}}, \]
and in the special case in which the two triangles are congruent,
\[ \eta_0\eta_0' = 1,\quad c = 1. \]

The vertices of the triangle on one boundary correspond to the points \(s = \frac{1}{m}\) on both edges of the slit and to the point \(\frac{1}{k}\), so \(k < m < 1\) must hold. The first point at which the normal reverses its direction of motion occurs at \(s = 1\); the other two correspond to a point \(s = \frac{1}{n}\) on both edges of the slit, so that
\[ k < n < m \]
must hold. For \(n\) the equation \(\frac{d\log\eta}{ds} = 0\) gives, first,
\[ n^2 = \frac{km(m+2k)}{2m+k}, \]
which for every system of values of \(k\), \(m\) satisfying the condition
\[ 0 < k < m < 1 \]
gives a value of \(n\) between \(k\) and \(m\).

But we get a second equation relating \(m\), \(n\), and \(k\), which states that at \(s = \frac{1}{n}\) we must have \(\eta^3 = \eta_0^3\). This equation is
\[ \left(\frac{1-m}{1+m}\right)^2\;\frac{1-k}{1+k} = \left(\frac{n-m}{n+m}\right)^2\;\frac{n-k}{n+k}, \]
and if we eliminate \(n\) from these two equations, we get the following relation between \(k\) and \(m\):
\[ k\left(\frac{1+m^2+2mk}{k(1+m^2)+2m}\right)^2 = m\left(\frac{2k+m}{k+2m}\right)^3, \]
from which \(k\) is to be determined in terms of \(m\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0469}{XXVII}{453}\WHead{R}{453}{for a Given Boundary.}}%
\Folio{R-0469}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0469}{453}}%
For \(k = 0\) the left side of this equation is zero and the right side is \(\frac{m}{8}\); for \(k = m\) the difference between the left and right sides is
\[ \frac{(1-m^2)^3}{m(3+m^2)^2}, \]
and so is positive for \(m < 1\). Thus for every value of \(m\) less than 1 there is an odd number of values of \(k < m\). Furthermore, since it is easy to see that the function
\[ \log k\,\frac{(1+m^2+2mk)^2(k+2m)^3}{(k(1+m^2)+2m)^2(2k+m)^3} \]
has only one maximum between \(k = 0\) and \(k = m\), it follows that for each \(m < 1\) one and only one value of \(k\) can be found that satisfies our conditions, and hence only one corresponding value of \(n\). At the two limits \(m = 0\) and \(m = 1\), we get \(k = n = m\).

Thus, by choosing the additive constants, we find the following expressions for the functions \(X\), \(Y\), and \(Z\):
\[ X = \frac{h}{4K}\int\limits_{1}^{s}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}, \]

\[ Y = \frac{h}{8K}\int\limits_{1}^{s}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta-\frac{1}{\eta}\right), \]

\[ Z = -\frac{ih}{8K}\int\limits_{1}^{s}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta+\frac{1}{\eta}\right). \]

We determine the two remaining constants \(m\) and \(\sqrt{\eta_0\eta_0'}\) from the given lengths of the sides of the triangle. Denoting these lengths by \(a\) and \(b\), we find:
\[ a = \frac{ih}{2K}\int\limits_{1}^{\frac{1}{m}}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta+\frac{1}{\eta}\right), \]

\[ b = \frac{ih}{2K}\int\limits_{1}^{\frac{1}{m}}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\frac{\eta}{\eta_0\eta_0'}+\frac{\eta_0\eta_0'}{\eta}\right). \]

In the special case \(a = b\) we have \(\eta_0\eta_0' = 1\), and just one transcendental equation remains for determining the constant \(m\):
\[ \frac{a}{h} = \frac{i}{2K}\int\limits_{1}^{\frac{1}{m}}\frac{ds}{\sqrt{(1-s^2)\,(1-k^2s^2)}}\left(\eta+\frac{1}{\eta}\right). \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0470}{XXVII}{454}\WHead{L}{454}{XXVII. Examples of Surfaces of Least Area etc.}}%
\Folio{R-0470}{Works\enspace / \enspace XXVII}{rie-rest}{\PrintNumber{R-0470}{454}}%
\noindent If we let \(m\) run from 0 to 1 in the expression on the right, it stays positive but becomes infinitely large at both limits. It must therefore have a minimum at some intermediate value of \(m\). It follows that there is a lower bound for the ratio \(\frac{a}{h}\) below which the problem no longer has a solution, while for every value of \(\frac{a}{h}\) above this bound there are two values of \(m\), and so two solutions of the problem. Presumably only the smaller of the two values of \(m\) corresponds to an actual minimum of the area.
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0471,level=1]{XXVIII. Limiting cases of elliptic modular functions}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0471}{XXVIII}{455}\WHead{N}{}{}}%
\Folio{R-0471}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0471}{455}}%
\begin{center}
{\Large XXVIII.\par}
\medskip
{\Large Fragments on the limiting cases of the elliptic modular functions.\par}
\medskip
{\large I.\par}
\medskip
\textbf{Supplement to § 40.}\par
\Wadd{Jacobi, Fundamenta nova theoriae functionum ellipticarum.}\par
\end{center}

The formulas set out in this section seem well worth considering when the modulus of \(q\) is equal to unity, since they give functions of one variable that are discontinuous at every value of the argument.

Most of the proposed series do not converge when the modulus of \(q\) is equal to unity, but we can derive convergent series from them by integrating; so let us first give the integrals of formulas 1--7:
\[
\begin{aligned}[t]
\int\limits_{0}(\log k-\log 4\sqrt{q})\frac{dq}{q}&=-4\log(1+q)+\frac{4}{4}\log(1+q^{2})\\
&\qquad-\frac{4}{9}\log(1+q^{3})+\frac{4}{16}\log(1+q^{4})-\cdots
\end{aligned}
\tag*{(48)}
\]

\[
\int\limits_{0}-\log k'\frac{dq}{q}=4\log\frac{1+q}{1-q}+\frac{4}{9}\log\frac{1+q^{3}}{1-q^{3}}+\frac{4}{25}\log\frac{1+q^{5}}{1-q^{5}}+\cdots
\tag*{(49)}
\]

\[
\int\limits_{0}\log\frac{2K}{\pi}\frac{dq}{q}=4\log(1+q)+\frac{4}{9}\log(1+q^{3})+\frac{4}{25}\log(1+q^{5})+\cdots
\tag*{(50)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2K}{\pi}-1\right)\frac{dq}{q}&=-4\log(1-q)+\frac{4}{3}\log(1-q^{3})-\frac{4}{5}\log(1-q^{5})+\cdots\\
&=+2i\log\frac{1-qi}{1+qi}+\frac{2i}{2}\log\frac{1-q^{2}i}{1+q^{2}i}+\frac{2i}{3}\log\frac{1-q^{3}i}{1+q^{3}i}+\cdots
\end{aligned}
\tag*{(51)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}\frac{2kK}{\pi}\frac{dq}{q}&=4\log\frac{1+\sqrt{q}}{1-\sqrt{q}}-\frac{4}{3}\log\frac{1+\sqrt{q^{3}}}{1-\sqrt{q^{3}}}+\frac{4}{5}\log\frac{1+\sqrt{q^{5}}}{1-\sqrt{q^{5}}}+\cdots\\
&=4i\log\frac{1-\sqrt{q}i}{1+\sqrt{q}i}+\frac{4i}{3}\log\frac{1-\sqrt{q^{3}}i}{1+\sqrt{q^{3}}i}+\frac{4i}{5}\log\frac{1-\sqrt{q^{5}}i}{1+\sqrt{q^{5}}i}+\cdots
\end{aligned}
\tag*{(52)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2k'K}{\pi}-1\right)\frac{dq}{q}&=-4\log(1+q)+\frac{4}{3}\log(1+q^{3})-\frac{4}{5}\log(1+q^{5})+\cdots\\
&=-2i\log\frac{1-qi}{1+qi}+\frac{2i}{2}\log\frac{1-q^{2}i}{1+q^{2}i}-\frac{2i}{3}\log\frac{1-q^{3}i}{1+q^{3}i}+\cdots
\end{aligned}
\tag*{(53)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0472}{XXVIII}{456}\WHead{L}{456}{XXVIII. Fragments on the Limiting Cases}}%
\Folio{R-0472}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0472}{456}}%
\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2\sqrt{k'}K}{\pi}-1\right)\frac{dq}{q}&=-\frac{4}{2}\log(1+q^{2})+\frac{4}{6}\log(1+q^{6})\\
&\qquad-\frac{4}{10}\log(1+q^{10})+\frac{4}{14}\log(1+q^{14})-\cdots\\
&=-\frac{2i}{2}\log\frac{1-q^{2}i}{1+q^{2}i}+\frac{2i}{4}\log\frac{1-q^{4}i}{1+q^{4}i}\\
&\qquad-\frac{2i}{6}\log\frac{1-q^{6}i}{1+q^{6}i}+\frac{2i}{8}\log\frac{1-q^{8}i}{1+q^{8}i}-\cdots,
\end{aligned}
\tag*{(54)}
\]
where it is clear that the logarithms must be taken so that they vanish when \(q=0\).

The same functions, expanded in powers of \(q\), are represented as follows in the notation of the celebrated Jacobi:
\[
\begin{aligned}[t]
\int\limits_{0}(\log k-\log 4\sqrt{q})\frac{dq}{q}&=-4\sum\frac{\varphi(p)}{p^{2}}\Bigl(q^{p}-\frac{3}{4}q^{2p}-\frac{3}{16}q^{4p}\\
&\qquad\qquad-\frac{3}{64}q^{8p}-\frac{3}{256}q^{16p}-\cdots\Bigr)
\end{aligned}
\tag*{(55)}
\]

\[
\int\limits_{0}-\log k'\frac{dq}{q}=8\sum\frac{\varphi(p)}{p^{2}}q^{p}
\tag*{(56)}
\]

\[
\int\limits_{0}\log\frac{2K}{\pi}\frac{dq}{q}=4\sum\frac{\varphi(p)}{p^{2}}\left(q^{p}-\frac{1}{2}q^{2p}-\frac{1}{4}q^{4p}-\frac{1}{8}q^{8p}-\frac{1}{16}q^{16p}-\cdots\right)
\tag*{(57)}
\]

\[
\int\limits_{0}\left(\frac{2K}{\pi}-1\right)\frac{dq}{q}=4\sum\frac{\psi(n)q^{2^{l}(4m-1)^{2}n}}{2^{l}(4m-1)^{2}n}
\tag*{(58)}
\]

\[
\int\limits_{0}\frac{2kK}{\pi}\frac{dq}{q}=8\sum\frac{\psi(n)q^{\frac{(4m-1)^{2}n}{2}}}{(4m-1)^{2}n}
\tag*{(59)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2k'K}{\pi}-1\right)\frac{dq}{q}&=-4\sum\frac{\psi(n)q^{(4m-1)^{2}n}}{(4m-1)^{2}n}\\
&\qquad+4\sum\frac{\psi(n)q^{2^{l+1}(4m-1)^{2}n}}{2^{l+1}(4m-1)^{2}n}
\end{aligned}
\tag*{(60)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}\left(\frac{2\sqrt{k'}K}{\pi}-1\right)\frac{dq}{q}&=-4\sum\frac{\psi(n)q^{2(4m-1)^{2}n}}{2(4m-1)^{2}n}\\
&\qquad+4\sum\frac{\psi(n)q^{2^{l+2}(4m-1)^{2}n}}{2^{l+2}(4m-1)^{2}n}.
\end{aligned}
\tag*{(61)}
\]

Before examining the proposed functions more closely, we give the following general theorem as a lemma.

If the series
\[
a_{0}+a_{1}+a_{2}+\cdots
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0473}{XXVIII}{457}\WHead{R}{457}{of Elliptic Modular Functions.}}%
\Folio{R-0473}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0473}{457}}%
\noindent has a convergent sum when summed in the order in which we have written it, then the function of \(r\) represented by the series
\[
a_{0}+a_{1}r+a_{2}r^{2}+\cdots
\]
converges to the same value as \(r\) tends to the limit 1.

From this it is easy to deduce the following.

If the function \(f(q)\) of the complex quantity \(q\) is represented for moduli of \(q\) less than unity by the series
\[
a_{0}+a_{1}q+a_{2}q^{2}+\cdots,
\]
then at a value \(q_{0}\) whose modulus is unity this series, if it has a sum, expresses the value that the function \(f(q)\) approaches as \(q\) converges to \(q_{0}\) in such a way that only the modulus changes, i.\ e.\ in the familiar geometric representation, as the point representing the quantity \(q\) approaches along a line normal to the boundary of the region on which the function is given.

This is why we consider here only these values of the proposed functions, even though expansions 48--54 apply more widely.

For brevity, let \((x)\) be the quantity of least absolute value among those differing from \(x\) by an integer, or, if \(x\) is the sum of an integer and the fraction \(\frac{1}{2}\), let it be \(=0\); also, let \(E(x)\) be the largest integer not greater than \(x\). Then from 48, by giving \(q\) the value \(q_{0}=e^{xi}\), we get
\[
\begin{aligned}[t]
&\int\limits_{0}^{e^{xi}}(\log k-\log 4\sqrt{q})\frac{dq}{q}\\
&\qquad=-2\log 4\cos\frac{x^{2}}{2}\OldSquare{}+\frac{2}{4}\log 4\cos\frac{2x^{2}}{2}-\frac{2}{9}\log 4\cos\frac{3x^{2}}{2}\\
&\qquad\qquad\qquad+\frac{2}{16}\log 4\cos\frac{4x^{2}}{2}-\cdots\\
&\qquad\quad-4\pi i\left(\frac{x}{2\pi}\right)+\frac{4\pi i}{4}\left(\frac{2x}{2\pi}\right)-\frac{4\pi i}{9}\left(\frac{3x}{2\pi}\right)+\frac{4\pi i}{16}\left(\frac{4x}{2\pi}\right)-\cdots\\
&\qquad=2\sum\frac{(-1)^{n}\log 4\cos\frac{nx^{2}}{2}}{nn}\left[+4\pi i\sum\frac{(-1)^{n}}{nn}\left(\frac{nx}{2\pi}\right)\right].
\end{aligned}
\tag*{(62)}
\]

The imaginary part of this series converges whatever the value of \(x\). The real part does not converge if \(\frac{x}{2\pi}\) is an irrational number; otherwise, if we denote relatively prime integers by \(m\), \(n\) and put \(\frac{x}{2\pi}=\frac{m}{n}\), it can be expressed as follows:%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0474}{XXVIII}{458}\WHead{L}{458}{XXVIII. Fragments on the Limiting Cases}}%
\Folio{R-0474}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0474}{458}}%
1\textsuperscript{0} if \(n\) is odd, it is equal to
\[
\frac{\pi^{2}}{n^{2}}\sum_{1,n-1}^{s}\frac{(-1)^{s}\cos\frac{\pi s}{n}}{\sin\frac{\pi s^{2}}{n}\OldSquare{}}\log 4\cos\frac{sm\pi^{2}}{n}-\frac{\pi^{2}}{6n^{2}}\log 4;
\]

2\textsuperscript{0} if \(n\) is even, with \(p\) denoting an odd integer,
\[
\begin{gathered}
=\frac{\pi^{2}}{n^{2}}\sum_{1,\frac{n}{2}-1}^{s}\frac{2(-1)^{s}\log 4\cos\frac{sm\pi^{2}}{n}}{\sin\pi\frac{s^{2}}{n}}+\frac{\pi^{2}}{3n^{2}}\log 4\\[1ex]
+\frac{2\pi^{2}}{n^{2}}(-1)^{\frac{n}{2}}\left(\log\frac{q_{0}-q}{q_{0}+q}+\log n+\frac{8}{\pi^{2}}\sum\frac{\log p}{p^{2}}\right).
\end{gathered}
\]
This formula is plainly to be understood as follows: if we subtract the function
\[
\frac{2\pi^{2}}{n^{2}}(-1)^{\frac{n}{2}}\log\frac{q_{0}-q}{q_{0}+q},
\]
from the proposed function, the result converges to a finite limit as \(q\) converges to the limit \(q_{0}\) in the manner specified above, and the formula gives the value of that limit.

In the same way we get
\[
\begin{aligned}[t]
\int\limits_{0}^{e^{xi}}-\log k'\frac{dq}{q}&=-2\log\operatorname{tg}\frac{x^{2}}{2}-\frac{2}{9}\log\operatorname{tg}\frac{3x^{2}}{2}\Sic{110}-\frac{2}{25}\log\operatorname{tg}\frac{5x^{2}}{2}-\cdots\\
&\quad+4\pi i\left(\left(\frac{x}{2\pi}\right)-\left(\frac{x}{2\pi}+\frac{1}{2}\right)\right)+\frac{4\pi i}{9}\left(\left(\frac{3x}{2\pi}\right)-\left(\frac{3x}{2\pi}+\frac{1}{2}\right)\right)\\
&\qquad\qquad+\frac{4\pi i}{25}\left(\left(\frac{5x}{2\pi}\right)-\left(\frac{5x}{2\pi}+\frac{1}{2}\right)\right)+\cdots\\
&\quad=-\sum_{-\infty,\infty}\frac{\log\operatorname{tg}\frac{px^{2}}{2}}{p^{2}}+\quad\left[4\pi i\sum_{1,\infty}\frac{1}{p^{2}}\left(\left(\frac{px}{2\pi}\right)-\left(\frac{px}{2\pi}+\frac{1}{2}\right)\right)\right]
\end{aligned}
\tag*{(63)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}^{e^{xi}}\log\frac{2K}{\pi}\frac{dq}{q}&=2\log 4\cos\frac{x^{2}}{2}+\frac{2}{9}\log 4\cos\frac{3x^{2}}{2}+\cdots\\
&\quad+4\pi i\left(\frac{x}{2\pi}\right)+\frac{4\pi i}{9}\left(\frac{3x}{2\pi}\right)+\frac{4\pi i}{25}\left(\frac{5x}{2\pi}\right)+\cdots\\
&\quad=\sum_{-\infty,\infty}\frac{\log 4\cos\frac{px^{2}}{2}}{p^{2}}\left[+4\pi i\sum_{1,\infty}\frac{1}{p^{2}}\left(\frac{px}{2\pi}\right)\right]
\end{aligned}
\tag*{(64)}
\]

\[
\begin{aligned}[t]
\int\limits_{0}^{e^{xi}}\left(\frac{2K}{\pi}-1\right)\frac{dq}{q}&=-2\log 4\sin\frac{x^{2}}{2}+\frac{2}{3}\log 4\sin\frac{3x^{2}}{2}\\
&\qquad\qquad-\frac{2}{5}\log 4\sin\frac{5x^{2}}{2}+\cdots
\end{aligned}
\tag*{(65)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0475}{XXVIII}{459}\WHead{R}{459}{of Elliptic Modular Functions.}}%
\Folio{R-0475}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0475}{459}}%
\begin{align*}
&\quad-4\pi i\Big(\frac{x}{2\pi}+\frac{1}{2}\Big)+\frac{4\pi i}{3}\Big(\frac{3x}{2\pi}+\frac{1}{2}\Big)-\cdots\\
&=i\log\mathrm{tg}\Big(\frac{2x+\pi}{4}\Big)^2+\frac{i}{2}\log\mathrm{tg}\Big(\frac{4x+\pi}{4}\Big)^2+\frac{i}{3}\log\mathrm{tg}\Big(\frac{6x+\pi}{4}\Big)^2+\cdots\\
&+2\pi\Big(\Big(\frac{x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{2\pi}+\frac{3}{4}\Big)\Big)+\frac{2\pi}{2}\Big(\Big(\frac{2x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{2x}{2\pi}+\frac{3}{4}\Big)\Big)\\
&\qquad\qquad\qquad\qquad+\frac{2\pi}{3}\Big(\Big(\frac{3x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{3x}{2\pi}+\frac{3}{4}\Big)\Big)+\cdots
\end{align*}

\begin{align*}
\int\limits_0^{e^{xi}}\frac{2kK}{\pi}\frac{dq}{q}&=-2\log\mathrm{tg}\frac{x^2}{4}\OldSquare{}+\frac{2}{3}\log\mathrm{tg}\frac{3x^2}{4}-\frac{2}{5}\log\mathrm{tg}\frac{5x^2}{4}+\cdots\tag*{(66)}\\
&\qquad+4\pi i\Big(\Big(\frac{x}{4\pi}\Big)-\Big(\frac{x}{4\pi}+\frac{1}{2}\Big)\Big)-\frac{4\pi i}{3}\Big(\Big(\frac{3x}{4\pi}\Big)-\Big(\frac{3x}{4\pi}+\frac{1}{2}\Big)\Big)+\cdots\\
&=2i\log\mathrm{tg}\Big(\frac{x+\pi}{4}\Big)^2+\frac{2i}{3}\log\mathrm{tg}\Big(\frac{3x+\pi}{4}\Big)^2\\
&\qquad\qquad\qquad+\frac{2i}{5}\log\mathrm{tg}\Big(\frac{5x+\pi}{4}\Big)^2+\cdots\\
&\quad+4\pi\Big(\Big(\frac{x}{4\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{4\pi}+\frac{3}{4}\Big)\Big)+\frac{4\pi}{3}\Big(\Big(\frac{3x}{4\pi}+\frac{1}{4}\Big)-\Big(\frac{3x}{4\pi}+\frac{3}{4}\Big)\Big)+\cdots
\end{align*}

\begin{align*}
\int\limits_0^{e^{xi}}\Big(\frac{2k'K}{\pi}-1\Big)\frac{dq}{q}&=-2\log 4\cos\frac{x^2}{2}+\frac{2}{3}\log 4\cos\frac{3x^2}{2}\tag*{(67)}\\
&\qquad\qquad\qquad-\frac{2}{5}\log 4\cos\frac{5x^2}{2}+\cdots\\
&\qquad-4\pi i\Big(\frac{x}{2\pi}\Big)+\frac{4\pi i}{3}\Big(\frac{3x}{2\pi}\Big)-\frac{4\pi i}{5}\Big(\frac{5x}{2\pi}\Big)+\cdots\\
&=-i\log\mathrm{tg}\Big(\frac{2x+\pi}{4}\Big)^2+\frac{i}{2}\log\mathrm{tg}\Big(\frac{4x+\pi}{4}\Big)^2\\
&\qquad\qquad\qquad\qquad-\frac{i}{3}\log\mathrm{tg}\Big(\frac{6x+\pi}{4}\Big)^2+\cdots\\
&\qquad-2\pi\Big(\Big(\frac{x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{2\pi}+\frac{3}{4}\Big)\Big)\\
&\qquad\qquad\qquad+\frac{2\pi}{2}\Big(\Big(\frac{2x}{2\pi}+\frac{1}{4}\Big)-\Big(\frac{2x}{2\pi}+\frac{3}{4}\Big)\Big)-\cdots
\end{align*}

\begin{align*}
\int\limits_0^{e^{xi}}\Big(\frac{2\sqrt{k'}\,K}{\pi}-1\Big)\frac{dq}{q}&=-\log 4\cos x^2+\frac{1}{3}\log 4\cos 3x^2\tag*{(68)}\\
&\qquad\qquad\qquad-\frac{1}{5}\log 4\cos 5x^2+\cdots\\
&\qquad-2\pi i\Big(\frac{x}{\pi}\Big)+\frac{2\pi i}{3}\Big(\frac{3x}{\pi}\Big)-\frac{2\pi i}{5}\Big(\frac{5x}{\pi}\Big)+\cdots\\
&=-\frac{i}{2}\log\mathrm{tg}\Big(x+\frac{\pi}{4}\Big)^2+\frac{i}{4}\log\mathrm{tg}\Big(2x+\frac{\pi}{4}\Big)^2\\
&\qquad\qquad\qquad\qquad-\frac{i}{6}\log\mathrm{tg}\Big(3x+\frac{\pi}{4}\Big)^2+\cdots
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0476}{XXVIII}{460}\WHead{L}{460}{XXVIII. Fragments on the Limiting Cases}}%
\Folio{R-0476}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0476}{460}}%
\begin{align*}
&-\pi\Big(\Big(\frac{x}{\pi}+\frac{1}{4}\Big)-\Big(\frac{x}{\pi}+\frac{3}{4}\Big)\Big)+\frac{\pi}{2}\Big(\Big(\frac{2x}{\pi}+\frac{1}{4}\Big)-\Big(\frac{2x}{\pi}+\frac{3}{4}\Big)\Big)\\
&\qquad\qquad\qquad-\frac{\pi}{3}\Big(\Big(\frac{3x}{\pi}+\frac{1}{4}\Big)-\Big(\frac{3x}{\pi}+\frac{3}{4}\Big)\Big)+\cdots.
\end{align*}

When we put \(x=\frac{m}{n}2\pi\), the imaginary part of formula 65 becomes

1\textsuperscript{0} if \(n\) is even,
\[
=\sum\limits_{0,\infty}^{s}-4\pi i\sum\limits_{1,n-1}^{p}\frac{(-1)^{\frac{p-1}{2}}}{p+ns}\Big(\frac{pm}{n}+\frac{1}{2}\Big)(-1)^{\frac{ns}{2}};
\]

2\textsuperscript{0} if \(n\) is odd,
\[
=\sum\limits_{0,\infty}^{s}-4\pi i\sum\limits_{1,2n-1}^{p}(-1)^{\frac{p-1}{2}}\frac{1}{p+2ns}\Big(\frac{pm}{n}+\frac{1}{2}\Big)(-1)^{s}.
\]
This imaginary part plainly has a finite value unless \(n\) is \(\equiv 0\) mod 4.

\WRule

For the sum
\[
a_0+a_1+a_2+a_3\Wdots{5}
\]
to converge, given a quantity \(\varepsilon\), however small, we must be able to specify a term \(a_n\) starting from which the sum, extended as far as any term \(a_m\), has an absolute value less than \(\varepsilon\). Now if for brevity we put
\[
\begin{array}{l}
\varepsilon_{n+1}=a_{n+1}\\
\varepsilon_{n+2}=a_{n+1}+a_{n+2}\\
\varepsilon_{n+3}=a_{n+1}+a_{n+2}+a_{n+3}\\
\text{\Wrowdots{12}{.44\linewidth}},
\end{array}
\]
the function
\[
f(r)=a_0+a_1r+a_2r^2+\cdots
\]
is easily written in this form:
\begin{align*}
&=a_0+a_1r+a_2r^2+\cdots+a_nr^n+\varepsilon_{n+1}r^{n+1}+(\varepsilon_{n+2}-\varepsilon_{n+1})r^{n+2}\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad+(\varepsilon_{n+3}-\varepsilon_{n+2})r^{n+3}+\cdots\\
&=a_0+a_1r+a_2r^2+\cdots+a_nr^n+\varepsilon_{n+1}\,(r^{n+1}-r^{n+2})\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad+\varepsilon_{n+2}\,(r^{n+2}-r^{n+3})+\cdots.
\end{align*}

Hence it is clear that as \(r\) converges to the limit 1, the function \(f(r)\) eventually differs from the value of the series
\[
a_0+a_1+a_2\Wdots{3}
\]
by less than any given quantity. The sum of the terms of degree higher than \(n\), since by hypothesis \(\varepsilon_{n+1}\), \(\varepsilon_{n+2}\), \Wdots{2} are all \(<\varepsilon\) when we disregard their signs, and since the differences \(r^{n+1}-r^{n+2}\)\Wdots{2} are all positive, plainly has absolute value
\begin{align*}
&<\varepsilon\,(r^{n+1}-r^{n+2})+\varepsilon\,(r^{n+2}-r^{n+3})+\cdots\\
&<\varepsilon r^{n+1}.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0477}{XXVIII}{461}\WHead{R}{461}{of Elliptic Modular Functions.}}%
\Folio{R-0477}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0477}{461}}%
\noindent The sum of the terms of degree no higher than \(n\), on the other hand, is an algebraic function of \(r\), and we know that as \(r\) approaches unity it can come as close as we please to the sum
\[
a_0+a_1+a_2+\cdots+a_n;
\]
hence it is clear that as \(r\) approaches unity the difference between the function \(f(r)\) and the value of the series
\[
a_0+a_1+\cdots
\]
falls below any given quantity.

From this theorem, which is due to the celebrated \textls{Abel}, as the celebrated \textls{Dirichlet} has just pointed out (September 14, 1852), after the foregoing had already been written, we can easily deduce \linebreak[1]\Wrowdots{20}{.49\linewidth}

\begin{center}
II.
\end{center}
\[
\log k=\log 4\sqrt{q}+\sum(-1)^n\frac{4}{n}\frac{q^n}{1+q^n},\ \ q=e^{xi}.
\]

1) \(x=\frac{2m}{n}\pi\), \(n\) odd.
\begin{align*}
\log k&=i\Big(\frac{x}{2}+\sum(-1)^s\frac{2}{s}\mathrm{tg}\,s\frac{x}{2}\Big)\\
&=i\Big(\frac{x}{2}+\sum\limits_{0,\infty}^{t}\sum\limits_{1,2n}^{s}(-1)^s\frac{2}{2nt+s}\mathrm{tg}\frac{sm}{n}\pi\Big)\\
&=i\frac{x}{2}+2i\int\limits_0^1\sum\limits_{1,2n}^{s}(-1)^s\mathrm{tg}\frac{sm}{n}\pi\frac{x^{s-1}dx}{1-x^{2n}}\\
&=i\frac{x}{2}+2\int\limits_0^1\sum\limits_{1,2n}^{s}(-1)^s\frac{\alpha^{2sm}-1}{\alpha^{2sm}+1}\frac{1}{2n}\sum\limits_{1,2n}^{t}\frac{\alpha^{-ts}\alpha^t dx}{1-\alpha^t x},\quad\alpha=e^{\frac{2\pi i}{2n}},\\
&=i\frac{x}{2}+\frac{1}{2n}\int\limits_0^1\sum\limits_{1,2n}^{t}\frac{\alpha^t dx}{1-\alpha^t x}2\sum\limits_{1,n-1}^{\sigma}\sum\limits_{1,2n}^{s}(-1)^{s+\sigma-1}\alpha^{s(2m\sigma-t)},\\
&\qquad\frac{1}{1+r\alpha^{2sm}}=\sum\frac{(-1)^\sigma\alpha^{2s\sigma m}r^\sigma}{1-r^{2n}}=-\frac{1}{2n}\sum\limits_{0,2n-1}(-1)^\sigma\sigma\alpha^{2s\sigma m}\\
&\qquad\qquad\qquad\qquad=\frac{1}{2}\sum\limits_{0,n-1}(-1)^\sigma\alpha^{2s\sigma m},\\
&=i\frac{x}{2}+2\sum\limits_{1,n-1}\log(1-\alpha^{n+2m\sigma})(-1)^\sigma\\
&=i\frac{x}{2}+\sum\limits_{1,n-1}\log\alpha^{2m\sigma}(-1)^\sigma\\
&=i\frac{x}{2}+2\pi i\Big(\sum\limits_{1,n-1}\frac{2m\sigma}{2n}(-1)^\sigma-\sum\limits_{1,n-1}(-1)^\sigma E\Big(\frac{2m\sigma}{2n}+\frac{1}{2}\Big)\Big)
\end{align*}
\WRule[\linewidth]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0478}{XXVIII}{462}\WHead{L}{462}{XXVIII. Fragments on the Limiting Cases}}%
\Folio{R-0478}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0478}{462}}%
2) \(x=\frac{m}{n}\pi\), \(m\), \(n\) odd.
\begin{align*}
\log k&=-\frac{q+q_0}{q-q_0}\frac{3}{2n^2}\sum\limits_{1,\infty}\frac{1}{s^2}-\frac{1}{n}\log\frac{1+q^n}{1-q^n}\qquad\qquad\qquad\alpha=e^{\frac{2\pi i}{4n}}\\
&\qquad\qquad\qquad\qquad+\frac{x}{2}i+2\int\limits_0^1\sum\limits_{1,4n-1}^{s}(-1)^s\frac{x^{s-1}dx}{1-x^{4n}}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}\\
&=A+\frac{x}{2}i+\\
&2\int\limits_0^1\sum\limits_{1,4n}^{t}\frac{\alpha^t dx}{1-\alpha^t x}\frac{1}{4n}\cdot-\frac{1}{2n}\sum\limits_{1,4n-1}^{s}\sum\limits_{0,2n-1}^{\sigma}(-1)^{s+\sigma}\sigma\alpha^{2s\sigma m}(\alpha^{2ms}-1)\alpha^{-st}\\
&=A+\frac{x}{2}i+2\pdot 2\pi i\sum\limits_{1,n-1}\frac{s}{n}(-1)^s\Big(\frac{ms-n}{2n}-E\Big(\frac{ms}{2n}\Big)\Big),m\mu\equiv 1\,\mathrm{mod.}\,2n,\\
&=A+\pi i\Big(\frac{m-\mu}{2}+\frac{\mu}{2n}+2\sum\limits_{1,n-1}E\Big(\frac{\mu s}{2n}\Big)(-1)^s-2\sum\limits_{1,n-1}E\Big(\frac{ms}{2n}\Big)(-1)^s\Big)
\end{align*}
\WRule[\linewidth]

3) \(x=\frac{m}{2n}\pi\), \(m\) odd.
\begin{align*}
\log k&=\frac{q+q_0}{q-q_0}\frac{3}{8n^2}\sum\frac{1}{s^2}+\frac{1}{2n}\log\Big(\frac{1+q^{2n}}{1-q^{2n}}\Big)\\
&\qquad\qquad+\frac{x}{2}i+i\sum\limits^{t}\sum\limits_{1,8n-1}^{s}(-1)^s\frac{2}{8nt+s}\mathrm{tg}\,s\frac{m}{4n}\pi\\
&=A+\frac{x}{2}i+2\int\limits_0^1\sum\limits_{1,8n-1}^{s}\frac{x^{s-1}dx}{1-x^{8n}}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}(-1)^s\qquad\qquad\qquad\alpha=e^{\frac{2\pi i}{8n}}\\
&=A+\frac{x}{2}i+\\
&2\int\limits_0^1\sum\limits_{1,8n}^{t}\frac{\alpha^t dx}{1-\alpha^t x}\frac{1}{8n}\cdot-\frac{1}{4n}\sum\limits_{1,8n-1}^{s}\sum\limits_{0,4n-1}^{\sigma}(-1)^{s+\sigma}\sigma\alpha^{2s\sigma m}(\alpha^{2ms}-1)\alpha^{-st}\\
&\qquad\qquad\qquad\qquad\qquad\qquad t\equiv 2rm+4n\ \ \mathrm{mod.}\ 8n\\
&=A+\frac{x}{2}i+2\sum\limits_{1,4n-1}^{r}\log(1-\alpha^{4n+2rm})\frac{1}{8n}\cdot\\
&\qquad\qquad\cdot\frac{1}{4n}\Big(8n\big((-1)^{r-1}(r-1)-(-1)^r r\big)+8n(-1)^r(4n-1)\Big)\\
&=A+\frac{x}{2}i+2\sum\limits_{-2n+1,2n-1}^{s}\log(1-\alpha^{2sm})\frac{-s}{2n}(-1)^s
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0479}{XXVIII}{463}\WHead{R}{463}{of Elliptic Modular Functions.}}%
\Folio{R-0479}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0479}{463}}%
\begin{align*}
&= A + \frac{x}{2}\,i - 4\sum_{0,2n-1}^{s}\log(-\alpha^{2sm})\,\frac{s}{4n}\,(-1)^{s}\\
&= A + \frac{x}{2}\,i - 4\sum_{0,2n-1}^{s}\left(\frac{sm}{4n}+\frac{1}{2}\right)\left(\frac{s}{4n}\right)(-1)^{s}\,2\pi i
\end{align*}
\[ (x) = \text{residue of least absolute value of } x. \]

\WRule[\linewidth]

\[ -\log k' = 8\sum\frac{1}{t}\,\frac{q^{t}}{1-q^{2t}} = 4i\sum\frac{1}{t\sin tx},\ q = e^{xi}. \]

1) \(x = \frac{m}{2n}\pi\), \(m\) odd.
\begin{align*}
-\log k' &= 4i\sum_{0,\infty}^{t}\sum_{1,4n-1}^{s}\frac{1}{4nt+s}\,\frac{1}{\sin\frac{sm\pi}{2n}}\\
&= 8\int_{0}^{1}\sum^{s}\frac{x^{s-1}\,dx}{1-x^{4n}}\,\frac{\alpha^{sm}}{1-\alpha^{2ms}} \qquad\qquad \alpha = e^{\frac{2\pi i}{4n}}\\
&= 8\int_{0}^{1}\sum_{1,4n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\cdot-\frac{1}{2n}\sum_{1,4n-1}^{s}\sum_{0,2n-1}^{\sigma}\sigma\,\alpha^{ms(2\sigma+1)}\alpha^{-ts}
\end{align*}
\[ \frac{1}{1-r\alpha^{2ms}} = \sum_{0,2n-1}^{\sigma}\frac{r^{\sigma}\alpha^{2ms\sigma}}{1-r^{2n}} \]
\[ \frac{1}{1-\alpha^{2ms}} = -\frac{1}{2n}\sum_{0,2n-1}^{\sigma}\sigma\,\alpha^{2ms\sigma} = \frac{1}{2}\sum_{0,n-1}^{\sigma}\alpha^{2ms\sigma} \]
\begin{align*}
&= 2\Sic{111}\sum_{0,n-1}[\log(1+\alpha^{m(2r+1)}) - \log(1+\alpha^{-m(2r+1)})]\\
&= -\pi i\left((m-2)n - 4\sum_{0,n-1}^{s}E\left(\frac{m(2s+1)}{4n}\right)\Sic{112}\right)
\end{align*}

\WRule[\linewidth]

2) \(x = \frac{m\pi}{n}\), \(n\) odd.\hfill\(\alpha = e^{\frac{2\pi i}{2n}}\)
\begin{align*}
-\log k' &= -\frac{q+q_0}{q-q_0}\,\frac{\pi^{2}}{4n^{2}}\,q_0^{-n} + 8\int_{0}^{1}\sum_{1,2n-1}^{s}\frac{x^{s-1}\,dx}{1-x^{2n}}\,\frac{\alpha^{ms}}{1-\alpha^{2ms}}\\
&= A+{}
\end{align*}
\[ 8\int_{0}^{1}\sum_{1,2n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\cdot-\frac{1}{2n}\sum_{1,2n-1}^{s}\sum_{0,n-1}^{\sigma}\left(\frac{\sigma-\left(\frac{n-1}{2}\right)}{n}\right)\alpha^{ms(2\sigma+1)}\alpha^{-ts} \]
\[ \begin{array}{l} \text{1) } t\equiv m(2r+1)\\ \text{2) } t\equiv m(2r+1)+n \end{array}\ \mathrm{mod.}\,2n \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0480}{XXVIII}{464}\WHead{L}{464}{XXVIII. Fragments on the Limiting Cases}}%
\Folio{R-0480}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0480}{464}}%
\begin{align*}
&= A + 8\sum_{0,n-1}\log(1-\alpha^{m(2r+1)})\,\frac{1}{2n}\left(\frac{r-\frac{n-1}{2}}{n}\right)n\\
&\qquad - 8\sum\log(1-\alpha^{m(2r+1)+n})\,\frac{1}{2n}\left(\frac{r-\frac{n-1}{2}}{n}\right)n\\
&= A + 8\sum_{1,\frac{n-1}{2}}\frac{1}{2}\left(\frac{s}{n}\right)\left(\log(1-\alpha^{2ms+mn})-\log(1-\alpha^{-2ms+mn})\right)\\
&\qquad - 4\sum\left(\frac{s}{n}\right)\left(\log(1-\alpha^{2ms+(m+1)n})-\log(1-\alpha^{-2ms+(m+1)n})\right)\\
&= A + 8\pi i\sum_{1,\frac{n-1}{2}}\left(\frac{s}{n}\right)\left(\left(\frac{2ms+(m+1)n}{2n}\right)-\left(\frac{2ms+mn}{2n}\right)\right)\\
&= A + 4\pi i\sum\left(\frac{s}{n}\right)(\Wcdots{6})
\end{align*}
\begin{multline*}
{}= A + 4\pi i\sum\left(\frac{\mu s}{n}\right)\left(\left(\frac{2s+(m+1)n}{2n}\right)-\left(\frac{2s+mn}{2n}\right)\right),\\
m\mu\equiv 1\ \mathrm{mod.}\,n
\end{multline*}
\begin{align*}
&= A + 4\pi i(-1)^{m+1}\sum_{1,\frac{n-1}{2}}\left(\frac{\mu s}{n}\right)\\
&= (-1)^{m+1}\left[\frac{\pi^{2}}{4n^{2}}\,\frac{q+q_0}{q-q_0} + \pi i\left(\frac{n^{2}-1}{2n}\,\mu - 4\sum_{1,\frac{n-1}{2}}E\left(\frac{\mu s}{n}+\frac{1}{2}\right)\right)\right]
\end{align*}

\WRule[\linewidth]

\begin{align*}
\log\frac{2K}{\pi} &= 4\sum\frac{q^{t}}{t(1+q^{t})} = \log\left(\frac{q_0+q}{q_0-q}\right) + 4\sum\frac{1}{t}\left(\frac{q^{t}}{1+q^{t}}-\frac{1}{2}\,\frac{q^{t}}{q_0^{t}}\right)\\
&= \log\frac{q_0+q}{q_0-q} + 2i\sum\frac{1}{t}\,\mathrm{tg}\,t\,\frac{x}{2}
\end{align*}

1) \(x = \frac{2m}{n}\pi\), \(n\) odd.
\[ \alpha = e^{\frac{2\pi}{2n}i},\ \frac{1}{1+r\alpha^{2sm}} = \sum_{0,n-1}\frac{(-1)^{\sigma}r^{\sigma}\alpha^{2s\sigma m}}{1+r^{n}} \]

\begin{align*}
\log\frac{2K}{\pi} &= \log\frac{q_0+q}{q_0-q} + 2\sum\sum_{1,2n-1}^{s}\frac{1}{2nt+s}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}\\
&= \log\frac{q_0+q}{q_0-q} + 2\int_{0}^{1}\sum_{1,2n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\cdot-\frac{1}{2n}\sum^{s}\alpha^{-ts}\sum_{1,n-1}^{\sigma}(-1)^{\sigma}\alpha^{2s\sigma m}\\
&= \log\frac{q_0+q}{q_0-q} + 2\sum_{1,n-1}\log(1-\alpha^{2rm})\,(-1)^{r}\,\frac{1}{2n}\,n\\
&\qquad - 2\sum_{1,n-1}\log(1-\alpha^{2rm+n})\,(-1)^{r}\,\frac{1}{2n}\,n
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0481}{XXVIII}{465}\WHead{R}{465}{of Elliptic Modular Functions.}\WSig{\textsc{Riemann}'s Collected Mathematical Works.}{30}}%
\Folio{R-0481}{Works\enspace / \enspace XXVIII}{rie-rest}{\PrintNumber{R-0481}{465}}%
\begin{align*}
&= A + \frac{1}{2}\sum\left(\frac{rm}{n}+\frac{1}{2}\right)(-1)^{r}\,2\pi i - \frac{1}{2}\sum\left(\frac{rm}{n}\right)(-1)^{r}\,2\pi i\\
&= \log\frac{q_0+q}{q_0-q} + 2\pi i\sum_{1,\frac{n-1}{2}}^{s}\left(\left(s\,\frac{2m}{n}+\frac{1}{2}\right)-\left(s\,\frac{2m}{n}\right)\right)
\end{align*}

\WRule[\linewidth]

\noindent 2)\quad \(x = \frac{m}{n}\pi\), \(n\) odd, \(m\) odd, \(\alpha = e^{\frac{2\pi i}{4n}}\).
\begin{align*}
\log\frac{2K}{\pi} &= \frac{q+q_0}{q-q_0}\,\frac{\pi^{2}}{4n^{2}} + \log\frac{q_0+q}{q_0-q} + 2\sum\sum_{1,4n-1}^{s}\frac{1}{4nt+s}\,\frac{\alpha^{2ms}-1}{\alpha^{2ms}+1}\\
&= A+{}
\end{align*}

\[ 2\int_{0}^{1}\sum_{1,4n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\cdot-\frac{1}{2n}\sum_{1,4n-1}^{s}\sum_{0,2n-1}^{\sigma}(-1)^{\sigma}\sigma\,\alpha^{2s\sigma m}(\alpha^{2ms}-1)\alpha^{-ts} \]

\begin{align*}
&= A + 2\int_{0}^{1}\sum_{1,4n}^{t}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\,2\sum_{1,4n-1}^{s}\sum_{1,2n-1}^{\sigma}(-1)^{\sigma}\left(\frac{\sigma-n}{2n}\right)\alpha^{2ms\sigma}\alpha^{-ts}
\end{align*}

\[ \begin{array}{l} \text{1) } t\equiv 2mr\\ \text{2) } t\equiv 2mr+2n \end{array}\ \mathrm{mod.}\,4n \]

\begin{align*}
&= A - 2\sum_{1,2n-1}\log(1-\alpha^{2mr})\,\frac{1}{4n}(-1)^{r}\left(\frac{r-n}{2n}\right)4n\\
&\qquad + 2\sum\log(1-\alpha^{2mr+2n})\,(-1)^{r}\left(\frac{r-n}{2n}\right)\\
&= A - 2\pi i\sum_{1,2n-1}(-1)^{r}\left(\left(\frac{mr+n}{2n}\right)-\left(\frac{mr}{2n}\right)\right)\left(\frac{r-n}{2n}\right)\\
&= A - 2\pi i\sum_{1,2n-1}(-1)^{r}\left(\left(\frac{r+n}{2n}\right)-\left(\frac{r}{2n}\right)\right)\left(\frac{\mu r-n}{2n}\right),
\end{align*}

\[ m\mu\equiv 1\ \ \mathrm{mod.}\,2n \]

\begin{align*}
&= A + 2\pi i\sum_{1,n-1}(-1)^{r}\left(\frac{\mu r-n}{2n}\right)
\end{align*}

\WRule[\linewidth]

\noindent 3)\quad \(x = \frac{m}{2n}\pi\), \(m\) odd.
\begin{align*}
\log\frac{2K}{\pi} &= \log\frac{q_0+q}{q_0-q} + 2\sum\sum_{1,4n-1}^{s}\frac{1}{4nt+s}\,\frac{\alpha^{ms}-1}{\alpha^{ms}+1} \qquad\qquad \alpha = e^{\frac{2\pi i}{4n}}\\
&= A + 2\int_{0}^{1}\sum_{1,4n}^{t}\Sic{113}\frac{\alpha^{t}\,dx}{1-\alpha^{t}x}\,\frac{1}{4n}\,2\sum_{1,4n-1}^{s}\sum_{1,4n-1}^{\sigma}(-1)^{\sigma}\left(\frac{\sigma-2n}{4n}\right)\alpha^{ms\sigma}\alpha^{-ts}\\
&= A + 2\pi i\sum_{1,2n-1}(-1)^{r}\left(\frac{\mu r-2n}{4n}\right),\ m\mu\equiv 1\ \ \mathrm{mod.}\,4n.
\end{align*}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0482,level=1]{Richard Dedekind on the preceding fragments}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0482}{XXVIII-D}{466}\WHead{N}{}{}}%
\Folio{R-0482}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0482}{466}}%
\begin{center}
{\large Explanations of the fragments XXVIII.}\par\medskip
{\small By R. \textls{Dedekind}.}
\end{center}

The date of composition of the first of the two fragments (September 1852) makes it likely that \textls{Riemann} was trying to find, for his paper on trigonometric series (XII), examples of functions that are discontinuous infinitely often in every interval. Perhaps the second investigation, which is on a barely legible sheet, was meant to serve the same purpose. But the method \textls{Riemann} uses here to determine how the modular functions that occur in the theory of elliptic functions behave when the complex ratio of periods
\[
\omega = \frac{K'i}{K} = \frac{\log q}{\pi i}
\tag*{(1)}
\]
approaches a rational value also has a very interesting application to the so-called theory of the infinitely many forms of the \(\vartheta\)-functions: it lets us determine the constants that occur in the first-order transformation, a problem that \textls{Jacobi} and \textls{Hermite}, as is well known, reduced to \textls{Gauss} sums and hence to the theory of quadratic residues. The following explanations set out this connection.

At the center of the theory of these modular functions—which can also be developed quite independently of the theory of elliptic functions and has been the subject of numerous investigations since the first edition of \textls{Riemann's} works appeared—stands, in a certain sense, the function
\[
\eta(\omega) = 1^{\frac{\omega}{24}}\,\Wprod(1-1^{\omega\nu}) = q^{\frac{1}{12}}\,\Wprod(1-q^{2\nu}),
\tag*{(2)}
\]
where for brevity we have put
\[
e^{2\pi iz} = 1^{z}, \quad \text{hence}\ \ q = 1^{\frac{\omega}{2}},
\tag*{(3)}
\]
and where the product sign extends over all natural numbers \(\nu\). Since this function of the complex variable \(\omega = x + yi\), whose ordinate \(y\) is always positive, is nowhere zero or infinitely large in the interior of the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0483}{XXVIII-D}{467}\WHead{R}{467}{Explanations of the Fragments XXVIII.}\WSig{}{30*}}%
\Folio{R-0483}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0483}{467}}%
simply connected domain thus bounded, all powers of \(\eta(\omega)\) with arbitrary exponents, as well as \(\log\eta(\omega)\), are entirely single-valued functions of \(\omega\) once their value at a given point has been fixed. We define the function \(\log\eta(\omega)\) by requiring that, as \(y\) grows beyond all bounds and \(q\) therefore vanishes, we have in the limit
\[
\log\eta(\omega) - \frac{\omega\pi i}{12} = 0;
\tag*{(4)}
\]
then \(\log\eta(\omega)\) is the conjugate of \(\log\eta(-\omega')\), where \(\omega'\), here and throughout, denotes the conjugate of \(\omega\). Now, as is well known (Fundam. nova § 36), we have
\begin{align*}
&\eta(2\omega)\,\eta\left(\frac{\omega}{2}\right)\eta\left(\frac{1+\omega}{2}\right) = 1^{\frac{1}{48}}\,\eta(\omega)^{3},\\
&\sqrt[4]{k} = 1^{\frac{1}{48}}\sqrt{2}\,\frac{\eta(2\omega)}{\eta\left(\frac{1+\omega}{2}\right)},\\
&\sqrt[4]{k'} = 1^{\frac{1}{48}}\,\frac{\eta\left(\frac{\omega}{2}\right)}{\eta\left(\frac{1+\omega}{2}\right)},\\
&\sqrt{\frac{2K}{\pi}} = 1^{-\frac{1}{24}}\,\frac{\eta\left(\frac{1+\omega}{2}\right)^{2}}{\eta(\omega)},
\end{align*}
and so, by the convention above,
\[
\begin{aligned}
&\log\eta(2\omega) + \log\eta\left(\frac{\omega}{2}\right) + \log\eta\left(\frac{1+\omega}{2}\right) = \frac{\pi i}{24} + 3\log\eta(\omega)\\
&\log k = \log 4 + \frac{\pi i}{6} + 4\log\eta(2\omega) - 4\log\eta\left(\frac{1+\omega}{2}\right)\\
&\log k' = \frac{\pi i}{6} + 4\log\eta\left(\frac{\omega}{2}\right) - 4\log\eta\left(\frac{1+\omega}{2}\right)\\
&\log\frac{2K}{\pi} = -\frac{\pi i}{6} + 4\log\eta\left(\frac{1+\omega}{2}\right) - 2\log\eta(\omega),
\end{aligned}
\tag*{(5)}
\]
where the logarithms on the left (as in Fund. nova § 40) are defined as single-valued functions of \(\omega\) in such a way that the three quantities
\begin{gather*}
\log k - \log 4 - \frac{\omega\pi i}{2} = \log k - \log 4\sqrt{q},\\
\log k' \quad\text{and}\quad \log\frac{2K}{\pi}
\end{gather*}
become infinitely small with \(q\).

From this behavior of the functions, the first-order transformation of the \(\vartheta\)-functions now lets us deduce the behavior that \textls{Riemann} investigated as \(\omega\) approaches a real%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0484}{XXVIII-D}{468}\WHead{L}{468}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0484}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0484}{468}}%
rational value, with \(q\) at the same time approaching a particular root of unity \(q_0\). If we put
\begin{align*}
\vartheta_1(z,\omega) &= \sum 1^{(s+\frac{1}{2})^2\frac{\omega}{2}+(s+\frac{1}{2})(z-\frac{1}{2})}\\
&= 2\eta(\omega)\,1^{\frac{\omega}{12}}\sin z\pi\,\Wprod(1-1^{\omega\nu+z})(1-1^{\omega\nu-z}),
\end{align*}
with the sum extending over all integers \(s\), and use a prime to denote the derivative with respect to \(z\), we have
\[
\vartheta'_1(0,\omega) = 2\pi\eta(\omega)^{3}.
\]

Now if \(\alpha, \beta, \gamma, \delta\) are four integers satisfying the condition
\[
\alpha\delta - \beta\gamma = 1,
\tag*{(6)}
\]
then, as is well known,
\[
\vartheta_1\left(z,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = c\sqrt{\alpha+\beta\omega}\;1^{\frac{1}{2}\beta(\alpha+\beta\omega)z^{2}}\,\vartheta_1\bigl((\alpha+\beta\omega)z,\omega\bigr),
\]
where \(c\) denotes an eighth root of unity that depends on \(\alpha, \beta, \gamma, \delta\) and on the choice of square root. \textls{Hermite} reduced the problem of determining it to \textls{Gauss} sums (\textls{Liouville's} Journal, Series II, vol. III, 1858). For \(z = 0\) this gives
\[
\vartheta'_1\left(0,\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = c(\alpha+\beta\omega)^{\frac{3}{2}}\,\vartheta'_1(0,\omega),
\]
hence
\[
\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = c^{\frac{1}{3}}(\alpha+\beta\omega)^{\frac{1}{2}}\,\eta(\omega),
\tag*{(7)}
\]
and from this transformation of \(\eta(\omega)\) we can derive that of \(\log\eta(\omega)\).

The case \(\beta = 0\) follows at once from definitions (2) and (4) of \(\eta(\omega)\), \(\log\eta(\omega)\), and gives
\[
\log\eta(1+\omega) = \log\eta(\omega) + \frac{\pi i}{12},
\tag*{(8)}
\]
or, more generally, if \(n\) is any integer,
\[
\log\eta(n+\omega) = \log\eta(\omega) + \frac{n\pi i}{12}.
\tag*{(9)}
\]

If, however, \(\beta\) is not zero, the quantity \(\mu = -(\alpha+\beta\omega)^{2}\) is nowhere negative, so we can define \(\log\mu\) uniquely by requiring its imaginary component always to lie between \(\pm\pi i\). Conjugate values of \(\mu\) then correspond to conjugate values of \(\log\mu\), and by (7) we have
\[
\log\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \log\eta(\omega) + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega)^{2}\Bigr\} + (\alpha, \beta, \gamma, \delta)\,\frac{\pi i}{12},
\tag*{(10)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0485}{XXVIII-D}{469}\WHead{R}{469}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0485}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0485}{469}}%
\noindent where \((\alpha, \beta, \gamma, \delta)\) denotes an \textls{integer} completely determined by \(\alpha, \beta, \gamma, \delta\) and unchanged when all four numbers are multiplied by \((-1)\). To determine this number completely is obviously to do a great deal more than to determine the root of unity \(c\) above, and this is the real subject of the investigation that follows.

First we can reduce \((\alpha, \beta, \gamma, \delta)\) to a number depending only on \(\alpha, \beta\). For if the numbers \(\gamma', \delta'\) also satisfy the condition \(\alpha\delta' - \beta\gamma' = 1\), then, as we know, \(\gamma' = \gamma + n\alpha\), \(\delta' = \delta + n\beta\), where \(n\) can be any integer. Thus by (9),
\[
\log\eta\left(\frac{\gamma'+\delta'\omega}{\alpha+\beta\omega}\right) = \log\eta\left(n+\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \log\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) + \frac{n\pi i}{12},
\]
and from this it follows by (10) that
\[
(\alpha, \beta, \gamma', \delta') - \frac{\delta'}{\beta} = (\alpha, \beta, \gamma, \delta) - \frac{\delta}{\beta}
\]
depends only on the two numbers \(\alpha, \beta\). We can therefore put
\[
\beta(\alpha, \beta, \gamma, \delta) = \alpha + \delta - 2(\alpha, \beta),
\tag*{(11)}
\]
and thus
\[
\log\eta\left(\frac{\gamma+\delta\omega}{\alpha+\beta\omega}\right) = \log\eta(\omega) + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega)^{2}\Bigr\} + \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i,
\tag*{(12)}
\]
where \(2(\alpha, \beta)\) denotes an \textls{integer} depending solely on the two relatively prime numbers \(\alpha, \beta\), and, as will be seen later, so does \((\alpha, \beta)\) itself. At the same time we get
\[
(-\alpha, -\beta) = -(\alpha, \beta).
\tag*{(13)}
\]
Further, if we replace all the terms of equation (12) by their conjugates, we get, by the remarks above,
\[
\log\eta\left(-\frac{\gamma+\delta\omega'}{\alpha+\beta\omega'}\right) = \log\eta(-\omega') + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega')^{2}\Bigr\} - \frac{\alpha+\delta-2(\alpha,\beta)}{12\beta}\,\pi i.
\]
And since by (12) the left-hand side can also be written in the form
\[
\log\eta\left(\frac{-\gamma+\delta(-\omega')}{\alpha-\beta(-\omega')}\right) = \log\eta(-\omega') + \frac{1}{4}\log\Bigl\{-(\alpha+\beta\omega')^{2}\Bigr\} + \frac{\alpha+\delta-2(\alpha,-\beta)}{12(-\beta)}\,\pi i,
\]
we get
\[
(\alpha, -\beta) = (\alpha, \beta),
\tag*{(14)}
\]
and by (13) also
\[
(-\alpha, \beta) = -(\alpha, \beta).
\tag*{(15)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0486}{XXVIII-D}{470}\WHead{L}{470}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0486}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0486}{470}}%
If theorem (12) is to hold for the case \(\beta = 0\), \(\alpha = \delta = \pm 1\) as well, we must complete the definition of the symbol \((\alpha, \beta)\) by stipulating
\[
(\pm 1, 0) = \pm 1,
\tag*{(16)}
\]
which is also in agreement with (13), (14), and (15).

It follows from (15) that \((0, \pm 1) = 0\); so if we put \(\alpha = 0\), \(\beta = 1\), \(\gamma = -1\), \(\delta = 0\), theorem (12) reduces to the special case of the complementary transformation
\[
\log\eta\left(\frac{-1}{\omega}\right) = \log\eta(\omega) + \frac{1}{4}\log(-\omega^{2}).
\tag*{(17)}
\]
Now if we replace the quantity \(\omega\) in theorem (12) by \(1 + \omega\) and by \(\frac{-1}{\omega}\), and again use theorem (12) to express the quantities
\[
\log\eta\left(\frac{\gamma+\delta+\delta\omega}{\alpha+\beta+\beta\omega}\right) \quad\text{and}\quad \log\eta\left(\frac{\delta-\gamma\omega}{\beta-\alpha\omega}\right)
\]
in terms of \(\log\eta(\omega)\), we easily get, using (8) and (17), the following two theorems, which hold for \textls{every} pair of relatively prime numbers \(\alpha, \beta\):
\begin{gather*}
(\alpha+\beta, \beta) = (\alpha, \beta) \tag*{(18)}\\
2\alpha(\alpha, \beta) + 2\beta(\beta, \alpha) = 1 + \alpha^{2} + \beta^{2} - 3(\alpha\beta), \tag*{(19)}
\end{gather*}
where \((\alpha\beta)\) denotes the absolute value of \(\alpha\beta\). With the help of the latter theorem, which is closely related to the reciprocity theorem in the theory of quadratic residues, we can also write equation (11) in the form
\[
(\alpha, \beta, \gamma, \delta) = 2\gamma(\alpha, \beta) + 2\delta(\beta, \alpha) - (\alpha\gamma + \beta\delta) \pm 3\alpha\delta,
\tag*{(20)}
\]
where the sign \(\pm\) is to be chosen so that \(\pm\alpha\beta\) is the absolute value of \(\alpha\beta\); this again gives the number \((\alpha, \beta, \gamma, \delta)\) first appearing in (10) in the form of an integer.

It is now clear that the two theorems (18) and (19) not only include the earlier properties (13) through (16), but also suffice to determine the value of the symbol \((\alpha, \beta)\) completely in every case, and specifically as an \textls{integer}, by a continued-fraction expansion. This is already clear from the theorem
\[
(\alpha, \alpha+\beta) = (\alpha, \beta) - (\beta, \alpha) + \beta - \alpha, \quad \text{if}\ \alpha\beta \geqq 0,
\tag*{(21)}
\]
which follows easily from (18) and (19); and conversely, it is clear that this theorem (21), together with (18), that is, with the theorem
\[
(\alpha', \beta) = (\alpha, \beta), \quad \text{if}\ \alpha' \equiv \alpha\Wmod{\beta},
\tag*{(22)}
\]
likewise determines the symbol \((\alpha, \beta)\) completely and provides%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0487}{XXVIII-D}{471}\WHead{R}{471}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0487}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0487}{471}}%
a very convenient way to compute a table. Finally, it is very convenient to give the symbol \((\alpha, \beta)\) a definite meaning even when the integers \(\alpha, \beta\) are not relatively prime but have an arbitrary (positive) greatest common divisor \(p\); in this case we put
\[ (\alpha, \beta) = p\left(\frac{\alpha}{p},\ \frac{\beta}{p}\right), \tag*{(23)} \]
since the two theorems (21), (22) then obviously continue to hold unchanged, though of course the first term 1 on the right-hand side of theorem (19) must be replaced by \(p^2\). But the two theorems (21), (22) now determine \((\alpha, \beta)\) completely even without (23), and they hold even in the case \(\alpha = \beta = 0\) if we put
\[ (0, 0) = 0. \tag*{(24)} \]
By extending the symbol \((\alpha, \beta)\) in this way, we can often combine in a single statement theorems that would otherwise fall into separate cases (cf. the theorems in (28), (34)).

Although the properties (21), (22) completely determine the symbol \((\alpha, \beta)\) for every pair of rational integers \(\alpha, \beta\), it would be hard to deduce a general expression for the symbol from them. But with the help of the method \textls{Riemann} used in the second fragment, we can give such an expression in the form of a finite sum. The method is to study how the modular functions behave as \(\omega = x + yi\) approaches a rational fraction \(\dfrac{-\alpha}{\beta}\) expressed in lowest terms. If it approaches in such a way that \(\alpha + \beta x\) becomes infinitely small of higher order than \(\sqrt{y}\), the ordinate of the quantity occurring in theorem (12),
\[ \omega_1 = \frac{\gamma + \delta\omega}{\alpha + \beta\omega} = \frac{\delta}{\beta} - \frac{1}{\beta(\alpha + \beta\omega)}, \]
tends to positive infinity, so that by (4) we have in the limit
\[ \log\eta(\omega_1) - \frac{\omega_1\pi i}{12} = 0, \]
and hence
\[ \log\eta(\omega) + \frac{\pi i}{12\beta(\alpha + \beta\omega)} + \frac{1}{4}\log\left\{-(\alpha + \beta\omega)^2\right\} = \frac{2(\alpha, \beta) - \alpha}{12\beta}\pi i. \]
If, to bring our notation closer to \textls{Riemann's}, we replace \(\alpha, \beta\) by \(-m, n\), we can state the theorem as follows: if%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0488}{XXVIII-D}{472}\WHead{L}{472}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0488}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0488}{472}}%
the variable \(\omega = x + yi\) approaches the \textls{irreducible} fraction \(m:n\) in such a way that \(nx - m\) becomes infinitely small of higher order than \(\sqrt{y}\), then in the limit we have
\[ \log\eta(\omega) + \frac{\pi i}{12n(n\omega - m)} + \frac{1}{4}\log\left\{-(n\omega - m)^2\right\} = \frac{m - 2(m, n)}{12n}\pi i\,. \tag*{(25)} \]
But if we impose the stricter condition that \(nx - m\) becomes infinitely small of higher order than \(y^2\), the imaginary components of the second and third terms on the left both vanish, and so by subtracting the conjugate quantities we get the limiting theorem
\[ \log\eta(\omega) - \log\eta(-\omega') = \frac{m - 2(m, n)}{6n}\pi i, \tag*{(26)} \]
which, by the extension of the symbol \((m, n)\) above, also holds when the integers \(m, n\) have an arbitrary \textls{common divisor}.

Before we use this theorem to solve our problem, let us make the following observation. If \(a, \partial\) are positive integers and \(c\) is an arbitrary integer, and if the approach of \(\omega\) to its rational limiting value satisfies the latter, stricter condition, the same obviously holds for the approach of the quantity
\[ \frac{c + \partial\omega}{a} \text{ to the value } \frac{cn + \partial m}{an}, \]
and so along with (26) we also have the limiting relation
\[ \log\eta\left(\frac{c + \partial\omega}{a}\right) - \log\eta\left(-\frac{c + \partial\omega'}{a}\right) = \frac{cn + \partial m - 2(cn + \partial m, an)}{6an}\pi i. \]
Now if \(p\) is a \textls{prime number}, we have the following theorem, which follows easily from the \(p\)th-order transformation or from (2):
\[ \log\eta(p\omega) + \sum\log\eta\left(\frac{s + \omega}{p}\right) = \frac{(p - 1)\pi i}{24} + (p + 1)\log\eta(\omega), \tag*{(27)} \]
where \(s\) in the sum runs through the \(p\) numbers \(0, 1, 2 \Wdots{3} (p - 1)\). If we subtract from this the equation we get by passing to the conjugate quantities, then on passing to the limit we get the theorem
\[ p(pm, n) + \sum(m + ns, np) = p(p + 1)(m, n), \tag*{(28)} \]
where \(s\) must run through an arbitrary complete residue system \(\Wmod{p}\). From theorem (27) we can derive in various ways more general theorems that hold for arbitrary composite numbers \(p\), and each of these theorems in turn gives rise to a similar theorem about%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0489}{XXVIII-D}{473}\WHead{R}{473}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0489}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0489}{473}}%
the symbol \((m, n)\); but we must not go into these properties of the function \(\log\eta(\omega)\) and of the symbol \((m, n)\) here, very interesting as they are in themselves.

Turning now to our task, we use the representation that follows from (2) and (4):
\[ \log\eta(\omega) = \frac{\omega\pi i}{12} + \sum\log(1 - 1^{\omega\nu}), \tag*{(29)} \]
where \(\nu\) runs through all the natural numbers and the logarithms on the right vanish together with \(1^{\omega}\). Thus
\[ \log(1 - 1^{\omega\nu}) = -\sum\frac{1^{\omega\nu\mu}}{\mu}, \]
where \(\mu\) also runs through all the natural numbers. If we carry out the summation over \(\nu\), we get Jacobi's rearrangement (Fund.\ nova §~39)
\[ \log\eta(\omega) = \frac{\omega\pi i}{12} - \sum\frac{1}{\mu}\cdot\frac{1^{\omega\mu}}{1 - 1^{\omega\mu}}, \tag*{(30)} \]
and hence
\[ \log\eta(\omega) - \log\eta(-\omega') = \frac{(\omega + \omega')\pi i}{12} - \sum\frac{a_\mu}{\mu}, \]
where we have put, for short,
\[ a_\mu = \frac{1}{1 - 1^{\omega\mu}} - \frac{1}{1 - 1^{-\omega'\mu}}. \]

Now we let the positive ordinate \(y\) of the quantity \(\omega = x + yi\) become infinitely small, while the abscissa \(x\) is to have the \textls{constant rational} value \(m:n\) from the outset, which obviously satisfies the stricter condition above. In what follows, the integers \(m, n\) may have an arbitrary common divisor, but we take the denominator \(n\) to be \textls{positive}. If for brevity we put
\[ 1^x = 1^{\frac{m}{n}} = e^{\frac{2m\pi i}{n}} = \theta;\quad 1^{yi} = e^{-2\pi y} = r, \]
then the constant \(\theta\) satisfies the condition \(\theta^n = 1\), and \(r\) denotes a variable positive proper fraction that increases toward the value 1; at the same time we have
\[ a_\mu = \frac{1}{1 - \theta^\mu r^\mu} - \frac{1}{1 - \theta^{-\mu} r^\mu}, \]
and our task is to find the limiting value of
\[ \log\eta(\omega) - \log\eta(-\omega') = \frac{m\pi i}{6n} - \sum\frac{a_\mu}{\mu}. \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0490}{XXVIII-D}{474}\WHead{L}{474}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0490}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0490}{474}}%
By pairing the numerators \(a_\mu\) corresponding to the numbers \(\mu = sn + \nu\) and \(\mu = (s + 1)n - \nu\), where \(0 < \nu < \frac{1}{2}n\), we readily see that the absolute value of the sum
\[ A_\mu = a_1 + a_2 + \Wcdots{3} + a_\mu \]
stays below a finite constant independent of \(r\) and \(\mu\), for all values of \(r\), including \(r = 1\). It follows by a general theorem\WMark{*)}\PrintNote{R-0490-1}{474}{\WMark{*)}\, Dirichlet, Vorlesungen über Zahlentheorie, 2nd ed., § 143.} that the series
\[ \sum\frac{a_\mu}{\mu} = \sum A_\mu\left(\frac{1}{\mu} - \frac{1}{\mu + 1}\right), \]
\textls{if its terms are taken in order of increasing} \(\mu\), converges even at \(r = 1\) and is continuous there. Taking theorem (26) into account, we thus get
\[ \frac{(m, n)\pi i}{3n} = \sum\frac{b_\mu}{\mu}, \]
where
\[ b_\mu = \lim a_\mu = 0 \text{ or } = \frac{1}{1 - \theta^\mu} - \frac{1}{1 - \theta^{-\mu}}, \]
according as \(\theta^\mu = 1\) or not. But by using the transformation
\[ \frac{1}{1 - \theta^\mu} = -\frac{1}{n}\sum\sigma\theta^{\mu\sigma}, \]
where \(\sigma\) runs through the values \(1, 2 \Wdots{3} (n - 1)\), we get the representation
\[ b_\mu = \frac{1}{n}\sum\sigma(\theta^{-\mu\sigma} - \theta^{\mu\sigma}), \]
which holds for \textls{all} \(\mu\) and from which we can very easily find the sum of our infinite series even without using definite integrals.

If \(z\) is any real value, then for clarity we will denote the value that differs from \(z\) by an integer and lies between \(\pm\frac{1}{2}\) not by \((z)\) but by \((\!(z)\!)\); but for values of \(z\) halfway between two integers we follow \textls{Riemann} (pp.~242 and 457): for the periodic function, which is discontinuous there, we put \((\!(z)\!)\) = 0, that is, we take the arithmetic mean of the two infinitely close neighboring values \((\!(z + 0)\!) = -\frac{1}{2}\) and \((\!(z - 0)\!) = +\frac{1}{2}\). By a very well-known%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0491}{XXVIII-D}{475}\WHead{R}{475}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0491}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0491}{475}}%
theorem in the theory of trigonometric series, which also follows directly from the logarithmic series, we then always have the representation
\[
2\pi i(\!(z)\!)=\sum\frac{(-1)^{\mu}\,(1^{-z\mu}-1^{z\mu})}{\mu}\,,
\]
where \(\mu\) runs through the natural numbers in increasing order, and thus also
\[
2\pi i\left(\!\!\left(z-\frac{1}{2}\right)\!\!\right)=\sum\frac{1^{-z\mu}-1^{z\mu}}{\mu}\pdot. \tag*{(31)}
\]
From this it follows that
\[
\sum\frac{\theta^{-\mu\sigma}-\theta^{\mu\sigma}}{\mu}=2\pi i\left(\!\!\left(\frac{\sigma m}{n}-\frac{1}{2}\right)\!\!\right),
\]
and hence
\[
\frac{(m,n)}{6n}=\sum\frac{\sigma}{n}\left(\!\!\left(\frac{\sigma m}{n}-\frac{1}{2}\right)\!\!\right);
\]
but since, as we see by replacing \(\sigma\) by \(n-\sigma\), we have
\[
\frac{1}{2}\sum\left(\!\!\left(\frac{\sigma m}{n}-\frac{1}{2}\right)\!\!\right)=0,
\]
we easily get by subtraction the following expression:
\[
(m,n)=6n\sum\left(\!\!\left(\frac{s}{n}-\frac{1}{2}\right)\!\!\right)\left(\!\!\left(\frac{ms}{n}-\frac{1}{2}\right)\!\!\right), \tag*{(32)}
\]
where \(n\) is assumed positive and \(s\) runs through an arbitrary complete residue system\(\Wmod{n}\). This expression for the symbol \((m,n)\) as a finite sum admits various further rearrangements and simplifications, which we will look at more closely below. That it holds even when the numbers \(m\), \(n\) have an arbitrary (positive) common divisor \(p\) can easily be checked afterward by using (23) and the following theorem, which is important in other connections as well:
\[
\sum\left(\!\!\left(\frac{x+p'}{p}-\frac{1}{2}\right)\!\!\right)=\left(\!\!\left(x-\frac{1}{2}\right)\!\!\right), \tag*{(33)}
\]
in which \(x\) denotes an arbitrary real number and \(p'\) runs through a complete residue system\(\Wmod{p}\).

Let us now assume that \(m\), \(n\) are \textls{relatively prime numbers}, and put, for short,
\[
\begin{aligned}
&B=\frac{\pi i}{24\,n\,(n\omega-m)},\quad C=\frac{1}{4}\log\Bigl\{-(n\omega-m)^{2}\Bigr\},\\
&\mu=\frac{1-(-1)^{m}}{2},\quad \nu=\frac{1-(-1)^{n}}{2}.
\end{aligned}
\]
Then \((1-\mu)(1-\nu)=0\), \(m\equiv\mu\), \(n\equiv\nu\Wmod{2}\), and from the approximation theorem (25),
\[
\log\eta\,(\omega)=\frac{m-2\,(m,n)}{12\,n}\,\pi i-2B-C,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0492}{XXVIII-D}{476}\WHead{L}{476}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0492}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0492}{476}}%
\noindent it follows at the same time that
\[
\begin{aligned}
&\log\eta\,(2\omega)=\frac{m-(2m,n)}{6n}\,\pi i-(4-3\nu)\,B-C+\frac{\nu}{2}\log 2\\
&\log\eta\left(\frac{\omega}{2}\right)=\frac{m-2\,(m,2n)}{24n}\,\pi i-(4-3\mu)\,B-C+\frac{1-\mu}{2}\log 2\\
&\log\eta\left(\frac{1+\omega}{2}\right)=\frac{m+n-2\,(m+n,2n)}{24n}\pi i+(2-3\mu-3\nu)B-C+\frac{\mu+\nu-1}{2}\log 2\,.
\end{aligned}
\]
By (28), the symbols occurring here are connected by the relation
\[
2\,(2m,n)+(m,2n)+(m+n,2n)=6\,(m,n), \tag*{(34)}
\]
which always holds. At the same time, by (5), we get the approximations
\[
\begin{aligned}
\log k\;\; &=\frac{3m+2\,(m+n,2n)-4\,(2m,n)}{6n}\pi i+(\mu+2\nu-2)(12B-2\log 2)\\
\log k'\;\; &=\frac{(m+n,2n)-(m,2n)}{3n}\,\pi i+(2\mu+\nu-2)\,(12B-2\log 2)\\
\log\frac{2K}{\pi} &=\frac{(m,n)-(m+n,2n)}{3n}\,\pi i+(1-\mu-\nu)(12B-2\log 2)-2C.
\end{aligned} \tag*{(35)}
\]

Comparing these theorems with the eight formulas of the second fragment shows that \textls{Riemann} set less store by determining the infinitely large \textls{real} components contained in the terms involving \(B\), \(C\); some are given inaccurately, and others are left out altogether. There were also a few small slips in the \textls{imaginary} components (in the third, fourth, and fifth formulas), but these could be corrected without forcing anything as early as the first edition, while the real components are again printed unchanged. That \textls{Riemann's} formulas agree in their imaginary components with the theorems (35) above is not clear at first sight in every case, and it would take us too far afield to show this agreement in full here. But the subject is important enough that we would like to add the following remarks to make the comparison easier.

By the denominator of a rational number \(x\) we always mean the least positive integer \(n\) for which the product \(nx\) is also an integer \(m\), and we call this the numerator of \(x\). There are then always infinitely many numbers \(x'\) with the same denominator \(n\) and with numerators \(m'\) satisfying the congruence \(mm'\equiv 1\Wmod{n}\), and each such number \(x'\) is to be called a companion (socius) of \(x\) (cf. Art. 77 of the Disqu. Arithm.). If we call two numbers \(x\), \(y\) congruent without qualification when their difference is an integer,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0493}{XXVIII-D}{477}\WHead{R}{477}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0493}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0493}{477}}%
and write this as \(x\equiv y\), then to each class of congruent numbers \(x\) there corresponds one and only one class of numbers \(x'\); and if \(p\) denotes an integer, specifically one relatively prime to \(n\), then \(p\,(px')'\equiv x\). If we now put, for brevity,
\[
D(x)=\frac{(m,n)}{n}\Sic{114}=6\sum\left(\!\!\left(\frac{s}{n}-\frac{1}{2}\right)\!\!\right)\left(\!\!\left(\frac{ms}{n}-\frac{1}{2}\right)\!\!\right), \tag*{(36)}
\]
then this function, as follows easily from the expression above or from (18), (15), (12), (34), has the properties
\[
\begin{aligned}
&D\,(x)=D\,(x+1)=-D\,(-x)=D\,(x')\,,\\
&D\,(2x)+D\left(\frac{x}{2}\right)+D\left(\frac{x+1}{2}\right)=3D\,(x)\,.
\end{aligned} \tag*{(37)}
\]

If we replace the function \(E(x)\), sometimes used in \textls{Riemann's} formulas to denote the greatest integer contained in \(x\), by the expression
\[
E\,(x)=x-\frac{1}{2}-\left(\!\!\left(x-\frac{1}{2}\right)\!\!\right), \tag*{(38)}
\]
where, when \(x\) itself is an integer, and only then, \(E\,(x)\) is again to be replaced by the arithmetic mean \(x-\frac{1}{2}\) of \(E\,(x+0)\) and \(E\,(x-0)\), then in most of these formulas the only functions that ultimately occur are of the form
\[
R\,(x)=\sum(\!(\nu x)\!),\quad S(x)=\sum\left(\!\!\left(\nu x-\frac{1}{2}\right)\!\!\right), \tag*{(39)}
\]
where each sum extends over all nonnegative integers \(\nu\) less than half the denominator of \(x\). These functions have the properties
\[
\begin{aligned}
&R\,(x)=R\,(x+1)=-\,R\,(-x)\\
&S\,(x)=S\,(x+1)=-\,S\,(-x)\\
&R\,(x)-\,S\,(x)=R\,(x')-S\,(x')=\frac{1}{2}\,h\,,
\end{aligned} \tag*{(40)}
\]
where \(h\) denotes the excess of the number of positive terms \((\!(\nu x)\!)\) over the number of negative ones, and stand in the following relations to the function \(D\,(x)\). In general, by (36), we have
\[
6\,S\,(x')=D\,(2x)-2\,D\,(x)\,. \tag*{(41)}
\]

If the number \(x\) has an \textls{even} denominator \(n\), then
\[
\begin{aligned}
&R\,(x)=-\,S\,(x)=\frac{1}{4}\,h=\frac{1}{3}\,D\,(x)-\frac{1}{6}\,D\,(2\,x)\,,\\
&R\left(\frac{x}{2}\right)+R\left(\frac{x+1}{2}\right)=2\,R\,(x)\,.
\end{aligned} \tag*{(42)}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0494}{XXVIII-D}{478}\WHead{L}{478}{Explanations of the Fragments XXVIII.}}%
\Folio{R-0494}{Works\enspace / \enspace Notes by Dedekind}{rie-rest}{\PrintNumber{R-0494}{478}}%
But if the number \(x\) has an \textls{odd} denominator \(n\), then the numbers \(y\) that satisfy \(2y\equiv x\) and thus are \(\equiv\frac{1}{2}\,x\) or \(\equiv\frac{1}{2}\,(x+1)\) fall into two classes. Let those with the same denominator \(n\) be denoted by \(x_1\), and the others by \(x_2\); the latter have denominator \(2n\). Then
\[
R\,(x_2)=R\,(x)-S\,(x)=2R\,(x)-S\,(2x) \tag*{(43)}
\]
and
\[
\begin{aligned}
D\,(x)\;\; &=6R\,(x_2)-4R\,(x)-4R\,(x')\\
D\,(2x) &=6R\,(x_2)-8R\,(x)-2R\,(x')\\
D\,(x_1)\; &=6R\,(x_2)-2R\,(x)-8R\,(x')\\
D\,(x_2) &=6R\,(x_2)-2R\,(x)-2R\,(x')\,,
\end{aligned} \tag*{(44)}
\]
so that the condition above,
\[
D\,(2x)+D\,(x_1)+D\,(x_2)=3D\,(x), \tag*{(45)}
\]
is again satisfied. The agreement of the first three representations in (44) follows from the earlier properties of \(R\,(x)\), in view of the relations
\[
x_1\equiv x_2+\frac{1}{2}\equiv(2x')'\,;\quad \left(x+\frac{1}{2}\right)'\equiv(4x)'+\frac{1}{2}\,;\quad (x_2)'\equiv(x')_2\,.
\]
Conversely,
\[
\begin{aligned}
6R\,(x) &=3D\,(x)-2D\,(2x)-D\,(x_1) &&=\;\;D\,(x_2)-D\,(2x)\\
6R\,(x') &=3D\,(x)-D\,(2x)\;\,-2D\,(x_1) &&=\;\;D\,(x_2)-D\,(x_1)\\
6R\,(x_2) &=5D\,(x)-2D\,(2x)-2D\,(x_1) &&=2D\,(x_2)-D\,(x)\,.
\end{aligned} \tag*{(46)}
\]
But we must leave the derivation of these and many other relations, all closely connected with the theory of quadratic residues, for another occasion.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0495,level=1]{XXIX. A fragment on analysis situs}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0495}{XXIX}{479}\WHead{N}{}{}}%
\Folio{R-0495}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0495}{479}}%
\begin{center}
{\Large XXIX.}
\end{center}
\begin{center}
{\large Fragment on analysis situs.}
\end{center}

Two one-dimensional extents are assigned to the same group or to different groups, according as one can pass continuously into the other or not.

Any two one-dimensional extents bounded by the same pair of points together form a connected one-dimensional extent without boundary, and this can or cannot form the whole boundary of a two-dimensional extent, according as they belong to the same group or to different groups.

An interior, connected one-dimensional extent without boundary, taken once, either suffices to form the entire boundary of an interior two-dimensional extent or does not.

\WRule

Let \(a_1, a_2, \Wdots{2}, a_m\) be \(m\) interior connected \(n\)-dimensional extents without boundary which, taken once, cannot completely bound an interior \((n+1)\)-dimensional extent either singly or in combination, and let \(b_1, b_2, \Wdots{2}, b_m\) be \(m\) \(n\)-dimensional extents of the same kind, each of which, taken together with one or several of the \(a\), can completely bound an interior \((n+1)\)-dimensional extent. Then every interior connected \(n\)-dimensional extent that can form the whole boundary of an interior \((n+1)\)-dimensional extent together with the \(a\) can do so with the \(b\) as well, and conversely.

If any interior \(n\)-dimensional extent without boundary, taken together with the \(a\), forms the whole boundary of an interior \((n+1)\)-dimensional extent, then by the assumptions the \(a\) can be eliminated one after another and replaced by the \(b\).

An \(n\)-dimensional extent \(A\) is said to be transformable into another, \(B\), if \(A\) and pieces of \(B\) together can completely bound an interior \((n+1)\)-dimensional extent.

If, in the interior of a continuously extended manifold, every \(n\)-dimensional extent without boundary is bounding with the help of \(m\) fixed pieces of \(n\)-dimensional extent that do not bound on their own, then the manifold has \((m+1)\)-fold connectivity in the \(n\)th dimension.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0496}{XXIX}{480}\WHead{L}{480}{XXIX. Fragment from Analysis Situs.}}%
\Folio{R-0496}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0496}{480}}%
A continuously extended connected manifold is called simply connected if its connectivity in each dimension is simple.

A cross-cut of a continuously extended manifold \(A\) with boundary is any connected manifold \(B\) of fewer dimensions that runs through its interior and whose boundary lies wholly in the boundary of \(A\).

Every simply connected \((n-m)\)-dimensional cross-cut of an \(n\)-dimensional extent either lowers its connectivity by 1 in the \(m\)th dimension or raises it by 1 in the \((m-1)\)th dimension.

Connectivity in the \(\mu\)th dimension can change only if either nonbounding \(\mu\)-dimensional extents without boundary are turned into extents with boundary or bounding extents are turned into nonbounding ones: the former insofar as new parts are added to the boundary of a \(\mu\)-dimensional extent, the latter insofar as new parts are added to the boundary of a \((\mu+1)\)-dimensional extent.

\bigskip

\noindent\textbf{How the connectivity of the boundary \(B\) of a continuously extended manifold \(A\) depends on the connectivity of the manifold.}

The multidimensional extents without boundary that do not bound within \(B\) fall into those that do not bound within \(A\) and those that do bound within \(A\). Let us first examine how the connectivity of \(B\) is changed by a simply connected cross-cut of \(A\).

Let \(A\) be of dimension \(n\), the cross-cut \(q\) of dimension \(m\), \(a\) an envelope around a point of \(q\), of dimension \((n-1-m)\) and not intersecting \(q\), and \(p\) the boundary of \(q\).

The connectivity of \(A\) increases by 1 in dimension \((n-1-m)\) if \(a\) does not bound within \(A'\), and decreases by 1 in dimension \((n-m)\) if \(a\) bounds within \(A'\),
\begin{align*}
A'-A &= \begin{pmatrix} m+1\\ +1\end{pmatrix} \text{ if } a \text{ within } A' \text{ does not bound}\WRight{(\(\alpha\))}\\
&= \begin{pmatrix} m\\ -1\end{pmatrix} \text{ if } a \text{ within } A' \text{ bounds}\WRight{(\(\beta\))}.
\end{align*}
\hspace*{.2\linewidth}\Wrowdots{17}{.6\linewidth}\WMark{*)}\PrintNote{R-0496-1}{480}{\WMark{*)}\, There are a few more signs here in the manuscript whose meaning and connection I could not decipher.}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0497}{XXIX}{481}\WHead{R}{481}{XXIX. Fragment from Analysis Situs.}\WSig{\textsc{Riemann}'s Collected Mathematical Works.}{31}}%
\Folio{R-0497}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0497}{481}}%
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{@{}lcc@{}}
&\multicolumn{2}{c}{\text{Change}}\\
&\text{of } A &\text{of } B\\
\begin{aligned}&\text{I.}\ a\ \text{does not bound within}\ A'\\&\phantom{\text{I.}}\ a\ \text{does not bound within}\ B'\\&\phantom{\text{I.}}\ \text{hence }p\ \text{bounds within}\ B.\end{aligned} & \begin{pmatrix}m+1\\+1\end{pmatrix} & \begin{pmatrix}n-m-1&m\\+1&+1\end{pmatrix}\\[3pt]
\begin{aligned}&\text{II.}\ a\ \text{bounds within}\ A'\\&\phantom{\text{II.}}\ a\ \text{does not bound within}\ B'\\&\phantom{\text{II.}}\ \text{hence }p\ \text{bounds within}\ B.\end{aligned} & \begin{pmatrix}m\\-1\end{pmatrix} & \begin{pmatrix}n-m-1&m\\+1&+1\end{pmatrix}\\[3pt]
\begin{aligned}&\text{III.}\ a\ \text{bounds within}\ A'\\&\phantom{\text{III.}}\ a\ \text{bounds within}\ B'\\&\phantom{\text{III.}}\ \text{hence }p\ \text{does not bound within}\ B.\end{aligned} & \begin{pmatrix}m\\-1\end{pmatrix} & \begin{pmatrix}n-m&m-1\\-1&-1\end{pmatrix}
\end{array}
\]
}

\WRule

Two parts of a multidimensional extent (parts of a space) are said to be connected or to belong to one piece if a line can be drawn from an interior point of one, through the interior of the multidimensional extent (the space), to an interior point of the other.

\bigskip

\begin{center}
\textbf{Theorems from the theoria situs.}
\end{center}

(1.) A multidimensional extent of fewer than \(n-1\) dimensions cannot separate parts of an \(n\)-dimensional extent from one another. A connected \(n\)-dimensional extent either does or does not have the property of breaking up into pieces under every \((n-1)\)-dimensional cross-cut. We denote the aggregate of those with this property by \(a\).

If an \(n\)-dimensional extent in \(a\) is transformed into another by an \((n-2)\)-dimensional cross-cut, the result is connected and either belongs to \(a\) or does not.

We denote by \(a_1\) those \(n\)-dimensional extents \(a\) that every \((n-2)\)-dimensional cross-cut puts among the non-\(a\) extents.

(2.) If a multidimensional extent \(A\) is transformed into another, \(A'\), by a \(\mu\)-dimensional cross-cut, then every cross-cut of \(A\) of more than \(\mu+1\) dimensions is a cross-cut of \(A'\), and conversely.

If one of the \(n\)-dimensional extents \(a_1\) is transformed into another by an \((n-3)\)-dimensional cross-cut, the latter belongs to \(a\,(2)\), but it may or may not belong to \(a_1\).

We denote by \(a_2\) those among the \(a_1\) that every \((n-3)\)-dimensional cross-cut puts among the non-\(a_1\) extents.

Continuing in this way, we finally arrive at a category \(a_{n-2}\) of \(n\)-dimensional extents, comprising those of the \(a_{n-3}\) that every one-dimensional (linear) cross-cut transfers to the non-\(a_{n-3}\). We call these \(n\)-dimensional extents \(a_{n-2}\) simply%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0498}{XXIX}{482}\WHead{L}{482}{XXIX. Fragment from Analysis Situs.}}%
\Folio{R-0498}{Works\enspace / \enspace XXIX}{rie-rest}{\PrintNumber{R-0498}{482}}%
connected. Thus the \(n\)-dimensional extents \(a_\mu\) are simply connected insofar as we disregard cross-cuts of \(n-\mu-2\) or fewer dimensions, and are to be called simply connected up to the \((n-\mu-2)\)th dimension\WMark{*)}\PrintNote{R-0498-1}{482}{\WMark{*)}\, To agree with what follows, the \(n\)-dimensional extents \(a_\mu\) should probably be described as connected up to the \((n-\mu-1)\)th dimension.}.

An \(n\)-dimensional extent that is not simply connected up to the \((n-1)\)th dimension can be cut along an \((n-1)\)-dimensional cross-cut without breaking up into pieces. If the resulting \(n\)-dimensional extent is not simply connected up to the \((n-1)\)th dimension, it can be cut further along a similar cross-cut, and obviously this procedure can be continued as long as we have not reached one simply connected up to the \((n-1)\)th dimension. The number of cross-cuts needed to accomplish such a decomposition of the \(n\)-dimensional extent into one simply connected up to the first dimension may indeed vary with the choice of cross-cuts, but it must obviously be smallest for one kind of decomposition\WMark{**)}\PrintNote{R-0498-2}{482}{\WMark{**)}\, In connection with this fragment I should mention an\Sic{115} essay by Betti (Sopra gli spazi di un numero qualunque di dimensioni, Annali di Matematica ser. 2, vol. IV, 1871), which I did not yet know when the first edition of Riemann's Works appeared, and which contains related ideas and developments.\par \hfill W.\hspace*{.06\linewidth}}.
\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0499,level=1]{XXX. Convergence of the multiple theta series}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0499}{XXX}{483}\WHead{N}{}{}\WSig{}{31*}}%
\Folio{R-0499}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0499}{483}}%
\begin{center}
{\Large XXX.}\par\medskip
{\large Convergence of the \(p\)-fold infinite theta series.\WMark{*)}\PrintNote{R-0499-1}{483}{\WMark{*)}\, This paper and the next are taken from a course of lectures that \textls{Riemann} gave in 1861 and 1862. They were prepared from a notebook kept by G. \textls{Roch}.}}
\end{center}

The investigation of the convergence of an infinite series with positive terms can always be reduced to the investigation of a definite integral by the following theorem:

Let
\[ a_1 + a_2 + a_3 + \cdots \]
be a series with positive decreasing terms, and let \(f(x)\) be a function that decreases as \(x\) increases. Then
\[ f(\alpha) > \int\limits_{\alpha}^{\alpha+1} f(x)\,dx > f(\alpha+1), \]
and hence
\[ f(0)+f(1)+\cdots+f(n) > \int\limits_{0}^{n+1} f(x)\,dx > f(1)+f(2)+\cdots+f(n+1). \]
Thus the series
\[ f(0)+f(1)+f(2)+\cdots \]
and the integral
\[ \int\limits_{0}^{\infty} f(x)\,dx. \]
converge or diverge together. Now if \(f(n)\) is positive and \(a_n < f(n)\), the series
\[ a_1 + a_2 + a_3 + \cdots \]
will also converge whenever that integral converges. From this follows the theorem:

If \(a_n < f(x)\) whenever \(n \geqq x\), the series \(\Wsum a_n\) converges whenever the integral \(\int\limits_{0}^{\infty} f(x)\,dx\) converges.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0500}{XXX}{484}\WHead{L}{484}{XXX. Convergence of the \(p\)-fold Infinite Theta Series.}}%
\Folio{R-0500}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0500}{484}}%
Now if we put \(x = \varphi(y)\), \(f(x) = f(\varphi(y)) = F(y)\), we get
\[ \int\limits_{0}^{\infty} f(x)\,dx = \int F(y)\,\varphi'(y)\,dy. \]

Now if the two variables \(x, y\) decrease and increase together (and do so up to infinity), then under our assumptions, as \(y\) increases, \(F(y)\) will decrease and \(\varphi(y)\) will increase. The conditions for convergence found above thus become the following:

The series \(\Wsum a_n\) converges if for \(n \geqq \varphi(y)\) we have \(a_n < F(y)\), or, what comes to the same thing, if for \(a_n \geqq F(y)\) we have \(n < \varphi(y)\), and if the integral
\[ \int\limits_{b}^{\infty} F(y)\,\varphi'(y)\,dy \]
converges.

Now if \(a_n > F(y)\), then \(a_1, a_2, \Wdots{2}, a_{n-1}\) are greater too. So if \(a_{n+1} < F(y)\), then \(n\) is the number of terms of the series greater than \(F(y)\). The theorem can therefore also be put this way:

Let \(F(y), \varphi(y)\) be two functions, the first decreasing as \(y\) increases and the second increasing (to infinity), and suppose that the number of terms of a series with positive terms that are equal to or greater than \(F(y)\) is smaller than \(\varphi(y)\). Then the series converges if the integral \(\int\limits_{b}^{\infty} F(y)\,\varphi'(y)\,dy\) converges.

We now seek such functions for the \(p\)-fold infinite \(\vartheta\)-series
\[ \left(\sum_{-\infty}^{\infty}{}_{m}\right)^{p} e^{\Wsum\limits_{1}^{p}{}^{\iota}\,\Wsum\limits_{1}^{p}{}^{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} + 2\Wsum\limits_{1}^{p}{}^{\iota} m_\iota\, v_\iota}, \]
in which we may assume at first, without loss of generality, that the quantities \(a_{\iota,\iota'}\) and \(v_\iota\) are real.

The general term of this series,
\[ e^{\Wsum\limits_{1}^{p}{}^{\iota}\,\Wsum\limits_{1}^{p}{}^{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} + 2\Wsum\limits_{1}^{p}{}^{\iota} m_\iota\, v_\iota}, \]
is greater than \(e^{-h^2}\) if
\[ -\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} - 2\sum_{1}^{p}{}^{\iota} m_\iota\, v_\iota < h^2. \]
For our purpose, then, we need to determine how many combinations of the integers \(m_1, m_2, \Wdots{2}, m_p\) satisfy this inequality.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0501}{XXX}{485}\WHead{R}{485}{XXX. Convergence of the \(p\)-fold Infinite Theta Series.}}%
\Folio{R-0501}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0501}{485}}%
To that end, we first consider the multiple definite integral
\[ A = \int\int\cdots\int dx_1\,dx_2\Wdots{2}dx_p, \]
whose boundary is given by the inequality
\[ -\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota'}\Sic{116} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} < 1. \]
The integral has a finite value if and only if the homogeneous function of the second degree
\[ -\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota'}\Sic{117} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} \]
can be decomposed into a sum of \(p\) positive squares. For if
\[ -\sum\sum a_{\iota,\iota'}\,x_\iota\, x_{\iota'} = t_1^2 + t_2^2 + \cdots + t_p^2, \]
the boundary of the integral is determined by the inequality
\[ t_1^2 + t_2^2 + \cdots + t_p^2 < 1, \]
and the integral \(A\) becomes
\[ A = \int\int\cdots\int\Bigl(\sum\pm\frac{\partial x_1}{\partial t_1}\,\frac{\partial x_2}{\partial t_2}\cdots\frac{\partial x_p}{\partial t_p}\Bigr)dt_1\,dt_2\Wdots{3}dt_p. \]
The functional determinant is a finite constant, and none of the variables \(t\) can have absolute value greater than 1.

If, on the other hand, the \(t^2\) were not all positive, or if some were missing from the transformed form, then infinite values of \(t\) would also occur in the integral \(A\), and so \(A\) itself would become infinite.

Nothing in this result changes if we replace the boundary assumed above for the integral \(A\) by the following:
\[ -\sum_{\iota}\sum_{\iota'} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} - 2\sum_{\iota}\alpha_\iota\, x_\iota < 1, \]
where the \(\alpha_\iota\) are arbitrary real quantities. Now if we consider the inequality
\[ -\sum_{\iota}\sum_{\iota'} a_{\iota,\iota'}\,m_\iota\, m_{\iota'} - 2\sum_{\iota} v_\iota\, m_\iota < h^2, \]
or, on setting \(\frac{m_\iota}{h} = x_\iota\),
\[ -\sum_{\iota}\sum_{\iota'} a_{\iota,\iota'}\,x_\iota\, x_{\iota'} - 2\sum_{\iota}\frac{v_\iota}{h}\,x_\iota < 1, \]
it follows first that for each finite \(h\) only a finite number of combinations of the integers \(m_1, m_2, \Wdots{2}, m_p\) satisfy the inequality, for the \(x_\iota\) must all stay within certain finite limits%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0502}{XXX}{486}\WHead{L}{486}{XXX. Convergence of the \(p\)-fold Infinite Theta Series.}}%
\Folio{R-0502}{Works\enspace / \enspace XXX}{rie-rest}{\PrintNumber{R-0502}{486}}%
, and within such limits there are only finitely many rational numbers with a given denominator \(h\).

Let \(\mathfrak{Z}_h\), then, be the number of admissible combinations of the numbers \(m\).

If we now consider the sum over all these combinations,
\[ \sum_{m_1,\, m_2,\, \Wdots{2},\, m_p}\;\int\limits_{\frac{m_1}{h}}^{\frac{m_1+1}{h}}dx_1\;\int\limits_{\frac{m_2}{h}}^{\frac{m_2+1}{h}}dx_2\Wdots{3}\int\limits_{\frac{m_p}{h}}^{\frac{m_p+1}{h}}dx_p = \frac{\mathfrak{Z}_h}{h^p}, \]
we see that it is finite for every finite \(h\) and approaches, as \(h\) increases to infinity, the limit \(A\), which we have shown to be finite as well if the function \(-\Wsum\limits_{\iota}\Wsum\limits_{\iota'}a_{\iota,\iota'}\,x_\iota\, x_{\iota'}\) can be represented by \(p\) positive squares. If we therefore set this sum equal to \(A+k\), then \(k\) is a finite quantity that converges to 0 as \(h\) increases to infinity. Thus
\[ \mathfrak{Z}_h = (A+k)\,h^p, \]
and this is the number \(n\) of terms of the theta series that are \(> e^{-h^2}\). Consequently
\[ n < (A+K)\,h^p, \]
where \(K\) is a constant that can be given an arbitrarily small value, provided we take the \(h\) from which we start large enough. The functions \(F(y), \varphi(y)\) can therefore be taken as follows:
\[ F(y) = e^{-y^2},\quad \varphi(y) = (A+K)\,y^p, \]
and since the integral
\[ \int\limits_{b}^{\infty} e^{-y^2}(A+K)\,py^{p-1}\,dy \]
converges, so does the \(\vartheta\)-series under the stated assumption. From this we conclude: \textls{The} \(p\)\textls{-fold infinite theta series converges for all values of the variables} \(v_1, v_2, \Wdots{2}, v_p\), \textls{if the real part of the quadratic form in the exponent is essentially negative.}

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0503,level=1]{XXXI. On the theory of Abelian functions}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0503}{XXXI}{487}\WHead{N}{}{}}%
\Folio{R-0503}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0503}{487}}%
\begin{center}
{\Large XXXI.}

{\large On the theory of \textls{Abel}ian functions.}
\end{center}

Let \((e_1, e_2, \Wdots{2}, e_p)\) be a system of quantities with the property that
\[
\vartheta(e_1, e_2, \Wdots{2}, e_p) = 0.
\]
By Art. 23 of the paper on the theory of \textls{Abelian} functions (p. 134), under this assumption we can satisfy the congruence
\[
(e_1, e_2, \Wdots{2}, e_p) \equiv \left(\sum_{1}^{p-1} \alpha_1^{(\nu)}, \Wdots{3}, \sum_{1}^{p-1} \alpha_p^{(\nu)}\right) \equiv \left(-\sum_{p}^{2p-2} \alpha_1^{(\nu)}, \Wdots{2}, -\sum_{p}^{2p-2} \alpha_p^{(\nu)}\right)
\]
by means of certain points \(\eta_1, \eta_2, \Wdots{2}, \eta_{2p-2}\) linked by an equation \(\varphi = 0\). If, then, \(u_\mu\) and \(u'_\mu\) are the values that the integrals of the first kind \(u_\mu\) take for two unspecified systems of values \(s, z\) and \(s_1, z_1\), the function
\[
\vartheta(u_1 - u'_1 - e_1, \Wdots{3}, u_p - u'_p - e_p),
\]
considered as a function of \(s, z\), vanishes for \((s, z) = (s_1, z_1)\) and at the \(p - 1\) points \(\eta_1, \eta_2, \Wdots{2}, \eta_{p-1}\); considered as a function of \(s_1, z_1\), it vanishes for \((s_1, z_1) = (s, z)\) and at the points \(\eta_p, \Wdots{2}, \eta_{2p-2}\). Thus if \((f_1, f_2, \Wdots{2}, f_p)\) is a system of quantities with the same properties as \((e_1, e_2, \Wdots{2}, e_p)\), the function
\[
\frac{\vartheta(u_1 - u'_1 - e_1, \Wdots{2})\,\vartheta(u_1 - u'_1 + e_1, \Wdots{2})}{\vartheta(u_1 - u'_1 - f_1, \Wdots{2})\,\vartheta(u_1 - u'_1 + f_1, \Wdots{2})}, \tag*{(1)}
\]
which is rational both in \(s, z\) and in \(s_1, z_1\), will become infinitely large and infinitely small of the first order, each at its own system of points linked by an equation \(\varphi = 0\). It can therefore be represented in the form
\[
\frac{\displaystyle\sum_{1}^{p} c_\nu\,\varphi_\nu(s, z)\quad\sum_{1}^{p} c_\nu\,\varphi_\nu(s_1, z_1)}{\displaystyle\sum_{1}^{p} b_\nu\,\varphi_\nu(s, z)\quad\sum_{1}^{p} b_\nu\,\varphi_\nu(s_1, z_1)}, \tag*{(2)}
\]
in which the coefficients \(b, c\) are independent of \(s, z\) and \(s_1, z_1\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0504}{XXXI}{488}\WHead{L}{488}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0504}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0504}{488}}%
Now if the systems of quantities \(e, f\) have the property that
\[
\begin{aligned}
(e_1, e_2, \Wdots{2}, e_p) &\equiv (-e_1, -e_2, \Wdots{2}, -e_p)\\
(f_1, f_2, \Wdots{2}, f_p) &\equiv (-f_1, -f_2, \Wdots{2}, -f_p),
\end{aligned} \tag*{(3)}
\]
then the points at which function (1) or (2) becomes zero coincide in pairs, and so do those at which it becomes infinite, and we get a function that becomes infinitely large and infinitely small of the second order at only \(p - 1\) points in either case. It follows that the function
\[
\sqrt{\frac{\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)\qquad\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s_1, z_1)}{\sum\limits_{1}^{p} b_\nu\,\varphi_\nu(s, z)\qquad\sum\limits_{1}^{p} b_\nu\,\varphi_\nu(s_1, z_1)}}
\]
is branched like the surface \(T'\) and acquires factors that are \(= \pm 1\) on crossing the cross-cuts. The functions
\[
\sqrt{\textstyle\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)},
\]
thus determined, which become infinitely small of the first order at \(p - 1\) points, are called \textls{Abelian functions}. They arise from the functions \(\varphi\) by letting their zeros coincide in pairs and taking square roots. The number of these functions is in general finite.

For congruence (3) requires the systems of quantities \(e, f\) to be of the form
\[
\left(\varepsilon'_1\frac{\pi i}{2} + \tfrac{1}{2}\,\varepsilon_1 a_{1,1} + \Wcdots{2} + \tfrac{1}{2}\,\varepsilon_p a_{p,1}, \Wdots{4}, \varepsilon'_p\frac{\pi i}{2} + \tfrac{1}{2}\,\varepsilon_1 a_{1,p} + \Wcdots{2} + \tfrac{1}{2}\,\varepsilon_p a_{p,p}\right),
\]
where \(\varepsilon, \varepsilon'\) are integers that can be reduced to their least residues (modulo 2). A system of quantities of this kind in general satisfies the condition \(\vartheta(e_1, e_2, \Wdots{2}, e_p) = 0\) only when
\[
\varepsilon_1\varepsilon'_1 + \varepsilon_2\varepsilon'_2 + \Wcdots{2} + \varepsilon_p\varepsilon'_p \equiv 1\quad\Wmod{2}. \tag*{(4)}
\]
But there are \(2^{p-1}(2^p - 1)\) such systems of numbers \(\varepsilon, \varepsilon'\), so this is also the number of \textls{Abelian} functions in general. The array of numbers
\[
\left(\begin{array}{@{}l@{}}
\varepsilon_1, \varepsilon_2, \Wdots{2}, \varepsilon_p\\
\varepsilon'_1, \varepsilon'_2, \Wdots{2}, \varepsilon'_p
\end{array}\right)
\]
is called the \textls{characteristic} of the function
\[
\sqrt{\textstyle\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)},
\]
and
\[
\left(\sqrt{\textstyle\sum\limits_{1}^{p} c_\nu\,\varphi_\nu(s, z)}\right)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0505}{XXXI}{489}\WHead{R}{489}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0505}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0505}{489}}%
\noindent is the notation for it. The characteristic is called odd if congruence (4) holds, even otherwise. The number of even characteristics is \(2^{p-1}(2^p + 1)\), and in general no \textls{Abelian} functions correspond to them.

By the sum of two characteristics we mean the characteristic formed by adding corresponding entries; the entries can then always be reduced to 0 or 1. The sum and difference of two characteristics are therefore identical.

\WRule[.16\linewidth]

We shall first put the equation \(F(s, z) = 0\) into a symmetric form by introducing new variables. If \(p \mathrel{\overset{=}{>}} 3\), there are at least three linearly independent functions \(\varphi\), so the equation \(F(s, z) = 0\) can be transformed by introducing the variables
\[
\xi = \tfrac{\varphi_1}{\varphi_3},\quad \eta = \tfrac{\varphi_2}{\varphi_3}
\]
(provided there is no identity between them, as there is not in general).

If the functions \(\varphi_1, \varphi_2, \varphi_3\) satisfy no special conditions, then to each value of \(\xi\) there correspond \(2p - 2\) values of \(\eta\), and conversely, since each of the two functions
\[
\varphi_1 - \xi\varphi_3,\ \varphi_2 - \eta\varphi_3
\]
vanishes at \(2p - 2\) points for fixed \(\xi\) and \(\eta\), respectively. The resulting equation \(F(\xi, \eta) = 0\) is therefore of degree \(2p - 2\) in each variable. Since, moreover, this degree must be preserved under any linear substitution for \(\xi, \eta\), no term in this equation can, in \(\xi, \eta\) taken together, exceed degree \((2p - 2)\). When expressed in terms of \(\xi, \eta\), the remaining functions \(\varphi\) turn into functions in which no term can exceed degree \((2p - 5)\), as we see from the fact that \(\displaystyle\int\frac{\varphi}{\frac{\partial F}{\partial \xi}}\,d\eta\) must stay finite for infinite values of \(\xi\) and \(\eta\).

The number of constants in such a function of degree \((2p - 5)\) is \(= (p - 2)\,(2p - 3)\). If we determine \(r\) of them so that the functions \(\varphi\) also vanish at the \(r\) pairs of values \((\gamma, \delta)\) at which \(\frac{\partial F}{\partial \xi}, \frac{\partial F}{\partial \eta}\) vanish simultaneously, then \(p\) constants must remain, since there are \(p\) linearly independent integrals of the first kind. Thus%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0506}{XXXI}{490}\WHead{L}{490}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0506}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0506}{490}}%
\[
(p - 2)\,(2p - 3) = p + r,
\]
and consequently
\[
r = 2(p - 1)\,(p - 3).
\]

We arrive at the same result as follows: The function \(\frac{\partial F}{\partial \xi}\) becomes infinitely small of the first order at \((2p - 2)\,(2p - 3)\) points, and this number is \(= \mathrm{w} + 2r\) if \(\mathrm{w}\) is the number of simple branch points. On the other hand (Theory of \textls{Abel}ian functions, Art. 7, p. 113),
\[
\begin{aligned}
\mathrm{w} &= 2(n + p - 1),\quad n = 2p - 2,\\
\mathrm{w} &= 2(3p - 3),
\end{aligned}
\]
and so
\[
r = (p - 1)\,(2p - 3) - \tfrac{1}{2}\,\mathrm{w} = 2(p - 1)\,(p - 3).
\]

Now if all the functions \(\varphi\) are expressed in terms of \(\xi, \eta\), the two equations
\[
\xi = \tfrac{\varphi_1}{\varphi_3},\quad \eta = \tfrac{\varphi_2}{\varphi_3}
\]
must become identities, so
\[
\varphi_1 = \xi\varphi_3,\quad \varphi_2 = \eta\varphi_3.
\]
There must therefore be a function \(\varphi_3\) of only degree \((2p - 6)\) in \(\xi, \eta\). This function \(\varphi\) will thus vanish at \((2p - 2)\,(2p - 6) = 2r\) pairs of values of \(\xi, \eta\) satisfying the equation \(F = 0\), and can therefore be zero only at the \(r\) pairs of points \((\gamma, \delta)\).

Finally, if we introduce the new variables \(\xi = \frac{x}{z}\), \(\eta = \frac{y}{z}\) and multiply by \(z^{2p-2}\), the equation \(F = 0\) becomes a homogeneous equation of degree \(2p - 2\) in the three variables \(x, y, z\):
\[
F\overset{2p-2}{(x, y, z)} = 0.
\]

\WRule[.16\linewidth]

As we have seen, among the functions \(\varphi\) there is one of order \((2p - 6)\) in \(\xi, \eta\). If we denote it by \(\psi\), then \(\frac{\varphi}{\psi}\) is a function that is always finite for finite \(\xi, \eta\) and becomes infinite of the first order for infinite \(\xi\) and \(\eta\). Conversely, every function with these properties can be represented in the form \(\frac{\varphi}{\psi}\). (Theory of Abelian functions, Art. 10, p. 118.)

Functions that remain finite for finite values of \(\xi, \eta\) and%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0507}{XXXI}{491}\WHead{R}{491}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0507}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0507}{491}}%
become infinite of the second order for infinite \(\xi, \eta\) can be represented in the form
\[
\frac{f(\xi,\eta)}{\psi},
\]
where \(f(\xi, \eta)\) is a polynomial of degree \((2p-4)\) in \(\xi, \eta\) that must vanish at the \(r\) pairs of values \(\gamma, \delta\). The function \(f(\xi, \eta)\) contains
\[
(p-1)(2p-3)-r=3p-3
\]
constants and can therefore represent any function with these properties (Abel’sche Functionen, Art. 5, p. 107). Apart from the \(r\) pairs of values \(\gamma, \delta\), the function \(f(\xi, \eta)\) becomes infinitely small of the first order at \(4p-4\) points.

These functions include every function of the second degree in the \(p-1\) variables \(\frac{\varphi}{\psi}\); such a function contains \(\frac{p\cdot p+1}{2}\) constants. But since the general function \(\frac{f}{\psi}\) contains only \(3p-3\) constants, there must be
\[
\frac{p\cdot p+1}{2}-3p+3=\frac{p-2\pdot p-3}{2}
\]
equations of the second degree among the \(p-1\) variables \(\frac{\varphi}{\psi}\), or, what comes to the same thing, there must be \(\frac{p-2\pdot p-3}{2}\) \textls{homogeneous} equations of the second degree among the \(p\) functions \(\varphi\).\WMark{*)}\PrintNote{R-0507-1}{491}{\WMark{*)}\, This section was added only in the new edition.}

\WRule

In the case \(p=3\) the equation \(F(\xi,\eta)=0\) or \(F(x,y,z)=0\) is of the fourth degree; \(r=0\), and the function \(\psi\) reduces to a constant. None of the functions \(\varphi\) can exceed the first degree, and the general expression for these functions is
\[
\varphi=c\xi+c'\eta+c'',
\]
or, where only the ratios of such functions matter,
\[
\varphi=cx+c'y+c''z,
\]
where \(c, c', c''\) are constants. Each function \(\varphi\) becomes infinitely small of the first order at four points, and there are 28 such functions whose zeros coincide in pairs. Their square roots are the \textls{Abelian} functions, and we have to investigate how the characteristics correspond to these 28 functions.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0508}{XXXI}{492}\WHead{L}{492}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0508}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0508}{492}}%
If we introduce as variables \(x, y, z\) three such functions \(\varphi\) that twice become infinitely small of the second order, so that \(\sqrt{x}, \sqrt{y}, \sqrt{z}\) are \textls{Abelian} functions, the resulting equation \(F(x,y,z)=0\) has the property of becoming a perfect square when we set \(x\) or \(y\) or \(z=0\). Let, then,
\[
\begin{array}{l}
\text{for } x=0\,:\,F=(y-\alpha z)^2(y-\alpha'z)^2\\
\text{for } y=0\,:\,F=(z-\beta x)^2(z-\beta'x)^2\\
\text{for } z=0\,:\,F=(x-\gamma y)^2(x-\gamma'y)^2.
\end{array}
\]
Now if \(a, b, c\) are the coefficients of \(x^4, y^4, z^4\) in \(F(x, y, z)\), we have
\[
\alpha\alpha'=\pm\sqrt{\frac{c}{b}},\quad \beta\beta'=\pm\sqrt{\frac{a}{c}},\quad \gamma\gamma'=\pm\sqrt{\frac{b}{a}},
\]
and consequently
\[
\alpha\alpha'\beta\beta'\gamma\gamma'=\pm1. \tag*{(5)}
\]

So if we know the quantities \(\alpha, \alpha', \beta, \beta', \gamma, \gamma'\), we can form all the terms of the function \(F(x, y, z)\) that do not contain the product \(xyz\), and apart from these \(F\) contains only one more term \(xyzt\), where \(t\) is a homogeneous linear function of \(x,y,z\).

Now if the upper sign holds in equation (5), the first part of \(F\) can always be written as the square of a homogeneous function \(f\) of the second degree in \(x, y, z\). For if we put
\[
f=a_{1,1}x^2+a_{2,2}y^2+a_{3,3}z^2+2a_{2,3}yz+2a_{3,1}zx+2a_{1,2}xy,
\]
the equations for determining the coefficients \(a_{i,k}\) are
\[
\begin{array}{r@{}l@{\qquad}r@{}l}
\alpha\alpha' & {}=\dfrac{a_{3,3}}{a_{2,2}}, & \alpha+\alpha' & {}=-2\,\dfrac{a_{2,3}}{a_{2,2}},\\[2ex]
\beta\beta' & {}=\dfrac{a_{1,1}}{a_{3,3}}, & \beta+\beta' & {}=-2\,\dfrac{a_{3,1}}{a_{3,3}},\\[2ex]
\gamma\gamma' & {}=\dfrac{a_{2,2}}{a_{1,1}}, & \gamma+\gamma' & {}=-2\,\dfrac{a_{1,2}}{a_{1,1}},
\end{array}
\]
and these can always be satisfied if \(\alpha\alpha'\beta\beta'\gamma\gamma'=1\). Under this assumption, then, \(F=0\) becomes
\[
f^2-xyzt=0. \tag*{(6)}
\]
If we set \(t=0\), then \(f^2=0\) again gives two pairs of equal roots, and so \(\sqrt{t}\) too is an \textls{Abelian} function, of such a kind that \(\sqrt{xyzt}\) is a rational function of \(x,y,z\). If, then, \((a)\) \((b)\) \((c)\) \((d)\) are the characteristics of \(\sqrt{x}, \sqrt{y}, \sqrt{z}, \sqrt{t}\), we must have
\[
(a+b+c+d)=\left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&0&0\\0&0&0\end{array}\right)
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0509}{XXXI}{493}\WHead{R}{493}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0509}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0509}{493}}%
\noindent or
\[
(d)=(a+b+c).
\]
The sum of the characteristics of the three functions \(\sqrt{x}, \sqrt{y}, \sqrt{z}\) must therefore be an odd characteristic.

Conversely, if this assumption holds and \(\sqrt{t}\) is the \textls{Abelian} function belonging to the characteristic \((a+b+c)\), then \(\sqrt{xyzt}\) is a function that varies continuously on crossing the cross-cuts and can therefore be expressed rationally in terms of \(x, y, z\). But this function cannot exceed the second degree, so under this assumption too we always get an equation of the form (6). This equation cannot hold identically if \(\sqrt{x}, \sqrt{y}, \sqrt{z}, \sqrt{t}\) are distinct \textls{Abelian} functions.

Since there are 28 \textls{Abelian} functions, the equation \(F=0\) can be put in the form (6) in several ways. Let us first investigate whether the pair of \textls{Abelian} functions \(\sqrt{z}, \sqrt{t}\) can be replaced by another pair \(\sqrt{p}, \sqrt{q}\).

Suppose, then, that by introducing \(x, y, p, q\) we bring \(F=0\) into the form
\[
\psi^2-xypq=0.
\]
Then, if we choose a constant factor suitably, the identity
\[
f^2-xyzt=\psi^2-xypq
\]
must hold, or
\[
(f-\psi)(f+\psi)=xy(zt-pq).
\]

Thus \(f-\psi\) or \(f+\psi\) must be divisible by \(xy\) and, since both are of the second degree, can differ from it only by a constant factor. Let, then,
\[
\begin{gathered}
\psi-f=\alpha xy,\\
\alpha(\psi+f)=-zt+pq,
\end{gathered}
\tag*{(7)}
\]
from which we get
\[
\begin{gathered}
\psi=\alpha xy+f,\\
2\alpha f+\alpha^2xy+zt=pq.
\end{gathered}
\tag*{(8)}
\]

The left-hand side of the latter equation must therefore split into two linear factors. If we imagine this function expanded in the form
\[
a_{1,1}x^2+a_{2,2}y^2+a_{3,3}z^2+2a_{2,3}yz+2a_{3,1}zx+2a_{1,2}xy,
\]
the coefficients \(a_{i,k}\) are functions of the second degree in \(\alpha\). But since the determinant
\[
\sum\pm a_{1,1}a_{2,2}a_{3,3}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0510}{XXXI}{494}\WHead{L}{494}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0510}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0510}{494}}%
\noindent must vanish, we get an equation of the sixth degree for \(\alpha\), which is easily seen to have the roots \(\alpha=0\) and \(\alpha=\infty\), corresponding to the two factorizations \(zt\) and \(xy\).

This leaves an equation of the fourth degree whose roots give four pairs of functions \(p, q\) with the required property.

From the second equation (8), with the help of (6), it also follows that
\[
pqzt=z^2t^2+2\alpha fzt+\alpha^2f^2=(zt+\alpha f)^2,
\]
so that we can put the equation \(F=0\) in the desired form by means of the functions \(p, q, z, t\) as well. Thus, starting from any two \textls{Abelian} functions \(\sqrt{x}, \sqrt{y}\), we get 6 pairs of such functions:
\[
\sqrt{xy},\ \sqrt{zt},\ \sqrt{p_1q_1},\ \sqrt{p_2q_2},\ \sqrt{p_3q_3},\ \sqrt{p_4q_4},
\]
with the property that any two of them put the equation \(F=0\) in the form
\[
f^2-xyzt=0.
\]
These 6 functions must acquire the same factors on crossing the cross-cuts, for otherwise the product of two of them could not be rational. We call 6 such products, each of two \textls{Abelian} functions, \textls{members of the same group}. Since the systems of factors at the cross-cuts for products of \textls{Abelian} functions are determined by the sums of the characteristics, it follows that the characteristics of all the pairs in a group must give the same sum, which is called the \textls{group characteristic}.

Equations (8) and (6) also give
\[
2f=\frac{pq-zt}{\alpha}-\alpha xy=2\sqrt{xy}\,\sqrt{zt},
\]
from which we get
\[
pq=\alpha^2xy+2\alpha\sqrt{xy}\sqrt{zt}+zt,
\]
or
\[
\sqrt{pq}=\sqrt{zt}+\alpha\sqrt{xy}. \tag*{(9)}
\]
We can conclude from this that every product in a group can be expressed linearly in terms of two products of the same group.

If we arrange all 28 \textls{Abelian} functions in pairs, we get \(\frac{28\pdot 27}{2}=6\pdot 63\) pairs, which fall into 63 groups of 6 each. Any of the 63 characteristics other than \(\left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&0&0\\0&0&0\end{array}\right)\) can be a group characteristic.

To get the characteristics of the 6 pairs in a group, then, we must decompose the group characteristic in question in 6 ways into%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0511}{XXXI}{495}\WHead{R}{495}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0511}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0511}{495}}%
two odd characteristics. Take as an example the group with group characteristic \(\binom{0\,0\,1}{0\,0\,0}\):
\begin{multline*}
\binom{0\,0\,1}{0\,0\,0}=\binom{1\,0\,1}{1\,0\,0}+\binom{1\,0\,0}{1\,0\,0}=\binom{0\,1\,1}{0\,1\,0}+\binom{0\,1\,0}{0\,1\,0}=\binom{1\,1\,1}{1\,0\,0}+\binom{1\,1\,0}{1\,0\,0}\\
=\binom{1\,1\,1}{0\,1\,0}+\binom{1\,1\,0}{0\,1\,0}=\binom{0\,1\,1}{1\,1\,0}+\binom{0\,1\,0}{1\,1\,0}=\binom{1\,0\,1}{1\,1\,0}+\binom{1\,0\,0}{1\,1\,0}.
\end{multline*}

If three pairs of \textls{Abelian} functions are known, we get the remaining pairs of the same group by solving a cubic equation, and with their help we can determine all the other \textls{Abelian} functions together with their characteristics.

To carry this out, we assume that \(\sqrt{x\xi}\), \(\sqrt{y\eta}\), \(\sqrt{z\zeta}\) are three pairs in a group, so that \(\xi\), \(\eta\), \(\zeta\) are given as homogeneous linear functions of \(x\), \(y\), \(z\).

By choosing the constant factors suitably, we can put equation (9) in the form
\[
\sqrt{x\xi}+\sqrt{y\eta}+\sqrt{z\zeta}=0, \tag*{(10)}
\]
from which we get
\[
z\zeta=x\xi+y\eta+2\sqrt{x\xi y\eta},
\]
or
\[
4x\xi y\eta=(z\zeta-x\xi-y\eta)^2, \tag*{(11)}
\]
so that
\[
f=z\zeta-x\xi-y\eta. \tag*{(12)}
\]

To find all the pairs belonging to the group \(\sqrt{x\xi}\), \(\sqrt{y\eta}\), we have, by what was said above, to solve a quartic equation, but one of its roots, corresponding to the pair \(\sqrt{z\zeta}\), is already known. The calculation is therefore more symmetric if we first look for the pairs in the group \(\sqrt{x\eta}\), to which the pair \(\sqrt{y\xi}\) also belongs.

If \(\sqrt{pq}\) is another, as yet unknown, pair in this group, then along with equation (11) we have an equation identical to it,
\[
4y\xi pq=\varphi^2, \tag*{(13)}
\]
if, by (8),
\[
\varphi=-\Sic{118}f+2\lambda y\xi,
\]
where \(\lambda\) is a constant still to be found. From this, using (11) and (12), we get
\[
\varphi^2=4\lambda y\xi\Bigl(x\xi+y\eta-z\zeta+\frac{x\eta}{\lambda}+\lambda y\xi\Bigr),
\]
and so, apart from the factor \(\lambda\),
\begin{align*}
pq&=x\xi+y\eta-z\zeta+\frac{x\eta}{\lambda}+\lambda y\xi\\
&=\Bigl(\xi+\frac{\eta}{\lambda}\Bigr)(x+\lambda y)-z\zeta.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0512}{XXXI}{496}\WHead{L}{496}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0512}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0512}{496}}%
\noindent For \(x+\lambda y=0\) and \(z=0\), one of the two functions \(p\), \(q\), say \(p\), must vanish. It follows, with \(\mu\) denoting another unknown coefficient, that
\begin{align*}
p&=x+\lambda y+\mu z, \tag*{(14)}\\
pq&=p\Bigl(\xi+\frac{\eta}{\lambda}\Bigr)-\mu z\Bigl(\xi+\frac{\eta}{\lambda}+\frac{\zeta}{\mu}\Bigr),
\end{align*}
and then, since \(p\) and \(z\) are not identical,
\[
\xi+\frac{\eta}{\lambda}+\frac{\zeta}{\mu}=-a^2p. \tag*{(15)}
\]
Thus, with the help of (13),
\[
ax+a\lambda y+a\mu z+\frac{\xi}{a}+\frac{\eta}{\lambda a}+\frac{\zeta}{\mu a}=0,
\]
or, if we replace \(\lambda a\), \(\mu a\) by \(b\), \(c\),
\[
ax+by+cz+\frac{\xi}{a}+\frac{\eta}{b}+\frac{\zeta}{c}=0. \tag*{(16)}
\]
Since a constant factor in \(p\) and \(q\) does not matter, we then get
\begin{align*}
p&=ax+by+cz=-\Bigl(\frac{\xi}{a}+\frac{\eta}{b}+\frac{\zeta}{c}\Bigr),\\
q&=\frac{\xi}{a}+\frac{\eta}{b}+cz=-\Bigl(ax+by+\frac{\zeta}{c}\Bigr).
\end{align*}
Since there are four pairs \(p\), \(q\), it must be possible to determine four systems \(a\), \(b\), \(c\).

To find them, note that three homogeneous linear equations hold among the 6 functions \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\); we denote them by \(u_1=0\), \(u_2=0\), \(u_3=0\). With the undetermined coefficients \(l_1\), \(l_2\), \(l_3\) we form from them a linear combination:
\[
l_1u_1+l_2u_2+l_3u_3=\alpha x+\beta y+\gamma z+\alpha'\xi+\beta'\eta+\gamma'\zeta=0,
\]
in which \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are homogeneous linear expressions in \(l_1\), \(l_2\), \(l_3\). This relation will have the form (16) if the conditions
\[
\alpha\alpha'=\beta\beta'=\gamma\gamma',
\]
are satisfied, which gives four systems of values for the ratios \(l_1:l_2:l_3\).

The most elegant way to proceed is to take the functions \(\xi\), \(\eta\), \(\zeta\) as given by three equations of the form
\begin{align*}
x+y+z+\xi+\eta+\zeta&=0,\\
\alpha x+\beta y+\gamma z+\frac{\xi}{\alpha}+\frac{\eta}{\beta}+\frac{\zeta}{\gamma}&=0, \tag*{(17)}\\
\alpha'x+\beta'y+\gamma'z+\frac{\xi}{\alpha'}+\frac{\eta}{\beta'}+\frac{\zeta}{\gamma'}&=0.
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0513}{XXXI}{497}\WHead{R}{497}{XXXI. On the Theory of Abelian Functions.}\WSig{\textsc{Riemann}’s Collected Mathematical Works.}{32}}%
\Folio{R-0513}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0513}{497}}%
\noindent We can give the coefficients in the first of these equations the value 1 by attaching constant factors to \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\), while at the same time equation (10) keeps its form.

A fourth equation of the same form must follow identically from equations (17):
\[
\alpha''x+\beta''y+\gamma''z+\frac{\xi}{\alpha''}+\frac{\eta}{\beta''}+\frac{\zeta}{\gamma''}=0. \tag*{(18)}
\]
To find \(\alpha''\), \(\beta''\), \(\gamma''\), then, we have to determine the coefficients \(\lambda\), \(\lambda'\), \(\lambda''\) from the following equations:
\begin{align*}
\lambda''\alpha''&=\lambda'\alpha'+\lambda\alpha+1, & \frac{\lambda''}{\alpha''}&=\frac{\lambda'}{\alpha'}+\frac{\lambda}{\alpha}+1,\\
\lambda''\beta''&=\lambda'\beta'+\lambda\beta+1, & \frac{\lambda''}{\beta''}&=\frac{\lambda'}{\beta'}+\frac{\lambda}{\beta}+1, \tag*{(19)}\\
\lambda''\gamma''&=\lambda'\gamma'+\lambda\gamma+1, & \frac{\lambda''}{\gamma''}&=\frac{\lambda'}{\gamma'}+\frac{\lambda}{\gamma}+1.
\end{align*}
Multiplying corresponding equations in pairs gives
\begin{align*}
\lambda''^2&=\lambda'^2+\lambda^2+\lambda\lambda'\Bigl(\frac{\alpha}{\alpha'}+\frac{\alpha'}{\alpha}\Bigr)+\lambda\Bigl(\alpha+\frac{1}{\alpha}\Bigr)+\lambda'\Bigl(\alpha'+\frac{1}{\alpha'}\Bigr)+1,\\
\lambda''^2&=\lambda'^2+\lambda^2+\lambda\lambda'\Bigl(\frac{\beta}{\beta'}+\frac{\beta'}{\beta}\Bigr)+\lambda\Bigl(\beta+\frac{1}{\beta}\Bigr)+\lambda'\Bigl(\beta'+\frac{1}{\beta'}\Bigr)+1, \tag*{(20)}\\
\lambda''^2&=\lambda'^2+\lambda^2+\lambda\lambda'\Bigl(\frac{\gamma}{\gamma'}+\frac{\gamma'}{\gamma}\Bigr)+\lambda\Bigl(\gamma+\frac{1}{\gamma}\Bigr)+\lambda'\Bigl(\gamma'+\frac{1}{\gamma'}\Bigr)+1.
\end{align*}
If we eliminate \(\lambda''\) from pairs of these equations, we get the following two linear equations for \(\frac{1}{\lambda}\), \(\frac{1}{\lambda'}\):
\begin{align*}
0&=\frac{1}{\lambda'}\Bigl(\alpha+\frac{1}{\alpha}-\beta-\frac{1}{\beta}\Bigr)+\frac{1}{\lambda}\Bigl(\alpha'+\frac{1}{\alpha'}-\beta'-\frac{1}{\beta'}\Bigr)\\
&\qquad\qquad\qquad\qquad+\Bigl(\frac{\alpha'}{\alpha}+\frac{\alpha}{\alpha'}-\frac{\beta'}{\beta}-\frac{\beta}{\beta'}\Bigr),\\
0&=\frac{1}{\lambda'}\Bigl(\alpha+\frac{1}{\alpha}-\gamma-\frac{1}{\gamma}\Bigr)+\frac{1}{\lambda}\Bigl(\alpha'+\frac{1}{\alpha'}-\gamma'-\frac{1}{\gamma'}\Bigr)\\
&\qquad\qquad\qquad\qquad+\Bigl(\frac{\alpha'}{\alpha}+\frac{\alpha}{\alpha'}-\frac{\gamma'}{\gamma}-\frac{\gamma}{\gamma'}\Bigr).
\end{align*}
From these we can calculate \(\lambda\), \(\lambda'\) uniquely.

One of equations (20) gives \(\lambda''\) up to sign, and finally (19) gives \(\alpha''\), \(\beta''\), \(\gamma''\) as well, up to a sign common to them all, which by the nature of the matter remains undetermined\WMark{*)}\PrintNote{R-0513-1}{497}{\WMark{*)}\, If we put, for short, \[ \begin{vmatrix}1, & 1, & 1\\ \alpha, & \beta, & \gamma\\ \alpha', & \beta', & \gamma'\end{vmatrix}=(\alpha,\ \beta,\ \gamma),\qquad \begin{vmatrix}1, & 1, & 1\\[2pt] \frac{1}{\alpha}, & \beta, & \gamma\\[2pt] \frac{1}{\alpha'}, & \beta', & \gamma'\end{vmatrix}=\Bigl(\frac{1}{\alpha},\ \beta,\ \gamma\Bigr)\ \text{etc.}, \] we can determine \(\alpha''\), \(\beta''\), \(\gamma''\) from the equations \begin{align*} \alpha\alpha'\alpha''\pdot\beta\beta'\beta''&=(\alpha,\ \beta,\ \gamma)\Bigl(\alpha,\ \beta,\ \frac{1}{\gamma}\Bigr):\Bigl(\frac{1}{\alpha},\ \frac{1}{\beta}, \gamma\Bigr)\Bigl(\frac{1}{\alpha},\ \frac{1}{\beta}, \frac{1}{\gamma}\Bigr)\\ \alpha\alpha'\alpha'':\beta\beta'\beta''&=\Bigl(\alpha,\ \frac{1}{\beta},\ \gamma\Bigr)\Bigl(\alpha,\ \frac{1}{\beta},\ \frac{1}{\gamma}\Bigr):\Bigl(\frac{1}{\alpha},\ \beta,\ \gamma\Bigr)\Bigl(\frac{1}{\alpha},\ \beta,\ \frac{1}{\gamma}\Bigr) \end{align*} and the analogous equations.}.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0514}{XXXI}{498}\WHead{L}{498}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0514}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0514}{498}}%
Once we have found \(\alpha''\), \(\beta''\), \(\gamma''\) in this way, we get the following four pairs of \textls{Abelian} functions in the group \(\sqrt{x\eta}\), \(\sqrt{y\xi}\):
\[
\begin{array}{ll}
\sqrt{x+y+z}, & \sqrt{\xi+\eta+z}\\[6pt]
\sqrt{\alpha x+\beta y+\gamma z}, & \sqrt{\frac{\xi}{\alpha}+\frac{\eta}{\beta}+\gamma z}\\[6pt]
\sqrt{\alpha'x+\beta'y+\gamma'z}, & \sqrt{\frac{\xi}{\alpha'}+\frac{\eta}{\beta'}+\gamma'z}\\[6pt]
\sqrt{\alpha''x+\beta''y+\gamma''z}, & \sqrt{\frac{\xi}{\alpha''}+\frac{\eta}{\beta''}+\gamma''z}.
\end{array}
\]
In the same way we find, in the group \(\sqrt{x\zeta}\), \(\sqrt{z\xi}\), the pairs
\[
\begin{array}{ll}
\sqrt{x+y+z}, & \sqrt{\xi+y+\zeta}\\[6pt]
\sqrt{\alpha x+\beta y+\gamma z}, & \sqrt{\frac{\xi}{\alpha}+\beta y+\frac{\zeta}{\gamma}}\\[6pt]
\sqrt{\alpha'x+\beta'y+\gamma'z}, & \sqrt{\frac{\xi}{\alpha'}+\beta'y+\frac{\zeta}{\gamma'}}\\[6pt]
\sqrt{\alpha''x+\beta''y+\gamma''z}, & \sqrt{\frac{\xi}{\alpha''}+\beta''y+\frac{\zeta}{\gamma''}},
\end{array}
\]
and in the group \(\sqrt{y\zeta}\), \(\sqrt{z\eta}\), the pairs
\[
\begin{array}{ll}
\sqrt{x+y+z}, & \sqrt{x+\eta+\zeta}\\[6pt]
\sqrt{\alpha x+\beta y+\gamma z}, & \sqrt{\alpha x+\frac{\eta}{\beta}+\frac{\zeta}{\gamma}}\\[6pt]
\sqrt{\alpha'x+\beta'y+\gamma'z}, & \sqrt{\alpha'x+\frac{\eta}{\beta'}+\frac{\zeta}{\gamma'}}\\[6pt]
\sqrt{\alpha''x+\beta''y+\gamma''z}, & \sqrt{\alpha''x+\frac{\eta}{\beta''}+\frac{\zeta}{\gamma''}},
\end{array}
\]
so that 16 more \textls{Abelian} functions are determined besides the 6 given. To find their characteristics, we need only notice that the three groups considered here have four \textls{Abelian} functions in common. If we form the corresponding groups of characteristics, then, these must have four characteristics in common, and we may assign them to the functions
\[
\sqrt{x+y+z},\ \sqrt{\alpha x+\beta y+\gamma z},\ \sqrt{\alpha'x+\beta'y+\gamma'z},\ \sqrt{\alpha''x+\beta''y+\gamma''z}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0515}{XXXI}{499}\WHead{R}{499}{XXXI. On the Theory of Abelian Functions.}\WSig{}{32*}}%
\Folio{R-0515}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0515}{499}}%
\noindent in any order. This completely determines the characteristics of the other \textls{Abelian} functions, since they must be paired with these in the three groups in the same way as the corresponding \textls{Abelian} functions. These characteristics can be represented symmetrically as follows.

Let the characteristics of the groups \(\sqrt{y\zeta}\), \(\sqrt{z\xi}\), \(\sqrt{x\eta}\) be denoted by \((p)\), \((q)\), \((r)\), respectively, and let \((d)\), \((e)\), \((f)\), \((g)\) denote the characteristics of the four functions
\[
\sqrt{x+y+z},\ \sqrt{\alpha x+\beta y+\gamma z},\ \sqrt{\alpha' x+\beta' y+\gamma' z},\ \sqrt{\alpha'' x+\beta'' y+\gamma'' z},
\]
and \((n+p)\) that of \(\sqrt{x}\). This gives the following expressions for the characteristics:
\[
\begin{array}{@{}l@{}}
\begin{array}{@{}l@{\;}l@{\;}l@{}}
(\sqrt{x}) = (n+p), \qquad & (\sqrt{y}) = (n+q), \qquad & (\sqrt{z}) = (n+r)\\
(\sqrt{\xi}) = (n+q+r), & (\sqrt{\eta}) = (n+r+p), & (\sqrt{\zeta}) = (n+p+q)
\end{array}\\[1.5ex]
\quad\begin{array}{@{}l@{\;}l@{\qquad}l@{\;}l@{}}
(\sqrt{x+y+z}) & {}= (d), & (\sqrt{x+\eta+\zeta}) & {}= (p+d),\\[1.5ex]
(\sqrt{\alpha x+\beta y+\gamma z}) & {}= (e), & \left(\sqrt{\alpha x+\frac{\eta}{\beta}+\frac{\zeta}{\gamma}}\right) & {}= (p+e)\\[1.5ex]
(\sqrt{\alpha' x+\beta' y+\gamma' z}) & {}= (f), & \left(\sqrt{\alpha' x+\frac{\eta}{\beta'}+\frac{\zeta}{\gamma'}}\right) & {}= (p+f),\\[1.5ex]
(\sqrt{\alpha'' x+\beta'' y+\gamma'' z}) & {}= (g), & \left(\sqrt{\alpha'' x+\frac{\eta}{\beta''}+\frac{\zeta}{\gamma''}}\right) & {}= (p+g),
\end{array}\\[3ex]
\quad\begin{array}{@{}l@{\;}l@{\;}l@{\;}l@{}}
(\sqrt{\xi+y+\zeta}) & {}= (q+d), & (\sqrt{\xi+\eta+z}) & {}= (r+d),\\[1ex]
\left(\sqrt{\frac{\xi}{\alpha}+\beta y+\frac{\zeta}{\gamma}}\right) & {}= (q+e), & \left(\sqrt{\frac{\xi}{\alpha}+\frac{\eta}{\beta}+\gamma z}\right) & {}= (r+e),\\[1ex]
\left(\sqrt{\frac{\xi}{\alpha'}+\beta' y+\frac{\zeta}{\gamma'}}\right) & {}= (q+f), & \left(\sqrt{\frac{\xi}{\alpha'}+\frac{\eta}{\beta'}+\gamma' z}\right) & {}= (r+f),\\[1ex]
\left(\sqrt{\frac{\xi}{\alpha''}+\beta'' y+\frac{\zeta}{\gamma''}}\right) & {}= (q+g), & \left(\sqrt{\frac{\xi}{\alpha''}+\frac{\eta}{\beta''}+\gamma'' z}\right) & {}= (r+g).
\end{array}
\end{array}
\tag*{(21)}
\]

Suppose, for example, that
\[
\begin{array}{@{}l@{\qquad}l@{\qquad}l@{}}
(\sqrt{x}) = \begin{pmatrix}1\,0\,1\\1\,0\,0\end{pmatrix}, & (\sqrt{y}) = \begin{pmatrix}1\,1\,1\\1\,0\,0\end{pmatrix}, & (\sqrt{z}) = \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix},\\[2ex]
(\sqrt{\xi}) = \begin{pmatrix}1\,0\,0\\1\,0\,0\end{pmatrix}, & (\sqrt{\eta}) = \begin{pmatrix}1\,1\,0\\1\,0\,0\end{pmatrix}, & (\sqrt{\zeta}) = \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix}.
\end{array}
\]
This is permissible because on this assignment \(\sqrt{x\xi}\), \(\sqrt{y\eta}\), \(\sqrt{z\zeta}\) belong to the same group \(\left(\begin{smallmatrix}0\,0\,1\\0\,0\,0\end{smallmatrix}\right)\). Then
\[
(p) = \begin{pmatrix}0\,1\,1\\0\,1\,0\end{pmatrix},\quad (q) = \begin{pmatrix}0\,0\,1\\0\,1\,0\end{pmatrix},\quad (r) = \begin{pmatrix}0\,1\,1\\0\,0\,0\end{pmatrix},\quad (n) = \begin{pmatrix}1\,1\,0\\1\,1\,0\end{pmatrix}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0516}{XXXI}{500}\WHead{L}{500}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0516}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0516}{500}}%
The complete groups \((p)\), \((q)\) are
\[
\begin{aligned}
\begin{pmatrix}0\,1\,1\\0\,1\,0\end{pmatrix} &= \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,1\,1\\1\,0\,0\end{pmatrix} = \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,1\,0\\1\,0\,0\end{pmatrix} = \begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}0\,0\,1\\0\,0\,1\end{pmatrix}\\
&= \begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}1\,0\,1\\0\,0\,1\end{pmatrix} = \begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix} + \begin{pmatrix}1\,0\,0\\1\,0\,1\end{pmatrix} = \begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix} + \begin{pmatrix}0\,0\,1\\1\,0\,1\end{pmatrix},\\
\begin{pmatrix}0\,0\,1\\0\,1\,0\end{pmatrix} &= \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,0\,1\\1\,0\,0\end{pmatrix} = \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix} + \begin{pmatrix}1\,0\,0\\1\,0\,0\end{pmatrix} = \begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}0\,1\,1\\0\,0\,1\end{pmatrix}\\
&= \begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix} + \begin{pmatrix}1\,1\,1\\0\,0\,1\end{pmatrix} = \begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix} + \begin{pmatrix}1\,1\,0\\1\,0\,1\end{pmatrix} = \begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix} + \begin{pmatrix}0\,1\,1\\1\,0\,1\end{pmatrix},
\end{aligned}
\]
from which we find
\[
(d) = \begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix},\quad (e) = \begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix},\quad (f) = \begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix},\quad (g) = \begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix}.
\]
In the same order as in (21), the characteristics of the functions listed there are
\[
\begin{gathered}
\begin{pmatrix}1\,0\,1\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,1\,1\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,0\,1\\1\,1\,0\end{pmatrix},\\[1ex]
\begin{pmatrix}1\,0\,0\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,1\,0\\1\,0\,0\end{pmatrix}, \begin{pmatrix}1\,0\,0\\1\,1\,0\end{pmatrix},\\[1ex]
\begin{pmatrix}0\,1\,0\\0\,1\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}0\,1\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\0\,1\,1\end{pmatrix},\\[1ex]
\begin{pmatrix}1\,1\,0\\0\,1\,1\end{pmatrix}, \begin{pmatrix}1\,0\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}1\,1\,1\\0\,0\,1\end{pmatrix}, \begin{pmatrix}1\,0\,1\\0\,1\,1\end{pmatrix},\\[1ex]
\begin{pmatrix}1\,1\,1\\1\,1\,1\end{pmatrix}, \begin{pmatrix}1\,0\,0\\1\,0\,1\end{pmatrix}, \begin{pmatrix}1\,1\,0\\1\,0\,1\end{pmatrix}, \begin{pmatrix}1\,0\,0\\1\,1\,1\end{pmatrix},\\[1ex]
\begin{pmatrix}0\,1\,0\\1\,1\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\1\,0\,1\end{pmatrix}, \begin{pmatrix}0\,1\,1\\1\,0\,1\end{pmatrix}, \begin{pmatrix}0\,0\,1\\1\,1\,1\end{pmatrix}.
\end{gathered}
\]

Now for three \textls{Abelian} functions in a group, no two of which belong to one pair, we have the theorem that the sum of their characteristics is always an even characteristic. For if, for example, we consider the three functions \(\sqrt{x}\), \(\sqrt{y}\), \(\sqrt{z}\) and express \(\xi\), \(\eta\), \(\zeta\) linearly in terms of \(x\), \(y\), \(z\), then equation (10) can be taken in the form
\[
\sqrt{x(ax+by+cz)}+\sqrt{y(a' x+b' y+c' z)}+\sqrt{z(a'' x+b'' y+c'' z)} = 0.
\]
If we set \(x = 0\), \(y = 0\), \(z = 0\) in turn, we get as the products of the roots of the quadratic equations for the ratio of the other two variables the values
\[
-\frac{c''}{b'},\quad -\frac{a}{c''},\quad -\frac{b'}{a},
\]
whose product is \(= - 1\). But according to pp. 492, 493, this is the criterion that the sum of the characteristics of the functions \(\sqrt{x}\), \(\sqrt{y}\), \(\sqrt{z}\) be an even characteristic.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0517}{XXXI}{501}\WHead{R}{501}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0517}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0517}{501}}%
This theorem lets us prove that the 16 \textls{Abelian} functions we determined above are distinct from the 12 functions that occur in the group \(\sqrt{x\xi}\). For if \(\sqrt{pq}\) is a pair belonging to the group \(\sqrt{x\xi}\), then the characteristics
\[
(\sqrt{x})+(\sqrt{\xi})+(\sqrt{p}),\quad (\sqrt{y})+(\sqrt{\eta})+(\sqrt{p}),\quad (\sqrt{z})+(\sqrt{\zeta})+(\sqrt{p})
\]
are odd, and by the theorem just proved \(\sqrt{p}\) cannot occur in any of the three groups
\[
(\sqrt{x\eta}) = (\sqrt{y\xi}),\qquad (\sqrt{x\zeta}) = (\sqrt{z\xi}),\qquad (\sqrt{y\zeta}) = (\sqrt{z\eta}).
\]

The 16 functions determined above therefore give all the \textls{Abelian} functions not contained in the group \(\sqrt{x\xi}\), and once we find the 6 functions still missing from this group, all 28 \textls{Abelian} functions will be determined.

To find these, we set
\[
t = x+y+z,\ \ u = \xi+\eta+z,
\]
and start from the equation
\[
\sqrt{tu} = \sqrt{x\eta}+\sqrt{y\xi},
\tag*{(22)}
\]
which follows easily from (10) and (17). In the preceding argument we put the functions
\[
t,\ x,\ y,\ u,\ \eta,\ \xi
\]
in place of
\[
x,\ y,\ z,\ \xi,\ \eta,\ \zeta,
\]
and first get the equation
\[
t-x-y-u+\eta+\xi = 0,
\tag*{(23)}
\]
among these variables. Besides this equation there must be three others of the form
\[
at+bx+cy+a' u+b'\eta+c'\xi = 0,
\tag*{(24)}
\]
with the condition
\[
aa' = bb' = cc'.
\]
The groups \((p+q+r)\), \((p)\), \((q)\), \((r)\) are now replaced by the following:
\[
\begin{alignedat}{3}
(\sqrt{tu}) &= (\sqrt{x\eta}) &&= (\sqrt{y\xi}) &&= (r),\\
(\sqrt{x\xi}) &= (\sqrt{y\eta}) &&= (\sqrt{z\zeta}) &&= (p+q+r),\\
(\sqrt{t\xi}) &= (\sqrt{uy}) && &&= (n+d+q+r),\\
(\sqrt{t\eta}) &= (\sqrt{ux}) && &&= (n+d+p+r).
\end{alignedat}
\tag*{(25)}
\]

The first of these groups, \((r)\), contains the following pairs of characteristics:
\[
\begin{aligned}
&(r) = (n+p)+(n+r+p) = (n+q)+(n+r+q)\\
&\qquad = (d)+(r+d) = (e)+(r+e) = (f)+(r+f) = (g)+(r+g).
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0518}{XXXI}{502}\WHead{L}{502}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0518}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0518}{502}}%
\noindent From equation (23) we get the following \textls{Abelian} functions:
\[
\begin{gathered}
\sqrt{t - x - y} = \sqrt{z},\quad \sqrt{t + \eta + \xi} = \sqrt{-\zeta},\\
\sqrt{-u - x + \xi} = \sqrt{\xi + y + \zeta},\ \sqrt{-u + \eta - y} = \sqrt{x + \eta + \zeta},
\end{gathered}
\]
whose characteristics are
\[
(n + r),\quad (n + p + q),\quad (q + d),\quad (p + d).
\]
These are distributed among the last three groups in (25) as follows:
\[
\begin{aligned}
(p + q + r) &= (n + r) + (n + p + q),\\
(n + d + q + r) &= (n + r) + (q + d),\\
(n + d + p + r) &= (n + r) + (p + d).
\end{aligned}
\]
Now, as proved above, the characteristics of the as yet undetermined \textls{Abelian} functions must belong to the group \((p + q + r)\). If, then, we denote these characteristics by \((k_1)\), \((k_1')\), \((k_1'')\), \((k_2)\), \((k_2')\), \((k_2'')\), we must have
\[
(p + q + r) = (k_1 + k_2) = (k_1' + k_2') = (k_1'' + k_2''),
\]
and these characteristics do not occur in the group \((r)\).

But comparing the groups (25) with the groups \((p + q + r)\), \((p)\), \((q)\), \((r)\) now shows that every single odd characteristic must occur among them, and further that the three remaining pairs of the groups \((p + q + r)\), \((n + d + q + r)\), \((n + d + p + r)\) must have one characteristic in common in each case.

Now the characteristic \((q + e)\) occurs neither in the group \((r)\) nor in \((p + q + r)\), so we can choose \((k_1)\) so that either\par \noindent\makebox[0pt][l]{or}\hfill\(\begin{aligned} (k_1 + q + e) &= (n + d + q + r)\\ (k_1 + q + e) &= (n + d + p + r). \end{aligned}\)\hfill\null\par \noindent The first assumption would give
\[
(k_1) = (n + r + d + e).
\]

But this is not possible, for in the group \((p)\) we have the pairs
\[
\begin{gathered}
(n + r),\ (n + r + p)\\
(d),\ (d + p)\\
(e),\ (e + p),
\end{gathered}
\]
and so by the theorem proved above (p. 500),
\[
(n + r + d + e)
\]
is even. Hence
\[
(k_1) = (n + d + e + p + q + r),
\]
and from this
\[
k_2 = (n + d + e).
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0519}{XXXI}{503}\WHead{R}{503}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0519}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0519}{503}}%
\noindent In the same way we conclude that
\[
\begin{aligned}
(k_1') &= (n + d + f + p + q + r), &\quad (k_2') &= (n + d + f),\\
(k_1'') &= (n + d + g + p + q + r), & (k_2'') &= (n + d + g).
\end{aligned}
\]
The group \((n + d + p + r)\) contains the pairs
\[
(k_1), (q + e);\quad (k_1'), (q + f);\quad (k_1''), (q + g),
\]
from which we find the pairs for the group \((n + d + q + r)\):
\[
(k_1), (p + e);\quad (k_1'), (p + f);\quad (k_1''), (p + g).
\]

By the results of the preceding argument, an equation of the form (24) gives the four \textls{Abelian} functions
\[
\begin{aligned}
\sqrt{at + bx + cy} &= \sqrt{-(a'u + b'\eta + c'\xi)},\\
\sqrt{a'u + bx + cy} &= \sqrt{-(at + b'\eta + c'\xi)},\\
\sqrt{at + b'\eta + cy} &= \sqrt{-(a'u + bx + c'\xi)},\\
\sqrt{at + bx + c'\xi} &= \sqrt{-(a'u + b'\eta + cy)},
\end{aligned}
\]
whose characteristics are, respectively,
\[
(k_1),\ (k_2),\ (p + e),\ (q + e).
\]
Our task is therefore solved once we have found the coefficients \(a\), \(b\), \(c\), \(a'\), \(b'\), \(c'\).

But the function whose characteristic is \((p + e)\) has already been found above. It is
\[
\sqrt{\alpha x + \frac{\eta}{\beta} + \frac{\zeta}{\gamma}},
\]
and if we put
\[
v = \alpha x + \frac{\eta}{\beta} + \frac{\zeta}{\gamma} = -\left(\frac{\xi}{\alpha} + \beta y + \gamma z\right),
\]
we can determine the coefficients \(a\), \(b\), \(c\), \(a'\), \(b'\), \(c'\) by expressing \(v\) in the following two ways:
\[
v = at + b'\eta + cy = -a'u - bx - c'\xi.
\]
We do this as follows. Using
\[
u = \xi + \eta + z = -x - y - \zeta,
\]
we eliminate the variables \(z\) and \(\zeta\) from the two expressions for \(v\), which gives
\[
\begin{aligned}
v + \frac{u}{\gamma} &= x\left(\alpha - \frac{1}{\gamma}\right) + \frac{\eta}{\beta} - \frac{y}{\gamma}\\
v + \gamma u &= -\xi\left(\frac{1}{\alpha} - \gamma\right) + \gamma\eta - \beta y.
\end{aligned}
\]
Eliminating \(\eta\) and \(y\) from these, we get
\[
v = u\,\frac{\beta - \gamma}{1 - \beta\gamma} + x\,\frac{\beta(1 - \alpha\gamma)}{1 - \beta\gamma} - \frac{\xi}{\alpha}\,\frac{1 - \alpha\gamma}{1 - \beta\gamma},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0520}{XXXI}{504}\WHead{L}{504}{XXXI. On the Theory of Abelian Functions.}}%
\Folio{R-0520}{Works\enspace / \enspace XXXI}{rie-rest}{\PrintNumber{R-0520}{504}}%
\noindent and in the same way
\[
v = t\,\frac{1 - \alpha\gamma}{\alpha - \gamma} + \frac{\eta}{\beta}\,\frac{\beta - \gamma}{\alpha - \gamma} - y\,\frac{\alpha(\beta - \gamma)}{\alpha - \gamma},
\]
from which we find
\[
\begin{array}{r@{\;}c@{\;}r@{\,}l@{\qquad}r@{\;}c@{\;}r@{\,}l}
a & = & & \dfrac{1 - \alpha\gamma}{\alpha - \gamma}, & a' & = & {-} & \dfrac{\beta - \gamma}{1 - \beta\gamma},\\[1.5ex]
b & = & {-} & \dfrac{\beta(1 - \alpha\gamma)}{1 - \beta\gamma}, & b' & = & & \dfrac{1}{\beta}\,\dfrac{\beta - \gamma}{\alpha - \gamma},\\[1.5ex]
c & = & {-} & \dfrac{\alpha(\beta - \gamma)}{\alpha - \gamma}, & c' & = & & \dfrac{1}{\alpha}\,\dfrac{1 - \alpha\gamma}{1 - \beta\gamma}.
\end{array}
\]
We can now form the two \textls{Abelian} functions
\[
\sqrt{at + bx + cy},\quad \sqrt{a'u + bx + cy}.
\]
If we replace \(t\) and \(u\) in them by their expressions in \(x\), \(y\), \(z\), \(\xi\), \(\eta\), \(\zeta\), then, after dropping constant factors, we get the two expressions
\[
\sqrt{\frac{x}{1 - \beta\gamma} + \frac{y}{1 - \gamma\alpha} + \frac{z}{1 - \alpha\beta}},\qquad \sqrt{\frac{\xi}{\alpha(\gamma - \beta)} + \frac{\eta}{\beta(\gamma - \alpha)} + \frac{z}{1 - \alpha\beta}},
\]
for the function belonging to the characteristic \((k_1)\), and the expressions
\[
\sqrt{\frac{\xi}{\alpha(1 - \beta\gamma)} + \frac{\eta}{\beta(1 - \gamma\alpha)}\Sic{119} + \frac{\zeta}{\gamma(1 - \alpha\beta)}},\qquad \sqrt{\frac{x}{\gamma - \beta} + \frac{y}{\gamma - \alpha} + \frac{\zeta}{\gamma(1 - \alpha\beta)}}.
\]
for the function belonging to the characteristic \((k_2)\). The functions belonging to the characteristics \((k_1')\), \((k_2')\); \((k_1'')\), \((k_2'')\) follow at once if we replace \(\alpha\), \(\beta\), \(\gamma\) by \(\alpha'\), \(\beta'\), \(\gamma'\) and \(\alpha''\), \(\beta''\), \(\gamma''\), respectively. This determines all the \textls{Abelian} functions together with their characteristics. In the example chosen above, the characteristics \((k_1)\), \((k_2)\), \((k_1')\), \((k_2')\), \((k_1'')\), \((k_2'')\) would be as follows:
\[
\begin{aligned}
(k_1) &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&1\\1&1&0\end{array}\right), &\qquad (k_1') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&0\\0&1&0\end{array}\right), &\qquad (k_1'') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}1&1&1\\0&1&0\end{array}\right),\\[1ex]
(k_2) &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&0\\1&1&0\end{array}\right), & (k_2') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}0&1&1\\0&1&0\end{array}\right), & (k_2'') &= \left(\begin{array}{@{}c@{\,}c@{\,}c@{}}1&1&0\\0&1&0\end{array}\right).
\end{aligned}
\]

Since \(\alpha''\), \(\beta''\), \(\gamma''\) can be expressed in terms of \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\), as shown above, all the \textls{Abelian} functions, with all their algebraic relations, are thus expressed in terms of \(3p - 3 = 6\) constants, which we can take as the \textls{moduli of the class} for the case \(p = 3\).
\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0521,level=1]{Philosophical fragments}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0521}{App}{505}\WHead{N}{}{}}%
\PrintInfo{\WPage{R}{0522}{App}{506}\WHead{N}{}{}}%
\Folio{R-0521}{Works\enspace / \enspace Appendix}{rie-rest}{\PrintNumber{R-0521}{505}--\PrintNumber{R-0522}{506}}%
\begin{center}
{\LARGE Appendix.}
\end{center}
\WRule[.1\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0523}{App}{507}\WHead{N}{}{}}%
\Folio{R-0523}{Works\enspace / \enspace Appendix}{rie-rest}{\PrintNumber{R-0523}{507}}%
\begin{center}\large\textbf{Fragments of philosophical content.}\end{center}

The philosophical speculations whose results we give here, so far as they can be pieced together from the papers he left, occupied \textls{Riemann} for much of his life. It is hard to establish anything certain about when the individual fragments were written. The drafts we have are far from a coherent exposition ready for publication, although some passages suggest that \textls{Riemann} meant at times to prepare one. They are enough, perhaps, to characterize \textls{Riemann's} general position on questions of psychology and natural philosophy, and to indicate the course his investigations took, but unfortunately almost nothing is worked out in detail. The following note shows what value \textls{Riemann} himself placed on this work:

“The projects that chiefly occupy me now are

1. To introduce the imaginary into the theory of other transcendental functions, much as has already been done with such success for algebraic functions, exponential or circular functions, and elliptic and \textls{Abelian} functions; I laid the most necessary general groundwork for this in my inaugural dissertation. (Cf. this dissertation, Art. 20.)

2. This is connected with new methods for integrating partial differential equations, which I have already applied successfully to several subjects in physics.

3. My main work concerns a new conception of the known laws of nature---expressing them by means of different fundamental concepts---which has made it possible to use the experimental data on the interactions between heat, light, magnetism, and electricity to investigate their connection. I was led to this chiefly by studying the works of \textls{Newton}, \textls{Euler}, and---on the other hand---\textls{Herbart}. As for the latter, I could agree almost entirely with \textls{Herbart's} earliest investigations, whose%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0524}{App}{508}\WHead{L}{508}{Fragments of Philosophical Content.}}%
\Folio{R-0524}{Works\enspace / \enspace Appendix}{rie-rest}{\PrintNumber{R-0524}{508}}%
results are set out in his doctoral and habilitation theses (of October 22 and 23, 1802), but I had to depart from the later course of his speculation on one essential point, and this entails a difference over his natural philosophy and those propositions of psychology that concern its connection with natural philosophy.”

And elsewhere, to specify his position more precisely:

“The author is a Herbartian in psychology and epistemology (methodology and eidolology); for the most part he cannot agree with \textls{Herbart's} natural philosophy and the metaphysical disciplines that bear on it (ontology and synechology).”

The three fragments brought together under the common title “III. Philosophy of Nature” have been rearranged in this second edition. Number 2 of the first edition has been exchanged with No. 3. For according to a conjecture by Dr. \textls{Isenkrahe} of Bonn, well supported by internal evidence, it is the essay headed “Gravitation and Light” to which the passage reproduced in the biography from a letter of \textls{Riemann's} dated December 28, 1853, refers, where \textls{Riemann} has in mind publishing these investigations. The essay “New Mathematical Principles of the Philosophy of Nature,” which moves in quite different circles of thought and bears the note “found on March 1, 1853,” is therefore of earlier origin, and the bold hypothesis\Sic{120} it puts forward that matter disappears was not pursued further by \textls{Riemann} later on.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0525,level=1]{Psychology and metaphysics}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0525}{AppI}{509}\WHead{N}{}{}}%
\Folio{R-0525}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0525}{509}}%
\begin{flushright}
\small
\begin{tabular}{@{}l@{}}
Do not reject with contempt my gifts, spread before you with faithful zeal,\\
Before they have been understood.\\
\multicolumn{1}{@{}r@{}}{\textls{Lucretius}.}
\end{tabular}
\end{flushright}

\begin{center}
\Large I.\ On psychology and metaphysics.
\end{center}

With every simple act of thought something lasting, something substantial, enters our soul. This substantial thing appears to us as a unity, to be sure, but it seems (insofar as it is the expression of something extended in space and time) to contain an inner variety; I therefore call it a “\textls{mental mass}.” --- All thinking, then, is the formation of new mental masses.

The mental masses that enter the soul appear to us as ideas; differences in their inner state determine differences in the quality of these ideas.

Mental masses as they form fuse, combine, or enter into complexes to a definite degree, partly with one another and partly with older mental masses. The kind and strength of these connections depend on conditions that \textls{Herbart} recognized only in part and that I shall supplement in what follows. They depend chiefly on the inner affinity of the mental masses.

The soul is a compact mental mass, bound together within itself in the closest and most varied way. It grows continually as mental masses enter it, and its further development rests on this.

Once formed, mental masses are imperishable and their connections indissoluble; only the relative strength of these connections changes as new mental masses are added.

Mental masses need no material bearer to persist and have no lasting effect on the world of phenomena. Hence they have no relation to any part of matter and accordingly no seat in space.

But whenever new mental masses enter, arise, or form, and whenever they unite, a material bearer is needed. All thinking therefore takes place at a definite location.

(It is not retaining our experience, but only thinking, that takes effort, and the expenditure of force, as far as we can estimate it, is proportional to mental activity.)%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0526}{AppI}{510}\WHead{L}{510}{Fragments of Philosophical Content.}}%
\Folio{R-0526}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0526}{510}}%
Each mental mass that enters stimulates all the mental masses akin to it, and the smaller the difference in their inner state (quality), the stronger the stimulation.

But this stimulation is not confined to the kindred mental masses. It extends indirectly to those connected with them as well (that is, joined to them in earlier processes of thought). So if some of the kindred mental masses are connected with one another, they are stimulated not only directly but also indirectly, and hence relatively more strongly than the rest.

The interaction of two mental masses forming at the same time depends on a material process between the places where they form. Likewise, material causes bring all the mental masses that are forming into direct interaction with those formed immediately before them. Indirectly, however, all the older mental masses connected with these are stimulated to act, and the more remotely they are connected with them and the less they are connected among themselves, the weaker the stimulation.

The most general and simplest expression of the activity of older mental masses is reproduction, in which the mental mass at work strives to produce one like itself.

The formation of new mental masses rests on the joint action partly of older mental masses and partly of material causes, and the things acting together hinder or help one another according as the mental masses they strive to produce are inwardly unlike or alike.

\WRule

The form of the mental mass as it takes shape (or the quality of the idea that accompanies its formation) depends on the relative form of motion of the matter in which it is formed, so that the same form of motion of matter determines the same form of the mental mass formed in it, and conversely the same form of mental mass presupposes the same form of motion of the matter in which it was formed.

All mental masses forming simultaneously (in our cerebrospinal system) become connected as a result of a physical (chemical-electrical) process between the places where they form.

Every mental mass strives to produce a mental mass of the same form. It therefore strives to bring about that form of motion of matter under which it was formed.

\WRule%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0527}{AppI}{511}\WHead{R}{511}{I. On Psychology and Metaphysics.}}%
\Folio{R-0527}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0527}{511}}%
The assumption of a soul as the unified bearer of the lasting element produced in the individual acts of mental life (the ideas) rests on

1. the close connection and mutual interpenetration of all ideas. But to explain how a particular new idea comes to be connected with others, the assumption of a unified bearer alone is \textls{not enough}; rather, the cause of its forming just these connections with just this strength must be sought in the ideas with which it connects. \textls{Alongside} these causes, however, the assumption of a unified bearer of all ideas is superfluous \Wdots{4}

\WRule

Let us now apply these laws of mental processes, to which the explanation of our own inner perception leads us, to explain the purposiveness we perceive on earth, that is, to explain existence and historical development.

To explain our mental life we had to assume that the mental masses produced in our nerve processes persist as parts of our soul, that their inner connection remains unchanged, and that they are subject to change only insofar as they enter into connection with other mental masses.

An immediate consequence of these principles of explanation is that the souls of organic beings, that is, the compact mental masses formed during their lives, persist even after death. (It is not enough for them to persist in isolation.) But to explain the development of organic nature according to a plan, in which the experience gathered earlier plainly served as the basis for later creations, we must assume that these mental masses enter a larger compact mental mass, the soul of the earth, and there serve a higher mental life according to the same laws as the mental masses produced in our nerve processes serve our own mental life.

Just as, for example, in seeing a red surface the mental masses produced in a multitude of individual primitive fibers unite into a single compact mental mass that appears in our thinking at the same time, so too the mental masses produced in the different individuals of a plant genus, which enter the soul of the earth from a region of the earth's surface with little variation in climate, will unite into an overall impression. Just as the different sensory perceptions of the same object unite in our soul into an image of it, so%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0528}{AppI}{512}\WHead{L}{512}{Fragments of Philosophical Content.}}%
\Folio{R-0528}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0528}{512}}%
all the plants of one part of the earth's surface will give the soul of the earth an image of its climatic and chemical condition worked out to the finest detail. This explains how the plan for later creations develops out of the earlier life of the earth.

But by our principles of explanation, although existing mental masses need no material bearer to persist, any connection between them, at least any connection between unlike mental masses, can take place only through new mental masses produced in a common nerve process.

For reasons to be developed later, we can look for the substratum of mental activity only in ponderable matter.

Now it is a fact that the rigid crust of the earth and everything ponderable above it do not serve a common mental process, but that the motions of these ponderable masses must be explained by other causes.

This leaves only the assumption that the ponderable masses inside the solidified crust of the earth are the bearers of the earth's mental life.

Are they suited to this? What are the external conditions that make the life process possible? Our general experience of the life processes open to our observation must be the basis here; but only insofar as we succeed in explaining what we observe can we draw conclusions from it that apply to other ranges of phenomena as well.

The general findings of experience about the external conditions of the life process in the range of phenomena open to us are these:

1. The higher and more fully developed the life process, the more its bearers need protection from external causes of motion that tend to change the relative position of their parts.

2. The physical processes known to us (metabolism) that serve as means for the process of thought:

\textit{a}) Absorption of elastic fluids by liquid fluids.

\textit{b}) Endosmosis.

\textit{c}) Formation and decomposition of chemical compounds.

\textit{d}) galvanic currents.

3. The substances in organisms have no recognizable crystalline structure. Some are solid (very slightly brittle), some%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0529}{AppI}{513}\WHead{R}{513}{I. On Psychology and Metaphysics.}\WSig{\textsc{Riemann}'s collected mathematical works.}{33}}%
\Folio{R-0529}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0529}{513}}%
gelatinous, and some liquid or elastic fluids, but they are always porous, that is, elastic fluids can penetrate them to an appreciable degree.

4. Of all the chemical elements, only the four so-called organic elements are general bearers of the life process, and of these, in turn, quite definite compounds, the so-called organizing compounds, are constituents of organic bodies (protein substances, cellulose, etc.).

5. Organic compounds can exist only up to a definite upper temperature limit, and only down to a definite lower one can they be bearers of the life process.

On 1. Changes in the relative position of the parts are brought about to successively lesser degrees by mechanical forces, by changes in temperature, and by rays of light; accordingly we can arrange the facts of which our proposition is the general expression as follows:

1. The ability of lower organisms to reproduce by division. The gradually diminishing capacity for regeneration in higher animal organisms.

2. The more intense and highly developed the life process in the parts of a plant, the more sensitive they are to changes in temperature. In higher animal organisms the temperature is almost constant, and most perfectly so in the most important parts.

3. The parts of the nervous system that serve independent thinking are protected as much as possible against all these influences.

The first fact listed is plainly due to this: the less the relative position of the parts is determined by external causes of motion, the more readily it can be determined by processes inside matter. But this independence of external causes of motion is found inside the earth's crust to a far higher degree than organic arrangements could ever attain outside the earth's crust.

Among the following facts, which we will consider together, those gathered under 4. and 5. appear to go against our assumption; and they would indeed do so if the conditions we have perceived for the possibility of a life process were to be given absolute validity and not merely a relative validity for our range of experience. But the following reasons speak against the former:

1. We would then have to take all of nature, apart from the earth's surface, to be dead, since on all other celestial bodies%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0530}{AppI}{514}\WHead{L}{514}{Fragments of Philosophical Content.}}%
\Folio{R-0530}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0530}{514}}%
conditions of temperature and pressure prevail under which organic compounds cannot exist.

2. It is absurd to assume that on the solidified crust of the earth the organic arose from the inorganic. To explain how the lowest organisms arose on the earth's crust, we must already assume an organizing principle, hence a process of thought, under conditions in which organic compounds could not exist.

We must therefore assume that these conditions hold only for the life process under the circumstances now prevailing on the surface of the earth, and only insofar as we succeed in explaining them can we judge whether the life process is possible under other circumstances.

Why, then, are only the four organic elements general bearers of the life process? The reason can be sought only in properties by which these four elements differ from all the others.

1. One such general property of these four elements is that, of all substances, they and their compounds are the hardest to condense, and some of them still cannot be condensed at all.

2. Another property they share is the great variety of their compounds and the ease with which these decompose. But this property might just as well be a consequence of their use in life processes as the reason for it.

That the former property, however, of being difficult to condense makes these four elements especially suited to serving life processes can already be explained to some extent directly from the actual conditions of the life process gathered under 2. and 3., and still more so if we try to trace the phenomena that accompany the condensation of gases into liquid fluids and solid bodies to their causes\Wdots{3}

\WRule[.15\linewidth]

Zend-Avesta, truly a life-giving word\WMark{*)}\PrintNote{R-0530-1}{514}{\WMark{*)}\, Cf. \textls{Fechner}, Zend-Avesta, I, preface, p. V.}, creating new life in our spirit, in knowledge as in faith; for how many a thought, once a mighty force in the development of humanity but living on in us only through tradition, now rises suddenly from its apparent death to new life in a purer form, revealing new life in nature. For how immeasurably the life of nature opens out before our eyes,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0531}{AppI}{515}\WHead{R}{515}{I. On Psychology and Metaphysics.}\WSig{}{33*}}%
\Folio{R-0531}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0531}{515}}%
though until now it had revealed itself to them only on the surface of the earth, and how unspeakably more exalted it appears than before. What we took to be the seat of forces acting without sense or consciousness now appears as the workshop of the highest mental activity. In a wondrous way, the goal our great poet pictured in prophetic enthusiasm as standing before the mind of the investigator is fulfilled.

Just as \textls{Fechner} seeks to show in his Nanna that plants have souls, so the starting point of his reflections in the Zend-Avesta is the doctrine that the heavenly bodies have souls. His method is not to abstract general laws by induction and apply and test them in the explanation of nature, but to proceed by analogy. He compares the earth with our own organism, which we know to have a soul. He does not merely look for similarities, but does equal justice to the differences, and thus concludes that all the similarities indicate that the earth is a being with a soul, while all the differences indicate that the earth, as a being with a soul, stands far above us. The persuasive force of this presentation lies in the thoroughness with which he carries it through in every detail. The overall impression of the picture of the life of the earth that he unfolds before us must give the view the force of evidence and make up for what the individual inferences lack in rigor. This force rests essentially on the vividness of the picture, on its being worked out in the fullest possible detail. I would therefore think I was doing \textls{Fechner's} view a disservice if I tried to give an outline here of the course he takes in his work. In the following discussion of \textls{Fechner's} views, then, I shall leave aside the form in which they are presented and look only at their substance, relying on the former method, the abstraction of general laws by induction and their confirmation in the explanation of nature.

Let us first ask: what leads us to infer that a thing possesses a soul (that an ongoing unified process of thought is taking place in it)? We are immediately certain that we ourselves have souls; in the case of others (humans and animals), we infer it from individual purposive motions.

Wherever we trace well-ordered purposiveness to a cause, we look for that cause in a process of thought; we have no other explanation. But as for thinking itself, I%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0532}{AppI}{516}\WHead{L}{516}{Fragments of Philosophical Content.}}%
\Folio{R-0532}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0532}{516}}%
for one can see it only as a process within ponderable matter. An unbiased analysis of inner perception should make it clear to anyone that thinking cannot be explained by spatial motions of matter; still, the abstract possibility of such an explanation may be granted here.

No one will deny that we perceive purposiveness on earth. The question, then, is where we are to locate the process of thought that is the cause of this purposiveness.

We are speaking here only of conditioned ends (occurring in limited times and spaces); unconditioned ends find their explanation in an eternal willing (not produced in a process of thought). The only purposiveness whose cause we perceive is the purposiveness of our own actions. It arises from willing the ends and reflecting on the means.

Now if we find a body made of ponderable matter within which a system of ongoing relations of end and effect is complete in itself, we can assume a continual unified process of thought within that body to explain this purposiveness; and this hypothesis will be the most probable if 1) the instances of purposiveness do not already form a complete whole in parts of the body, and 2) there is no reason to look for their cause in a larger whole to which the body belongs.

If we apply this to the purposiveness we perceive in humans, animals, and plants, we find that part of this purposiveness is to be explained by a process of thought inside these bodies, but another part, the purposiveness of the organism, by a process of thought in a larger whole.

The reasons for this are:

1. The purposiveness of organic arrangements is not complete within the individual organisms. The reasons for the arrangement of the human organism must plainly be sought in the constitution of the whole surface of the earth, organic nature included.

2. Organic motions recur countless times, sometimes side by side in different individuals, sometimes in succession in the life of an individual or a lineage. For the purposiveness that already lies in these motions themselves, then, we must assume not a separate cause in each case but a common cause.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0533}{AppI}{517}\WHead{R}{517}{I. On Psychology and Metaphysics.}}%
\Folio{R-0533}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0533}{517}}%
3. Organic arrangements develop no further, in some cases (in humans and animals) during the life of each individual, in others (in plants and embryos) during the life of each lineage. So the cause of their \textls{purposiveness} is not to be sought in a process of thought continuing at the same time.

After we subtract these (organic) instances of purposiveness, there still remains, in humans and animals as is generally acknowledged, and in plants in \textls{Fechner's} view, a self-contained system of interlocking, variable relations of end and effect; and this purposiveness is to be explained by a unified process of thought within them.

These conclusions from our principles are confirmed by our inner perception.

But by the same principles we must seek the cause of the instances of purposiveness we perceive in organisms in a unified process of thought in the earth, for the following reasons:

\textit{a}) The relations of end and effect in organic life on earth do not fall into separate systems; rather, everything interlocks. They cannot therefore be explained by several separate processes of thought in parts of the earth.

\textit{b}) So far as our experience goes, there is no reason to look for the causes of these instances of purposiveness in a larger whole. All organisms are meant only for life on earth. The state of the earth's crust therefore contains all the (external) grounds for their arrangement.

\textit{c}) They are individual. From all that experience tells us about them, we must assume that they are not repeated on other celestial bodies.

\textit{d}) They do not stay the same throughout the life of the earth. Instead, as that life goes on, ever new, more perfect organisms appear. We must therefore look for the cause in a process of thought that at the same time advances to higher stages.

From the standpoint of exact natural science, the explanation of nature from causes, the assumption of a soul of the earth is thus a hypothesis for explaining the existence and historical development of the organic world.

\WRule[.05\linewidth]

“When the body of the lower soul dies,” says \textls{Fechner}, “the higher soul takes it from its life of perception into its life of%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0534}{AppI}{518}\WHead{L}{518}{Fragments of Philosophical Content.}}%
\Folio{R-0534}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0534}{518}}%
memory.” The souls of dead creatures, then, are supposed to form the elements of the mental life of the earth.

The different processes of thought seem to differ chiefly in their rhythm in time. If plants have souls, then hours and days must be for them what seconds are for us; the corresponding span of time for the soul of the earth, at least for its outward activity, perhaps covers many thousands of years. So far as the historical memory of humanity reaches, all the motions of the inorganic crust of the earth can probably still be explained by mechanical laws.

\WRule[.15\linewidth]

\begin{center}
\textbf{Antinomies.}
\end{center}

\noindent\begin{tabular}{@{}p{.47\linewidth}@{\hspace{.06\linewidth}}p{.47\linewidth}@{}}
\multicolumn{1}{@{}c}{\small\textls{Thesis.}} & \multicolumn{1}{c@{}}{\small\textls{Antithesis.}}\\
\hspace*{1.5em}The finite, what can be pictured. & \hspace*{1.5em}The infinite, systems of concepts that lie at the limit of what can be pictured.\\[1ex]
\multicolumn{2}{c}{I.}\\
\hspace*{1.5em}Finite elements of time and space. & \hspace*{1.5em}The continuous.\\[1ex]
\multicolumn{2}{c}{II.}\\
\hspace*{1.5em}Freedom, that is, not the power to make an absolute beginning, but the power to decide between two or more given possibilities. & \hspace*{1.5em}Determinism.\\
\hspace*{1.5em}If decision by free choice is to be possible although ideas act by completely definite laws, we must assume that the psychic mechanism itself has, or at least takes on as it develops, the peculiarity of bringing about the necessity for such decisions. & \hspace*{1.5em}No one who acts can give up the conviction that his actions help to determine the future.\\[1ex]
\multicolumn{2}{c}{III.}\\
\hspace*{1.5em}A God who acts in time (government of the world). & \hspace*{1.5em}A timeless, personal, omniscient, omnipotent, all-good God (providence).
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0535}{AppI}{519}\WHead{R}{519}{I. On Psychology and Metaphysics.}}%
\Folio{R-0535}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0535}{519}}%
\noindent\begin{tabular}{@{}p{.47\linewidth}@{\hspace{.06\linewidth}}p{.47\linewidth}@{}}
\multicolumn{2}{c}{IV.}\\
\multicolumn{1}{@{}c}{\small\textls{Thesis.}} & \multicolumn{1}{c@{}}{\small\textls{Antithesis.}}\\
\hspace*{1.5em}Immortality. & \hspace*{1.5em}A thing in itself that underlies our appearance in time and is endowed with transcendental freedom, radical evil, and intelligible character.\\[1ex]
\hspace*{1.5em}Freedom is perfectly compatible with a course of nature that strictly follows laws. But beside it the concept of a timeless God cannot be maintained. Rather, the limits that the freedom of creatures, in the sense established above, sets to omnipotence and omniscience must be removed by assuming a God who acts in time, who guides the hearts and destinies of human beings; the concept of providence must be supplemented, and in part replaced, by the concept of the government of the world. &
\end{tabular}

\begin{center}
\textbf{General relation of the systems of concepts of the thesis and antithesis.}
\end{center}

The method that \textls{Newton} used to lay the foundations of the infinitesimal calculus, and that since the beginning of this century the best mathematicians have acknowledged to be the only one that gives certain results, is the method of limits. The method consists in first considering, in place of a continuous transition from one value of a quantity to another, from one place to another, or more generally from one mode of determination of a concept to another, a transition through a finite number of intermediate stages, and then letting the number of these stages grow in such a way that the distances between any two successive stages all decrease indefinitely.

The systems of concepts of the antithesis are indeed concepts precisely determined by negative predicates, but they cannot be pictured positively.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0536}{AppI}{520}\WHead{L}{520}{Fragments of Philosophical Content.}}%
\Folio{R-0536}{Works\enspace / \enspace Appendix I}{rie-rest}{\PrintNumber{R-0536}{520}}%
Precisely because we cannot picture these systems of concepts exactly and completely, they are inaccessible to direct investigation and treatment in our thinking. But we can think of them as lying at the limit of what can be pictured, that is, we can form a system of concepts within what can be pictured that passes into the given system of concepts merely by changing the relations of magnitude. Apart from the relations of magnitude, the system of concepts remains unchanged in the passage to the limit. But in the limiting case itself some of the correlative concepts of the system can no longer be pictured, namely those that mediate the relation between other concepts.

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0537,level=1]{Theory of knowledge}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0537}{AppII}{521}\WHead{N}{}{}}%
\Folio{R-0537}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0537}{521}}%
\begin{center}{\Large II.\quad On the theory of knowledge.}\par\medskip
\textbf{Attempt at a theory of the fundamental concepts of mathematics and physics as a basis for the explanation of nature.}
\end{center}

\textls{Natural science} is the attempt to grasp nature through exact \textls{concepts}.

By the concepts through which we grasp nature, we not only fill in our perceptions at every moment but also determine future perceptions in advance as necessary or, insofar as the system of concepts is not complete enough for this, as probable. These concepts determine what is “possible” (and thus what is “necessary,” or what has an impossible contrary), and if they are exact enough, the degree of possibility (the “probability”) of each individual event that is possible according to them can be determined mathematically.

If what is necessary or probable according to these concepts happens, they are confirmed, and the trust we place in them rests on this confirmation by experience. But if something happens that they do not lead us to expect, something therefore impossible or improbable according to them, the task is to supplement them or, if need be, to rework them, so that what we perceived is no longer impossible or improbable in the completed or improved system of concepts. Supplementing or improving the system of concepts constitutes the “explanation” of the unexpected perception. Through this process our conception of nature gradually becomes more complete and more correct, but at the same time reaches further and further beneath the surface of the phenomena.

The history of the explanatory natural sciences, as far back as we can trace it, shows that this is indeed the way our knowledge of nature advances. The systems of concepts on which these sciences now rest have grown out of earlier systems through gradual transformation, and the reasons that prompted new modes of explanation can always be traced back to contradictions or improbabilities that came to light in the older modes of explanation.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0538}{AppII}{522}\WHead{L}{522}{Fragments of Philosophical Content.}}%
\Folio{R-0538}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0538}{522}}%
Insofar as we can observe the formation of new concepts, then, it takes place through that process.

Now \textls{Herbart} has shown that even \textls{those} concepts used to grasp the world whose origin we cannot trace either in history or in our own development, because they are handed down to us unnoticed with language, can all be derived from this source, insofar as they are more than mere forms in which simple sensory ideas are combined. They need not therefore be derived (as \textls{Kant} derives the categories) from a special constitution of the human soul that precedes all experience.

This demonstration that they originate in our grasp of what is given through sensory perception matters to us \textls{because only in this way can their meaning be established well enough for natural science}\Wdots{4}

\WRule

Once we have formed the concept of things that exist independently, thinking about change, which conflicts with the concept of independent existence, sets us the task of preserving this concept, already borne out, as far as possible. This gives rise at the same time to the concept of continuous change and to the concept of causality.

All we observe is a transition of a thing from one state to another, or, more generally, from one mode of determination to another, without our perceiving any jump. To fill in our perceptions we can now assume either that the transition occurs through a very large but finite number of jumps imperceptible to our senses, or that the thing passes from one state to the other through all the intermediate stages. The strongest reason for the latter view is the demand to preserve as far as possible the concept of the independent existence of things, which has already been borne out. To be sure, we cannot really picture a transition through \textls{all} the intermediate stages, though, as noted, strictly speaking this is true of all concepts.

At the same time, however, we infer from the concept of the independent existence of things, formed earlier and borne out in experience, that the thing would remain what it is if nothing else came in. This is what prompts us to look for a cause of every change.

\WRule%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0539}{AppII}{523}\WHead{R}{523}{II. On the Theory of Knowledge.}}%
\Folio{R-0539}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0539}{523}}%
I. When is our conception of the world true?

“When the connection among our ideas corresponds to the connection among things.”

The elements of our picture of the world are altogether different from the corresponding elements of the reality it depicts. They are something within us; the elements of reality are something outside us. But the connections between the elements in the picture and between those in what it depicts must agree if the picture is to be true. The truth of the picture is independent of how fine it is; it does not depend on whether the elements of the picture represent larger or smaller amounts of reality. But the connections must correspond; we must not assume in the picture that two elements act directly on one another where in reality they act only indirectly. In that case the picture would be false and would need to be corrected; if, by contrast, an element of the picture is replaced by a group of finer elements, so that its properties arise partly from simpler properties of the finer elements and partly from their connection, and so become intelligible in part, then our insight into the connection among things does grow, but without our having to declare the earlier conception false.

II. From what are we to find the connection among things?

“From the connection among phenomena.”

The idea of objects of sense in definite spatial and temporal relations is what we find when we deliberately reflect on nature, or what is \textls{given} for such reflection. Yet as we know, the \textls{quality} of the features of objects of sense, color, timbre, tone, smell, taste, warmth or cold, is something drawn solely from our sensation, something that does not exist outside us.

So it is from \textls{quantitative} relations that we must learn how things are connected: from the spatial and temporal relations of objects of sense and the relations of intensity of their features and of the differences in quality between those features.

Knowledge of the connection among things must come from reflecting on the observed connection among these relations of magnitude.

\WRule%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0540}{AppII}{524}\WHead{L}{524}{Fragments of Philosophical Content.}}%
\Folio{R-0540}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0540}{524}}%
\begin{center}
\textbf{\textls{Causality.}}
\end{center}

I. What an agent strives to bring about must be determined by the concept of the agent; its action can depend on nothing but its own nature.

II. This requirement is met if the agent strives to preserve or produce \textls{itself}.

III. But such an action is inconceivable if the agent is a thing, an existent, and conceivable only if it is a state or a relation. If there is a \textls{striving} to preserve or produce something, then departures from that something must also be possible, and in varying degrees. And in fact, insofar as other strivings\Sic{121} run counter to this one, it will be preserved or produced only as nearly as possible. But there are no degrees of being; differences of degree are conceivable only in states or relations. So if an agent strives to preserve or produce \textls{itself}, it must be a state or a relation.

IV. Such an action by a state can of course affect only things capable of the same state. But which of those things it affects, and whether it affects any of them at all, cannot be inferred from the concept of the agent.\WMark{*)}\PrintNote{R-0540-1}{524}{\WMark{*)}\, These propositions apply only when the action is to be ascribed to a simple real ground.\par If two things \(a\) and \(b\) enter into connection through an external ground, a consequence \(c\) may be attached either to the connection itself, to their being connected, or to a change in its degree. The simplest assumption is that the consequence \(c\) attaches to their being connected.\par There is no need to carry these reflections further. Their principle is to hold to the proposition “What an agent strives to bring about must be determined by the concept of the agent,” but to apply it not, as \textls{Leibniz} or \textls{Spinoza} does, to beings with a variety of determinations, but to real grounds of the greatest possible simplicity.\par \WRule It is usual in German to translate both actio and effectus as Wirkung. Since the word occurs much more often in the latter sense, it is easy for ambiguity to arise when it is used for actio, as for example in the customary translation of “actio aequalis est reactioni”, “principium actionis minimae”. \textls{Kant} tries to get around this by putting the Latin expressions actio, actio mutua in parentheses beside Wirkung, Wechselwirkung. One might perhaps say: “the force is equal to the counterforce”, “principle of least expenditure of force”. But since we do in fact lack a simple expression for agere, a striving directed toward something else, let me use the foreign word.}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0541}{AppII}{525}\WHead{R}{525}{II. On the Theory of Knowledge.}}%
\Folio{R-0541}{Works\enspace / \enspace Appendix II}{rie-rest}{\PrintNumber{R-0541}{525}}%
\textls{Kant} quite rightly observes that by analyzing the concept of a thing we can discover neither that it exists nor that it is the cause of something else, so that the concepts of being and of causality are not analytic and can be drawn only from \textls{experience}. But when he later thinks himself compelled to assume that the concept of causality comes from a constitution of the knowing subject that precedes all experience, and for that reason reduces it to a mere rule of temporal succession, by which every perception in experience could be connected as cause with \textls{any other} as effect, he throws the baby out with the bathwater. (Of course we must draw causal relations from experience; but we must not give up correcting and supplementing our conception of these facts of experience by thinking them through.)

\WRule

The word hypothesis now has a somewhat different meaning from the one it had for \textls{Newton}. It is now usual to call everything that thought adds to the phenomena a hypothesis.

\textls{Newton} was far from the absurd idea that the explanation of phenomena could be reached by abstraction.

\textls{Newton}: Et haec de deo; de quo utique ex phaenomenis disserere ad philosophiam experimentalem pertinet. Rationem vero harum Gravitatis proprietatum ex phaenomenis nondum potui deducere, et Hypotheses non fingo. Quicquid enim ex Phaenomenis non deducitur, Hypothesis vocanda est. [So much about God; to speak of him from the phenomena is certainly the business of experimental philosophy. But the reason for these properties of gravity I have not yet been able to deduce from the phenomena, and I do not invent hypotheses. For whatever is not deduced from the phenomena is to be called a hypothesis.]

\textls{Arago}, Oeuvres complètes, vol. 3, 505:

Une fois, une seule fois \textls{Laplace} s'élança dans la région\Sic{122} des conjectures. Sa conception ne fut alors rien moins qu'une cosmogonie. [Once, just once, \textls{Laplace} plunged into the region of conjectures. What he conceived then was nothing less than a cosmogony.]

\textls{Laplace}, in answer to \textls{Napoleon's} question why God's name does not appear in his Méc. cél.: Sire, je n'avais pas besoin de cette hypothèse. [Sire, I had no need of that hypothesis.]

\WRule

The distinction \textls{Newton} makes between laws of motion or axioms and hypotheses seems to me untenable. The law of inertia is the hypothesis: If a material point existed alone in the world and were moving in space with a definite velocity, it would always retain that velocity.

\WRule%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0542,level=1]{Natural philosophy}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0542}{AppIII}{526}\WHead{N}{}{}}%
\Folio{R-0542}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0542}{526}}%
\begin{center}\large III. Natural philosophy.\end{center}

\begin{center}\textbf{1.\quad\textls{Molecular mechanics}.}\end{center}

The free motion of a system of material points \(m_1,\, m_2 \Wdots{3}\) with rectangular coordinates \(x_1, y_1, z_1; x_2, y_2, z_2; \Wdots{3},\) on which the forces \(X_1, Y_1, Z_1; X_2, Y_2, Z_2; \Wdots{3}\) act parallel to the three axes, follows the equations
\[ m_\iota\frac{d^2 x_\iota}{dt^2} = X_\iota, \quad m_\iota\frac{d^2 y_\iota}{dt^2} = Y_\iota, \quad m_\iota\frac{d^2 z_\iota}{dt^2} = Z_\iota. \tag*{(1)} \]
This law can also be stated as follows: the accelerations are determined so that
\[ \sum m_\iota\left(\left(\frac{d^2 x_\iota}{dt^2} - \frac{X_\iota}{m_\iota}\right)^2 + \left(\frac{d^2 y_\iota}{dt^2} - \frac{Y_\iota}{m_\iota}\right)^2 + \left(\frac{d^2 z_\iota}{dt^2} - \frac{Z_\iota}{m_\iota}\right)^2\right) \]
is a minimum. For this function of the accelerations takes its least value, 0, when all the accelerations are determined according to equations (1), that is, when the quantities \(\frac{d^2 x_\iota}{dt^2} - \frac{X_\iota}{m_\iota}\) \(\Wcdots{3}\) are all \(= 0\), and it takes a minimum value only then. For if one of these quantities, for example \(\frac{d^2 x_\iota}{dt^2} - \frac{X_\iota}{m_\iota}\), were not zero, we could always vary \(\frac{d^2 x_\iota}{dt^2}\) continuously so that the absolute value of this quantity, and hence its square, decreased. The function would then decrease if at the same time we left all the other accelerations unchanged.

This function of the accelerations differs from
\begin{gather*}
\sum m_\iota\left(\left(\frac{d^2 x_\iota}{dt^2}\right)^2 + \left(\frac{d^2 y_\iota}{dt^2}\right)^2 + \left(\frac{d^2 z_\iota}{dt^2}\right)^2\Sic{123}\right)\\
-2\sum\left(X_\iota\frac{d^2 x_\iota}{dt^2} + Y_\iota\frac{d^2 y_\iota}{dt^2} + Z_\iota\frac{d^2 z_\iota}{dt^2}\right)
\end{gather*}
only by a constant, that is, a quantity independent of the accelerations.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0543}{AppIII}{527}\WHead{R}{527}{III. Philosophy of Nature.}}%
\Folio{R-0543}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0543}{527}}%
If the forces arise only from attractions and repulsions between the points that depend on distance, and if the \(\iota\)th point and the \(\iota'\)th point repel each other at distance \(r\) with force \(f_{\iota,\iota'}(r)\) or attract each other with force \(-f_{\iota,\iota'}(r)\), then, as we know, the components of the forces can be expressed by the partial derivatives of a function of the coordinates of all the points,
\[ P = \sum_{\iota,\iota'} F_{\iota,\iota'}(r_{\iota,\iota'}), \]
where \(F_{\iota,\iota'}(r)\) denotes a function whose derivative is \(f_{\iota,\iota'}(r)\), and \(\iota\) and \(\iota'\) are to be replaced by two distinct indices at a time.

If we substitute these values of the components
\[ X_\iota = \frac{\partial P}{\partial x_\iota}, \qquad Y_\iota = \frac{\partial P}{\partial y_\iota}, \qquad Z_\iota = \frac{\partial P}{\partial z_\iota} \]
in the function of the accelerations above and multiply it by \(\frac{dt^2}{4}\), which does not change the positions of its maxima and minima, we get an expression that differs from
\[ \tfrac{1}{4}\sum m_\iota\Sic{124}\left(\left(d\,\frac{dx_\iota}{dt}\right)^2 + \left(d\,\frac{dy_\iota}{dt}\right)^2 + \left(d\,\frac{dz_\iota}{dt}\right)^2\right) - P_{(t+dt)} \]
only by a quantity independent of the accelerations. If the positions and velocities of the points at time \(t\) are given, their positions at time \(t + dt\) are determined so that this quantity is as small as possible. There is, then, a striving to make this quantity as small as possible.

We can now explain this law by actions that strive to make the individual terms of this expression as small as possible, if we assume \textls{that opposing strivings balance one another in such a way that the sum of the quantities that the individual actions strive to keep as small as possible is a minimum}.

If we assume that the masses of the points \(m_1, m_2, \Wdots{3}, m_n\) are in the same ratios as the integers \(k_1, k_2, \Wdots{3}, k_n\), so that \(m_\iota = k_\iota\mu\), then the expression that becomes as small as possible consists of the sum of the quantities
\[ \tfrac{\mu}{4}\left(\left(d\,\frac{dx_\iota}{dt}\right)^2 + \left(d\,\frac{dy_\iota}{dt}\right)^2 + \left(d\,\frac{dz_\iota}{dt}\right)^2\right) \]
for all the mass particles \(\mu\) and the quantity \(-P_{t+dt}\). So if, with \textls{Gauss}, we take the quantity
\[ \left(d\,\frac{dx_\iota}{dt}\right)^2 + \left(d\,\frac{dy_\iota}{dt}\right)^2 + \left(d\,\frac{dz_\iota}{dt}\right)^2 \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0544}{AppIII}{528}\WHead{L}{528}{Fragments of Philosophical Content.}}%
\Folio{R-0544}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0544}{528}}%
\noindent as a measure of the deviation of the state of motion of the mass \(\mu\) at time \(t + dt\) from its state of motion at time \(t\), then breaking down the total action gives, for each mass, an action that strives to make the deviation of its state of motion at time \(t + dt\) from its state of motion at time \(t\) as small as possible, or a striving of its state of motion to preserve itself, and in addition an action that strives to keep the quantity \(-P\) as small as possible.

This latter action can be broken down into strivings to keep the individual terms of the sum \(\Wsum\limits_{\iota,\iota'} F_{\iota,\iota'}(r_{\iota,\iota'})\) as small as possible, that is, into attractions and repulsions between any two points, and this would lead back to the usual explanation of the laws of motion from the law of inertia and from attractions and repulsions. But in the case of all the forces of nature known to us, it can also be traced back to forces acting between neighboring elements of space, as will be illustrated by gravitation in the next article.

\WRule

\begin{center}\textbf{2.\ New mathematical principles of natural philosophy.}\WMark{*)}\PrintNote{R-0544-1}{528}{\WMark{*)}\, Found on March 1, 1853.}\end{center}

Although the title of this essay is hardly likely to predispose most readers in its favor, it seemed to me, all the same, to express its aim best. Its purpose is to go beyond the foundations of astronomy and physics laid by \textls{Galileo} and \textls{Newton} and penetrate into the interior of nature. To be sure, this speculation can be of no immediate practical use to astronomy, but I hope that even in the eyes of the readers of this journal that circumstance will not lessen its interest.\,\Wdots{4}

The ground of the general laws of motion for ponderable bodies gathered at the beginning of \textls{Newton's} Principia lies in their inner state. Let us try to infer it by analogy from our own inner perception. New masses of ideas are constantly arising in us and vanishing again very quickly from our consciousness. We observe a continuous activity of our soul. Something lasting underlies each of its acts and reveals itself as lasting on particular occasions (through memory), without exerting a lasting influence on phenomena. Thus something lasting is constantly entering our soul (with every act of thought), yet it exerts no lasting%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0545}{AppIII}{529}\WHead{R}{529}{III. Philosophy of Nature.}\WSig{\textsc{Riemann}'s collected mathematical works.}{34}}%
\Folio{R-0545}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0545}{529}}%
influence on the world of phenomena. Thus every act of our soul has something lasting underlying it, something that enters our soul with that act but at the same instant vanishes completely from the world of phenomena.

Led by this fact, I put forward the hypothesis that space is filled with a substance that continually flows into the ponderable atoms and there vanishes from the world of phenomena (the world of bodies).

Both hypotheses can be replaced by the single one that in all ponderable atoms substance is constantly passing from the world of bodies into the world of mind. The cause of the substance's vanishing there is to be sought in the mental substance formed there immediately before, and ponderable bodies are accordingly the place where the world of mind intervenes in the world of bodies\WMark{*)}\PrintNote{R-0545-1}{529}{\WMark{*)}\, A definite amount of substance proportional to the force of gravitation enters each ponderable atom at every instant and vanishes there.\par It is a consequence of psychology on \textls{Herbartian} foundations that substantiality belongs not to the soul but to each individual idea formed in us.}.

The effect of universal gravitation, the first thing to be explained from this hypothesis, is, as we know, fully determined in every part of space if the potential function \(P\) of all the ponderable masses is given for that part of space, or, what amounts to the same thing, if a function \(P\) of position is given such that the ponderable masses contained within a closed surface \(S\) amount to \(\frac{1}{4\pi}\int\frac{\partial P}{\partial p}\,dS\).

Now if we assume that the space-filling substance is an incompressible homogeneous fluid without inertia, and that in equal times the amounts flowing into each ponderable atom are always equal and proportional to its mass, then evidently the pressure that the ponderable atom experiences will be (proportional to the velocity of the motion of the substance at the location of the atom(?))

The effect of universal gravitation on a ponderable atom can thus be expressed by the pressure of the space-filling substance in its immediate neighborhood and can be thought of as depending on that pressure.

It follows necessarily from our hypothesis that the space-filling substance must propagate the oscillations that we perceive as light and heat.

Consider a simply polarized ray, and let \(x\) denote the distance of an indeterminate point on it from a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0546}{AppIII}{530}\WHead{L}{530}{Fragments of Philosophical Content.}}%
\Folio{R-0546}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0546}{530}}%
fixed starting point, and \(y\) its displacement at time \(t\). Then, because the velocity of propagation of the oscillations in space free of ponderable bodies is very nearly constant (equal to \(\alpha\)) under all circumstances, the equation
\[ y = f(x + \alpha t) + \varphi(x - \alpha t) \]
must hold at least very nearly.

If it held exactly, then
\[ \frac{\partial y}{\partial t} = \alpha\alpha\int^{t}\frac{\partial^2 y}{\partial x^2}\,d\tau \]
would have to hold; but the equation
\[ \frac{\partial y}{\partial t} = \alpha\alpha\int^{t}\frac{\partial^2 y}{\partial x^2}\,\varphi(t - \tau)\,d\tau \]
can plainly also fit our experience, even if \(\varphi(t - \tau)\) is not equal to 1 for all positive values of \(t - \tau\) (decreasing indefinitely as \(t - \tau\) increases), so long as it differs very little from 1 over a sufficiently long period.\,\Wdots{4}

Let us express the positions of the particles of the substance at a given time \(t\) in a rectangular coordinate system, and let the coordinates of an unspecified point \(O\) be \(x, y, z\). Similarly, let the coordinates of the point \(O'\), also referred to a rectangular coordinate system, be \(x', y', z'\). Then \(x', y', z'\) are functions of \(x, y, z\), and \(ds'^2 = dx'^2 + dy'^2 + dz'^2\) is equal to a homogeneous expression of the second degree in \(dx, dy, dz\). By a well-known theorem, we can always determine the linear expressions in \(dx, dy, dz\),
\begin{gather*}
\alpha_1\,dx + \beta_1\,dy + \gamma_1\,dz = ds_1\\
\alpha_2\,dx + \beta_2\,dy + \gamma_2\,dz = ds_2\\
\alpha_3\,dx + \beta_3\,dy + \gamma_3\,dz = ds_3,
\end{gather*}
in one way only, so that
\[ dx'^2 + dy'^2 + dz'^2 = G_1^2\,ds_1^2 + G_2^2\,ds_2^2 + G_3^2\,ds_3^2 \]
while
\[ ds^2 = dx^2 + dy^2 + dz^2 = ds_1^2 + ds_2^2 + ds_3^2. \]
The quantities \(G_1 - 1\), \(G_2 - 1\), \(G_3 - 1\) are then called the principal dilatations of the particle of substance at \(O\) in passing from the former shape to the latter. I denote them by \(\lambda_1\), \(\lambda_2\), \(\lambda_3\).

I now assume that the difference between the earlier shapes of the particle of substance and its shape at time \(t\) gives rise to a force that strives to change the latter, and that the influence of an earlier shape (caeteris paribus) is smaller the longer before \(t\) it%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0547}{AppIII}{531}\WHead{R}{531}{III. Philosophy of Nature.}\WSig{}{34*}}%
\Folio{R-0547}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0547}{531}}%
occurred, so much so that beyond a certain limit all earlier shapes can be neglected. I further assume that those states that still exert an appreciable influence differ so little from the state at time \(t\) that the dilatations can be treated as infinitely small. The forces that strive to diminish \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) can then be taken as linear functions of \(\lambda_1\), \(\lambda_2\), \(\lambda_3\); and because of the homogeneity of the ether we get the following expression for the total moment of these forces (the force that strives to diminish \(\lambda_1\) must be a function of \(\lambda_1\), \(\lambda_2\), \(\lambda_3\) that remains unchanged when we interchange \(\lambda_2\) and \(\lambda_3\), and the other forces must follow from it when \(\lambda_2\) is interchanged with \(\lambda_1\), and \(\lambda_3\) with \(\lambda_1\)):
\[
\delta\lambda_1\,(a\lambda_1+b\lambda_2+b\lambda_3)+\delta\lambda_2\,(b\lambda_1+a\lambda_2+b\lambda_3)+\delta\lambda_3\,(b\lambda_1+b\lambda_2+a\lambda_3),
\]
or, with a slightly different meaning for the constants,
\begin{align*}
\delta\lambda_1\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)+b\lambda_1\bigr)&+\delta\lambda_2\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)+b\lambda_2\bigr)\\
&+\delta\lambda_3\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)+b\lambda_3\bigr)\\
=\tfrac{1}{2}\,\delta\,\bigl(a(\lambda_1+\lambda_2+\lambda_3)^2&+b(\lambda_1^2+\lambda_2^2+\lambda_3^2)\bigr).
\end{align*}

We can now take the moment of force that strives to change the shape of the infinitely small particle of substance at \(O\) to result from forces that strive to change the lengths of the line elements ending at \(O\). This leads to the following law of action: if \(dV\) denotes the volume of an infinitely small particle of substance at \(O\) at time \(t\), and \(dV'\) the volume of the same particle of substance at time \(t'\), then the force arising from the difference between the two states of the substance and striving to lengthen \(ds\) is expressed by
\[
a\,\frac{dV-dV'}{dV}+b\,\frac{ds-ds'}{ds}.
\]

The first part of this expression comes from the force with which a particle of substance resists a change of volume without a change of shape, the second from the force with which a physical line element resists a change of length.

Now there is no reason to assume that the effects of the two causes change with time according to the same law. So if we combine the effects of all earlier shapes of a particle of substance on the change of the line element \(ds\) at time \(t\), the value of \(\frac{\delta ds}{dt}\) that they strive to bring about is given by
\[
=\int\limits_{-\infty}^{t}\frac{dV'-dV}{dV}\,\psi(t-t')\,\delta t'+\int\limits_{-\infty}^{t}\frac{ds'-ds}{ds}\,\varphi(t-t')\,\delta t'.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0548}{AppIII}{532}\WHead{L}{532}{Fragments of Philosophical Content.}}%
\Folio{R-0548}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0548}{532}}%
\noindent What, then, must the functions \(\psi\) and \(\varphi\) be like for gravitation, light, and radiant heat to be mediated by the space-filling substance?
\WRule

The effects of ponderable matter on ponderable matter are:

\noindent\hangindent=2.5em\hspace*{1.2em}1) Forces of attraction and repulsion inversely proportional to the square of the distance.

\noindent\hangindent=2.5em\hspace*{1.2em}2) Light and radiant heat.

Both classes of phenomena can be explained if we assume that a homogeneous substance fills all of infinite space, and that each particle of substance acts directly only on its neighborhood.

We can think of the mathematical law by which this happens as split into

\noindent\hangindent=2.5em\hspace*{1.2em}1) the resistance that a particle of substance offers to a change in volume, and

\noindent\hangindent=2.5em\hspace*{1.2em}2) the resistance that a physical line element offers to a change in length.

Gravitation and electrostatic attraction and repulsion rest on the first part; the propagation of light and heat, and electrodynamic or magnetic attraction and repulsion, rest on the second.
\WRule

\begin{center}
\textbf{3. Gravitation and light.}
\end{center}

\textls{Newton's} explanation of the motions of falling bodies and the motions of the celestial bodies consists in assuming the following causes:

1. There is an infinite space with the properties that geometry ascribes to it, and there are ponderable bodies that change their position in it only continuously.

2. At every instant there exists in every ponderable point a cause definite in magnitude and direction, by virtue of which it has a definite motion (matter in a definite state of motion). The measure of this cause is the velocity\WMark{*)}\PrintNote{R-0548-1}{532}{\WMark{*)}\, Every material body, if it were alone in space, would either remain where it was or move through space in a straight line at an unchanging velocity.\par This law of motion cannot be explained by the principle of sufficient reason. That the body continues its motion must have a cause, which can be sought only in the inner state of matter.}.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0549}{AppIII}{533}\WHead{R}{533}{III. Philosophy of Nature.}}%
\Folio{R-0549}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0549}{533}}%
The phenomena to be explained here do not yet lead us to assume that ponderable bodies have different masses.

3. At every instant there exists at each point of space a cause definite in magnitude and direction (accelerating force), which imparts to each ponderable point located there a definite motion, the same for all, which combines geometrically with the motion it already has.

4. In each ponderable point there exists a cause definite in magnitude (absolute gravity), by virtue of which there is at every point of space an accelerating force inversely proportional to the square of its distance from that ponderable point and directly proportional to the gravity of that ponderable point. This force combines geometrically with all the other accelerating forces present there\WMark{*)}\PrintNote{R-0549-1}{533}{\WMark{*)}\, The same ponderable point at two different places would undergo changes of motion whose directions coincide with the directions of the forces and whose magnitudes are in the same ratio as the forces.\par Thus the force divided by the change of motion always gives the same quotient for the same ponderable point. This quotient differs for different ponderable points and is called their mass.}.

I look for the cause definite in magnitude and direction (accelerating force of gravity) that, according to 3., is present at every point of space, in the form of motion of a substance continuously spread through all of infinite space. More precisely, I assume that the direction of the motion is the same as that of the force it is to explain, and that its velocity is proportional to the magnitude of the force. We can thus picture this substance as a physical space whose points move in geometric space.

On this assumption all effects exerted by ponderable bodies on ponderable bodies through empty space must be propagated by this substance. So the forms of motion that constitute the light and heat that the celestial bodies send one another must also be forms of motion of this substance. These two phenomena, however, gravitation and the motion of light through empty space, are the only ones that would have to be explained \textls{solely} from motions of this substance.

I now assume that the actual motion of the substance in empty space is composed of the motion that must be assumed to explain gravitation and the motion that must be assumed to explain light.

The further development of this hypothesis falls into two parts, since we have to find%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0550}{AppIII}{534}\WHead{L}{534}{Fragments of Philosophical Content.}}%
\Folio{R-0550}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0550}{534}}%
1. The laws of the motions of the substance that must be assumed to explain the phenomena.

2. The causes by which these motions can be explained.

The first task is mathematical, the second metaphysical. As for the latter, I note in advance that its aim is not to explain things by causes that strive to change the distance between two points of the substance. This mode of explanation by forces of attraction and repulsion owes its general use in physics not to any immediate self-evidence (any special conformity to reason), nor, apart from electricity and gravity, to any particular ease, but rather to the fact that \textls{Newton's} law of attraction, contrary to its discoverer's view, was so long held to require no further explanation\WMark{*)}\PrintNote{R-0550-1}{534}{\WMark{*)}\, \textls{Newton} says: “That gravity should be innate, inherent, and essential to matter, so that one body may act upon another at a distance through a vacuum, without the mediation of anything else, by and through which their action and force may be conveyed from one to another, is to me so great an absurdity, that I believe no man who has in philosophical matters a competent faculty of thinking can ever fall into it.” See the third letter to \textls{Bentley}.}.

{\hangindent=1.5em\hangafter=1\noindent I. \textls{Laws of the motion of the substance that, on our assumption, causes the phenomena of gravitation and light.}\par}

Expressing the position of a point of space by rectangular coordinates \(x_1\), \(x_2\), \(x_3\), I denote the components of velocity at that point at time \(t\), parallel to their axes, by \(u_1, u_2, u_3\) for the motion that causes the phenomena of gravitation, by \(w_1, w_2, w_3\) for the motion that causes the phenomena of light, and by \(v_1, v_2, v_3\) for the actual motion, so that \(v=u+w\). As will follow from the laws of motion themselves, if at one instant the substance has the same density everywhere, it always keeps that same density throughout; I shall therefore take it at time \(t\) to be \(=1\) everywhere.

\begin{center}
\textbf{a. Motion causing only phenomena of gravitation.}
\end{center}

The force of gravity at each point is determined by the potential function \(V\), whose partial derivatives \(\frac{\partial V}{\partial x_1}, \frac{\partial V}{\partial x_2}, \frac{\partial V}{\partial x_3}\) are the components of the force of gravity; and this \(V\) in turn is determined by the following conditions (apart from a constant that can be added):%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0551}{AppIII}{535}\WHead{R}{535}{III. Philosophy of Nature.}}%
\Folio{R-0551}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0551}{535}}%
1. \(dx_1\,dx_2\,dx_3\left(\frac{\partial^2 V}{\partial x_1^2}+\frac{\partial^2 V}{\partial x_2^2}+\frac{\partial^2 V}{\partial x_3^2}\right)\) is \(=0\) outside the attracting bodies and has an unchanging value for each element of a ponderable body. This is the product of \(-4\pi\) and the absolute magnitude of the force of attraction that must be attributed to that element according to the theory of attraction and is to be denoted by \(dm\).

2. If all the attracting bodies lie within a finite region of space, then at infinite distance \(r\) from a point of that region, \(r\frac{\partial V}{\partial x_1}\), \(r\frac{\partial V}{\partial x_2}\), \(r\frac{\partial V}{\partial x_3}\) are infinitely small.

On our hypothesis, then, \(\frac{\partial V}{\partial x}=u\), and consequently
\[dV=u_1\,dx_1+u_2\,dx_2+u_3\,dx_3.\]
This includes the conditions
\[\frac{\partial u_2}{\partial x_3}-\frac{\partial u_3}{\partial x_2}=0,\quad\frac{\partial u_3}{\partial x_1}-\frac{\partial u_1}{\partial x_3}=0,\quad\frac{\partial u_1}{\partial x_2}-\frac{\partial u_2}{\partial x_1}=0,\tag*{(1)}\]

\[\left(\frac{\partial u_1}{\partial x_1}+\frac{\partial u_2}{\partial x_2}+\frac{\partial u_3}{\partial x_3}\right)dx_1\,dx_2\,dx_3=-4\pi dm,\tag*{(2)}\]
and
\[ru_1=0,\quad ru_2=0,\quad ru_3=0,\quad\text{for }r=\infty.\tag*{(3)}\]

Conversely, if the quantities \(u\) satisfy these conditions, they too are equal to the components of the force of gravity. For conditions (1) allow for a function \(U\) whose differential is \(dU=u_1\,dx_1+u_2\,dx_2+u_3\,dx_3\) and whose derivatives are therefore \(\frac{\partial U}{\partial x}=u\), while the other conditions then give \(U=V+\mathrm{const.}\)\WMark{*)}\PrintNote{R-0551-1}{535}{\WMark{*)}\, This function \(U\), then, is given by experience (from the relative motions) by means of the general laws of motion, but only up to a linear function of the coordinates, since we can observe only relative motions.

The way we determine this function rests on the following mathematical theorem: a function \(V\) of position is determined within a finite region of space (apart from a constant), provided it is not to be discontinuous along a surface and \(\left(\frac{\partial^2 V}{\partial x_1^2}+\frac{\partial^2 V}{\partial x_2^2}+\frac{\partial^2 V}{\partial x_3^2}\right)dx_1\,dx_2\,dx_3\) is given for all elements of that region, and either \(V\) or its derivative for an inward displacement normal to the boundary is given at the boundary. The following points are to be kept in mind:

1. If this derivative\Sic{125} at the boundary element \(ds\) is denoted by \(\frac{\partial V}{\partial p}\), then in the latter case \(\displaystyle\int\sum\frac{\partial^2 V}{\partial x^2}\,dx_1\,dx_2\,dx_3\) over the whole region must be \(\displaystyle=-\int\frac{\partial V}{\partial p}\,ds\) over its boundary; but otherwise all the data in both cases can be chosen arbitrarily and are therefore necessary to determine the function.\par \indent 2. For an element of space where \(\displaystyle\sum\frac{\partial^2 V}{\partial x^2}\) becomes infinitely large, the product of the two must be replaced by \(\displaystyle-\int\frac{\partial V}{\partial p}\,ds\) over the boundary of that element.

3. If \(\displaystyle\sum\frac{\partial^2 V}{\partial x^2}\) has a nonzero value only within a finite region, the boundary condition can be replaced by requiring that at infinite distance \(R\) from a point in that region, \(R\frac{\partial V}{\partial x}\) be infinitely small.}.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0552}{AppIII}{536}\WHead{L}{536}{Fragments of Philosophical Content.}}%
\Folio{R-0552}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0552}{536}}%
\begin{center}\textbf{b. Motion causing only phenomena of light.}\end{center}

The motion we must assume in empty space to explain the phenomena of light can be thought of (by a theorem) as composed of plane waves, that is, of motions whose form is constant along every plane of a family of parallel planes (wave planes). Each such system of waves then consists (as experience shows) of motions parallel to the wave plane, which propagate perpendicular to the wave plane at a constant velocity \(c\) that is the same for all forms of motion (kinds of light).

For such a system of waves, let \(\xi_1, \xi_2, \xi_3\) be rectangular coordinates of a point in space, the first perpendicular and the others parallel to the wave plane, and let \(\omega_1, \omega_2, \omega_3\) be the velocity components parallel to them at this point at time \(t\). Then
\[\frac{\partial\omega}{\partial\xi_2}=0,\quad\frac{\partial\omega}{\partial\xi_3}=0.\]
Experience tells us first that
\[\omega_1=0,\]
and second that the motion consists of a motion traveling toward the positive side and a motion traveling toward the negative side of the wave plane, both with velocity \(c\). If \(\omega'\) are the velocity components of the former and \(\omega''\) those of the latter, then the \(\omega'\) are unchanged when \(t\) increases by \(dt\) and \(\xi_1\) by \(cdt\), and the \(\omega''\) when \(t\) increases by \(dt\) and \(\xi_1\) by \(-cdt\), and we have \(\omega=\omega'+\omega''\). It follows that
\[\left(\frac{\partial\omega'}{\partial t}+c\frac{\partial\omega'}{\partial\xi_1}\right)dt=0,\qquad\left(\frac{\partial\omega''}{\partial t}-c\frac{\partial\omega''}{\partial\xi_1}\right)dt=0,\]

\[\frac{\partial^2\omega'}{\partial t^2}=-c\frac{\partial^2\omega'}{\partial\xi_1\,\partial t}=cc\frac{\partial^2\omega'}{\partial\xi_1^2},\qquad\frac{\partial^2\omega''}{\partial t^2}=c\frac{\partial^2\omega''}{\partial\xi_1\,\partial t}=cc\frac{\partial^2\omega''}{\partial\xi_1^2},\]
and hence
\[\frac{\partial^2\omega}{\partial t^2}=cc\frac{\partial^2\omega}{\partial\xi_1^2}\cdot.\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0553}{AppIII}{537}\WHead{R}{537}{III. Philosophy of Nature.}}%
\Folio{R-0553}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0553}{537}}%
\noindent These equations give the following symmetric equations:
\begin{gather*}
\frac{\partial\omega_1}{\partial\xi_1}+\frac{\partial\omega_2}{\partial\xi_2}+\frac{\partial\omega_3}{\partial\xi_3}=0,\\
\frac{\partial^2\omega}{\partial t^2}=cc\left(\frac{\partial^2\omega}{\partial\xi_1^2}+\frac{\partial^2\omega}{\partial\xi_2^2}+\frac{\partial^2\omega}{\partial\xi_3^2}\right),
\end{gather*}
which, expressed in the original coordinate system, become equations of the same form, that is,
\[\frac{\partial w_1}{\partial x_1}+\frac{\partial w_2}{\partial x_2}+\frac{\partial w_3}{\partial x_3}=0,\tag*{(1)}\]
and
\[\frac{\partial^2 w}{\partial t^2}=cc\left(\frac{\partial^2 w}{\partial x_1^2}+\frac{\partial^2 w}{\partial x_2^2}+\frac{\partial^2 w}{\partial x_3^2}\right)\cdot.\tag*{(2)}\]
These equations hold for every plane wave passing through the point \((x_1, x_2, x_3)\) at time \(t\) and consequently also for the motion composed of them all.

\begin{center}\textbf{c. Motion causing phenomena of both kinds.}\end{center}

The conditions found for \(u\) and \(w\) give the following conditions for \(v\), or laws of motion of the substance in empty space:
\[\frac{\partial v_1}{\partial x_1}+\frac{\partial v_2}{\partial x_2}+\frac{\partial v_3}{\partial x_3}=0,\tag*{(I)}\]

\[\begin{gathered}
\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\left(\frac{\partial v_2}{\partial x_3}-\frac{\partial v_3}{\partial x_2}\right)=0\\
\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^{2}+\partial_{x_3}^2)\Bigr)\left(\frac{\partial v_3}{\partial x_1}-\frac{\partial v_1}{\partial x_3}\right)=0\\
\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\left(\frac{\partial v_1}{\partial x_2}-\frac{\partial v_2}{\partial x_1}\right)=0,
\end{gathered}\tag*{(II)}\]
as is easy to see by carrying out the operations.

These equations show that the motion of a point of the substance depends only on the motions in the adjacent parts of space and time, and that its (complete) causes can be sought in the action of its neighborhood.

Equation (I) proves our earlier assertion that the density stays unchanged during the motion of the substance; for
\[\left(\frac{\partial v_1}{\partial x_1}+\frac{\partial v_2}{\partial x_2}+\frac{\partial v_3}{\partial x_3}\right)dx_1\,dx_2\,dx_3\,dt,\]
which by this equation is \(=0\), expresses the amount of substance flowing into the element of space \(dx_1\,dx_2\,dx_3\) in the element of time \(dt\), and so the amount of substance contained in it remains constant.

Conditions (II) are equivalent to the condition that
\[\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,(v_1\,dx_1+v_2\,dx_2+v_3\,dx_3)\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0554}{AppIII}{538}\WHead{L}{538}{Fragments of Philosophical Content.}}%
\Folio{R-0554}{Works\enspace / \enspace Appendix III}{rie-rest}{\PrintNumber{R-0554}{538}}%
\noindent be equal to an exact differential \(dW\). Now
\[\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,(w_1\,dx_1+w_2\,dx_2+w_3\,dx_3)=0,\]
and consequently
\[\begin{aligned}dW&=\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,(u_1\,dx_1+u_2\,dx_2+u_3\,dx_3)\\&=\Bigl(\partial_t^2-cc(\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\Bigr)\,dV,\end{aligned}\]
or, since \((\partial_{x_1}^2+\partial_{x_2}^2+\partial_{x_3}^2)\,dV=0\),
\[=d\frac{\partial^{2}V}{\partial t^2}\cdot.\]
\begin{center}\Wrowdots{11}{.39\linewidth}\end{center}

\begin{center}\textbf{d. Common expression for the laws of the motion of substance and the action of gravity upon the motion of ponderable bodies.}\end{center}

The laws of these phenomena can be summed up by requiring that the variation of the integral
\[\begin{aligned}&\tfrac{1}{2}\int\Bigl[\sum\Bigl(\frac{\partial\eta_\iota}{\partial t}\Bigr)^2-cc\Bigl[\Bigl(\frac{\partial\eta_2}{\partial x_3}-\frac{\partial\eta_3}{\partial x_2}\Bigr)^2+\Bigl(\frac{\partial\eta_3}{\partial x_1}-\frac{\partial\eta_1}{\partial x_3}\Bigr)^2+\Bigl(\frac{\partial\eta_1}{\partial x_2}-\frac{\partial\eta_2}{\partial x_1}\Bigr)^2\Bigr]\Bigr]\Sic{126}dx_1\,dx_2\,dx_3\,dt\\&\qquad+\int V\Bigl(\sum\frac{\partial^2\eta_\iota}{\partial x_\iota\,\partial t}dx_1\,dx_2\,dx_3+4\pi dm\Bigr)dt+2\pi\int dm\sum\Bigl(\frac{\partial x_\iota}{\partial t}\Bigr)^2dt\end{aligned}\]
vanish under suitable boundary conditions.

In this expression the first two integrals are to be extended over all of geometric space, the remaining ones over all elements of ponderable bodies, while the coordinates of each element of a ponderable body are to be determined as functions of time, and \(\eta_1, \eta_2, \eta_3\), \(V\) as functions of \(x_1, x_2, x_3\) and \(t\), in such a way that a variation of them satisfying the boundary conditions produces only a second-order variation of the integral.

The quantities \(\frac{\partial\eta}{\partial t}(=v)\) are then equal to the velocity components of the motion of the substance, and \(V\) is the potential at time \(t\) at the point \((x_1, x_2, x_3)\).

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-R-0555,level=1]{The life of Bernhard Riemann, by Richard Dedekind}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0555}{Life}{539}\WHead{N}{}{}}%
\PrintInfo{\WPage{R}{0556}{Life}{540}\WHead{N}{}{}}%
\Folio{R-0555}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0555}{539}--\PrintNumber{R-0556}{540}}%
\begin{center}\Large The life of Bernhard Riemann.\end{center}
\WRule[.12\linewidth]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0557}{Life}{541}\WHead{N}{}{}}%
\Folio{R-0557}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0557}{541}}%
This account of Riemann's life is not meant in any way to bring out the significance of his scientific achievements or their relation to the past and present state of mathematics. It is meant, rather, only for readers who wish to learn something about the education, character, and outward circumstances of the great mathematician whose works now appear for the first time in a complete collection.

Georg Friedrich Bernhard Riemann was born on September 17, 1826, in Breselenz, a village in the Kingdom of Hanover near Dannenberg, close to the Elbe. His father, Friedrich Bernhard Riemann, was born in Boitzenburg on the Elbe in Mecklenburg, had served as a lieutenant under Wallmoden in the Wars of Liberation, and was the pastor in Breselenz. He was married to Charlotte, the daughter of Court Councilor Ebell of Hanover, and later moved with his family to the parish of Quickborn, about three hours away. Bernhard was the second of six children. His father awakened his eagerness to learn early and gave him nearly all his lessons himself until he went off to the Gymnasium. At five the boy took a great interest in history, in episodes from antiquity, and especially in the unhappy fate of Poland, which he made his father tell him about again and again. But very soon this receded into the background, and his unmistakable talent for arithmetic came to the fore; he knew no greater pleasure than making up difficult problems himself and then giving them to his brothers and sisters to solve. Later, from the time Bernhard was ten, his father had the help of the teacher Schulz in teaching the children. Schulz taught arithmetic and geometry well, but soon had to work very hard to follow his pupil's quicker and often better solution to a problem.

At the age of thirteen and a half Bernhard was confirmed by his father and then left his parents' home, where%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0558}{Life}{542}\WHead{L}{542}{B. Riemann's Life.}}%
\Folio{R-0558}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0558}{542}}%
a serious, devout spirit prevailed and family life was lively. His parents saw raising their children as their chief task; Riemann was bound to his family by the deepest love, and it lasted throughout the rest of his life. It speaks in the letters he writes to his loved ones far away, in which he shows the liveliest interest in everything that concerns his parents' home, down to the smallest happenings, and faithfully lets them share in all his joys and sorrows too.

At Easter 1840 Riemann came to Hanover, where his grandmother lived, and for two years—until her death—attended the Tertia of the Lyceum. At first, as might be expected from the education he had had until then, he had various difficulties to overcome, but soon his progress in the different subjects is praised, and he is always a diligent and obedient pupil. From this period in particular we have many letters Riemann wrote to his dear parents and brothers and sisters, telling them what was happening at school, often with a happy touch of humor. But his longing for his parents' home comes through most strongly; when the holidays draw near, he asks earnestly to be allowed to spend them in Quickborn, and long beforehand he thinks of ways to make the trip at as little cost as possible. For his parents' and siblings' birthdays he makes small purchases and takes pains to make sure they really come as a surprise. In his thoughts he still lives wholly in the family circle. But at times there is also a wistful note of complaint about how hard it is for him to mix with strangers. And the shyness that was a natural consequence of the secluded life he had led, and that to his distress sometimes gave even his teachers a wrong impression of him, never entirely left him in later years either. It often drove him to seek solitude and retreat into his own world of thought, where he showed the greatest boldness and freedom from prejudice.

After his grandmother's death, at Easter 1842 his father took him, apparently at his own request, to the Johanneum in Lüneburg, where he spent two years in Secunda and two in Prima before leaving for the university. The great fire of Hamburg took place very early in his time there. It made a deep impression on him, and he wrote to his parents about it in detail. Being closer to home and able to spend the holidays with his family in Quickborn helped make the rest of his school years a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0559}{Life}{543}\WHead{R}{543}{B. Riemann's Life.}}%
\Folio{R-0559}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0559}{543}}%
happy time for him. To be sure, the journey there and back, made mostly on foot, was a strain he was not always strong enough to bear. Already in this period the lovely letters of his mother, whom he was sadly soon to lose, show anxious concern for his health, and she often repeats her heartfelt warnings not to exert himself too much. He later lodged with the Gymnasium teacher Seffer, who took a lively interest in him and in whom, as his letters show, he found a fatherly friend and protector. He received good reports in other subjects too, but in mathematics they were always brilliant; when he left, he got a grade of one. His great gift for this science was recognized by the excellent headmaster Schmalfuss, who lent him mathematical works to study on his own and was often surprised and astonished when Riemann brought them back after only a few days and then showed in conversation that he had worked through them and grasped them fully. These studies alongside his schoolwork must have taken him well beyond the bounds of the mathematics taught at the Gymnasium and into the field of higher mathematics; as far as is known, he became acquainted with higher analysis by studying Euler's works; he is also said to have read Legendre's Théorie des Nombres at this time.

At the age of nineteen and a half Riemann entered the University of Göttingen at Easter 1846. His father, wholeheartedly devoted to his calling as a pastor, naturally wished him to devote himself to theology, and on April 25 Riemann did indeed enroll as a student of philology and theology. In taking this step, at odds with the inclination and gift for mathematics he had so plainly shown, he must have been moved above all by his large family's lack of means and by the hope of finding a position sooner and so easing his father's burden. Alongside his lectures in philology and theology, however, he also attended lectures in mathematics, in his very first summer semester on the numerical solution of equations with Stern and on terrestrial magnetism with Goldschmidt, then in the winter semester of 1846–1847 on the method of least squares with Gauss and on definite integrals with Stern. As he kept on with mathematics, he soon saw that the pull it had on him was too strong, and got his father's permission to devote himself entirely to his favorite subject.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0560}{Life}{544}\WHead{L}{544}{B. Riemann's Life.}}%
\Folio{R-0560}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0560}{544}}%
Although Gauss had now for nearly half a century held the undisputed rank of the greatest living mathematician, his teaching, stimulating as it was, was confined to a small field that belonged more to applied mathematics. Riemann's knowledge was already so advanced that in Göttingen at that time he could no longer expect to add substantially to it or to have it quickened by new ideas. So at Easter 1847 he entered the University of Berlin, where Jacobi, Lejeune Dirichlet, and Steiner drew many students around them by the brilliance of the discoveries they made the subject of their lectures. He remained there for two years, until Easter 1849, and among other things heard Dirichlet lecture on number theory, the theory of definite integrals and of partial differential equations, and Jacobi on analytical mechanics and higher algebra. Unfortunately very few letters from this time survive; in one of them (dated November 29, 1847) he tells how delighted he is that Jacobi, contrary to his original intention, has decided after all to lecture on mechanics. He came to know Eisenstein more closely, attending his lectures on the theory of elliptic functions in his first year. Riemann later said that they also discussed bringing complex quantities into the theory of functions, but had differed entirely about the principles on which this should be based. Eisenstein, he said, went no further than formal calculation, while he himself had recognized in the partial differential equation the essential definition of a function of a complex variable. It was probably during the fall vacation of 1847 that he first worked these ideas through, the ideas that were to guide the whole of his later career.

Little else about Riemann's life during his two years in Berlin can be learned from the letters. The great political events of 1848 stirred him deeply too; he witnessed the March Revolution and, as a member of the corps the students had formed, stood guard in the royal palace from 9 on the morning of March 24 until 1 in the afternoon the next day.

At Easter 1849, after also witnessing the arrival of the Frankfurt Imperial Deputation in Berlin, Riemann returned to Göttingen. Over the next three semesters he still attended some lectures in natural science and philosophy, among them, with the greatest interest, Wilhelm Weber's brilliant lectures on experimental physics. He later became very close to Weber, who remained his faithful friend and adviser%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0561}{Life}{545}\WHead{R}{545}{B. Riemann's Life.}\WSig{\textsc{Riemann}'s collected mathematical works.}{35}}%
\Folio{R-0561}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0561}{545}}%
until Riemann's death. During this period, while he was also pursuing philosophical studies that centered particularly on Herbart, the first seeds of his ideas in natural philosophy must have begun to develop. This, at least as far as his striving for a unified view of nature is concerned, seems to follow from a passage in the essay “On the scope, arrangement, and method of the teaching of natural science in the Gymnasium” that he wrote in November 1850 as a member of the pedagogical seminar, and in which he says: “Thus, for example, one can put together a completely self-contained mathematical theory that proceeds from the elementary laws that hold at the individual points to the processes in the continuously filled space actually given to us, without distinguishing whether it is a question of gravity, or electricity, or magnetism, or thermal equilibrium.” In the fall of 1850 he also joined the recently founded mathematical and physical seminar, directed by Professors Weber, Ulrich, Stern, and Listing, and took part especially in the experimental work in physics, though it often took him away from his main task, writing his doctoral dissertation. It was probably partly for this reason, but also partly because of the almost anxious care Riemann took with the writings he intended for print, a care that would later hold him back considerably in publishing his work, that he was not able to submit his paper “Foundations for a general theory of functions of a complex variable” to the Faculty of Philosophy until November of the following year, 1851. Gauss gave it a very favorable assessment, and when Riemann visited him, Gauss told him that for years he had been preparing a paper on the same subject, though it was of course not confined to that subject. The examination was on Wednesday, December 3, and the public disputation and conferral of the doctorate on Tuesday, December 16. To his father he writes: “I think the dissertation I have now finished has improved my prospects considerably; I also hope that in time I will learn to write more fluently and more quickly, especially if I seek more company, and once I have the chance to give lectures; so I am in good spirits now.” At the same time, thinking of the expense he has put his father to, he apologizes for not having tried harder to get the post of observer at the observatory left vacant by Goldschmidt's death%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0562}{Life}{546}\WHead{L}{546}{B. Riemann's Life.}}%
\Folio{R-0562}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0562}{546}}%
\WMark{*)}\PrintNote{R-0562-1}{546}{\WMark{*)}\, According to W. Weber, Gauss himself did not want Riemann to take the post. He had no doubt about Riemann's ability to fill it, in theory or in practice, but even then he thought so highly of Riemann's scientific importance that he feared the time-consuming and in part subordinate duties of the post might draw him altogether too far away from his proper field of work.}, and tells him that nothing stands in the way of his habilitation as a Privatdozent once he has his habilitation thesis ready. It seems that from early on he meant to take the theory of trigonometric series as its subject, and yet another two and a half years go by before his habilitation.

During the fall vacation of 1852, Lejeune Dirichlet, who knew him well from his time in Berlin, spent some time in Göttingen, and Riemann, who had just returned there from Quickborn, had the good fortune to see him almost every day. On his very first visit to the Krone, where Dirichlet was staying, and the following day at a luncheon at Sartorius von Waltershausen's, where Professor Dove from Berlin and Professor Listing were also present, he asked Dirichlet for advice about his work. He ranked him next to Gauss as the greatest mathematician then living. “The next morning,” Riemann writes to his father, “Dirichlet spent about two hours with me; he gave me such complete notes for my habilitation thesis that they've made the work much easier for me. Otherwise I might have had to spend a long time looking for some things in the library. He also went through my dissertation with me and was extremely kind to me in every way, which I could hardly have expected, given the great distance between him and me. I hope he won't forget me later either.” A few days later Wilhelm Weber too arrived back in Göttingen from the meeting of natural scientists in Wiesbaden; a fairly large party made a very rewarding excursion to Hohen Hagen, some hours away, and the next day Dirichlet and Riemann met again at Weber's house. The stimulus of such company did Riemann an immense amount of good, and he himself writes to his father about it: “You see that on the whole I haven't spent much time at home here yet; but I've worked all the harder in the mornings, and I find I've gotten further this way than if I sat over my books all day.”%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0563}{Life}{547}\WHead{R}{547}{B. Riemann's Life.}\WSig{}{35*}}%
\Folio{R-0563}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0563}{547}}%
In those days he also writes about his habilitation and the start of his lectures as things just about to happen, and he would surely have advanced much faster in his career if he had more often had such a spur. It was evidently at the beginning of 1853 that he turned almost exclusively to natural philosophy; his new ideas take on a definite shape, to which he always returns after every interruption. At last his habilitation thesis is finished too, and on December 28, 1853, he writes to his younger brother Wilhelm: “Things are going fairly well with my work now; I handed in my habilitation thesis\WMark{*)}\PrintNote{R-0563-1}{547}{\WMark{*)}\, On the representability of a function by a trigonometric series.} at the beginning of December and had to propose three topics for the trial lecture, one of which the Faculty then chooses. I had the first two ready and hoped they would take one of them; but Gauss had chosen the third\WMark{**)}\PrintNote{R-0563-2}{547}{\WMark{**)}\, On the hypotheses which lie at the foundations of geometry.}, and so I am in a bit of a fix again, because I still have to work that one out. I took up my other investigation into the connection between electricity, galvanism, light, and gravity again as soon as I finished my habilitation thesis, and I've come far enough with it that I can publish it in this form without hesitation. At the same time, though, I've become more and more certain that Gauss has also been working on it for several years and has told a few friends about it, Weber among them, under a pledge of secrecy—I think I can write this to you without your taking it for presumption—I hope it isn't too late for me now and that people will recognize that I found these things entirely on my own.”

About this time Riemann became W. Weber's assistant in the mathematical and physical seminar, and as such had to supervise the exercises of the new members and give a few talks as well. On June 26, 1854, he writes to his brother from Quickborn about how his work has gone since then: “Around Christmas, I think I wrote to you from Göttingen that I had finished my habilitation thesis at the beginning of December and handed it in to the dean, and also that I had soon taken up my investigation into the connection between the fundamental laws of physics again and got so absorbed in it that, when I was given the topic for my trial lecture at the colloquium, I couldn't tear myself%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0564}{Life}{548}\WHead{L}{548}{B. Riemann's Life.}}%
\Folio{R-0564}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0564}{548}}%
away from it right off. Soon afterward I fell ill, partly, I suppose, from thinking too hard and partly from sitting indoors so much in the bad weather; my old trouble came back and was very stubborn, and I couldn't get anywhere with my work. It wasn't until several weeks later, when the weather improved and I started seeing more people again, that my health got better. I've rented a place with a garden for the summer, and since then, thank God, I've had nothing to complain of about my health. About two weeks after Easter, when I'd finished another piece of work I could hardly avoid, I got down in earnest to preparing my trial lecture and finished it around Pentecost. Even so, it took a great deal of trouble to arrange to have my colloquium right away instead of having to go off to Quickborn again without getting it done. Gauss's health has gotten so bad lately, you see, that people are afraid he may die before the year is out, and he felt too weak to examine me. So, since I couldn't give lectures until next semester anyway, he wanted me to wait at least until August for his health to improve. I had already resigned myself to the inevitable. Then, after I had asked him again and again, he suddenly decided at noon on the Friday after Pentecost, ‘to get the thing off his hands,’ to set the colloquium for half past ten the next day, and so by one on Saturday I was happily through with it. — Now let me tell you quickly what the other work that kept me busy around Easter was all about. During the Easter vacation Kohlrausch—a son of the senior school councilor, and a cousin and brother-in-law of Schmalfuss—who is now a professor in Marburg, spent two weeks visiting Weber to do an experimental investigation of electricity with him, since Weber had done the preliminary work and designed and built the apparatus for one part of the investigation, and Kohlrausch for the other. I took part in their experiments and got to know Kohlrausch then. Some time before this, Kohlrausch had made and published very precise measurements of a phenomenon that hadn't been investigated before (the residual charge in the Leyden jar), and through my general investigations into the connection between electricity, light, and magnetism I had found the explanation for it. I spoke to K. about it, and that was what led me to work out the theory of the phenomenon for him and send it to him. And now Kohlrausch has%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0565}{Life}{549}\WHead{R}{549}{B. Riemann's Life.}}%
\Folio{R-0565}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0565}{549}}%
written back very kindly, offered to send my work to Poggendorff, the editor of the Annalen der Physik und Chemie in Berlin, to be printed, and invited me to visit him during this fall's vacation to pursue the matter further. This matters to me because it's the first time I've been able to apply my work to a phenomenon that wasn't known before, and I hope that publishing this paper will help my larger work get a favorable reception. Here in Quickborn, then, I'll probably be busy partly getting this paper printed, since I'll probably be sent the proof sheets, and partly preparing a course of lectures for next semester.”

As for the first part of the letter, it should be added that Riemann made his trial lecture on the hypotheses of geometry much harder to prepare by trying to make it as intelligible as possible to all members of the Faculty, even those with no mathematical training. But this in fact made the paper an admirable masterpiece of exposition as well: without giving the analytical investigation itself, it sets out its course so precisely that the investigation can be reconstructed in full by following its directions. Contrary to custom, Gauss had chosen not the first of the three proposed topics but the third, because he was eager to hear how so young a man would handle so difficult a subject. The lecture surpassed all his expectations and left him utterly astonished, and on his way back from the Faculty meeting he spoke to Wilhelm Weber with the highest praise, and with an excitement rare in him, of the depth of the ideas Riemann had presented.

After a long stay in Quickborn, Riemann returned to Göttingen in September to attend the meeting of natural scientists. At the urging of Weber and Stern, he decided to give a talk in the mathematical, physical, and astronomical section on how electricity spreads in nonconductors. He writes to his father about it: “It was my turn to speak on Thursday, and since no other talk had been announced for that session of our section, I worked the subject out a little further the evening before, so as to fill a fair part of the usual time for a session. At first I'd meant just to state briefly the law I was going to present, but now I applied it to several phenomena as well and showed%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0566}{Life}{550}\WHead{L}{550}{B. Riemann's Life.}}%
\Folio{R-0566}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0566}{550}}%
that it agreed with experience. I was less fluent in that last part, of course, but I think adding it made the whole talk more effective; I spoke for about \({}^{5}\!/_{4}\) hours. — Having spoken once in public at the meeting has given me a little more courage again for my lectures; but at the same time I've seen what a great difference it makes whether one's ideas have been clear for some time or one has been working on them up to the last minute. I hope that six months from now I'll already be able to think about my lectures more calmly, and not let them spoil my stay in Quickborn and my time with you all again, as they did last time.” He had also met Kohlrausch again in Göttingen; after some further correspondence, however, Riemann decided not to publish his essay on the residual charge in the Leyden jar, presumably because he was reluctant to make a change that had been suggested to him. Instead, the essay on the theory of Nobili's colored rings appeared in Poggendorff's Annalen, and he writes about it to his older sister Ida: “The subject is important because it gives us a way to make very precise measurements and to use them for a very precise test of the laws that govern how electricity moves.”

In the same letter, dated October 9, 1854, he writes with great joy that his first course of lectures is going ahead: more listeners than he had expected, about eight, had signed up. The subject was the theory of partial differential equations with applications to physical problems. He took as his model, for the most part, the lectures Dirichlet had given in Berlin under the same title. On November 18, 1854, he writes to his father about his lecturing: “My life here has gradually settled into a fairly regular, unvarying routine. I've been able to give my lectures regularly so far; my initial self-consciousness has mostly worn off and I'm getting used to thinking more about the listeners than about myself and reading their faces to see whether I should move on or explain the matter some more.” There can be no doubt, however, that speaking before an audience caused him great difficulty in the first years of his teaching career. His brilliant power of thought and his foreseeing imagination usually led him, as was especially%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0567}{Life}{551}\WHead{R}{551}{B. Riemann's Life.}}%
\Folio{R-0567}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0567}{551}}%
apparent in casual conversations on scientific subjects, to take very great steps that were not easy to follow; and when asked to explain some of the intermediate steps of his reasoning more closely, he could be taken aback, and it took him some effort to fall in with the other person's slower train of thought and quickly clear up their doubts. So too in his lectures, watching his listeners' faces, as he writes above, often threw him badly off when, sometimes quite to his surprise, he thought he had to give a separate proof of a point that was almost self-evident to him. But this wore off with longer practice, and the comparatively large number of his students is due not only to the attraction of his name, made famous by works of the greatest depth, but also to his way of lecturing. He always prepared his lectures with great care, and in them he managed to guide his listeners past the great difficulties that stand in the way of coming to grips with the new principles he created.

On February 23, 1855, Gauss died, and soon afterward Lejeune Dirichlet was called from Berlin to Göttingen. On this occasion efforts were made on several sides to have Riemann appointed extraordinary professor, but in vain. All that was secured was an annual stipend of 200 thalers from the government. Small as this sum was, it brought considerable relief to Riemann, who at this time and for some time afterward must often have looked gloomily to the future. A succession of sad years began, in which one painful blow after another fell on him. That same year, 1855, he lost his father and a sister, Clara. The old, dearly loved home in Quickborn was left behind; his three sisters went to live with their brother Wilhelm in Bremen, where he was a postal secretary, and from then on he took on the responsibility of supporting the family.

Riemann now turned with renewed zeal to his investigations into the theory of Abelian functions, which he had begun in 1851 and 1852, and for the first time made that theory the subject of his lectures, from Michaelmas 1855 to Michaelmas 1856. Three listeners took part: Schering, Bjerknes, and his colleague Dedekind. In the summer of 1856 he was appointed an assessor in the mathematical class of the Göttingen Society of Sciences. In that capacity, on November 2 he submitted his paper on Gauss's series, and on that same%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0568}{Life}{552}\WHead{L}{552}{B. Riemann's Life.}}%
\Folio{R-0568}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0568}{552}}%
day he wrote to his brother: “I also hope my work will bear fruit. My paper, as I already wrote to you, is now ready for print, and perhaps the Society will print it in its publications, quite an honor, of course, since the only mathematical papers they've carried in the past 50 years have been by Gauss. The mathematical section of the Society, made up of Weber, Ulrich, and Dirichlet, will probably recommend printing my paper, at least judging by what Weber says. — I'm fairly satisfied with my lectures, that is, with how many people are coming, especially considering how few new students have arrived. There are no mathematicians at all among them, and that's probably also why Dedekind and Westphal haven't gotten their private lectures going. On the four days I've lectured, I had first three listeners, then four, and the last two times five; but one of them was probably just sitting in. I'm very glad to have some listeners from the first few semesters this time, instead of just from the sixth and later semesters as usual, because I take it as a sign that my lectures are getting easier to understand. Even so, I still can't say that my lectures have really gotten going, because no one has signed up with me yet, and so it is still possible that the gentlemen in my audience will leave me in the lurch. — From now on I'll give all my free time to the work on Abelian functions I told you about. Shortly before I got back here to Göttingen, the editor in chief of the mathematical journal, Dr. Borchardt from Berlin, was here too, and he had Dirichlet and Dedekind pass on a request that I send him an account of my investigations into Abelian functions as soon as possible, however rough it might be. Weierstrass is publishing a great deal just now, but the issue that has just come out, which Scherk told me about, contains only the first preparations for his theory.”

He did in fact now devote all his energies to writing up this work, so that he was able to send the manuscripts to Berlin, the first three shorter papers on May 18 and the fourth, longer one on July 2, 1857. But the excessive exertion had badly affected his health, and at the end of the summer semester he was in a state of mental exhaustion that left him deeply downcast. To refresh himself and regain his strength he stayed for a few weeks in Harzburg. His friend Ritter (then a teacher%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0569}{Life}{553}\WHead{R}{553}{B. Riemann's Life.}}%
\Folio{R-0569}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0569}{553}}%
at the Polytechnic in Hanover, now a professor in Aachen) went with him for a few days, and later his colleague Dedekind followed him there, and the two took many walks together and longer excursions into the Harz as well. On walks like these his spirits brightened and his confidence in others and in himself grew; his harmless joking and the freedom with which he talked about scientific subjects made him the most delightful and stimulating companion. At this time his thoughts turned again to natural philosophy, and one evening after returning from a strenuous hike he reached for Brewster’s Life of Newton and spoke at length and with admiration of the letter to Bentley in which Newton himself asserts the impossibility of direct action at a distance.

Soon after his return to Göttingen he was appointed extraordinary professor in the Faculty of Philosophy on November 9, 1857, and his stipend was raised from 200 thalers to 300 thalers. But almost at the same time the death of his dearly loved brother Wilhelm shook him to the depths. He now takes full responsibility for his three surviving sisters and urges them earnestly to move to Göttingen to live with him before the winter is out. They did so at the beginning of March 1858, but only after death had taken their youngest sister, Marie, from them too. After so many blows, living with his sisters did much to lift his deeply depressed spirits, and the recognition that his works now began to receive in wider circles too, slowly though it came, gradually restored his diminished confidence and gave him fresh courage for new work. He had already written the essay “A contribution to electrodynamics,” much discussed later, about which he writes to his sister Ida: “I've submitted my discovery about the connection between electricity and light to the Royal Society here. From some remarks I've heard about it, I have to conclude that Gauss put forward a theory of this connection different from mine and shared it with his closest acquaintances. But I am quite convinced that mine is the right one and that in a couple of years it will be generally recognized as such.” As is well known, he soon withdrew this work again and did not publish it later either, probably because he himself was no longer satisfied with the derivation it contained.

During the fall vacation of 1858 he became acquainted with the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0570}{Life}{554}\WHead{L}{554}{B. Riemann's Life.}}%
\Folio{R-0570}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0570}{554}}%
Italian mathematicians Brioschi, Betti, and Casorati, who were then traveling through Germany and spent a few days in Göttingen too; they were to renew this connection later in Italy.

It was during this period that Dirichlet fell ill; he died after long suffering on May 5, 1859. From the beginning he had taken the liveliest personal interest in Riemann and had acted on it whenever he could do anything to improve Riemann's outward circumstances. By now Riemann's scientific importance was so generally recognized that after Dirichlet's death the government decided against appointing a mathematician from elsewhere. At Easter 1859 quarters in the observatory were made available to Riemann, on July 30 he was appointed ordinary professor, and in December he was unanimously elected an ordinary member of the Society of Sciences. Earlier, on August 11, the Berlin Academy of Sciences had appointed him a corresponding member of its physical and mathematical class, which prompted him to travel to Berlin in September in Dedekind's company. The scholars there—Kummer, Borchardt, Kronecker, and Weierstrass—received him with marked respect and great warmth. As a result of his appointment, which was later followed, in March 1866, by his election as a foreign member,\WMark{*)}\PrintNote{R-0570-1}{554}{\WMark{*)}\, As for the formal honors Riemann received, it may also be mentioned here that the Bavarian Academy of Sciences appointed him a corresponding member on November 28, 1859, and an ordinary member on November 28, 1863, and that the Paris Academy appointed him a corresponding member on March 19, 1866. On June 14, 1866, shortly before his death, the Royal Society of London likewise elected him a foreign member.} and of this visit, he submitted his paper on the frequency of prime numbers to the Berlin Academy in October and addressed to Weierstrass a letter on multiply periodic functions, which was published after Riemann's death.

A month later he submitted his paper on the propagation of plane air waves of finite amplitude to the Göttingen Society of Sciences.

During the Easter vacation of 1860 he traveled to Paris, where he stayed for a month from March 26. Unfortunately, the weather was very harsh and unpleasant; even in the last week there were several days of snow and hail in a row, so that visiting the sights was often simply impossible. On the other hand, he was very%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0571}{Life}{555}\WHead{R}{555}{B. Riemann's Life.}}%
\Folio{R-0571}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0571}{555}}%
pleased with the friendly reception he received from the Paris scholars Serret, Bertrand, Hermite, Puiseux, and Briot, at whose place in the country in Chatenay he spent a very pleasant day with Bouquet.

That same year he finished his paper on the motion of a fluid ellipsoid and turned to working on the prize problem set by the Paris Academy on the theory of heat conduction, for which his investigations into the hypotheses of geometry had already provided him with the foundations. In June 1861 he sent in his solution, written in Latin, under the motto “Et his principiis via sternitur ad majora” [and by these principles the way is paved to greater things]; it did not win the prize, however, because he had not had time to give in full the calculations needed to carry it through.

The happy, untroubled life that Riemann had been fortunate to enjoy in recent years reached its height on June 3, 1862, when he married Miss Elise Koch of Körchow in Mecklenburg-Schwerin, a friend of his sisters. It fell to her to share the years of suffering that lay ahead and to brighten them with untiring love. As early as July of the same year he was struck by pleurisy. He seemed to recover quickly, but the illness left the beginnings of a disease of the lungs that was to bring about his early death. When his doctors recommended a prolonged stay in the south to help him recover, the urgent efforts of Wilhelm Weber and Sartorius von Waltershausen secured him not only the necessary leave from the government but also enough support for a journey to Italy, which he began in November 1862. With Sartorius von Waltershausen's warmest recommendation, he found the kindest welcome with the family of Consul Jäger in Messina, and spent the winter at their villa in the suburb of Gazzi. His health improved quickly, and he was able to make excursions to Taormina, Catania, and Syracuse. On his return journey, which he began on March 19, 1863, he visited Palermo, Naples, Rome, Livorno, Pisa, Florence, Bologna, and Milan. During longer stays in these cities, whose treasures of art and antiquities aroused his keenest interest, he also became acquainted with the most eminent scholars in Italy, and in particular formed a close friendship with Professor Enrico Betti in Pisa, whom he had already met in Göttingen in 1858. Indeed, Riemann's years in Italy were, sad as the immediate reason for them was,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0572}{Life}{556}\WHead{L}{556}{B. Riemann's Life.}}%
\Folio{R-0572}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0572}{556}}%
a real bright spot in his life. Not only did the sight of all the splendor of this enchanting country, in nature and in art, make him infinitely happy; there he also felt himself a free human being among human beings, without all the constraints that in Göttingen he believed he had to respect at every step. All this and the good effect of the splendid climate on his health often made him quite happy and cheerful and let him spend many happy days there.

He left the Italy he had grown so fond of with the best of hopes, but caught a severe cold crossing the Splügen Pass, where he imprudently walked part of the way through the snow. After he arrived in Göttingen on June 17, his health remained so poor that he very soon had to decide to make a second journey to Italy, which he began on August 21, 1863. He went first to Meran, Venice, and Florence, then to Pisa, where on December 22, 1863, a daughter was born to him and was named Ida after his older sister. Unluckily the winter was so cold that the Arno froze over. In May 1864 he moved into a villa outside Pisa. There he lost his younger sister Helene at the end of August, and he himself came down with jaundice, which made his chest ailment worse as well. He had already been invited to take Professor Mossotti's place in Pisa in 1863 through Betti's good offices, but had turned down the invitation partly on the advice of his Göttingen friends and above all, probably, because he feared that with his health impaired he would not be able to carry out fully the duties of the position he had been offered and so felt he could not justify accepting it to himself. The same sense of duty made him wish urgently to return to Göttingen and devote himself to teaching again. Only after earnest appeals from his doctors and friends did he decide to spend the following winter in Italy too. He passed it in Pisa, enjoying the company and scientific conversation of the scholars there, Betti, Felici, Novi, Villari, Tassinari, and Beltrami. He also worked at that time on his paper on the vanishing of the theta functions. He spent May and June 1865 in Livorno in poor health, July and August at Lake Maggiore, and September in Pegli near Genoa, where a gastric fever made his condition considerably worse.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0573}{Life}{557}\WHead{R}{557}{B. Riemann's Life.}}%
\Folio{R-0573}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0573}{557}}%
Under these circumstances Riemann could no longer resist his ever stronger wish to return to Göttingen. He arrived on October 3 and spent the winter there in tolerably good health, which usually allowed him to work a few hours a day. He finished the paper on the vanishing of the theta functions and entrusted his former pupil Hattendorff with writing up the paper on minimal surfaces. He also often said he wanted to talk with Dedekind before he died about some of his unfinished work, but always felt too weak and unwell to ask Dedekind to visit him in Göttingen. In his last months he worked on a paper on the mechanics of the ear, which unfortunately was never finished and was published only as a fragment after his death by Henle and Schering.

He very much wanted to finish this paper and some other work, and hoped that a stay of a few months at Lake Maggiore, where he was drawn in any case by a great longing for the country he had come to love, might yet let him gather the strength he needed. So on June 15, 1866, in the first days of the war, he decided to make his third journey to Italy. It was interrupted as early as Cassel because the railway had been destroyed, but he made it safely by carriage to Giessen, and from there he met with no further obstacles. On June 28 he arrived at Lake Maggiore, where he stayed at the Villa Pisoni in Selasca near Intra. His strength failed quickly, and he himself felt quite clearly that his end was near. Yet even on the day before he died, resting under a fig tree and filled with great joy at the sight of the beautiful landscape, he was still working on his final work, which sadly remained unfinished. His end was very gentle, without struggle or dread of death; he seemed to follow with interest the parting of the soul from the body. His wife had to give him bread and wine; he asked her to give his greetings to his loved ones at home and said to her: kiss our child. She prayed the Lord's Prayer with him; he could no longer speak. At the words “Forgive us our trespasses” he looked up in faith; she felt his hand growing colder in hers, and after a few breaths his pure, noble heart had stopped beating. The devout spirit planted in his father's home stayed with him all his life, and he served his God faithfully, though not in the same form. Out of the deepest respect he took care not to disturb others in their faith; daily self-examination in the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{R}{0574}{Life}{558}\WHead{L}{558}{B. Riemann's Life.}}%
\Folio{R-0574}{Works\enspace / \enspace Biography}{rie-rest}{\PrintNumber{R-0574}{558}}%
sight of God was, by his own account, one of the main things in religion for him.

He rests in the churchyard at Biganzolo, the parish to which Selasca belongs. His gravestone bears the inscription:

\begin{center}
Here rests in God\\
GEORG FRIEDRICH BERNHARD RIEMANN, Prof. at Göttingen,\\
born in Breselenz Sept. 17, 1826, died in Selasca July 20, 1866.\\
{\small For those who love God all things must work together for good.\,\WMark{*)}\PrintNote{R-0574-1}{558}{\WMark{*)}\, The gravestone, dedicated to him by Italian friends and colleagues, was removed when the cemetery was relocated.}}
\end{center}
\WRule%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-N-0575,level=0]{English | Supplements}
\bookmark[dest=rie-en-N-0575,level=1]{Title and imprint}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0575}{Title}{-}\WHead{N}{}{}}%
\Folio{N-0575}{Supplements\enspace / \enspace Title}{rie-more}{\PrintNumber{N-0575}{Tit.}}%
\begin{center}\vspace*{15mm}\setlength{\parskip}{19pt}
{\large BERNHARD RIEMANN’S}

{\small COLLECTED}

{\Huge MATHEMATICAL WORKS.}

\WRule[.15\linewidth]

{\Large \textls[400]{SUPPLEMENTS}}

{\footnotesize EDITED BY}

\textbf{M. NOETHER {\footnotesize AND} W. WIRTINGER.}

\WRule[.15\linewidth]

{\footnotesize WITH 9 FIGURES IN THE TEXT.}

\setlength{\unitlength}{1pt}
\begin{picture}(26,26)
\linethickness{1.6pt}
\put(0,26){\line(1,0){26}}
\put(0.8,26){\line(0,-1){6}}
\put(25.2,26){\line(0,-1){6}}
\put(13,26){\line(0,-1){26}}
\qbezier(13,17.5)(1,17.5)(1.5,13.5)
\qbezier(1.5,13.5)(2,9.5)(13,9.5)
\qbezier(13,9.5)(0,9.5)(0.5,4.5)
\qbezier(0.5,4.5)(1,0)(13,0)
\qbezier(13,17.5)(22.5,17.5)(22.5,13)
\put(13,0){\line(1,0){12.2}}
\put(25.2,0){\line(0,1){9.5}}
\put(18,9.5){\line(1,0){8}}
\end{picture}

{\large LEIPZIG,}

{\large PRINTED AND PUBLISHED BY B. G. TEUBNER.}

{\large 1902.}
\end{center}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0576}{Title}{-}\WHead{N}{}{}}%
\Folio{N-0576}{Supplements\enspace / \enspace Title}{rie-more}{\PrintNumber{N-0576}{v.}}%
\begin{center}
{\footnotesize ALL RIGHTS RESERVED, INCLUDING THE RIGHT OF TRANSLATION.}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-N-0577,level=1]{Preface by Max Noether and Wilhelm Wirtinger}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0577}{Pref}{III}\WHead{N}{}{}\WSig{}{a*}}%
\Folio{N-0577}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0577}{III}}%
{\centering\Large Preface.\par}
\WRule[.07\linewidth]

In the ten years that have now passed since the second edition of Riemann's works appeared, new material in the main fields of his work, the theories of Abelian functions and linear differential equations, has come to light, chiefly in the form of notes taken in his \textit{lectures}\WMark{*)}\PrintNote{N-0577-1}{III}{\WMark{*)}\, For some of this material, cf. F. Klein in Göttinger Nachrichten, math.-phys. Klasse, 1897, no. 2, and Geschäftl. Mitt., 1898, no. 1.}. It shows or confirms that Riemann went considerably further in his lectures than in his publications. The purpose of our publication of the “Nachträge zu Riemanns Ges. Math. Werken” is to make this material accessible to everyone.

For \textit{Abelian functions}, we have in mind first of all the winter lectures of 1861/62. They were announced as a continuation of the summer lectures “On Functions of a Variable Complex Quantity, Especially Elliptic and Abelian Functions”\,\WMark{**)}\PrintNote{N-0577-2}{III}{\WMark{**)}\, The part of these lectures on elliptic functions was edited by Mr. H. Stahl and published by Teubner in 1899 (with a mistaken attribution to the winter semester of 1861/62). Hattendorff's notebook, kept in Göttingen, relates mainly to these lectures of the summer of 1861.} and were to meet for three hours a week and develop in particular\WMark{***)}\PrintNote{N-0577-3}{III}{\WMark{***)}\, According to the draft lecture announcement in file \(19_{5}\) of the Göttingen Riemann manuscripts.} “the general theory of integrals of algebraic differentials.” A whole range of new and important concepts and ways of looking at things in the theory of theta functions and algebraic functions go back to these lectures. They were introduced as such in scattered papers, particularly by Roch and Prym, and have been widely used since, although so far they have found no place in Riemann's own works. Only the investigation of the convergence of the theta series has been included in the Works from one of Roch's notebooks (XXX in the 2nd ed., XXIX in the 1st); so too has the account Riemann gave in February 1862 of the functions in the case \(p=3\) (XXXI in the 2nd ed., XXX in the 1st),%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0578}{Pref}{IV}\WHead{L}{IV}{Preface.}}%
\Folio{N-0578}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0578}{IV}}%
taken from the same notebook, though for this part that notebook is a reworking of another set of notes, probably of a portion of Prym's. The last part of the lectures dealt chiefly with the algebraic representation of theta quotients for \(p=3\) and for the general hyperelliptic case. Given daily and crowded into the period from March 3 to 11, this part was presented toward the end only in broad outline, without the calculations being worked out.

The notes of Mr. F. \textls{Prym}, which go as far as March 8, and a notebook by B. \textls{Minnigerode} that also covers the last two days make it possible to publish this interesting final part as well. The latter notebook, written in pencil, records the lectures almost word for word and even gives the date of each lecture\WMark{*)}\PrintNote{N-0578-1}{IV}{\WMark{*)}\, The days of the week were given as well, which made it possible to correct the dates, most of which had been entered incorrectly. This, together with information Mr. Prym kindly supplied, also establishes that the whole course belongs to the winter semester of 1861/62. The assignment of these lectures to the summer of 1862---by Prym in the preface to his “Untersuchungen über die Riemannsche Thetaformel und die Riemannsche Charakteristiken-Theorie” (Teubner, 1882); by Stahl in the preface to his book cited above; and by others---arose from confusing the time when a few sheets of Prym's notebook were written up with the time when the notes were taken. Minnigerode's notebook has now been deposited with the Göttingen papers.}; enough of it could still be deciphered for it to form the basis of this edition, and Prym's notebook was consulted as a check. These March lectures\WMark{**)}\PrintNote{N-0578-2}{IV}{\WMark{**)}\, Mr. H. Stahl already drew attention to some of the advances Riemann made in these lectures in the preface to his “Theorie der Abelschen Funktionen” (Teubner, 1896), as did their present editor in vol. 8, no. 1 of the Jahresber. der Deutschen Math.-Vereinigung.} are published here (under I) as nearly verbatim as possible; for completeness we also give an overview of the winter lectures as a whole and an authentic presentation of the original chapters known until now only by citation, and finally we have included a few short additions to the part published by Weber.

The notes to this edition, for which we also consulted the Göttingen manuscripts, are meant chiefly to point out the connection between the lectures and the later literature, whether it builds on the lectures or rediscovers individual results independently.

The editor owes his warmest thanks to Professor Prym and Mrs. Minnigerode for so readily and kindly making the notebooks available to him for publication, in Mrs. Minnigerode's case through the kind offices of Messrs. Prym and Stahl.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0579}{Pref}{V}\WHead{R}{V}{Preface.}}%
\Folio{N-0579}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0579}{V}}%
Riemann treated the \textit{theory of linear differential equations and of the hypergeometric series} in two courses of lectures, both titled “Functions of a Variable Complex Quantity, Especially Hypergeometric Series and Related Transcendental Functions,” the first for three hours a week in the winter semester of 1856/57, the second for four hours a week in the winter semester of 1858/59.

We have E. Schering's notes on the lectures of 1856/57, which extend roughly as far as the developments in Fragment XXIII of the collected works; from these notes, however, we have included only a short section that does not occur in the later lectures. These notes, together with those on the lectures on Abelian functions of 1855/56, are kept at the Göttingen University Library as file no. 37 of the Riemann papers.

For the second course, given in the winter semester of 1858/59, there are notes taken down directly in shorthand by Professor W. v. Bezold; they are kept in the same place as file no. 29 of the Riemann papers. The notebook bears the later inscription “B. Riemann's Lectures on the Hypergeometric Series, Summer Semester 1859,” but the date is probably mistaken\WMark{*)}\PrintNote{N-0579-1}{V}{\WMark{*)}\, Cf. the list of lectures at the end of these “Nachträge.”}.

The notebook does make Riemann's thinking unmistakably clear throughout, and, apart from a few passages, the course of the calculation as well, but of course it needed editing for print. We have limited this edition to two parts of the lectures in which Riemann's new ideas stand out particularly clearly, especially since what is original to Riemann in the rest of the material has already been published, either by him or from the papers he left.

The first section presented here deals with how the properties of the \(P\)-function are derived from its expression as a definite integral, and with how it behaves when a difference of exponents is an integer. It thus supplements paper IV of the Works.

The second part, however, has a significance wholly its own and deals with the transcendental functions that arise by inverting the quotient of integrals of a second-order linear differential equation, particularly the equation of the hypergeometric series. It also gives general remarks on integrating nonhomogeneous equations and the transcendental functions that arise in doing so, and finally works out these ideas for the elliptic integral of the first kind and its periods.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0580}{Pref}{VI}\WHead{L}{VI}{Preface.}}%
\Folio{N-0580}{Supplements\enspace / \enspace Preface}{rie-more}{\PrintNumber{N-0580}{VI}}%
In going through Riemann's papers on these two fields again, we found a few more things of general interest, which we also present here in several additions. We close with a brief report on the Göttingen manuscripts we used and an overview of the lectures Riemann announced.

It goes without saying that identifying a number of ideas Riemann developed on his own or before a small circle of listeners takes nothing away from the achievements of those who later grasped the same problems independently and, by working them out in detail, gave them their proper place in mathematics today. If anything, it shows those achievements in a better light. But the fact that these questions and methods belong to Riemann's original circle of ideas is of much the same historical interest as the fact that Gauss had essential parts of the theory of elliptic functions at his command long before Abel and Jacobi. Riemann himself---according to the draft\,\WMark{*)}\PrintNote{N-0580-1}{VI}{\WMark{*)}\, File “Varia 25” of the Göttingen papers.} of a letter from November 1865 to accompany his paper “On the vanishing of the theta functions” (Works XI)---had planned to work out his investigations on Abelian functions as a connected whole during his stay in Italy, as a continuation of the first paper (Works VI), but had had to give up that plan: mostly too weak to work, he had managed to write that paper only in Pisa in July 1864, in the greatest heat. Our present publication may well clarify Riemann's intentions insofar as it concerns Abelian functions.

Noether proposed publishing these “Nachträge”; he also edited sections I, IV A--D and signs N. Sections II, III, IV E, F were edited by Wirtinger, who signs W. Apart from minor matters, what the editors have added to the text is marked by square brackets and smaller type. Before it went to press, the manuscript passed through the hands of Messrs. Weber and Prym.

We owe our sincerest thanks to the Royal Society of Sciences in Göttingen and to the trustees of the papers Riemann left, Director Schilling in Bremen and Professor Weber in Strasbourg, for their interest in the publication and for the readiness with which they furthered our purpose.

\textls{Erlangen} and \textls{Innsbruck}, May 1902.

\noindent\hfill\textbf{M. Noether.}\quad\textbf{W. Wirtinger.}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-N-0581,level=1]{Contents of the supplements}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0581}{TOC}{VII}\WHead{N}{}{}}%
\Folio{N-0581}{Supplements\enspace / \enspace Contents}{rie-more}{\PrintNumber{N-0581}{VII}}%
{\centering\LARGE\textbf{Contents.}\par}
\WRule[.07\linewidth]

\begingroup\setlength{\parindent}{0pt}
{\raggedleft\footnotesize Page\par}

\hangindent=1.5em\relax \RJump{hist-16367}{I.~Lectures on the general theory of integrals of algebraic differentials. (Winter semester 1861/62.)}\RDots~\RNum{hist-16367}{1}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16375}{Survey of the lectures from October 28 to November 6}\RDots~\RNum{hist-16375}{1}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16383}{Principle of the decomposition of a periodic function (Nov. 8, 11)}\RDots~\RNum{hist-16383}{1}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16545}{Survey of the lectures from Nov. 13 to Jan. 24}\RDots~\RNum{hist-16545}{4}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16573}{The \(2^{2p}\) theta series (Jan. 24, 27)}\RDots~\RNum{hist-16573}{5}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16680}{The Abelian functions (Jan. 27 to Feb. 3)}\RDots~\RNum{hist-16680}{8}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16763}{Establishment of the expressions for the Abelian functions in the simplest cases:}

\hspace*{5em}\hangindent=6.5em\relax \RJump{hist-16767}{1. Hyperelliptic function (Feb. 3)}\RDots~\RNum{hist-16767}{11}

\hspace*{5em}\hangindent=6.5em\relax \RJump{hist-16804}{2. General case \(p=3\) (Feb. 5 to 26)}\RDots~\RNum{hist-16804}{13}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-16895}{The quadratic relations among the \(p\) functions \(\varphi\), in particular for \(p=4\) (Feb. 28)}\RDots~\RNum{hist-16895}{15}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17073}{The linear relations among sets of \(p\) products of two Abelian functions belonging to the same group (Feb. 28 to March 4)}\RDots~\RNum{hist-17073}{19}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17170}{Algebraic expressions for simple theta quotients (March 4)}\RDots~\RNum{hist-17170}{23}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17461}{Expressions for the class moduli for \(p=3\) by means of theta quotients for zero values of the arguments (March 5, 6)}\RDots~\RNum{hist-17461}{30}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-17674}{Hyperelliptic case:}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17678}{1. The Abelian functions and their characteristics (March 6, 7)}\RDots~\RNum{hist-17678}{35}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17780}{2. Number of the Abelian functions (March 7, 8)}\RDots~\RNum{hist-17780}{38}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17828}{3. Relations among the characteristics of the Abelian functions (March 8)}\RDots~\RNum{hist-17828}{40}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17918}{4. Expressions for quotients of Abelian functions by means of theta quotients (March 8)}\RDots~\RNum{hist-17918}{42}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-17991}{5. Special theta quotients (March 10)}\RDots~\RNum{hist-17991}{45}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-18098}{6. Theta quotients with arbitrary arguments (March 10)}\RDots~\RNum{hist-18098}{47}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-18179}{7. Proof of the theorem assumed (p. 39) (March 11)}\RDots~\RNum{hist-18179}{50}

\hspace*{4em}\hangindent=5.5em\relax \RJump{hist-18329}{8. Supplement to the general developments for \(p=3\) by those holding for the hyperelliptic case (March 11)}\RDots~\RNum{hist-18329}{53}

\hspace*{7em}\hangindent=8em\relax \RJump{hist-18511}{Notes to the preceding lectures}\RDots~\RNum{hist-18511}{59}

\hangindent=1.5em\relax \RJump{hist-18760}{II.~The integrals of a linear differential equation of the second order at a branch point. (From lectures in the winter semester 1856/57)}\RDots~\RNum{hist-18760}{67}

\hspace*{2.5em}\hangindent=4em\relax \RJump{hist-18861}{Note}\RDots~\RNum{hist-18861}{68}
\par\endgroup%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0582}{TOC}{VIII}\WHead{L}{VIII}{Contents.}}%
\Folio{N-0582}{Supplements\enspace / \enspace Contents}{rie-more}{\PrintNumber{N-0582}{VIII}}%
\begingroup\setlength{\parindent}{0pt}
{\raggedleft\footnotesize Page\par}

\hangindent=2.5em\relax \RJump{hist-18871}{III.~Lectures on the hypergeometric series (Winter semester 1858/59).}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-18881}{A. On the definition of the \(P\)-function by definite integrals. (With 1 figure)}\RDots~\RNum{hist-18881}{69}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-19105}{Notes to this part. (With 1 figure)}\RDots~\RNum{hist-19105}{74}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-19190}{B. On the functions arising from linear differential equations. (With 4 figures.)}\RDots~\RNum{hist-19190}{76}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-19893}{Notes to this part}\RDots~\RNum{hist-19893}{94}

\hangindent=2.5em\relax \RJump{hist-19931}{IV.~Mathematical notes (extracted from the papers Riemann left).}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-19939}{A. On a generalization of the six equations (19) of paper XXXI of the Works, 2nd ed. (XXX of the 1st ed.)}\RDots~\RNum{hist-19939}{95}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20069}{B. Conditions on the class moduli for \(p=3\) for reduction to the case \(p=2\)}\RDots~\RNum{hist-20069}{97}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20101}{C. Riemann's theta formula}\RDots~\RNum{hist-20101}{98}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20137}{D. Integrals of simple total differentials of the first kind with respect to an algebraic surface}\RDots~\RNum{hist-20137}{99}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20216}{E. The periods of the hyperelliptic integrals of the first kind as functions of a branch point. (With 1 plate.)}\RDots~\RNum{hist-20216}{100}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-20473}{Remark on this note}\RDots~\RNum{hist-20473}{102}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20481}{F. On the mapping of the branched surface by an integral of the first kind. (With 1 figure)}\RDots~\RNum{hist-20481}{103}

\hspace*{5.5em}\hangindent=5.5em\relax \RJump{hist-20481}{(Written communication from Riemann to F. Prym in reply to an oral question.)}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-20630}{Remark on this note}\RDots~\RNum{hist-20630}{105}

\hspace*{3.5em}\hangindent=5.5em\relax \RJump{hist-20632}{G. On theta functions belonging to special Riemann surfaces. (With 1 figure)}\RDots~\RNum{hist-20632}{105}

\hspace*{6.5em}\hangindent=7.5em\relax \RJump{hist-20756}{Remark on this note}\RDots~\RNum{hist-20756}{108}

\hangindent=2.5em\relax \RJump{hist-20766}{V.~Reports.}

\hspace*{3.5em}\hangindent=4.8em\relax \RJump{hist-20773}{Report on the notebook “Lectures on the hypergeometric series, summer semester 1859”, written down by W. v. Bezold}\RDots~\RNum{hist-20773}{109}

\hspace*{3.5em}\hangindent=4.8em\relax \RJump{hist-20817}{Report on files No. 19, 25 (with 18), 26, 4 of the papers Riemann left}\RDots~\RNum{hist-20817}{110}

\hspace*{3.5em}\hangindent=4.8em\relax \RJump{hist-20953}{List of the lectures announced by Riemann}\RDots~\RNum{hist-20953}{114}

\hspace*{4.8em}\hangindent=6em\relax \RJump{hist-20996}{Notes to this list}\RDots~\RNum{hist-20996}{115}
\par\endgroup
\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-N-0583,level=1]{I. Lectures on integrals of algebraic differentials}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0583}{I}{1}\WHead{N}{}{}\WSig{\textsc{Riemann}'s Collected Mathematical Works.\quad Supplement.}{1}}%
\Folio{N-0583}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0583}{1}}%
\begin{center}
\RDest{hist-16367}{\Large I.}

{\Large Lectures on the general theory of integrals\\ of algebraic differentials.}

(Winter semester 1861/62.)
\end{center}

\begin{center}
\RDest{hist-16375}\textbf{Survey of the lectures from October 28 to November 6, 1861.}
\end{center}

\textit{Oct. 28, Oct. 30, Nov. 1, Nov. 4, 1861:} Convergence of the \(p\)-fold infinite theta series [see No. XXX, pp. 483--486 of the second edition (No. XXIX of the first) of Riemann's Ges. Math. Werken].\WMark{\textsuperscript{(1)}}

\textit{Nov. 6:} Determining the function \(\vartheta\) from its periodicity properties (following Art. 17 of Th. A. F.\WMark{*)}\PrintNote{N-0583-1}{1}{\WMark{*)}\, The paper “Theory of Abelian functions” (No. VI of the Works) is cited below as “Th. A. F.”}).

\begin{center}
\RDest{hist-16383}\textbf{Principle of the decomposition of a periodic function.}\WMark{(\textsuperscript{2})}
\end{center}

\textit{(Nov. 8, 11):}

From equations (2) and (3) of Art. 17 of Th. A. F. it follows that under the \(2p\) linearly independent systems of corresponding moduli of periodicity of the \(p\) independent quantities \(v_1, v_2, \Wcdots{3}, v_p\),
\[
\log\vartheta(v_1, v_2, \Wcdots{3}, v_p) + \log\vartheta(v_1+b_1, v_2+b_2, \Wcdots{3}, v_p+b_p),
\]
changes, apart from integer multiples of \(2\pi i\), by
\[
0,\ \ 0,\ \ \Wcdots{3},\ \ 0,\ \ -4v_1-2b_1-2a_{11},\ \ \Wcdots{3},\ \ -4v_p-2b_p-2a_{pp},
\]
respectively. It thus changes like a function
\[
\log\vartheta(2v_1+b_1, \Wcdots{3}, 2v_p+b_p),
\]
but one formed with twice the original moduli of periodicity \(\pi i\) and \(a_{\mu,\nu}\).

If we now put
\[
\vartheta(v_1, v_2, \Wcdots{3}, v_p)\cdot\vartheta(v_1+b_1, v_2+b_2, \Wcdots{3}, v_p+b_p) = f(2v_1, 2v_2, \Wcdots{3}, 2v_p),
\]
this function can be decomposed by the following principle:

If \(f(u+2\pi i)=f(u)\), we split the function \(f(u)\) by the formulas%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0584}{I}{2}\WHead{L}{2}{I. Lectures on the general theory}}%
\Folio{N-0584}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0584}{2}}%
\begin{gather*}
f(u) = \varphi_1(u) + \varphi_2(u),\\
\varphi_1(u) = \tfrac{1}{2}\{f(u)+f(u+\pi i)\},\quad \varphi_2(u) = \tfrac{1}{2}\{f(u)-f(u+\pi i)\}
\end{gather*}
into two parts, one of which acquires the factor \(+1\) and the other the factor \(-1\) when \(u\) is changed by \(\pi i\).

If we apply this decomposition to the product
\[
f(2v_1, 2v_2, \Wcdots{3}, 2v_p),
\]
treating it as a function of \(u=2v_1\), it splits into two parts, \(\varphi_1\) and \(\varphi_2\). Each of these functions, now treated as a function of \(2v_2\), again splits into two parts, and so on. In all, then, the product \(f(2v_1, 2v_2, \Wcdots{3}, 2v_p)\) decomposes into a sum of \(2^p\) functions \(\varphi\), all of which acquire only factors \(\pm 1\) when the \(2v_1, 2v_2, \Wcdots{3}, 2v_p\) are changed by \(\pi i\). Suppose for one of these functions that
\[
\varphi(2v_1, 2v_2, \Wcdots{3}, 2v_\nu+\pi i, \Wcdots{3}, 2v_p) = e^{\varepsilon_\nu i\pi}\cdot\varphi(2v_1\Sic{127}, \Wcdots{3}, 2v_\nu, \Wcdots{3}, 2v_p),
\]
where the \(\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\) take the values \(\genfrac{}{}{0pt}{}{0}{1}\). Then the function
\[
e^{-2\sum\limits_{\nu=1}^{p}\varepsilon_\nu v_\nu}\cdot\varphi(2v_1, \Wcdots{3}, 2v_p) = \psi(2v_1, \Wcdots{3}, 2v_p)
\]
does not change when any of the \(2v_1, \Wcdots{3}, 2v_p\) is changed by \(\pi i\), but when the \(2v_1, 2v_2, \Wcdots{3}, 2v_p\) are changed simultaneously by the respective quantities
\[
2a_{1,\mu},\ 2a_{2,\mu},\ \Wcdots{3},\ 2a_{p,\mu},
\]
it acquires the factor
\[
e^{-4v_\mu-2b_\mu-2\sum\limits_{\nu}\varepsilon_\nu a_{\nu,\mu}-2a_{\mu,\mu}}.
\]
That is, the function \(\psi(2v_1, \Wcdots{3}, 2v_p)\) is determined up to a constant factor as a function \(\vartheta\) formed with the arguments
\[
2v_1+b_1+\sum_{\nu}\varepsilon_\nu a_{\nu,1},\ \ 2v_2+b_2+\sum_{\nu}\varepsilon_\nu a_{\nu,2},\ \ \Wcdots{3},\ \ 2v_p+b_p+\sum_{\nu}\varepsilon_\nu a_{\nu,p},
\]
and with the moduli of periodicity
\[
2a_{1,\mu},\ \ 2a_{2,\mu},\ \ \Wcdots{3},\ \ 2a_{p,\mu}\WRight{\scriptsize \((\mu=1, 2, \Wcdots{3}, p)\)\,.}
\]
The constant factor can depend on the \(b\). Thus by this principle we can express the product
\[
\vartheta(v_1, v_2, \Wcdots{3}, v_p)\cdot\vartheta(v_1+b_1, v_2+b_2, \Wcdots{3}, v_p+b_p)
\]
as a sum of \(2^p\) \(\vartheta\)-functions, each multiplied by a factor of the form \(e^{2\sum\limits_{\nu}\varepsilon_\nu v_\nu}\) and by a constant coefficient still to be determined.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0585}{I}{3}\WHead{R}{3}{of integrals of algebraic differentials.}\WSig{}{1*}}%
\Folio{N-0585}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0585}{3}}%
The principle of decomposition can be extended to the product of \(n\) factors:
\[
\prod_{m=1}^{m=n}\vartheta(v_1+b_1^{(m)},\ v_2+b_2^{(m)},\ \Wcdots{3},\ v_p+b_p^{(m)}) = f(nv_1,\ nv_2,\ \Wcdots{3},\ nv_p).
\]
The product does not change if \(v_\nu\) increases by \(\pi i\), so that \(nv_\nu\) increases by \(n\pi i\), and under the corresponding changes
\[
a_{1,\mu},\ \ a_{2,\mu},\ \ \Wcdots{3},\ \ a_{p,\mu}
\]
in \(v_1, v_2, \Wcdots{3}, v_p\), it acquires the factor
\[
e^{-2nv_\mu-2\sum\limits_{m}b_\mu^{(m)}-na_{\mu,\mu}}.
\]
It behaves like a function
\[
\vartheta\biggl(\Wcdots{3},\ nv_\mu+\sum_{m}b_\mu^{(m)},\ \Wcdots{3}\biggr),
\]
formed with \(n\) times the original moduli of periodicity \(\pi i\) and \(a_{\mu,\nu}\).

Now if a function \(f(u)\) has the property that
\[
f(u+n\pi i) = f(u),
\]
it can be decomposed into a sum of \(n\) functions \(\varphi_m(u)\), each of which acquires, when \(u\) changes by \(\pi i\), only a constant factor, which is an \(n^{\mathrm{th}}\) root of unity.

For suppose
\[
\varphi(u+\pi i) = \alpha\varphi(u),\quad \varphi(u+n\pi i) = \varphi(u).
\]
Then first
\[
\alpha^n = 1.
\]
Now let \(\alpha\) be a primitive \(n^{\mathrm{th}}\) root of 1, and let
\[
\varphi_m(u+\pi i) = \alpha^{m-1}\varphi_m(u);
\]
then put
\[
f(u) = \sum_{m=1}^{m=n}\varphi_m(u).
\]
This gives
\[
f(u+\varkappa\pi i) = \sum_{m}\alpha^{\varkappa(m-1)}\varphi_m(u)\WRight{\scriptsize \((\varkappa=0, 1, \Wcdots{3}, n-1)\)},
\]
and these \(n\) equations give the \(n\) functions \(\varphi_m(u)\) in the form
\[
\varphi_m(u) = \frac{1}{n}\sum_{\varkappa=0}^{\varkappa=n-1}\alpha^{-\varkappa(m-1)}f(u+\varkappa\pi i)\WRight{\scriptsize \((m=1, 2, \Wcdots{3}, n)\)\,.}
\]

When we apply this decomposition to the product
\[
f(nv_1,\ nv_2,\ \Wcdots{3},\ nv_p)
\]
successively, treating it as a function of \(u=nv_1, nv_2, \Wcdots{3}, nv_p\),%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0586}{I}{4}\WHead{L}{4}{I. Lectures on the general theory}}%
\Folio{N-0586}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0586}{4}}%
\noindent it splits into a sum of \(n^p\) functions \(\varphi\), all of which acquire only factors that are \(n^{\mathrm{th}}\) roots of unity when any one of the quantities \(nv_\nu\) is changed by \(\pi i\). Suppose that for one of these functions
\[
\varphi(nv_1, nv_2, \Wcdots{3}, nv_\nu+\pi i, \Wcdots{3}, nv_p) = e^{\frac{2\varepsilon_\nu i\pi}{n}}\varphi(nv_1, \Wcdots{3}, nv_\nu, \Wcdots{3}, nv_p),
\]
where the \(\varepsilon_\nu\) take the values \(0, 1, \Wcdots{3}, n-1\), and let
\[
\varphi(nv_1, \Wcdots{3}, nv_p) = e^{2\sum\limits_{\nu=1}^{p}\varepsilon_\nu v_\nu}\psi(nv_1, \Wcdots{3}, nv_p).
\]
Then \(\psi(nv_1, \Wcdots{3}, nv_p)\) no longer changes when any of the \(nv_\nu\) is changed by \(\pi i\), but when \(nv_1, nv_2, \Wcdots{3}, nv_p\) are changed simultaneously by the respective quantities
\[
na_{1,\mu},\ \ na_{2,\mu},\ \ \Wcdots{3},\ \ na_{p,\mu},
\]
it acquires, since the \(\varphi\) then behave like the product \(f\) itself, the factor
\[
e^{-2nv_\mu-2\sum\limits_{m}b_\mu^{(m)}-2\sum\limits_{\nu}\varepsilon_\nu a_{\nu,\mu}-na_{\mu,\mu}}.
\]
That is, the function \(\psi(nv_1, nv_2, \Wcdots{3}, nv_p)\) is determined up to a constant factor as a function \(\vartheta\) formed with the arguments
\[
nv_1+\sum_{m}b_1^{(m)}+\sum_{\nu}\varepsilon_\nu a_{\nu,1},\ \ \ \Wcdots{3},\ \ \ nv_p+\sum_{m}b_p^{(m)}+\sum_{\nu}\varepsilon_\nu a_{\nu,p},
\]
with the periods \(\pi i\), and with the moduli of periodicity
\[
na_{1,\mu},\ \ na_{2,\mu},\ \ \Wcdots{3},\ \ na_{p,\mu}\WRight{\scriptsize \((\mu=1, 2, \Wcdots{3}, p)\)\,.}
\]
The constant coefficients still to be determined in the expression for the product as a sum of the \(n^p\) \(\vartheta\)-functions will depend on the \(b^{(m)}\).

This gives us a great many relations among theta series. With their help we prove for \(p=1\) that the quotient of two theta series is an elliptic function, that is, that it satisfies the differential equation in question. This is how \textls{Jacobi} treated the theory of elliptic functions. \textls{Göpel} took a similar path for \(p=2\); he also gave a table of all possible theta relations within certain limits. For \(p=3\), the method would not reach its goal without bringing in algebraic principles.

\begin{center}
\RDest{hist-16545}\textbf{Survey of the lectures from November 13, 1861, to January 24, 1862.}
\end{center}

\textit{Nov. 13--27, 1861}\WMark{(\textsuperscript{3})}: Review of the lectures on Abelian functions from the summer semester of 1861 (from general function theory).

\textit{Dec. 2--11:} Algebraic matters (Art. 6--12 of Th. A. F.).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0587}{I}{5}\WHead{R}{5}{of integrals of algebraic differentials.}}%
\Folio{N-0587}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0587}{5}}%
\textit{Dec. 13--20:} On the theta function (Art. 17--22 of Th. A. F.).

\textit{Jan. 6, 1862:} The first two paragraphs of Art. 15 of Th. A. F., with an application to the arguments of the theta function; determination of the normal integrals that always remain finite, and their introduction into the theta function.

\textit{Jan. 8--13:} Art. 23 of Th. A. F. (with Art. 16 and 5).

\textit{Jan. 15--17:} Art. 24 of Th. A. F. To prove the theorem “that an arbitrarily given system of quantities \((e_1, \Wcdots{3}, e_p)\) can be made congruent to just one system of quantities of the form \(\left(\displaystyle\sum_1^p \alpha_1^{(\nu)}, \Wcdots{3}, \sum_1^p \alpha_p^{(\nu)}\right)\), or else to infinitely many,” we first show here that if there is a second congruent system of quantities \(\left(\displaystyle\sum_1^p \beta_1^{(\nu)}, \Wcdots{3}, \sum_1^p \beta_p^{(\nu)}\right)\), there is a rational function \(\xi\) of \((s, z)\) that becomes infinitely large of the first order at the \(p\) points belonging to the integrals \(\alpha^{(\nu)}\), and infinitely small of the first order at the \(p\) points belonging to the \(\beta^{(\nu)}\). We do this by representing \(\log\xi\) as a sum of integrals of the third and first kinds. From this we then deduce the theorem on the identical vanishing of \(\vartheta(u_1 - e_1, \Wcdots{3})\).

In place of Art. 25 of Th. A. F. only the following remark is given:

“When integrals of algebraic functions do not always remain finite, they can be expressed in terms of theta functions, and from this we can derive relations among the integrals that are otherwise hard to find. That is what makes these expressions useful.”

\textit{Jan. 17--22:} Expressions for algebraic functions of \(z\) as quotients of two products with the same number of functions \(\vartheta(u_1 - e_1, \Wcdots{3})\), multiplied by powers of the quantities \(e^u\) (Art. 26 of Th. A. F.). \WMark{(\textsuperscript{4})}

\textit{Jan. 24:} Quotient of two theta functions (the quotient in Art. 27 of Th. A. F., insofar as it is considered as a function of \((s, z)\)).

\begin{center}
\RDest{hist-16573}\textbf{The \(\boldsymbol{2^{2p}}\) theta series.}\WMark{(\textsuperscript{5})}
\end{center}

\textit{(Jan. 24 and 27, 1862:)}

The product occurring in the numerator of the expression (Art. 27 of Th. A. F.)
\[
\frac{\vartheta\left(v_1 - g_1\pi i - \sum\limits_{\nu} h_\nu a_{1,\nu}, \Wcdots{3}\right)}{\vartheta(v_1, \Wcdots{3}, v_p)}\, e^{-2\sum\limits_{\nu} h_\nu v_\nu}
\]
can, if the \(h\) are fractions, be represented as a general \(\vartheta\)-series in which the summation indices run through fractions rather than integers.

Indeed, the exponent of the general term of the numerator,
\[
\left(\sum_1^p\right)^2 a_{\mu,\mu'} m_\mu m_{\mu'} + 2\sum_1^p\left(v_\mu - g_\mu\pi i - \sum_1^p h_\nu a_{\nu,\mu}\right) m_\mu - 2\sum_1^p h_\nu v_\nu,
\]
is changed by adding the constants%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0588}{I}{6}\WHead{L}{6}{I. Lectures on the general theory}}%
\Folio{N-0588}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0588}{6}}%
\[
\left(\sum_1^p\right)^2 a_{\mu,\mu'} h_\mu h_{\mu'} + 2\sum_1^p g_\mu h_\mu \pi i
\]
into
\[
\left(\sum_1^p\right)^2 a_{\mu,\mu'}(m_\mu - h_\mu)(m_{\mu'} - h_{\mu'}) + 2\sum_1^p (m_\mu - h_\mu)(v_\mu - g_\mu\pi i).
\]
Hence
\begin{multline*}
e^{\left(\sum\limits_1^p\right)^2 a_{\mu,\mu'} h_\mu h_{\mu'} + 2\sum\limits_1^p g_\mu h_\mu \pi i - 2\sum\limits_1^p h_\nu v_\nu} \cdot \vartheta\left(v_1 - g_1\pi i - \sum_\nu h_\nu a_{1,\nu}, \Wcdots{3}\right) = \\
= \underset{m_1, m_2, \Wcdots{3}, m_p}{\left(\sum_{-\infty}^{+\infty}\right)^p} e^{\left(\sum\limits_1^p\right)^2 a_{\mu,\mu'}(m_\mu - h_\mu)(m_{\mu'} - h_{\mu'}) + 2\sum\limits_1^p (m_\mu - h_\mu)(v_\mu - g_\mu\pi i)} .
\end{multline*}

This series is unchanged when the \(h\) are changed by integers, and, on account of the constant factor \(e^{2\sum g_\mu h_\mu \pi i}\), it acquires the factor \(e^{2 h_\mu g'_\mu \pi i}\) when \(g_\mu\) is changed by the integer \(g'_\mu\).

We consider these series in the simplest case, where the \(g, h\) are multiples of \(\frac{1}{2}\); these are the series used to represent square roots of rational functions of \((s, z)\). Such a series is unchanged up to sign even when the \(g_\mu\) are changed by integers. If we therefore set \WMark{(\textsuperscript{6})}
\[
h_\mu = \frac{\varepsilon_\mu}{2}, \quad g_\mu = \frac{\varepsilon'_\mu}{2},
\]
we get a series characterized, up to sign, by taking for the \(\varepsilon_\mu, \varepsilon'_\mu\) just the numbers 0 and 1 to which they are congruent mod. 2.

The series itself comes from the original theta series
\[
\vartheta(u_1, \Wcdots{3}, u_p) = \underset{n_1, \Wcdots{3}, n_p}{\left(\sum\right)^p} e^{\left(\sum\right)^2 a_{\mu,\mu'} n_\mu n_{\mu'} + 2\sum n_\mu u_\mu},
\]
by substituting
\[
n_\mu = m_\mu - \frac{\varepsilon_\mu}{2}, \quad u_\mu = v_\mu - \frac{\varepsilon'_\mu}{2}\pi i,
\]
so that the index \(n_\mu\) runs through all integers or all halves of odd integers, according as \(\varepsilon_\mu = 0\) or 1. We denote it by%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0589}{I}{7}\WHead{R}{7}{of integrals of algebraic differentials.}}%
\Folio{N-0589}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0589}{7}}%
\begin{multline*}
\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v) = \vartheta\left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)(v_1, v_2, \Wcdots{3}, v_p)\\
= \underset{m_1, \Wcdots{3}, m_p}{\left(\sum_{-\infty}^{+\infty}\right)^p} e^{\left(\sum\limits_1^p\right)^2 a_{\mu,\mu'}\left(m_\mu - \frac{\varepsilon_\mu}{2}\Sic{128}\right)\left(m_{\mu'} - \frac{\varepsilon_{\mu'}}{2}\right) + 2\sum\limits_1^p\left(m_\mu - \frac{\varepsilon_\mu}{2}\right)\left(v_\mu - \frac{\varepsilon'_\mu}{2}\pi i\right)},
\end{multline*}
calling it the \textit{theta series with characteristic} \(\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right) = \left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)\).

The original series thus has the characteristic \(\left(\begin{smallmatrix}0, 0, \Wcdots{3}, 0\\ 0, 0, \Wcdots{3}, 0\end{smallmatrix}\right)\).

There are \(2^{2p}\) of these theta series in all, since each of the \(2p\) entries of the characteristic can take the values 0 and 1. The original theta series is an even function. To see which of the others are even and which are odd, first replace each \(m_\mu - \frac{\varepsilon_\mu}{2}\) in the series above by \(-m_\mu + \frac{\varepsilon_\mu}{2}\); this leaves the value of the series unchanged. If we then replace the \(v_\mu\) by the \(-v_\mu\), multiplying by \(e^{\sum\varepsilon_\mu\varepsilon'_\mu\pi i}\) gives us back the original series; thus
\begin{multline*}
(-1)^{\sum\limits_1^p\varepsilon_\mu\varepsilon'_\mu}\,\vartheta\left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)(-v_1, -v_2, \Wcdots{3}, -v_p)\\
= \vartheta\left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)(v_1, v_2, \Wcdots{3}, v_p).
\end{multline*}
That is, the theta series is an even or odd function of its arguments according as its characteristic \(\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right) = \left(\begin{smallmatrix}\varepsilon_1, \varepsilon_2, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \varepsilon_2{}', \Wcdots{3}, \varepsilon'_p\end{smallmatrix}\right)\) is “even” or “odd,” that is, according as
\[
\sum_\mu \varepsilon_\mu\varepsilon'_\mu \equiv 0, \quad \text{or} \quad \equiv 1 \Wmod{2}.
\]
In the latter case the expansion contains only odd powers of the \(v\), in the former only even powers of the \(v\). The odd functions vanish when the arguments are zero; the even ones do not in general, but only for special values of the \(a_{\mu,\mu'}\).

To find the number \(\alpha_p\) of even characteristics and the number \(\beta_p\) of odd ones, note that these characteristics can be formed from the \(\alpha_{p-1}\) even and \(\beta_{p-1}\) odd characteristics consisting of \(p - 1\) entries \(\begin{smallmatrix}\varepsilon_\mu\\ \varepsilon'_\mu\end{smallmatrix}\) by placing in front an entry of one of the four kinds%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0590}{I}{8}\WHead{L}{8}{I. Lectures on the general theory}}%
\Folio{N-0590}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0590}{8}}%
\[
\begin{matrix}
0 & 0 & 1 & 1\\
0, & 1, & 0, & 1,
\end{matrix}
\]
only the last of which changes even to odd or odd to even. This gives
\[
\begin{aligned}
\alpha_p &= 3\alpha_{p-1} + \beta_{p-1},\\
\beta_p &= 3\beta_{p-1} + \alpha_{p-1}.
\end{aligned}
\]
From this, since \(\alpha_1 = 3\), \(\beta_1 = 1\), we get
\[
\begin{aligned}
\alpha_p + \beta_p &= 4(\alpha_{p-1} + \beta_{p-1}) = 2^{2p},\\
\alpha_p - \beta_p &= 2(\alpha_{p-1} -\Sic{129} \beta_{p-1}) = 2^p,
\end{aligned}
\]
and hence
\[
\alpha_p = 2^{p-1}(2^p + 1), \qquad \beta_p = 2^{p-1}(2^p - 1).
\]

\begin{center}
\RDest{hist-16680}\textbf{The Abelian functions.}\WMark{(\textsuperscript{7})}
\end{center}

\textit{(Jan. 27, 29, 31, Feb. 3:)}

Since
\begin{multline*}
\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v) = \vartheta\left(\begin{smallmatrix}\varepsilon_1, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \Wcdots{3}, \varepsilon_p{}'\end{smallmatrix}\right)(v_1, \Wcdots{3}, v_p)\\
= e^{\frac{1}{4}\left(\sum\right)^2 a_{\mu,\mu'}\varepsilon_\mu\varepsilon_{\mu'} + \frac{1}{2}\sum\varepsilon_\mu\varepsilon_\mu{}'\pi i - \sum\varepsilon_\nu v_\nu} \cdot \vartheta\left(v_1 - \frac{\varepsilon_1{}'}{2}\pi i - \sum\frac{\varepsilon_\nu}{2} a_{\nu,1}, \Wcdots{3}\right),
\end{multline*}
whenever \(\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(0, 0, \Wcdots{3}, 0) = 0\), we also have
\[
\vartheta\left(-\frac{\varepsilon_1{}'}{2}\pi i - \sum\frac{\varepsilon_\nu}{2} a_{\nu,1}, \Wcdots{3}\right) = 0. \tag*{(1)}
\]
This always occurs for odd characteristics \(\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)\) and in general occurs only for odd characteristics. Now let \(u_\mu\) and \(u_\mu{}'\) be the values that the integral of the first kind \(u_\mu\) takes for two unspecified systems of values \((s, z)\) and \((s_1, z_1)\), let \(\alpha_\mu^{(\nu)}\) be the value of \(u_\mu\) for \((s, z) = (\sigma_\nu, \zeta_\nu)\), and let \(a_{\mu,\mu'}\) be the modulus of periodicity of the function \(u_\mu\) at the cut \(b_{\mu'}\). Then, as soon as equation (1) is satisfied, we can determine the \(p - 1\) points \((\sigma_\nu, \zeta_\nu)\), by Art. 23 of Th. A. F., so that the congruences
\[
\left(\frac{\varepsilon_1{}'}{2}\pi i + \sum\frac{\varepsilon_\nu}{2} a_{\nu,1}, \Wcdots{3}, \frac{\varepsilon_p{}'}{2}\pi i + \sum\frac{\varepsilon_\nu}{2} a_{\nu,p}\right) \equiv \left(\sum_1^{p-1}\alpha_1^{(\nu)}, \Wcdots{3}, \sum_1^{p-1}\alpha_p^{(\nu)}\right) \tag*{(2)}
\]
hold with respect to the \(2p\) systems of moduli of the functions \(u\). Thus, if the function
\[
\vartheta\left(\begin{smallmatrix}\varepsilon_1, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1{}', \Wcdots{3}, \varepsilon_p{}'\end{smallmatrix}\right)(u_1 - u_1{}', \Wcdots{3}, u_p - u_p{}'),
\]
does not vanish identically as a function of \((s, z)\), it vanishes for \((s, z) = (s_1, z_1)\) and at the \(p - 1\) points \((\sigma_\nu, \zeta_\nu)\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0591}{I}{9}\WHead{R}{9}{of integrals of algebraic differentials.}}%
\Folio{N-0591}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0591}{9}}%
From equations (2) it follows that
\[ \left(2\sum_{1}^{p-1}\alpha_1^{(\nu)},\Wcdots{3},2\sum_{1}^{p-1}\alpha_p^{(\nu)}\right)\equiv(0,\Wcdots{3},0). \tag*{(3)} \]
Thus the \(p-1\) pairs of quantities \((\sigma_\nu,\zeta_\nu)\), each taken twice, make up \(2p-2\) pairs of values linked (Art.\,23 of Th. A. F.) by an equation
\[ \varphi=c_1\varphi_1+c_2\varphi_2+\Wcdots{3}+c_p\varphi_p=0; \]
that is, we can choose the \(p-1\) constants \(c_1:c_2:\Wcdots{3}:c_p\) so that the \(2p-2\) zeros of the expression \(c_1\varphi_1+\Wcdots{3}+c_p\varphi_p\) coincide in pairs at the respective \((\sigma_\nu,\zeta_\nu)\), and the function \(\varphi\) thus becomes infinitely small of the second order for the \(p-1\) systems of values \((\sigma_\nu,\zeta_\nu)\). The number of arbitrary constants in \(\varphi\) only shows that the algebraic problem of making the \(2p-2\) zeros of a function \(\varphi\) coincide in pairs is possible; we can now conclude that the problem in general admits \(2^{p-1}(2^p-1)\) solutions, corresponding to the odd characteristics. For conversely, this problem leads back to (3), hence to (2), and from there to (1). For now we leave out the exceptional cases in which there are more solutions.

Now, introducing a second odd characteristic
\[ \binom{\eta}{\eta'}=\binom{\eta_1,\eta_2,\Wcdots{3},\eta_p}{{\eta_1}',{\eta_2}',\Wcdots{3},{\eta_p}'}, \]
form the quotient
\[ r=\frac{\vartheta\binom{\varepsilon}{\varepsilon'}(u_1-{u_1}',\Wcdots{3},u_p-{u_p}')}{\vartheta\binom{\eta}{\eta'}(u_1-{u_1}',\Wcdots{3},u_p-{u_p}')}. \tag*{(4)} \]
As a function of \((s,z)\), this quotient acquires only the factors \(\pm1\) at the cross-cuts, namely the factor \(e^{-(\varepsilon_\nu-\eta_\nu)\pi i}\) at \(a_\nu\) and the factor \(e^{({\varepsilon_\nu}'-{\eta_\nu}')\pi i}\) at \(b_\nu\), and so by Art. 27 of Th. A. F. it is the square root of a rational function of \(s\) and \(z\). Further, \(r\) becomes infinitely small of the first order at the \(p-1\) points \((\sigma_\nu,\zeta_\nu)\) at which the numerator, as a function of \((s,z)\), vanishes apart from \((s_1,z_1)\), and at each of which a function \(\varphi\) becomes infinitely small of the second order; and \(r\) becomes infinitely large of the first order at the \(p-1\) points \(({\sigma_\nu}',{\zeta_\nu}')\) at which the denominator, as a function of \((s,z)\), vanishes apart from \((s_1,z_1)\), and at each of which a function \(\varphi\) likewise becomes infinitely small of the second order. If we denote these two functions by \(\varphi(s,z)\) and \(\psi(s,z)\), then we have:%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0592}{I}{10}\WHead{L}{10}{I. Lectures on the general theory}}%
\Folio{N-0592}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0592}{10}}%
\[ r=B\cdot\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}, \]
where \(B\) is a constant depending on \((s_1, z_1)\).

To determine this constant further, note that interchanging \((s,z)\) and \((s_1,z_1)\) only changes the sign of the two \(\vartheta\)-functions, and so does not change the quotient \(r\) at all. Thus
\[ r=A\cdot\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}\cdot\sqrt{\frac{\varphi(s_1,z_1)}{\psi(s_1,z_1)}}, \tag*{(4$'$)} \]
where \(A\) is independent of \((s,z)\) and \((s_1,z_1)\).

By its expression (4), the quotient \(\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}\) is single-valued in \(T'\) and becomes infinitely small of the first order and infinitely large of the first order, in each case at \(p-1\) points of \(T\); on crossing the cross-cuts it acquires the factors \(\pm1\). The functions
\[ \sqrt{\varphi(s,z)}, \]
to which the odd \(\vartheta\)-functions are proportional, we call \textit{Abelian functions}\WMark{*)}\PrintNote{N-0592-1}{10}{\WMark{*)}\, If we introduce other variables rationally in place of \(s\) and \(z\), an Abelian function acquires a factor that is a rational function of \(s\) and \(z\); the ratio of two such functions remains unchanged.}.

By (4), (4$'$), the Abelian functions are put in one-to-one correspondence with the odd \(\vartheta\)-functions in \(T'\) [but in a way that changes with the surface \(T'\)]; and this in two ways:

first [directly], in that there is an Abelian function \(\sqrt{\varphi(s,z)}\) that vanishes at the same \(p-1\) points at which
\[ \vartheta\binom{\varepsilon}{\varepsilon'}(u_1-{u_1}',\Wcdots{3},u_p-{u_p}'), \]
considered as a function of \((s,z)\), vanishes apart from \((s_1,z_1)\)---a property equivalent to the congruences (2) holding. We therefore also assign this Abelian function \(\sqrt{\varphi(s,z)}\) the characteristic
\[ (\sqrt{\varphi})=\binom{\varepsilon_1,\Wcdots{3},\varepsilon_p}{{\varepsilon_1}',\Wcdots{3},{\varepsilon_p}'}; \]

second [indirectly], in that the quotient \(\sqrt{\frac{\varphi(s,z)}{\psi(s,z)}}\) of \textit{two} Abelian functions belonging to the characteristics \(\binom{\varepsilon}{\varepsilon'}\) and \(\binom{\eta}{\eta'}\) acquires the factor \((-1)^{\varepsilon_\nu-\eta_\nu}\) at the cross-cut \(a_\nu\) and the factor \((-1)^{{\varepsilon_\nu}'-{\eta_\nu}'}\) at \(b_\nu\), just as the quotient (4) of the two corresponding \(\vartheta\)-functions does, and otherwise varies continuously in \(T'\). We can also express this property%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0593}{I}{11}\WHead{R}{11}{of integrals of algebraic differentials.}}%
\Folio{N-0593}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0593}{11}}%
by using single letters for the characteristics: if
\begin{gather*}
(a)=\binom{\varepsilon_1,\Wcdots{3},\varepsilon_p}{{\varepsilon_1}',\Wcdots{3},{\varepsilon_p}'}=(\sqrt{\varphi})\\
(b)=\binom{\eta_1,\Wcdots{3},\eta_p}{{\eta_1}',\Wcdots{3},{\eta_p}'}=(\sqrt{\psi})
\end{gather*}
are the characteristics to which \(\sqrt{\varphi}\) and \(\sqrt{\psi}\) respectively belong in the first correspondence, we set
\[ (a+b)\equiv\binom{\varepsilon_1+\eta_1,\Wcdots{3},\varepsilon_p+\eta_p}{{\varepsilon_1}'+{\eta_1}',\Wcdots{3},{\varepsilon_p}'+{\eta_p}'}\equiv(a-b)\Wmod{2}, \]
so that
\[ (2a)\equiv\binom{0,\Wcdots{3},0}{0,\Wcdots{3},0},\qquad(2b)\equiv\binom{0,\Wcdots{3},0}{0,\Wcdots{3},0}, \]
and assign the characteristic \((a+b)\) to the function \(\sqrt{\frac{\varphi}{\psi}}\), whose system of factors at the cross-cuts \(a_\nu\) and \(b_\nu\) is given by
\[ (-1)^{\varepsilon_\nu+\eta_\nu},\quad\text{resp.}\quad(-1)^{{\varepsilon_\nu}'+{\eta_\nu}'}\;. \]
The same characteristic then belongs to \(\sqrt{\varphi\cdot\psi}=\psi\sqrt{\frac{\varphi}{\psi}}\), since \(\psi\) acquires only the factors \(+1\) at the cross-cuts. With \textit{one} Abelian function we cannot yet speak of definite factors that it acquires at the cross-cuts, since it is also branched at infinity and those factors therefore depend on the path.

\begin{center}
\RDest{hist-16763}\textbf{Establishment of the expressions for the Abelian functions in the simplest cases.}
\end{center}

\begin{center}
\RDest{hist-16767}1. \textls{Hyperelliptic function.}\WMark{(\textsuperscript{8})}
\end{center}

\textbf{\textit{(February 3:)}}

It is convenient first to transform the equation between \(s\) and \(z\), \(F(s,z)=0\), into a simple form \(F_1(\sigma,\zeta)=0\) by introducing rational functions \(\sigma,\zeta\) of \((s,z)\).

As for the choice of \(\zeta\), if there is a function \(\zeta\) that becomes infinitely large of the first order at only two points of\Sic{130} \(T\), that is, in the case of the \textit{hyperelliptic function}, we introduce it.

Let \(\sigma\) then be any other rational function of \((s,z)\), provided only that it does not also take the same value at two points where \(\zeta\) takes the same value, and thus is not a rational function of \(\zeta\) alone. If \(\sigma\) becomes infinitely large of the first order at \(m\) points of \(T\), the transformed equation is of the form%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0594}{I}{12}\WHead{L}{12}{I. Lectures on the general theory}}%
\Folio{N-0594}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0594}{12}}%
\[ F_1(\overset{2}{\sigma},\overset{m}{\zeta})=0, \]
and the \(\varphi\) are then of the 0\textsuperscript{th} degree in \(\sigma\) and of the \((m-2)\)th degree in \(\zeta\), so they are polynomials in \(\zeta\) alone, of the \((m-2)\)th degree: \(\overset{m-2}{\varphi}(\zeta)\).

Since every function that becomes infinite for \(p\) or fewer values is the quotient of two functions \(\varphi\), and hence is rational in \(\zeta\) here, the least we can choose for \(\sigma\) is a function that becomes infinitely large of the first order for \(p+1\) values. The \(p+1\) points can be chosen arbitrarily [only not in such a way that a function \(\varphi\) vanishes at \(p\) of the \(p+1\) points]. The equation between \(\sigma\) and \(\zeta\) is then of the form \(F_1(\overset{2}{\sigma},\overset{p+1}{\zeta})=0\), and the \(\varphi\) are functions \(\overset{p-1}{\varphi}(\zeta)\).

Let
\[ F_1(\sigma,\zeta)=a_0\sigma^2+2a_1\sigma+a_2=0, \]
where the \(a\) are polynomials of the \((p+1)\)th degree in \(\zeta\). Then
\[ \frac{1}{2}\,\frac{\partial F_1}{\partial\sigma}=a_0\sigma+a_1=\sqrt{{a_1}^{2}-a_0a_2}, \]
and any integral that remains finite will have the form
\[ \int\frac{\overset{p-1}{\varphi}(\zeta)\,d\zeta}{2\sqrt{{a_1}^{2}-a_0a_2}}, \]
where \(\sqrt{{a_1}^{2}-a_0a_2}\) is the square root of an expression of the \((2p+2)\)th degree in \(\zeta\)---a “hyperelliptic integral.” If \({a_1}^{2}-a_0a_2=0\) has only simple roots, the branch points of the surface \(T\) spread over the \(\zeta\)-plane are the \(w=2p+2\) points at which \({a_1}^{2}-a_0a_2=0\), in agreement with the formula \(w=2n+2(p-1)\) for \(n=2\). At the same time we see that, since \(w=2m(n-1)-2r\), \(n=2,m=p+1\), we must also have \(r=0\) if the finite integrals are really to belong to a \(\overline{2p+1}\)-ply connected surface. Otherwise, if two branch points coincided and canceled each other, a rational linear factor would come out of the square root, \(\overset{p-1}{\varphi}(\zeta)\) would have to contain that factor, and \(p\) would be reduced by one.

Reducing to the simplest form does make the relations among the Abelian functions simple in the hyperelliptic case, but the symmetry is lost; it is therefore better to take up this case again later. When \(p=1\), we choose for \(\zeta\) and \(\sigma\) any two distinct%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0595}{I}{13}\WHead{R}{13}{of integrals of algebraic differentials.}}%
\Folio{N-0595}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0595}{13}}%
functions that each become infinitely large of the first order at two points; when \(p=2\), we choose for \(\zeta\) the quotient of the only two functions \(\varphi\) there are, which becomes \(\infty^1\) at two points, and for \(\sigma\) another function that becomes \(\infty^1\) at three points. We turn to the simplest case in which there is no function that becomes infinite at just two points, the \textit{general} case \(p=3\).

\begin{center}
\RDest{hist-16804}2. \textls{General case} \(p=3\).
\end{center}

{\small \textit{Feb. 5, 1862:} Setting up the homogeneous equation \(\overset{2p-2}{F(x,y,z)}=0\) for the nonhyperelliptic case \(p\geqq 3\) (see Works, “On the theory of Abelian functions for the case \(p=3\)”, XXXI, pp. 489--490; 1st ed. XXX, pp. 458--459).

\textit{Feb. 7--26:} The general case \(p=3\). Starting from the homogeneous relation of the fourth degree among the squares of three Abelian functions \(\sqrt{\varphi}\), we construct the 28 Abelian functions and establish a correspondence between them and the 28 odd theta characteristics (see Works XXXI, pp. 491--504; 1st ed. XXX, pp. 459--472).

Only the following two additions need to be made here:\WMark{(\textsuperscript{9})}

\textls{Addition} to Works XXXI, p. 496, formulas (16), (17) (1st ed. XXX, pp. 464--465).

\textit{(Feb. 17:)}\par}

We want to prove the converse: if there is an equation (16) among the six squares of Abelian functions, then \(\sqrt{pq}\), where \(p, q\) are each written in two ways on p. 496 (1st ed., p. 464), is a product of Abelian functions that belongs to the group \(\sqrt{x\eta}\).

If we first replace \(ax, by, cz, \frac{\xi}{a}, \frac{\eta}{b}, \frac{\zeta}{c}\) by \(x, y, z, \xi, \eta, \zeta\), respectively, the relation
\[
\sqrt{x\xi}+\sqrt{y\eta}+\sqrt{z\zeta}=0 \tag*{(10)}
\]
does not change. We therefore take, along with (10), the relation
\[
x+y+z+\xi+\eta+\zeta=0.
\]
in place of (16). Substituting the value of \(\zeta\) found from it into (10), or
\[
z\zeta=x\xi+y\eta+2\sqrt{x\xi y\eta},
\]
we get
\[
(z+x+y)\,(z+\xi+\eta)=x\eta+y\xi-2\sqrt{x\xi y\eta},
\]
that is,
\[
\pm\sqrt{(z+x+y)\,(z+\xi+\eta)}-\sqrt{x\eta}+\sqrt{y\xi}=0,
\]
which gives the converse. This simple algebraic observation suffices to set up all the relations among the Abelian functions for \(p=3\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0596}{I}{14}\WHead{L}{14}{I. Lectures on the general theory}}%
\Folio{N-0596}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0596}{14}}%
{\small \textls{Remark} \WMark{(\textsuperscript{10})} on Works XXXI, p. 503, line 7 from the top (1st ed. XXX, p. 471, line 16 from the top).

\textit{(Feb. 24:)}\par}

Similarly, for the group \((\sqrt{x\xi})=(p+q+r)\) we formally have three more decompositions:
\[
\begin{aligned}
&(n+e+f+p+q+r),\ (n+e+f);\\
&(n+e+g+p+q+r),\ (n+e+g);\\
&(n+f+g+p+q+r),\ (n+f+g).
\end{aligned}
\]
But since the group has only 6 decompositions, these must coincide with three of the preceding ones. It follows that there must be a linear relation among the 7 characteristics \(d, e, f, g, p, q, r\) that we introduced. Namely, the group
\[
(d+e+f+g+p+q+r)
\]
is the excluded group
\[
\begin{pmatrix}0&0&0\\0&0&0\end{pmatrix}.
\]

If we substitute
\[
n+d',\ n+e',\ n+f',\ n+g'
\]
for \(d, e, f, g,\) so that \(d', e', f', g'\) become group characteristics, then the expressions for the 22 characteristics occurring in (21), as well as those for the 6 characteristics \((k_1), (k_2), \Wcdots{3}, (k_2'')\), all contain the characteristic \((n)\) \textit{explicitly}; so \((n)\) drops out altogether from the expressions for the group characteristics formed by adding \textit{any} two of them. Thus we can form all \(2^6-1=63\) group characteristics that exist by linear combination of the 6 group characteristics
\[
d', e', f', p, q, r
\]
in the form
\[
\alpha_1d'+\alpha_2e'+\alpha_3f'+\alpha_4p+\alpha_5q+\alpha_6r,
\]
where the \(\alpha_i\) take the values 0 or 1 without all being 0 at the same time; and since there are only 63 such combinations in all, the combinations we have formed are all distinct. Six group characteristics \(d', e', f', p, q, r\) of this kind are therefore linearly independent.

It follows further that we get all \(2^6\) characteristics of theta functions by taking \((n)\) itself and also all those that arise by adding \((n)\) to the \(2^6-1\) combinations of group characteristics just named.

If we combine \((n)\) in this way with \(\alpha\) of the group characteristics \(d', e', f', p, q, r\), then, by the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0597}{I}{15}\WHead{R}{15}{of integrals of algebraic differentials.}}%
\Folio{N-0597}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0597}{15}}%
expressions given in (21) and for the \((k)\), such a combination is an \textit{odd} characteristic when \(\alpha=1\) or 2, or again \(=5\) or 6. The last two cases also follow from the first two, since by the identical relation among \(d', e', f', g', p, q, r\) the combinations of 6 or 5 turn into combinations of 1 or 2, respectively, among 6 others of these quantities. This gives the 28 odd characteristics. Thus for \(\alpha=0, 3, 4\) we get the 36 \textit{even} characteristics.

This theorem is very important for arranging the Abelian functions in groups, and its analog holds for arbitrary \(p\).

\begin{center}
\RDest{hist-16895}\textbf{The quadratic relations among the \(\boldsymbol{p}\) functions \(\boldsymbol{\varphi}\),}\\
\textbf{in particular for \(\boldsymbol{p=4}\).}\WMark{(\textsuperscript{11})}
\end{center}

{\small
\textit{(Feb. 28):}

First comes the section added in the second edition, XXXI, pp. 490--491: on functions that remain finite for finite values of \(\xi, \eta\) [\(\xi\) and \(\eta\) are quotients of functions \(\varphi\), with each quotient becoming \(\infty^1\) at the same \(2p-2\) points] and become infinitely large of the second order for infinite \(\xi, \eta\); for the equation \(\overset{2p-2}{F(\xi, \eta)}=0\).

Then the following continuation:\par}

This investigation can be generalized. A function that remains finite for finite values of \(\xi, \eta\) and becomes infinite of the \(m^{\text{th}}\) order for infinite \(\xi, \eta\) becomes infinitely small of the first order at \(2m\,(p-1)\) pairs of values of \(\xi, \eta\), and therefore contains (Th. A. F., Art. 5), for \(m>1\),
\[
(2m-1)\,(p-1)
\]
constants \Wdots{3}

{\small [This is to be completed as follows:

It can therefore be represented in the form
\[
\frac{f(\xi, \eta)}{\psi},
\]
where \(f(\xi, \eta)\) is a polynomial of the \((2p+m-6)^{\text{th}}\) degree in \(\xi, \eta\) that must also vanish at the \(r=2\,(p-1)\,(p-3)\) pairs of values \((\gamma, \delta)\), the only ones at which the function \(\psi\) of the \((2p-6)^{\text{th}}\) degree vanishes. For after we have substituted (Th. A. F., Art. 8)
\[
\overset{2p+m-6}{f(\xi, \eta)}+\overset{m-4}{\varrho(\xi, \eta)}\cdot\overset{2p-2}{F(\xi, \eta)}
\]
for \(f(\xi, \eta)\) and chosen the \(\tfrac{1}{2}(m-3)\,(m-2)\) coefficients of \(\varrho\) arbitrarily, that function must still contain
\[
\tfrac{1}{2}(2p+m-5)\,(2p+m-4)-\tfrac{1}{2}(m-3)\,(m-2)-r=(2m-1)\,(p-1)
\]
arbitrary constants.

These functions include every polynomial of the \(m^{\text{th}}\) degree in the \(p-1\) variables \(\dfrac{\varphi}{\psi}\); such a polynomial contains \(\dfrac{p\,(p+1)\Wcdots{3}(p+m-1)}{1\cdot 2\Wcdots{3}m}\) constants.\par}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0598}{I}{16}\WHead{L}{16}{I. Lectures on the general theory}}%
\Folio{N-0598}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0598}{16}}%
{\small \noindent But since \(\dfrac{f}{\psi}\) contains only \((2m-1)\,(p-1)\) constants, there must be [at least]
\[
\frac{p\,(p+1)\Wcdots{3}(p+m-1)}{1\cdot 2\Wcdots{3}m}-(2m-1)\,(p-1)
\]
homogeneous relations of the \(m^{\text{th}}\) degree among the \(p\) functions \(\varphi\).]\,\WMark{(\textsuperscript{12})}\par}

For \(p=2\) and 3 there are no equations of the second degree among the \(\varphi\).

{\small [Except for the hyperelliptic case at \(p=3\).\,\WMark{(\textsuperscript{13})}]\par}

For \(p=4\) there is in general \textit{one} homogeneous equation of the second degree among the four functions \(\varphi\). But a homogeneous function of the second degree in 4 quantities can always be written as a sum of at most 4 squares of linear combinations of these quantities. So let
\[
y_1{}^2+y_2{}^2+y_3{}^2+y_4{}^2=0 \tag*{(A)}
\]
be the one equation of the second degree that holds, where the \(y_i\) are linear expressions in the \(\varphi\). We take the squares in pairs:
\[
y_1+y_2i=z_1,\quad y_3+y_4i=z_2,\quad y_1-y_2i=z_3,\quad -y_3+y_4i=z_4,
\]
and have
\[
z_1z_3=z_2z_4,
\]
where the \(z_i\) are also linear expressions in the\Sic{131} \(\varphi\).

This would only tell us that if \(z_2=0\), then \(z_1\) or \(z_3\) must also equal 0; and now, since each of the \(z_i\) vanishes for \(2p-2=6\) values, we can make different assumptions.

a) The general distribution of the 6 zeros of \(z_2\) is that \(z_1\) vanishes at three of them and \(z_3\) at the other three. Then \begin{center} \begin{tabular}{ccccccccc} \(z_1\) & and & \(z_2\) & both & become & 0 & at & three & values,\\ \(z_3\) & ” & \(z_2\) & ” & ” & 0 & ” & ” & ”,\\ \(z_1\) & ” & \(z_4\) & ” & ” & 0 & ” & ” & ”,\\ \(z_3\) & ” & \(z_4\) & ” & ” & 0 & ” & ” & ”. \end{tabular} \end{center}

Thus each of the two functions
\[
s=\tfrac{z_2}{z_3}=\tfrac{z_1}{z_4},\qquad z=\tfrac{z_2}{z_1}=\tfrac{z_3}{z_4}
\]
becomes infinite of the first order for just three values, and the equation between \(s, z\) becomes
\[
F(\overset{3}{s}, \overset{3}{z})=0,
\]
the simplest form of the equation under the given assumptions.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0599}{I}{17}\WHead{R}{17}{of integrals of algebraic differentials.}\WSig{\textsc{Riemann}'s Collected Mathematical Works. Supplement.}{2}}%
\Folio{N-0599}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0599}{17}}%
The corresponding functions \(\varphi\) become
\[c_0sz+c_1s+c_2z+c_3.\]

\Wadd{By means of the transformation
\[sz:s:z:1=z_2:z_1:z_3:z_4,\]
\(F(s,z)=0\) becomes a homogeneous relation of the third degree among \(z_1\), \(z_2\), \(z_3\), \(z_4\). After adding an expression of the form
\[(a_1z_1+a_2z_2+a_3z_3+a_4z_4)\,(z_1z_3-z_2z_4),\]
we have the most general relation of its kind. We find the 9 moduli by replacing \(s\) by a linear function of \(s\), and \(z\) by one of \(z\), with arbitrary constants.}

b) Suppose that four of the six zeros of \(z_2\) are zeros of \(z_1\). Then \begin{center} \begin{tabular}{ccccccccc} \(z_1\) & and & \(z_2\) & would both & become & 0 & at & 4 & values,\\ \(z_3\) & ” & \(z_2\) & ” & ” & 0 & ” & 2 & ”,\\ \(z_1\) & ” & \(z_4\) & ” & ” & 0 & ” & 2 & ”,\\ \(z_3\) & ” & \(z_4\) & ” & ” & 0 & ” & 4 & ”. \end{tabular} \end{center} \noindent The two functions \(s\) and \(z\) above would become infinite of the first order 4 times and 2 times, respectively, and the simplest equation would be
\[F(\overset{2}{s},\overset{4}{z})=0.\]

\Wadd{This equation is now either:

\(\alpha\)) irreducible; then it no longer belongs to \(p=4\) but to the hyperelliptic case of \(p=3\), and \(sz:s:z:1\) no longer behave like \(\varphi\)-functions either. Assumption (A), b) is therefore inadmissible in this case. Or:

\(\beta\)) reducible; \(F(\overset{2}{s},\overset{4}{z})\) becomes the perfect square of a function \(\varPhi(\overset{1}{s},\overset{2}{z})\). Then the two equations
\[z_1z_3-z_2z_4=0,\qquad\varPhi=0\]
no longer define the algebraic class; and with the help of the first equation, by removing a linear factor \(z_4\), the second can be brought to the form
\[z_3(a_1z_1+a_2z_2+a_3z_3+a_4z_4)+z_4(a_5z_1+a_6z_4)=0,\]
so that there is a second quadratic relation, and with it a third, among the four functions \(\varphi\): this is the hyperelliptic case \(p=4\).}

c) If five of the six zeros of \(z_2\) were zeros of \(z_1\), then \(z_3\) would become zero at the sixth, and the equation would become
\[F(\overset{1}{s},\overset{5}{z})=0,\]
\Wadd{an equation belonging to \(p=0\), so that assumption (A), c), is inadmissible as well}.

We must now go on to examine the case in which the homogeneous function of the second degree in the four quantities \(\varphi\) reduces to just three squares:
\[y_1^2+y_2^2+y_3^2=0.\tag*{(B)}\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0600}{I}{18}\WHead{L}{18}{I. Lectures on the general theory}}%
\Folio{N-0600}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0600}{18}}%
{\small \noindent[or, for
\[y_1+y_2i=z_1,\quad y_1-y_2i=z_3,\quad y_3i=z_2,\]
the relation
\[z_1z_3=z_2^2.\]
In this case the substitution\Sic{132}
\[s=\frac{z_2}{z_3}=\frac{z_1}{z_2},\quad z=\frac{z_2}{z_1}=\frac{z_3}{z_2}\]
already gives a relation \(sz-1=0\) between \(s\) and \(z\). But the algebraic class cannot be defined by this relation between \(s\) and \(z\), so we introduce a new variable for the fourth of the functions \(\varphi\), which does not occur in the quadratic relation, for example by setting
\[\sigma=\frac{z_4}{z_2}\,.\]

The equation \(z_1z_3-z_2^2=0\) now allows us to make two assumptions:

a) At three of the 6 zeros of \(z_2\), \(z_1\) vanishes to the second order. Then the function \(z_3\) vanishes to the second order at the other three zeros of \(z_2\). At the three points where \(z=\frac{z_3}{z_2}\) takes a given value (and \(s\) thus takes the reciprocal value), \(\sigma\) has three different values; for a given value of \(\sigma+az\), with an arbitrary value of \(a\), \(z\) takes six values. The equation between \(\sigma\) and \(z\) is therefore of the form
\[F(\overset{3}{\sigma},\overset{6}{z})=0,\]
but its total degree in \(\sigma\), \(z\) can be at most 6. Further, the ratios of the four functions \(\varphi\) are
\[z_1:z_2:z_3:z_4=s:1:z:\sigma=1:z:z^2:\sigma z,\]
so \(\sigma\) appears in the equation \(F(\overset{3}{\sigma},\overset{6}{z})=0\) only in the combination \(\sigma z\), and the equation takes the form
\[F(\sigma,z)\equiv\sigma^3z^3+\sigma^2z^2f(\overset{2}{z})+\sigma zf(\overset{4}{z})+f(\overset{6}{z})=0.\]
On introducing the quantities \(z_i\), this equation gives a homogeneous relation of the third degree among \(z_1\), \(z_2\), \(z_3\), \(z_4\) in addition to \(z_1z_3-z_2^2=0\).

Nor can the equation \(F(\overset{3}{\sigma},\overset{6}{z})=0\) be reducible here: otherwise \(F\) would have to be the third power of an expression \(\sigma z+\frac{1}{3}f(\overset{2}{z})\), but there is no relation \(\sigma z+\frac{1}{3}f(\overset{2}{z})=0\), that is, no linear relation among the \(\varphi\)-functions \(z_i\).

The eight moduli of this algebraic class are found from the 15 constants of \(F=0\) by first replacing \(\sigma z\) with \((a\sigma+bz+c)\,(z+d)\), with arbitrary constants \(a\), \(b\), \(c\), \(d\), and then also replacing \(z\) itself by an arbitrary fractional linear function of \(z\).

b) Of the six zeros \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\) of \(z_2\), the function \(z_1\) also becomes \(0^2\) at two, \(\alpha_1\), \(\alpha_2\); at two more, \(\beta_1\), \(\beta_2\), \(z_3\) also becomes \(0^2\); and at the last two, \(\gamma_1\), \(\gamma_2\), both \(z_1\) and \(z_3\) become \(0^1\).\par}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0601}{I}{19}\WHead{R}{19}{of integrals of algebraic differentials.}\WSig{}{2*}}%
\Folio{N-0601}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0601}{19}}%
{\small The function \(s=\frac{z_2}{z_3}=\frac{z_1}{z_2}\) then takes any given value at only two places. So we again have a hyperelliptic case. Now if \(\sigma=\frac{z_4}{z_2}\) takes different values at two such places, so that the equation
\[F(\overset{2}{\sigma},\overset{6}{s})=0\]
is irreducible, then \(\sigma\) could not be the quotient of two of the corresponding functions \(\varphi\), contrary to the assumption. So \(F(\sigma,s)\) must be a perfect square; and \(\sigma\) takes just one value at the two points where \(s\) takes a given value. By replacing \(z_4\) by \(z_4+\lambda z_3\) we can then make \(\sigma\) vanish at the two points \(\alpha_1\), \(\alpha_2\). Then for a given \(\sigma+as\) and arbitrary \(a\), s takes only two distinct values now, and \(F\) becomes the square of a function \(\varPhi(\overset{1}{\sigma},\overset{2}{s})\), where
\[\varPhi(\overset{1}{\sigma},\overset{2}{s})\equiv\sigma\varPhi(\overset{1}{s})+\varPhi(\overset{2}{s})=0.\]
Written in terms of the \(z_i\), this gives a second homogeneous quadratic relation:
\[z_4\varPhi(z_1\overset{1}{,}\ z_2)+\varPhi(z_1\overset{2}{,}\ z_2)=0.\]
Taken together with \(z_1z_3-z_2^2=0\), it determines a third such relation. The three relations do not determine the algebraic class; all they represent in \(z_i\)-space is a space curve of the third order, to be taken twice. So we are back at case (A), b), \(\beta\).\WMark{(\textsuperscript{14})}]\par}

In this way the equation for \(p=4\) can be reduced to its simplest form in every case. The method is easily extended to \(p>4\). For it can be shown that from
\[\tfrac{1}{2}(p-2)\,(p-3)\]
homogeneous functions of the second degree in \(p\) variables one can always, and for \(p>4\) in several ways, form a combination equal to a sum of at most four squares of linear expressions in the variables. In this way one can, for example, find criteria for when algebraic functions lead to hyperelliptic integrals.

\Needspace{7\baselineskip}%
\begin{center}
\RDest{hist-17073}\textbf{The linear relations among sets of \(p\) products of two Abelian functions belonging to the same group.}
\end{center}

\textit{(Feb. 28, March 3, 4:)}

For arbitrary \(p\) we now use the notation
\[x_1=\frac{\varphi_1}{\psi},\ \ x_2=\frac{\varphi_2}{\psi},\ \ \Wcdots{3},\ \ x_p=\frac{\varphi_p}{\psi},\]
where \(x_1,x_2\) take the place of \(\xi,\eta\) on p. 15, so that there is an equation of the form \(F(\overset{2p-2}{x_1,x_2})=0\), and where \(\psi\), expressed in \(x_1,x_2\), is the \(\varphi\)-function \(\psi\) of that page, of the \((2p-6)\)th order in the variables \(x_1,x_2\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0602}{I}{20}\WHead{L}{20}{I. Lectures on the general theory}}%
\Folio{N-0602}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0602}{20}}%
We consider a product of two Abelian functions
\[\sigma=\sqrt{\xi\eta},\]
where \(\xi\) and \(\eta\) are thus homogeneous linear polynomials in \(x_1,x_2,\Wcdots{3},x_p\) that each become infinitely small of the second order at \(p-1\) places of \(F=0\).

If we turn the original surface \(T\) into the simply connected surface \(T'\) by cross-cuts, then \(\sigma=\sqrt{\xi\eta}\), continued by continuity throughout \(T'\), takes just one definite value everywhere, once we fix the sign of \(\sigma\) arbitrarily at \textit{one} point. For wherever \(\sigma\) becomes infinitely small or infinitely large, it does so only to the first order, without branching; we can also say that the integral \(\int d\log\sigma\), taken over any closed path lying in \(T'\), gives a value \(2\pi i\cdot k\), where \(k\) is an integer. These places where \(\sigma\) becomes infinite are the \(2p-2\) fixed places where \(x_1,\Wcdots{3},x_p\) each become \(\infty^1\) at the same time.

On the surface \(T\), \(\sigma\) is likewise unbranched, but two-valued. On crossing a cross-cut of \(T'\), \(\sigma\) can take only the same value or its negative, so that \(\sigma\) has a definite system of factors \(\pm1\) at the system of cross-cuts of \(T'\). If the characteristics of the two Abelian functions \((a)=\bigl(\sqrt{\xi}\bigr)\), \((b)=\bigl(\sqrt{\eta}\bigr)\) are each given, this system is determined by the group characteristic \((a+b)\), as on p. 11. We now call two products \(\sigma=\sqrt{\xi\eta}\), \(\sigma'=\sqrt{\xi'\eta'}\), each of two Abelian functions, \textit{members of the same group} if they acquire \textit{the same} system of factors at the system of cross-cuts. Our aim is to prove:

(A) \textit{that among any \(p\) such products in the same group, each a product of two Abelian functions, there is a homogeneous linear relation.}

\textls{First proof}. Since the total number of Abelian functions \(\sqrt{\xi}\) is in general \(2^{p-1}(2^p-1)\), the total number of products of two distinct ones is
\[\tfrac{1}{2}\cdot2^{p-1}(2^p-1)\cdot[2^{p-1}(2^p-1)-1]=2^{p-2}(2^{p-1}-1)\,(2^{2p}-1).\]

In all there are \(2^{2p}-1\) systems of factors \(\pm1\), or group characteristics. If we assume that every group has the same number of products---an assumption we will later see is correct\WMark{(\textsuperscript{15})}---then the number of products in a group is
\[2^{p-2}(2^{p-1}-1).\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0603}{I}{21}\WHead{R}{21}{of integrals of algebraic differentials.}}%
\Folio{N-0603}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0603}{21}}%
Let \(\sqrt{\xi\eta}\) be one such product. We now want to form the general expression for a function \(\sigma'\) that belongs to the same group as \(\sqrt{\xi\eta}\), and thus has the same system of factors and at the same time becomes \(\infty^1\) at the same \(2p-2\) points as \(\sqrt{\xi\eta}\).

The function \(\sigma'\cdot\sqrt{\xi\eta}\) will then acquire the factors \(+1\) at all the cross-cuts and so will be rational in the variables \(x_1, x_2\). Moreover, since it becomes infinite only for infinite \(x_1, x_2\), and then of the second order, it has, by what was said earlier (p. 15), the form
\[
\sigma'\cdot\sqrt{\xi\eta}=\frac{\overset{2p-4}{f(x_1, x_2)}}{\overset{2p-6}{\psi(x_1, x_2)}},
\]
where \(f(x_1, x_2)\) still contains \(3(p-1)\) arbitrary constants linearly and homogeneously. For \(\sigma'\) to remain finite at \(\xi=0\) and \(\eta=0\), \(f(x_1, x_2)\) must vanish at the \(p-1\) zeros of each of \(\sqrt{\xi}\) and \(\sqrt{\eta}\), which gives \(2(p-1)\) linear equations of condition for the constants in \(f(x_1, x_2)\). This leaves \(p-1\) constants in \(f(x_1, x_2)\) arbitrary. Thus \(\sigma'\) contains \(p-1\) arbitrary constants in a homogeneous linear way.

Thus every product of two Abelian functions belonging to the group \(\sqrt{\xi\eta}\) can also, as a function \(\sigma'\), be expressed linearly and homogeneously in terms of \(p-1\) particular functions \(\sigma'\) of this kind; that is, among any \(p\) such products belonging to one group there is a homogeneous linear equation with constant coefficients, of the form
\[
\sqrt{\xi_1\eta_1}+\sqrt{\xi_2\eta_2}+\Wcdots{3}+\sqrt{\xi_p\eta_p}=0,
\]
q. e. d.

But this proof cannot be taken as rigorous and general: it rests solely on counting constants and does not examine the \(2(p-1)\) equations of condition that hold among the coefficients.\WMark{(\textsuperscript{16})}

\textls{Second proof}. The rigorous proof of the analogous theorem:

(B) \textit{that there is a homogeneous linear relation among any \(p+1\) squares of Abelian functions,}

\noindent rests on the fact that their squares are functions \(\varphi\), of which there are only \(p\) linearly independent ones, as was proved in general in Th. A. F. Art. 4 by Dirichlet's principle. Here we want to sketch an analogous proof of theorem (A), based on the periodicity properties of integrals over Abelian functions.

Let \(\varphi_\mu(s, z)\), \(\varphi_\nu(s, z)\) be two such functions \(\varphi\), each of which becomes infinitely small of the second order at \(p-1\) systems of values \((s, z)\) satisfying \(F(s, z)=0\). We consider the integral%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0604}{I}{22}\WHead{L}{22}{I. Lectures on the general theory}}%
\Folio{N-0604}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0604}{22}}%
\[
v=\int\frac{\sqrt{\varphi_\mu(s, z)\,\varphi_\nu(s, z)}\,dz}{\dfrac{\partial F}{\partial s}}.
\]
This expression is an integral that always remains finite. It is single-valued and continuous on the surface \(T'\), and on the two sides of the cross-cuts we have

\noindent\Wadd{depending on the group to which \(\sqrt{\varphi_\mu\varphi_\nu}\) belongs}

\noindent\hspace*{2.5em}\begin{tabular}{@{}l@{\quad}l@{}}
for some cross-cuts & \(\alpha)\ v^+=v^-+\text{const.}\)\\
for the remaining (\(\geqq 1\)) cross-cuts & \(\beta)\ v^+=-v^-+\text{const.}\)
\end{tabular}

We can now argue as we did for the finite integrals \(w\), for which relation \(\alpha\)) holds at every cross-cut, and deduce that all functions \(v'\) that are single-valued and continuous in \(T'\) and satisfy exactly the same relations \(\alpha\)), \(\beta\)) at the cross-cuts as \(v\) depend linearly on \(p-1\) arbitrary constants. We need only show that the real part of \(v'\) is completely determined\WMark{(\textsuperscript{17})} here by the prescribed discontinuities \(\alpha\)), \(\beta\)), and then that each \(v'\) can be expressed linearly in terms of \(p-1\) of them. Theorem (A) then follows.\WMark{(\textsuperscript{18})}

The expressions \(\xi_i, \eta_i\) that enter into a relation
\[
\sqrt{\xi_1\eta_1}+\sqrt{\xi_2\eta_2}+\Wcdots{3}+\sqrt{\xi_p\eta_p}=0
\tag*{a)}
\]
are linear functions of \(x_1, x_2, \Wcdots{3}, x_p\). Now take \(p-2\) independent relations of the form a); this gives \(p-2\) independent equations among the \(p\) quantities \(x_1, x_2, \Wcdots{3}, x_p\). If we therefore eliminate the \(p-3\) quantities \(x_4, \Wcdots{3}, x_p\) from them, only \textit{one} homogeneous equation is left among the three variables \(x_1, x_2, x_3\), and it must agree with the original equation \(\overset{2p-2}{F(x_1, x_2, x_3)}=0\). So the equation \(F(x_1, x_2, x_3)\) can be replaced by \(p-2\) equations of the form a); hence every algebraic equation \(F(s, z)=0\) for a \(\overline{2p+1}\)-ply connected algebraic function \(s\) of \(z\) must also be replaceable by a system of \(p-2\) equations in \(p\) variables. Since all algebraic relations among the Abelian functions must also follow from these, it must also be possible to deduce algebraically from those \(p-2\) equations that there is a relation of the form a) among any \(p\) products belonging to one group.

Thus the constants in the \(p-2\) relations are not independent; rather, they must be determined in just such a way that all the other equations of the same form follow from the \(p-2\) equations of the form a). We will use \textit{both} theorems (A) and (B) for this;%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0605}{I}{23}\WHead{R}{23}{of integrals of algebraic differentials.}}%
\Folio{N-0605}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0605}{23}}%
and these two theorems should also suffice to find all the relations among Abelian functions, if we also use their relations to the theta characteristics and the theorems on how the characteristics are connected to see which products belong to the same group.

In doing this we must be able to choose the constants in the \(p-2\) equations so that the coefficients of all the squares of Abelian functions can be expressed rationally in terms of \(3p-3\) quantities, the \(3p-3\) moduli of the class, as we did for \(p=3\) with the six quantities \(\alpha, \beta, \gamma, \alpha', \beta', \gamma'\).

Thus for \(p=4\) we have two equations, each among four products; and we will choose them so that the same eight Abelian functions occur in both equations.\WMark{(\textsuperscript{19})}

\bigskip

\RDest{hist-17170}\textbf{Algebraic expressions for simple theta quotients.}\WMark{(\textsuperscript{20})}

\textit{(March 4:)}

To reach our goal---\textit{to determine the constants in the expressions for all the Abelian functions in terms of the theta functions at zero values of the arguments}---it is better to use more than just the relation of the Abelian functions to the theta quotients (p. 10), that is, more than just the theory of characteristics. Instead, we want to express algebraically the quotients of theta functions whose arguments do not depend on just two points of \(T'\), as they do for those functions, but can take arbitrary values. We give the calculation generally, for arbitrary \(p\), even though it can be carried through only when the \textit{fundamental equations} among the Abelian functions are already known, as for \(p=3\).

To express the quotient of two simple theta functions, we are to form (Th. A. F. Art. 27) an algebraic function \(\sigma\) that acquires the same factors at the cross-cuts of \(T'\) as \(\sqrt{\xi\eta}\), where \(\sqrt{\xi}\) and \(\sqrt{\eta}\) are two Abelian functions, and that becomes infinitely large of the first order at \(p\) points of \(T'\).

Using the notation of the preceding section, form two different functions
\[
\frac{\overset{2p-4}{f(x_1, x_2)}}{\overset{2p-6}{\psi(x_1, x_2)}},\qquad
\frac{\overset{2p-4}{f_1(x_1, x_2)}}{\overset{2p-6}{\psi(x_1, x_2)}},
\]
each containing \(3(p-1)\) arbitrary constants and becoming infinitely small of the first order at \(2(2p-2)\) points. We are to determine \(p-1\) of these constants in each case so that \(f(x_1, x_2)\) vanishes at%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0606}{I}{24}\WHead{L}{24}{I. Lectures on the general theory}}%
\Folio{N-0606}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0606}{24}}%
the \(p-1\) zeros of \(\sqrt{\xi}\), and \(f_1(x_1, x_2)\) at the \(p-1\) zeros of \(\sqrt{\eta}\). After this, \(f\) and \(f_1\) take the form
\[
\left\{
\begin{aligned}
f(x_1, x_2)&=c_1\varPi_1+\;c_2\varPi_2+\Wcdots{3}+c_{2p-2}\varPi_{2p-2},\\
f_1(x_1, x_2)&=c_1{}'X_1+c_2{}'X_2+\Wcdots{3}+c'_{2p-2}X_{2p-2},
\end{aligned}
\right.
\tag*{(1)}
\]
where the \(c\) and \(c'\) are arbitrary constants, and the \(\varPi\) and \(X\) are independent functions that vanish at the zeros of \(\sqrt{\xi}\) and \(\sqrt{\eta}\), respectively.

The function
\[
\sigma=\frac{\sqrt{\eta}\cdot f(x_1, x_2)}{\sqrt{\xi}\cdot f_1(x_1, x_2)},
\tag*{(2)}
\]
single-valued in \(T'\), then still becomes \(0^1\) at \(3(p-1)\) points and \(\infty^1\) at \(3(p-1)\) points, and behaves at the cross-cuts like \(\sqrt{\xi\eta}\).

Now in \(\sigma\) choose the \(2(p-1)\) still arbitrary constants of \(f_1\) so that \(f_1\) vanishes at \(p\) arbitrarily given points \(\beta\). It then vanishes at \(2p-3\) further points \(\alpha\), of which \(p-3\) are still arbitrary. Then choose the \(2(p-1)\) constants of \(f\) that are still arbitrary so that \(f\) also vanishes at the \(2p-3\) points \(\alpha\). This determines the last \(p\) zeros \(\gamma\) of \(f\) as well.

Then \(\sigma\) can be represented as a quotient of two theta functions. Let the values of the integral \(u_\mu\) at the \(p\) points \(\beta_\nu\) be denoted by \(\beta_\mu^{(\nu)}\), and those at the \(p\) points \(\gamma_\nu\) by \(\gamma_\mu^{(\nu)}\). We consider the quotient
\[
r=\dfrac{\vartheta\left(u_1-\sum\limits_{1}^{p}\gamma_1^{(\nu)}, \Wcdots{3}\right)}{\vartheta\left(u_1-\sum\limits_{1}^{p}\beta_1^{(\nu)}, \Wcdots{3}\right)}
\tag*{(3)}
\]
and bring into the sums occurring in the arguments the values of the integrals \(u_\mu\) at the other points where \(f\) and \(f_1\) vanish. Let the values of \(u_\mu\) at the \(2p-3\) points \(\alpha_\varkappa\) where \(f(x_1, x_2)\) and \(f_1(x_1, x_2)\) both vanish be denoted by
\[
u_\mu^{(\varkappa)}, \WRight{\footnotesize\((\varkappa=1, 2, \Wcdots{3}, 2p-3)\)};
\]
at the \(p-1\) zeros of \(f(x_1, x_2)\) and \(\sqrt{\xi}\), by
\[
\xi_\mu^{(\lambda)}, \WRight{\footnotesize\((\lambda=1, 2, \Wcdots{3}, p-1)\)};
\]
and at the \(p-1\) zeros of \(f_1(x_1, x_2)\) and \(\sqrt{\eta}\), by
\[
\eta_\mu^{(\lambda)}. \WRight{\footnotesize\((\lambda=1, 2, \Wcdots{3}, p-1)\)}.
\]
If \(\sqrt{\xi}\) and \(\sqrt{\eta}\) then belong to the respective characteristics%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0607}{I}{25}\WHead{R}{25}{of integrals of algebraic differentials.}}%
\Folio{N-0607}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0607}{25}}%
\[
\left(\begin{smallmatrix}\xi_1, \xi_2, \Wcdots{3}, \xi_p\\ \xi_1', \xi_2', \Wcdots{3}, \xi_p'\end{smallmatrix}\right) = (a), \qquad
\left(\begin{smallmatrix}\eta_1, \eta_2, \Wcdots{3}, \eta_p\\ \eta_1', \eta_2', \Wcdots{3}, \eta_p'\end{smallmatrix}\right) = (b),
\]
we can put ((2), p. 8)
\begin{align*}
\left(\sum_{\lambda=1}^{p-1}\xi_1^{(\lambda)}, \Wcdots{3}\right) &\equiv \left(\frac{\xi_1'}{2}\pi i + \sum_1^p \frac{\xi_\nu}{2}a_{\nu,1}, \Wcdots{3}\right) \equiv ((a)_1, \Wcdots{3}),\\
\left(\sum_{\lambda=1}^{p-1}\eta_1^{(\lambda)}, \Wcdots{3}\right) &\equiv \left(\frac{\eta_1'}{2}\pi i + \sum_1^p \frac{\eta_\nu}{2}a_{\nu,1}, \Wcdots{3}\right) \equiv ((b)_1, \Wcdots{3}),
\end{align*}
and so by Abel's theorem we have
\begin{gather*}
\sum_{\nu=1}^{p}\gamma_\mu^{(\nu)} + \sum_{\varkappa=1}^{2p-3}u_\mu^{(\varkappa)} + (a)_\mu \equiv 0,\\
\sum_{\nu=1}^{p}\beta_\mu^{(\nu)} + \sum_{\varkappa=1}^{2p-3}u_\mu^{(\varkappa)} + (b)_\mu \equiv 0.
\end{gather*}
For the first expression, which refers to the \(4(p-1)\) points at which \(\frac{f(x_1, x_2)}{\psi(x_1, x_2)}\) becomes zero, is congruent to the sum taken over the \(2(p-1)\) systems of values, each counted twice, at which \(x_1\) and \(x_2\) both become \(\infty^1\) and which are linked by a function \(\varphi\) (Th. A. F., Art. 23); the second expression refers in the same way to the \(4(p-1)\) zeros of \(\frac{f_1}{\psi}\).

It follows that
\[
r = \frac{\vartheta\left(u_1 + \sum\limits_1^{2p-3}u_1^{(\varkappa)} + (a)_1, \Wcdots{3}\right)}{\vartheta\left(u_1 + \sum\limits_1^{2p-3}u_1^{(\varkappa)} + (b)_1, \Wcdots{3}\right)}. \tag*{(4)}
\]

To form the algebraic expression for \(\sigma\), we also substitute in (1) the coordinates of the \(2p-3\) common zeros \(\alpha_1, \alpha_2, \Wcdots{3}, \alpha_{2p-3}\) of \(f(x_1, x_2)\) and \(f_1(x_1, x_2)\), and from these determine the ratios of the \(c\) and of the \(c'\). Let the respective values of \(\varPi_i\) and \(X_i\) at \(\alpha_\varkappa\) be denoted by
\[
\varPi_i^{(\varkappa)}, \quad X_i^{(\varkappa)}.
\]
Then, up to a constant factor,
\[
f = \sum \pm \varPi_1\varPi_2^{(1)}\Wcdots{3}\varPi_{2p-2}^{(2p-3)}, \quad f_1 = \sum \pm X_1X_2^{(1)}\Wcdots{3}X_{2p-2}^{(2p-3)},
\]
and thus (by Th. A. F., Art. 27):%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0608}{I}{26}\WHead{L}{26}{I. Lectures on the general theory}}%
\Folio{N-0608}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0608}{26}}%
\begin{align*}
&B\cdot\sqrt{\frac{\eta}{\xi}}\cdot\frac{\sum\pm\varPi_1\varPi_2^{(1)}\Wcdots{3}\varPi_{2p-2}^{(2p-3)}}{\sum\pm X_1X_2^{(1)}\Sic{133}\Wcdots{3}X_{2p-2}^{(2p-3)}}\\
&=\frac{\vartheta\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}+(a)_1, \Wcdots{3}\right)}{\vartheta\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}+(b)_1, \Wcdots{3}\right)}\,e^{\sum\limits_1^p(\xi_\mu-\eta_\mu)\left(u_\mu+\sum\limits_1^{2p-3}u_\mu^{(\varkappa)}\right)}\\
&=C\cdot\frac{\vartheta(a)\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}, \Wcdots{3}\right)}{\vartheta(b)\left(u_1+\sum\limits_1^{2p-3}u_1^{(\varkappa)}, \Wcdots{3}\right)}.
\end{align*}
The constants \(B\), \(C\) that enter here are independent of the system of values \((x_1, x_2)\) that occurs in \(\varPi_1\) and \(X_1\) and in the limits of the \(u_1, u_2, \Wcdots{3}, u_p\). At the same time, the quotient of determinants on the left and the quotient of theta functions on the right are symmetric in the systems of values that refer to the \(2p-2\) points \((x_1, x_2)\), \(\alpha_1, \alpha_2, \Wcdots{3}, \alpha_{2p-3}\). If, then, we replace the point \((x_1, x_2)\) by the arbitrary point \(\alpha_0\), and the corresponding integral \(u_\mu\) by \(u_\mu^{(0)}\), we can write
\[
\frac{\vartheta(a)\left(\sum\limits_{i=0}^{2p-3}u_1^{(i)}, \Wcdots{3}\right)}{\vartheta(b)\left(\sum\limits_{i=0}^{2p-3}u_1^{(i)}, \Wcdots{3}\right)} = A\cdot\sqrt{\frac{\eta^{(0)}\eta^{(1)}\Wcdots{3}\eta^{(2p-3)}}{\xi^{(0)}\xi^{(1)}\Wcdots{3}\xi^{(2p-3)}}}\cdot\frac{\sum\pm\varPi_1^{(0)}\varPi_2^{(1)}\Wcdots{3}\varPi_{2p-2}^{(2p-3)}}{\sum\pm X_1^{(0)}X_2^{(1)}\Wcdots{3}X_{2p-2}^{(2p-3)}}, \tag*{(5)}
\]
where \(\sqrt{\xi^{(i)}}\), \(\sqrt{\eta^{(i)}}\) are the values of \(\sqrt{\xi}\), \(\sqrt{\eta}\) at the point \(\alpha_i\), respectively, and the factor \(A\) is now independent of all \(2p-2\) points \(\alpha_i\) for whose systems of values the sums of integrals in the arguments of the theta functions are formed.

To determine the constant \(A\), note that arguments of theta functions made up of sums of \(2p-2\) integrals with arbitrary limits are entirely general. If we specialize these arguments by placing \(p-1\) of the limits, \(\alpha_{p-1}, \Wcdots{3}, \alpha_{2p-3}\), at the zeros of an Abelian function of characteristic \((c)\), then on the left in formula (5) we get an expression of the form
\[
\frac{\vartheta(a+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}{\vartheta(b+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}, \tag*{(6)}
\]
where the arguments, now depending on only \(p-1\) points, can no longer take arbitrary values. More generally we see that such%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0609}{I}{27}\WHead{R}{27}{of integrals of algebraic differentials.}}%
\Folio{N-0609}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0609}{27}}%
quotients can have a simple algebraic expression only when the number of integrals in the sums of integrals in the arguments is a multiple of \(p-1\); for, given how the lower limits were chosen in Art. 22, 23 of Th. A. F., the sum of the integrals taken over \(2(p-1)\) points linked by a \(\varphi\) is congruent to zero.

We can now simplify the calculation of the constant \(A\) still further, much as \textls{Jacobi} did in the Fundamenta (Art. 36) for elliptic functions. With a suitable choice of \((c)\), we can make a second substitution in (5) so as to get the \textit{reciprocal} of expression (6) above. The product of the two expressions then gives \(A^2\) in terms of the class moduli.\WMark{(\textsuperscript{21})}

\Wadd{Let the characteristic \((c)\) belong to the group \((a+b)\), that is, let \((a+b+c)\), like \((c)\), be an odd characteristic. Then take for the \(p-1\) points \(\alpha_{p-1}, \Wcdots{3}, \alpha_{2p-3}\) the \(p-1\) zeros of the Abelian function belonging to the characteristic \((a+b+c)\) as well. The left-hand side of the original formula then takes the desired form:
\[
\frac{\vartheta(b+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}{\vartheta(a+c)\left(\sum\limits_{\nu=0}^{p-2}u_1^{(\nu)}, \Wcdots{3}\right)}. \tag*{(7)}
\]

From this we find not only \(A^2\) but also the quotients of the even theta functions at zero values of the arguments, expressed in terms of the class moduli: in (6) we put in place of the points \(\alpha_0, \Wcdots{3}, \alpha_{p-2}\) the \(p-1\) zeros of an Abelian function whose characteristic \((d)\) makes both characteristics \((a+c+d)\), \((b+c+d)\) even.}

Suppose, in particular, that for \(p=3\) we start from the earlier form of the equation (Works, XXXI, p. 492; 1st ed. XXX, p. 460)
\[
F\equiv\varPhi^2 - xyzt = 0, \tag*{(8)}
\]
where \(\varPhi\) is an arbitrary homogeneous function of degree two in \(x\), \(y\), \(z\), and take \(\sqrt{x}\) and \(\sqrt{y}\), with characteristics \((a)\), \((b)\), as the two Abelian functions \(\sqrt{\xi}\) and \(\sqrt{\eta}\) that occur in formula (5). Then for \(f(x_1, x_2)\) in (2) we are to put a homogeneous expression of degree two in \(x\), \(y\), \(z\) that vanishes for \(x=0\), \(\varPhi(x, y, z)=0\), thus
\[
f\equiv c_1\varPhi + c_2x^2 + c_3xy + c_4xz,
\]
and similarly
\[
f_1\equiv c_1'\varPhi + c_2'y^2 + c_3'yx + c_4'yz.
\]
If we now denote the values of \(\varPhi(x, y, z)\), \(x\), \(y\), \(z\) at the four arbitrary points \(\alpha_i\) by \(\varPhi^{(i)}\), \(x_i\), \(y_i\), \(z_i\), respectively, we have:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0610}{I}{28}\WHead{L}{28}{I. Lectures on the general theory}}%
\Folio{N-0610}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0610}{28}}%
\[
\frac{\vartheta(a)\left(\sum\limits_{i=0}^{3}u_1^{(i)}, \Wcdots{3}\right)}{\vartheta(b)\left(\sum\limits_{i=0}^{3}u_1^{(i)}, \Wcdots{3}\right)} = A\sqrt{\frac{y_0y_1y_2y_3}{x_0x_1x_2x_3}}\cdot\frac{\left|\begin{array}{cccc}\varPhi^{(0)} & x_0^{2} & x_0y_0 & x_0z_0\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \varPhi^{(3)} & x_3^{2} & x_3y_3 & x_3z_3\end{array}\right|}{\left|\begin{array}{cccc}\varPhi^{(0)} & y_0^{2} & y_0x_0 & y_0z_0\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \multicolumn{4}{c}{\Wrowdots{9}{10em}}\\ \varPhi^{(3)} & y_3^{2} & y_3x_3 & y_3z_3\end{array}\right|}. \tag*{(9)}
\]

Here we can first choose the characteristic of \(\sqrt{z}\) for \((c) = \left(\begin{smallmatrix}\varepsilon^{(c)}\\ \varepsilon'^{(c)}\end{smallmatrix}\right)\), and take \(\alpha_2\), \(\alpha_3\) to be the zeros of \(\sqrt{z}\); then we have
\[
\varPhi^{(2)} = 0, \quad \varPhi^{(3)} = 0, \quad z_2 = 0, \quad z_3 = 0;
\]
the numerator of the quotient of determinants becomes
\[
x_2x_3(x_2y_3 - x_3y_2)\;(\varPhi^{(0)}\cdot x_1z_1 - \varPhi^{(1)}\cdot x_0z_0),
\]
and the denominator becomes
\[
-y_2y_3(x_2y_3 - x_3y_2)\;(\varPhi^{(0)}\cdot y_1z_1 - \varPhi^{(1)}\cdot y_0z_0).
\]
Hence:
\[
\frac{\vartheta(a)(u_1^{(0)} + u_1^{(1)} - (c)_1, \Wcdots{3})}{\vartheta(b)(u_1^{(0)} + u_1^{(1)} - (c)_1, \Wcdots{3})} = -A\sqrt{\frac{y_0y_1}{x_0x_1}}\cdot\sqrt{\frac{x_2x_3}{y_2y_3}}\cdot\frac{\varPhi^{(0)}\cdot x_1z_1 - \varPhi^{(1)}\cdot x_0z_0}{\varPhi^{(0)}\cdot y_1z_1 - \varPhi^{(1)}\cdot y_0z_0}. \tag*{(10)}
\]

[Since
\begin{gather*}
\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v_1 - (c)_1, \Wcdots{3})\\
= e^{-\frac14\left(\sum\right)^2 a_{\mu,\mu'}\varepsilon_\mu^{(c)}\varepsilon_{\mu'}^{(c)}\Sic{134} - \frac12\sum\varepsilon_\mu^{(c)}\left(\varepsilon_\mu' + \varepsilon_\mu'^{(c)}\right)\pi i + \sum\varepsilon_\nu^{(c)}v_\nu}\cdot\vartheta\left(\begin{smallmatrix}\varepsilon+\varepsilon^{(c)}\\ \varepsilon'+\varepsilon'^{(c)}\end{smallmatrix}\right)(v_1, \Wcdots{3}),
\end{gather*}
the left-hand side becomes
\[
e^{-\frac12\pi i\sum\varepsilon_\mu^{(c)}\varepsilon_\mu'^{(a-b)}}\cdot\frac{\vartheta(a+c)\,(u_1^{(0)} + u_1^{(1)}, \Wcdots{3})}{\vartheta(b+c)\,(u_1^{(0)} + u_1^{(1)}, \Wcdots{3})}. \tag*{(10$'$)}
\]
If \((c)\) was the characteristic of \(\sqrt{z}\), we next take for \(\alpha_2\), \(\alpha_3\) in (9) the zeros \(\alpha^{(2)}\), \(\alpha^{(3)}\) of \(\sqrt{t}\), with characteristic
\[
(a+b+c) = \left(\begin{smallmatrix}\varepsilon^{(a+b+c)}\\ \varepsilon'^{(a+b+c)}\end{smallmatrix}\right).
\]
Then, if
\[
t = lx + my + nz,
\]
where \(l\), \(m\), \(n\) depend on the class moduli, we have
\begin{gather*}
\varPhi^{(2)} = 0, \quad \varPhi^{(3)} = 0, \quad t_2 = lx^{(2)} + my^{(2)} + nz^{(2)} = 0,\\
t_3 = lx^{(3)} + my^{(3)} + nz^{(3)} = 0.
\end{gather*}
Thus the numerator of the quotient of determinants in (9) becomes%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0611}{I}{29}\WHead{R}{29}{of integrals of algebraic differentials.}}%
\Folio{N-0611}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0611}{29}}%
\[
\frac{1}{n}\,x^{(2)}x^{(3)}\,(x^{(2)}y^{(3)}-x^{(3)}y^{(2)})\;\;(\varPhi^{(0)}\cdot x_1t_1-\varPhi^{(1)}\cdot x_0t_0),
\]
and the denominator becomes
\[
-\frac{1}{n}\,y^{(2)}y^{(3)}\,(x^{(2)}y^{(3)}-x^{(3)}y^{(2)})\;\;(\varPhi^{(0)}\cdot y_1t_1-\varPhi^{(1)}\cdot y_0t_0);
\]
hence
\[
\begin{gathered}
\frac{\vartheta(a)\,(u_1^{(0)}+u_1^{(1)}-(a+b+c)_1,\Wcdots{3})}{\vartheta(b)\,(u_1^{(0)}+u_1^{(1)}-(a+b+c)_1,\Wcdots{3})}\\
=-A\sqrt{\frac{y_0y_1}{x_0x_1}}\sqrt{\frac{x^{(2)}x^{(3)}}{y^{(2)}y^{(3)}}}\cdot\frac{\varPhi^{(0)}\cdot x_1t_1-\varPhi^{(1)}\cdot x_0t_0}{\varPhi^{(0)}\cdot y_1t_1-\varPhi^{(1)}\cdot y_0t_0}.
\end{gathered}
\tag*{(11)}
\]

Since
\[
\vartheta(2a+b)\,(v)=e^{\pi i\sum\varepsilon_\mu^{(b)}\varepsilon_\mu^{\prime\,(a)}}\cdot\vartheta(b)\,(v),
\]
the left-hand side becomes
\[
e^{\frac{1}{2}\pi i\sum\left(\varepsilon_\mu^{(b+c-a)}\varepsilon_\mu^{\prime\,(a)}-\varepsilon_\mu^{(a+c-b)}\varepsilon_\mu^{\prime\,(b)}\right)}\cdot\frac{\vartheta(b+c)\,(u_1^{(0)}+u_1^{(1)},\Wcdots{3})}{\vartheta(a+c)\,(u_1^{(0)}+u_1^{(1)},\Wcdots{3})}.
\tag*{(11\('\))}
\]
If we multiply the two formulas (10\('\)), (11\('\)) together and note that
\[
\frac{\varPhi}{xz}=\frac{yt}{\varPhi},\quad\frac{\varPhi}{yz}=\frac{xt}{\varPhi},
\]
we get
\[
A^2=e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(a-b)}\varepsilon_\mu^{\prime\,(a+b)}}\cdot\sqrt{\frac{y_2y_3y^{(2)}y^{(3)}}{x_2x_3x^{(2)}x^{(3)}}}.
\tag*{(12)}
\]

If we also use the equations
\begin{gather*}
h_1\sqrt{xy}+h_2\sqrt{zt}+h_3\sqrt{pq}=0,\\
\varPhi=\frac{h_3{}^2pq-h_1{}^2xy-h_2{}^2zt}{2h_1h_2},\\
p=l_1x+m_1y+n_1z,\quad q=l_2x+m_2y+n_2z,
\end{gather*}
we get, for \(z=0\), \(\varPhi=0\):
\begin{gather*}
h_3{}^2p_2q_2-h_1{}^2x_2y_2=0,\ \ h_3{}^2p_3q_3-h_1{}^2x_3y_3=0,\ \ x_3y_3p_2q_2-x_2y_2p_3q_3=0,\\
p_2=l_1x_2+m_1y_2,\ \ q_2=l_2x_2+m_2y_2,\quad p_3=l_1x_3+m_1y_3,\ \ q_3=l_2x_3+m_2y_3,
\end{gather*}
from which
\[
\frac{y_2}{x_2}\cdot\frac{y_3}{x_3}=\frac{l_1}{m_1}\cdot\frac{l_2}{m_2};
\]
and likewise for \(t=0\), \(\varPhi=0\):
\[
\frac{y^{(2)}y^{(3)}}{x^{(2)}x^{(3)}}=\frac{(l_1n-ln_1)\,(l_2n-ln_2)}{(m_1n-mn_1)\,(m_2n-mn_2)}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0612}{I}{30}\WHead{L}{30}{I. Lectures on the general theory}}%
\Folio{N-0612}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0612}{30}}%
Hence, as a function of the class moduli:
\[
A^2=e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(a-b)}\cdot\varepsilon_\mu^{\prime\,(a+b)}}\cdot\sqrt{\frac{l_1l_2}{m_1m_2}\cdot\frac{(l_1n-ln_1)\,(l_2n-ln_2)}{(m_1n-mn_1)\,(m_2n-mn_2)}}.
\tag*{(12\('\))}
\]

Next, in formulas (10), (10\('\)), replace the points \(\alpha_0\), \(\alpha_1\) by the two zeros of the Abelian function \(\sqrt{p}\), with characteristic \((d)\). By the relation
\[
h_1\sqrt{xy}+h_2\sqrt{zt}+h_3\sqrt{pq}=0,
\]
the characteristics \((a+c+d)\), \((b+c+d)\) are then even (Works, XXXI, p. 500; 1st ed. XXX, pp. 468--469). In the algebraic expression in formula (10), we then have from \(p=0\):
\[
h_1{}^2xy-h_2{}^2zt=0,\quad\varPhi=-\frac{h_1}{h_2}\,xy,
\]
and hence, using \(p=0\):
\[
\frac{y_0}{x_0}\cdot\frac{y_1}{x_1}=\frac{l_1}{m_1}\cdot\frac{ln_1-l_1n}{mn_1-m_1n},\quad\frac{y_0z_1-y_1z_0}{x_0z_1-x_1z_0}=-\frac{l_1}{m_1},
\]
and, as above:
\[
\frac{y_2y_3}{x_2x_3}=\frac{l_1l_2}{m_1m_2}.
\]

Hence:
\[
e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(c+d)}\varepsilon_\mu^{\prime\,(a-b)}}\cdot\frac{\vartheta(a+c+d)\,(0,\,0,\,0)}{\vartheta(b+c+d)\,(0,\,0,\,0)}=A\sqrt{\frac{m_2}{l_2}\cdot\frac{mn_1-m_1n}{ln_1-l_1n}},
\tag*{(13)}
\]
or:
\begin{gather*}
e^{-\frac{1}{2}\pi i\sum\varepsilon_\mu^{(c+d)}\varepsilon_\mu^{\prime\,(a-b)}+\frac{1}{4}\pi i\sum\varepsilon_\mu^{(a-b)}\varepsilon_\mu^{\prime\,(a+b)}}\cdot\frac{\vartheta(a+c+d)\,(0,\,0,\,0)}{\vartheta(b+c+d)\,(0,\,0,\,0)}\tag*{(14)}\\
=\sqrt[4]{\frac{l_1m_2}{l_2m_1}\cdot\frac{(mn_1-m_1n)\,(ln_2-l_2n)}{(ln_1-l_1n)\,(mn_2-m_2n)}},
\end{gather*}
so that the theta moduli determine this fourth root uniquely.]\,\WMark{(\textsuperscript{22})}

\Needspace{7\baselineskip}%
\begin{center}
\RDest{hist-17461}\textbf{Expressions for the class moduli for \(\boldsymbol{p=3}\) by means of theta quotients\\ for zero values of the arguments.}
\end{center}

\textit{(March 5, 6:)}

First we prove a general \textit{theorem} (see “Works”, XXXI, p. 487; 1st ed. XXX, p. 456):

We have [with the notation of the work just cited, (1), (2)]:
\[
\frac{\vartheta(u_1-u_1{}'-e_1,\Wcdots{3})\,\vartheta(u_1-u_1{}'+e_1,\Wcdots{3})}{\vartheta(u_1-u_1{}'-f_1,\Wcdots{3})\,\vartheta(u_1-u_1{}'+f_1,\Wcdots{3})}=\frac{\sum\limits_1^p c_\nu\varphi_\nu(s,z)\;\;\sum\limits_1^p c_\nu\varphi_\nu(s_1,z_1)}{\sum\limits_1^p b_\nu\varphi_\nu(s,z)\;\;\sum\limits_1^p b_\nu\varphi_\nu(s_1,z_1)},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0613}{I}{31}\WHead{R}{31}{of integrals of algebraic differentials.}}%
\Folio{N-0613}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0613}{31}}%
\noindent where
\begin{gather*}
\vartheta(e_1,\Wcdots{3})=0,\quad\vartheta(f_1,\Wcdots{3})=0,\\
(e_1,\Wcdots{3})\equiv\left(\sum_1^{p-1}\alpha_1^{(\nu)},\Wcdots{3}\right)\equiv\left(-\sum_p^{2p-2}\alpha_1^{(\nu)},\Wcdots{3}\right),
\end{gather*}
the sums extending over the \(2p-2\) points \(\eta_1,\eta_2,\Wcdots{3},\eta_{2p-2}\) linked by the equation
\[
\sum_1^p c_\nu\varphi_\nu(s,z)=0.
\]
The function \(\vartheta(u_1-u_1{}'-e_1,\Wcdots{3})\), considered as a function of \(s,z\), vanishes at \(\eta_1,\Wcdots{3},\eta_{p-1}\) as well as at \((s_1,z_1)\). Similarly for the denominator.

By \(\varphi_1(s,z),\Wcdots{3},\varphi_p(s,z)\) we now mean the very functions \(\varphi(s,z)\) that occur in the normal integrals
\[
u_\nu=\int\frac{\varphi_\nu(s,z)\,dz}{F'(s)}\WRight{\footnotesize(\(\nu=1,2,\Wcdots{3},p\))},
\]
so that the \(\varphi_\nu(s,z)\) are completely determined. To find the ratios of the constants \(c\), \(b\), which are independent of \((s,z)\) and \((s_1,z_1)\), set \((s,z)=(s_1,z_1)\). Both factors on the left-hand side then at first take the form \(\frac{0}{0}\). But if we differentiate the numerator and denominator of each factor with respect to \(z\), writing
\[
\frac{\partial\vartheta(v_1,\Wcdots{3})}{\partial v_\nu}=\vartheta_\nu{}'(v_1,\Wcdots{3})
\]
and noting that \(\vartheta(v_1,\Wcdots{3})\) is an even function and \(\vartheta_\nu{}'(v_1,\Wcdots{3})\) an odd one, we get
\[
\frac{\left[\sum\limits_1^p\vartheta_\nu'(e_1,\Wcdots{3})\;\varphi_\nu(s_1,z_1)\right]^2}{\left[\sum\limits_1^p\vartheta_\nu'(f_1,\Wcdots{3})\;\varphi_\nu(s_1,z_1)\right]^2}=\frac{\left[\sum\limits_1^pc_\nu\varphi_\nu(s_1,z_1)\right]^2}{\left[\sum\limits_1^pb_\nu\varphi_\nu(s_1,z_1)\right]^2}.
\]
Since a factor common to all the \(c\) and \(b\) makes no difference, we can therefore put:
\[
\begin{aligned}
c_\nu&=\vartheta_\nu{}'(e_1,\Wcdots{3}),\\
b_\nu&=\vartheta_\nu{}'(f_1,\Wcdots{3}).
\end{aligned}\WMark{(\textsuperscript{23})}.
\]

To apply the theorem to Abelian functions, we put:
\begin{gather*}
(e_1,\Wcdots{3})\equiv\left(-\frac{\varepsilon_1{}'}{2}\,\pi i-\sum\frac{\varepsilon_\nu}{2}\,a_{\nu1},\Wcdots{3}\right),\\
(f_1,\Wcdots{3})\equiv\left(-\frac{\eta_1{}'}{2}\,\pi i-\sum\frac{\eta_\nu}{2}\,a_{\nu1},\Wcdots{3}\right),
\end{gather*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0614}{I}{32}\WHead{L}{32}{I. Lectures on the general theory}}%
\Folio{N-0614}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0614}{32}}%
\noindent and take
\[
(a)=\left(\begin{smallmatrix}\varepsilon_1,\Wcdots{3},\varepsilon_p\\ \varepsilon_1',\Wcdots{3},\varepsilon_p'\end{smallmatrix}\right),\quad(b)=\left(\begin{smallmatrix}\eta_1,\Wcdots{3},\eta_p\\ \eta_1',\Wcdots{3},\eta_p'\end{smallmatrix}\right)
\]
to be odd characteristics. Then
\begin{gather*}
\vartheta(e_1,\Wcdots{3})=0,\quad\vartheta(f_1,\Wcdots{3})=0,\\
(e_1,\Wcdots{3})\equiv(-e_1,\Wcdots{3}),\quad(f_1,\Wcdots{3})\equiv(-f_1,\Wcdots{3}),
\end{gather*}
and we get formula (4), (4\('\)), pp. 9, 10, again, only now with the constants in the \(\varphi\) determined. We have:
\[
\frac{\vartheta(a)\,(u_1-u_1{}',\Wcdots{3})}{\vartheta(b)\,(u_1-u_1{}',\Wcdots{3})}=\sqrt{\frac{\varphi_a(s,z)}{\varphi_b(s,z)}\cdot\frac{\varphi_a(s_1,z_1)}{\varphi_b(s_1,z_1)}},
\]
where
\begin{gather*}
\sqrt{\varphi_a(s,z)}=\sqrt{\sum_1^p\vartheta_\nu{}'(a)\,(0,\Wcdots{3})\,\varphi_\nu(s,z)}\\
\sqrt{\varphi_b(s,z)}=\sqrt{\sum_1^p\vartheta_\nu{}'(b)\,(0,\Wcdots{3})\,\varphi_\nu(s,z)}
\end{gather*}
are the Abelian functions with characteristics \((a)\), \((b)\). The constants in these expressions are, by p. 7:
\begin{gather*}
\vartheta_\nu{}'(a)\,(0,\Wcdots{3})\\
=\underset{m_1,\Wcdots{3},m_p}{\left(\sum_{-\infty}^{+\infty}\right)^{p}}2\left(m_\nu-\frac{\varepsilon_\nu}{2}\right)(-1)^{\sum\limits_1^p\left(m_\mu-\frac{\varepsilon_\mu}{2}\right)\varepsilon_\mu'}\cdot e^{\left(\sum\limits_1^p\right)^2a_{\mu,\mu'}\left(m_\mu-\frac{\varepsilon_\mu}{2}\right)\left(m_{\mu'}-\frac{\varepsilon_{\mu'}}{2}\right)}\;.
\end{gather*}

Now, for \(p=3\), in keeping with the aim stated at the beginning of the preceding section, we are to go the other way and determine the algebraic moduli \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) from the theta moduli. That is, given the theta moduli, we are to express those six quantities in terms of theta quotients at zero values of the arguments.

Here we start from the developments and notation given earlier (Works XXXI, pp. 495--504; 1st ed. XXX, pp. 463--472), in particular from formula (10) there:
\[
\sqrt{x\xi}+\sqrt{y\eta}+\sqrt{z\zeta}=0.
\]
Of the 28 Abelian functions, 22 are given in (21), loc. cit.; the last six are the ones denoted on pp. 503--4 (1st ed. pp. 470--1) by \((k_1)\), \((k_2)\); \((k_1{}')\), \((k_2{}')\); \((k_1{}'')\), \((k_2{}'')\). The moduli \(\alpha\), \(\beta\), \(\gamma\), \(\alpha'\), \(\beta'\), \(\gamma'\) are the quantities that occur in formulas (17). To find them we first express the squares%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0615}{I}{33}\WHead{R}{33}{of integrals of algebraic differentials.}\WSig{\textsc{Riemann}'s Collected Mathematical Works. Supplement.}{3}}%
\Folio{N-0615}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0615}{33}}%
\[
\varphi_{n+p},\ \varphi_{n+q},\ \varphi_{n+r},\ \varphi_{n+q+r},\ \Wcdots{3}
\]
of the Abelian functions belonging to the respective characteristics
\[
(n+p),\ (n+q),\ (n+r),\ (n+q+r),\ \Wcdots{3}
\]
in terms of the \(\varphi\) that occur in the normal integrals \(u_1, u_2, u_3\). Denote these latter \(\varphi\) by \(x', y', z'\), in that order. Then, if we write for short
\[
\vartheta_\nu'(a)\,(0,\Wcdots{3}) = \vartheta_\nu'(a),
\]
we have:
\[
\begin{aligned}
\varphi_{n+p} &= \vartheta_1'(n+p)\cdot x' + \vartheta_2'(n+p)\cdot y' + \vartheta_3'(n+p)\cdot z'\\
\varphi_{n+q} &= \vartheta_1'(n+q)\cdot x' + \vartheta_2'(n+q)\cdot y' + \vartheta_3'(n+q)\cdot z'\\
\varphi_{n+r} &= \vartheta_1'(n+r)\cdot x' + \vartheta_2'(n+r)\cdot y' + \vartheta_3'(n+r)\cdot z'
\end{aligned}
\]
and
\[
\begin{aligned}
\varphi_{n+q+r} &= \vartheta_1'(n+q+r)\cdot x' + \vartheta_2'(n+q+r)\cdot y' + \vartheta_3'(n+q+r)\cdot z'\\
\varphi_{n+r+p} &= \vartheta_1'(n+r+p)\cdot x' + \vartheta_2'(n+r+p)\cdot y' + \vartheta_3'(n+r+p)\cdot z'\\
\varphi_{n+p+q} &= \vartheta_1'(n+p+q)\cdot x' + \vartheta_2'(n+p+q)\cdot y' + \vartheta_3'(n+p+q)\cdot z'.
\end{aligned}
\]

From these two systems we calculate \(\varphi_d\), with characteristic \((d)\), twice, each time using
\[
\varphi_d = \vartheta_1'(d)\cdot x' + \vartheta_2'(d)\cdot y' + \vartheta_3'(d)\cdot z'
\]
to eliminate \(x', y', z'\). For this purpose we introduce the general notation
\[
\left|\begin{array}{ccc}
\vartheta_1'(a) & \vartheta_2'(a) & \vartheta_3'(a)\\
\vartheta_1'(b) & \vartheta_2'(b) & \vartheta_3'(b)\\
\vartheta_1'(c) & \vartheta_2'(c) & \vartheta_3'(c)
\end{array}\right| = (a,\,b,\,c),
\]
where \(a, b, c\) are any three odd characteristics, and get:
\[
\begin{aligned}
\varphi_d &= \frac{1}{(n+p,\,n+q,\,n+r)}\Bigl\{(d,\,n+q,\,n+r)\,\varphi_{n+p}+(n+p,\,d,\,n+r)\,\varphi_{n+q}\\
&\hspace{15em}{}+(n+p,\,n+q,\,d)\,\varphi_{n+r}\Bigr\}\\
&= \frac{1}{(n+q+r,\,n+r+p,\,n+p+q)}\Bigl\{(d,\,n+r+p,\,n+p+q)\,\varphi_{n+q+r}\\
&\hspace{13em}{}+(n+q+r,\,d,\,n+p+q)\,\varphi_{n+r+p}\\
&\hspace{13em}{}+(n+q+r,\,n+r+p,\,d)\,\varphi_{n+p+q}\Bigr\}.
\end{aligned}
\]

If we want the Abelian functions belonging to
\[
(n+p),\ (n+q),\ (n+r),\ (n+q+r),\ (n+r+p),\ (n+p+q),\ (d)
\]
to take the form given in (21), loc. cit.,
\[
\sqrt{x},\ \ \sqrt{y},\ \ \sqrt{z},\ \ \sqrt{\xi},\ \ \sqrt{\eta},\ \ \sqrt{\zeta},\ \ \sqrt{x+y+z} = \sqrt{-\xi-\eta-\zeta},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0616}{I}{34}\WHead{L}{34}{I. Lectures on the general theory}}%
\Folio{N-0616}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0616}{34}}%
\noindent we put
\[
\begin{aligned}
x = \frac{(d,\,n+q,\,n+r)}{(n+p,\,n+q,\,n+r)}\,\varphi_{n+p},\quad
y &= \frac{(n+p,\,d,\,n+r)}{(n+p,\,n+q,\,n+r)}\,\varphi_{n+q},\\
z &= \frac{(n+p,\,n+q,\,d)}{(n+p,\,n+q,\,n+r)}\,\varphi_{n+r},
\end{aligned}
\]

\[
\begin{aligned}
-\xi &= \frac{(d,\,n+r+p,\,n+p+q)}{(n+q+r,\,n+r+p,\,n+p+q)}\,\varphi_{n+q+r},\\
-\eta &= \frac{(n+q+r,\,d,\,n+p+q)}{(n+q+r,\,n+r+p,\,n+p+q)}\,\varphi_{n+r+p},\\
-\zeta &= \frac{(n+q+r,\,n+r+p,\,d)}{(n+q+r,\,n+r+p,\,n+p+q)}\,\varphi_{n+p+q}.
\end{aligned}
\]

If we replace \((d)\) by \((e)\) throughout,
\[
x,\ y,\ z,\quad \xi,\ \eta,\ \zeta
\]
go over in order into
\[
\varkappa\alpha x,\ \varkappa\beta y,\ \varkappa\gamma z,\quad \frac{\varkappa\xi}{\alpha},\ \frac{\varkappa\eta}{\beta},\ \frac{\varkappa\zeta}{\gamma},
\]
so division gives \(\varkappa\alpha\) and \(\frac{\varkappa}{\alpha}\), and from these we get
\[
\alpha = \sqrt{\frac{(e,\,n+q,\,n+r)\,(d,\,n+r+p,\,n+p+q)}{(d,\,n+q,\,n+r)\,(e,\,n+r+p,\,n+p+q)}};
\]
and similarly for \(\beta\) and \(\gamma\), by interchanging \(p\) with \(q\) or \(r\), respectively. If we then replace \(e\) by \(f\) or \(g\), we also get:
\[
\varkappa',\ \alpha',\ \beta',\ \gamma',\quad \text{resp.}\quad \varkappa'',\ \alpha'',\ \beta'',\ \gamma''.
\]

The determinants occurring in these expressions all have the property that the sum of the odd characteristics entering into any one of them is an even characteristic,\WMark{(\textsuperscript{24})} since these sums have the forms
\[
n,\ n+p+q+r,\ q+r+d = n+q+r+d' = n+p+e'+f'+g',
\]
so that \(n\) is combined with 0, 3, or 4 of the characteristics
\[
p,\ q,\ r,\ \ d',\ e',\ f',\ g'
\]
(see p. 15).

We can simplify the still rather complicated expressions for \(\alpha\) etc. by noting that every determinant \((a,\,b,\,c)\) for which the sum of the three odd characteristics \((a)\), \((b)\), \((c)\) is an even characteristic can be represented as a product of 5 even theta functions at zero values of the arguments, as we will show later by expanding in powers of the \(e^{a_{\mu,\mu'}}\) \WMark{(\textsuperscript{25})}---formulas from which, more generally, all the relations between the even \(\vartheta\) and the derivatives of the odd \(\vartheta\), at zero values of the arguments, follow. Thus we get%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0617}{I}{35}\WHead{R}{35}{of integrals of algebraic differentials.}\WSig{}{3*}}%
\Folio{N-0617}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0617}{35}}%
\[
\alpha = j\cdot\frac{\vartheta(n+p+d+f)\cdot\vartheta(n+p+d+g)}{\vartheta(n+p+e+f)\cdot\vartheta(n+p+e+g)},
\]
\hspace*{1.2em}\Wadd{where \(j\) is a numerical constant};\\ and similarly for \(\beta,\ \gamma,\ \alpha',\ \Wcdots{3}\)

\begin{center}
\RDest{hist-17674}\textbf{Hyperelliptic case.}
\end{center}

\noindent\RDest{hist-17678}\hspace*{1em}1. \textls{The Abelian functions and their characteristics.}

\textit{(March 6, 7:)}

We take the equation underlying the hyperelliptic case [\(p>1\)] in the normal form (see p. 12):
\[
F(\overset{2}{s},\ \overset{p+1}{z}\,) \equiv a_0s^2 + 2\,a_1s + a_2 = 0,
\]
where \(a_0, a_1, a_2\) are polynomials of the \((p+1)^{\text{th}}\) degree.

If \(s\) is to be \(\overline{2p+1}\)-ply connected, the integrals of the first kind take the form
\[
w = \int\frac{\varphi(\overset{p-1}{z})\,dz}{\sqrt{\Wprod\overset{2p+2}{(z-a)}}},
\]
where
\[
\WRprod\overset{2p+2}{(z-a)} = 4\,(a_1{}^2 - a_0a_2)
\]
is a product of \(2\,(p+1)\) distinct factors of the form \(z-a\).

The Abelian functions that become infinitely small of the first order at \(p-1\) points each are easy to determine here. First, if \(c_1, c_2, \Wcdots{3}, c_{p-1}\) denote the \(0^1\) points of an Abelian function \(\sqrt{\varphi_c}\), they are of the form
\[
\sqrt{\varphi_c} = \sqrt{\WRprod\overset{p-1}{(z-c)}};
\]
and here---since \(\varphi_c\) vanishes only at \(c_1, \Wcdots{3}, c_{p-1}\), in each case to the second order, whereas \(z-c\) vanishes at \(c\) to the first or second order according as \(c\) is not or is one of the branch points \(a\)---those factors \(z-c\) for which \(c\) does not coincide with any of the points \(a\) must occur twice. Thus we have
\[
\tag*{(1)}
\sqrt{\varphi_c} = \sqrt{\WRprod\overset{p-1-2m}{(z-a)}}\cdot f(\overset{m}{z}).
\WRight{\footnotesize\((m=0,\,1,\,\Wcdots{3})\)}.
\]

To find the characteristics of these functions, we start with the following relation. If \(\sqrt{\varphi_c}\) belongs to the characteristic
\[
(c) = \begin{pmatrix}
\varepsilon_1^c,\ \Wcdots{3},\ \varepsilon_p^c\\
\varepsilon_1^{\prime c},\ \Wcdots{3},\ \varepsilon_p^{\prime c},
\end{pmatrix}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0618}{I}{36}\WHead{L}{36}{I. Lectures on the general theory}}%
\Folio{N-0618}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0618}{36}}%
\noindent whether \((c)\) is odd, as in general, or even, as in the special case, we have:
\[
\tag*{(2)}
\left(\sum_1^{p-1}\alpha_1^{(\nu)},\ \Wcdots{3}\right) \equiv \left(-\frac{\varepsilon_1^{\prime c}}{2}\,\pi i - \sum_1^{p}\frac{\varepsilon_\nu^c}{2}\,a_{\nu,1},\ \Wcdots{3}\right),
\]
the sums on the left extending over the \(p-1\) zeros of \(\sqrt{\varphi_c}\). And since then
\[
\vartheta(c)\,(0,\ \Wcdots{3}) = 0,
\]
the function
\[
\tag*{(3)}
\vartheta(c)\,(u_1-u_1',\ \Wcdots{3}),
\]
considered as a function of \((s,\ z)\), vanishes, unless it vanishes identically, at \((s_1,\ z_1)\) and at those \(p-1\) zeros.

For we proved (Th. A. F. Art. 4 and 15) that, if \(e_1, \Wcdots{3}, e_p\) are any given quantities, we can determine \(2p\) real quantities \(g_\nu, h_\nu\) so that
\[
e_\nu = g_\nu\pi i + \sum_{\mu=1}^{p} h_\mu a_{\nu,\mu}.
\WRight{\footnotesize\((\nu=1,\,2,\,\Wcdots{3},\,p)\)}.
\]
Indeed, if \(a_{\mu,\mu'} = p_{\mu,\mu'} + iq_{\mu,\mu'}\), this requires that the determinant of the \(p_{\mu,\mu'}\) be nonzero, as it is, since \(\sum p_{\mu,\mu'}x_\mu x_{\mu'}\) is to be a negative definite quadratic form (Th. A. F. Art. 18). If we apply this to the sums above
\[
e_\nu = 2\sum_1^{p-1}\alpha^{(\nu)},
\]
the \(g_\nu, h_\nu\) must be integers, which gives relation (2) again, but now in all cases, even the most special. It gives the characteristic \(\bigl(\begin{smallmatrix}\varepsilon_1^c,\ \Wcdots{3},\ \varepsilon_p^c\\ \varepsilon_1^{\prime c},\ \Wcdots{3},\ \varepsilon_p^{\prime c}\end{smallmatrix}\bigr)\) belonging to the function \(\sqrt{\varphi_c}\), with the \(\varepsilon, \varepsilon'\) taken, say, reduced mod.~2 to 0, 1.

We must also extend to our special cases the definition given on p. 10 of the group characteristic to be assigned to the \textit{quotient} of two Abelian functions.

By Th. A. F. Art. 26, any algebraic function of \(s, z\) that is everywhere single-valued when continued continuously in \(T'\) and acquires only factors of modulus 1 on crossing the cross-cuts can be expressed as a quotient of theta products. Suppose such a function becomes \(0^1\) at \(m\) points \((s_\nu,\ z_\nu)\) and \(\infty^1\) at \(m\) points \((\sigma_\nu,\ \zeta_\nu)\), and denote the integrals \(u_\mu\) taken up to the former%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0619}{I}{37}\WHead{R}{37}{of integrals of algebraic differentials.}}%
\Folio{N-0619}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0619}{37}}%
points by \(\gamma_\mu^{(\nu)}\) and up to the latter by \(\beta_\mu^{(\nu)}\). Then
\[ \sum_\nu \gamma_\mu^{(\nu)} - \sum_\nu \beta_\mu^{(\nu)} \equiv g_\mu \pi i + \sum_{\nu=1}^{p} a_{\nu,\mu} h_\nu, \]
where \(g_\mu\), \(h_\nu\) are rational numbers.

If in particular the numbers \(g_\mu\), \(h_\nu\) are all integers, so that the congruences
\[ \sum_{\nu=1}^{m} u_\mu^{(\nu)} \equiv \sum_{\nu=1}^{m} \beta_\mu^{(\nu)} \]
can be satisfied by values \((s_\nu z_\nu)\) distinct from the limits \((\sigma_\nu, \zeta_\nu)\) of the \(\beta_\mu^{(\nu)}\), then the function that becomes \(0^1\) at the former \(m\) points and \(\infty^1\) at the latter \(m\) points must be a rational function of \(s, z\). If it is the quotient of two Abelian functions (1), its group characteristic is \(\left(\begin{smallmatrix} 0 \Wcdots{3} 0 \\ 0 \Wcdots{3} 0 \end{smallmatrix}\right)\) (see p.~10). So if in (1) we change only the coefficients of \(f(\overset{m}{z})\), keeping the factor \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\), we get two functions \(\sqrt{\varphi_c}\), \(\sqrt{\varphi_c^{\prime}}\) with the same characteristic \((c)\). And the Abelian functions corresponding to a given characteristic \((c)\) will contain as many arbitrary constants as occur in \(f(\overset{m}{z})\), namely \(m+1\).

For a quotient of two Abelian functions in general,
\[ \sqrt{\frac{\varphi_c}{\varphi_d}}, \]
we have
\[ g_\mu = \tfrac{1}{2}\Bigl(\varepsilon_\mu^{\prime c} + \varepsilon_\mu^{\prime d}\Bigr), \quad h_\mu = \tfrac{1}{2}\Bigl(\varepsilon_\mu^{c} + \varepsilon_\mu^{d}\Bigr). \]
The factors that \(\sqrt{\dfrac{\varphi_c}{\varphi_d}}\) acquires at the cross-cuts \(a_\mu\) and \(b_\mu\) are \((-1)^{\varepsilon_\mu^c+\varepsilon_\mu^d}\) and \((-1)^{\varepsilon_\mu^{\prime c}+\varepsilon_\mu^{\prime d}}\), respectively; the group characteristic of the quotient is \(\begin{pmatrix} \varepsilon_1^c + \varepsilon_1^d, \Wcdots{3}, \varepsilon_p^c + \varepsilon_p^d \\ \varepsilon_1^{\prime c} + \varepsilon_1^{\prime d}, \Wcdots{3}, \varepsilon_p^{\prime c} + \varepsilon_p^{\prime d} \end{pmatrix}\).

Thus we get as many essentially different Abelian functions, with different characteristics, as there are expressions \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\) \((m = 0, 1, \Wcdots{3})\). For if the characteristics were the same, the quotient would have to be rational, whereas a quotient of any%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0620}{I}{38}\WHead{L}{38}{I. Lectures on the general theory}}%
\Folio{N-0620}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0620}{38}}%
\(p-1\) or fewer factors of the form \(\sqrt{z-a}\) is never rational; only the product of the \(2p+2\) distinct factors, \(\sqrt{\displaystyle\prod\nolimits^{2p+2}(z-a)}\), is rational.

Although we had to take a definite decomposition of the surface \(T\) as our starting point in assigning the Abelian functions to the characteristics, we need not actually carry out this decomposition, insofar as the results are independent of it.

\begin{center}
\RDest{hist-17780}\textls{Continuation: 2. Number of the Abelian functions.}
\end{center}

\textit{(March 7, 8:)}

Let us count the Abelian functions corresponding to the different cases \(m = 0, 1, 2, \Wcdots{3}, \frac{p-2}{2}\) or \(\frac{p-1}{2}\) in the hyperelliptic case, namely
\[ \sqrt{\prod\nolimits^{p-1-2m}(z-a)} \]
((1), p.~35).

1) \(m = 2n\), \(p-1-4n \geqq 0\).

There are
\[ \frac{(2p+2)!}{(p-1-4n)!\,(p+3+4n)!} \]
arrangements from decomposing the \(2p+2\) factors into sets of \(p-1-4n\) and \(p+3+4n\); and just as many Abelian functions, with distinct characteristics, each with \(2n+1\) constants.

To sum these characteristics for \(n = 0, 1, 2, \Wcdots{3},\) \(n \leqq \frac{p-1}{4}\) and find \(Z\), we form, from the binomial theorem,
\[ x^{-(p-1)}(1+x)^{2p+2} = \sum_{\nu=0}^{2p+2} x^{p+3-\nu} \pdot \frac{(2p+2)!}{\nu!\,(2p+2-\nu)!}, \]
and sum both sides over \(x = +1, -1, +i, -i\). All the terms on the right in which the exponent of \(x\) is not divisible by 4 then cancel one another, and for \(\nu = p-1-4n\) the right-hand side becomes
\[ 4\sum_\nu \frac{(2p+2)!}{\nu!\,(2p+2-\nu)!} = 8\sum_{n=0}^{n\overset{=}{<}\frac{p-1}{4}} \frac{(2p+2)!}{(p-1-4n)!\,(p+3+4n)!}, \]
and the left-hand side
\[ \sum_{\begin{subarray}{r} x=1,-1\\ i,-i \end{subarray}} x^{-(p-1)}(1+x)^{2p+2} = 2^{p+2}(2^p-1). \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0621}{I}{39}\WHead{R}{39}{of integrals of algebraic differentials.}}%
\Folio{N-0621}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0621}{39}}%
Thus
\[ Z = \sum_{n=0}^{n\mathrel{\overset{=}{<}}\frac{p-1}{4}} \frac{(2p+2)!}{(p-1-4n)!\,(p+3+4n)!} = 2^{p-1}(2^p-1), \]
which is just the number \(\beta_p\) of all the odd characteristics.

So as soon as odd values of \(m\) are allowed as well, which is the case for \(p \geqq 3\), there must be as many further Abelian functions with \textit{even} characteristics---corresponding to even theta functions that vanish at zero values of the arguments---as the number \(Z'\) of decompositions of \(2p+2\) factors into groups of \(p-3-4n\) and \(p+5+4n\) factors, for \(n = 0, 1, \Wcdots{3}, \overset{=}{<}\frac{p-3}{4}\).

2) \(m = 2n+1\), \(p-3-4n \geqq 0\), \(n = 0, 1, \Wcdots{3}, \overset{=}{<}\frac{p-3}{4}\).

[By a calculation like that in 1), we get in all
\[ Z' = \sum_{n=0}^{n\overset{=}{<}\frac{p-3}{4}} \frac{(2p+2)!}{(p-3-4n)!\,(p+5+4n)!} = 2^{p-1}(2^p+1) - \frac{1}{2}\,\frac{(2p+2)!}{(p+1)!\,(p+1)!} \]
distinct characteristics, each belonging to Abelian functions with \(2n+2\) constants.]

We have \(Z' = 1\) for \(p = 3\); \(Z' = 10\) for \(p = 4\); \(Z' = 66\) for \(p = 5\). Just as many even theta functions vanish at zero values of the arguments. This gives one relation between the moduli of the theta function for \(p = 3\); for \(p = 4\), however, since the hyperelliptic function for \(p = 4\) still has 7 algebraic moduli, it gives not 10 but only 3 relations.

There are just as many [\(\beta_p\)] Abelian functions with odd characteristic as there are combinations \(Z\) of products \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\) with even \(m\), and just as many [\(\alpha_p - \tfrac{1}{2}(2p+2)_{p+1}\)] Abelian functions with even characteristic as there are combinations \(Z'\) of products \(\sqrt{\displaystyle\prod\nolimits^{p-1-2m}(z-a)}\) with odd \(m\). From this we may conjecture \textit{that to}\\\hspace*{.23\linewidth}\makebox[6em][l]{\textit{even,}}\textit{or odd \(m\),}\\\textit{there may correspond Abelian functions with}\\\hspace*{.23\linewidth}\makebox[6em][l]{\textit{odd,}}\textit{or even characteristics,}\\\textit{respectively.} For now we assume this theorem, which we shall prove in full later (see Continuation 7).%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0622}{I}{40}\WHead{L}{40}{I. Lectures on the general theory}}%
\Folio{N-0622}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0622}{40}}%
\begin{center}
\RDest{hist-17828}\textls{Continuation: 3. Relations among the characteristics}\\
\textls{of the Abelian functions.}
\end{center}

\textit{(March 8:)}

Denote the \(2p+2\) branch points \(a\) by
\[ a_0, a_1, a_2, \Wcdots{3}, a_{2p+1}. \]
Let the characteristic of the Abelian function
\[ \sqrt{(z-a_0)^{p-1}} \]
be
\[ (n) = \begin{pmatrix} \varepsilon_1^n, \Wcdots{3}, \varepsilon_p^n \\ \varepsilon_1^{\prime n}, \Wcdots{3}, \varepsilon_p^{\prime n} \end{pmatrix}, \]
where
\[ \Bigl(\frac{1}{2}\,\varepsilon_1^{\prime n}\pi i + \frac{1}{2}\sum_\mu \varepsilon_\mu^n a_{\mu,1}, \Wcdots{3}\Bigr) \equiv \Bigl((p-1)\,u_1(a_0), \Wcdots{3}\Bigr), \]
if \(u_\mu(a)\) is the value of \(u_\mu\) at the point \(a\).

We then assign to the function
\[ \sqrt{\frac{z-a_\nu}{z-a_0}} \]
the group characteristic \((a_\nu)\), either by finding its system of factors at the cross-cuts or by setting
\[ \Bigl(\frac{1}{2}\,\varepsilon_1^{\prime a_\nu}\pi i\Sic{135} + \frac{1}{2}\sum \varepsilon_\mu^{a_\nu} a_{\mu,1}, \Wcdots{3}\Bigr) \equiv \Bigl(u_1(a_\nu) - u_1(a_0), \Wcdots{3}\Bigr); \]
in either case the assignment is made for a definite way of cutting \(T\).

Since the product of \(2p+1\) distinct factors
\[ \sqrt{\frac{\Wprod\nolimits^{2p+1}(z-a_\nu)}{(z-a_0)^{2p+1}}} \WRight{\small (\(\nu=1, 2, \Wcdots{3}, 2p+1\))} \]
is a rational function of \(s, z\), and since its characteristic is the sum of the characteristics of the individual factors, we have the identity among the characteristics \((a_1), \Wcdots{3}, (a_{2p+1})\):
\[ (a_1) + (a_2) + \Wcdots{3} + (a_{2p+1}) \equiv (0). \]
That is, \((a_{2p+1})\) is determined by the first \(2p\) characteristics. There is, on the other hand, no linear identity among these characteristics themselves, since none of the products formed from any \(\varkappa\) distinct ones of the first \(2p\) factors can be a rational function.

From the linear independence of the characteristics
\[ (a_1), (a_2), \Wcdots{3}, (a_{2p}) \]
it follows that any two characteristics formed from them by%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0623}{I}{41}\WHead{R}{41}{of integrals of algebraic differentials.}}%
\Folio{N-0623}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0623}{41}}%
addition are equal only if they have the same expression in the \((a_1), \cdots, (a_{2p})\). If we form from them all the combinations
\[ \alpha_1 \cdot (a_1) + \alpha_2 \cdot (a_2) + \cdots + \alpha_{2p} \cdot (a_{2p}), \]
where the \(\alpha\) take only the values 0 and 1, we get \(2^{2p}\) distinct expressions, and thus \(2^{2p}\) distinct characteristics if we include (0). And since there are only that many characteristics, all group characteristics can be formed from \((a_1), (a_2), \cdots, (a_{2p})\); this includes (0) if we set \(\alpha_1 = \alpha_2 = \cdots = \alpha_{2p} = 0\).

If we now add the characteristic \((n)\) to all these group characteristics, including (0), we get all \(2^{2p}\) characteristics again, since \((na) = (nb)\) implies \((a) = (b)\). We therefore express all characteristics in the form
\[ (n) + \sum (a_\nu), \]
where \(\varSigma\) denotes any sums of the \((a_\nu)\) \((\nu = 1, 2, \cdots, 2p)\).

If we now note that the quotient
\[ \frac{\overset{m}{f(z)}\sqrt{\Wprod\nolimits^{p-1-2m}(z - a_\nu)}}{\sqrt{(z - a_0)^{p-1}}} = \frac{\overset{m}{f(z)}}{(z - a_0)^m}\sqrt{\frac{\Wprod\nolimits^{p-1-2m}(z - a_\nu)}{(z - a_0)^{p-1-2m}}} \]
has the group characteristic
\[ \sum^{p-1-2m}(a_\nu), \quad \text{resp.} \quad \sum^{p-2-2m}(a_\nu), \]
according as \(a_0\) is not, or is, among the \(a_\nu\) in the numerator, it follows that:

the characteristic of
\[ \overset{m}{f(z)}\sqrt{\WRprod\nolimits^{p-1-2m}(z - a_\nu)} \]
is
\[ (n) + \sum^{p-1-2m}(a_\nu), \quad \text{resp.} \quad (n) + \sum^{p-2-2m}(a_\nu), \]
according as \(a_0\) is not, or is, among the \(a_\nu\).

If we now assume that the theorem conjectured at the end of the preceding section (p.~39) is true, it further follows that:

The \textit{odd} characteristics are of the forms
\[ (n) + \sum^{p-1-4m}(a_\nu), \quad (n) + \sum^{p-2-4m}(a_\nu), \]
where \(\nu\) ranges over the numbers \(1, 2, \cdots, 2p\).

Since the same must hold when we include \(a_{2p+1}\), we get, on replacing \((a_{2p+1})\) by \((a_1) + (a_2) + \cdots + (a_{2p})\):%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0624}{I}{42}\WHead{L}{42}{I. Lectures on the general theory}}%
\Folio{N-0624}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0624}{42}}%
The characteristics of the forms
\[ (n) + \sum^{p+2+4m}(a_\nu), \quad (n) + \sum^{p+3+4m}(a_\nu), \]
where \(\nu\) again ranges over the numbers \(1, 2, \cdots, 2p\), are also \textit{odd};

\noindent that is, \textit{all characteristics formed from} \((n)\) \textit{and} \((a_1), \cdots, (a_{2p})\) \textit{are odd whenever the number of these} \((a_\nu) \equiv p - 1\) \textit{or} \(p - 2\) \((\mathit{mod.}\,4)\)\textit{.}

The remaining combinations must then give the \textit{even} characteristics, which are thus of the forms
\[ (n) + \sum^{p\pm 4m}(a_\nu), \quad (n) + \sum^{p+1\pm 4m}(a_\nu); \]
that is, \textit{all characteristics formed from} \((n)\) \textit{and} \((a_1), \cdots, (a_{2p})\) \textit{are even whenever the number of these} \((a_\nu) \equiv p\) \textit{or} \(p + 1\) \((\mathit{mod.}\,4)\)\textit{.}

In our hyperelliptic case, some of the even characteristics of these latter forms also have corresponding Abelian functions, namely those for which the sums take the forms:
\[ \begin{gathered}
(n) + \sum^{p-3-4m}(a_\nu), \quad (n) + \sum^{p-4-4m}(a_\nu), \\
(n) + \sum^{p+4+4m}(a_\nu), \quad (n) + \sum^{p+5+4m}(a_\nu), \\
\text{for } m \geqq 0.
\end{gathered} \]

That leaves the forms that do not correspond to any Abelian functions even in our case:
\[ (n) + \sum^{p}(a_\nu), \quad (n) + \sum^{p+1}(a_\nu); \]
\textit{and these, quite apart from the theorem assumed above, are therefore certainly even characteristics.} In our case no theta functions that vanish at zero values of the arguments can correspond to them; and conversely, the only characteristics that correspond here to functions that do not vanish there are those of the last two forms.

\begin{center}
\RDest{hist-17918}\textls{Continuation: 4. Expressions for quotients of Abelian functions by means of theta quotients.}
\end{center}

\textit{(March 8:)}

Let us first consider the theta functions in the case of Abelian functions with \(m > 0\) (see (1), p.~35). Let \((q)\) be the characteristic of such a theta function.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0625}{I}{43}\WHead{R}{43}{of integrals of algebraic differentials.}}%
\Folio{N-0625}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0625}{43}}%
\textit{For} \(m > 0\), \(\vartheta(q)(u_1 - u_1', \cdots)\) \textit{must vanish identically for every} \((s, z)\).

For let
\[ \vartheta(q)(u_1 - u_1', \cdots) = c\,\vartheta(u_1 - u_1' - \sum_{\nu} u_1^{(\nu)}, \cdots) \cdot e^{-\sum\limits_{\mu} \varepsilon^{q}_{\mu}(u_\mu - u'_\mu)}, \]
where
\[ \sum_{\nu} u_\mu^{(\nu)} \equiv \frac{1}{2}\,\varepsilon'^{q}_{\mu}\,\pi i + \frac{1}{2}\sum_{\mu'} \varepsilon^{q}_{\mu'}\,a_{\mu,\mu'} \equiv e_\mu, \WRight{\footnotesize\((\mu=1,\cdots,p)\)} \]
and \(\sum\limits_{\nu}\) extends over the \(p - 1\) points at which the Abelian function assigned to \((q)\) vanishes. Since for \(m > 0\) there are \textit{different} systems of sums of \(p - 1\) integrals to which the \(e_\mu\) can be taken congruent, by the first formula \(\vartheta(q)(u_1 - u_1', \cdots)\) must vanish identically for every \((s, z)\).

\textit{For} \(m > 0\) \textit{the} \(p\) \textit{functions} \(\vartheta'_\mu(e_1, \cdots, e_p)\) \textit{all vanish as well.}

For then
\[ \sum_{\mu=1}^{p} \vartheta'_\mu(q)(u_1 - u_1', \cdots)\,\frac{du_\mu}{dz} \]
also becomes zero at \((s, z) = (s_1, z_1)\), and so do the coefficients \(\vartheta'_\mu(q)(0, \cdots)\), since there is no homogeneous linear relation with constant coefficients among the \(\frac{du_\mu}{dz}\) \((\mu = 1, 2, \cdots, p)\).

Conversely: \textit{If we have both} \(\vartheta(e_1, \cdots) = 0\) \textit{and} \(\vartheta'_\mu(e_1, \cdots) = 0\) \((\mu = 1, 2, \cdots, p)\)\textit{, then the function} \(\vartheta(u_1 - u_1' - e_1, \cdots)\) \textit{must vanish identically for every} \((s, z)\)\textit{.}

For, by what precedes (pp.~30, 31), if \(\vartheta(e_1, \cdots) = 0\), \(\vartheta(f_1, \cdots) = 0\), we have
\[ \frac{\vartheta(u_1 - u_1' - e_1, \cdots)\;\vartheta(u_1 - u_1' + e_1, \cdots)}{\vartheta(u_1 - u_1' - f_1, \cdots)\;\vartheta(u_1 - u_1' + f_1, \cdots)} = \frac{\sum\limits_{\mu} \vartheta'_\mu(e)\,\varphi_\mu(s, z) \cdot \sum\limits_{\mu} \vartheta'_\mu(e)\,\varphi_\mu(s_1, z_1)}{\sum\limits_{\mu} \vartheta'_\mu(f)\,\varphi_\mu(s, z) \cdot \sum\limits_{\mu} \vartheta'_\mu(f)\,\varphi_\mu(s_1, z_1)}. \]
It follows from \(\vartheta'_\mu(e) = 0\) \((\mu = 1, \cdots, p)\), without also assuming \(\vartheta'_\mu(f) = 0\), that \(\vartheta(u_1 - u_1' \pm e_1, \cdots)\) is identically zero for every \((s, z)\). But the two expressions \(\vartheta(u_1 - u_1' - e_1, \cdots)\) and \(\vartheta(u_1 - u_1' + e_1, \cdots)\) either both vanish identically or neither does [since if such an expression vanishes identically as a function of \((s, z)\), it also vanishes identically as a function of \((s_1, z_1)\)].

Thus the following two properties:

\noindent 1)\quad \(\vartheta(u_1 - u_1' - e_1, \cdots)\) vanishes identically for every \((s, z)\);
\[ \vartheta(e_1, \cdots) = 0, \quad \vartheta'_\mu(e_1, \cdots) = 0 \WRight{\footnotesize\((\mu=1,2,\cdots,p)\)}, \tag*{2)} \]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0626}{I}{44}\WHead{L}{44}{I. Lectures on the general theory}}%
\Folio{N-0626}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0626}{44}}%
\noindent imply one another; and then the congruences
\[ (e_1, \cdots) \equiv \left(\sum_{\nu=1}^{p-1} u_1^{(\nu)}, \cdots\right) \]
can be satisfied in different ways. It follows that:

\textit{For} \(m > 0\) \textit{all the quantities} \(\vartheta'_\mu(q)\) \textit{must be zero. If} \(\vartheta(q) = 0\) \textit{and all} \(\vartheta'_\mu(q) = 0\)\textit{, then there are different systems of integrals for the} \(e\)\textit{, and hence at least two constants in the factor} \(\overset{m}{f(z)}\) \textit{of the corresponding Abelian function} ((1), p.~35), \textit{that is,} \(m > 0\).

If we now also note that for an even characteristic \((q)\) all the \(\vartheta'_\mu(q)\) are always zero, we get:

\textit{If} \(\vartheta(q) = 0\) \textit{and} \((q)\) \textit{is even, then the corresponding Abelian function must contain at least two arbitrary constants, so that} \(m > 0\)\textit{.}

And from this it follows further:

\textit{To the case} \(m = 0\) \textit{there can correspond only Abelian functions with odd characteristic and odd theta functions.}

The algebraic representation given earlier of simple theta quotients (pp.~9, 10 (4), (4\('\)) and p.~32) as the quotient of two Abelian functions, namely
\[ \frac{\vartheta(a)(u_1 - u_1', \cdots)}{\vartheta(b)(u_1 - u_1', \cdots)} = \sqrt{\frac{\varphi_a(s, z) \cdot \varphi_a(s_1, z_1)}{\varphi_b(s, z) \cdot \varphi_b(s_1, z_1)}}, \]
applies only if neither of the two theta functions in the quotient vanishes identically; hence it applies only to Abelian functions \(\sqrt{\varphi_a}\), \(\sqrt{\varphi_b}\) belonging to \(m = 0\), and so in any case only for odd characteristics \((a)\), \((b)\).

If \(m > 0\), then
\[ \frac{\overset{m}{f(z)}\sqrt{\Wprod\nolimits^{p-1-2m}(z - a_\nu)}}{\sqrt{(z - a_0)^{p-1}}} \]
would have to be expressed as a quotient of theta series. If we do this with a simple theta quotient, the numerator vanishes identically in \((s, z)\), and for \(m = 1\) we must then take first derivatives instead, with respect to any one of the arguments \(u\); there are linear relations among the derivatives. And likewise for \(m > 1\) we must pass to higher derivatives as well---which we cannot pursue further now. This would also establish the \textit{general} validity of the theorem assumed above (pp.~39, 41), just as above for \(m = 0\).\WMark{(\textsuperscript{26})} So far the only part of this theorem that is firmly proved [and this would suffice for \(p = 3\)] is that the characteristics of the forms%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0627}{I}{45}\WHead{R}{45}{of integrals of algebraic differentials.}}%
\Folio{N-0627}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0627}{45}}%
\begin{gather*}
(n)+\sum^{p}(a_\nu),\quad (n)+\sum^{p+1}(a_\nu)\quad\text{are even,}\\
(n)+\sum^{p-1}(a_\nu),\ (n)+\sum^{p-2}(a_\nu),\ (n)+\sum^{p+2}(a_\nu),\ (n)+\sum^{p+3}(a_\nu)\quad\text{are odd}.
\end{gather*}
We will give the complete proof of the theorem later in another way (see~Continuation 7). Now we turn to the quotients of even \(\vartheta(q)\,(0, \Wcdots{3})\) that do not vanish identically [specializing the sections above, pp. 23--35].\WMark{(\textsuperscript{27})}

\begin{center}
\RDest{hist-17991}\textls{Continuation: 5. Special theta quotients.}
\end{center}

\textit{(March 10:)}

Let \(m=0\), so that we are considering an odd characteristic \((q)\) for which \(\vartheta(q)\,(u_1-u_1', \Wcdots{3})\) does not vanish identically in \((s, z)\). Denote by
\[
b_1, b_2, \Wcdots{3}, b_{p-1}
\]
any \(p-1\) distinct ones of the \(2p+2\) branch points \(a\), and by
\[
c_1, c_2, \Wcdots{3}, c_{p-1}
\]
any \(p-1\) others of these points \(a\), distinct from one another. Then by the earlier general theorem on quotients of theta functions (pp. 9, 10) we have:
\begin{align*}
&A\sqrt{\frac{\Wprod\limits^{p-1}(z-b_\nu)\,\Wprod\limits^{p-1}(z_1-b_\nu)}{\Wprod\limits^{p-1}(z-c_\nu)\,\Wprod\limits^{p-1}(z_1-c_\nu)}}\\
&\qquad=\frac{\vartheta\left(u_1-u_1'-\sum\limits_{\nu}u_1(b_\nu), \Wcdots{3}\right)}{\vartheta\left(u_1-u_1'-\sum\limits_{\nu}u_1(c_\nu), \Wcdots{3}\right)}\,e^{-\sum\limits_{\mu}\left(\varepsilon_\mu^{(n+\Wsum b_\nu)}-\varepsilon_\mu^{(n+\Wsum c_\nu)}\right)(u_\mu-u'_\mu)}\,,
\end{align*}
where \(u_\mu(b_\nu)\) is the value of \(u_\mu\) at \(b_\nu\), and where
\begin{align*}
\sum_{\nu}u_\mu(b_\nu)&=\frac{1}{2}\,\varepsilon_\mu^{\prime(n+\Wsum b_\nu)}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(n+\Wsum b_\nu)}a_{\mu,\mu'},\\
\sum_{\nu}u_\mu(c_\nu)&=\frac{1}{2}\,\varepsilon_\mu^{\prime(n+\Wsum c_\nu)}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(n+\Wsum c_\nu)}a_{\mu,\mu'}.
\end{align*}
Let
\[
\alpha,\ \beta,\ \gamma,\ \delta
\]
be the four remaining branch points \(a\). If we set \(z\) and \(z_1\) equal to any two distinct ones of these four quantities, as follows:
\[
\text{1)}\quad z=\alpha,\ z_1=\beta;\qquad\text{2)}\quad z=\gamma,\ z_1=\delta,
\]
we get%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0628}{I}{46}\WHead{L}{46}{I. Lectures on the general theory}}%
\Folio{N-0628}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0628}{46}}%
\begin{equation*}
\begin{split}
&A\sqrt{\frac{\Wprod(\alpha-b_\nu)\ \ \Wprod(\beta-b_\nu)}{\Wprod(\alpha-c_\nu)\ \ \Wprod(\beta-c_\nu)}}\\
&\qquad=\frac{\vartheta\left(u_1(\alpha)-u_1(\beta)-\sum\limits_{\nu}u_1(b_\nu), \Wcdots{3}\right)}{\vartheta\left(u_1(\alpha)-u_1(\beta)-\sum\limits_{\nu}u_1(c_\nu), \Wcdots{3}\right)}\,e^{-\sum\limits_{\mu}\varepsilon_\mu^{(\Wsum b_\nu-\Wsum c_\nu)}\left(u_\mu(\alpha)-u_\mu(\beta)\right)}\,;
\end{split}
\tag*{1)}
\end{equation*}

\begin{equation*}
\begin{split}
&A\sqrt{\frac{\Wprod(\gamma-b_\nu)\ \ \Wprod(\delta-b_\nu)}{\Wprod(\gamma-c_\nu)\ \ \Wprod(\delta-c_\nu)}}\\
&\qquad=\frac{\vartheta\left(u_1(\gamma)-u_1(\delta)-\sum\limits_{\nu}u_1(b_\nu), \Wcdots{3}\right)}{\vartheta\left(u_1(\gamma)-u_1(\delta)-\sum\limits_{\nu}u_1(c_\nu), \Wcdots{3}\right)}\,e^{-\sum\limits_{\mu}\varepsilon_\mu^{(\Wsum b_\nu-\Wsum c_\nu)}\left(u_\mu(\gamma)-u_\mu(\delta)\right)}\,.
\end{split}
\tag*{2)}
\end{equation*}
But the theta series in the numerator of either expression is now essentially the same as the theta series in the denominator of the other. As before, multiplication gives \(A^2\), and division gives the value of the square of a nonvanishing theta quotient at zero values of the arguments. In this way we can get for these theta functions any of the even characteristics for which the corresponding theta functions do not vanish at zero values of the arguments.

On multiplying, we get, up to an exponential factor \(\varkappa'\):
\[
A=\varkappa'\sqrt[4]{\frac{\Wprod(\alpha-c_\nu)\ \Wprod(\beta-c_\nu)\ \Wprod(\gamma-c_\nu)\ \Wprod(\delta-c_\nu)}{\Wprod(\alpha-b_\nu)\ \Wprod(\beta-b_\nu)\ \Wprod(\gamma-b_\nu)\ \Wprod(\delta-b_\nu)}}\,.
\]
For the division, let
\[
u_\mu(a_\nu)-u_\mu(a_0)=\frac{1}{2}\,\varepsilon_\mu^{\prime a_\nu}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{a_\nu}a_{\mu,\mu'},
\]
correspond to the group characteristic \((a_\nu)\) of \(\sqrt{\frac{z-a_\nu}{z-a_0}}\cdot\) Then
\[
u_\mu(\alpha)-u_\mu(\beta)=\frac{1}{2}\,\varepsilon_\mu^{\prime(\alpha)-(\beta)}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(\alpha)-(\beta)}a_{\mu,\mu'},
\]
and the identity
\[
(a_1)+(a_2)+\Sic{136}\Wcdots{3}+(a_{2p+1})\equiv(0)
\]
becomes
\[
\Wsum(b_\nu)+\Wsum(c_\nu)+(\alpha)+(\beta)+(\gamma)+(\delta)\equiv0\Wmod{2},
\]
where the group characteristics \((\alpha), \Wcdots{3}\) belong to \(\sqrt{\frac{z-\alpha}{z-a_0}}, \Wcdots{3}\), and the \(2p+2\) group characteristics on the left-hand side include \(\left(\begin{smallmatrix}0, \Wcdots{3}, 0\\ 0, \Wcdots{3}, 0\end{smallmatrix}\right)\), corresponding to \(\sqrt{\frac{z-a_0}{z-a_0}}\cdot\) Since%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0629}{I}{47}\WHead{R}{47}{of integrals of algebraic differentials.}}%
\Folio{N-0629}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0629}{47}}%
\[
(n)+(\alpha)-(\beta)-\Wsum(b_\nu)\equiv(n)+(\gamma)-(\delta)-\Wsum(c_\nu)\Wmod{2},
\]
division therefore gives the formula
\[
\frac{\vartheta(n+\alpha-\beta+\Wsum b_\nu)}{\vartheta(n+\alpha-\beta+\Wsum c_\nu)}=\varkappa_1\sqrt[4]{\frac{\Wprod(\alpha-b_\nu)\ \Wprod(\beta-b_\nu)\ \Wprod(\gamma-c_\nu)\ \Wprod(\delta-c_\nu)}{\Wprod(\alpha-c_\nu)\ \Wprod(\beta-c_\nu)\ \Wprod(\gamma-b_\nu)\ \Wprod(\delta-b_\nu)}}\,,
\]
in which \(\varkappa_1\) is an exponential factor.

This representation suffices, by interchanges and the formation of products, to express all quotients of the form
\[
\sqrt[4]{\frac{(a-b)\,(c-d)}{(a-c)\,(b-d)}}\,,
\]
where \(a, b, c, d\) are any four distinct ones of the \(2p+2\) branch values, in terms of theta quotients at zero values of the arguments. Now suppose we make a fractional linear substitution between \(z\) and \(z'\), under which the latter quotient becomes
\[
\sqrt[4]{\frac{(a'-b')\,(c'-d')}{(a'-c')\,(b'-d')}},
\]
and take three of the quantities \(a', b', c', d'\) to be \(0, 1, \infty\). We then get the expressions for the moduli of the hyperelliptic function.

{\small [Using the definition of \(\vartheta\left(\begin{smallmatrix}\varepsilon\\ \varepsilon'\end{smallmatrix}\right)(v)\) (p. 8), we find by calculation:
\begin{align*}
\varkappa^{\prime 2}&=\varkappa^2 j,\\
\varkappa_1&=\sqrt{j}\cdot e^{\frac{1}{2}\pi i\sum\limits_{\mu}\varepsilon_\mu^{(\alpha)-(\beta)}\cdot\varepsilon_\mu^{\prime\Wsum(b_\nu)-\Wsum(c_\nu)}}\,,\\
\varkappa^2&=e^{-\frac{1}{2}\left(\sum\limits_{\mu,\mu'}\right)^2a_{\mu,\mu'}\varepsilon_\mu^{(n+\Wsum b_\nu)}\cdot\varepsilon_{\mu'}^{(n+\Wsum b_\nu)}+\frac{1}{2}\left(\sum\limits_{\mu,\mu'}\right)^2a_{\mu,\mu'}\varepsilon_\mu^{(n+\Wsum c_\nu)}\cdot\varepsilon_{\mu'}^{(n+\Wsum c_\nu)}}\,,\\
j&=e^{\frac{1}{2}\pi i\sum\limits_{\mu}\varepsilon_\mu^{(\alpha-\beta+\gamma-\delta)}\cdot\varepsilon_\mu^{\prime(\alpha-\beta+\gamma-\delta-2\Wsum c_\nu-2n)}}\cdot]
\end{align*}
\par}

\begin{center}
\RDest{hist-18098}\textls{Continuation: 6. Theta quotients with arbitrary arguments.}
\end{center}

\textit{(March 10:)}

Let \((s_1, z_1), (s_2, z_2), \Wcdots{3}, (s_p, z_p)\) be any \(p\) points of \(F(s, z)=0\), and let \(u_\mu^{(1)}, u_\mu^{(2)}, \Wcdots{3}, u_\mu^{(p)}\) be the corresponding values of \(u_\mu\). Let \(a, b\) be any two branch points. Then the quotient
\[
\frac{\vartheta\left(\sum\limits_{\nu=1}^{p}u_1^{(\nu)}-u_1(a), \Wcdots{3}\right)}{\vartheta\left(\sum\limits_{\nu=1}^{p}u_1^{(\nu)}-u_1(b), \Wcdots{3}\right)}\,e^{-\sum\limits_{\nu,\mu}\varepsilon_\mu^{(a)-(b)}u_\mu^{(\nu)}}\,,
\]
where
\[
u_\mu(a)-u_\mu(b)=\frac{1}{2}\,\varepsilon_\mu^{\prime(a)-(b)}\cdot\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{(a)-(b)}a_{\mu,\mu'},
\]
can be expressed algebraically in terms of the values \((s_1, z_1), \Wcdots{3}, (s_p, z_p)\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0630}{I}{48}\WHead{L}{48}{I. Lectures on the general theory}}%
\Folio{N-0630}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0630}{48}}%
As a function of \((s_1, z_1)\), the numerator of this expression vanishes at \(a\) and at the \(p-1\) points \((s_2', z_2'), \Wcdots{3}, (s_p', z_p')\) for which
\[
\sum_{\nu=2}^{p}u_\mu^{\prime(\nu)}\equiv-\sum_{\nu=2}^{p}u_\mu^{(\nu)}\,.
\]
The points \((s_2, z_2), \Wcdots{3}, (s_p, z_p), (s_2', z_2'), \Wcdots{3}, (s_p', z_p')\) are linked by a function \(\varphi\); so in our hyperelliptic case \(z_\nu'=z_\nu\), while \(s_\nu'\) is the root of \(F(s, z_\nu)=0\) other than \(s_\nu\). Likewise the denominator of the quotient, as a function of \((s_1, z_1)\), vanishes at \(b\) and at the same \(p-1\) points \((s_\nu', z_\nu')\). The quotient thus becomes
\[
A\sqrt{\frac{z_1-a}{z_1-b}},
\]
and by symmetry in the \(p\) points \((s_\mu, z_\mu)\) it becomes
\[
B\sqrt{\dfrac{\WRprod\limits_{\nu=1}^{p}(z_\nu-a)}{\WRprod\limits_{\nu=1}^{p}(z_\nu-b)}}\,,
\]
where \(B\) is independent of the \(z_\nu\) and is to be found by the earlier method. For this purpose we divide the \(2p+2\) branch points into three groups of distinct points:
\[
a, b;\quad c_1, \Wcdots{3}, c_p;\quad d_1, \Wcdots{3}, d_p.
\]
Substituting for the \(z_\nu\) first the \(c_\nu\) and then the \(d_\nu\), we get
\begin{align*}
B\sqrt{\dfrac{\WRprod(c_\nu-a)}{\WRprod(c_\nu-b)}}&=\frac{\vartheta\left(\sum\limits_{\nu}u_1(c_\nu)-u_1(a), \Wcdots{3}\right)}{\vartheta\left(\sum\limits_{\nu}u_1(c_\nu)-u_1(b), \Wcdots{3}\right)}\,e^{-\sum\limits_{\nu,\mu}\varepsilon_\mu^{(a)-(b)}u_\mu(c_\nu)}\,,\\
B\sqrt{\dfrac{\WRprod(d_\nu-a)}{\WRprod(d_\nu-b)}}&=\frac{\vartheta\left(\sum\limits_{\nu}u_1(d_\nu)-u_1(a), \Wcdots{3}\right)}{\vartheta\left(\sum\limits_{\nu}u_1(d_\nu)-u_1(b), \Wcdots{3}\right)}\,e^{-\sum\limits_{\nu,\mu}\varepsilon_\mu^{(a)-(b)}u_\mu(d_\nu)}\,;
\end{align*}
and since
\[
\sum_{\nu}u_\mu(c_\nu)+\sum_{\nu}u_\mu(d_\nu)+u_\mu(a)+u_\mu(b)\equiv0\Wmod{\text{periods}},
\]
multiplication gives \(B\) algebraically in the form
\[
B=h\sqrt[4]{\dfrac{\WRprod\limits_{b'}(b-b')}{\WRprod\limits_{a'}(a-a')}}\,,
\]
where \(a'\) ranges over all the branch points except \(a\) itself, \(b'\) over all%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0631}{I}{49}\WHead{R}{49}{of integrals of algebraic differentials.}\WSig{\textsc{Riemann}'s Collected Mathematical Works. Supplement.}{4}}%
\Folio{N-0631}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0631}{49}}%
those except \(b\) itself, and \(h\) is an exponential factor [that still contains the moduli].

The quantities of the kind
\[
\frac{\sqrt{\displaystyle\WRprod\limits_{\nu=1}^{p}(z_\nu-a)}}{\sqrt[4]{\displaystyle\WRprod\limits_{a'}(a-a')}}
\]
occurring here are the ones \textls{Weierstrass} singles out as “Abelian functions” (“Zur Theorie der Abelschen Funktionen”, formula (2), Crelle's J., vol.\,47). For with \(z_1, \Wcdots{3}, z_p\) fixed, these expressions behave like the corresponding theta functions
\[
\vartheta\left(\sum_{\nu=1}^{p}u_1^{(\nu)}-u_1(a), \Wcdots{3}\right),
\]
apart from exponential factors. To compute and eliminate those factors, we would have to introduce the characteristics of the theta functions and, to do this, take all the integrals starting at the fixed branch point \(a_0\), for which the characteristic \((n)\) was assigned to the expression \(\sqrt{(z-a_0)^{p-1}}\) (p.\,40). The quotient we started from (p.\,47) would then take the form
\[
\dfrac{\vartheta(n+a)\left(\sum\limits_{\nu=1}^{p}[u_1^{(\nu)}-u_1(a_0)], \Wcdots{3}\right)}{\vartheta(n+b)\left(\sum\limits_{\nu=1}^{p}[u_1^{(\nu)}-u_1(a_0)], \Wcdots{3}\right)}.
\]
Incidentally, \textls{Weierstrass} too does not specify the factors associated with fourth roots of unity but leaves them undetermined for now, though he will probably add them later. Also, in the hyperelliptic case, the only one he treats, there was hardly any reason to introduce the full expressions for all \(f(\overset{m}{z})\,\sqrt{{\displaystyle\WRprod\nolimits^{p-1-2m}}(z-a)}\Sic{137}\).

\textls{Weierstrass's} formulas cannot be extended to the general, non-hyperelliptic case. In that case the theta quotients cannot be represented as products of functions of the individual variables, but only as quotients of determinants made up of functions of one variable each, and so by much more complicated expressions. The individual functions of one variable in these latter expressions are then so distinctive in themselves that they need a name of their own; we called them “Abelian functions” earlier (thus in a sense different from \textls{Weierstrass's}).

We also still have to determine the constants in the theta relations%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0632}{I}{50}\WHead{L}{50}{I. Lectures on the general theory}}%
\Folio{N-0632}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0632}{50}}%
completely; and it is precisely here that the study of \textit{hyperelliptic} functions will be of real use. In particular, in the general case \(p=3\) we have to work out in a clear form the relations between the \(\vartheta'_\mu(0, \Wcdots{3})\) and the \(\vartheta(0, \Wcdots{3})\) (pp.\,34--35).

\begin{center}
\RDest{hist-18179}\textls{Continuation: 7. Proof of the theorem assumed} (p.\,39).
\end{center}

\textit{(March 11:)}

To fill the gap left in the theorem (p.\,39), we shall actually determine the characteristics for a \textit{given} decomposition by cross-cuts in the hyperelliptic case.

We choose the following definite decomposition of the surface \(T\) that covers the \(z\)-plane twice, with branch points
\[
a_0, a_1, \Wcdots{3}, a_{2p+1}:
\]
join the points by a line in the order named, finally joining \(a_{2p+1}\) through infinity to \(a_0\) as well. On either side of the line the sheets of \(T\) are unbranched; the way they are joined changes at each branch value. The sheets therefore cross on alternate stretches, say along \(a_1-a_2, a_3-a_4, \Wcdots{3}, a_{2p+1}-a_0\), while there is no crossing along \(a_2-a_3, a_4-a_5, \Wcdots{3}, a_0-a_1\). To decompose \(T\) into a simply connected surface \(T'\), let the cross-cuts
\[
{a_1}', \Wcdots{3}, {a_p}', \quad {b_1}', \quad {b_2}', \Wcdots{3}, {b_p}'
\]
be drawn around
\[
\begin{gathered}
a_1-a_2, \Wcdots{3}, a_{2p-1}-a_{2p},\\
a_2-a_3-\Wcdots{3}-a_{2p+1}, \quad a_4-a_5-\Wcdots{3}-a_{2p+1}, \Wcdots{3}, a_{2p}-a_{2p+1},
\end{gathered}
\]
respectively.

We first use the definition of the group characteristics by sums of integrals:
\[
u_\mu(a_\nu)-u_\mu(a_0)=\frac{1}{2}\,\varepsilon_\mu^{\prime\,a_\nu}\pi i+\frac{1}{2}\sum_{\mu'}\varepsilon_{\mu'}^{a_\nu}\Sic{138}a_{\mu,\mu'}.
\]
Applied to an arbitrary integral of the first kind
\[
w=\alpha_1u_1+\alpha_2u_2+\Wcdots{3}+\alpha_pu_p+\text{const.},
\]
this definition gives
\[
w(a_\nu)-w(a_0)=\frac{1}{2}\sum_{\mu}\varepsilon_\mu^{\prime\,\nu}k^{(\mu)}+\frac{1}{2}\sum_{\mu}\varepsilon_\mu^{\nu}l^{(\mu)},
\]
where the \(\varepsilon_\mu^{\nu}, \varepsilon_\mu^{\prime\,\nu}\) are integers and \(k^{(\mu)}, l^{(\mu)}\) are the moduli of periodicity of \(w\) at the cross-cuts \(a'_\mu\) and \(b'_\mu\), respectively.

To find how much an integral \(w\) changes along a path in \(T'\) between two points of \(T'\), we can instead choose a path between the same points%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0633}{I}{51}\WHead{R}{51}{of integrals of algebraic differentials.}\WSig{}{4*}}%
\Folio{N-0633}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0633}{51}}%
that does not lie in \(T'\), provided we include the jumps at the cross-cuts. In particular, the value of the integral between two branch points \(a_0\) and \(a_\nu\) along a path lying in \(T'\) can thus be expressed as the negative of the value of the same integral along the same path, but with each part traversed on the other sheet of \(T\). On this latter path, each crossing of a cross-cut of \(T'\) contributes the corresponding modulus of periodicity to the integral. If we do this for the individual integrals \(u_1, \Wcdots{3}, u_p\), we get, for the paths from \(a_0\) to \(a_{2\nu-1}\) and \(a_{2\nu}\), respectively:
\[
\begin{array}{cr@{}l}
\text{Characteristic} & (a_{2\nu-1}) & {}=\left(\binom{1}{0}^{\nu-1}\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p-\nu}\right),\\[2ex]
\text{”} & (a_{2\nu}) & {}=\left(\binom{1}{0}^{\nu-1}\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p-\nu}\right),
\end{array}
\]
where \(\binom{1}{0}^{\nu-1}\) denotes the \((\nu-1)\)-fold repetition of \(\genfrac{}{}{0pt}{}{1}{0}\).\WMark{(\textsuperscript{28})}

We get exactly the same result if we use the definition of the group characteristics by factors at the cross-cuts.

Now if the theorem we are to prove is true, there must be a characteristic \((n)\) such that
\[
(n)+\sum^{p+m}(a_\nu)
\]
is even for \(m\equiv 0\) or 1 and odd for \(m\equiv 2, 3\Wmod{4}\).

We assume the theorem for characteristics of only \(p\) columns and then prove it for those of \(p+1\) columns. Now for \(p=1\), where \((a_1)=\binom{0}{1}\), \((a_2)=\binom{1}{1}\), \((n)=\binom{1}{1}\), the theorem holds. We build the \(p\)-column characteristics from
\[
(n);\ (a_1), (a_2), \Wcdots{3}, (a_{2p}),
\]
and the \((p+1)\)-column ones correspondingly from
\[
(n');\ ({a_1}'), ({a_2}'), \Wcdots{3}, (a'_{2p+2}).
\]
Here the \(2p+2\) characteristics \((a')\) are to be formed from the \(2p\) characteristics \((a)\) by

1) prefixing the column \(\genfrac{}{}{0pt}{}{1}{0}\) to every \((a)\),

2) adding the two characteristics \(\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)\), \(\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\).

\noindent The \((n')\) we are looking for must then, as we shall show, be taken in the form
\[
(n')=\left(\genfrac{}{}{0pt}{}{\varepsilon}{\varepsilon'}n\right).
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0634}{I}{52}\WHead{L}{52}{I. Lectures on the general theory}}%
\Folio{N-0634}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0634}{52}}%
For if, first,
\[
(a')=\left(\genfrac{}{}{0pt}{}{1}{0}a\right),
\]
then \(\sum\limits^{p}(a')=\left(\genfrac{}{}{0pt}{}{p}{0}\sum\limits^{p}a\right)\), and
\[
(n')+\sum^{p}(a')=\left(\genfrac{}{}{0pt}{}{\varepsilon+p}{\varepsilon'}(n+\sum^{p}a)\right).
\]
But by assumption
\[
(n)+\sum^{p}(a)\equiv 0\Wmod{2},
\]
so, as required,
\[
(n')+\sum^{p}(a')\equiv 1\Wmod{2},
\]
provided that \(\varepsilon+p\) and \(\varepsilon'\) are both taken to be \(\equiv 1\Wmod{2}\). We therefore take
\[
(n')=\left(\genfrac{}{}{0pt}{}{p+1}{1}n\right).
\]

If we use this \((n')\) for all possible combinations of the \((a')\), the theorem holds. Indeed, to decide whether
\[
(n')+\sum^{p+1+m}(a')\;\genfrac{}{}{0pt}{1}{\text{is even,}}{\text{odd,}}\quad\text{when }m\equiv\genfrac{}{}{0pt}{1}{0, 1}{2, 3}\Wmod{4},
\]
we have to consider four cases:

1) the \((a')\) in the sum are all of the form \(\left(\genfrac{}{}{0pt}{}{1}{0}a\right)\);

2) one of the \((a')\) in the sum has the form \(\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)\);

3) one of the \((a')\) has the form \(\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\);

4) two of the \((a')\) are to have the latter two forms.

\noindent In case 1) we have
\[
(n')+\sum^{p+1+m}(a')=\left(\genfrac{}{}{0pt}{}{p+1+p+1+m}{1}(n+\sum^{p+1+m}a)\right)\equiv\left(\genfrac{}{}{0pt}{}{m}{1}(n+\sum^{p+1+m}a)\right),
\]
and the theorem holds for all values of \(m\); in cases 2), 3), 4) we have, respectively,
\[
\begin{aligned}
&(n')+\sum^{p+m}(a')+\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)\equiv\left(\genfrac{}{}{0pt}{}{m+1}{0}(n+\sum^{p+m}a)\right),\\
&(n')+\sum^{p+m}(a')+\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\equiv\left(\genfrac{}{}{0pt}{}{m}{0}(n+\sum^{p+m}a)\right),\\
&(n')+\sum^{p+m-1}(a')+\left(\genfrac{}{}{0pt}{}{0}{1}\binom{0}{0}^{p}\right)+\left(\genfrac{}{}{0pt}{}{1}{1}\binom{0}{0}^{p}\right)\equiv\left(\genfrac{}{}{0pt}{}{m+1}{1}(n+\sum^{p+m-1}a)\right),
\end{aligned}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0635}{I}{53}\WHead{R}{53}{of integrals of algebraic differentials.}}%
\Folio{N-0635}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0635}{53}}%
\noindent and here too the theorem holds for all \(m\). Thus the theorem holds for \(p+1\). The rule by which \((n')\) was formed from \((n)\) also gives
\[ (n) = \begin{pmatrix} p, & p-1, & \Wcdots{3}, & 1\\ 1, & 1, & \Wcdots{3}, & 1 \end{pmatrix}, \]
with alternating columns \(\genfrac{}{}{0pt}{}{0}{1}\) and \(\genfrac{}{}{0pt}{}{1}{1}\), ending with the column \(\genfrac{}{}{0pt}{}{1}{1}\); so, for example, for \(p=3\) and 4:
\[ (n) = \begin{pmatrix} 1 & 0 & 1\\ 1 & 1 & 1 \end{pmatrix}, \quad \text{resp.} \quad \begin{pmatrix} 0 & 1 & 0 & 1\\ 1 & 1 & 1 & 1 \end{pmatrix}. \]

Incidentally, to find this particular expression for \((n)\), we did not need to go back to the integrals at all, for it is easy to see that \((n)\) is already completely determined by the properties mentioned earlier.\WMark{(\textsuperscript{29})} It follows that these systems of characteristics can be used not only for the hyperelliptic functions but also for the \textit{general Abelian functions}. Thus for \(p=3\) we set up six such group characteristics \((a_1), \Wcdots{3}, (a_6)\), namely
\[ (p), (q), (r), (d'), (e'), (f') \]

\[ [\text{with}\ \ (g') \equiv (p) + (q) + (r) + (d') + (e') + (f')], \]
so that all group characteristics can be formed from them; and then we determined \((n)\) so that the characteristics
\[ (n) + \sum^{1} (a_\nu),\ (n) + \sum^{2} (a_\nu),\ (n) + \sum^{5} (a_\nu),\ (n) + \sum^{6} (a_\nu) \qquad \text{were odd,}, \]
and
\[ (n),\ \ (n) + \sum^{3} (a_\nu), \quad (n) + \sum^{4} (a_\nu) \quad \text{were even}. \]
We had previously found this by \textit{induction} [from the groups of pairs of Abelian functions]; at the same time, sums of integrals completely determined the values of the half-periods assigned to the group characteristics as well (pp. 13--15, 27--30).

\RDest{hist-18329}\textls{Continuation: 8. Supplement to the general developments for} \(p=3\) \textls{by those holding for the hyperelliptic case.}

\textit{(March 11:)}

We consider the hyperelliptic case \(p=3\):
\[ w = \int \frac{\varphi(\overset{2}{z})\,dz}{\sqrt{\{(z-a)(z-b)(z-c)(z-d)(z-e)(z-f)(z-g)(z-h)\}}}, \]
with the Abelian functions \(\sqrt{(z-a)(z-b)}\), where \(a, b\) are any two distinct ones of the eight branch points,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0636}{I}{54}\WHead{L}{54}{I. Lectures on the general theory}}%
\Folio{N-0636}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0636}{54}}%
and \(f(\overset{1}{z})\). The first 28 functions have the 28 odd characteristics, whereas to the latter correspond an even characteristic and an even theta function that vanishes at zero values of the arguments. Thus in our case, at zero values of the arguments, one of the 36 even theta functions will vanish and the rest will be nonzero.

Conversely, if one of the 36 even theta functions vanishes at zero values of the arguments, these theta functions solve the inversion problem for the hyperelliptic integrals. For suppose, with \((n)\) even, that
\[ \vartheta(n)(0, 0, 0) = 0. \]
Then
\[ \vartheta(u_1 - u_1' - e_1, \Wcdots{3}), \]
where
\[ e_\mu = \frac{1}{2} \sum \varepsilon_{\mu}^{\prime n} \pi i + \frac{1}{2} \sum_{\mu'} \varepsilon_{\mu'}^{n} a_{\mu,\mu'}, \]
must vanish for \((s, z) = (s_1, z_1)\) in such a way that the congruences
\[ (e_1, \Wcdots{3}) \equiv \left(\sum_{\nu=1}^{2} u_1^{(\nu)}, \Wcdots{3}\right) \]
can be satisfied in two ways, and thus in infinitely many ways (see p. 43). So there is a function that becomes infinitely large for two values and infinitely small for two: this is precisely the hyperelliptic case. Thus for \(p=3\) this case is necessary and sufficient for an even theta function to vanish at zero values of the arguments.

The function that becomes \(0^1\) at two points and \(\infty^1\) at two would be
\[ \frac{\vartheta_1'(n)(u_1 - u_1', \Wcdots{3})}{\vartheta_2'(n)(u_1 - u_1', \Wcdots{3})} \cdot \WMark{(\textsuperscript{30})}. \]

In the hyperelliptic case \(p=3\), the 63 “groups” of pairs of Abelian functions fall into two categories:

a) Products of two Abelian functions proper, of the form\hfil\break\(\sqrt{(z-a)(z-b)\times(z-c)(z-d)}\), where \(a, b, c, d\) are all distinct from one another;

b) \((z-\alpha)\sqrt{(z-a)(z-b)}\), where \(a,b\) are distinct from one another.

In both cases the six decompositions of each group are easy to find. In a) we split the product of four linear factors into pairs in three ways, and do the same with the product of the other four linear factors, which belongs to the same group characteristic: \(\sqrt{(z-e)(z-f)(z-g)(z-h)}\); in b) we form the six pairs%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0637}{I}{55}\WHead{R}{55}{of integrals of algebraic differentials.}}%
\Folio{N-0637}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0637}{55}}%
\(\sqrt{(z-a)(z-c)}\times\sqrt{(z-b)(z-c)}\), \(\sqrt{(z-a)(z-d)}\times\sqrt{(z-b)(z-d)}\), \(\Wcdots{3}\), \(\sqrt{(z-a)(z-h)}\times\sqrt{(z-b)(z-h)}\). In b) we must also include here
\[ (z-\alpha)\times\sqrt{(z-a)(z-b)}, \]
as the product of an odd Abelian function and an Abelian function \(\beta(z-\alpha)\) belonging to the even characteristic \((n)\) and still containing two arbitrary constants.

Now let
\[ \vartheta(n)(0, 0, 0) = 0. \]
We ask: what relation must hold between the characteristics of two odd Abelian functions if they are to have a factor of the form \(\sqrt{z-a}\) in common?

Let their characteristics be \((k)\) and \((l)\). Then by b) the even Abelian function belonging to \((n)\) must occur in the group \((k)+(l)\), so the other factor will have the characteristic \((n)+(k)+(l)\). Thus \((n)+(k)+(l)\) will be an odd characteristic. And conversely, if \((n)+(k)+(l)\) is odd, then \((k)\) and \((l)\) have the required property.

Let \((k), (l), (m)\) be three odd characteristics. The condition that any two have a common factor is therefore that
\[ (k') = (n) + (l) + (m),\ (l') = (n) + (k) + (m),\ (m') = (n) + (k) + (l), \]
with
\[ (k') + (l') + (m') \equiv (n) \Wmod{2}, \]
all be odd.

Then for \((k), (l), (m)\) we have either

1) the same factor for all three, so the functions are of the form
\[ \begin{gathered} \sqrt{\varphi_k} = \sqrt{(z-d)(z-a)}, \quad \sqrt{\varphi_l} = \sqrt{(z-d)(z-b)},\\ \sqrt{\varphi_m} = \sqrt{(z-d)(z-c)}; \end{gathered} \]
or

2) different common factors, so the functions take the form
\[ \begin{gathered} \sqrt{\varphi_k} = \sqrt{(z-b)(z-c)}, \quad \sqrt{\varphi_l} = \sqrt{(z-a)(z-c)},\\ \sqrt{\varphi_m} = \sqrt{(z-a)(z-b)}, \end{gathered} \]
and
\[ (n) + (k) + (l) \equiv (m) \equiv (m'),\ \text{etc.}; \]
that is, \((k'), (l'), (m')\) are identical with \((k), (l), (m)\), respectively, or not, according as we are in case 2) or case 1).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0638}{I}{56}\WHead{L}{56}{I. Lectures on the general theory}}%
\Folio{N-0638}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0638}{56}}%
In case 1) the determinant must satisfy
\[ \begin{vmatrix} \vartheta_1'(k) & \vartheta_2'(k) & \vartheta_3'(k)\\ \vartheta_1'(l) & \vartheta_2'(l) & \vartheta_3'(l)\\ \vartheta_1'(m) & \vartheta_2'(m) & \vartheta_3'(m) \end{vmatrix} = (k, l, m) = 0 \]
[since there is then a homogeneous linear relation among \(\varphi_k, \varphi_l, \varphi_m\)]. It follows that:

\textit{The determinant} \((k,l,m)\) \textit{vanishes if} \(\vartheta(k'+l'+m')(0,0,0)=0\)\textit{, where}
\[ (k') + (l') \equiv (k) + (l),\ \ (k') + (m') \equiv (k) + (m),\ \ (l') + (m') \equiv (l) + (m), \]
\textit{and} \((k'), (l'), (m')\) \textit{differ from} \((k), (l), (m)\)\textit{, respectively.}

To get all the cases in which \((k, l, m) = 0\), we must therefore form all five further decompositions of each of the three groups
\[ (k) + (l), \quad (k) + (m), \quad (l) + (m). \]
In any one of these decompositions, say
\[ (k) + (l) \equiv (k') + (l'), \]
\textit{one} characteristic (or, correspondingly, Abelian function) \((k')\) will occur in a decomposition of the group \((k)+(m)\):
\[ (k) + (m) \equiv (k') + (m'), \]
and the other characteristic \((l')\) in a decomposition of the third group \((l)+(m)\):
\[ (l) + (m) \equiv (l') + (m'), \]
so that we get three Abelian functions with characteristics \((k'), (l'), (m')\), whose sum is to be \(\equiv (n')\).

\textit{The five decompositions of any one of the three groups} \((k)+(l)\), \((k)+(m)\), \((l)+(m)\) \textit{thus give five theta functions with the property that the vanishing of any one of them at zero values of the arguments is sufficient for the determinant} \((k, l, m)\) \textit{to vanish:}
\[ \vartheta(n_1),\ \vartheta(n_2),\ \Wcdots{3},\ \vartheta(n_5), \]
\textit{where}
\[ (n_1) \equiv (k_1) + (l_1) + (m_1),\ \Wcdots{3},\ (n_5) \equiv (k_5) + (l_5) + (m_5), \]
\textit{and} \((k_\nu), (l_\nu), (m_\nu)\) \textit{is one of the five systems} \((k'), (l'), (m')\) \textit{just found.}

Nor does any of these conditions follow from the others; and if we form%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0639}{I}{57}\WHead{R}{57}{of integrals of algebraic differentials.}}%
\Folio{N-0639}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0639}{57}}%
\[
\frac{(k,l,m)}{\displaystyle\WRprod_{\nu=1}^{5}\vartheta\,(k_\nu+l_\nu+m_\nu)\,(0,0,0)}\,,
\]

\noindent we get a function of the \(a_{\mu,\mu'}\) that remains finite for all systems of values of the theta moduli and so must be a numerical quantity. To prove this, we have to show for the general case \(p=3\) that this expression is an algebraic function of the six class moduli \(\alpha,\beta,\gamma,\) \(\alpha',\beta',\gamma'\) and remains finite for all their values, so that it is independent of them and hence of the six theta moduli as well. --- Then by expanding in powers of the \(e^{a_{\mu,\mu'}}\) and comparing the first terms, we readily get the numerical value, \(=\pm 1\). --- To show that the quotient depends algebraically on the six class moduli, we must show that it is independent of the decomposition of the surface \(T\) by cross-cuts. We do this by replacing the theta arguments with linear functions of these quantities so that the system of moduli of periodicity keeps the same form; that is, by a linear period transformation of the theta functions, which can be achieved by a series of interchanges of the cross-cuts (cf. \textls{Meissel}, Crelle's J. 48).

The relation
\[
(k,l,m)=\pm\WRprod_{\nu=1}^{5}\vartheta\,(n_\nu)\,(0,0,0)
\]

\noindent contains all the relations between the \(\vartheta'(a)\) and the \(\vartheta(b)\); and it could also be proved directly by multiplying out, with the help of the theory of ternary quadratic forms, which would also determine the factor \(\pm 1\) more precisely.

\textls{Corollary}. In the general case \(p=3\) we return to the notation (p. 14):
\begin{gather*}
(p),(q),(r),\quad (d'),(e'),(f'),(g'),\\
(p)+(q)+(r)+(d')+(e')+(f')+(g')=0;\\
(n),(n)+(d')=(d),\ (n)+(e')=(e),\ (n)+(f')=(f),\ (n)+(g')=(g).
\end{gather*}

It is easy to form the homogeneous linear relations among the squares of any four Abelian functions with characteristics
\[
(n)+(p),\quad (n)+(q),\quad (n)+(r),\quad (n)+(d'),
\]

\noindent for which the sum of any three is even. For since
\[
\varphi_{n+p}=\vartheta_1{}'(n+p)\cdot x'+\vartheta_2{}'(n+p)\cdot y'+\vartheta_3{}'(n+p)\cdot z'
\]

\noindent and\,so\,on (see p. 33, where \(x',y',z'\) are defined), we need only eliminate \(x',y',z'\) from the four expressions for \(\varphi_{n+p},\varphi_{n+q},\varphi_{n+r},\varphi_{n+d'}\)%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0640}{I}{58}\WHead{L}{58}{I. Lectures on the general theory of integrals of algebraic differentials.}}%
\Folio{N-0640}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0640}{58}}%
(p. 33) and express the resulting determinant coefficients of the form \((k,l,m)\) as products of theta functions at zero values of the arguments. If we proceed in this way, putting
\[
(k)=(n)+(p),\quad (l)=(n)+(q),\quad (m)=(n)+(r),
\]

\noindent and work out the decompositions of the groups
\[
(p)+(q),\quad (p)+(r),\quad (q)+(r),
\]

\noindent we get, besides the decomposition \((n+p)+(n+q)\) of the first:
\begin{gather*}
(p)+(q)\equiv(n+p+r)+(n+q+r)\\
\equiv(n+p+d')+(n+q+d')\equiv\Wcdots{3}\equiv(n+p+g')+(n+q+g'),
\end{gather*}

\noindent so that the five systems of characteristics \((k'),(l')\Sic{139},(m')\) become, in order:
\begin{gather*}
(n+q+r),\quad (n+p+r),\quad (n+p+q),\ \text{with sum}\ n_1=(n), \tag*{1.}\\
(n+p+d'),\quad (n+q+d'),\quad (n+r+d'), \tag*{2.}\\
\text{with sum}\ (n_2)=(n+p+q+r+d')\equiv(e+f+g),\\
\text{\Wrowdots{16}{.6\linewidth}}\\
(n+p+g'),\quad (n+q+g'),\quad (n+r+g'), \tag*{5.}\\
\text{with sum}\ (n_5)=(n+p+q+r+g')\equiv(d+e+f).
\end{gather*}

\noindent Hence
\begin{gather*}
(n+p,n+q,n+r)\\
=\pm\vartheta(n)\ \vartheta(e+f+g)\ \vartheta(d+f+g)\ \vartheta(d+e+g)\ \vartheta(d+e+f),
\end{gather*}

\noindent from which we get the remaining determinants, up to sign, by interchanging \(p,q,r,\ d',e',f',g'\).

The relation we have found among \(\varphi_{n+p},\varphi_{n+q},\varphi_{n+r},\varphi_{n+d'}\) must become an identity when the \(\varphi_{n+p}\) and so on are replaced again by their expressions in \(x',y',z'\). But the only relations needed for this are those between the \textit{ratios} of determinants of the form \((k,l,m)\) and the quotients of theta products at zero values of the arguments, and these are already easy to prove using the \textit{addition theorem}, by the procedure given by \textls{Jacobi} for \(p=1\) and by \textls{Rosenhain} for 2. We need only establish the addition theorem itself by a simple calculation with the theta series. From that alone we then get the complete expressions, given earlier (pp. 34, 35), for the class moduli in terms of theta products.

From this point of view we should mention the following works: \textls{Rosenhain's} prize essay in Mém. Sav. Étrangers XI, 1851, on ultraelliptic functions and covering the extended elliptic functions as well; \textls{Göpel}, Crelle's Journal 35.\WMark{(\textsuperscript{31})}

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0641}{I}{59}\WHead{N}{}{}}%
\Folio{N-0641}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0641}{59}}%
\begin{center}\large \RDest{hist-18511}Notes.\end{center}

(1) (On page 1.) The lectures opened with the reduction of a quadratic form to a sum of squares and with the familiar simple proof of the law of inertia of quadratic forms. On this latter proof Riemann made a remark not without importance for the history of this law (Minnigerode's notebook, Oct. 30, 1861): “The proof comes from \textls{Gauss}, from the lectures on the method of least squares” [probably heard by Riemann in the winter semester of 1846/47]; “in the lectures \textls{Gauss} put it first, but he never included it in the paper, because his rule is always to take down the scaffolding and leave only the building standing.” Cf. also Gauss, Disquisitiones arithmeticae, No. 271.

(2) (On page 1.) Taken from the notebooks of Roch and Minnigerode; also found in Hattendorff's notebook. For \(n=2\), Mr. Prym had already communicated the principle in his “Untersuchungen über die Riemannsche Thetaformel und die Riemannsche Charakteristikentheorie” (Leipzig, Teubner 1882), paper I, Art. 2---as coming from Riemann (see Prym's preface) and as having been described by Riemann in one of his lectures as fundamental to the theory of theta functions.

(3) (On page 4.) The accounts of the lectures from Nov. 13, 1861, to Jan. 24, 1862, are taken from the notebooks of Prym and Minnigerode.

(4) (On page 5.) Cf. G. Roch's note of 1864, “Über die Doppeltangenten an Kurven vierter Ordnung”, Crelle's Journal, vol. 66 (1866), pp. 97--120. The first section of this note, “Riemannsche Sätze; gerade und ungerade \(\vartheta\); Begriff der Abelschen Funktionen”, was taken essentially from Riemann's lectures of 1861/62; Roch's incomplete proof on p. 99 should here be replaced by Art. 26 of Th. A. F.

(5) (On page 5.) Roch's account (see the note cited under (4), pp. 101--103) has been rearranged somewhat here, following the notebooks of Roch, Prym, and Minnigerode. Cf. Prym's “Neue Theorie der ultraelliptischen Funktionen” of 1863 (Denkschriften der Wiener Akad., vol. XXIV, 1864; second edition, with subsequent remarks and new tables, Berlin, Mayer u. Müller 1885; also dissertation, Berlin 1863), \S~15; and also his “Zur Theorie der Funktionen in einer zweiblättrigen Fläche” (Denkschr. der Schweizerischen Naturf. Ges., vol. XXII, Zürich 1866; offprints from Mayer u. Müller, Berlin), Arts. 11, 12, pp. 27--30.

(6) (On page 6.) The notation for the theta function and the quantities \(\varepsilon,\varepsilon'\) has been chosen in full agreement with Riemann's Works, 2nd ed., XXXI, p. 488 (1st ed., XXX, p. 457), and with Roch's paper cited under (4), whereas in Riemann's lectures the quantities \(\varepsilon,\varepsilon'\) were%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0642}{I}{60}\WHead{L}{60}{Notes.}}%
\Folio{N-0642}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0642}{60}}%
interchanged; it agrees with Prym's notation (note 5) except for the signs.

(7) (On page 8.) Compare this account, drawn from Minnigerode's notebook, with the partly different one in Riemann's Works, “On the theory of Abelian functions for the case \(p=3\)”, 2nd ed., XXXI, pp. 487--489 (1st ed., XXX, pp. 456--458), and in Roch's essay (see note (4)), \S~1; see also Prym's first paper (see note (5)), \S\S~16, 17.

(8) (On page 11.) This introduction to the treatment of Abelian functions in the hyperelliptic case, which was developed only from March 7, 1862, onward, is reproduced here from Minnigerode's notebook.

(9) (On page 13.) Pages 13--23 are based on the three notebooks.

(10) (On page 14.) The “remark” is missing from both editions of Riemann's Works. But the argument it contains deserves close attention. For it shows even more clearly than the twofold correspondence of Abelian functions with theta functions already given on p. 10 of these “Nachträge” that Riemann sharply distinguished the \(2^6-1\) group characteristics from the \(2^6\) characteristics of theta functions, by classifying \textit{only} the latter as odd and even. Riemann gives the following more precise characterization of the 7 group characteristics with sum 0, \(d',\ e',\ f',\ g',\ p,\ q,\ r\)---at least for three of them, \(p,\ q,\ r\) (see XXXI, pp. 498 and 500; 1st ed., XXX, pp. 467, 468): the 6 decompositions of each of them into pairs of odd characteristics have the property that each decomposition of one group has a factor in common with one decomposition of each of the other groups; that is, in Frobenius's terminology these group characteristics are pairwise “azygetic.” But that Riemann did not mean to single out three of the seven group characteristics here, and instead took all seven to be of the same kind, may already be inferred from the general rule in the text by which combining \((n)\) with them gives the odd and even theta characteristics. Mr. H. Stahl, in his note “Beweis eines Satzes von Riemann über \(\vartheta\)-Charakteristiken”, Crelle's J., vol. 88, has already stated that Riemann gave the azygetic property of the system of group characteristics for arbitrary \(p\). This is at least partly true. Cf. also note (24).

According to file no. 19 (bundle \(19_5\)\,d), sheet 24 of the Göttingen manuscripts), the distinction is to be dated to July 1861.

(11) (On page 15.) Also from the three notebooks. On this, cf. H. Weber, “Über gewisse in der Theorie der Abelschen Funktionen auftretende Ausnahmefälle”, Math. Ann. XIII; L. Kraus, “Note über außergewöhnliche Spezialgruppen auf algebraischen Kurven”, ibid. XVI; M. Noether, “Über die invariante Darstellung algebraischer Funktionen”, ibid. XVII.

(12) (On page 16.) On a sheet of the Göttingen manuscripts (“Varia”, file 25, sheet 34, Pisa 1865), Riemann remarks that, using the \(\frac{1}{2}(p-2)(p-3)\) quadratic relations, quadratic expressions in the \(\varphi\) can in general be reduced to the form
\[
f(\varphi_1,\overset{2}{\varphi_2},\varphi_3)+\varphi_1f_1(\varphi_4,\overset{1}{\Wcdots{3}},\varphi_p)+\varphi_2f_2(\varphi_4,\overset{1}{\Wcdots{3}},\varphi_p)+\varphi_3f_3(\varphi_4,\overset{1}{\Wcdots{3}},\varphi_p).
\]

\noindent 

(13) (On page 16.) Cf., for example, the works cited in Note (11).

(14) (On page 19.) The argument in the text calls for a modification of what Mr. Weber says on%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0643}{I}{61}\WHead{R}{61}{Notes.}}%
\Folio{N-0643}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0643}{61}}%
p. 47 of the note cited in note (11). Thus in the hyperelliptic case \(p=4\) his equations (19) and (20) are likewise incompatible with each other.

(15) (On page 20.) See the algebraic proof, admittedly given only for \(p=3\), in the Works, 2nd ed. XXXI (1st ed. XXX). A count valid in general of the ways to decompose a group characteristic into a sum of two theta characteristics is given by an argument from \(p\) to \(p+1\) on a sheet of Riemann's manuscripts in Göttingen, file No. 19 (see the notebook “Abelsche Funktionen” in that file, sheet 11):

“The number of even characteristics is \(\alpha_p = 2^{p-1}(2^p+1)\), and of odd ones, \(\beta_p = 2^{p-1}(2^p-1)\). Suppose further that for \(p\) the number of decompositions of any one of the \(2^{2p}-1\) group characteristics \(\begin{pmatrix}\varepsilon_1, \Wcdots{3}, \varepsilon_p\\ \varepsilon_1', \Wcdots{3}, \varepsilon_p'\end{pmatrix}\) into pairs is:
\[
\begin{array}{@{}l@{\ }l@{\ }l@{\ \ }l@{\quad}c@{\ }l@{}}
\text{of} & \text{each} & 2 & \text{even} & \text{characteristics:} & \gamma_p = 2^{p-2}(2^{p-1}+1) = \alpha_{p-1},\\[.5ex]
\text{”} & \text{”} & 2 & \text{odd} & \text{”} & \zeta_p = 2^{p-2}(2^{p-1}-1) = \beta_{p-1}.
\end{array}
\]
Since the number of all decompositions of \(\begin{pmatrix}\varepsilon\\ \varepsilon'\end{pmatrix}\) into pairs \(=2^{2p-1}\), it follows that the number of decompositions into pairs of 1 even and 1 odd characteristic is:
\[
\delta_p = 2^{2p-1} - \gamma_p - \zeta_p = 2^{2p-2} = \alpha_{p-1} + \beta_{p-1}.
\]

Now when we add another column to \(\begin{pmatrix}\varepsilon\\ \varepsilon'\end{pmatrix}\), we have recurrence formulas for the decomposition into pairs, namely:
\[
\begin{array}{@{}l@{}}
\text{of }\begin{pmatrix}\varepsilon & 0\\ \varepsilon' & 0\end{pmatrix}{:}\qquad \gamma_{p+1} = 3\gamma_p + \zeta_p,\quad \zeta_{p+1} = 3\zeta_p + \gamma_p,\quad \delta_{p+1} = 4\delta_p;\\[1.5ex]
\text{of }\begin{pmatrix}\varepsilon & 0\\ \varepsilon' & 1\end{pmatrix}\quad\text{or}\quad\begin{pmatrix}\varepsilon & 1\\ \varepsilon' & 0\end{pmatrix}\quad\text{or}\quad\begin{pmatrix}\varepsilon & 1\\ \varepsilon' & 1\end{pmatrix}{:}\\[1.5ex]
\multicolumn{1}{c}{\gamma_{p+1} = 2\gamma_p + \delta_p,\quad \zeta_{p+1} = 2\zeta_p + \delta_p,\quad \delta_{p+1} = 2\gamma_p + 2\zeta_p + 2\delta_p;}\\[1.5ex]
\text{of }\begin{pmatrix}0 \Wcdots{3} 0 & 0\\ 0 \Wcdots{3} 0 & 1\end{pmatrix}\quad\text{or}\quad\begin{pmatrix}0 \Wcdots{3} 0 & 1\\ 0 \Wcdots{3} 0 & 0\end{pmatrix}\quad\text{or}\quad\begin{pmatrix}0 \Wcdots{3} 0 & 1\\ 0 \Wcdots{3} 0 & 1\end{pmatrix}{:}\\[1.5ex]
\multicolumn{1}{c}{\gamma_{p+1} = \alpha_p,\quad \zeta_{p+1} = \beta_p,\quad \delta_{p+1} = 2^{2p} = \alpha_p + \beta_p.}
\end{array}
\]

If we now substitute the values of \(\gamma_p\), \(\zeta_p\), \(\delta_p\), which can be checked directly for \(p=1\) or 2, we get the same formulas, now for \(p+1\).”

For a direct proof, cf. Paper III of Prym's work cited in Note (2).

(16) (On page 21.) In the introduction to his habilitation thesis “De theoremate quodam circa functiones Abelianas” (Halle, Oct. 1863), which deals with Riemann's theorem (A) here, G. Roch mentions that Riemann gave a proof by counting which is not valid in general because it depends on the expression \(F(s,z)=0\). In fact, however, this proof is easily carried further: we need only note that the \(2p-2\) points at which \(\sqrt{\xi\eta}\) vanishes cannot be linked by any function \(\varphi\) if \(\sqrt{\xi\eta}\) is not to be rational. This reduces the proof to that of theorem (B) (see the same page).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0644}{I}{62}\WHead{L}{62}{Notes.}}%
\Folio{N-0644}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0644}{62}}%
(17) (On page 22.) Riemann had said by mistake, “determined up to an additive constant”; but the real parts of the moduli of periodicity determine \(v'\) up to a purely imaginary constant. Cf. the works cited in note (18).

(18) (On page 22.) In the work cited in note (16), Roch attempted to carry out this second proof of theorem (A) by Dirichlet's principle. As Mr. Prym (“Zur Integration der gleichzeitigen Differentialgleichungen etc.”, Crelle's J. 70, 1869, and “Beweis zweier Sätze der Funktionentheorie”, ibid. 71, 1869) remarks, Roch overlooked that the functions \(v'\) must also have moduli of periodicity at the boundary lines \(c\) of \(T'\), and that as a result the real parts of the moduli of periodicity of \(v'\) at the cross-cuts \(a\), \(b\) are not entirely arbitrary; rather, there must be a homogeneous linear relation among them. The investigation in §§ II and III of Roch's work must therefore be replaced by Prym's, in particular by Art. 4 of his essay in Crelle's J. 71, to prove that the real parts of \(2p-1\) of the \(2p\) moduli of periodicity in relations \(\alpha\)), \(\beta\)) completely determine the real part of \(v'\). The further conclusion that each of the functions \(v'\) can be expressed linearly and homogeneously in terms of \(p-1\) of them and an imaginary constant is then correct in Roch, § IV (except that, since his determinant \(D\) always vanishes, the first of the two cases in that § IV drops out); but it is Prym's remark that makes this theorem clear. See also the report below on the fragments on the theory of general theta functions.

(19) (On page 23.) At the end of the work cited in Note (16), Roch remarks that in his lectures Riemann had also dealt, for \(p>3\), with the \(p-2\) relations and the moduli that enter into them. But in fact, according to the notebooks, which are reliable on this point, Riemann lectured only on what is given in large type on pp. 15--23 of the text. In particular, he did not discuss the two independent equations that exist for \(p=4\) between the products of Abelian functions taken two at a time.

There are, however, a number of scattered calculations on the case \(p=4\) among the Göttingen papers, in file No. 19 (sheets 9--14, 19--28, 33, 35, 44 of the one of its five bundles that bears the separate heading “Abelsche Funktionen”) and No. 25 (“Varia,” sheets 2, 10, 19, 22--25, 28), though none of them goes beyond the first steps. Some of these calculations start from three relations of the form
\[
\begin{array}{@{}r@{\,}l@{\;}r@{\,}l@{\;}r@{\,}l@{\;}r@{\,}l@{}}
 & \sqrt{x_1x_2}+{} & & \sqrt{x_3x_4}+{} & & \sqrt{x_5x_6}+{} & & \sqrt{x_7x_8} = 0\\
\alpha_1 & \sqrt{x_1x_3}+{} & \alpha_1' & \sqrt{x_2x_4}+{} & \beta_1 & \sqrt{x_5x_7}+{} & \beta_1' & \sqrt{x_6x_8} = 0\\
\alpha_2 & \sqrt{x_1x_4}+{} & \alpha_2' & \sqrt{x_2x_3}+{} & \beta_2 & \sqrt{x_5x_8}+{} & \beta_2' & \sqrt{x_6x_7} = 0,
\end{array}
\]
derive from them, by squaring and linear elimination of \(\sqrt{x_1x_2x_3x_4}\) and \(\sqrt{x_5x_6x_7x_8}\), the quadratic equation among the \(\varphi\), and simplify it by choosing the constants \(\alpha\), \(\beta\) in various ways, such as
\[
\begin{array}{@{}l@{}}
\alpha_1 = \alpha_1' = \mu + \dfrac{1}{\mu},\quad \beta_1 = \beta_1' = \lambda + \dfrac{1}{\lambda}\\[2ex]
\alpha_2 = \alpha_2' = \mu - \dfrac{1}{\mu},\quad \beta_2 = \beta_2' = \lambda - \dfrac{1}{\lambda},
\end{array}
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0645}{I}{63}\WHead{R}{63}{Notes.}}%
\Folio{N-0645}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0645}{63}}%
\noindent or
\[
\begin{array}{@{}l@{}}
\alpha_1 = \mu\alpha,\ \alpha_1' = \dfrac{\mu}{\alpha},\quad \beta_1 = \beta,\ \beta_1' = \dfrac{1}{\beta}\\[2ex]
\alpha_2 = \nu\gamma,\ \alpha_2' = \dfrac{\nu}{\gamma},\quad \beta_2 = \delta,\ \beta_2' = \dfrac{1}{\delta},
\end{array}
\]
or again
\[
\alpha_1\alpha_1' = \beta_1\beta_1',
\]
in which last case the quadratic relation follows directly from the first two equations alone.

Another set of calculations starts from the form of equation for \(p=4\)
\[
F(\overset{3}{s}, \overset{3}{z}) = 0,
\]
assumes various normal forms for the four functions \(\varphi\), and seeks to determine four linear functions of them, \(\varphi_1, \Wcdots{2}, \varphi_4\), so that a relation
\[
f^2(\overset{2}{s}, \overset{2}{z}) - \varphi_1\varphi_2\varphi_3\varphi_4 \equiv F(\overset{3}{s}, \overset{3}{z})\,\psi(\overset{1}{s}, \overset{1}{z})
\]
holds, and then to pass from there to those relations among radical functions. We also find the following as a basic equation:
\[
\begin{array}{@{}l@{}}
(s-z)s^2z^2 + sz[\alpha(s^2-z^2) + \beta z(s-z) + cz^2] + [\gamma(s^3-z^3) + \delta z(s^2-z^2)\\
\hspace{4em}{}+ \varepsilon z^2(s-z) - 2cz^3] + [\zeta(s^2-z^2) + \eta z(s-z) + cz^2] + \vartheta(s-z) = 0,
\end{array}
\]
with 9 moduli given explicitly.

There are also some calculations aimed at deriving directly, for \(p=4\), the integrals that are everywhere finite from the representation by two homogeneous equations of degrees 2 and 3 in four variables; and, for \(p=4\), decompositions of group characteristics into sums of two characteristics each.

(20) (On page 23.) Pages 23--45 are based on the notebooks of Prym and Minnigerode.

(21) (On page 27.) We find \(p+1\) limits introduced \textit{symmetrically} into the arguments of the two theta functions in F. Prym's works (cited above), and then in H. Stahl's “Über die Behandlung des Jacobischen Umkehrproblems der Abelschen Integrale” (Crelle's J., vol. 89, and dissertation, Berlin 1882). We find \(2p-2\) limits introduced symmetrically for \(p=3\) in H. Weber's “Theorie der Abelschen Funktionen vom Geschlecht 3” (Berlin 1876), and for arbitrary \(p\) in M. Noether's “Zum Umkehrproblem in der Theorie der Abelschen Funktionen” (Math. Ann., vol. 28), in both cases for arbitrary characteristics (\(a\)), (\(b\)), whereas Riemann in his lectures gave the formula only for odd characteristics. The generalization to arbitrary multiples of \(2p-2\) is in F. Klein's “Zur Theorie der Abelschen Funktionen” (Math. Ann., vol. 36). All of these works also use Jacobi's method for determining the constants.

(22) (On page 30.) In his lectures Riemann presented the calculation only up to and including formula (10), and then broke it off with the remark: “We cannot go any further with the calculation [for \(p=3\)], because otherwise we won't have any time left for the hyperelliptic functions. We could get the relations among all the \(\vartheta(0, 0, 0)\) this way, if only we first calculated the whole system of quotients of the \(\vartheta(0, 0, 0)\) in terms of the six algebraic moduli. They also follow, incidentally, by the reverse route we will take later.”%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0646}{I}{64}\WHead{L}{64}{Notes.}}%
\Folio{N-0646}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0646}{64}}%
We completed the calculation following Riemann's indications in the Göttingen papers (in file No. 19, mentioned above, sheets 14, 15, and in “Varia” No. 25, sheet 19); it agrees in essentials with Weber's corresponding calculation in § 24 of his book. In file 25, sheet 19, Riemann starts from equation (11) in Works, No. XXXI (XXX in the first ed.), rather than from (8) of the text. He thus replaces \(x\), \(y\), \(z\), \(t\), \(p\), \(q\) with \(x\), \(\xi\), \(y\), \(\eta\), \(z\), \(\zeta\), in that order, uses the relations among these in the special form (17) of XXXI (XXX), and so expresses \(A\) and the quotient \(\dfrac{\vartheta(a+c+d)(0, 0, 0)}{\vartheta(b+c+d)(0, 0, 0)}\) in terms of the determinants \((\alpha, \beta, \gamma)\) etc., formed from the moduli used there.

(23) (On page 31.) The expressions for a \(\varphi\) determined by \(p-1\) points are given in Art. 4 of Riemann's essay “On the vanishing of the theta functions” (Works XI).

(24) (On page 34.) Here Riemann finds two 7-systems of odd characteristics:
\[
\begin{gathered}
(n+p),\ (n+q),\ (n+r),\ (d),\ (e),\ (f),\ (g),\ \text{with sum}\ (n),\\
(n+p+q),\ (n+p+r),\ (n+q+r),\ (d),\ (e),\ (f),\ (g),\\
\text{with sum}\ (n+p+q+r),
\end{gathered}
\]
such that the sum of any three characteristics in one system is even, hence what are called “complete” 7-systems (cf. Weber's work cited in Note (21)).

(25) (On page 34.) Riemann later indicated an indirect proof using the theory of hyperelliptic functions. See pp. 53--58. For the resulting formula for \(\alpha\), cf. Note (31).

(26) (On page 44.) See Riemann's 1865 paper cited in Note (23). Cf. also Art. 12 of Prym's 1866 paper cited in Note (5), and Weber's note in Math. Ann. XIII (1877), cited in Note (11).

(27) (On page 45.) This is where Prym's notebook breaks off. The rest is taken from Minnigerode's notebook.

(28) (On page 51.) Cf. the full treatment in Arts. 3--6 of Prym's Zurich paper cited in Note (5); the only difference is that for the point \(a_0\) he takes the point \(z=\infty\).

(29) (On page 53.) Cf. Prym, Art. 13 of the work just cited, and the completion of that article and of Arts. 3--6 in Paper IV of the work cited in Note (2).

(30) (On page 54.) Indeed, since here
\[
\vartheta(n)(u_1-{u_1}', \Wcdots{3})
\]
vanishes identically for every \((s, z)\) and every \((s_1, z_1)\), we have
\[
\begin{aligned}
&{\vartheta_1}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_1(s, z)+{\vartheta_2}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_2(s, z)\\
&\hspace{11em}+{\vartheta_3}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_3(s, z)=0,\\
&{\vartheta_1}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_1(s_1, z_1)+{\vartheta_2}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_2(s_1, z_1)\\
&\hspace{12em}+{\vartheta_3}'(n)(u_1-{u_1}', \Wcdots{3})\,\varphi_3(s_1, z_1)=0,
\end{aligned}
\]
from which we can calculate the theta quotient as a quotient of \(\varphi\) functions, with numerator and denominator vanishing at two fixed points \((s_1, z_1)\), \(({s_1}', z_1)\).

(31) (On page 58.) In the hyperelliptic case, the analogue for \(p\) of the functional determinant \((k, l, m)\) can always be expressed as a product of \(p+2\) even theta functions%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0647}{I}{65}\WHead{R}{65}{Notes.}\WSig{\textsc{Riemann}'s Collected Mathematical Works. Supplement.}{5}}%
\Folio{N-0647}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0647}{65}}%
evaluated at zero; in the general case this is possible only for \(p=3\). Besides Jacobi (\(p=1\)) and Rosenhain (\(p=2\)), the latter only giving an indication of the derivation, we should cite Thomae for the hyperelliptic theta series (Crelle's J. 71, p. 218, formula (14)); he gets the formula not by direct decomposition but by relating it to the algebraic expressions. For the hyperelliptic case, and for the general case \(p=3\), \textls{Frobenius} derived the relation directly from the partial differential equation for the theta function (Crelle's J. 98). The sign \(\pm\) in the expression for \((k, l, m)\) depends on the ordering of the determinant.

In their works, Weber (see Note (21)) and Schottky (“Abriß einer Theorie der Abelschen Funktionen von 3 Variabeln”, 1880) derive the ratios of determinants from the addition theorem for \(p=3\) and calculate the class moduli. Thus for a complete 7-system of odd characteristics (see Note (24))
\[
(a),\ (b),\ (c),\ (d),\ (e),\ (f),\ (g):
\]
we have
\[
\begin{aligned}
&(b, c, d):-(a, c, d)\\
&\qquad\qquad=(-1)^{\mathop{\textstyle\sum}\varepsilon^{efg}_{\mu}\varepsilon'^{a}_{\mu}}\vartheta_{aef}\vartheta_{aeg}\vartheta_{afg}:(-1)^{\mathop{\textstyle\sum}\varepsilon^{efg}_{\mu}\varepsilon'^{b}_{\mu}}\vartheta_{bef}\vartheta_{beg}\vartheta_{bfg},
\end{aligned}
\]
where for short we have written
\[
\begin{array}{lll}
abc\Wcdots{3} & \quad\text{for}\quad & (a)+(b)+(c)+\Wcdots{3}\\
\vartheta_{abc\Wcdots{3}} & \quad\text{for}\quad & \vartheta(a+b+c+\Wcdots{3})(0, 0, 0).
\end{array}
\]

If we apply this to Riemann's two systems (Note (24)), in which \((a)\), \((b)\), \((c)\) are \((n+p)\), \((n+q)\), \((n+r)\) in the one and \((n+q+r)\), \((n+r+p)\), \((n+p+q)\) in the other, we get for the quantity \(\varkappa\) on p. 34 and the class modulus \(\alpha\) on pp. 34--35:
\[
\begin{aligned}
\varkappa&=\delta\frac{\vartheta_{dfg}}{\vartheta_{efg}},\quad\text{where}\quad\delta=e^{\frac{1}{2}\pi i\mathop{\textstyle\sum}\varepsilon^{pqr}_{\mu}\varepsilon'^{de}_{\mu}},\\
\alpha&=\frac{1}{\delta}\cdot(-1)^{\mathop{\textstyle\sum}\varepsilon^{de}_{\mu}\varepsilon'^{nqr}_{\mu}}\cdot\frac{\vartheta_{npdf}\vartheta_{npdg}}{\vartheta_{npef}\vartheta_{npeg}}.
\end{aligned}
\]
(Cf. Weber's work, p. 107 (10), (11).)

We can also see that the quotient
\[
(n+p, n+q, n+r):\vartheta_{n}\vartheta_{efg}\vartheta_{dfg}\vartheta_{deg}\vartheta_{def}
\]
is independent of the decomposition of the surface \(T\) by cross-cuts, by replacing the first of Riemann's complete 7-systems with the full set of complete 7-systems and using the formula in this note for the ratios of determinants.

Scattered throughout the sheets Riemann left in files 19 (notebook \(19_5\)) and 25 (“Varia”) are a great many calculations and formulas on this subject, some concerning hyperelliptic theta functions at zero for general \(p\), others the general case \(p=3\). These seem to have been derived partly from the algebraic expressions for the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0648}{I}{66}\WHead{L}{66}{Notes.}}%
\Folio{N-0648}{Supplements\enspace / \enspace I}{rie-more}{\PrintNumber{N-0648}{66}}%
theta quotients and partly from “Riemann's theta formula” in its general form (cf. Note (2)), which is found in No. 19, bundle \(19_5\), d), sheet \(3'\), and in No. 25, sheet 17. For example, No. \(19_5\), b), sheet 32 (after calculations that belong to the developments for \(p=3\) given here from p. 56 to the end), gives the formulas of the addition theorem relating products of the even \(\vartheta(a)(0, 0, 0)\) to the derivatives of the odd \(\vartheta\), with the derivatives entering linearly (cf. Weber's work, p. 42). Solving these formulas gives the ratio of the determinants of the derivatives; the corresponding formulas for the hyperelliptic case with \(p\geqq 3\) are in No. \(19_5\), b), sheet 50, and No. 25, sheets 8, 15 (from Pisa, August 31, 1864), 21. For the \(p\)-rowed determinants themselves, formed from the derivatives \(\vartheta_i'(\alpha)\), No. 25, sheet 6, gives representations as \textit{sums of products} of \(p+2\) even \(\vartheta(0)\) each, for \(p=3, 4, \Wcdots{3}, 7\): a single product for \(p=3\), a sum of 2 products for \(p=4\). The specialization to a single product in the hyperelliptic case is on sheet 14, with preliminary steps on sheet 30 (also sheet 50, ibid.). Finally, for the general case \(p=3\), there are also three-term addition formulas relating products of 4 even \(\vartheta(0)\) each (cf. Weber's work, p. 44) in file No. 19, bundle \(19_5\), b), sheet 34, from Riemann's time in Italy in 1862--63; and there are 6-term relations among the even \(\vartheta^4(0)\) (cf. Weber's work, p. 40) in file No. 25, sheet 16, and on sheet 17 also 10-term relations among \(\vartheta^4(0)\) for \(p=4\) (cf. Noether, Math. Ann. 16). The theory of characteristics used in these calculations is, in the earlier work, for \(p=3\), Hesse's representation by 8 indices with sum 0, with one even characteristic singled out; later it is the theory Riemann himself developed from the hyperelliptic functions (cf. the lectures).\hfill N.

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-N-0649,level=1]{II. Integrals at a branch point}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0649}{II}{67}\WHead{N}{}{}\WSig{}{5*}}%
\Folio{N-0649}{Supplements\enspace / \enspace II}{rie-more}{\PrintNumber{N-0649}{67}}%
\begin{center}
\RDest{hist-18760}{\Large II.\par}

{\large The integrals of a linear differential equation of the second order at a branch point.\par}

{\small\textbf{(From lectures in the winter semester 1856/57.)}\par}
\end{center}

Suppose \(a\) is a branch point of the solution of a second-order linear differential equation, and that as \(x\) goes around \(a\) in the positive sense, \(z_1\) goes over into \(z_3\) and \(z_2\) into \(z_4\), which we write briefly as \(z_1\rightarrow z_3\) and \(z_2\rightarrow z_4\). Then
\[
\begin{aligned}
z_3&=tz_1+uz_2\\
z_4&=rz_1+sz_2.
\end{aligned}
\tag*{(1)}
\]

If \(\varepsilon\) is any constant, then
\[
z_1+\varepsilon z_2\rightarrow z_3+\varepsilon z_4.
\]
Now
\[
z_3+\varepsilon z_4=(t+\varepsilon r)\,z_1+(u+\varepsilon s)\,z_2.
\tag*{(2)}
\]
If we take \(\varepsilon\) so that
\[
\varepsilon\,(t+\varepsilon r)=u+\varepsilon s,
\tag*{(3)}
\]
then
\[
z_3+\varepsilon z_4=(t+\varepsilon r)\,(z_1+\varepsilon z_2).
\tag*{(4)}
\]
Thus there is a particular \(\varepsilon\) for which \(z_1+\varepsilon z_2\) goes over into \((z_1+\varepsilon z_2)\cdot\mathrm{const.}\)

Another such function is \((x-a)^{\alpha}\), which acquires the factor \(e^{2\pi i\alpha}\) after a positive circuit. If we choose \(\alpha\) so that \(t+\varepsilon r=e^{2\pi i\alpha}\), the function \((z_1+\varepsilon z_2)\,(x-a)^{-\alpha}\) returns to the same value when \(x\) makes a positive circuit around \(a\). Hence
\[
(z_1+\varepsilon z_2)=(x-a)^{\alpha}\sum_{n=-\infty}^{n=+\infty}a_n\,(x-a)^{n}.
\tag*{(5)}
\]
If \(\varepsilon'\) is the other root of equation (3), then likewise%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0650}{II}{68}\WHead{L}{68}{II. Integrals of a linear differential equation of the 2nd order at a branch point.}}%
\Folio{N-0650}{Supplements\enspace / \enspace II}{rie-more}{\PrintNumber{N-0650}{68}}%
\[
z_1+\varepsilon'z_2=(x-a)^{\alpha'}\sum_{n=-\infty}^{n=+\infty}a'_n\,(x-a)^{n},
\tag*{(6)}
\]
\noindent where \(e^{2\pi i\alpha'}=t+\varepsilon'r\).

If \(\varepsilon\) and \(\varepsilon'\) are not equal, the two solutions \(z_1+\varepsilon z_2=z^{(\alpha)}\) and \(z_1+\varepsilon'z_2=z^{(\alpha')}\) are distinct, so every other solution can be expressed linearly in terms of \(z^{(\alpha)}\), \(z^{(\alpha')}\).

But if the roots of equation (3) are equal, then
\[
-u=r\varepsilon^{2},\ -2r\varepsilon=t-s=\frac{2u}{\varepsilon},
\]
so
\[
z_3=tz_1+uz_2=(t+\varepsilon r)\,z_1+\frac{u}{\varepsilon}\,(z_1+\varepsilon z_2)
\]
and
\[
z_3\,(x-a)^{-\alpha}e^{-2\pi i\alpha}=z_1\,(x-a)^{-\alpha}+(z_1+\varepsilon z_2)\,k\,(x-a)^{-\alpha},
\]
if we put \(e^{2\pi i\alpha}=t+\varepsilon r\) and \(k=\dfrac{u}{\varepsilon\,(t+\varepsilon r)}\).

Now since
\[
z_1\,(x-a)^{-\alpha}\rightarrow z_3\,(x-a)^{-\alpha}e^{-2\alpha\pi i},
\]
we must have
\[
z_1\,(x-a)^{-\alpha}\rightarrow z_1\,(x-a)^{-\alpha}+(z_1+\varepsilon z_2)\,k\,(x-a)^{-\alpha}.
\]

Since, further,
\[
\begin{aligned}
\frac{k}{2\pi i}\,(x-a)^{-\alpha}(z_1+\varepsilon z_2)\,l\,(x-a)\rightarrow\frac{k}{2\pi i}\,(x-a)^{-\alpha}(z_1+\varepsilon z_2)\,l\,(x-a)\\
+k\,(x-a)^{-\alpha}(z_1+\varepsilon z_2),
\end{aligned}
\]
the function
\[
z_1\,(x-a)^{-\alpha}-\frac{k}{2\pi i}\,(x-a)^{-\alpha}(z_1+\varepsilon z_2)\,l\,(x-a)
\]
must remain unchanged when \(x\) makes a circuit around \(a\), so that it can be written in the form \(\displaystyle\sum_{-\infty}^{+\infty}b_n\,(x-a)^{n}\). Hence
\[
z_1=(x-a)^{\alpha}\,l\,(x-a)\sum_{-\infty}^{+\infty}a_n\,(x-a)^{n}+(x-a)^{\alpha}\sum_{-\infty}^{+\infty}b_n\,(x-a)^{n},
\]
if
\[
z_1+\varepsilon z_2=(x-a)^{\alpha}\sum_{-\infty}^{+\infty}a_n\,(x-a)^{n}.
\]

\RDest{hist-18861}{\small \textls{Note}: The preceding discussion is taken verbatim from notes made by E. \textls{Schering} in Riemann's lectures on differential equations in the winter semester of 1856/57, specifically from pp. 222 and 223 of the notebook. Like the formulas given in III, A, it shows that in his publications Riemann did indeed exclude the occurrence of logarithmic integrals only for external reasons. Cf. Works, p. 69, at the top (64 in the 1st ed.), and pp. 381 (359) ff.\hfill W.\par}

\WRule[.16\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-N-0651,level=1]{III. Lectures on the hypergeometric series}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0651}{III}{69}\WHead{N}{}{}}%
\Folio{N-0651}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0651}{69}}%
\begin{center}
\RDest{hist-18871}{\LARGE III.}

\bigskip
{\Large Lectures on the hypergeometric series.}

\medskip
{\small\textbf{(Winter semester 1858/59.)}}
\end{center}

\begin{center}
\RDest{hist-18881}\textbf{A. On the definition of the \textit{P}-function by definite integrals.}
\end{center}

We have found that integrals of the form
\[
\int s^a\,(1-s)^b\,(1-xs)^c ds,
\]
taken between the limits 0, 1, \(\infty\), \(x^{-1}\), can be represented in a great many ways by hypergeometric series, and so also satisfy a linear differential equation.

We now want to investigate, conversely, how such an integral behaves as a function of \(x\), and we shall show directly that it is a \(P\)-function.

To see this, consider the integral
\[
\int\limits_0^1 s^a\,(1-s)^b\,(1-xs)^c ds.
\]
The function under the integral sign is discontinuous only when \(s\) takes one of the values 0, \(\infty\), 1, \(x^{-1}\); otherwise it varies continuously.

The integral is taken along the real axis from 0 to 1, but we can also take it along any other path, provided that the path and the segment of real numbers from zero to 1 enclose none of the points of discontinuity.

\begin{center}
\setlength{\unitlength}{0.3mm}
\begin{picture}(155,75)(0,-15)
\qbezier(4,13)(45,15)(75,6)
\qbezier(75,6)(95,0)(120,6)
\qbezier(120,6)(148,13)(148,37)
\qbezier(148,37)(148,58)(127,58)
\qbezier(127,58)(110,58)(100,45)
\qbezier(100,45)(88,29)(79,18)
\put(79,18){\circle*{1.5}}
\put(131,39){\circle*{1.2}}
\put(0,2){\textit{0}}
\put(70,16){\textit{1}}
\put(134,36){$x^{-1}$}
\put(67,-12){\makebox(0,0){\scriptsize\textbf{Fig. 1.}}}
\end{picture}
\end{center}

So if we let \(x^{-1}\) make a positive circuit around the point 1, the integral always varies continuously as long as \(x^{-1}\) does not cross the path of integration. If, then, we keep moving the path of integration out of the way as needed while \(x^{-1}\) makes its circuit around 1, by the end of the circuit the integral in turn will have passed over into another one, with a path that starts at zero, goes around \(x^{-1}\), and only then returns to 1.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0652}{III}{70}\WHead{L}{70}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0652}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0652}{70}}%
The factor \((1-xs)^c\) will have a different value while we integrate from 1 to \(x^{-1}\) than while we integrate from \(x^{-1}\) to 1, because on going around \(x^{-1}\) the argument changes by \(2\pi c\). So if we combine the two integrals, we get
\[
\int\limits_0^1+(1-e^{2\pi ic})\int\limits_1^{x^{-1}}.
\]

So we see that on a circuit of \(x^{-1}\) around the point 1, the integral from zero to 1 passes over into a linear combination of two of the 6 integrals that are possible between the points 0, 1, \(\infty\), \(x^{-1}\). We would find the same result for each of the 6 other integrals and for the branch points 0, \(\infty\), 1.

We shall now show that we can set up the following equations:
\begin{align*}
P_\alpha&=\text{const.}\int\limits_0^1 x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_{\alpha'}&=\text{const.}\int\limits_{x^{-1}}^{\infty} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_\beta&=\text{const.}\int\limits_0^{x^{-1}} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_{\beta'}&=\text{const.}\int\limits_1^{\infty} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_\gamma&=\text{const.}\int\limits_{-\infty}^0 x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds\\
P_{\gamma'}&=\text{const.}\int\limits_1^{x^{-1}} x^\alpha\,(1-x)^\gamma\,s^{-\alpha'-\beta'-\gamma'}\,(1-s)^{-\alpha'-\beta-\gamma}\,(1-xs)^{-\alpha-\beta'-\gamma}ds.
\end{align*}

To do so, we examine how these integrals behave at \(x=0,\ \infty,\ 1\).

Near \(x=0\) the first integral behaves like \(x^\alpha\cdot\text{const.}\), and to examine the second we need only make the substitution \(s=(s'x)^{-1}\). The limits then become 0 and 1, and at \(x=0\) the integral behaves like \(x^{\alpha'}\cdot\text{const.}\).

The integral for \(P_{\beta'}\) does indeed behave at infinity like \(x^{-\beta'}\). For the integral for \(P_\beta\), on the other hand, the substitution \(s'=xs\) shows that it behaves at infinity like const.\ \(x^{\alpha+\gamma+\alpha'+\beta'+\gamma'-1}=x^{-\beta}\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0653}{III}{71}\WHead{R}{71}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0653}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0653}{71}}%
The integral for \(P_\gamma\) shows directly that at \(x=1\) it behaves like const.\ \((1-x)^\gamma\), and the integral for \(P_{\gamma'}\), after the substitution \(s=1-\dfrac{x-1}{x}\,s'\), shows that at \(x=1\) it behaves like const.\ \((1-x)^{\gamma'}\).

It remains only to show that all the integrals above can always be expressed linearly in terms of two of them.

So far we have determined the functions \(P_\alpha\), \(P_{\alpha'}\), \(P_\beta\), \(P_{\beta'}\), \(P_\gamma\), \(P_{\gamma'}\) only up to constant factors. We now choose these constant factors in the first and last pairs so that, for positive real \(x\) between zero and one, the bases of the powers are always real and positive between the limits of integration.

If we now integrate the function
\[
(-s)^a\,(1-s)^b\,(1-xs)^c ds
\]
around the whole domain of quantities with positive imaginary part, the integral is zero and we get
\[
\int\limits_{-\infty}^0+\int\limits_0^1+\int\limits_1^{x^{-1}}+\int\limits_{x^{-1}}^{\infty}=0.
\]

If we express the individual integrals in terms of \(P_\alpha\), \(P_{\alpha'}\), \Wcdots{3} etc., as fixed by the earlier condition, we get
\[
P_\gamma+e^{-a\pi i}P_\alpha+e^{-(a+b)\pi i}P_{\gamma'}+e^{-(a+b+c)\pi i}P_{\alpha'}=0,
\]
and if we integrate in the same way around the domain of \(s\)-values with negative imaginary part:
\[
P_\gamma+e^{+a\pi i}P_\alpha+e^{(a+b)\pi i}P_{\gamma'}+e^{(a+b+c)\pi i}P_{\alpha'}=0,
\]
where we have put
\[
a=-\alpha'-\beta'-\gamma',\ b=-\alpha'-\beta-\gamma,\ c=-\alpha-\beta'-\gamma.
\]
Multiply the first equation by \(e^{(\sigma-\alpha')\pi i}\), the second by \(e^{-(\sigma-\alpha')\pi i}\), and subtract, and we get
\begin{gather*}
P_\gamma\sin(\sigma-\alpha')\pi+P_\alpha\sin(\sigma+\beta'+\gamma')\pi-P_{\gamma'}\sin(\sigma-\alpha)\pi\\
-P_{\alpha'}\sin(\sigma+\beta'+\gamma)\pi=0.
\end{gather*}

To eliminate a function from this formula we have only to choose \(\sigma\) so that its coefficient vanishes, for example \(\sigma=\alpha'\) for \(P_\gamma\) or \(\sigma=\alpha\) for \(P_{\gamma'}\).

It then follows from these formulas that each of the 6 integrals can indeed be expressed in terms of any two of the others. For the integrals from \(-\infty\) to zero and from 1 to \(x^{-1}\) can be expressed in terms of the integrals from zero to 1 and from \(x^{-1}\) to \(\infty\), and for the two remaining integrals we have%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0654}{III}{72}\WHead{L}{72}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0654}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0654}{72}}%
\begin{gather*}
\int\limits_0^{x^{-1}}=\int\limits_0^1+\int\limits_1^{x^{-1}}\\
\int\limits_1^{\infty}=\int\limits_1^{x^{-1}}+\int\limits_{x^{-1}}^{\infty}.
\end{gather*}

So these integrals do indeed have all the properties that define the \(P\)-function, and in fact they give precisely the functions \(P_\alpha\), \(P_{\alpha'}\), \(P_\beta\), \(P_{\beta'}\), \(P_\gamma\), \(P_{\gamma'}\).

For on circuits around the branch points they pass over into linear combinations of the same integrals, can be expressed in terms of two of their number, and behave as prescribed at the branch points.

If we introduce the notation
\[
P(a,b,c,x)=\int\limits_0^1 s^a\,(1-s)^b\,(1-xs)^c ds,
\]
for short, the preceding procedure, applied to the function
\[
(-s)^a\,(1-s)^b\,(1-xs)^c ds,
\]
gives the relation
\begin{align*}
&\sin\pi\sigma\int\limits_{-\infty}^0(-s)^a\,(1-s)^b\,(1-xs)^c ds+\sin\pi(\sigma+a)\int\limits_0^1 s^a\Sic{140}\,(1-s)^b\,(1-xs)^c ds\\
&\hspace{6em}+\sin\pi(\sigma+a+b)\int\limits_1^{x^{-1}} s^a\,(s-1)^b\,(1-xs)^c ds\\
&\hspace{6em}+\sin\pi(\sigma+a+b+c)\int\limits_{x^{-1}}^{\infty} s^a\,(s-1)^b\,(xs-1)^c ds=0.
\end{align*}
Or, if we change the limits in all the integrals to 0, 1, using the substitution \(s'=\frac{s}{s-1}\) in the first, \(s'=\dfrac{x}{1-x}(s-1)\) in the third, and \(s'=(xs)^{-1}\) in the fourth, and put \(a+b+c+d+2=0\), we get:
\begin{gather*}
\sin\pi\sigma\,P(a,d,c,1-x)+\sin\pi(\sigma+a)\,P(a,b,c,x)\\
+\sin\pi(\sigma+a+b)\,P\Bigl(b,c,a,\frac{x-1}{x}\Bigr)\,x^{-b-1}(1-x)^{b+c+1}\\
+\sin\pi(\sigma+a+b+c)\,P(d,c,b,x)\,x^{c+d+1}=0.
\end{gather*}

If we put \(\sigma=-a-b\), we get
\[
\sin\pi(c+d)\,P(a,d,c,1-x)=\sin\pi b\,P(a,b,c,x)-\sin\pi c\,P(d,c,b,x)\,x^{c+d+1},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0655}{III}{73}\WHead{R}{73}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0655}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0655}{73}}%
\noindent and this relation lets us represent the integral \(P(a, d, c, 1-x)\) by power series in \(x\), which cannot be done directly. This assumes, however, that \(c+d\) does not happen to be an integer.

But even in this case we can find the representation of \(P(a, d, c, 1-x)\) by differentiating the preceding equation. If we hold \(b\) and \(c\) constant and let \(a\) vary, \(d\) also depends on \(a\), and we get
\[
\frac{\partial d}{\partial a}=-1.
\]
After differentiating with respect to \(a\), put \(a+b+1=-(c+d+1)=m\). We then get
\[
\begin{aligned}
(-1)^m\pi P(a,d,c,1-x)={}&\frac{\partial P(a, b, c, x)}{\partial a}\Sic{141}\sin\pi b+\frac{\partial P(d, c, b, x)}{\partial d}\,x^{-m}\sin\pi c\\
&+lx\cdot x^{-m}P(d, c, b, x)\sin\pi c,
\end{aligned}
\]
and we have
\[
\begin{aligned}
\frac{\partial P(a, b, c, x)}{\partial a}&=\int\limits_0^1 ls\cdot s^a(1-s)^b(1-xs)^c ds\\[1ex]
\frac{\partial P(d, c, b, x)}{\partial d}&=\int\limits_0^1 ls\cdot s^d(1-s)^c(1-xs)^b ds.
\end{aligned}
\]

These integrals can be expanded in powers of \(x\), but it is more convenient to start from the series expansions themselves.

We have
\[
\begin{gathered}
\sin\pi b\,P(a, b, c, x)\\
=-\frac{\pi}{\varPi(-1-b)\,\varPi(-1-c)}\sum_0^\infty\frac{\varPi(-1-c+n)\,\varPi(a+n)}{\varPi n\,\varPi(a+b+n+1)}\,x^n,
\end{gathered}
\]
and hence
\[
\begin{gathered}
\sin\pi(c+d)\,P(a, d, c, 1-x)\\
=-\frac{\pi}{\varPi(-1-b)\,\varPi(-1-c)}\left(\sum_0^\infty\frac{\varPi(-1-c+n)\,\varPi(a+n)}{\varPi n\,\varPi(a+b+n+1)}\,x^n\right.\\
\left.-\sum_0^\infty\frac{\varPi(n-1-b)\,\varPi(n+d)}{\varPi(n)\,\varPi(n+c+d+1)}\,x^{n+c+d+1}\right).
\end{gathered}
\]

If we put \(a+b+1=-(c+d+1)=m\) here, then for positive \(m\) the second series would contain \(\varPi\)-functions with negative integer arguments whenever \(n<m\). These must first be rewritten by multiplying numerator and denominator by \(\varPi(-2-n-c-d)\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0656}{III}{74}\WHead{L}{74}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0656}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0656}{74}}%
For these terms we get:
\[
\frac{\sin\pi(c+d)}{\pi}\sum_0^{m-1}(-1)^n\frac{\varPi(n-1-b)\,\varPi(n+d)\,\varPi(-2-n-c-d)}{\varPi(n)}\,x^{n+c+d+1}.
\]

If we now differentiate with respect to \(a\), we get
\[
\begin{gathered}
(-1)^{m-1}P(a, d, c, 1-x)\\
\begin{aligned}
={}&\frac{(-1)^{m-1}}{\varPi(-1-b)\,\varPi(-1-c)}\Sic{142}\sum_0^{m-1}(-1)^n\frac{\varPi(n-1-b)\,\varPi(n+d)\,\varPi(m-n-1)}{\varPi(n)}\,x^{n-m}\\
+{}&\frac{1}{\varPi(-1-b)\,\varPi(-1-c)}\sum_0^\infty\frac{\varPi(-1-c+n)\,\varPi(n+a)}{\varPi(n)\,\varPi(n+m)}(\varPsi(n+a)-\varPsi(n+m))\,x^n\\
+{}&\frac{1}{\varPi(-1-b)\,\varPi(-1-c)}\sum_m^\infty\frac{\varPi(n-1-b)\,\varPi(n+d)}{\varPi(n)\,\varPi(n-m)}(\varPsi(n+d)-\varPsi(n-m)+lx)\,x^{n-m},
\end{aligned}
\end{gathered}
\]
or, after reduction,
\[
\begin{gathered}
(-1)^{m-1}P(a, d, c, 1-x)\,\varPi(a-m)\,\varPi(d+m)\\
\begin{aligned}
={}&\sum_{n=-1}^{n=-m}(-1)^{n-1}\Sic{143}\frac{\varPi(n+a)\,\varPi(n+m+d)\,\varPi(-n-1)}{\varPi(m+n)}\,x^n\\
+{}&\sum_0^\infty\frac{\varPi(n+a)\,\varPi(n+m+d)}{\varPi n\,\varPi(n+m)}\,x^n(\varPsi(n+a)+\varPsi(n+m+d)-\varPsi(n)-\varPsi(n+m)+lx).
\end{aligned}
\end{gathered}
\]

{\small \RDest{hist-19105}\textls{Notes}. This paper and the next are taken from von Bezold's notes on lectures on the hypergeometric series; we give a detailed account of those lectures further on (see also the preface). For the question treated here, see the bottom of p. 81 (76 in the first ed.) of the Works.

In these notes the treatment of the limiting case \(c+d+1=-m\) is separated from what precedes it by a discussion of how to normalize the constant factors. This discussion, like the developments for the limiting case, has gaps in the calculations and to some extent in the text as well. We have therefore given the limiting case from preparatory notes for a lecture dated 12./II. 1857 (notebook \(19_2\) of file 19), but have brought the notation into line with that of the preceding material. \(\varPsi(n)\) is Gauss's notation; see his Werke, III, p. 153.

In the treatment of the exceptional case, the problem and method are essentially the same as in Nos. 44--47 of the paper on the hypergeometric series that \textls{Gauss} left behind. For more recent literature on the questions treated here, cf. the dissertation by \textls{Schellenberg}, Göttingen 1892.

\begin{center}
\setlength{\unitlength}{.25mm}
\linethickness{.7pt}
\begin{picture}(93,75)(0,-12)
\qbezier(86.5,29.5)(93,34)(92.5,40)
\qbezier(92.5,40)(92.5,62)(47,62)
\qbezier(47,62)(1,62)(1,42)
\qbezier(1,42)(1,35)(6.5,32)
\qbezier(6.5,32)(26,18)(48,31)
\qbezier(48,31)(66,44)(86.5,29.5)
\qbezier(86.5,29.5)(92,25)(91.5,20)
\qbezier(91.5,20)(91,1)(47,1)
\qbezier(47,1)(0.5,1)(0.5,24)
\qbezier(0.5,24)(0.5,29)(6.5,32)
\qbezier(6.5,32)(25,46)(48,31)
\qbezier(48,31)(66,17)(86.5,29.5)
\put(25.7,31.5){\circle*{2}}
\put(67.5,31){\circle*{2}}
\put(89.7,49.6){\circle*{3}}
\put(46.5,-9){\makebox(0,0){\scriptsize\textbf{Fig.\ 2.}}}
\end{picture}
\end{center}

As for the double-circuit integrals (cf. Note (3), Works, p. 87 of the 2nd ed.), it may be of interest that in Riemann's papers, in the file “Varia 28,” there are, on a single sheet with no text at all, various sketches of paths of integration of the kind that correspond to the canonical cross-cuts.\par}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0657}{III}{75}\WHead{R}{75}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0657}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0657}{75}}%
{\small \noindent and that the double-circuit curve is also drawn there twice, in just the form shown above.

Another item that belongs here is a sheet from “Varia 26,” which, though it has no text, shows that Riemann already thought of the hypergeometric integral as an absolute invariant.

The formulas are as follows:
\[
\begin{gathered}
P\,dz=\left(\frac{a-b}{c-d}\right)^{\frac{\gamma+\delta+1}{2}}\left(\frac{a-c}{d-b}\right)^{\frac{\delta+\beta+1}{2}}\left(\frac{a-d}{b-c}\right)^{\frac{\beta+\gamma+1}{2}}\\
\cdot[(a-b)(c-d)(a-d)(d-b)(a-c)(b-c)]^{{}^1/_6}\cdot(z-a)^\alpha(z-b)^\beta(z-c)^\gamma(z-d)^\delta\,dz\\
\alpha+\beta+\gamma+\delta+2=0\\
x=\frac{(a-b)(c-d)}{(c-b)(a-d)}
\end{gathered}
\]

\[
\begin{aligned}
\int\limits_a^b P\,dz&=x^{\frac{\alpha+\beta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\alpha+\gamma+1}{2}+\frac{1}{6}}\int\limits_0^1 y^\alpha(1-y)^\beta(1-xy)^\delta dy\\
&=\frac{\varPi\alpha\,\varPi\beta}{\varPi(\alpha+\beta+1)}\,x^{\frac{\alpha+\beta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\alpha+\gamma+1}{2}+\frac{1}{6}}F(\alpha+1,-\delta,\alpha+\beta+2,x)\\
&=\frac{\varPi\alpha\,\varPi\beta}{\varPi(\alpha+\beta+1)}\,x^{\frac{\alpha+\beta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\beta+\delta+1}{2}+\frac{1}{6}}F(\beta+1,-\gamma,\alpha+\beta+2,x)
\end{aligned}
\]

\[
\begin{aligned}
\int\limits_c^d P\,dz&=x^{\frac{\gamma+\delta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\alpha+\gamma+1}{2}+\frac{1}{6}}\int\limits_0^1 y^\gamma(1-y)^\delta(1-xy)^\beta dy\\
&=\frac{\varPi(\gamma)\,\varPi(\delta)}{\varPi(\gamma+\delta+1)}\,x^{\frac{\gamma+\delta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\delta+\beta+1}{2}+\frac{1}{6}}F(\delta+1,-\alpha\Sic{144},\gamma+\delta+2,x)\\
&=\frac{\varPi(\gamma)\,\varPi(\delta)}{\varPi(\gamma+\delta+1)}\,x^{\frac{\gamma+\delta+1}{2}+\frac{1}{6}}(1-x)^{\frac{\gamma+\alpha+1}{2}+\frac{1}{6}}F(\gamma+1,-\beta,\gamma+\delta+2,x).
\end{aligned}
\]

[By integrating along both sides of a closed line through \(a, b, c, d\), we get a formula like the one in the text]:
\[
0=\sin s\pi P_1+\sin(s+\beta)\pi P_2+\sin(s+\beta+\gamma)\pi P_3+\sin(s+\beta+\gamma+\delta)\pi P_{4}\Sic{145}=0,
\]
[and from this, for]
\[
\begin{gathered}
\alpha+\beta+1=m=-(\gamma+\delta+1):\\
\pi\cos(m-1)\pi P_2=-\sin\alpha\pi\frac{\partial P_1}{\partial m}+\sin\delta\pi\frac{\partial P_3}{\partial m}\cdot.
\end{gathered}
\]

The words in square brackets have been added here, and in the first formula \({}^1/_6\) has been put in place of \({}^1/_8\), which, as what follows shows, was written only by mistake. \hfill W. \par}%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0658}{III}{76}\WHead{L}{76}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0658}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0658}{76}}%
\begin{center}
\RDest{hist-19190}\textbf{B. On the functions arising from linear differential equations.}
\end{center}

\begin{center}
1.
\end{center}

Let us consider a function that satisfies a differential equation
\[
a_0y''+a_1y'+a_2y=0. \tag*{(1)}
\]

If we denote two particular solutions of the differential equation by \(Y_1\), \(Y_2\), every solution of the differential equation must be expressible as a homogeneous linear expression in \(Y_1\), \(Y_2\).

If \(x\) traverses a closed path on which \(a_0\), \(a_1\), \(a_2\) return to their original values, \(Y_1\), \(Y_2\) will go over into homogeneous linear functions of the same quantities with constant coefficients.

If we now denote the quotient of \(Y_1\), \(Y_2\) by \(z\), say, then along such a path it goes over into
\[
z'=\frac{\alpha z+\beta}{\gamma z+\delta}\cdot. \tag*{(2)}
\]

Conversely, if we consider \(x\) as a function of \(z\), the function
\[
x=f(z)
\]
will have the property that
\[
f(z)=f\left(\frac{\alpha z+\beta}{\gamma z+\delta}\right)\cdot.
\]

If the function \(z\) has several branch places, there will be several such rational transformations of the first degree under which \(f(z)\) stays unchanged. And since repeatedly applying several such transformations in succession gives another rational transformation of the first degree, which we can call a composite of them, \(f(z)\) will stay unchanged under the transformations corresponding to the branch places and under those composed from them.

Now suppose we have a function with the property that it stays unchanged under certain substitutions of this kind, and set ourselves the task of deriving from that property the differential equation associated with the function.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0659}{III}{77}\WHead{R}{77}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0659}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0659}{77}}%
When \(z\) goes over into \(\frac{\alpha z+\beta}{\gamma z+\delta}\), \(x=f(z)\) takes the same value again. If we differentiate with respect to \(x\), then as \(x\) traverses a closed path, \(\frac{dz}{dx}\) goes over into the derivative of \(\frac{\alpha z+\beta}{\gamma z+\delta}\) with respect to \(x\); so we have
\[
\frac{dz'}{dx}=\frac{\alpha\delta-\beta\gamma}{(\gamma z+\delta)^2}\cdot\frac{dz}{dx}.
\]
Let us now assume that \(\alpha\delta-\beta\gamma=1\). We then get
\[
\begin{aligned}
\left(\frac{dz'}{dx}\right)^{-1/2}&=\left(\frac{dz}{dx}\right)^{-1/2}(\gamma z+\delta)\\
z'\left(\frac{dz'}{dx}\right)^{-1/2}&=\left(\frac{dz}{dx}\right)^{-1/2}(\alpha z+\beta).
\end{aligned}
\]
Thus \(\left(\frac{dz}{dx}\right)^{-1/2}\) and \(z\left(\frac{dz}{dx}\right)^{-1/2}\) go over into linear expressions in the same functions.

If we therefore put
\[
\begin{aligned}
Y_1&=\left(\frac{dz}{dx}\right)^{-1/2}\\
Y_2&=z\left(\frac{dz}{dx}\right)^{-1/2},
\end{aligned}
\]
then \(Y_1\), \(Y_2\) are two particular solutions of the same second-order differential equation, whose coefficients are algebraic functions.

So if we are given a function with such a property, we can go back the other way, to the differential equation, and we will be able to derive its coefficients if we know the properties of the function \(x\). From these we will be able to derive the properties of \(Y_1\), \(Y_2\), and from those the differential equation. We proceed by forming from \(Y_1\), \(Y_2\) the expressions \(Y_2'Y_1-Y_1'Y_2\), \(Y_1''Y_2-Y_2''Y_1\), \(Y_2''Y_1'-Y_1''Y_2'\).

If these functions are proportional to \(a_0\), \(a_1\), \(a_2\), then the equation
\[
a_0y''+a_1y'+a_2y=0
\]
holds.

We get
\[
\begin{gathered}
Y_2'Y_1-Y_1'Y_2=1,\quad Y_1''Y_2-Y_2''Y_1=0,\\
Y_2''Y_1'-Y_1''Y_2'=-\left(\frac{dz}{dx}\right)^{1/2}\frac{d^2}{dx^2}\left(\frac{dz}{dx}\right)^{-1/2}.
\end{gathered}
\]
Thus the differential equation for \(Y_1\), \(Y_2\) is%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0660}{III}{78}\WHead{L}{78}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0660}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0660}{78}}%
\[
y''-\left(\frac{dz}{dx}\right)^{1/2}\frac{d^2}{dx^2}\left(\frac{dz}{dx}\right)^{-1/2}y=0,
\]
and the function \(z\) satisfies the differential equation
\[
\left(\frac{dz}{dx}\right)^{1/2}\frac{d^2}{dx^2}\left(\frac{dz}{dx}\right)^{-1/2}=-a_2,
\]
where \(a_2\) is an algebraic function of \(x\).\WMark{(\textsuperscript{1})}

This, then, is how to go about deriving the differential equation when we are given a function with the property that it stays unchanged under rational substitutions of the first degree. But we can almost always derive further conditions directly from the problem, and these let us determine this algebraic function.

\begin{center}
2.
\end{center}

Let us apply this to the functions that can be expanded in hypergeometric series and to the functions related to them. We will now write \(y\) for the function of \(x\) that we have denoted by \(P\left(\begin{smallmatrix}\alpha, & \beta, & \gamma\\ \alpha', & \beta', & \gamma'\end{smallmatrix}, x\right)\), and consider \(x\) as a function of the quotient of two particular solutions of the differential equation that this function \(y\) satisfies. We can then take \(P^{(\alpha)}\) as the function \(Y_1\) and \(P^{(\alpha')}\) as the other function.

First we must see what changes \(Y_1/Y_2\) undergoes as \(x\) varies. For \(P^{(\alpha)}\) we get a series that begins with \(x^{\alpha}\) and for \(P^{(\alpha')}\) a similar series that begins with \(x^{\alpha'}\) and proceeds in powers of \(x\) increasing by 1.

If we assume for now that \(\alpha\), \(\beta\), \(\gamma\); \(\alpha'\), \(\beta'\), \(\gamma'\) are real and that the coefficients of the first terms of the series for \(P^{(\alpha)}\), \(P^{(\alpha')}\) are real, then all the subsequent coefficients are real as well, and \(P^{(\alpha)}\) and \(P^{(\alpha')}\) are both real and positive for a real \(x\) between 0 and 1. Hence \(Y_1/Y_2=z\) will also be real and positive as \(x\) goes from 0 to 1. If \(\alpha>\alpha'\), then \(z=0\) at \(x=0\), and at \(x=1\) it will have a finite value.

Now how does the function behave for negative values of \(x\)? Here we have
\[
z=x^{\alpha-\alpha'}\Sic{146}Q(x),
\]
where \(Q\) is the quotient of two series in integral powers of \(x\) with real coefficients and is positive for small values of \(x\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0661}{III}{79}\WHead{R}{79}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0661}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0661}{79}}%
Thus near \(x=0\) we have
\[
z=Q\cdot r^{\alpha-\alpha'}e^{(\alpha-\alpha')i\varphi},
\]
with \(x=re^{i\varphi}\) and \(\varphi\) taken between \(-\pi\) and \(+\pi\). If, near zero, \(x\) goes from \(+r\) to \(-r\) through values with positive imaginary part, then at \(x=-r\) we get
\[
z=Q(-r)\cdot r^{\alpha-\alpha'}e^{(\alpha-\alpha')i\pi},
\]
a quantity with argument \((\alpha-\alpha')\pi\), since \(Q(-r)\) is positive for sufficiently small \(r\).

Let us first suppose \((\alpha-\alpha')<1\). Then as \(x\) runs through negative values, \(z\) will run through values whose argument is \((\alpha-\alpha')\pi\). These values therefore lie in the \(z\)-plane on a straight line making an angle of \((\alpha-\alpha')\pi\) with the real \(z\)-axis.

We still have to examine how \(z\) varies as \(x\) goes from 1 to \(\infty\). We know that \(P^{(\alpha)}\) and \(P^{(\alpha')}\) are linear expressions in \(P^{(\gamma)}\), \(P^{(\gamma')}\) with constant coefficients, and that these coefficients are real. When \(x\) becomes greater than 1, we have
\[
\frac{P^{(\gamma')}}{P^{(\gamma)}}=(1-x)^{\gamma'-\gamma}(1+A_1(1-x)+\Wcdots{3}).
\]
If we take the argument of \(x\) to be zero for \(0<x<1\), the values of \(z\) take the form
\[
z=\frac{p+p'e^{(\gamma-\gamma')\pi i}}{q+q'e^{(\gamma-\gamma')\pi i}},
\]
and \(p\), \(p'\), \(q\), \(q'\) remain real throughout. The values of \(z\) therefore lie on a circular arc.

The only question left is whether \(z\) takes every value inside this figure once and only once.

Within this domain of quantities, \(z\) is a continuous function of \(x\). If instead we consider \(x\) as a function of \(z\), the derivative \(\frac{dz}{dx}\) will always remain finite and continuous unless \(x\) is a many-valued function of \(z\); and conversely, if it were many-valued, then at a branch value of this function either \(\frac{dz}{dx}=\infty\) or \(\frac{dz}{dx}=0\) would have to hold.

To see, then, whether \(\frac{dz}{dx}\) always stays finite, we form
\[
\frac{dz}{dx}=-\Sic{147}\frac{Y_1Y_2'-Y_2Y_1'}{Y_2{}^2}.
\]

Now we have
\[
Y_1Y_2'-Y_2Y_1'=Cx^{\alpha+\alpha'-1}(1-x)^{\gamma+\gamma'-1},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0662}{III}{80}\WHead{L}{80}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0662}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0662}{80}}%
\noindent and \(Y_2\) is nowhere infinite in the interior. So \(\frac{dz}{dx}\) cannot vanish except at the points 0, 1, \(\infty\). [But it does not become infinite either] and so \(x\) is a single-valued function of \(z\) within the domain bounded by the two straight lines and the circular arc.\WMark{(\textsuperscript{2})}

For more complicated differential equations, \(x\) will in general not be a single-valued function of \(z\).

In the theory of complete elliptic integrals the quotient \(\frac{K'}{K}\) has also been introduced as a variable, and much the same is true of these functions.

\begin{center}
3.
\end{center}

We now need a mapping of the surface of the sphere onto a plane so that the smallest parts become similar to one another.\WMark{(\textsuperscript{3})} We introduce polar coordinates on the sphere of radius 1, taking \(\varTheta\) to be the arc of a great circle through a fixed point \(O\), measured from 0, and \(\varphi\) to be the angle that this great circle makes at \(O\) with a fixed great circle, so that \(\varTheta=\) const. is the equation of the parallels and \(\varphi=\) const. the equation of the meridian curves.

We denote the coordinates of a point in the plane by \(u\), \(v\), and under the mapping they become functions of \(\varTheta\), \(\varphi\).

The line element on the surface of the sphere is
\[
d\varTheta^2+\sin\varTheta^2\OldSquare{}d\varphi^2\Sic{148}
\]
and in the plane
\[
du^2+dv^2.
\]
Now the ratio
\[
\frac{d\varTheta^2+\sin\varTheta^2d\varphi^2}{du^2+dv^2}=\frac{(d\varTheta+i\sin\varTheta\,d\varphi)\,(d\varTheta-i\sin\varTheta\,d\varphi)}{(du+i\,dv)\,(du-i\,dv)}
\]
is to be independent of the ratio \(d\varTheta:d\varphi\). So the factors of the numerator must each be divisible by the corresponding factor of the denominator, and we can always assume that \(du+idv\) divides the factor \(d\varTheta+i\sin\varTheta d\varphi\). After all, we can choose the coordinates in the plane arbitrarily. If we made the other assumption, the similarity would be in the opposite sense.

If we put \(u+iv=z\), then
\[
dz=m\,(d\varTheta+i\sin\varTheta d\varphi),
\]
where \(m\) denotes a function of \(\varTheta\) and \(\varphi\) to be chosen so that the right-hand side is an exact differential. If we put \(m=(\sin\varTheta)^{-1}\), we get
\[
z=\log\,\mathrm{tang}\,\frac{\varTheta}{2}+i\varphi.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0663}{III}{81}\WHead{R}{81}{III. Lectures on the hypergeometric series.}\WSig{\textsc{Riemann}'s collected mathematical works. Supplements.}{6}}%
\Folio{N-0663}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0663}{81}}%
\noindent We get the most general solution of the problem by taking \(z\) to be a function of the complex variable \(\log\mathrm{tang}\,\frac{\varTheta}{2} + i\varphi\).

We put \(z = \mathrm{tang}\,\frac{\varTheta}{2}\,e^{i\varphi}\).

This function takes each value once and only once on the surface of the sphere as \(\varTheta\) runs from \(0\) to \(\pi\) and \(\varphi\) from \(0\) to \(2\pi\). At one pole we then have \(z = 0\), and at the other it is infinite. We can easily find the point on the sphere that corresponds to a point in the plane if we imagine the sphere touching the \(z\)-plane at the origin and measure the angle \(\varTheta\) on the sphere from that point. We need only join the other pole to \(z\) and find where \(Pz\) intersects the sphere. For two points diametrically opposite on the sphere, the corresponding values are \(c\) and \(-1/c'\Sic{149}\) if \(c\) and \(c'\) are conjugate quantities. If a circle passes through the points \(a\) and \(b\), the argument of \(\frac{z-a}{z-b}\) is constant on that circle.

\begin{center}4.\end{center}

Earlier we denoted the quotient of two particular solutions \(P^{(\alpha)}\!:\!P^{(\alpha')}\) by \(z\) and examined how \(z\) changes as \(x\) runs along the boundary of the domain of quantities with positive imaginary part. We thus get as the boundary of the domain for \(z\) two straight lines making an angle of \((\alpha-\alpha')\pi\) with one another at the point corresponding to \(x = 0\), and a circular arc making angles of \((\beta-\beta')\pi\) and \((\gamma-\gamma')\pi\) with the two lines, respectively.

We assume that these three angles are positive and less than \(\pi\). [If their sum is also greater than \(\pi\),] we can always arrange the mapping of this plane figure onto the sphere so that the boundary lines correspond to great circles.

The image of the domain of \(z\) on the sphere is then a spherical triangle with angles \((\alpha-\alpha')\pi\), \((\beta-\beta')\pi\), \((\gamma-\gamma')\pi\), which we denote by \(\lambda\pi\), \(\mu\pi\), \(\nu\pi\). If we look at how the values of \(x\) are distributed over this spherical triangle, then at the vertex with angle \(\lambda\pi\) we have \(x = 0\), at the vertex with angle \(\mu\pi\) we have \(x = \infty\), and at the vertex with angle \(\nu\pi\) we have \(x = 1\). Imagine the function \(x\) continued across one of the boundary lines. Then, while \(x\) runs through the values with negative imaginary part, \(z\) must run through the values in an adjoining, symmetrically congruent spherical triangle. In this way more and more%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0664}{III}{82}\WHead{L}{82}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0664}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0664}{82}}%
symmetrically congruent spherical triangles would adjoin one another. We can thus represent geometrically the values that the function \(z\) of \(x\) takes as we continue it arbitrarily far.

\begin{center}5.\end{center}

So if we consider \(x\) as a function of \(z\), \(x = f(z)\), this function will depend, besides \(z\), only on the differences of exponents \(\lambda, \mu, \nu\). For the expressions for \(z\) stay unchanged if we multiply \(y\) by an expression of the form \(x^{\delta}(1-x)^{\varepsilon}\). If \(x_1\) denotes another similar function of \(z\) with the differences of exponents \(\lambda_1, \mu_1, \nu_1\), we can ask: \textit{In what cases is there an algebraic relation between \(x\) and \(x_1\)?}

Now suppose there is an algebraic equation \(F(\overset{m}{x}, \overset{n}{x}_1) = 0\) between \(x\) and \(x_1\). We can then mark off a domain for \(z\) in which the functions \(x\) and \(x_1\) take each pair of values satisfying the equation \(F = 0\) once and only once. Now for a given value of \(x\) there are \(n\) corresponding values of \(x_1\). So every value of \(x\) must occur \(n\) times in this domain, and the domain of quantities for \(x\) must therefore cover the whole infinite plane \(n\) times. But then the domain of \(z\) consists of \(n\) pairs of symmetrically congruent spherical triangles with angles \(\lambda\pi\), \(\mu\pi\), \(\nu\pi\). Likewise, every value of \(x_1\) in turn must occur \(m\) times, so we must also be able to put the same figure together from \(m\) pairs of symmetrically congruent triangles with angles \(\lambda_1\pi\), \(\mu_1\pi\), \(\nu_1\pi\).

So it must be possible to put one and the same spherical figure together both from \(n\) pairs of symmetrically congruent triangles with angles \(\lambda\pi\), \(\mu\pi\), \(\nu\pi\) and from \(m\) pairs of such triangles with angles \(\lambda_1\pi\), \(\mu_1\pi\), \(\nu_1\pi\).

This is the same question as the following: When can a function \(z(x)\) be transformed into a similar one by an algebraic substitution?\WMark{(\textsuperscript{4})}

We have already met some such algebraic transformations and now want to interpret them geometrically.

Each of the functions \(P(\mu, \nu, \frac{1}{2}, x)\), \(P(\nu, 2\mu, \nu, x_1)\), \(P(\mu, 2\nu, \mu, x_2)\) could be expressed in terms of the others, with
\[x = 4x_1(1-x_1) = \frac{1}{4x_2(1-x_2)}.\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0665}{III}{83}\WHead{R}{83}{III. Lectures on the hypergeometric series.}\WSig{}{6*}}%
\Folio{N-0665}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0665}{83}}%
So we would have a right-angled spherical triangle in which one angle is \(\mu\pi\), the other \(\nu\pi\).

If we place a symmetrically congruent triangle against it along the base, we can also decompose the spherical quadrilateral \(ABCD\) into two symmetrically congruent triangles with angles \(2\mu\pi, \nu\pi, \nu\pi\) or \(2\nu\pi, \mu\pi, \mu\pi\).

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(46,78)(-4,-12)
\qbezier(0,30)(5,48)(18.75,60)
\qbezier(18.75,60)(32.5,48)(37.5,30)
\qbezier(37.5,30)(32.5,12)(18.75,0)
\qbezier(18.75,0)(5,12)(0,30)
\put(0,30){\line(1,0){37.5}}
\put(18.75,0){\line(0,1){60}}
\put(17.6,61.5){\small$B$}
\put(17.6,-4.5){\small$D$}
\put(-4,29){\small$A$}
\put(38.6,29){\small$C$}
\put(16.3,54){\scriptsize$\nu$}
\put(19.5,54){\scriptsize$\nu$}
\put(16.3,4){\scriptsize$\nu$}
\put(19.5,4){\scriptsize$\nu$}
\put(2.6,31){\scriptsize$\mu$}
\put(2.6,27.3){\scriptsize$\mu$}
\put(32.5,31){\scriptsize$\mu$}
\put(32.5,27.3){\scriptsize$\mu$}
\put(15.6,31.9){\tiny$\frac{1}{2}$}
\put(19.8,31.9){\tiny$\frac{1}{2}$}
\put(12.9,26.8){\tiny$\frac{1}{2}$}
\put(15.4,26.8){\scriptsize$O$}
\put(19.8,26.8){\tiny$\frac{1}{2}$}
\put(14.5,-10){\scriptsize Fig.~3.}
\end{picture}
\end{center}

We can also easily find the algebraic equations between the functions \(x, x_1, x_2\) belonging to the individual triangles, namely \(x\) to \(AOB\), \(x_1\) to \(ADB\), and \(x_2\) to \(ACB\). Suppose \(x\) takes at \(O\) the value \(1\), at \(B\) the value \(0\), and at \(C\)---and hence also at \(A\)---the value \(\infty\). Now since the quadrilateral is made up on the one hand of two pairs of triangles belonging to \(x\) and on the other of one pair belonging to \(x_1\), \(x\) is a rational function of \(x_1\) that takes every value twice as \(x_1\) takes all its values once. Suppose \(x_1\) takes the values \(\infty, 1, 0\) at the vertices of \(ADB\), in that order; then \(x_1\) will also take the value \(\infty\) at \(C\). Then \(x\) is infinite only when \(x_1\) is too, and is thus a polynomial of degree two in \(x_1\) that vanishes for \(x_1 = 0, 1\). Hence
\[x = cx_1(1-x_1),\]
where the constant \(c\) can be found by noting that when the variable \(z\) makes one circuit around the point \(0\), the corresponding value of \(x_1\) is circled once, while for \(x\) the value \(1\) is circled twice. So if \(x_1\) takes the value \(\xi_1\) at \(z = 0\), the derivative \(\dfrac{dx}{dx_1}\) also vanishes at \(x_1 = \xi_1\). This gives \(\xi_1 = \dfrac{1}{2}\), \(c = 4\). We have thus recovered the earlier transformation
\[x = 4x_1(1-x_1).\]
In the same way we could find the equation \(x = \frac{1}{4x_2(1-x_2)}\).

We would also find geometrically that if two differences of exponents are to remain entirely arbitrary, no other transformations are possible, since no other figure can be put together in more than one way from pairs of symmetrically congruent triangles. In the case in which only one difference of exponents is arbitrary, we first have the equilateral triangle \(ABC\) (Fig.~4) with angles \(\nu\pi\). If we decompose it by the%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0666}{III}{84}\WHead{L}{84}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0666}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0666}{84}}%
\par\noindent\begin{minipage}[c]{.292\linewidth}\centering
\setlength{\unitlength}{.803mm}
\begin{picture}(52,136)(-6,-13)
\qbezier(20.8,116.5)(-2,100)(0,58)
\qbezier(0,58)(-2,16)(20.8,0)
\qbezier(20.8,116.5)(43.6,100)(41.6,58)
\qbezier(41.6,58)(43.6,16)(20.8,0)
\put(20.8,0){\line(0,1){116.5}}
\put(0,58){\line(1,0){41.6}}
\qbezier(1.3,82.3)(20.15,78.85)(41.6,58)
\qbezier(40.3,82.3)(21.45,78.85)(0,58)
\qbezier(1.3,33.7)(20.15,37.15)(41.6,58)
\qbezier(40.3,33.7)(21.45,37.15)(0,58)
\put(19.2,118.5){\scriptsize$C$}
\put(19.2,-5){\scriptsize$D$}
\put(-5,56.8){\scriptsize$A$}
\put(42.8,56.8){\scriptsize$B$}
\put(-4.5,81.5){\scriptsize$E$}
\put(41.8,81.5){\scriptsize$F$}
\put(-4.5,32.5){\scriptsize$H$}
\put(41.8,32.5){\scriptsize$G$}
\put(21.5,77){\scriptsize$K$}
\put(16.6,53.8){\scriptsize$M$}
\put(16.9,36.1){\scriptsize$L$}
\put(17.3,109){\tiny$\frac{\nu}{2}$}
\put(21.4,109){\tiny$\frac{\nu}{2}$}
\put(2.6,84.8){\tiny$\frac{1}{2}$}
\put(2,78.5){\tiny$\frac{1}{2}$}
\put(36.8,84.8){\tiny$\frac{1}{2}$}
\put(37.8,78.5){\tiny$\frac{1}{2}$}
\put(17.2,78.6){\tiny$\frac{1}{3}$}
\put(26.0,79.7){\tiny$\frac{1}{3}$}
\put(13,73.8){\tiny$\frac{1}{3}$}
\put(26.3,73.6){\tiny$\frac{1}{3}$}
\put(17.4,69){\tiny$\frac{1}{3}$}
\put(21.6,69){\tiny$\frac{1}{3}$}
\put(1.2,62){\tiny$\frac{\nu}{2}$}
\put(5,59){\tiny$\frac{\nu}{2}$}
\put(38,62){\tiny$\frac{\nu}{2}$}
\put(35,59){\tiny$\frac{\nu}{2}$}
\put(17.3,60){\tiny$\frac{1}{2}$}
\put(21.9,60){\tiny$\frac{1}{2}$}
\put(16.8,46.6){\tiny$\frac{1}{3}$}
\put(22.7,46.6){\tiny$\frac{1}{3}$}
\put(17.3,4){\tiny$\frac{\nu}{2}$}
\put(21.4,4){\tiny$\frac{\nu}{2}$}
\put(15,-12){\scriptsize Fig.~4.}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.684\linewidth}
\setlength{\parindent}{1.2em}\setlength{\emergencystretch}{2em}
\noindent bisectors, we get three pairs of symmetrically congruent triangles with angles \(\dfrac{\pi}{2}\), \(\dfrac{\pi}{3}\), \(\dfrac{\nu\pi}{2}\). The function \(P(\nu, \nu, \nu, x)\) can therefore be turned by an algebraic transformation into the function
\[P\left(\frac{1}{2}, \frac{1}{3}, \frac{\nu}{2}, x_1\right)\]
or, if we also use the previous transformation, into the functions
\[P\left(\frac{1}{3}, \frac{1}{3}, \nu, x_2\right) \text{ and } P\left(\frac{2}{3}, \frac{\nu}{2}, \frac{\nu}{2}, x_3\right),\]
and also into
\[P\left(\nu, \frac{\nu}{2}, \frac{1}{2}, x_4\right), \quad P\left(\frac{\nu}{2}, 2\nu, \frac{\nu}{2}, x_5\right).\]

The right-angled isosceles spherical triangle \(ABC\) (Fig.~5) would belong to the function
\[P\left(\frac{1}{2}, \nu, \nu, x\right)\]
and give the transformation into \(P(\nu, 2\nu, \nu, x_1)\) and \(P\Bigl(\dfrac{1}{4}, \nu, \dfrac{1}{2}, x_2\Bigr)\), as well as into \(P\Bigl(\dfrac{1}{4}, 2\nu, \dfrac{1}{4}, x_3\Bigr)\).
\end{minipage}\par
\medskip
\par\noindent\begin{minipage}[c]{.292\linewidth}\centering
\setlength{\unitlength}{.803mm}
\begin{picture}(58,114)(-7,-12)
\qbezier(0,82.5)(20,104)(47,94)
\qbezier(47,94)(50,67)(35,47.5)
\qbezier(35,47.5)(54,24)(46.5,0)
\qbezier(46.5,0)(20.75,-8.5)(0,13)
\put(0,13){\line(0,1){69.5}}
\put(0,47.5){\line(1,0){35}}
\Line(0,47.5)(47,94)
\Line(0,47.5)(46.5,0)
\qbezier(0,82.5)(22.5,69.6)(35,47.5)
\qbezier(0,13)(22.5,23.95)(35,47.5)
\put(-5.5,83){\scriptsize$C$}
\put(48,95){\scriptsize$D$}
\put(-6,46.3){\scriptsize$A$}
\put(37,46.3){\scriptsize$B$}
\put(-6,11.5){\scriptsize$E$}
\put(47.8,-1.5){\scriptsize$H$}
\put(18.8,70.3){\scriptsize$F$}
\put(20.0,31.4){\scriptsize$G$}
\put(3.3,82.3){\tiny$\nu$}
\put(1.2,78.8){\tiny$\nu$}
\put(41,91.5){\tiny$\frac{1}{4}$}
\put(43.8,87.5){\tiny$\frac{1}{4}$}
\put(15.2,66.3){\tiny$\frac{1}{2}$}
\put(23.3,66.3){\tiny$\frac{1}{2}$}
\put(18.8,62){\tiny$\frac{1}{2}$}
\put(1.5,52.5){\tiny$\frac{1}{4}$}
\put(4.8,49.3){\tiny$\frac{1}{4}$}
\put(4.8,44.5){\tiny$\frac{1}{4}$}
\put(1.5,41.3){\tiny$\frac{1}{4}$}
\put(35.5,50.8){\tiny$\nu$}
\put(30.8,49){\tiny$\nu$}
\put(31.2,44.5){\tiny$\nu$}
\put(35,42.8){\tiny$\nu$}
\put(16.4,31.8){\tiny$\frac{1}{2}$}
\put(14.2,26.5){\tiny$\frac{1}{2}$}
\put(23.2,26.5){\tiny$\frac{1}{2}$}
\put(19,22.3){\tiny$\frac{1}{2}$}
\put(1.2,16){\tiny$\nu$}
\put(4,12){\tiny$\nu$}
\put(44.5,7){\tiny$\frac{1}{4}$}
\put(40.8,2){\tiny$\frac{1}{4}$}
\put(17,-11){\scriptsize Fig.~5.}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.684\linewidth}
\setlength{\parindent}{1.2em}\setlength{\emergencystretch}{2em}
In these transformations one difference of exponents still remains arbitrary. But besides them there must be some others, in which all differences of exponents have fixed values. Every regular solid must lead to such a transformation, for there one and the same spherical figure is put together from congruent spherical triangles. And once we know how it is put together, it is easy to write the transformations down explicitly.

The case in which a difference of exponents is zero [or the sum of the three angles is \(\leqq \pi\)] would need special treatment.\WMark{(\textsuperscript{5})} In this case we will have to consider plane figures instead of spherical triangles.
\end{minipage}\par

\begin{center}6.\end{center}

We were led to this last line of thought by introducing the quotient of two particular solutions of our%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0667}{III}{85}\WHead{R}{85}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0667}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0667}{85}}%
differential equation, or rather by considering the quotient as a function of the independent variable.

We must now consider still other functions that are also connected with the solutions of homogeneous linear differential equations.

So far we have dealt only with differential equations of the form
\[
a_0\,\frac{d^ny}{dx^n}+a_1\,\frac{d^{n-1}y}{dx^{n-1}}+a_2\,\frac{d^{n-2}y}{dx^{n-2}}+\Wcdots{3}+a_ny=0,
\]
where the \(a_0, a_1, a_2, \Wcdots{3}, a_n\) were rational functions of \(x\). The chief property of the solutions was that if we have \(n\) particular solutions, every other solution is a linear expression with constant coefficients in those very solutions. It follows that when the coefficients and \(x\) resume their original values, these functions must be linear functions of the original ones. But we have not yet dealt with the case where the differential equation is linear but not homogeneous, so that the right-hand side is not zero but a given function of \(x\). Let us suppose we have such a differential equation:
\[
a_0\,\frac{d^n\eta}{dx^n}+a_1\,\frac{d^{n-1}\eta}{dx^{n-1}}+a_2\,\frac{d^{n-2}\eta}{dx^{n-2}}+\Wcdots{3}+a_n\eta=C(x).
\]
Solving such an equation can be reduced to solving a linear homogeneous equation of \(n^{\text{th}}\) order, and there are two main methods for doing this, both due to \textls{Lagrange}.

If we know the \(n\) particular integrals \(y_1, y_2, y_3, \Wcdots{3}, y_n\) of the equation for \(C(x)=0\), and put the expression \(C_1y_1+C_2y_2+C_3y_3+\Wcdots{3}+C_ny_n\) in place of \(y\), this expression will satisfy the first differential equation if the \(C_i\) are constants. But if we substitute this expression into the second differential equation and regard the \(C_i\) as functions of \(x\), the terms containing the \(C_i\) themselves disappear, and we are left with an expression that contains only the derivatives of the \(C_i\). We can then integrate this differential equation for the derivatives of the \(C_i\) and determine \(\eta\) from it. We thus get the \(C_i\) by quadratures alone, but several integrations have to be carried out in succession.

Now there is another method, also due to \textls{Lagrange}, that is more convenient. We multiply the given differential equation by an undetermined factor \(v\) and then integrate both sides between the limits 0 and \(x\). The%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0668}{III}{86}\WHead{L}{86}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0668}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0668}{86}}%
individual terms on the left-hand side are then to be rearranged by integration by parts so that in each term \(\eta\) appears as a factor under the integral sign.

With indefinite integration this gives us
\begin{gather*}
\int\eta\left(a_nv-\frac{d(a_{n-1}v)}{dx}+\frac{d^2(a_{n-2}v)}{dx^2}-\frac{d^3(a_{n-3}v)}{dx^3}+\Wcdots{3}\right)dx\\
+\eta\left(a_{n-1}v-\frac{d(a_{n-2}v)}{dx}+\Wcdots{3}\right)+\frac{d\eta}{dx}\left(a_{n-2}v-\frac{d(a_{n-3}v)}{dx}+\Wcdots{3}\right)\\
\qquad\qquad+\Wcdots{3}+a_0v\,\frac{d^{n-1}\eta}{dx^{n-1}}=\int C(x)v\,dx.
\end{gather*}
If we then take for \(v\) a solution of the differential equation\,\WMark{(\textsuperscript{6})}
\[
a_nv-\frac{d(a_{n-1}v)}{dx}+\frac{d^2(a_{n-2}v)}{dx^2}-\Wcdots{3}+(-1)^n\,\frac{d^n(a_0v)}{dx^n}=0,
\]
the integral on the left drops out. If we denote its \(n\) independent particular solutions by \(v_1, v_2, v_3, \Wcdots{3}, v_n\), we can write \(v\) as \(c_1v_1+c_2v_2+\Wcdots{3}+c_nv_n\) and choose the ratios of the \(c_1, c_2, \Wcdots{3}, c_n\) so that when we integrate between 0 and \(x\), all the coefficients of \(\eta\) and its derivatives but one vanish at the upper limit. In this way we get \(\eta\) and its derivatives expressed by single integrals. As for the properties of these functions, all we have remarked so far is that the functions can be reduced to the solutions of a homogeneous differential equation of \(n^{\text{th}}\) order. If \(\eta\) denotes any solution, then \(\eta+c_1y_1+c_2y_2+c_3y_3+\Wcdots{3}+c_ny_n\) is also a solution, and every other solution is of this form, for the part due to the \(y\) is equal to 0, and the part due\Sic{150} to \(\eta\) is \(=C(x)\). It now follows that the function \(\eta\) passes over into \(\eta+c_1y_1+c_2y_2+c_3y_3+\Wcdots{3}+c_ny_n\) when \(x\) and the coefficients resume their original values.

\begin{center}
7.
\end{center}

Let us now turn to special cases. We found that the integral
\[
\int s^a(1-s)^b(1-xs)^c\,ds,
\]
taken between any two values for which the function under the integral sign becomes zero, must satisfy, as a function of \(x\), a second-order differential equation with coefficients rational in \(x\). This follows because the values into which%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0669}{III}{87}\WHead{R}{87}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0669}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0669}{87}}%
the integral passes when \(x\) goes around one of the points \(0,\ 1,\ \infty\) could be expressed linearly and homogeneously, with constant coefficients, in terms of two of their number. We can easily verify the differential equation by substituting the integral into it. Now if we put the indefinite integral on the left in place of the definite one, we can also carry out the integration without specifying limits; but then the result does not vanish at the limits, and the right-hand side is not equal to zero.

We had
\begin{gather*}
P\begin{pmatrix}0&\infty&1&\\ \alpha&\beta&\gamma&x\\ \alpha'&\beta'&\gamma'&\end{pmatrix}\\
=\mathrm{const.}\;x^{\alpha}(1-x)^{\gamma}\int s^{-\alpha'-\beta'-\gamma'}(1-s)^{-\alpha'-\beta-\gamma}(1-xs)^{-\alpha-\beta'-\gamma}\Sic{151}\,ds,
\end{gather*}
with the integral taken between any two of the values \(0, 1, \infty, x^{-1}\). Let us also set \(\alpha\) and \(\gamma\) equal to zero and write
\[
y=\int s^a(1-s)^b(1-xs)^c\,ds.
\]
The left-hand side of the differential equation then becomes
\[
(1-x)\,\frac{d^2y}{(d\log x)^2}+(a+b+1-(a-c+1)x)\,\frac{dy}{d\log x}+c(1+a)xy.
\]
If for \(y\) we substitute the function
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds,
\]
the expression above becomes a function of \(s\) and \(x\), \(F(s,x)\). Now if \(s\) describes a closed path, \(\eta\) will change, but the new value of \(\eta\) can be expressed linearly and homogeneously in terms of the integral from 0 to \(s\) and integrals between the limits \(0, 1, \infty, x^{-1}\). Now since the latter integrals make the differential expression zero, \(F(s,x)\) can change only by a constant factor when \(s\) describes a closed path; in addition it must vanish at \(s=0,\ 1,\ \infty,\ x^{-1}\) under suitable restrictions on \(a, b, c\). We could use this to determine the expression directly. If we work it out by substituting the integral for \(\eta\), we get
\begin{gather*}
F(s,x)=cx\int s^a(1-s)^b(1-xs)^{c-2}((a+1)(1-xs)(1-s)\\
-(b+1)s(1-xs)-(c-1)s(1-s)x)\,ds=cxs^{a+1}(1-s)^{b+1}(1-xs)^{c-1},
\end{gather*}
provided we choose a zero of the right-hand side as the lower limit.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0670}{III}{88}\WHead{L}{88}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0670}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0670}{88}}%
Thus for the integral
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds
\]
we get the differential equation
\begin{gather*}
(1-x)\,\frac{d^2\eta}{(d\log x)^2}+(a+b+1-(a-c+1)x)\,\frac{d\eta}{d\log x}+c(1+a)x\eta\\
=cxs^{a+1}(1-s)^{b+1}(1-xs)^{c-1}.
\end{gather*}

\begin{center}
8.
\end{center}

Suppose we have a differential equation of the form
\[
f(x)\,\frac{d^2y}{dx^2}+g(x)\,\frac{dy}{dx}+h(x)y=0
\]
and want to try to solve it by a definite integral.

Very often we can do this by starting with the form\,\WMark{(\textsuperscript{7})}
\[
y=\int(x-s)^{\alpha}v\,ds,
\]
where \(v\) is a function of \(s\) alone and the limits are to be independent of \(x\). We substitute the expression into the differential equation and then get under the integral sign
\[
v\Bigl(\alpha(\alpha-1)f(x)(x-s)^{\alpha-2}+\alpha g(x)(x-s)^{\alpha-1}+h(x)(x-s)^{\alpha}\Bigr).
\]
We can now expand \(f(x), g(x), h(x)\) in powers of \((x-s)\), and if the functions \(f, g, h\) are polynomials, we will get only finitely many terms of the form
\[
C\varphi(s)(x-s)^{\alpha+h}v.
\]
By integration by parts we can then raise the exponent of \((x-s)\) as much as we like in each term, so that we get under the integral sign an expression
\[
(x-s)^{\alpha+n}P(v),
\]
where \(P(v)=0\) is a homogeneous linear differential equation for \(v\) that still contains the parameter \(\alpha\) but no longer contains \(x\).

The limits must then be chosen so that the expression taken outside the integral in integrating by parts vanishes at the limits.

If, for example, we put
\[
f(x)=a_0+a_1x+a_2x^2,\quad g(x)=b_0+b_1x,\quad h(x)=c_0,
\]
then the expansion of \(f(x)\) in powers of \((x-s)\) would give only three terms, that of \(g(x)\) only two, and the highest exponent of \((x-s)\) would be \(\alpha\).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0671}{III}{89}\WHead{R}{89}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0671}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0671}{89}}%
We would then get the differential equation for \(v\):
\[
\frac{d^2(vf(s))}{ds^2}+\frac{d}{ds}(v((\alpha-1)f'(s)+g(s)))\Sic{152}+\left(\frac{1}{2}\,\alpha(\alpha-1)f''(s)+\alpha g'(s)+c_0\right)v=0,
\]
and the limits \(s_0\), \(s_1\) in the integral would have to be chosen so that
\[
\mathop{\Bigg|}\limits_{s_0}^{s_1}\alpha(x-s)^{\alpha-1}\cdot vf(s)+(x-s)^{\alpha}\left(\frac{d(vf(s))}{ds}+v((\alpha-1)f'(s)+g(s))\right)
\]
vanishes.

But if, for example, we let the upper limit vary, we would get a nonhomogeneous linear differential equation that the integral
\[
\eta=\int\limits_{s_0}^{s}(x-s)^{\alpha}v\,ds
\]
satisfies.

Apply this procedure to the differential equation for
\[
y=\int\limits_0^1 s^a(1-s)^b(1-xs)^c\,ds
\]
after replacing \(x\) by \(x^{-1}\), and we recover the differential equation derived earlier for
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds.
\]

Let us now apply this line of thought to elliptic integrals of the first kind.

This is what we call the integrals
\[
\frac{1}{2}\int(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}x^{-{}^1\!/_2}\,dx.
\]
If the limits are 0 and 1, the integral is called a complete elliptic integral:
\[
K=\frac{1}{2}\int\limits_0^1(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}x^{-{}^1\!/_2}\,dx.
\]
The differential equation for the complete elliptic integrals is
\[
(1-k^2)\,\frac{d^2K}{(2\,d\log k)^2}-k^2\,\frac{dK}{(2\,d\log k)}-\frac{1}{4}\,k^2K=0.
\]

If we now use this differential equation to derive the one for the integral
\[
u=\int\limits_0^x(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}x^{-{}^1\!/_2}\,dx,
\]
we get%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0672}{III}{90}\WHead{L}{90}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0672}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0672}{90}}%
\[
(1-k^2)\,\frac{d^2u}{(2\,d\log k)^2}-k^2\,\frac{du}{(2\,d\log k)}-\frac{1}{4}\,k^2u=-\frac{1}{2}\,k^2x^{{}^1\!/_2}(1-x)^{{}^1\!/_2}(1-k^2x)^{-{}^3\!/_2}
\]
as the differential equation satisfied by the indefinite elliptic integral.

The general solution is then
\[
u+CK+C'K'.
\]

A great many properties of the complete elliptic integrals were found only by investigating the indefinite integral, and indeed it is a very simple function of the parameter \(x\). The same holds for the more general integral
\[
\eta=\int\limits_0^s s^a(1-s)^b(1-xs)^c\,ds.
\]

It is a much simpler function of \(s\) than of \(x\), and the definite integrals between the limits 0 and 1 or 1 and \(x^{-1}\) then arise when we investigate \(\eta\) as a function of \(s\). The general solution of the differential equation is then
\[
\eta+C\int\limits_0^1+C'\int\limits_1^{1/x}.
\]

The same remarks apply to differential equations that can be solved by definite integrals using the method we have just explained. But we can proceed in a similar way even with equations that cannot be solved by definite integrals.

Take the differential equation
\[
a_0\,\frac{d^ny}{dx^n}+a_1\,\frac{d^{n-1}y}{dx^{n-1}}+\Wcdots{3}+a_ny=0.
\]
If on the left we substitute for \(y\) a function of \(x\) containing a parameter, the right-hand side becomes a function of \(x\) and the parameter, which we denote by \(X\). If we then consider the differential equation
\[
a_0\,\frac{d^n\eta}{dx^n}+a_1\,\frac{d^{n-1}\eta}{dx^{n-1}}+a_2\,\frac{d^{n-2}\eta}{dx^{n-2}}+\Wcdots{3}+a_n\eta=X,
\]
with a suitable choice of \(X\) and of the parameter we will very often find that \(\eta\) is a much simpler function of the parameter than of \(x\). These transcendental functions play a very important role in the theory of these differential equations.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0673}{III}{91}\WHead{R}{91}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0673}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0673}{91}}%
\begin{center}
9.
\end{center}

Let us look a little more closely at the complete elliptic integrals and see how \(K\) and \(K'\) change when \(k^2\) returns to the same value after a circuit around the point 1. \(K\) would then pass over into an integral starting at 0, going around \(k^{-2}\) in the positive direction, and returning to 1; and if we contract the last part of this path of integration onto the segment from 1 to \(k^{-2}\), we get for the new value of \(K\)
\[
\begin{aligned}
&\int\limits_0^1\frac{1}{2}\,x^{-{}^1\!/_2}(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}\,dx\\
-2&\int\limits_1^{k^{-2}}\frac{1}{2}\,x^{-{}^1\!/_2}(1-x)^{-{}^1\!/_2}(1-k^2x)^{-{}^1\!/_2}\,dx=K-2iK'.
\end{aligned}
\]

The integral for \(K'\) does not change at all on this circuit. On a positive circuit of \(k^{-2}\) around zero, \(K\) goes over into \(3K-2iK'\) and \(iK'\) into \(2K-iK'\). A positive circuit around the point \(\infty\), or, what amounts to the same thing, a negative circuit around the points 0, 1, would leave \(K\) unchanged and take \(iK'\) into \(iK'+2K\).

The formulas for how the complete elliptic integrals depend on the modulus \(k^2\) were developed by \textls{Jacobi} in the \textit{Fundamenta nova theoriae functionum ellipticarum}. He took \(q=e^{-\pi\frac{K'}{K}}\) as the variable, but in the differential equation he already introduced the quotient \(K'/K\), that is, the quotient of two particular solutions, as the variable. If we now want to introduce \(K'/K\) as the variable and regard \(k^2\) as a function of it,\WMark{(\textsuperscript{8})} we must ask: How does \(K'/K\) behave when \(k^2\) runs through the values with positive imaginary part?

As \(k^2\) goes from 0 to 1, \(K'/K\) remains real; it becomes \(\infty\) when \(k^2\) is 0 and 0 when \(k'^2=1-k^2=0\), that is, when \(k^2=1\).

Now near \(k^2=0\) we can expand \(K\) in positive integral powers of this quantity and write \(K'\) in the form
\[
-\frac{1}{\pi}K\Sic{153}\log k^2-\frac{2}{\pi}(a_0+a_1k^2+\Wcdots{3}).
\]

From this we see that when \(k^2\) is taken through values with positive imaginary part to \(-k^2\) and then goes to \(-\infty\), \(\dfrac{K'}{K}\) takes values whose imaginary component is always \(-i\). Thus the interval from 0 to \(-\infty\) is mapped to a straight line through the point \(-i\) parallel to the real axis.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0674}{III}{92}\WHead{L}{92}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0674}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0674}{92}}%
Further, \(K\) and \(K'\) change into one another when \(k^2\) and \(1-k^2\) are interchanged. It follows from the series expansion just given that when \(k^2\) goes from 1 to \(\infty\), the imaginary component of \(\frac{K}{K'}\) is constant, namely \(+i\). Thus the values of \(K'/K\) lie on a semicircle of radius \({}^1\!/_2\), centered at \(-\frac{1}{2}i\) and hence tangent to the two straight lines, namely the real axis and its parallel through the point \(-i\). This figure would show us the values that \(K'/K\) takes when \(k^2\) takes values with positive imaginary part. If we add the domain of values of \(K'/K\) corresponding to values with negative imaginary part, which joins the first domain along the line from \(k^2=0\) to \(k^2=1\), the interior of the resulting figure gives us the values \(\frac{K'}{K}\) takes when \(k^2\) runs through the whole plane without, however, crossing either of the intervals \(0, -\infty\) or \(1, \infty\).

We can now also ask what values \(\frac{K'}{K}\) takes when \(k^2\) crosses one of these intervals and so, for example, makes a positive circuit around the point 1. Then \(\frac{K'}{K}\) passes over into \(\frac{K'}{K-2iK'}\), and we need only see what quantities \(\frac{K'}{K-2iK'}\) runs through as \(\frac{K'}{K}\) runs through the first figure. We would then find that this domain of quantities is likewise bounded by a semicircle on the segment \(0, i\) and by three smaller semicircles, one on \(\frac{1}{2}i, i\) and the other two on \(\frac{1}{2}i, \frac{1}{3}i\) and \(\frac{1}{3}i, 0\).

The value \(k^2=0\) would now correspond to the value \(\frac{1}{2}i\), and the value \(k^2=1\) to the value \(\frac{1}{3}i\). More generally, we could determine \(k\) when \(\frac{K'}{K}\) takes values equal to \(\sqrt{-1}\) multiplied by rational numbers, just by examining how the function \(\frac{K'}{K}\) changes when \(k^2\) takes the same value again and again, but by different paths.

If we were to follow the function \(\frac{K'}{K}\) in this way, we would also find that no matter how far we continue the function, \(\frac{K'}{K}\) still takes each value only once as \(k^2\) goes around the points 0, 1, \(\infty\) as often as we like. So the function takes each complex value [with positive real part] only once.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0675}{III}{93}\WHead{R}{93}{III. Lectures on the hypergeometric series.}}%
\Folio{N-0675}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0675}{93}}%
Now if we have a function \(Y\) that becomes discontinuous and many-valued only at 0, 1, \(\infty\), we can substitute \(\varphi(z)\) for \(x\) in this function, where \(k^2=\varphi\left(\frac{K'}{K}\right)\). Then \(Y\) becomes a function of \(z\) that for

\begin{center}
\setlength{\unitlength}{.8pt}
\begin{picture}(340,375)(0,0)
\put(40,3){\line(0,1){368}}
\put(40,350){\line(1,0){297}}
\put(40,190){\line(1,0){297}}
\put(40,30){\line(1,0){297}}
\put(40,270){\arc[-90,90]{80}}
\put(40,310){\arc[-90,90]{40}}
\put(40,256.67){\arc[-90,90]{13.33}}
\put(40,216.67){\arc[-90,90]{26.67}}
\put(40,110){\arc[-90,90]{80}}
\put(40,163.33){\arc[-90,90]{26.67}}
\put(40,123.33){\arc[-90,90]{13.33}}
\put(40,70){\arc[-90,90]{40}}
\put(36,350){\makebox(0,0)[r]{\small\(i\)}}
\put(36,270){\makebox(0,0)[r]{\small\({}^1\!/_2\,i\)}}
\put(36,243.33){\makebox(0,0)[r]{\small\({}^1\!/_3\,i\)}}
\put(36,190){\makebox(0,0)[r]{\small\(\mathit{0}\)}}
\put(36,136.67){\makebox(0,0)[r]{\small\(-{}^1\!/_3\,i\)}}
\put(36,110){\makebox(0,0)[r]{\small\(-{}^1\!/_2\,i\)}}
\put(36,30){\makebox(0,0)[r]{\small\(-i\)}}
\end{picture}

\smallskip
{\footnotesize\textbf{Fig. 6.}}
\end{center}

\noindent each value of \(z\) takes only one definite value. Then if \(x\), for example, goes around zero, \(z\) would pass from one domain into another. Thus we get \(Y\) and arbitrary single-valued functions of \(Y\) as single-valued functions of \(z\) if we substitute \(\varphi(z)\) for \(x\), where \(\varphi\) is the function by which \(k^2\) [is given as a function of \(\frac{K'}{K}\)]. \WMark{(\textsuperscript{9})}

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0676}{III}{94}\WHead{N}{}{}}%
\Folio{N-0676}{Supplements\enspace / \enspace III}{rie-more}{\PrintNumber{N-0676}{94}}%
\begin{center}
\large \RDest{hist-19893}Notes.
\end{center}

\begingroup\small
 Riemann's ideas developed here came into their own only much later, and independently of him. For the hypergeometric series, the first work to consider in this connection is that of H. A. Schwarz, Crelle's J. 75 (Ges. Abh. II, pp. 211 ff., cf. also pp. 353--355 and 363 ff.).

For the development and significance of the theory of circular-arc triangles, triangle functions, elliptic modular functions, and general automorphic functions, we refer to F. Klein's lithographed lectures on the hypergeometric function and on linear differential equations, to his lectures on modular functions and on automorphic functions published jointly with Fricke, and also to Schlesinger's Handbuch der Theorie der linearen Differentialgleichungen. In editing the text we have kept as close as possible to the wording of the notebook.

\noindent\hangindent=2em\hangafter=1 (1) (On page 78.)\enspace Cf. Schwarz, Ges. Abh. II, pp. 353 ff.

\noindent\hangindent=2em\hangafter=1 (2) (On page 80.)\enspace The validity of this claim depends essentially on the assumptions about \(\alpha, \alpha', \beta, \beta', \gamma, \gamma'\). Cf. Schwarz, Ges. Abh. II, pp. 221--233. For further investigations of general circular-arc triangles, see Klein, Math. Ann. 37; Schilling, Math. Ann. 39, 44, 46.

\noindent\hangindent=2em\hangafter=1 (3) (On page 80.)\enspace We have included this section because C. Neumann, in the preface to his lectures on Abelian functions, and Klein, in his work on Riemann's theory of algebraic functions and their integrals, both refer to just such an account from Riemann's lectures.

\noindent\hangindent=2em\hangafter=1 (4) (On page 82.)\enspace See E. Papperitz, Math. Ann. 27. Further references may also be found there.

\noindent\hangindent=2em\hangafter=1 (5) (On page 84.)\enspace The words enclosed in square brackets were added by the editor.

\noindent\hangindent=2em\hangafter=1 (6) (On page 86.)\enspace Cf. Schlesinger, Handbuch I, section 2, chs. 3, 4.

\noindent\hangindent=2em\hangafter=1 (7) (On page 88.)\enspace Cf. Schlesinger, Handbuch II, section 12.

\noindent\hangindent=2em\hangafter=1 (8) (On page 91.)\enspace For the extensive literature on elliptic modular functions, see Klein-Fricke, Modulfunktionen; Schlesinger, Handbuch II, section 13.

\noindent\hangindent=2em\hangafter=1 (9) (On page 93.)\enspace For this theorem see F. Klein, Math. Ann. 14; E. Papperitz, Math. Ann. 34. For the literature on further applications and generalizations of this theorem, see W. Osgood, Encyklop. d. math. Wiss. II B 2, Nos. 27--29.

{\raggedleft W.\hspace*{1.5em}\par}
\endgroup

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-N-0677,level=1]{IV. Mathematical notes A to G}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0677}{IV}{95}\WHead{N}{}{}}%
\Folio{N-0677}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0677}{95}}%
\begin{center}
\RDest{hist-19931}{\Large IV.}

{\large Mathematical notes}

(Extracted from the papers Riemann left).
\end{center}

\begin{center}
\RDest{hist-19939}\textbf{A. On a generalization of the six equations (19) of paper XXXI of the Works, 2nd ed. (XXX of the 1st ed.).}

{\small (From file No. 19, folder \(19_5\), d) and folder \(19_5\), b), sheets 4--6; file No. 25, sheets 1, 24.)}
\end{center}

Writing an Abelian function for \(p = 3\) in the form
\[
\sqrt{\alpha x + \alpha' x' + \alpha'' x''}, \quad \text{where} \quad \alpha\,\alpha'\alpha'' = 1,
\]
Riemann takes the 6 ratios
\[
\alpha : \beta : \gamma : \delta, \quad \alpha' : \beta' : \gamma' : \delta'
\]
of the coefficients of 4 Abelian functions
\begin{gather*}
\sqrt{\alpha x + \alpha' x' + \alpha'' x''}, \quad \sqrt{\beta x + \beta' x' + \beta'' x''}, \quad \sqrt{\gamma x + \gamma' x' + \gamma'' x''},\\
\sqrt{\delta x + \delta' x' + \delta'' x''}
\end{gather*}
as class moduli, and sets the following problem for the 6 pairs of Abelian functions in a “group”:

“Given arbitrary quantities \(a, b, c, d;\ a', b', c', d';\ a'', b'', c'', d''\), find the solutions of the 6 equations
\begin{align*}
\alpha a + \beta b + \gamma c + \delta d &= 0, & \frac{a}{\alpha} + \frac{b}{\beta} + \frac{c}{\gamma} + \frac{d}{\delta} &= 0; \tag*{(1)}\\
\alpha' a' + \beta' b' + \gamma' c' + \delta' d' &= 0, & \frac{a'}{\alpha'} + \frac{b'}{\beta'} + \frac{c'}{\gamma'} + \frac{d'}{\delta'} &= 0; \tag*{(2)}\\
\alpha\alpha' a'' + \beta\beta' b'' + \gamma\gamma' c'' + \delta\delta' d'' &= 0, & \frac{a''}{\alpha\alpha'} + \frac{b''}{\beta\beta'} + \frac{c''}{\gamma\gamma'} + \frac{d''}{\delta\delta'} &= 0; \tag*{(3)}
\end{align*}
that is, determine the systems of values of the 6 quantities
\[
\frac{\beta}{\alpha}, \frac{\gamma}{\alpha}, \frac{\delta}{\alpha}; \quad \frac{\beta'}{\alpha'}, \frac{\gamma'}{\alpha'}, \frac{\delta'}{\alpha'}
\]
that satisfy them.

The problem has 6 systems of solutions. To find them, introduce the notation:%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0678}{IV}{96}\WHead{L}{96}{IV. Mathematical notes.}}%
\Folio{N-0678}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0678}{96}}%
\begin{gather*}
(\beta a'b'' - \alpha a''b')\left(\frac{a'b''}{\beta} - \frac{a''b'}{\alpha}\right) \equiv a'^2b''^2 + a''^2b'^2 - a'a''b'b''\left(\frac{\alpha}{\beta} + \frac{\beta}{\alpha}\right)\\
= (ab) = (ba), \quad \text{etc.}.
\end{gather*}
Eliminating \(\alpha', \beta', \gamma', \delta'\) from (2), (3) then gives:
\[
\begin{aligned}
&\phantom{{}+{}}(ab)(cd)[(ab) + (cd) - (ad) - (bc) - (ac) - (bd)]\\
&+ (ac)(bd)[(ac) + (bd) - (ad) - (bc) - (ab) - (cd)]\\
&+ (ad)(bc)[(ad) + (bc) - (ac) - (bd) - (ab) - (cd)]\\
&+ (ab)(ac)(ad) + (ba)(bc)(bd) + (ca)(cb)(cd) + (da)(db)(dc) = 0.
\end{aligned}
\tag*{(4)}
\]
Equations (1) give
\begin{align*}
&a^2 + d^2 + ad\left(\frac{\alpha}{\delta} + \frac{\delta}{\alpha}\right) \equiv b^2 + c^2 + bc\left(\frac{\beta}{\gamma} + \frac{\gamma}{\beta}\right) = r,\\
&a^2 + c^2 + ac\left(\frac{\alpha}{\gamma} + \frac{\gamma}{\alpha}\right) \equiv b^2 + d^2 + bd\left(\frac{\beta}{\delta} + \frac{\delta}{\beta}\right) = s,\\
&a^2 + b^2 + ab\left(\frac{\alpha}{\beta} + \frac{\beta}{\alpha}\right) \equiv c^2 + d^2 + cd\left(\frac{\gamma}{\delta} + \frac{\delta}{\gamma}\right) = t.
\end{align*}

If we take \(r, s, t\) as the unknowns in place of \(\alpha : \beta : \gamma : \delta\), it follows from (1) that
\[
r + s + t = a^2 + b^2 + c^2 + d^2; \tag*{(5)}
\]
and from the identity
\[
l^2 + m^2 + n^2 - lmn - 4 = 0
\]
among
\[
l = \frac{\beta}{\gamma} + \frac{\gamma}{\beta}, \quad m = \frac{\gamma}{\alpha} + \frac{\alpha}{\gamma}, \quad n = \frac{\alpha}{\beta} + \frac{\beta}{\alpha}
\]
it follows, with the help of (5), that
\[
\begin{aligned}
&rst - s(a^2 - b^2)(c^2 - d^2) - t(a^2 - c^2)(b^2 - d^2) - a^2d^2(a^2 + d^2)\\
&\qquad - b^2c^2(b^2 + c^2) + b^2c^2d^2 + a^2c^2d^2 + a^2b^2d^2 + a^2b^2c^2 = 0.
\end{aligned}
\tag*{(6)}
\]

Since (4), when expanded, contains \(r \cdot s \cdot t\) as its only term of degree 3, we get from (4), with the help of (6), an equation of degree 2 in \(r, s, t\); thus 6 systems of values of \(r, s, t\) satisfy this equation and (5), (6); and each of these corresponds to 2 mutually reciprocal systems of values of the quantities \(\frac{\beta}{\alpha}, \frac{\gamma}{\alpha}, \frac{\delta}{\alpha};\ \frac{\beta'}{\alpha'}, \frac{\gamma'}{\alpha'}, \frac{\delta'}{\alpha'}\).”

To get (4), put
\[
\beta a'b'' - \alpha a''b' = (AB) = -(BA), \quad \frac{a'b''}{\beta} - \frac{a''b'}{\alpha} = (A_1B_1) = -(B_1A_1),
\]

\begin{flalign*}
\text{where} && (AB)(A_1B_1) &= (ab), &&.
\end{flalign*}
Then from (2), (3) we get
\[
\beta'(AB) + \gamma'(AC) + \delta'(AD) = 0, \quad \frac{(A_1B_1)}{\beta'} + \frac{(A_1C_1)}{\gamma'} + \frac{(A_1D_1)}{\delta'} = 0,
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0679}{IV}{97}\WHead{R}{97}{IV. Mathematical notes.}\WSig{\textsc{Riemann}'s collected mathematical works. Supplements.}{7}}%
\Folio{N-0679}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0679}{97}}%
\noindent so that
\[
(ad) - (ab) - (ac) = \frac{\beta'}{\gamma'}(AB)(A_1C_1) + \frac{\gamma'}{\beta'}(AC)(A_1B_1); \quad \text{etc.}
\]

If we put
\begin{gather*}
(ad) - (ab) - (ac) = l',\ (bd) - (ba) - (bc) = m',\ (cd) - (ca) - (cb) = n',\\
(AB)(A_1C_1) = \lambda,\ (AC)(A_1B_1) = \lambda';\ (BC)(B_1A_1) = \mu,\ (BA)(B_1C_1) = \mu';\\
(CA)(C_1B_1) = \nu,\ (CB)(C_1A_1) = \nu',
\end{gather*}
so that
\[
\lambda'\mu'\nu' = \lambda\mu\nu = -(ab)(ac)(bc),
\]
and consider the 3 equations
\[
l' = \lambda\frac{\beta'}{\gamma'} + \lambda'\frac{\gamma'}{\beta'}, \quad m' = \mu\frac{\gamma'}{\alpha'} + \mu'\frac{\alpha'}{\gamma'}, \quad n' = \nu\frac{\alpha'}{\beta'} + \nu'\frac{\beta'}{\alpha'},
\]
we have the identity
\[
l'm'n' - \lambda\mu\nu\left(\frac{l'^2}{\lambda\lambda'} + \frac{m'^2}{\mu\mu'} + \frac{n'^2}{\nu\nu'} - 4\right) = 0,
\]
hence
\begin{gather*}
[(ad) - (ab) - (ac)][(bd) - (ba) - (bc)][(cd) - (ca) - (cb)] - 4(ab)(ac)(bc)\\
+ (bc)[(ad) - (ab) - (ac)]^2 + (ca)[(bd) - (ba) - (bc)]^2\\
+ (ab)[(cd) - (ca) - (cb)]^2\Sic{154} = 0,
\end{gather*}
which agrees with equation (4). \hfill N.

\begin{center}
\RDest{hist-20069}\textbf{B. Conditions on the class moduli for \(\boldsymbol{p = 3}\) for reduction to the case \(\boldsymbol{p = 2}\).}

{\small (From file No. 19, folder \(19_5\), b), sheet 30; file No. 25, leaf 18.)}
\end{center}

“The necessary and sufficient condition for the two members of every one of the 6 pairs of Abelian functions in \textit{one} group to become equal (and consequently for the 6-fold periodic theta series to be reducible to 4-fold periodic ones) is that a linear equation hold between three members of different pairs in a group” [i.e., that three bitangents of the curve of order 4 with odd characteristics whose sum is even meet at a point].

[Depending on the group, we have the following possibilities for the moduli:]

\noindent\begin{tabular}{@{}r@{\quad}l@{\quad}c@{\ }c@{\ }c@{\ }c@{\ }c@{}}
“(1) & \((\alpha, \beta, \gamma) = 0\colon\ \alpha'' = \beta'' = \gamma'' = 0;\) & in & all & 32 & similar & cases.\\
(2) & \(\alpha = \beta\colon\ \alpha'\beta' = \alpha''\beta'';\) & ” & ” & 18 & ” & ”\\[1ex]
(3) & \multicolumn{6}{l}{\(\displaystyle \frac{\alpha + \frac{1}{\alpha} - \beta - \frac{1}{\beta}}{\alpha' + \frac{1}{\alpha'} - \beta' - \frac{1}{\beta'}} = \frac{\alpha + \frac{1}{\alpha} - \gamma - \frac{1}{\gamma}}{\alpha' + \frac{1}{\alpha'} - \gamma' - \frac{1}{\gamma'}}\colon\ \alpha'' = \beta'' = \gamma'' = 1;\)}\\[1ex]
 & \multicolumn{6}{c}{in all 6 similar cases.}
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0680}{IV}{98}\WHead{L}{98}{IV. Mathematical notes.}}%
\Folio{N-0680}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0680}{98}}%
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
(4) & \(\alpha = \beta,\ \alpha' = \beta',\ \alpha'' = \beta'';\)\quad in all 6 similar cases.\\
(5) & \(\alpha = \alpha' = \beta = \beta' = \gamma = \gamma' = 1;\)\quad 1 case.
\end{tabular}

If we interchange the half-group we start from with the one found last, (3) goes over into (4), and (1), (2), (5) go over into themselves.”

On this last point, \(19_5\), b), 30 contains a few more calculations.

{\small (Cf. Roch, in Crelle's Journal, vol. 66, p. 111; also Cayley in Crelle's J. 94, pp. 107 ff. (Werke XII, pp. 87 ff.), F. Klein in Math. Ann. vol. 36, pp. 59 ff.) \hfill N.\par}

\begin{center}
\RDest{hist-20101}\textbf{C. Riemann's theta formula.}

{\small (From file No. 19, folder \(19_5\), d); No. 25, sheet 17; indications in No. 19, folder \(19_5\), b), sheets 33, 34; No. 25, sheets 10, 16.)}
\end{center}

The formula Prym calls the “Riemann theta formula” (“Untersuchungen über die Riemannsche Thetaformel etc.” Leipzig, Teubner 1882, and Crelle's J. vol. 93) is found in the following form:
\begin{multline*}
\sum_{\varepsilon}\sum_{\varepsilon'}(-1)^{\sum(\varepsilon_\nu\eta'_\nu + \varepsilon'_\nu\eta_\nu)}\,\vartheta\left({x_\nu}' + {\varepsilon_\nu}'\frac{\pi i}{2} + \sum\varepsilon_\mu\frac{a_{\mu,\nu}}{2}\right)e^{\sum\varepsilon_\nu x'_\nu + \sum\varepsilon_\mu\varepsilon_\nu\frac{a_{\mu,\nu}}{4}}\\
\shoveright{\times({y_\nu}')\cdot({z_\nu}')\cdot({t_\nu}')}\\
= 2^p\cdot\vartheta\left(x_\nu + {\eta_\nu}'\frac{\pi i}{2} + \sum\eta_\mu\frac{a_{\mu,\nu}}{2}\right)e^{\sum\eta_\nu x_\nu + \sum\eta_\mu\eta_\nu\frac{a_{\mu,\nu}}{4}}\cdot(y_\nu)\cdot(z_\nu)\cdot(t_\nu),
\end{multline*}
where
\begin{align*}
2{x_\nu}' &= x_\nu + y_\nu + z_\nu + t_\nu, & 2{y_\nu}' &= x_\nu + y_\nu - z_\nu - t_\nu,\\
2{z_\nu}' &= x_\nu - y_\nu + z_\nu - t_\nu, & 2{t_\nu}' &= x_\nu - y_\nu - z_\nu + t_\nu.
\end{align*}

The only difference is that in both places we find
\begin{gather*}
\sum{\varepsilon_\nu}^2\frac{a_{\nu,\nu}}{4} \quad \text{instead of} \quad \sum\varepsilon_\mu\varepsilon_\nu\frac{a_{\mu,\nu}}{4},\\
\sum{\eta_\nu}^2\frac{a_{\nu,\nu}}{4} \quad \text{instead of} \quad \sum\eta_\mu\eta_\nu\frac{a_{\mu,\nu}}{4}.
\end{gather*}

From here Riemann proceeds by making the substitutions
\begin{align*}
x_\nu &= 2{s_\nu}' + s_\nu, & y_\nu &= s_\nu + {m_\nu}'\frac{\pi i}{2} + \sum m_\mu\frac{a_{\mu,\nu}}{2}\cdot\\
z_\nu &= s_\nu + {n_\nu}'\frac{\pi i}{2} + \sum n_\mu\frac{a_{\mu,\nu}}{2}, & t_\nu &= s_\nu - ({m_\nu}' + {n_\nu}')\frac{\pi i}{2} - \sum(m_\mu + n_\mu)\frac{a_{\mu,\nu}}{2}
\end{align*}
(cf. also Prym, Acta Math. III, formula (\(\mathrm{R}''\))) and goes on to addition formulas for zero values. \hfill N.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0681}{IV}{99}\WHead{R}{99}{IV. Mathematical notes.}\WSig{}{7*}}%
\Folio{N-0681}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0681}{99}}%
\begin{center}
\RDest{hist-20137}\textbf{D. Integrals of simple total differentials of the first kind with respect to an algebraic surface.}

{\small (From file No. 19, folder \(19_5\), d); No. 26, sheet 1.)}
\end{center}

In a few places in the papers (no. \(19_5\), b), sheets 44, 45; no. 25, sheets 27, 30), integrals of the first kind are constructed for a complete \textit{curve of intersection} of two algebraic surfaces, or for the curve arising from \(q\) equations in \(q+1\) variables; there are also counts giving the number of branch points.

We likewise already find (no. 25, sheet 27) the \textit{concept of a double integral of the first kind belonging to an algebraic surface \(F=0\)}, with normalization for both the nonhomogeneous and the homogeneous form of the equation \(F=0\). Only isolated double points of the surface are considered here, however, and it is mistakenly assumed that the numerator function \(\varphi\) of the differential expression must vanish at these double points. Similarly (no. \(19_5\), b)) for the \(m\)-fold integral of the first kind for an algebraic equation in \(m+1\) variables.

Riemann conceived of a \textit{total simple differential of the first kind for an algebraic surface} and pursued the concept in several calculations.

For the nonhomogeneous form of the equation
\[
F(\overset{m}{x},\overset{n}{y},\overset{r}{z})=0
\]
we find the formulas (no. \(19_5\), d)):
\[
du=\frac{\xi\,dy-\eta\,dx}{F'(z)}=\frac{\eta\,dz-\zeta\,dy}{F'(x)}=\frac{\zeta\,dx-\xi\,dz}{F'(y)},
\]
where \(\xi=\xi(\overset{m-1}{x},\ \overset{n-2}{y},\ \overset{r-2}{z})\) etc., and
\[
\xi F'(x)+\eta F'(y)+\zeta F'(z)=F\cdot\varphi(\overset{m-2}{x},\ \overset{n-2}{y},\ \overset{r-2}{z});
\]
and from the condition of integrability:
\begin{gather*}
\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}+\frac{\partial\zeta}{\partial z}=\varphi,\\
\xi F'(x)+\eta F'(y)+\zeta F'(z)=F\cdot\Bigl(\frac{\partial\xi}{\partial x}+\frac{\partial\eta}{\partial y}+\frac{\partial\zeta}{\partial z}\Bigr)\cdot.
\end{gather*}

From the homogeneous form of
\[
F(x,\overset{n}{y},z)=0,
\]
namely
\[
t^nF\Bigl(\frac{x}{t},\frac{y}{t},\frac{z}{t}\Bigr)\equiv f(x,\overset{n}{y},z,t),
\]%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0682}{IV}{100}\WHead{L}{100}{IV. Mathematical notes.}}%
\Folio{N-0682}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0682}{100}}%
we derive
\[
du=\frac{\xi'\,dy-\eta'\,dx}{f'(z)}=\Wcdots{3},\quad \xi',\eta',\zeta'\ \text{homogeneous of degree}\ n-2;
\]
from the behavior at \(t=0\) we then get
\[
\xi'=-\psi_4x+\psi_1t,\quad \eta'=-\psi_4y+\psi_2t,\quad \zeta'=-\psi_4z+\psi_3t,
\]
and hence the form of the above \(\xi\), \(\eta\), \(\zeta\) for the equation \(F(x,\overset{n}{y},z)=0\):
\[
\xi=-\psi_4x+\psi_1,\quad \eta=-\psi_4y+\psi_2,\quad \zeta=-\psi_4z+\psi_3,
\]
where \(\psi_1,\psi_2,\psi_3,\psi_4\) are then of degree \(n-3\) in \(x,y,z\). Further, the formulas:
\begin{gather*}
\psi_1f'(x)+\psi_2f'(y)+\psi_3f'(z)+\psi_4f'(t)=f\cdot\varphi,\\
\varphi=\frac{\partial\psi_1}{\partial x}+\frac{\partial\psi_2}{\partial y}+\frac{\partial\psi_3}{\partial z}+\frac{\partial\psi_4}{\partial t}\cdot.
\end{gather*}
Also attempts to count constants to find the number of conditions these relations impose. Then (ibid. and no. 26, sheet 1) an application to the conditions for exact differentials, for an equation
\[
F(x_1,{\overset{n}{x}}_2,\Wcdots{3},x_m)=0
\]
with more than 2 independent variables.

Finally, as an application (no. 26, sheet 1), a surface
\[
F(t,y,z)=0
\]
is calculated whose points correspond to pairs of points on a curve with \(p=2\), by means of
\begin{gather*}
s_1{}^2=f({\overset{6}{x}}_1),\quad s_2{}^2=f({\overset{6}{x}}_2),\\
t=s_1+s_2,\quad y=x_1+x_2,\quad z=x_1x_2;
\end{gather*}
and for this surface the two sums of integrals \(u_1\), \(u_2\) in the inversion problem are given as the corresponding integrals of the first kind of total differentials.

{\small (Cf. Picard in Journ. de Math., ser. IV, vol. 1, 1885.)\hfill N.}

\begin{center}
\RDest{hist-20216}\textbf{E. The periods of the hyperelliptic integrals of the first kind as functions of a branch point.}

{\small (File No. 4.)}
\end{center}

Let the values of the function \(s=\sqrt{(z-\alpha)(z-\beta)(z-\gamma)(z-\delta)(z-x)}\) be spread out over the doubly covered \(z\)-plane so that the two sheets are joined along the branch cuts \(\alpha\beta\), \(\gamma\delta\), and \(x\infty\). If \(w\) is then an integral of the first kind belonging to the surface,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0683}{IV}{101}\WHead{R}{101}{IV. Mathematical notes.}}%
\Folio{N-0683}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0683}{101}}%
\[
y_1=2\int\limits_{\infty}^{\alpha}dw,\quad y_2=2\int\limits_{\alpha}^{\beta}dw,\quad y_3=2\int\limits_{\gamma}^{\delta}dw,\quad y_4=2\int\limits_{\delta}^{x}dw
\tag*{(1)}
\]
are its periods. The integrals are to be taken on the first sheet, on the upper side of the branch cut.

If then one further puts
\[
u=\int\limits_{\beta}^{\gamma}dw,\quad v=\int\limits_{x}^{\infty}dw,
\tag*{(2)}
\]
\begin{center}
\setlength{\unitlength}{1.15pt}
\begin{picture}(290,212)(0,-2)
\put(29,203.8){\makebox(0,0){$\infty$}}
\put(78.3,204.8){\makebox(0,0){$\alpha$}}
\put(116,206){\makebox(0,0){$\beta$}}
\put(158.6,206){\makebox(0,0){$\gamma$}}
\put(195.7,206){\makebox(0,0){$\delta$}}
\put(230,206){\makebox(0,0){$x$}}
\Line(11,201)(74.3,201)
\qbezier(74.3,201)(75.5,203.6)(76.7,201)
\Line(76.7,201)(111.6,201)
\Line(76.7,199.9)(111.6,199.9)
\qbezier(111.6,201)(112.9,203.6)(114.2,201)
\Line(114.2,201)(155,201)
\qbezier(155,201)(156.3,203.6)(157.6,201)
\Line(157.6,201)(193.6,201)
\Line(157.6,199.9)(193.6,199.9)
\qbezier(193.6,201)(194.9,203.6)(196.2,201)
\Line(196.2,201)(224,201)
\qbezier(224,201)(225.3,203.6)(226.6,201)
\Line(226.6,201)(289,201)
\Line(226.6,199.9)(283.6,199.9)
\put(8.6,154.5){\makebox(0,0){$(\delta)$}}
\put(30.7,155.2){\makebox(0,0){$\infty$}}
\put(76.4,157.3){\makebox(0,0){$\alpha$}}
\Line(75.7,153.6)(112.1,153.6)
\put(116,158){\makebox(0,0){$\beta$}}
\put(157.9,158.6){\makebox(0,0){$\gamma$}}
\Line(155.4,154.3)(190,154.3)
\qbezier(155.4,154.3)(172,166)(190,154.3)
\put(196.4,159.3){\makebox(0,0){$\delta$}}
\qbezier(190,154.3)(208,167)(228.6,156.4)
\qbezier(190,154.3)(209,148.5)(228.6,154.3)
\qbezier(228.6,156.4)(230.4,155.4)(228.6,154.3)
\Line(191.4,152.9)(193.3,151.9)
\Line(195.1,151)(197,150.3)
\Line(198.8,149.6)(200.7,149.1)
\Line(202.6,148.6)(204.4,148.3)
\Line(206.3,148)(208.1,147.9)
\Line(210,147.9)(211.9,148)
\Line(213.7,148.2)(215.6,148.5)
\Line(217.4,148.9)(219.3,149.4)
\Line(221.2,150)(223,150.8)
\Line(224.9,151.6)(226.7,152.5)
\put(231.4,160){\makebox(0,0){$x$}}
\Line(229.3,155.7)(288.6,155.7)
\put(9.3,109.5){\makebox(0,0){$(\gamma)$}}
\put(32.1,109){\makebox(0,0){$\infty$}}
\put(77.7,112.8){\makebox(0,0){$\alpha$}}
\Line(75.9,108.9)(111.7,108.9)
\put(115.1,113.6){\makebox(0,0){$\beta$}}
\put(154,111.3){\makebox(0,0){$\gamma$}}
\Line(156.1,110.3)(194,110.3)
\put(197.9,111.3){\makebox(0,0){$\delta$}}
\qbezier(194,110.3)(172,121)(151.9,117)
\qbezier(151.9,117)(145,115)(147.8,108.5)
\qbezier(147.8,108.5)(152,101)(170.8,98)
\qbezier(170.8,98)(187,94)(202.4,96.9)
\qbezier(202.4,96.9)(222,101)(227.7,111)
\qbezier(194,110.3)(176.9,100.3)(156.6,109.6)
\put(153.2,111.3){\arc[20,45]{3.8}}
\put(153.2,111.3){\arc[70,95]{3.8}}
\put(153.2,111.3){\arc[120,145]{3.8}}
\put(153.2,111.3){\arc[170,195]{3.8}}
\put(153.2,111.3){\arc[220,245]{3.8}}
\multiput(156.1,108)(2.94,-0.84){5}{\Line(0,0)(1.76,-0.5)}
\multiput(170.8,103.8)(3.01,-0.27){7}{\Line(0,0)(1.81,-0.16)}
\multiput(191.9,101.9)(3.15,0.48){6}{\Line(0,0)(1.89,0.29)}
\multiput(210.8,104.8)(3.17,1.6){3}{\Line(0,0)(1.9,0.96)}
\Line(220.3,109.6)(221.5,111.7)
\Line(222.4,113.3)(223.7,114.4)
\Line(225.3,114.4)(226.6,113.3)
\multiput(150.6,108.6)(2.53,-1.77){3}{\Line(0,0)(1.52,-1.06)}
\multiput(158.2,103.3)(3.15,-0.73){4}{\Line(0,0)(1.89,-0.44)}
\multiput(170.8,100.4)(3.01,-0.24){7}{\Line(0,0)(1.81,-0.15)}
\multiput(191.9,98.7)(3,0.43){7}{\Line(0,0)(1.8,0.26)}
\multiput(212.9,101.7)(2.38,1.45){4}{\Line(0,0)(1.43,0.87)}
\Line(222.4,107.5)(223.4,109.6)
\put(231.9,114.9){\makebox(0,0){$x$}}
\Line(226,111.2)(288.2,111.2)
\put(10,64.5){\makebox(0,0){$(\beta)$}}
\put(32,64){\makebox(0,0){$\infty$}}
\put(77.2,67.8){\makebox(0,0){$\alpha$}}
\Line(76.1,63.5)(111.9,63.5)
\put(115.4,65.9){\makebox(0,0){$\beta$}}
\qbezier(76.1,63.5)(89,71.5)(102.4,63.5)
\qbezier(102.4,63.5)(105,60.5)(108.2,58.6)
\qbezier(107.2,63.5)(106.5,69.5)(111.9,69.4)
\qbezier(111.9,69.4)(125,69.5)(144.5,63.4)
\qbezier(144.5,63.4)(160,57.5)(176.1,59.1)
\qbezier(176.1,59.1)(190,58.5)(192.4,65)
\put(157.2,68.6){\makebox(0,0){$\gamma$}}
\Line(156.1,65)(192.4,65)
\put(195.6,68.6){\makebox(0,0){$\delta$}}
\qbezier(108.5,62)(112,58)(128.7,57.7)
\qbezier(128.7,57.7)(160,55.5)(191.9,57.4)
\qbezier(191.9,57.4)(213,58.5)(219.3,65.7)
\qbezier(219.3,65.7)(221,71.5)(225.6,71.2)
\qbezier(225.6,71.2)(230.5,71)(230,65.7)
\qbezier(230,65.7)(229.6,61.5)(227.7,59.2)
\multiput(109.3,60.4)(2.27,-1.4){3}{\Line(0,0)(1.36,-0.84)}
\multiput(116.1,56.2)(3.15,-0.68){4}{\Line(0,0)(1.89,-0.41)}
\multiput(128.7,53.5)(3.01,-0.23){7}{\Line(0,0)(1.81,-0.14)}
\multiput(149.8,51.9)(3,-0.07){7}{\Line(0,0)(1.8,-0.04)}
\multiput(170.8,51.4)(3.01,0.16){7}{\Line(0,0)(1.81,0.09)}
\multiput(191.9,52.5)(3,0.6){7}{\Line(0,0)(1.8,0.36)}
\multiput(212.9,56.7)(2.65,0.93){4}{\Line(0,0)(1.59,0.56)}
\multiput(108.2,58.3)(2.63,-1.77){3}{\Line(0,0)(1.58,-1.06)}
\multiput(116.1,53)(3.15,-0.8){4}{\Line(0,0)(1.89,-0.48)}
\multiput(128.7,49.8)(3.01,-0.23){7}{\Line(0,0)(1.81,-0.14)}
\multiput(149.8,48.2)(3,-0.04){7}{\Line(0,0)(1.8,-0.03)}
\multiput(170.8,47.9)(3.01,0.2){7}{\Line(0,0)(1.81,0.12)}
\multiput(191.9,49.3)(3,0.67){7}{\Line(0,0)(1.8,0.4)}
\multiput(212.9,54)(2.74,1.18){5}{\Line(0,0)(1.64,0.71)}
\put(232.9,70.4){\makebox(0,0){$x$}}
\Line(225.6,66.5)(288.2,66.5)
\put(10,21){\makebox(0,0){$(\alpha)$}}
\put(33.6,21.4){\makebox(0,0){$\infty$}}
\qbezier(27,18.2)(33,16)(40,17.6)
\qbezier(40,17.6)(47,19)(54.1,17.8)
\qbezier(54.1,17.8)(67,13)(79.4,10.6)
\qbezier(79.4,10.6)(100,5.6)(127.5,3.6)
\qbezier(127.5,3.6)(152,0.5)(175.7,1.6)
\qbezier(175.7,1.6)(203,2.4)(217.8,7)
\qbezier(217.8,7)(229,11)(230.5,17.8)
\qbezier(230.5,17.8)(231,21)(226.9,21.7)
\put(77,20.8){\makebox(0,0){$\alpha$}}
\put(77,20.8){\arc[30,50]{4.6}}
\put(77,20.8){\arc[70,90]{4.6}}
\put(77,20.8){\arc[110,130]{4.6}}
\put(77,20.8){\arc[150,170]{4.6}}
\put(77,20.8){\arc[190,210]{4.6}}
\put(77,20.8){\arc[230,245]{4.6}}
\Line(79,19.4)(112.5,20.6)
\put(115.5,23.9){\makebox(0,0){$\beta$}}
\put(158.8,23.5){\makebox(0,0){$\gamma$}}
\Line(157,20.8)(193.2,20.8)
\put(195.8,23.9){\makebox(0,0){$\delta$}}
\qbezier(79.4,19.3)(95,14.5)(115.5,14.5)
\qbezier(115.5,14.5)(140,12.8)(163.7,13.6)
\qbezier(163.7,13.6)(189,14)(193.2,20.8)
\multiput(78.2,16.6)(3.3,-0.9){4}{\Line(0,0)(1.98,-0.54)}
\multiput(91.4,13)(3.01,-0.3){8}{\Line(0,0)(1.81,-0.18)}
\multiput(115.5,10.6)(3.01,-0.13){8}{\Line(0,0)(1.81,-0.08)}
\multiput(139.6,9.6)(3.01,0.05){8}{\Line(0,0)(1.81,0.03)}
\multiput(163.7,10)(3,0.23){8}{\Line(0,0)(1.8,0.14)}
\multiput(187.7,11.8)(3.02,0.5){6}{\Line(0,0)(1.81,0.3)}
\multiput(205.8,14.8)(2.7,0.75){4}{\Line(0,0)(1.62,0.45)}
\Line(216.6,17.8)(218.8,19.6)
\multiput(74.6,16)(2.4,-1.2){3}{\Line(0,0)(1.44,-0.72)}
\multiput(81.8,12.4)(3.1,-0.6){7}{\Line(0,0)(1.86,-0.36)}
\multiput(103.5,8.2)(3,-0.225){8}{\Line(0,0)(1.8,-0.135)}
\multiput(127.5,6.4)(3.01,-0.125){8}{\Line(0,0)(1.81,-0.075)}
\multiput(151.6,5.4)(3.01,0.05){8}{\Line(0,0)(1.81,0.03)}
\multiput(175.7,5.8)(3.01,0.3){8}{\Line(0,0)(1.81,0.18)}
\multiput(199.8,8.2)(3.12,0.72){5}{\Line(0,0)(1.87,0.43)}
\multiput(215.4,11.8)(2.43,1.4){3}{\Line(0,0)(1.46,0.84)}
\put(224.8,23){\makebox(0,0){$x$}}
\put(225,22.4){\arc[0,20]{4.4}}
\put(225,22.4){\arc[40,60]{4.4}}
\put(225,22.4){\arc[80,100]{4.4}}
\put(225,22.4){\arc[120,140]{4.4}}
\put(225,22.4){\arc[160,180]{4.4}}
\put(225,22.4){\arc[200,220]{4.4}}
\Line(227,22)(287.7,22)
\end{picture}

{\small\textbf{Fig. 7.}}
\end{center}
\noindent then one obtains the relations
\[
\begin{gathered}
y_1+y_2+u+y_3+y_4+v=0\\
y_1-y_2+u-y_3+y_4-v=0
\end{gathered}
\tag*{(3)}
\]
or
\[
\begin{gathered}
u+y_1+y_4=0\\
v+y_2+y_3=0,
\end{gathered}
\tag*{(4)}
\]
by integrating once on the upper side of a line running from \(-\infty\) to \(\alpha\beta\gamma\delta\) and \(+\infty\), and the other time on the lower side of the same line.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0684}{IV}{102}\WHead{L}{102}{IV. Mathematical notes.}}%
\Folio{N-0684}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0684}{102}}%
If we put
\[
w=\int\frac{(z-x)}{s}\,dz,
\tag*{(5)}
\]
then \(\dfrac{dw}{dx}=-\dfrac{1}{2}\displaystyle\int\frac{dz}{s}\) is the second integral of the first kind, with periods \(y_1{}'\), \(y_2{}'\), \(y_3{}'\), \(y_4{}'\), and
\[
y_1y_2{}'-y_2y_1{}'+y_3y_4{}'-y_4y_3{}'=0.
\tag*{(6)}
\]

Now let \(x\) make a positive circuit around each of \(\delta\), \(\gamma\), \(\beta\), \(\alpha\) in turn, with the path of integration for the quantities \(y\) continually moving out of the way of the point \(x\). To find the substitutions that the periods undergo on these circuits, we use (4) to express the integrals along the altered path in terms of the original ones. (In the figure the lines that run on the second sheet are dashed.) This gives
\[
\begin{array}{l@{\ }c@{\ \ }c@{\ \ }c|c|c|c|c}
\multicolumn{4}{c}{} & \multicolumn{1}{c}{\delta} & \multicolumn{1}{c}{\gamma} & \multicolumn{1}{c}{\beta} & \multicolumn{1}{c}{\alpha}\\[1ex]
y_1 & \text{passes} & \text{over} & \text{into} & y_1 & y_1 & y_1 & -y_1-2y_2-2y_3\\
y_2 & \text{”} & \text{”} & \text{”} & y_2 & y_2 & 2y_1+y_2+2y_3 & 2y_1+3y_2+2y_3\\
y_3 & \text{”} & \text{”} & \text{”} & y_3-2y_4 & 3y_3-2y_4 & y_3 & y_3\\
y_4 & \text{”} & \text{”} & \text{”} & y_4 & 2y_3-y_4 & 2y_1+2y_3+y_4 & 2y_1+2y_2+2y_3\\
 & & & & & & & +y_4.
\end{array}
\]

If we now form the 6 combinations \((y_iy_k{}'-y_ky_i{}')=(ik)\), they too undergo homogeneous linear substitutions, as follows:
\[
\begin{array}{c|c|c|c|c}
\multicolumn{1}{c}{} & \multicolumn{1}{c}{\delta} & \multicolumn{1}{c}{\gamma} & \multicolumn{1}{c}{\beta} & \multicolumn{1}{c}{\alpha}\\[1ex]
(12) & (12) & (12) & (12)+2(13) & (12)+2(23)\\
 & & & & +2(13)\\
(43) & (43) & (43) & (43)+2(13) & (43)+2(23)\\
 & & & & +2(13)\Sic{155}\\
(13) & (13)-2(14) & 3(13) & (13) & -(13)-2(23)\\
 & & -2(14) & & \\
(24) & (24) & 2(23) & (24)+2(14)-2(12) & -2(12)+2(23)\Sic{156}\\
 & & -(24) & +2(23)\Sic{157}+2(34) & +2(14)+3(24)+2(34)\\
(14) & (14) & 2(13) & 2(13)+(14) & 2(12)+2(13)\\
 & & -(14) & & -2(24)-(14)-2(34)\\
(23) & (23)-2(24) & 3(23) & 2(13)+(23) & 2(13)+3(23)\\
 & & -2(24) & &.
\end{array}
\]

\RDest{hist-20473}{\small \textls{Note}. The sheet among the papers Riemann left contains only the formulas, with a few slips that have been corrected here, and a smudged pencil sketch from which one can see how he proceeded. The second table, moreover, has gaps.\par}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0685}{IV}{103}\WHead{R}{103}{IV. Mathematical notes.}}%
\Folio{N-0685}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0685}{103}}%
{\small For the subject itself, which was not taken up again independently until the work of \textls{Fuchs}, Crelles J., vol.\,71, and for the literature, cf. \textls{Schlesinger}, Handbuch d. Th. d. linearen Differentialgleichungen, §~246--250. For the connection with Riemann's investigations on Abelian functions, cf. Th. A. F., Art.~25 (Works, p.\,138 (131 in the 1st\,ed.)), and the end of no.~IV, F of these Nachträge.\hfill W.\par}

\begin{center}
\RDest{hist-20481}\textbf{F. On the mapping of the branched surface by an\\ integral of the first kind.}\\[2pt]
{\small (Written communication from Riemann to F. Prym in reply to an oral question.)}
\end{center}

I remarked in my lectures that one can always cut the surface \(T\) along the \(p\) lines \(a\) and \(b\) so that its image \((S)\) in the \(w\)-plane consists of \(p\) sheets, each bounded by two pairs of congruent curves, and has \(2p-2\) simple branch points. This procedure, however, is not always the most convenient and suitable one, e.\,g., as I said, not for the integrals I denote by \(u\)\WMark{*)}\PrintNote{N-0685-1}{103}{\WMark{*)}\, The transcendentally normalized integrals of the first kind.}, and not in your case either. In both these cases one can get a single-sheeted surface \((S)\).

You wish to know, though, what becomes of the above \(p\)-sheeted surface for \(p=2\) in your special case.

This is easiest to see if you attach a congruent neighboring surface to the surface \((S)\). In the figure the two neighboring surfaces are joined along one side of the smaller parallelograms, so that these together form a sheet (drawn in blue). In addition, the surface \((S)\) and the one congruent to it each have another sheet, drawn in red for one and in black for the other. The lines where two surfaces cross have the colors of both.\WMark{**)}\PrintNote{N-0685-2}{103}{\WMark{**)}\, In the figure here, the blue lines are shown dashed and the red ones dash-dotted.}

You will now easily see that if you go around two branch points, one belonging to \((S)\) and one to the neighboring surface, you do not return to the starting point until after three circuits.

So if these two points coincide, we get a point around which the surface winds three times.

Your integral can be viewed as a special case of the integral
\[
w=\int\frac{\varphi(s,z)\,dz}{\dfrac{\partial F}{\partial s}},
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0686}{IV}{104}\WHead{L}{104}{IV. Mathematical notes.}}%
\Folio{N-0686}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0686}{104}}%
\noindent where \(\varphi\) is the square of what is called an Abelian function, i.\,e., it is such that the \(2p-2\) points at which \(\frac{\varphi(s,z)}{\frac{\partial F}{\partial s}}\) becomes infinitely small of the first order coincide in pairs.

In this case we can make these \(p-1\) points common starting and ending points of \(p-1\) pairs of the lines \(a\) and \(b\).

\begin{center}
\setlength{\unitlength}{0.18pt}
\begin{picture}(1350,1650)
\linethickness{0.9pt}
\polygon(25,175)(25,1120)(1035,1625)(1035,680)
\multiput(315,30)(0,54){18}{\Line(0,0)(0,30)}
\multiput(315,72)(0,54){17}{\Line(0,0)(0,3)}
\multiput(1325,535)(0,54){18}{\Line(0,0)(0,30)}
\multiput(1325,577)(0,54){17}{\Line(0,0)(0,3)}
\multiput(315,975)(48,24){21}{\Line(0,0)(26,13)}
\multiput(353,994)(48,24){21}{\Line(0,0)(2,1)}
\multiput(315,30)(48,24){21}{\Line(0,0)(26,13)}
\multiput(353,49)(48,24){21}{\Line(0,0)(2,1)}
\multiput(493,1125)(32.3,-16.4){18}{\Line(0,0)(21.5,-10.9)}
\multiput(1063,835)(-11.3,-34.7){11}{\Line(0,0)(-7.6,-23.1)}
\multiput(942,465)(-32.3,16.4){18}{\Line(0,0)(-21.5,10.9)}
\multiput(372,755)(11.3,34.7){11}{\Line(0,0)(7.6,23.1)}
\multiput(772,983)(-11.3,-34.7){11}{\Line(0,0)(-7.6,-23.1)}
\linethickness{0.5pt}
\multiput(489,899)(26.5,0){7}{\Line(0,0)(17.7,0)}
\Line(489,892)(666,892)
\multiput(759,743)(26.2,0){8}{\Line(0,0)(14,0)}
\multiput(778,743)(26.2,0){7}{\Line(0,0)(2,0)}
\multiput(759,736)(26.2,0){8}{\Line(0,0)(17.5,0)}
\cbezier(593,900)(593,950)(615,969)(645,969)
\cbezier(645,969)(700,969)(821,830)(821,742)
\cbezier(821,736)(821,712)(805,695)(784,695)
\cbezier(784,695)(740,695)(650,820)(638,891)
\multiput(636,900)(1,13.5){2}{\Line(0,0)(0.6,8.1)}
\multiput(638,927)(11,5){2}{\Line(0,0)(6.6,3)}
\multiput(660,937)(12.5,-6){2}{\Line(0,0)(7.5,-3.6)}
\multiput(685,925)(8.33,-8.33){3}{\Line(0,0)(5,-5)}
\multiput(710,900)(8.33,-11.33){3}{\Line(0,0)(5,-6.8)}
\multiput(735,866)(7.33,-11.67){3}{\Line(0,0)(4.4,-7)}
\multiput(757,831)(5.67,-11.67){3}{\Line(0,0)(3.4,-7)}
\multiput(774,796)(5,-14.5){2}{\Line(0,0)(3,-8.7)}
\multiput(784,767)(2,-12){2}{\Line(0,0)(1.2,-7.2)}
\multiput(852,736)(-2,-12){2}{\Line(0,0)(-1.2,-7.2)}
\multiput(848,712)(-7,-11){2}{\Line(0,0)(-4.2,-6.6)}
\multiput(834,690)(-12.5,-7.5){2}{\Line(0,0)(-7.5,-4.5)}
\multiput(809,675)(-12.5,-2){2}{\Line(0,0)(-7.5,-1.2)}
\multiput(784,671)(-12.5,2){2}{\Line(0,0)(-7.5,1.2)}
\multiput(759,675)(-14.5,7.5){2}{\Line(0,0)(-8.7,4.5)}
\multiput(730,690)(-11.67,10.67){3}{\Line(0,0)(-7,6.4)}
\multiput(695,722)(-7.5,11.25){4}{\Line(0,0)(-4.5,6.75)}
\multiput(665,767)(-7.25,12.25){4}{\Line(0,0)(-4.35,7.35)}
\multiput(636,816)(-6.67,13.33){3}{\Line(0,0)(-4,8)}
\multiput(616,856)(-6.5,12){2}{\Line(0,0)(-3.9,7.2)}
\Line(603,880)(601.8,886)
\multiput(556,900)(4.67,20){3}{\Line(0,0)(2.33,10)}
\multiput(559.4,914.4)(4.67,20){3}{\Line(0,0)(0.47,2)}
\multiput(570,960)(10,13){2}{\Line(0,0)(5,6.5)}
\multiput(577.2,969.4)(10,13){2}{\Line(0,0)(1,1.3)}
\multiput(590,986)(15,7.5){2}{\Line(0,0)(7.5,3.75)}
\multiput(600.8,991.4)(15,7.5){2}{\Line(0,0)(1.5,0.75)}
\multiput(620,1001)(15.5,3){2}{\Line(0,0)(7.75,1.5)}
\multiput(631.2,1003.2)(15.5,3){2}{\Line(0,0)(1.55,0.3)}
\multiput(651,1007)(17.5,-3.5){2}{\Line(0,0)(8.75,-1.75)}
\multiput(663.6,1004.5)(17.5,-3.5){2}{\Line(0,0)(1.75,-0.35)}
\multiput(686,1000)(19.5,-9){2}{\Line(0,0)(9.75,-4.5)}
\multiput(700,993.5)(19.5,-9){2}{\Line(0,0)(1.95,-0.9)}
\multiput(725,982)(17.5,-16){2}{\Line(0,0)(8.75,-8)}
\multiput(737.6,970.5)(17.5,-16){2}{\Line(0,0)(1.75,-1.6)}
\multiput(760,950)(10,-13.67){3}{\Line(0,0)(5,-6.83)}
\multiput(767.2,940.2)(10,-13.67){3}{\Line(0,0)(1,-1.37)}
\multiput(790,909)(8.33,-15.33){3}{\Line(0,0)(4.17,-7.67)}
\multiput(796,898)(8.33,-15.33){3}{\Line(0,0)(0.83,-1.53)}
\multiput(815,863)(8.25,-20.25){4}{\Line(0,0)(4.13,-10.13)}
\multiput(820.9,848.4)(8.25,-20.25){4}{\Line(0,0)(0.83,-2.03)}
\multiput(848,782)(2.5,-19.5){2}{\Line(0,0)(1.25,-9.75)}
\multiput(849.8,768)(2.5,-19.5){2}{\Line(0,0)(0.25,-1.95)}
\Line(556,890)(557.5,878)
\Line(558.2,872.7)(558.5,870.3)
\multiput(559,866)(6,-15){2}{\Line(0,0)(3,-7.5)}
\multiput(563.3,855.2)(6,-15){2}{\Line(0,0)(0.6,-1.5)}
\multiput(571,836)(10,-17.5){2}{\Line(0,0)(5,-8.75)}
\multiput(578.2,823.4)(10,-17.5){2}{\Line(0,0)(1,-1.75)}
\multiput(591,801)(12.5,-19.5){2}{\Line(0,0)(6.25,-9.75)}
\multiput(600,787)(12.5,-19.5){2}{\Line(0,0)(1.25,-1.95)}
\multiput(616,762)(14.5,-20){2}{\Line(0,0)(7.25,-10)}
\multiput(626.4,747.6)(14.5,-20){2}{\Line(0,0)(1.45,-2)}
\multiput(645,722)(15,-17.5){2}{\Line(0,0)(7.5,-8.75)}
\multiput(655.8,709.4)(15,-17.5){2}{\Line(0,0)(1.5,-1.75)}
\multiput(675,687)(15,-13.5){2}{\Line(0,0)(7.5,-6.75)}
\multiput(685.8,677.3)(15,-13.5){2}{\Line(0,0)(1.5,-1.35)}
\multiput(705,660)(14.5,-7.5){2}{\Line(0,0)(7.25,-3.75)}
\multiput(715.4,654.6)(14.5,-7.5){2}{\Line(0,0)(1.45,-0.75)}
\Line(734,645)(746.5,645)
\Line(752,645)(754.5,645)
\Line(759,645)(769,651.5)
\Line(773.4,654.4)(775.4,655.7)
\Line(779,658)(783.5,667.5)
\Line(785.5,671.7)(786.4,673.6)
\Line(788,677)(789,689.5)
\Line(789.4,695)(789.6,697.5)
\multiput(790,702)(0,16){2}{\Line(0,0)(0,8)}
\multiput(790,713.5)(0,16){2}{\Line(0,0)(0,1.6)}
\put(168,645){\large\boldmath$S$}
\end{picture}

{\footnotesize\textbf{Fig. 8.}}
\end{center}

The surface that represents the values of \(w\) then becomes a parallelogram whose sides are the images of the \(p^{\text{th}}\) pair \((a,b)\), and from which \(p-1\) parallelograms have been cut out. In each of these, the four vertices are images of one and the same point, at which \(\frac{\varphi}{\frac{\partial F}{\partial s}}\) becomes infinitely small of the second order.

(For \(p=2\) you get a parallelogram with a parallelogram cut out of it.)

It is useful to consider this case when investigating%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0687}{IV}{105}\WHead{R}{105}{IV. Mathematical notes.}}%
\Folio{N-0687}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0687}{105}}%
the differential equations that, for arbitrary \(p\), correspond to the familiar differential equation
\[
k(1-k^2)\frac{\partial^2 K}{\partial k^2}+(1-3k^2)\frac{\partial K}{\partial k}=kK.
\]

\textls{Pisa}, March\,27, 65.\hfill B.~R.

\RDest{hist-20630}{\small \textls{Note}. We first found this communication in draft in file 26 (“Varia”). Mr. F. Prym then kindly supplied the text of the original, which is in his possession, and told us further that Riemann wrote this essay in answer to a question Prym had put to him orally, at a time when Riemann found it hard to speak. The communication also includes a sketch of a figure, which has been slightly altered here, however, for purely technical reasons. On the subject, cf. Th. A. F., Art.~12. Also F. \textls{Klein}, Vorlesungen über Riemannsche Flächen, I, pp.~60--77, with further references.\hfill W.\par}

\begin{center}
\RDest{hist-20632}\textbf{G. On theta functions belonging to special Riemann\\ surfaces.}
\end{center}

In file 19 (“Abelian Functions VI”) and file 25 (“Varia”) of the Göttingen papers, several sheets contain calculations and indications, with little text, dealing with the problem set out below. These are sheets \(4'\), \(5'\), \(6'\) of no.~\(19_5\), d), of which \(4'\) bears the date “Göttingen, October 1862” and \(5'\) the date “Pisa\Sic{158}, January 1865.” Also sheets 4, 10, 29, 31, 32, 33 of file 25. Various special cases are treated, though the notation does not always distinguish them clearly. Nor is there enough text to interpret the final formulas, but they give some idea of the direction in which Riemann was trying to proceed. Riemann's approach, incidentally, also gives an existence proof for the radical functions without using theta functions\WMark{*)}\PrintNote{N-0687-1}{105}{\WMark{*)}\, Cf. note (18) to the lectures published under I in these “Nachträge.”}.

Imagine a branched surface of genus \(p\) given as a system \(P\) of \(p\) parallelograms joined into a whole by \(2p-2\) branch points, and imagine this surface continued beyond \(a_p\) and repeated \(\lambda\) times. The side \(b_p\) then becomes \(\lambda\) times as long, and the sides \(a_\nu\), \(b_\nu\) \((\nu<p)\) are each repeated \(\lambda\) times to give \(a_\nu^{(\alpha)}\), \(b_\nu^{(\alpha)}\) \((\alpha=1,\Wcdots{3},\lambda)\). See the figure, for which sketches are found on the sheets mentioned.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0688}{IV}{106}\WHead{L}{106}{IV. Mathematical notes.}}%
\Folio{N-0688}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0688}{106}}%
The resulting system \(P'\) of \(\lambda(p-1)+1\) parallelograms with \(\lambda(2p-2)\) branch points is of genus \(\lambda(p-1)+1\) and in turn defines a class of algebraic functions. Let \(w_\nu^{(\alpha)}\) be the function of the first kind on \(P'\) whose periodicity modulus at the cross-cut \(a_\nu^{(\alpha)}\) is \(\pi i\)\Sic{159} and whose periodicity modulus at the other cuts \(a\) is 0. Let the modulus of \(w_\nu^{(\alpha)}\) at the cross-cut \(b_{\nu'}^{(\alpha+\beta)}\Sic{160}\), or of \(w_{\nu'}^{(\alpha+\beta)}\Sic{161}\) at \(b_\nu^{(\alpha)}\), be \(c_{\nu,\nu'}^{(\beta)}=c_{\nu',\nu}^{(-\beta)}\). The function with modulus \(\pi i\) at the cross-cut \(a_p\) and modulus 0 at the other cuts \(a\) is \(\frac{1}{\lambda}u_p\), where \(u_\nu\) denotes the function of the first kind of the system \(P\) with modulus \(\pi i\) at \(a_\nu\), modulus 0 at the other cuts \(a\), and modulus \(a_{\nu,\mu}\) at the cut \(b_\mu\Sic{162}\). At the cross-cut \(b_\nu^{(\alpha)}\)

\begin{center}
\small\setlength{\unitlength}{1.22pt}
\begin{picture}(334,110)(0,-15)
\put(0,0){\framebox(334,95){}}
\put(112.6,0){\line(0,1){95}}
\put(223.6,0){\line(0,1){95}}
\put(17,13){\framebox(26,53){}}
\put(28.6,26){\line(0,1){27}}
\put(73.4,32.4){\framebox(21.6,41.2){}}
\put(84.2,42){\line(0,1){16}}
\put(130,14.4){\framebox(25.4,52.6){}}
\put(140,27){\line(0,1){25}}
\put(185,32.4){\framebox(22.6,41.2){}}
\put(196.4,42.6){\line(0,1){16.8}}
\put(239.6,15){\framebox(25.8,52){}}
\put(251,27){\line(0,1){22.4}}
\put(296.4,33){\framebox(21,40.6){}}
\put(307,43){\line(0,1){15}}
\put(-1,49){\makebox(0,0)[r]{$a_p^{(0)}$}}
\put(44,39){\makebox(0,0)[l]{$a_1^{(1)}$}}
\put(30,6.6){\makebox(0,0){$b_1^{(1)}$}}
\put(63,9){\makebox(0,0){$P$}}
\put(96.8,62){\makebox(0,0)[l]{$a_2^{(1)}$}}
\put(84,24){\makebox(0,0){$b_2^{(1)}$}}
\put(111,42){\makebox(0,0)[r]{$a_p^{(1)}$}}
\put(65,-8){\makebox(0,0){$b_p$}}
\put(156.4,36){\makebox(0,0)[l]{$a_1^{(2)}$}}
\put(142,7.2){\makebox(0,0){$b_1^{(2)}$}}
\put(208.6,62){\makebox(0,0)[l]{$a_2^{(2)}$}}
\put(196,24){\makebox(0,0){$b_2^{(2)}$}}
\put(222.6,41){\makebox(0,0)[r]{$a_p^{(2)}$}}
\put(157,-8){\makebox(0,0){$b_p$}}
\put(266.4,37){\makebox(0,0)[l]{$a_1^{(3)}$}}
\put(252,7.5){\makebox(0,0){$b_1^{(3)}$}}
\put(318.4,54){\makebox(0,0)[l]{$a_2^{(3)}\Sic{163}$}}
\put(307,24){\makebox(0,0){$b_2^{(3)}$}}
\put(336,49){\makebox(0,0)[l]{$a_p^{(3)}$}}
\put(257,-8){\makebox(0,0){$b_p$}}
\end{picture}

\smallskip
{\footnotesize\textbf{Fig. 9.}}
\end{center}

\noindent it has modulus \(\frac{1}{\lambda}a_{\nu,p}\), so the modulus of \(w_\nu^{(\alpha)}\) at the cross-cut \(b_p\) is also given by \(\frac{1}{\lambda}a_{\nu,p}\). The modulus of \(\frac{1}{\lambda}u_p\) at this cross-cut is \(\frac{1}{\lambda}a_{p,p}\).

Now since we are to think of the system \(P'\) as closed along \(a_p^{(0)}\) and \(a_p^{(\lambda)}\), it remains unaltered\Sic{164} when the \(\lambda\) parallelograms of the system \(P'\) are cyclically permuted. The periodicity properties give at once:
\[
\sum_{\alpha=1}^{\lambda} w_\nu^{(\alpha)} = u_\nu.
\]

If we take \(\varepsilon\) to be a primitive root of the equation \(\varepsilon^{\lambda}=1\) and put
\[
\sum_{\alpha=1}^{\lambda} w_\nu^{(\alpha)}\,\varepsilon^{\alpha\varkappa} = v_\nu^{(\varkappa)},
\]
it follows that
\[
\lambda w_\nu^{(\alpha)} = u_\nu + \sum_{\varkappa=1}^{\lambda-1} v_\nu^{(\varkappa)}\,\varepsilon^{-\alpha\varkappa}.
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0689}{IV}{107}\WHead{R}{107}{IV. Mathematical notes.}}%
\Folio{N-0689}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0689}{107}}%
\noindent The \(dv_\nu^{(\varkappa)}\) then have the property that at corresponding places on the first, second, etc., systems \(P\) they are in the ratios \(\varepsilon^{\varkappa}:\varepsilon^{2\varkappa}:\varepsilon^{3\varkappa}\) etc.

The periods of the \(v_\nu^{(\varkappa)}\) at the cuts \(a_\mu^{(\alpha)}\) are zero if \(\nu\) differs from \(\mu\), and equal to \(\pi i\,\varepsilon^{\alpha\varkappa}\) if \(\mu=\nu\). If we also put
\[
\sum_{\alpha=1}^{\lambda} c_{\nu',\nu}^{(\alpha)}\,\varepsilon^{\alpha\varkappa} = b_{\nu,\nu'}^{(\varkappa)}\Sic{165},
\]
the period of \(v_\nu^{(\varkappa)}\) at the cut \(b_{\nu'}^{(\beta)}\) is given by \(\varepsilon^{\beta\varkappa}\,b_{\nu,\nu'}^{(\varkappa)}\).

Next come various approaches and calculations showing that Riemann used the periods of the quantities \(w_\nu^{(\alpha)}\) to form theta series, which he denotes by \(\varOmega\), and likewise used the periods of the \(v_\nu^{(\varkappa)}\) and those of the \(u_\nu\). He then investigated how these three kinds of theta functions behave when simple integrals are introduced as their arguments, and how the three kinds are related to one another. But no definite result can be made out.

Other leaves contain approaches in which the system \(P\) is first repeated once beyond the line \(a_p\), and the whole resulting system is then repeated \(\lambda\) times beyond \(b_p\). There are calculations suggesting that Riemann used integrals analogous to \(\int d\log\vartheta\) and \(\int\log\vartheta\,du\) to investigate the vanishing of these theta functions on the system \(P'\). A more detailed discussion concerns \(\lambda=2\), that is, a single repetition of the original surface. It too bears the date “Göttingen, October 1862.”

Here he forms \(\vartheta(v_1-e_1, v_2-e_2, \Wcdots{3}, v_{p-1}-e_{p-1})\) and then the integrals \(\int d\log\vartheta\), \(\int\log\vartheta\,du_\nu\), \(\int\log\vartheta\,dv_\nu\). If the values of \(v_\nu\) at the \(2p-2\) places where \(\vartheta=0\) are denoted by \(\beta_\nu^{(\mu)}(\mu=1,\Wcdots{3},2p-2,\ \nu=1\Sic{166},\Wcdots{3},p-1)\), and those of \(u_\nu\) correspondingly by \(\alpha_\nu^{(\mu)}(\nu=1,\Wcdots{3},p)\), he gets:
\begin{align*}
&\sum_{\mu=1}^{2p-2}\alpha_\nu^{(\mu)} = (h'_\nu-h_\nu)\pi i + \sum_{1}^{p} a_{\nu,\mu}(g'_\mu-g_\mu) - 2a_{\nu,p}g_p,\\
&\frac{1}{2}\sum_{1}^{2p-2}\beta_\nu^{(\mu)} + \frac{h_\nu+h'_\nu}{2}\pi i + \sum_{\mu=1}^{p}\frac{g_\mu+g'_\mu}{2}\,b_{\nu,\mu} = r_\nu, \tag*{(A)}\\
&\sum_{1}^{2p-2}\alpha_p^{(\mu)} = h_p\pi i + \sum_{\mu=1}^{p-1}a_{p,\mu}(g'_\mu-g_\mu).
\end{align*}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0690}{IV}{108}\WHead{L}{108}{IV. Mathematical notes.}}%
\Folio{N-0690}{Supplements\enspace / \enspace IV}{rie-more}{\PrintNumber{N-0690}{108}}%
\noindent There is also the following note:
\[
\begin{array}{@{}l@{\ }c@{}}
\text{if \(\vartheta\) \ is even \ \(h_p\equiv 0\ \mathrm{mod}\ 2\) \ to be prefixed} & \begin{smallmatrix}1\\1\end{smallmatrix}\\[2ex]
\text{if \(\vartheta\) is odd \(h_p\equiv 1\ \mathrm{mod}\ 2\) \ to be prefixed} & \begin{smallmatrix}1\\0\end{smallmatrix}
\end{array}
\ \text{group}\ \begin{smallmatrix}0\\1\end{smallmatrix}\left(\begin{smallmatrix}0\\0\end{smallmatrix}\right)^{p-1}, \tag*{(B)}
\]
which makes it unmistakable that the plan was to relate the vanishing of \(\vartheta(g_h)\,(v_1\Wcdots{3}v_{p-1})\) to the characteristics of the \(\sqrt{\varphi}\) that are unbranched on \(P\). I could not interpret the remaining notes with any certainty.

At the end we find the formulas that recur elsewhere as well:
\begin{align*}
&\frac{\varOmega(2u_1, 2u_2, \Wcdots{3}, 2u_p, 0, 0\Wcdots{3}0)}{\vartheta(u_1\Wcdots{3}u_p)\,\vartheta\left(u_1, \Wcdots{3}, u_{p-1}, u_p+\dfrac{\pi i}{2}\right)}\quad\text{independent of the quantities \(u\),} \tag*{1)}\\
&\frac{\varOmega(0, 0\Wcdots{3}0, 2v_1, 2v_2, \Wcdots{3}, 2v_{p-1})}{\bigl(\varTheta(v_1\Wcdots{3}v_{p-1})\bigr)^2}\quad\text{independent of the quantities \(v\),} \tag*{2)}\\
&\frac{\varOmega(u_\nu-u'_\nu-a_{p,\nu},\ v_\nu-v'_\nu-2e_\nu)}{\varTheta(v_\nu-e_\nu)\ \varTheta(v'_\nu-e_\nu)}\quad\text{independent of the quantities \(e\),} \tag*{3)}\\
&\frac{\varOmega(u_\nu-u'_\nu-2e_\nu,\ v_\nu-v'_\nu)}{\vartheta(u_\nu-u'_\nu-e_\nu)\ \vartheta\left(e_1\Wcdots{3}e_{p-1}, e_p+\dfrac{\pi i}{2}\right)}\quad\begin{array}{@{}l@{}}\text{independent of the quantities \(e\),}\\[1ex]\text{if \(\vartheta(e_1\Wcdots{3}e_p)=0\),}\end{array} \tag*{4)}\\
&\frac{\varOmega(u_\nu-u'_\nu,\ 2s_\nu)}{\varTheta\left(\dfrac{v_\nu-v'_\nu}{2}+s_\nu\right)\ \varTheta\left(\dfrac{v'_\nu-v_\nu}{2}-s_\nu\right)}\quad\text{independent of the quantities \(s\).} \tag*{3*)}
\end{align*}

This leaves no doubt that Riemann planned and partly carried out investigations like those the editor undertook in the second part of his 1895 book “Untersuchungen über Thetafunktionen.” For formulas (A) and (B), cf. § 40--48 of that work, where the result at the end of § 48 agrees exactly with (B).

Formulas 1, 2, 3, 4, 3* show that Riemann already envisaged that the function \(\varOmega\)---which, incidentally, varies and is nowhere fully defined---would split, after a transformation of the second degree, into factors depending only on the \(v_\nu\) and factors depending only on the \(u_\nu\).

\RDest{hist-20756}{\small \textls{Note.} On sheet \(4'\), file \(19_5\), d) of the Riemann papers, the ink of the date (Göttingen, October 1862) does not match that of the text, but it does match the ink of the text and date (Pisa, January 1865) on sheet \(5'\). It seems, then, that Riemann took these notes with him from Göttingen and dated them later in Pisa when he used them. The two sheets give every impression of belonging together, and they are probably part of the investigations on Abelian functions that Riemann intended to work out in Italy.\hfill W.\par}

\WRule[.15\linewidth]%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-N-0691,level=1]{V. Reports on the papers and lectures}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0691}{V}{109}\WHead{N}{}{}}%
\Folio{N-0691}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0691}{109}}%
\begin{center}
\RDest{hist-20766}{\Large V.}

\medskip
{\LARGE \textls{Reports.}}

\medskip
\RDest{hist-20773}\textbf{Report on the notebook “Lectures on the hypergeometric series, summer semester 1859”}

(Written down by W. v. \textls{Bezold}).
\end{center}

Cod. Msc. Riemann 29. Large octavo. 136 pages, in Gabelsberger shorthand, on so-called Pandect paper. The individual lectures are not marked off from one another, and it is no longer possible to tell where they divide. The notebook probably belongs to the lectures given in the winter semester of 1858/59 (cf. the preface to these “Nachträge”).

Pp. 1--26 contain a fairly detailed introduction to complex quantities and functions, to integrals and integrability in general, and to Cauchy's theorem and its application to series expansions and the evaluation of definite integrals.

Pp. 27--35. Convergence and termwise integration of series, power series, a reference to Briot and Bouquet, Études des fonctions avec des variables imaginaires, J. d. l'école polytechnique, Cah. 36 (1856).

Pp. 36--42. Functions becoming infinite, the definition of the order of becoming infinite by \(\int d\log y\), algebraic functions and their branching.

Pp. 43--60. General theorems on branching and linear substitutions, the system of functions \(Q\left(\begin{matrix} a, & b, & c\Wcdots{3}\\ A, & B, & C\Wcdots{3}\end{matrix}\;x\right)\). Essentially the contents of Fragment XXI of the Works up to about p. 385 (363 in the 1st ed.). A brief outline of the theory of determinants is inserted, with references to Vandermonde and Cramer.

P. 61. At first only two branch points are assumed, and it is shown that the whole system of functions \(Q\) can then be built from functions of the form \((x-a)^{\mu}\,(x-b)^{-\varkappa-\mu}\,g_{\varkappa}(x)\), where \(g_{\varkappa}(x)\) is a polynomial of the \(\varkappa^{\text{th}}\) degree in \(x\).

Pp. 61--83 give roughly the contents of the paper on the hypergeometric series (Works IV). Inserted on pp. 71 and 72 are the main properties of Euler's integrals, notably of the \(\varPi\)-function, and in particular the representation of \(\varPi(\mu)\) as a loop integral. (The formula
\[
\frac{2\pi i}{\varPi(\mu)}=\int\limits_{\infty}^{\infty}e^{-x}(-x)^{-\mu-1}\,dx
\]
already occurs in preparatory notes from 1855 for a lecture, file 19\textsubscript{3}, “Def. Integrals. Theory of Functions.” Cf. also Works, p. 146 (137 in the 1st ed.).)%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0692}{V}{110}\WHead{L}{110}{V. Reports.}}%
\Folio{N-0692}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0692}{110}}%
The material presented under III, A in these Nachträge appears from p. 75 onward.

Pp. 84--97 contain the derivation of Gauss's continued fraction, with the developments of the fragment, Works XXIII, in particular on pp. 89--94. (The opening of the investigation, including the beginning of the derivation of the asymptotic formula, already appears on the last pages and on the inside cover of Schering's notebook on the lectures of the winter semester of 1856/57, so these developments must date from that time at the latest. We may note in passing that the whole presentation, especially in Schering's notes, shows that the asymptotic formula is a further development of the method due to \textls{Laplace} for finding asymptotic expressions. Cf. Théorie analytique des probabilités, book I, part 2. The developments in § 13 of the habilitation thesis [Works, p. 260 (246)] are also connected with these ideas; incidentally, such developments are also found in other authors of the time, for example \textls{Hamilton}.)

The section also applies the continued fraction expansions to the probability integral and to the integral \(\displaystyle\int\limits_{y}^{\infty}e^{-t}t^{c-1}\,dt\), and gives remarks on semiconvergent series and the logarithmic integral.

Pp. 97--106 mainly apply the general theorems to the \textit{functiones contiguas} and give a hint of how the continued fractions can be used to work out the relations between these functions explicitly.

P. 107 gives the 24 expressions for the \(P\)-function in terms of the hypergeometric series and the conditions for convergence.

Pp. 108--114 show by example how the theory presented is applied, by means of hypergeometric series, to complete elliptic integrals, spherical harmonics, and the coefficients in the expansion of \((1-2r\cos\varphi+r^{2})^{-{}^{1}\!/_{2}}\) in \(\cos n\varphi\).

Pp. 114--118 reproduce the main content of \textls{Heine's} papers, Crelles J. 32, 34.

Pp. 118--136 are reproduced above under III, B.\hfill W.

\begin{center}
\RDest{hist-20817}\textbf{Report on files No. 19, 25 (with 18), 26, 4 of the papers Riemann left.}
\end{center}

The papers Riemann left, kept at the Royal University Library in Göttingen, consist mostly of loose sheets and leaves. Mr. Weber gathered them into bundles and used them in preparing the edition of the Works. Since our “Nachträge” refer repeatedly to the files now numbered 19, 25, 26, 4, and since we have presented above some of Riemann's investigations from these papers, we give a brief report on them here, to supplement what has already been said in the “Notes” to the “Lectures” and “Mathematical Notes.”

\begin{center}
\textls{File No. 19.}
\end{center}

This file is divided into 5 notebooks, which we will designate 19\textsubscript{1}---19\textsubscript{5}.

\textit{Notebook 19\textsubscript{1}:} In 4\textsuperscript{0}, “\(P\)-Function,” from the winter semester of 1856/57. Loose, dated preparatory notes for the lectures and for the paper, Works IV.

\textit{Notebook 19\textsubscript{2}:} In 4\textsuperscript{0}, “\(P\)-Function in Terms of Definite Integrals,” February 12, 1857. Only a few loose leaves.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0693}{V}{111}\WHead{R}{111}{V. Reports.}}%
\Folio{N-0693}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0693}{111}}%
\textit{Notebook 19\textsubscript{3}:} In 4\textsuperscript{0}, “Definite Integrals. Theory of Functions.” Preparatory notes, some dated, for the lectures on the theory of functions, winter 1855/56, following the course of the paper on Abelian functions, Works VI, as far as Abel's theorem. Also leaves for the lectures on the theory of functions of a complex quantity, winter 1856/57, leading into a discussion of functions that satisfy a second-order linear differential equation, the subject to which notebooks 19\textsubscript{1}, 19\textsubscript{2} belong.

\textls{A few notes.} November 7, 1855: “In mathematics one must always try to reduce such concepts as continuity, infinity, similarity, and dissimilarity to equalities and inequalities. Only by doing this can we make entirely clear the methods we use to subject them to calculation (investigation). Having to solve this problem at the same time makes the proofs of the fundamental theorems of the infinitesimal calculus somewhat more cumbersome.”

November 15, 1855: “The realization that infinite series and multiple integrals fall into two classes [depending on whether or not the limiting value is independent of the ordering, or, for integrals, of how we let the domain grow when it extends to infinity] marks a turning point in our understanding of the infinite in mathematics.”

February 28, 1856, on Jacobi's remark about the inversion of an Abelian integral: “Perhaps a little incautious to say that one cannot conceive of a more than doubly periodic function of one variable.”

\textit{Notebook 19\textsubscript{4}:} In 4\textsuperscript{0}, “Elliptic and Abelian Functions. Theory of Functions.” Preparatory notes for the lectures on elliptic functions from the summer of 1856, taking Legendre as their starting point and going as far as the theory of transformations and representation by theta functions; then a continuation on Abelian functions, from the summer of 1856. Also manuscript drafts and an impression of paper VI. An addition to the first paragraph of XIV. The beginning of the lectures of summer 1859 on elliptic and Abelian functions.

\textit{Notebook 19\textsubscript{5}:} In 2\textsuperscript{0}, in a blue wrapper inscribed “Abelian Functions VI, 19.” This notebook in turn is divided into four separate bundles:

a) Draft of paper XI, “On the vanishing of the theta functions,” corresponding almost word for word to the paper. With a draft of a letter to Dedekind, from Italy in 1865. --- A few pages from Weierstrass's algebraic theory of integrals of the first and second kinds, very probably from a communication by Weierstrass to Riemann\WMark{*)}\PrintNote{N-0693-1}{111}{\WMark{*)}\, These leaves have been given to Mr. Mittag-Leffler for publication in Acta Mathematica.}.

b) 51 loose sheets and leaves, with “Abelian Functions” written again at the top in pencil. This bundle contains chiefly preparatory notes and calculations for the lectures of 1861/62 published here, especially for \(p=3\), but also for 4. They begin in 1858, when equations (17)---(20) of Works XXXI (XXX in the 1st ed.) already appear. In addition, numerous scattered notes of other kinds. (This is the bundle cited in the notes as 19\textsubscript{5}, b), sheets 1--51.)

c) Headed “Abelian Functions. Drafts of the Major Paper.” Pencil drafts for VI.

d) Headed “\(\vartheta\)-Functions,” with “Italy. \(\vartheta\)-Functions” inside. 6 sheets, some from Riemann's time in Italy (cited in the notes as 19\textsubscript{5}, d), sheets \(1'\)---\(6'\)).\hfill N.%
\par\endgroup%
\Needspace{5\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0694}{V}{112}\WHead{L}{112}{V. Reports.}}%
\Folio{N-0694}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0694}{112}}%
\begin{center}
\textls{File No. 25, “Varia”, with file No. 18.}
\end{center}

File no. 25 contains 47 loose sheets and leaves and a number of separate bundles. The leaves go with file 19\textsubscript{5}, b). Some of the notebooks contain early notes, mainly on physics. Also calculations in natural philosophy and mechanics: variation formulas for a potential propagating in time; calculations on forces that measure the “resistance of an atom of space to fusing with a neighboring one”; the point seems to be to reduce actions at a distance to actions of intervening material atoms. Also a few sheets of historical and literary notes on Leibniz's life and writings. A small notebook on number theory, a lecture notebook on elasticity and electricity from 1858, drafts of the habilitation thesis XII and of the application for habilitation, with the three topics [referred to in Works, 2nd ed., p. 547 (1st ed., p. 515)] proposed for the trial lecture:

1) History of the Question of the Representability of a Function by a Trigonometric Series.

2) On Solving Two Equations of the Second Degree in Two Unknown Quantities.

3) On the Hypotheses on Which Geometry Is Based.

File no. 18, “Natural Philosophy,” properly belongs with the notebooks in file no. 25; it also contains further leaves for XII of the Works.\hfill N.

In a few places we find calculations concerning the integral
\[
\int e^{-av}\,\vartheta\,(v-a)^{\alpha}\,\vartheta\,(v-b)^{\beta}\,\vartheta\,(v-c)^{\gamma}\,\vartheta\,(v-d)^{\delta}\,dv,
\]
where \(\vartheta\) denotes the elliptic theta function, \(\alpha+\beta+\gamma+\delta=0\), and the integration is understood to be between singular points. But no definite result can be made out.\hfill W.

\begin{center}
\textls{File No. 26, “Varia”.}
\end{center}

Contains, besides a few calculations---for example on the series
\[
\varphi(b)=\sum\limits_{-\infty}^{+\infty}e^{an^{4}+bn^{3}+cn^{2}+dn},
\]
in which \(c\) and \(d\) are taken as functions of \(b\)---an early notebook with an essay, “Über den Gang des Potentials auf der Achse einer Franklinschen Tafel mit kreisförmigen Belegungen,” and similar material, following Clausius; also a notebook, “\(\vartheta\)-Functions, Nobili's Rings, Attraction of the Elliptic Cylinder. Law of Reciprocity.” Then a proposal for a prize problem in hydrodynamics to be set by the faculty; draft reports concerning the Hanoverian arc measurements and work on the figure of the Earth, in which Riemann wishes to take part on the theoretical side; and the following draft theses for the doctoral disputation:

1) There are no magnetic fluids.

2) Faraday's “Induction in curved lines” is untenable.

3) One can put differential calculus before analysis without loss of generality.

4) The reversible pendulum is not the most suitable means of determining pendulum lengths.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0695}{V}{113}\WHead{R}{113}{V. Reports.}\WSig{\textsc{Riemann}'s collected mathematical works. Supplements.}{8}}%
\Folio{N-0695}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0695}{113}}%
5) The doctrine of the conservation of force has not yet been adequately demonstrated by experiment.

6) In the theory of electricity the concept of tension has not yet been grasped with the requisite precision.\hfill N.

\begin{center}
\textls{File No. 4 “\(P\)-functions, Development XXIII. 4.”}
\end{center}

Contains 101 loose leaves, including H. Weber's drafts for Fragment XXIII of the Works and correspondence concerning the edition. On a few poorly preserved leaves there are preliminary formulations and calculations on \(P\)-functions with 4 and 5 branch points that cannot be deciphered in any further detail. One leaf sketches the investigation presented under IV, E.\hfill W.

\begin{center}
\textls{Personal matters.}
\end{center}

In the papers of Riemann discussed here, on a few leaves in the midst of calculations, there are quotations from ancient and German literature. Since he had them before him as he worked, they presumably suited his moods and views particularly well. Some of them are quite revealing, so we give them here.

\begin{itemize}
\item[1.] The first duty of friends is not to follow the dead with idle laments, but to remember what he wished and to carry out what he charged them with.\\
\hspace*{\fill}(Tacitus, Annales II. 71.)
\item[2.] Where the matter allows it, I always think it better not to begin with the beginning, which is always the hardest.\\
\hspace*{\fill}(Schiller, correspondence with Goethe of 5./II. 1796.)\\
\hspace*{\fill}{\footnotesize (After “hardest” the original has the further words “and emptiest”.)}\hspace*{\fill}
\item[3.] If you teach a science and do not present it with living grace,\\
The young man who hears you goes to the book, which he likes better.\\
He learns it faster there, and better, because he learns it gladly.\\
But no book, either, can displace the teacher who gives delight,\\
Who speaks with eloquence and inspires the young man who listens.\\
He prepares himself, like those who please upon the stage.\\
Often he has done this for two hours in order to teach for one.\\
\hspace*{\fill}(Klopstock, Werke, Epigram 62.)
\item[4.] Be, when you venture on something new, as definite as you can; but be also\\
\hspace*{2em}Perfectly sure that people will see it askew and explain you wrongly.\\
For you are, after all, committing the terrible fault of newness,\\
\hspace*{2em}And no last has yet been made on which it could be fitted.\\
\hspace*{\fill}(Klopstock, Werke, Epigram 67.)
\item[5.] \hspace*{6em}Science has three kinds of work to do:\\
\hspace*{6em}To seek, to connect, to give form.\\
\hspace*{6em}They think they could rest on their laurels\\
\hspace*{6em}If they have kept to just \textls{one}.\hspace*{\fill}(Franz Kugler.)
\item[6.] What disturbs people is not things, but their opinions about things.\hspace*{\fill}(Epictet, Enchiridion c. 5.)
\end{itemize}

Two records that Riemann himself made of the blind spot in both eyes attest to his interest in physiological optics.\hfill W. N.%
\par\endgroup%
\Needspace{9\baselineskip}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0696}{V}{114}\WHead{L}{114}{V. Reports.}}%
\Folio{N-0696}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0696}{114}}%
\begin{center}
\RDest{hist-20953}\textbf{List of the lectures announced by Riemann.}\WMark{(\textsuperscript{1})}
\end{center}

\noindent\begin{tabular}{@{}l@{\quad}p{.76\linewidth}@{}}
Winter 1854/55: & The theory of the integration of partial differential equations together with its application to various problems in physics.\WMark{(\textsuperscript{2})}\\
Summer 1855: & Definite integrals. \ 4 hours a week.\\
Winter 1855/56: & The functions of a variable complex quantity, especially elliptic and Abelian functions.\WMark{(\textsuperscript{3})} \ 3 hours a week.\\
\end{tabular}\par
\noindent\begin{tabular}{@{}l@{\quad}p{.76\linewidth}@{}}
Summer 1856: & The mathematical theory of the elasticity of solid bodies. \ 4 hours a week, at 7 in the morning.\\
\multicolumn{1}{@{}c@{\quad}}{”} & Selected physical problems. \ 2 hours a week, free of charge.\\
Winter 1856/57: & The functions of a variable complex quantity, especially hypergeometric series and related transcendental functions.\WMark{(\textsuperscript{4})} \ Fri. from 12--1 o'clock, Sat. from 11--1 o'clock.\\
Summer 1857: & The theory of elliptic and Abelian functions. \ 5 hours a week at 11 o'clock.\\
Winter 1857/58: & The theory of elliptic and Abelian functions. \ 4 hours a week at 8 o'clock.\\
Summer 1858: & The mathematical theory of electricity and magnetism.\WMark{(\textsuperscript{6})} 4 hours a week at 9 o'clock.\\
\multicolumn{1}{@{}c@{\quad}}{”} & Selected physical problems. \ Wed. at 9 o'clock, public.\\
Winter 1858/59: & On functions of a variable quantity, especially on hypergeometric series and related transcendental functions.\WMark{(\textsuperscript{5})} \ 4 hours a week at 10 o'clock.\\
\multicolumn{1}{@{}c@{\quad}}{”} & Higher mechanics. \ 4 hours a week at 9 o'clock.\\
Summer 1859: & The mathematical theory of gravity, magnetism and electricity.\WMark{(\textsuperscript{6})} \ Mon., Tues., Thurs., Fri. at 9 o'clock.\\
\multicolumn{1}{@{}c@{\quad}}{”} & On elliptic functions. \ Mon., Tues., Thurs., Fri. at 5 o'clock.\\
Winter 1859/60: & The mathematical theory of the elasticity of solid bodies. \ 4 hours a week at 11 o'clock.\\
Summer 1860: & The mathematical theory of gravity, electricity and magnetism.\WMark{(\textsuperscript{6})} \ Mon., Tues., Wed. and Thurs. at 9 o'clock.\\
\multicolumn{1}{@{}c@{\quad}}{”} & The method of least squares. \ 2 hours a week at 5 o'clock, public.\\
Winter 1860/61: & The theory of partial differential equations with application to physical problems.\WMark{(\textsuperscript{2})} \ Mon., Tues., Wed., Thurs. and Fri. at 11 o'clock.\\
Summer 1861: & The mathematical theory of gravity, electricity and magnetism.\WMark{(\textsuperscript{6})} \ 5 hours a week at 9 o'clock.\\
\multicolumn{1}{@{}c@{\quad}}{”} & On functions of a variable complex quantity, especially elliptic and Abelian functions.\WMark{(\textsuperscript{7})} \ 4 hours a week at 10 o'clock.\\
Winter 1861/62: & Continuation of the lectures on the theory of functions of a variable complex quantity.\WMark{(\textsuperscript{8})} \ 3 hours a week at 11 o'clock, free of charge.\\
Summer 1862: & The theory of partial differential equations with applications to physical questions.\WMark{(\textsuperscript{2})} \ 5 hours a week at 9 o'clock.\\
Winter 1862/63: & The mathematical theory of gravity, magnetism and electricity. \ 5 hours a week at 11 o'clock.\\
Summer 1863: & [as for summer 1862].\\
Winter 1863/64: & Selected chapters of mathematical physics.
\end{tabular}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0697}{V}{115}\WHead{R}{115}{V. Reports.}\WSig{}{8*}}%
\Folio{N-0697}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0697}{115}}%
\linespread{1.015}\normalsize\parskip=0pt%
\noindent\begin{tabular}{@{}l@{\quad}p{.76\linewidth}@{}}
Summer 1864: & [as for summer 1862].\\
Winter 1864/65, & Summer 1865, Winter 1865/66 (and Winter 1866/67): To be announced after his return from the journey.\\
Summer 1866: & To be announced as soon as Riemann's health allows him to lecture.\WMark{(\textsuperscript{9})}
\end{tabular}

\begin{center}
\RDest{hist-20996}\textls{Notes.}
\end{center}

\begin{itemize} \item[(1)] The list is drawn from the “Göttinger Nachrichten” for the years 1854--1866. \item[(2)] These are the lectures behind K. Hattendorff's edition “Partielle Differentialgleichungen und deren Anwendung auf physikalische Fragen. Vorlesungen von Bernh. Riemann,” Braunschweig, Fr. Vieweg u. Sohn, 1869. In place of a fourth edition there is now a complete recasting by Mr. H. Weber. Hattendorff's notes (cf. the preface to that book) were taken in the lectures of the winter semester of 1860/61. Riemann's manuscript of the lectures, dated Michaelmas 1854 and used by Hattendorff, is kept with the Göttingen papers (cf. F. Klein in Gött. Nachr. 1897, no. 2, p. 189). \item[(3)] Riemann's paper on the theory of Abelian functions (Works VI) follows on from these lectures. According to a remark in the introduction to that paper (Works, p. 102 of the 2nd ed., p. 95 of the 1st), the lectures extended into the summer semester of 1856, although no continuation had been announced for that semester. These lectures are also the subject of the first and larger part, pp. 1--192, of E. Schering's notebook, kept as file no. 37 among the Göttingen papers (cf. F. Klein in Gött. Nachr., Gesch. Mitteil. 1898, no. 1, p. 18, note). In the first part of the notebook we may single out the introduction, which discusses in detail the concept and meaning of complex quantities, and some discussion of Dirichlet's principle, with initial attempts that differ somewhat from the treatment in the paper. In the last part, besides the section on elliptic functions used by H. Stahl (summer 1856), we may single out a detailed discussion of the mapping of the two-sheeted Riemann surface by an integral of the first kind, and, for this very case, the working out of the algebraic representation of simple theta quotients, with all the constants determined. These latter discussions seem to be later reworkings by Schering. Mr. H. Stahl, in the preface to his “Elliptische Funktionen, Vorlesungen von B. Riemann,” Leipzig, B. G. Teubner, 1899, mentions a shorter set of notes taken in the lectures by Mr. R. Dedekind. \item[(4)] IV, XXI, and XXIII of the Works follow on from these lectures, as does II of these “Nachträge.” Schering's notebook, cited in note (3), covers these lectures in its second part, pp. 193--276. (Cf. the preface and the note to II of these “Nachträge.”) \item[(5)] III, A and III, B of these “Nachträge” come from these lectures. For the notes taken by v. Bezold, file no. 29 of the Göttingen papers, cf. the separate report on p. 109 and the preface. \item[(6)] There is an edition by K. Hattendorff of these lectures, which were announced four times from 1858 to 1861: “Schwere, Elektrizität und Magnetismus. Nach den Vorlesungen von B. Riemann,” Hanover, 1876, C. Rümpler. According to its preface, the edition is based on notes from the last course, in the summer of 1861. \end{itemize}%
\par\endgroup%
\Needspace{.36\textheight}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{N}{0698}{V}{116}\WHead{L}{116}{V. Reports.}}%
\Folio{N-0698}{Supplements\enspace / \enspace V}{rie-more}{\PrintNumber{N-0698}{116}}%
\linespread{1.015}\normalsize\parskip=0pt%
\begin{itemize} \item[(7)] Among the Göttingen papers are K. Hattendorff's notes on these lectures; a few sheets that have since been turned over to Göttingen concern the beginning of the lectures that followed in the winter semester of 1861/62. From these notes came Mr. F. Prym's notebook, reproduced by autography in a small number of copies, as well as a number of other lecture notebooks that still survive; Roch's notebook (cf. Works, p. 483 (456 in the 1st ed.)) may in this part be an independent set of notes. The Hattendorff-Prym notebook, together with Schering's cited in (3), was then the basis for the book by Mr. H. Stahl cited there (cf. the preface to that book). \item[(8)] XXX and XXXI (XXIX and XXX in the 1st ed.) of the Works and I of the “Nachträge” come from these lectures. On this, cf. the preface to these Nachträge, which also discusses the notes taken by Mr. F. Prym and B. Minnigerode and G. Roch's reworking of part of them. This was also the last course of lectures Riemann gave in \textls{full}. \item[(9)] So far no notes are available for the lectures announced for summer semester 1855 (Definite Integrals), summer semester 1856 and winter semester 1859/60 (Elasticity of Solid Bodies), summer semester 1857 and winter semester 1857/58 (Elliptic and Abelian Functions), winter semester 1858/59 (Higher Mechanics), summer semester 1859 (Elliptic Functions), or summer semester 1860 (Method of Least Squares).\hfill N. \end{itemize}

\WRule[.16\linewidth]%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-F-0006,level=0]{English | French edition}
\bookmark[dest=rie-en-F-0006,level=1]{Half-title, imprint and title}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0006}{Title}{-}\WHead{N}{}{}}%
\Folio{F-0006}{French edition\enspace / \enspace Title}{rie-more}{\PrintNumber{F-0006}{I}}%
\vspace*{13mm}
\begin{center}
{\LARGE MATHEMATICAL WORKS}

\vspace{2\baselineskip}
{\small\textls{OF}}

\vspace{2\baselineskip}
{\Huge\bfseries\textls{RIEMANN}.}
\end{center}%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0007}{Title}{-}\WHead{N}{}{}}%
\Folio{F-0007}{French edition\enspace / \enspace Title}{rie-more}{\PrintNumber{F-0007}{II}}%
\vspace*{9mm}
\WRule[.32\linewidth]

\begin{flushleft}
\textbf{23281}\qquad\textbf{Paris. --- GAUTHIER-VILLARS ET FILS Press}, quai des Grands-Augustins, 55.
\end{flushleft}

\WRule[.32\linewidth]%
\par\endgroup%
\clearpage
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0008}{Title}{-}\WHead{N}{}{}}%
\Folio{F-0008}{French edition\enspace / \enspace Title}{rie-more}{\PrintNumber{F-0008}{III}}%
\begin{center}
{\LARGE MATHEMATICAL WORKS}

\medskip
{\small\textls{OF}}

\medskip
{\Huge\bfseries\textls{RIEMANN},}

\bigskip
{\small\textls{TRANSLATED}}

\medskip
{\Large\textsc{By} L. LAUGEL,}

\bigskip
{\footnotesize\textsc{with a}}

\smallskip
{\Large PREFACE}

{\large\textls{BY M. HERMITE}}

\smallskip
{\footnotesize\textsc{and an}}

\smallskip
{\Large\textls{ADDRESS}}

{\large\textls{BY M. \textsc{Félix} KLEIN.}}

\vspace{2\baselineskip}
\setlength{\unitlength}{1pt}
\begin{picture}(120,116)(-10,-2)
\qbezier(44,38)(-10,58)(22,104)
\qbezier(60,38)(114,58)(82,104)
\qbezier(25.8,47)(20.8,47.4)(18.8,52)
\qbezier(25.8,47)(23.8,51.6)(18.8,52)
\qbezier(25.8,47)(27.3,51.3)(31.8,52)
\qbezier(25.8,47)(30.3,47.7)(31.8,52)
\qbezier(14.6,58.2)(9.6,58.6)(7.6,63.2)
\qbezier(14.6,58.2)(12.6,62.8)(7.6,63.2)
\qbezier(14.6,58.2)(16.1,62.5)(20.6,63.2)
\qbezier(14.6,58.2)(19.1,58.9)(20.6,63.2)
\qbezier(10.2,71.4)(5.2,71.8)(3.2,76.4)
\qbezier(10.2,71.4)(8.2,76)(3.2,76.4)
\qbezier(10.2,71.4)(11.7,75.7)(16.2,76.4)
\qbezier(10.2,71.4)(14.7,72.1)(16.2,76.4)
\qbezier(12.6,86.6)(7.6,87)(5.6,91.6)
\qbezier(12.6,86.6)(10.6,91.2)(5.6,91.6)
\qbezier(12.6,86.6)(14.1,90.9)(18.6,91.6)
\qbezier(12.6,86.6)(17.1,87.3)(18.6,91.6)
\qbezier(22,104)(21.9,108.7)(26,111)
\qbezier(22,104)(26.1,106.3)(26,111)
\qbezier(78.2,47)(83.2,47.4)(85.2,52)
\qbezier(78.2,47)(80.2,51.6)(85.2,52)
\qbezier(78.2,47)(76.7,51.3)(72.2,52)
\qbezier(78.2,47)(73.7,47.7)(72.2,52)
\qbezier(89.4,58.2)(94.4,58.6)(96.4,63.2)
\qbezier(89.4,58.2)(91.4,62.8)(96.4,63.2)
\qbezier(89.4,58.2)(87.9,62.5)(83.4,63.2)
\qbezier(89.4,58.2)(84.9,58.9)(83.4,63.2)
\qbezier(93.8,71.4)(98.8,71.8)(100.8,76.4)
\qbezier(93.8,71.4)(95.8,76)(100.8,76.4)
\qbezier(93.8,71.4)(92.3,75.7)(87.8,76.4)
\qbezier(93.8,71.4)(89.3,72.1)(87.8,76.4)
\qbezier(91.4,86.6)(96.4,87)(98.4,91.6)
\qbezier(91.4,86.6)(93.4,91.2)(98.4,91.6)
\qbezier(91.4,86.6)(89.9,90.9)(85.4,91.6)
\qbezier(91.4,86.6)(86.9,87.3)(85.4,91.6)
\qbezier(82,104)(82.1,108.7)(78,111)
\qbezier(82,104)(77.9,106.3)(78,111)
\put(52,37){\circle{7}}
\qbezier(44,38)(50,33)(56,28)
\qbezier(60,38)(54,33)(48,28)
\put(52,77){\makebox(0,0){\SourceUncertain{\scalebox{4.5}[6.5]{\(\mathcal{G}\)}\kern-22pt\scalebox{4.5}[6.5]{\(\mathcal{V}\)}}{F-0008, device, monogram}}}
\qbezier(19.5,31.7)(50,11)(80.5,31.7)
\qbezier(19,26)(50,4)(81,26)
\polyline(19.5,31.7)(15,25)(10.9,13.1)(16,16)(14.9,8.5)(26,20)(19,26)
\polyline(80.5,31.7)(85,25)(89.1,13.1)(84,16)(85.1,8.5)(74,20)(81,26)
\put(28.3,23.5){\makebox(0,0){\rotatebox[origin=c]{-26}{\tiny\(\mathrm{A}\mathrm{EI}\;\mathrm{O}\)}}}
\put(41.6,19){\makebox(0,0){\rotatebox[origin=c]{-11}{\tiny\(\Theta\mathrm{EO}\Sigma\)}}}
\put(65.3,20.8){\makebox(0,0){\rotatebox[origin=c]{19}{\tiny\(\Gamma\mathrm{E}\Omega\mathrm{METPEI}\)}}}
\end{picture}

\vspace{2\baselineskip}
{\Large PARIS,}

\medskip
{\large GAUTHIER-VILLARS ET FILS, PRINTERS AND BOOKSELLERS}

{\footnotesize\bfseries\textls{TO THE BUREAU DES LONGITUDES AND THE ÉCOLE POLYTECHNIQUE,}}

Quai des Grands-Augustins, 55.

\WRule[.025\linewidth]

{\Large\bfseries 1898}

{\small (All rights reserved.)}
\end{center}%
\par\endgroup%
\clearpage
\bookmark[dest=rie-en-F-0010,level=1]{Dedication}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0010}{Dedication}{-}\WHead{N}{}{}}%
\Folio{F-0010}{French edition\enspace / \enspace Dedication}{rie-more}{\PrintNumber{F-0010}{V}}%
\begin{center}
TO

\bigskip

{\LARGE \textsc{Monsieur Charles} \textbf{HERMITE},}

\medskip

\textls{\textsc{member of the Institute}},

\medskip

\textbf{On the occasion of his 75\textsuperscript{th} birthday}

{\small (\textsc{December} 25, 1822--1897).}
\end{center}

\begin{flushright}
L. LAUGEL.
\end{flushright}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-F-0012,level=1]{Preface by Charles Hermite}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0012}{Pref}{VII}\WHead{N}{}{}}%
\Folio{F-0012}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0012}{VII}}%
\WRule[\linewidth]

\begin{center}
{\Large\textbf{PREFACE.}}
\end{center}

\WRule[.12\linewidth]

Bernhard Riemann's work is the most beautiful and the greatest in Analysis in our time: it has been consecrated by unanimous admiration, and it will leave an imperishable mark on Science. The geometers of our day draw inspiration for their work from his conceptions, and every day their discoveries reveal how important and how fertile those conceptions are. The illustrious geometer opened what might be called a new era in Analysis, one that bears the imprint of his genius. It opens in brilliant fashion with the much-celebrated inaugural dissertation entitled \textit{Foundations for a general theory of functions of a complex variable}. In this line of investigation Riemann carried on Cauchy's work; he went beyond him, but in their gratitude analysts closely link his work with that of the first to develop the theory of functions, who had opened the way and overcome obstacles that had long proved insurmountable and that have left their trace in the history of Science. Riemann's principles are strikingly original; they give Analysis, as an instrument, those surfaces that bear their inventor's name and are both a means of representation and a source of power,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0013}{Pref}{VIII}\WHead{L}{VIII}{PREFACE.}}%
\Folio{F-0013}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0013}{VIII}}%
both new; through the profound notions of classes and genera, they bring to full light the inner nature of algebraic functions, which until then had remained unknown; they lead to that deeply hidden number of moduli or constants that belong essentially to each class; they define, in the most general sense, integrals of the first, second, and third kinds. Then comes a brilliant discovery: the solution, by means of generalized \(\Theta\) functions, of the general problem of inverting these integrals, a problem solved only in particular cases, and at the cost of the greatest efforts, by Göpel and Rosenhain for hyperelliptic integrals of the first class, and by Weierstrass for hyperelliptic integrals of any order. Never, in any mathematical publication, had the gift for invention shown itself with greater power, and never had we admired so many beautiful conquests in the most difficult questions of Analysis. These discoveries made themselves felt at once in the advance of Science; by a stroke of good fortune that Cauchy did not share, the most eminent geometers of our day vied with one another in their efforts to develop Riemann's principles, pursue their consequences, and apply his methods. The idea of integrating along a curve had been set out in the simplest and most accessible form, with many important applications showing its reach, as early as 1825, in a memoir by Cauchy entitled \textit{Sur les intégrales définies prises entre des limites imaginaires} [On definite integrals taken between imaginary limits]; but it remains in the hands of its illustrious author; neither Jacobi nor Eisenstein knows it, and it is with regret that we now see how much they needed it. We must wait twenty-five years, until the work of Puiseux and of Briot and Bouquet, for it to take flight and spread its light through Analysis. The profound conception of Riemann%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0014}{Pref}{IX}\WHead{R}{IX}{PREFACE.}}%
\Folio{F-0014}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0014}{IX}}%
surfaces, difficult as it is to grasp, enters Science without delay and soon holds a commanding place there, which it will keep forever. I have paused for a moment over the \textit{Inaugural dissertation} and the \textit{Theory of Abelian functions}, which would suffice to immortalize their author; but to how many other subjects the genius of the great geometer turns in the course of his all too short career. In his work \textit{Contributions to the theory of functions representable by the Gaussian series}, he shows for the first time how the solutions of a second-order linear differential equation behave when the variable describes a closed contour enclosing a discontinuity, and this leads him to the concept of a group for such an equation. The memoir \textit{On the number of prime numbers less than a given magnitude} takes up, from a quite different point of view and one of the greatest interest, a famous question that had occupied Legendre and Dirichlet. The entirely new idea of extending to the whole plane a quantity that exists only in a limited region is already to be found in the preceding work; it provides the foundation and plays the principal role in this arithmetical investigation of prime numbers. Riemann applies it to a series studied long before by Euler and subject to a definite condition for convergence. The series becomes the starting point for a single-valued function; it gives birth to a new transcendental function resembling the gamma function in certain respects. A new chapter is thus added to the theories of Analysis, and it is here that Mr. Hadamard and Mr. von Mangoldt found the starting point of their beautiful investigations. The memoir \textit{On the propagation of plane air waves of finite amplitude} concerns the delicate and difficult questions to which von Helmholtz's famous discoveries in acoustics gave rise. The great geometer was also a physicist, familiar with the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0015}{Pref}{X}\WHead{L}{X}{PREFACE.}}%
\Folio{F-0015}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0015}{X}}%
new experimental methods and the most recent advances in Science; yet he says, with the modesty that lies at the heart of his character, that he has chiefly in view a question of calculus concerning partial differential equations. In this connection we must point out some results that are still of great importance: a method for finding integrals of second-order linear equations under the condition that they pass through a given curve with given tangent planes, and also the notion of the adjoint equation, which plays an essential part in many interesting questions.

I would go on too long if I tried also to review the memoirs \textit{On the vanishing of the} \(\Theta\)\textit{-functions}, \textit{On the surface of least area with a given boundary}, \textit{On the representability of a function by a trigonometric series}; it would take too long to bring out the greatness and beauty of the discoveries, to show their reach, and to speak of the many investigations to which they gave rise. I shall do no more than mention, in a few words, the admirable work \textit{On the hypotheses which lie at the foundations of geometry}.

The author goes infinitely far beyond the question of Euclid's postulate, which, after centuries of fruitless attempts, had found a solution in the investigations of Lobachevsky and Bolyai and which, as we have learned from a publication of the greatest interest by Mr. Stäckel, had occupied Gauss's thoughts throughout his life. Riemann takes up the study of space, or of a manifold of any number of dimensions; he establishes its essential feature, that the position of a point depends on the same number of variables, and studies the ways in which this space can be measured. It is a whole unknown world, of interest to philosopher and geometer alike, that the wonderful%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0016}{Pref}{XI}\WHead{R}{XI}{PREFACE.}}%
\Folio{F-0016}{French edition\enspace / \enspace Preface}{rie-more}{\PrintNumber{F-0016}{XI}}%
inventor opens up for himself by an extraordinary power of abstraction. There is a particular domain in it that comes closer to the realities within our reach, in the sense that one can move a figure without altering its dimensions and base proofs on the method of superposition. And it is there, in the case of two dimensions, that alongside the geometry of Lobachevsky and Bolyai, in which the sum of the angles of a triangle is less than two right angles, we find Riemann's geometry, in which it is greater.

To make the rich treasure at which I have glanced available to French readers was the purpose of this work. It appears with the permission of Mrs. Riemann and the German publisher, Mr. B.-G. Teubner. It is offered to Mrs. Riemann as a tribute to an immortal memory and a token of the most respectful and deepest sympathy.

The printing was done with the conscientious care that the house of Gauthier-Villars devotes to its mathematical publications, and Mr. Goursat was most kind in going over the proofs.

Illustrious disciples of the great geometer—Mr. Klein, Mr. Weber and Mr. Dedekind, and Mr. Minkowski—encouraged the translator, Mr. Laugel, in his work and lent him their kind assistance. May they accept this assurance of very sincere gratitude, together with the wish that the \textit{Œuvres de Riemann}, in spreading the Master's fame, may contribute more and more to the progress, to the forward march of Science!

\begin{flushright}
C.~\textsc{Hermite}.\hspace*{4em}
\end{flushright}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-F-0018,level=1]{Félix Klein on Riemann and modern mathematics}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0018}{Speech}{XIII}\WHead{N}{}{}}%
\Folio{F-0018}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0018}{XIII}}%
\WRule[\linewidth]

\begin{center}
{\large RIEMANN AND HIS INFLUENCE}

{\scriptsize ON}

{\LARGE MODERN MATHEMATICS.}
\end{center}

\WRule[.3\linewidth]

\begin{center}
\textbf{Address by Professor Félix KLEIN of the University of Göttingen, delivered in Vienna on September 27, 1894.}
\end{center}

\textsc{Gentlemen},

There is certainly a special difficulty in speaking before a large audience about mathematical matters, or even just about the general connections that touch on the field.

The difficulty is this: the ideas we deal with, and whose close connection we study, are themselves the product of prolonged mathematical thought and are far removed from the ideas we use in everyday life.

Even so, I did not hesitate to respond when the committee of your Society did me the honor of calling on me to speak to you today in this opening address of its Congress \WMark{(\textsuperscript{1})}\PrintNote{F-0018-1}{XIII}{\WMark{(\textsuperscript{1})}\, \textit{Versammlung deutscher Naturforscher und Aerzte.}}.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0019}{Speech}{XIV}\WHead{L}{XIV}{F. KLEIN.}}%
\Folio{F-0019}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0019}{XIV}}%
I have before me the example of that great investigator who has just died and whom I have had to replace here today. It is certainly not one of Hermann von Helmholtz's least merits that, from the beginning of his career, he made an effort to present the problems and results of scientific investigation, in all the fields he explored, in popular lectures that scientists working in other branches of Science could follow. In this way he helped each of us advance in our own field. If it seems impossible to do as much for pure mathematics, we must nevertheless try as far as we can. And I do not speak for myself alone, but for all the members of the Mathematical Society, which joined the Society of Natural and Medical Sciences a few years ago and may be considered its first section in fact, even if not in name.

We feel that, under the influence of modern developments, our science is tending more and more to become isolated as it advances so rapidly. The close relationship between mathematics and the theoretical natural sciences, as it existed where the two fields met when modern analysis began to develop, seems about to break. That is a great danger, and it is growing from day to day. So we, the members of the Mathematical Society, want to fight it with all our strength; and that, too, is why we joined the Society of Natural Sciences. In personal contact with you, we want to learn from you how scientific thought develops in other fields and where to find a point of contact to which the mathematician's work can be linked. On our side, we would like to find in you some interest in our ideas and efforts. It is in this capacity that I come before you, and I shall try to describe the influence of an investigator whose influence on the development of modern mathematics was without rival, and whose name is Bernhard Riemann.%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0020}{Speech}{XV}\WHead{R}{XV}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0020}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0020}{XV}}%
In any case, I hope I can count on the attention of those of you who work in mechanics and theoretical physics, but all of you must sense that here there are points where we meet the natural sciences.

One cannot help feeling sympathy for the outward course of Riemann's life; apart from that, though, it is of no particular interest. Riemann was one of those retiring scholars who let their deep thoughts ripen for a long time in the silence of their own minds. When the outstanding inaugural dissertation appeared in Göttingen in 1851, he was 25; he waited another three years before completing his “habilitation.”

From that point on, the remarkable works I am to tell you about follow in quick succession. On Dirichlet's death Riemann succeeds him as professor at the University of Göttingen in 1859; but as early as 1863 the fatal illness sets in, and he succumbs to it in 1866, scarcely 40 years old. His collected works, first edited by Mr. Heinrich Weber and Mr. R. Dedekind in 1876, are not very bulky. They make up an 8\textsuperscript{vo} volume of about 550 pages, only the first half of which is filled with works published in Riemann's lifetime.

The great activity that began with Riemann, and that still goes on, is due solely \textit{to the incomparable power of his mathematical conceptions, so original and so profound}.

I cannot deal with this last point here; so instead I shall try above all to bring out what is original in Riemann's methods, stressing the fundamental idea common to them all, from which all their developments spring. I should say first that Riemann devoted a great deal of sustained attention to physical questions. Brought up in the great tradition symbolized by the names of Gauss and Wilhelm Weber together, and influenced, on the other hand, by Herbart's philosophy, he was always at work, returning again and again to the search for a mathematical form%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0021}{Speech}{XVI}\WHead{L}{XVI}{F. KLEIN.}}%
\Folio{F-0021}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0021}{XVI}}%
in which the laws governing all natural phenomena could be expressed in one and the same way. These investigations, it seems, never reached any definite conclusion, and only short fragments on these subjects are to be found in Riemann's posthumous work. They discuss a few principles that have nothing in common but an idea widely accepted today, at least by the new school of physicists who follow Maxwell's lead in his electromagnetic theory of light. It is the hypothesis that space is filled with a continuously distributed fluid that is at the same time the vehicle for the manifestations of light, electricity, and gravity. I shall not dwell on these points, which are now only of historical interest. But there is one thing I want to emphasize: \textit{it is in this line of thought that we must look for the source of Riemann's developments in pure mathematics}. The role played in physics by the rejection of forces acting at a distance and by the explanation of phenomena through the internal forces of an ether that fills space, that role, I say, is played in mathematics by defining functions \textit{through their mode of existence in the infinitesimal domain and, consequently, in particular through the differential equations they satisfy}.

And just as in physics a particular phenomenon also depends on the overall arrangement of the conditions of the experiment, so Riemann singles out particular functions by assigning them different boundary conditions. The formula we need to study the function by calculation then emerges as the result of the investigation, not as its starting point. If I dared, to bring out the analogy, I would say that \textit{Riemann in mathematics and Faraday in physics advance along parallel lines}. This remark is, in the first place, a \textit{qualitative comparison} of the two ways of thinking. But I can also say that the \textit{reach} of the results%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0022}{Speech}{XVII}\WHead{R}{XVII}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}\WSig{R.}{}}%
\Folio{F-0022}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0022}{XVII}}%
these two inventors achieved is exactly the same when measured against the conditions in their respective fields.

In surveying the chief fields of Riemann's investigations along these lines, it is natural to begin with the branch most closely linked with his name, although he himself regarded the principles and methods he set out there only as evidence in support of lines of thought still more general and wider in scope. I mean the \textit{theory of functions of a complex variable}.

The fundamental principle of this theory is well known. In studying functions of a variable \(z\), we replace that variable by a quantity made up of two parts joined together, \(x+iy\), and carry out all operations on it, always taking account of the condition \(i^2=-1\).

As a result, we can understand all the known functions of one variable, as well as those of their properties that have already been studied, far better than we could before this method was used. To use Riemann's own words from the dissertation of 1851 (where he sketches the main lines of his original treatment of our theories): “There then appears (through this passage to complex values) a harmony, a regularity that would otherwise remain hidden.”

The founder of these theories is the great French mathematician Cauchy \WMark{(\textsuperscript{1})}\PrintNote{F-0022-1}{XVII}{\WMark{(\textsuperscript{1})}\, In this account I set aside Gauss, who here, as in other fields, was ahead of his time with fruitful discoveries, but published nothing about them at the time. It is very remarkable to find in Gauss principles of the theory of functions that point entirely in the direction of the methods Riemann later invented, and to find ideas passed along by an invisible chain stretching from the earlier inventor to the later one. --- (F. \textsc{Klein}).}, but it was in Germany that they first took on their modern character and that they were, so to speak,%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0023}{Speech}{XVIII}\WHead{L}{XVIII}{F. KLEIN.}}%
\Folio{F-0023}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0023}{XVIII}}%
brought to the very center of all our convictions in mathematics.

This is the result of the simultaneous efforts of the two creators whose names we shall often have occasion to mention together: Riemann on the one side, Weierstrass on the other.

The methods of these two geometers, though aimed at the same goal, are as different as they could be. The two seem to be at odds with one another; but if we look at things from a higher point of view, we see that they complement each other quite naturally.

Weierstrass defines functions of a complex variable analytically, using a formula common to them all, that of infinite power series. He avoids as far as possible the aids borrowed from geometry, and takes greater pleasure in the absolutely unassailable rigor of his methods of reasoning.

\medskip

Riemann begins (following the general principles I have already spoken of) by considering certain differential equations that the functions of \(x+iy\) satisfy. This plainly corresponds to the following physical way of looking at things. Let us set
\[
f(x+iy)=u+iv.
\]

Then, by virtue of these differential equations, each \textit{part of the function}, \(u\) as well as \(v\), appears as a \textit{potential} in the space of the two variables \(x\) and \(y\), and we can give a brief account of how Riemann proceeds by saying \textit{that he applies the fundamental theorems of potential theory to these parts of the function.} His starting point is thus rooted in mathematical physics. You see, then, gentlemen, that even in mathematics individuality plays a large part.

Notice, too, that potential theory, indispensable today as a tool used everywhere in%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0024}{Speech}{XIX}\WHead{R}{XIX}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0024}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0024}{XIX}}%
the study of electrical phenomena and in the other branches of mathematical physics, was still almost new in Riemann's time. Green had indeed published his fundamental work in 1828, but it had long gone unnoticed. Then comes Gauss in 1839. It was chiefly Dirichlet's lectures that spread the theory and carried the development of its main theorems further, in Germany at least. It is directly to these lectures that Riemann's work is linked.

So Riemann was the first to take the step of giving potential theory a fundamental place in mathematics; and then, in another direction, we come to his invention of \textit{geometrical constructions}, or, as I would rather say, \textit{geometrical creations}, which, if you will allow me, I shall speak about for a moment.

As a first step Riemann always takes the equation
\[
u+iv=f(x+iy)
\]
as a mapping from the \((x, y)\) plane to a \((u, v)\) plane. We find that this mapping is conformal, in other words that it preserves angles, and it can likewise be characterized by this property. We thus have at our disposal a new way to define functions of \(x+iy\). From this point of view Riemann develops his marvelous theorem: there always exists a function \(f\) by means of which any simply connected domain in the \((x, y)\) plane can be mapped onto any given simply connected domain in the \((u, v)\) plane. This function is completely determined apart from three constants, which remain arbitrary.

He also introduces the representation so famous today under the name of a \textit{Riemann surface}: that is, a surface of several sheets covering the plane, the sheets joined to one another at what are called \textit{branch} \textit{points}. That was the hardest concept to picture, but what a wealth of results it yielded! Every day we see how extremely hard it is for a beginner to picture the way that%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0025}{Speech}{XX}\WHead{L}{XX}{F. KLEIN.}}%
\Folio{F-0025}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0025}{XX}}%
Riemann surfaces exist, but we also know that they have the whole theory of functions in hand as soon as they master this fundamental method of representation.

The Riemann surface gives us the means to understand and grasp the behavior of many-valued functions of \((x+iy)\). Indeed, on this surface too there are potentials analogous to those of the ordinary plane (which is covered by only one sheet), and we can study their properties in the same way; the method of conformal mapping is no less applicable here. We also have a fundamental principle of classification in the \textit{order of connectivity} of surfaces; that is what we call the number of \textit{cross-cuts} that can be made without breaking up the surface. Here is a new geometrical question that, elementary as it is, no one before Riemann had thought even to touch on.

Perhaps I have gone into too much detail on these questions. So I am all the more glad to add just this: these methods, which Riemann drew from physical intuition to apply to pure mathematics, have become, \textit{vice versa}, of the greatest importance for the study of mathematical physics. Whenever and wherever we are dealing with \textit{steady currents} of fluids in two-dimensional domains, Riemann's principles apply generally. In this way a whole series of most interesting problems that once seemed insoluble have been solved. From this point of view, one of the most famous examples is Helmholtz's determination of the shape of a free fluid jet. There is another application, perhaps a little less well known, in which Riemann's principles come together most happily. I mean the \textit{theory of minimal surfaces}.

Riemann's own investigations on this subject appeared in 1867, shortly after his death, almost at the same time as Weierstrass's parallel investigations on the same subject. From that day on, Schwarz and others studied the question and took it much further. The problem is to determine the shape of surfaces of%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0026}{Speech}{XXI}\WHead{R}{XXI}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0026}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0026}{XXI}}%
\textit{least} area with a given fixed boundary; in physics we would speak of the equilibrium shape of a fluid film held in a given frame. And what is quite remarkable is that, with Riemann's methods, in the simplest cases the functions that have long been well understood in analysis are enough to solve the problem.

Clearly, the applications I am speaking of are only one side of the question, for the principal importance of the methods that belong to the general theory of functions undoubtedly lies on the side that touches \textit{pure} mathematics. I must try to develop this line of thought more precisely, as the importance of the subject demands, without assuming that my listeners already know it in depth.

Allow me to answer, at the outset, a general question, that of progress in pure mathematics. To those outside this science, there may seem to be something arbitrary about the way it advances, for anyone who is not on their own ground here lacks a clearly defined point of comparison to focus on. And yet there is a sure guide, and in a more restricted sense it is well known in all the other pursuits of the human mind.

\medskip

\textit{It is historical continuity. Pure mathematics advances as we probe familiar problems in greater depth and detail with new methods. As we come to understand the old problems better, new ones present themselves of their own accord.}

\medskip

Starting from this principle, we must take a look at what had already been worked out in the theory of functions and was available to Riemann at the beginning of his career. It had been discovered that among the analytic functions of one variable, that is, functions of \((x + iy)\), three broad categories deserve particular attention.

First come \textit{algebraic} functions, which are defined%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0027}{Speech}{XXII}\WHead{L}{XXII}{F. KLEIN.}}%
\Folio{F-0027}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0027}{XXII}}%
by a finite number of elementary operations (addition, multiplication, division), and are thus set against \textit{transcendental} functions, which it takes an infinite sequence of such operations to specify. Among the latter the simplest that first present themselves are naturally, on the one hand, the logarithms, and on the other, the trigonometric functions, sine, cosine, and so on. Further investigations had then led, on the one hand, to the \textit{elliptic functions}, which come from inverting the elliptic integral of the first kind, and on the other, to other functions related to Gauss's \textit{hypergeometric series}: the spherical harmonics, the Bessel functions, the gamma function, and so on.

Riemann's glory can be summed up in a few words: in each of these three broad categories of functions he found results and methods unknown before him, and his discoveries form a source that, far from running dry, grows more fruitful every day. A few details will help us see this better.

The study of \textit{algebraic functions} comes down essentially to that of \textit{algebraic curves}, whose properties geometers study, whether they count themselves among the followers of \textit{analytic geometry}, in which formulas play the principal part, or of \textit{synthetic geometry} in the sense of Steiner and von Staudt, in which they study how curves are generated using point rows or pencils of rays. The essentially new point of view that Riemann introduced into this theory is that of the general one-to-one transformation. From that moment on, algebraic curves, with their immense number of forms, are brought together into broad categories. Setting aside the special properties of the particular shape of each curve, we take up the general study of the properties common to all the curves thus brought together. Geometers were quick to study the results these methods yielded from their own particular points of view and to go further along this road, Clebsch above all. He immediately attacked the problem of bringing these methods into the study%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0028}{Speech}{XXIII}\WHead{R}{XXIII}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0028}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0028}{XXIII}}%
of algebraic figures in several dimensions. Geometry on curves must now try to make all of Riemann's \textit{methods} and \textit{conceptions} its own, in all their depth. A first step already taken is to construct on the curve itself a kind of counterpart, an image of the two-dimensional Riemann surface, which can be done in many ways. The advance still to be made would be to learn to carry out, by means of this image of the Riemann surface, the investigations that arise in applying the methods of the theory of functions.

The theory of \textit{elliptic integrals} was extended to the most general integrals of algebraic functions after the Norwegian Abel had published his first fundamental investigations in the decade beginning with the twentieth year of the century. It will always be counted as one of Jacobi's finest claims to glory that, by a kind of divination, he managed to pose an inversion problem for these integrals that, like direct inversion in the case of the elliptic integral, leads to single-valued functions. The explicit and complete solution of this inversion problem is the central question, one that Weierstrass and Riemann finally solved at the same time, though by different means.

Riemann's great memoir \textit{On Abelian functions}, in which he published his theory in 1857, has always been considered the most brilliant of all the marvelous productions of his genius. For he reaches his results without laborious means, by reasoning directly from the geometrical methods we have touched on.

Some time ago \WMark{(\textsuperscript{1})}\PrintNote{F-0028-1}{XXIII}{\WMark{(\textsuperscript{1})}\, \textit{Ueber Riemann's Theorie der algebraischen Functionen und ihrer Integrale}, by F. Klein; Leipzig, Teubner, 1882. --- An English translation by Miss F. Hardcastle has recently been published by Macmillan and Co. in London. --- See also Klein-Fricke, \textit{Elliptische Modulfunctionen}, vol.\,I, p.\,492 and following, as well as Mr. Klein's lithographed course, \textit{Riemannsche Flächen}. --- (L. L.).}, I proved that the results%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0029}{Speech}{XXIV}\WHead{L}{XXIV}{F. KLEIN.}}%
\Folio{F-0029}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0029}{XXIV}}%
Riemann found for integrals, as well as his conclusions about algebraic functions, can be reached in a particularly clear way by considering steady currents of a fluid, say electric currents, on arbitrary closed surfaces in space. But all this concerns only the first part of Riemann's work. The second part, on theta series, is perhaps even more remarkable. Here we come to the wonderful result that the theta series required to solve Jacobi's inversion problem are not the most general theta series; and with that a new question presents itself: to determine the role of the general theta series in this theory.

As Mr. Hermite has remarked, Riemann already knew the theorem published later by Weierstrass and treated more recently by Picard and Poincaré, which shows that theta series suffice to represent the most general periodic functions of several variables.

\medskip

But I cannot go into any more detail on these questions here.

It would be all the more venturesome to give an account of the developments that followed Riemann's \textit{Abelian functions} because Weierstrass's extensive investigations on the same subject are still known only from a few notebooks of lectures from that great geometer's courses. I shall confine myself to this one further remark: the important work by Clebsch and Gordan, which appeared in 1866, aimed chiefly to prove Riemann's results by linking them to analytic geometry and the study of algebraic curves. At the time, Riemann's methods were something of a mystery reserved for his own students, and other mathematicians looked on them at first with distrust. But today, I must say again, as I did in speaking of curves, the progress of Science has necessarily made all of Riemann's methods an integral part of the common stock of all%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0030}{Speech}{XXV}\WHead{R}{XXV}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}\WSig{R.}{\textit{b}.}}%
\Folio{F-0030}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0030}{XXV}}%
mathematicians. From this point of view it is interesting to read the most recent treatises published in France \WMark{(\textsuperscript{1})}\PrintNote{F-0030-1}{XXV}{\WMark{(\textsuperscript{1})}\, See \textsc{Picard}, \textit{Traité d'Analyse}, vols. I, II, III, published 1893-1894-1895. --- \textsc{Appell} and \textsc{Goursat}, \textit{Théorie des fonctions algébriques et de leurs intégrales}, with a preface by Mr. Hermite; 1894. Paris, Gauthier-Villars et fils. --- (F. \textsc{Klein}).}.

The third broad category of functions I spoke of takes in the laws of dependence associated with Gauss's \textit{hypergeometric series}. Taken more broadly, these are functions that can be defined by linear differential equations with algebraic coefficients. During his lifetime Riemann published only a first paper (1856) on this subject. It deals with the hypergeometric case itself and proves, in a quite extraordinary way, that all the remarkable properties of the hypergeometric function already known can be deduced, without any further calculation, from the way the function behaves on circuits around the critical points. From his posthumous manuscripts we now know along what analogous lines he meant to approach the general theory of linear differential equations of order \(n\): here, too, the group of linear substitutions that the solutions admit on circuits around the critical points comes first and provides the principal characteristic for classification.

The principle of this method, which up to a point parallels Riemann's treatment of Abelian integrals, has not yet been fully applied in the full generality he had in mind. The many investigations on differential equations published by other geometers in the last thirty years have so far brought together only a few parts of this theory. In this connection we must mention in particular Fuchs's investigations.

Moreover, so long as we restrict ourselves to linear differential equations of the \textit{second} order, this theory admits of a simple geometrical interpretation. We are led to consider the conformal mapping of the region in which the%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0031}{Speech}{XXVI}\WHead{L}{XXVI}{F. KLEIN.}}%
\Folio{F-0031}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0031}{XXVI}}%
independent variable ranges, given by the quotient of two particular solutions of the differential equation.

In the simple case of the hypergeometric function, we get a conformal mapping of a half-plane onto a triangle whose sides are arcs of circles, and thus pass in a remarkable way to investigations that belong to spherical trigonometry. In general, there are cases in which the inverse is single-valued, and this gives us access to those remarkable functions of one variable that, like periodic functions, are reproduced unchanged by infinitely many linear transformations and that I have accordingly called \textit{automorphic functions}. These developments, which at present occupy those who take the theory of functions as their subject of study, are all to be found in a general and more or less explicit form in the manuscripts Riemann left, most notably in the work on \textit{minimal surfaces} that I have already mentioned. I cannot pass over in silence Schwarz's memoir on the hypergeometric series or the investigations in which Poincaré cleared the way for the theory of automorphic functions. This broad category also includes the study of elliptic modular functions and of the functions of the regular solids.

\bigskip

I cannot finish this account of Riemann's writings on the theory of functions without speaking of a memoir that stands apart. This memoir contains interesting contributions to the theory of definite integrals and has become one of the most famous, above all for an application Riemann makes to a problem in number theory. The question is the \textit{law governing the distribution of prime numbers in the sequence of natural numbers}.

Riemann gives an asymptotic expression for it that comes substantially closer to the results of actual counts than any of the formulas that had been inferred by induction from those very counts.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0032}{Speech}{XXVII}\WHead{R}{XXVII}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0032}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0032}{XXVII}}%
Two important remarks go with this. First of all, please notice the wonderful connection among the various branches of higher mathematics: here is a problem that seems to belong to the elements of number theory and that finds a quite unexpected solution through the subtlest investigations in the theory of functions. Next, I must point out that Riemann's proofs, as he himself observes, are incomplete, and that even today, despite many efforts of late, no one has yet been able to establish them without leaving some gaps. Riemann must have done a good deal of work by intuition alone. And it must be said that this applies also to the way he laid down the basic principles of the theory of functions.

For he uses there a line of reasoning often used in mathematical physics, which, in honor of his teacher Dirichlet, he called \textit{Dirichlet's principle}. The problem is to find a continuous function for which a certain double integral is to attain a minimum, and the principle \WMark{(\textsuperscript{1})}\PrintNote{F-0032-1}{XXVII}{\WMark{(\textsuperscript{1})}\, By \textit{principle} I mean here, contrary, then, to a very widespread usage, the chain, the course of the reasoning, and not the results we deduce from it. In this connection I call attention to a memoir by W. Thomson (Lord Kelvin), published in 1847 in Liouville's \textit{Journal de Mathématiques}, vol. XII, which German geometers have studied too little. The principle in question is stated there in great generality. --- (F. \textsc{Klein}).} just mentioned tacitly assumes, in treating the problem, that the \textit{existence} of such a function is self-evident.

Now Weierstrass showed that there is a flaw in this inference. It might\Sic{167}, in fact, be that the minimum we are looking for is only a limit that we can never attain in the domain of continuous functions. A large part of Riemann's developments would then be in danger of collapse. But no, quite the contrary: despite this, the fruitful results Riemann establishes with that principle are all perfectly correct, as Carl Neumann and Schwarz later proved in detail%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0033}{Speech}{XXVIII}\WHead{L}{XXVIII}{F. KLEIN.}}%
\Folio{F-0033}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0033}{XXVIII}}%
with complete rigor. So we must suppose that Riemann originally drew the theorems themselves from physical intuition, which once again proved itself a method of discovery (\textit{heuristisch}), and that if he afterward turned to the line of reasoning in question, it was to keep the ideas in order and the mathematical procedures all of a piece. And, as the fuller discussion in the dissertation indicates, Riemann sensed certain difficulties perfectly well, but did not dwell on them as much as he needed to, seeing that those immediately around him, and Gauss himself, had accepted similar reasoning in analogous cases.

We have now finished with complex variables. They make up the only field that Riemann worked through completely. His other memoirs are more in the nature of separate pieces. But let us hasten to add that we would get a very inadequate picture of the great mathematician Bernhard Riemann if we were to leave this other work aside. For, apart from the very remarkable results he achieves in it, it gives us an indication of the broad approach he cared about and the program of work he hoped to carry through. And each of these contributions has a dominant and decisive influence, which I want to set out for you, on the subsequent advances of Science.

Before anything else, let me say again that the treatment Riemann used in the theory of functions of a complex variable, which starts from the partial differential equation for the potential, is only \textit{one} example of the analogous treatment he envisaged for all the other problems in physics that lead to partial differential equations, or to differential equations in general. He aimed to find out what discontinuities are compatible with differential equations, and how far solutions can be determined by the discontinuities that occur and the auxiliary conditions of the problem. To carry through this program, which has since been advanced from many different sides and%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0034}{Speech}{XXIX}\WHead{R}{XXIX}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0034}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0034}{XXIX}}%
in recent years has been taken up above all by the French school of geometers, with quite exceptional success, \textit{is to aim at nothing less than setting the methods of integration of mechanics and mathematical physics systematically on new foundations}.

Along these lines, Riemann himself treated only one problem in detail. This is the subject of the memoir \textit{On the propagation of plane air waves of finite amplitude} (1860).

In the linear partial differential equations of mathematical physics, we must distinguish two main types: the elliptic type, with the differential equation for the potential as its simplest example, and the hyperbolic type, whose simplest example is the differential equation for vibrating strings. Alongside them, as a transitional case between them, is the parabolic type, to which, for example, the differential equation for heat conduction belongs.

Picard's recent investigations have proved that the methods of integration used in potential theory can in general be extended, with a suitable modification, to differential equations of elliptic type. But what happens with the other types? From this point of view Riemann's memoir is a very important first contribution. He shows what quite remarkable changes must be made to the familiar boundary-value problem of potential theory and to its solution by means of Green's function if the subsequent development is to remain valid in the case of differential equations of hyperbolic type. But Riemann's memoir is particularly interesting from other points of view as well.

Reducing the problem named in the title to a linear differential equation is already a very important result. Then, throughout the memoir, we find a method that will certainly not surprise physicists: \textit{it is the graphical treatment of the problem}. I may make this the subject of a%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0035}{Speech}{XXX}\WHead{L}{XXX}{F. KLEIN.}}%
\Folio{F-0035}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0035}{XXX}}%
remark of its own. The method is little valued these days by mathematicians accustomed to abstract investigations. It is all the more gratifying, then, to see a mathematical authority like Riemann use it when the occasion arises and know how to draw the most remarkable consequences from it.

\bigskip

We still have to speak of the two great sketches Riemann presented in 1854, at the age of 28, at the time of his “habilitation”: the memoir \textit{On the hypotheses which lie at the foundations of geometry} and the paper \textit{On the representability of a function by a trigonometric series}. It is extraordinary how differently mathematicians at large have judged these two works. The \textit{hypotheses which lie at the foundations of geometry} have long since been given the reception the work deserved, especially since Helmholtz turned his attention to it, as many of you know; but the study of trigonometric series was for a very long time known only to a small circle of mathematicians. Nevertheless, the results it contains, or rather, I would say, the considerations to which the study gave rise and those connected with them, are of the highest interest when we look at the theories of Science from a philosophical point of view.

\bigskip

As for the \textit{hypotheses of geometry}, I do not intend to dwell on the philosophical bearing of the question, as I have nothing new to say about it today. In this discussion, for mathematicians it is less a matter of where the geometrical axioms come from than of how they are logically related. The most famous question concerns the parallel axiom.

The investigations of Gauss, Lobachevsky, and Bolyai (to cite only the most famous names) have proved, as you know, that the parallel axiom is in no way a consequence of the remaining axioms and that if we set this%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0036}{Speech}{XXXI}\WHead{R}{XXXI}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0036}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0036}{XXXI}}%
axiom aside, we can build a perfectly logical general geometry that includes ordinary geometry as a special case.

Riemann gave these important investigations a new and distinctive turn by setting out the principles of \textit{analytic} geometry.

Space then presents itself to him as a special case of a triply extended manifold, in which the square of the line element is expressed by a quadratic form in the differentials of the coordinates. I shall say no more about the particular geometrical results he reaches in this way, still less about the further developments of these theories. The essential thing to notice in this connection is that here, too, Riemann remained faithful to his fundamental idea: \textit{To grasp the properties of things from the way they exist in the infinitely small.} He thus opened the way to a new chapter of differential calculus: \textit{the study of quadratic differential expressions in any number of variables}; and, in conjunction with this, to \textit{the study of the invariants of these differential expressions under arbitrary transformations of the variables}. To round out what I have said so far in this address, I shall try for a moment to bring out the abstract side of these questions.

In seeking and discovering mathematical laws, it certainly does make a difference whether or not we attach a definite meaning to the symbols we work with; for a concrete presentation gives us the connection among ideas that is to lead us forward. To support this, I need only repeat what I have already said about the close relation between Riemann's mathematics and mathematical physics. But quite apart from this, the results of investigations in pure mathematics stand far above all particularizations of this kind. What we have is a general logical \textit{scheme}, a system whose particular content is a matter\Sic{168} of indifference, since that content can be chosen in various ways. From this point of view it is%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0037}{Speech}{XXXII}\WHead{L}{XXXII}{F. KLEIN.}}%
\Folio{F-0037}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0037}{XXXII}}%
no wonder that later (1864), in his memoir in response to a prize problem set by the Paris Academy of Sciences, Riemann applied the principles of his memoir on the hypotheses of geometry to the differential equations of a problem in heat conduction, a problem, then, that certainly has nothing to do with the hypotheses of geometry. It is in this same sense that present investigations into the equivalence and classification of the most general problems of mechanics are related to the same subject. For, following Lagrange and Jacobi, we can represent the differential equations of mechanics by making them depend on a single quadratic form in the differentials of the coordinates.

\bigskip

I come at last to the work \textit{on trigonometric series}, which I deliberately saved for the end, because this memoir brings out one last essential feature in the portrait of Riemann. In the brief accounts I gave earlier, I was always able to draw on familiar ideas from physics or geometry. But Riemann's profound and penetrating genius was not content just to make use of geometrical and physical intuition. He went further, taking up the criticism of Science itself and asking whether the mathematical relations drawn from those intuitions are necessary.

In a word, what is at issue is the \textit{principles of infinitesimal analysis}. In the works we have already reviewed, Riemann touched on the questions that now concern us only in passing or by a roundabout route. Things are quite different in this work on trigonometric series. Unfortunately he deals with only a few problems, which may be summed up as follows: can a function be discontinuous at every point, and, for functions of so general a nature, are there circumstances in which we can still speak of integration? But Riemann treats this problem with such mastery that the investigations of other scholars into the very principles of analysis received an%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0038}{Speech}{XXXIII}\WHead{R}{XXXIII}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0038}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0038}{XXXIII}}%
extraordinary impetus. Tradition has it that later Riemann himself would point out to his students the following fact, found in the work, as the most wonderful result of modern criticism: the existence of continuous functions that cannot be differentiated at any point. To be sure, we later learned more about such \textit{illogical} functions, to use an expression long current, through the investigations of Weierstrass, who contributed most to this \textit{theory of real functions of real variables}, as the whole field is called, and who did more than anyone to develop it in its present rigorous form.

For my part, I consider Riemann's work on trigonometric series, in its basic principles, to be in perfect accord with Weierstrass's methods of exposition: on this question Weierstrass banishes geometrical intuition completely and works only with arithmetical definitions. But I cannot imagine that Riemann, in his heart of hearts, could ever have looked on geometrical intuition, as certain zealous representatives of ultramodern mathematics do, as something contrary to the mathematical spirit and bound to lead to false conclusions. On the contrary, he must have thought that in the difficulties that arise here it is possible to find ground for reconciliation.

This is just what brings us to touch on a question that may be of the first importance for the development of pure science today.

From the beginning of their studies, those who take up our science are learning more and more, day by day, about the intricate and delicate relations whose possibility modern analysis has revealed. This is certainly a good thing, but it may have a consequence that is worth thinking about: young mathematicians may become too wary of stating definite theorems and may lack that freshness of ideas without which, even in Science, one cannot contribute to%
\endgroup\ifhmode\space\fi%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0039}{Speech}{XXXIV}\WHead{L}{XXXIV}{F. KLEIN.}}%
\Folio{F-0039}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0039}{XXXIV}}%
progress. On the other hand, most of those who work on applications believe they can spare themselves the trouble of considering all the difficult investigations we have just mentioned. In doing so, they cut themselves off from rigorous Science and tend to develop a special kind of mathematics for their own use, like a sucker that comes up out of the ground and drains strength from the old tree as it grows.

We must join all our forces to overcome this danger of a split. Allow me to make clear where I stand on this with two articles of faith.

I believe, first, that the shortcomings mathematicians find in geometrical intuition are only temporary, and that we can develop intuition to the point where it lets us grasp the abstract considerations of analysts, at least \textit{in their general direction}.

I believe, next, that with trained intuition developed in this way, our ability to apply our science to the circumstances of the external world will never change in any fundamental way, provided we are always quite resolved to look on such applications, in general, as a kind of \textit{interpolation} that represents the relations accurately enough for the practical purpose at hand, but with only limited accuracy.

\bigskip

With these remarks I conclude the address you have been kind enough to listen to so patiently. You will have seen that in the mathematical sciences there is not a moment's pause, and that activity is just as unceasing in them as in the natural sciences. And this is a general law. There are, to be sure, many people working to advance Science, but it owes its new and fruitful impulses to very few eminent investigators. The period of activity and influence of these great men is not confined to the brief span of their time on earth; their work goes on, for every day we grasp their deep thoughts more fully. There can be no doubt that this is so with Riemann.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0040}{Speech}{XXXV}\WHead{R}{XXXV}{RIEMANN AND HIS INFLUENCE ON MODERN MATHEMATICS.}}%
\Folio{F-0040}{French edition\enspace / \enspace Klein}{rie-more}{\PrintNumber{F-0040}{XXXV}}%
I hope I have succeeded today in leading you to see this address not as a picture of an age already past, inspired by reverent admiration for the master, but rather as a report on the vital questions that determine the character of modern mathematical science.

\bigskip

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(72,6)(-36,-3)
\put(-36,0){\line(1,0){72}}
\polygon*(-32,0)(-20,1.3)(-10,0)(-20,-1.3)
\put(-6,0){\circle*{4.5}}
\put(0,0){\circle*{4.5}}
\put(6,0){\circle*{4.5}}
\polygon*(10,0)(20,1.3)(32,0)(20,-1.3)
\end{picture}
\end{center}%
\par\endgroup%
\Needspace{.38\textheight}\bigskip%
\bookmark[dest=rie-en-F-0166,level=1]{VI. Theory of Abelian functions, extract on pp. 125--128}%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0166}{VI}{125}\WHead{R}{125}{THEORY OF ABELIAN FUNCTIONS.}}%
\Folio{F-0166}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0166}{125}}%
So let us denote the expression that is to represent \(s'\) by \(\dfrac{\psi(\overset{\nu}{s}, \overset{\mu}{z})}{\chi(\overset{\nu}{s}, \overset{\mu}{z})}\), and let moreover \(\nu \geqq n - 1\), \(\mu \geqq m - 1\). When two branches of the function \(s\) become equal without continuing into one another, so that at two distinct points of the surface T we have \(z = \delta\), \(s = \gamma\)\Sic{169}, then \(s'\) will in general take different values at these two points. For \(\psi - s'\chi = 0\) to hold everywhere, we must therefore have, for two different values of \(s'\),
\[
\psi(\gamma, \delta) - s'\chi(\gamma, \delta) = 0,
\]
\noindent and consequently
\[
\chi(\gamma, \delta) = 0 \qquad \text{and} \qquad \psi(\gamma, \delta) = 0.
\]

The functions \(\chi\) and \(\psi\) therefore vanish for the \(r\) pairs of values \((s = \gamma_{\rho},\ z = \delta_{\rho})\) [p.~120] \WMark{(\textsuperscript{1})}\PrintNote{F-0166-1}{125}{\WMark{(\textsuperscript{1})}\, As indicated earlier, we consider here only the case in which the branch points of the function \(s\) coincide only in pairs and cancel one another. In general, at a point of T where, in accordance with \S~6, branch points coincide that cancel one another when T winds \(\rho\) times around this point, the functions \(\chi\) and \(\psi\) must become infinitely small like \(\mathrm{F}'(s)\,dz^{\frac{1}{\rho}-1}\), so that, in the expansion of the function to be represented in integral powers of \((\Delta z)^{\frac{1}{\rho}}\), the first terms can take arbitrary values. --- (\textsc{Riemann}.)}.

The function \(\chi\) vanishes for a value of \(z\) for which this function of \(z\), which is single-valued and finite for finite \(z\),
\[
\mathrm{K}(z) = a_0^{\nu}\,\chi(s_1)\,\chi(s_2)\Wdots{3}\chi(s_n),
\]
\noindent equals zero. For infinite \(z\) this function becomes infinite of order \(m\nu + n\mu\); it is therefore a polynomial of degree \(m\nu + n\mu\).

For the pairs of values \((\gamma, \delta)\), two factors of the product \(\prod\limits_{i}\chi(s_i)\) become infinitely small of the first order, and so \(\mathrm{K}(z)\) becomes infinitely small of the second order. Hence \(\chi\) will also be infinitely small of the first order for
\[
i = m\nu + n\mu - 2r
\]
\noindent pairs of values of \(s\) and \(z\), that is, points on T.%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0167}{VI}{126}\WHead{L}{126}{FIRST PART. --- PAPERS PUBLISHED BY RIEMANN.}}%
\Folio{F-0167}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0167}{126}}%
If \(\nu > n - 1\), \(\mu > m - 1\), the value of the function \(\chi\) does not change when we replace
\[
\chi(\overset{\nu}{s}, \overset{\mu}{z})
\]
\noindent by
\[
\chi(\overset{\nu}{s}, \overset{\mu}{z}) + \rho(\overset{\nu-n}{s},\ \overset{\mu-m}{z})\,\mathrm{F}(\overset{n}{s}, \overset{m}{z}),
\]
\noindent where \(\rho\) is arbitrary. So among the coefficients of this expression there are
\[
(\nu - n + 1)(\mu - m + 1)
\]
\noindent that can be chosen arbitrarily. Now if, among the
\[
(\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1)
\]
\noindent that remain, we determine \(r\) as linear functions of the others in such a way that \(\chi\) vanishes for the \(r\) pairs of values \((\gamma, \delta)\), the function \(\chi\) still contains
\[
\begin{aligned}
\varepsilon &= (\mu + 1)(\nu + 1) - (\nu - n + 1)(\mu - m + 1) - r\\
&= n\mu + m\nu - (n - 1)(m - 1) - r + 1
\end{aligned}
\]
\noindent arbitrary constants. We therefore have
\[
i - \varepsilon = (n - 1)(m - 1) - r - 1 = p - 1.
\]

Now if we choose \(\mu\) and \(\nu\) so that \(\varepsilon > m'\), we can determine \(\chi\) in such a way that for \(m'\) arbitrarily given pairs of values this function becomes infinitely small of the first order; and then, if \(m' > p\), we can choose \(\psi\) so that \(\frac{\psi}{\chi}\) remains finite for all the other values.

For \(\psi\) is likewise a homogeneous linear function of \(\varepsilon\) arbitrary constants, and so, if \(\varepsilon - i + m' > 1\), we can determine \(i - m'\) of them as linear functions of the rest in such a way that \(\psi\) also vanishes for the \(i - m'\) pairs of values of \(s\) and \(z\) for which \(\chi\) is still infinitely small of the first order. The function \(\psi\) therefore contains
\[
\varepsilon - i + m' = m' - p + 1
\]%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0168}{VI}{127}\WHead{R}{127}{THEORY OF ABELIAN FUNCTIONS.}}%
\Folio{F-0168}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0168}{127}}%
\noindent arbitrary constants, and so \(\frac{\psi}{\chi}\) can represent every function \(s'\).

\begin{center}
\S\ \textbf{IX}.
\end{center}

Since the functions \(\frac{d\omega}{dz}\) are algebraic functions of \(z\) that branch like \(s\), they can, by the theorem just proved, be expressed rationally in \(s\) and \(z\), and all the functions \(\omega\) can be represented as integrals of rational functions of \(s\) and \(z\).

If \(w\) denotes a function \(\omega\) that is finite everywhere, \(\frac{dw}{dz}\) will be infinite of the first order at every simple branch point of the surface T, since \(dw\) and \((dz)^{\frac{1}{2}}\) are infinitely small of the first order there. Everywhere else it remains continuous, and for \(z = \infty\) it is infinitely small of the second order. Conversely, the integral of a function that behaves in this way remains finite everywhere.

To express this function \(\frac{dw}{dz}\) as the quotient of two polynomials in \(s\) and \(z\), we must (by \S~VII) take as denominator a function that vanishes at the branch points and for the \(r\) pairs of values \((\gamma, \delta)\). The simplest way to meet this condition is to take a function that vanishes for these values alone, and
\[
\frac{\partial \mathrm{F}}{\partial s} = a_0 n s^{n-1} + a_1(n - 1) s^{n-2} + \Wdots{3} + a_{n-1}
\]
\noindent is such a function.

For infinite \(s\) this function becomes infinite of order \((n - 2)\) (since \(a_0\) is then infinitely small of the first order), and for infinite \(z\) it becomes infinite of order \(m\).

Moreover, since \(\frac{dw}{dz}\) must remain finite except at the branch points and must be infinitely small of the second order for infinite \(z\), the numerator must be a polynomial \(\mathrm{F}(\overset{n-2}{s},\ \overset{m-2}{z})\) that vanishes for the \(r\) pairs of values \((\gamma, \delta)\) (p.~121).%
\par\endgroup%
\begingroup%
\selectlanguage{english}%
\PrintInfo{\WPage{F}{0169}{VI}{128}\WHead{L}{128}{FIRST PART. --- PAPERS PUBLISHED BY RIEMANN.}}%
\Folio{F-0169}{French extract\enspace / \enspace VI}{rie-more}{\PrintNumber{F-0169}{128}}%
We therefore have
\[
w = \int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,dz}{\dfrac{\partial \mathrm{F}}{\partial s}} = -\int \frac{\varphi(\overset{n-2}{s},\ \overset{m-2}{z})\,ds}{\dfrac{\partial \mathrm{F}}{\partial z}},
\]
\noindent where \(\varphi = 0\) for \(s = \gamma_{\rho}\), \(z = \delta_{\rho}\), with \(\rho = 1,\ 2,\ \Wdots{3},\ r\).

The function \(\varphi\) contains \((n - 1)(m - 1)\) constant coefficients. When \(r\) of them are determined as linear functions of the rest in such a way that \(\varphi = 0\) for the \(r\) pairs of values \(s = \gamma\), \(z = \delta\), there still remain \((m - 1)(n - 1) - r\), that is, \(p\), that are arbitrary, and \(\varphi\) takes the form
\[
\alpha_1\varphi_1 + \alpha_2\varphi_2 + \Wdots{3} + \alpha_p\varphi_p,
\]
\noindent where the \(\varphi_1\), \(\varphi_2\), \(\Wdots{3}\), \(\varphi_p\) are particular functions \(\varphi\), none of which is a linear function of the others, and where \(\alpha_1\), \(\alpha_2\), \(\Wdots{3}\), \(\alpha_p\) denote arbitrary constants.

As the most general expression for \(w\) we get, as we did earlier \WMark{(\textsuperscript{1})}\PrintNote{F-0169-1}{128}{\WMark{(\textsuperscript{1})}\, \textit{See} \S~IV. --- (L.~L.)} in a different way,
\[
\alpha_1 w_1 + \alpha_2 w_2 + \Wdots{3} + \alpha_p w_p + \text{const.}
\]

The functions \(\omega\) that do not remain finite everywhere, and hence the integrals of the second and third kinds, can be expressed rationally in \(s\) and \(z\) by the same principles. But we will not dwell on this, since the general rules of the preceding section need no further explanation, and since the theory of the functions \(\vartheta\) will give us the first occasion to come back to it and to consider particular forms of these integrals.

\begin{center}
\S\ \textbf{X}.
\end{center}

The function \(\varphi\) will be infinitely small of the first order not only for the \(r\) pairs of values \((\gamma, \delta)\), but also for
\[
m(n - 2) + n(m - 2) - 2r,
\]%
\par\endgroup%
\ReadEnd

\clearpage\begingroup\normalfont\normalsize\pagestyle{empty}
\definecolor{AppInk}{HTML}{1E3546}\definecolor{AppTeal}{HTML}{185964}\definecolor{AppRed}{HTML}{88471F}
\definecolor{AppLine}{HTML}{A8BBC0}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\setlength{\emergencystretch}{2em}
\newcommand{\ApGo}[2]{\hyperlink{#1}{\textcolor{AppTeal}{#2}}}
\newcommand{\ApRule}{{\color{AppLine}\hrule height .48pt}}
\newbox\AppSheet
\newcommand{\ApBegin}[4]{\clearpage\thispagestyle{empty}\hypertarget{#1}{}%
\bookmark[dest=#1,level=#2]{#3}\noindent{\small\sffamily\bfseries\color{AppRed}EDITORIAL APPENDIX\hfill #4}\par
\vspace{7pt}{\LARGE\color{AppInk}#3\par}\vspace{9pt}\ApRule\vspace{9pt}}
\newcommand{\ApStart}{\setbox\AppSheet=\vbox\bgroup\hsize=\linewidth\raggedright}
\newcommand{\ApFinish}[1]{\par\egroup
\typeout{APPSIZE #1 \the\dimexpr\ht\AppSheet+\dp\AppSheet\relax\space IN \the\textheight}%
\ifdim\dimexpr\ht\AppSheet+\dp\AppSheet\relax>\dimexpr\textheight-116pt\relax
\hbox to\linewidth{\hfil\resizebox*{!}{\dimexpr\textheight-116pt\relax}{\box\AppSheet}\hfil}%
\else\unvbox\AppSheet\fi\par\vfill\ApRule\medskip\noindent{\small\sffamily \ApGo{rie-title}{Title}\quad\ApGo{rie-notation}{Notation}\quad\ApGo{rie-terms}{Glossary}\quad\ApGo{app-R-bib}{English references}\quad\ApGo{rie-misprints}{Misprints}\quad\ApGo{rie-sources}{Sources}\hfill\thepage\par}\clearpage}
\newcommand{\ApCol}[2]{\parbox[t]{#1\linewidth}{\raggedright\strut#2\strut}}
\newcommand{\ApCols}[4]{\noindent\ApCol{.345}{#1}\hfill\ApCol{.348}{#2}\hfill\ApCol{.172}{#3}\hfill\ApCol{.081}{\raggedleft#4}\par}
\newcommand{\ApLabel}{\ApStart\fontsize{10.5}{12.7}\selectfont
{\sffamily\bfseries\footnotesize\color{AppInk}\ApCols{Source expression}{English rendering}{Print}{Ref.}}\vspace{4pt}\ApRule\medskip}
\newcommand{\ApItem}[8]{\noindent\ApCols{\hypertarget{app-R-term-#1}{}\ApGo{#2}{#3}}{\ApGo{#4}{#5}}{\footnotesize #6}{\sffamily\small\ApGo{app-R-ref-#7}{[#7]}}%
\if\relax\detokenize{#8}\relax\else\nobreak\noindent{\footnotesize\color{AppInk}\itshape #8\par}\fi\vspace{6.5pt}}
\newcommand{\ApBib}[4]{\par\noindent\ApCol{.082}{\hypertarget{app-R-ref-#1}{}{\sffamily\small\ApGo{app-R-term-#4}{[#1]}}}\hfill
 \ApCol{.91}{#2\enspace\href{#3}{\textcolor{AppTeal}{\footnotesize\sffamily Source}}}\par\vspace{9pt}}

\newcommand{\SignLine}[4]{\par\noindent\ApCol{.194}{\ApGo{rie-orig-#1}{\small\sffamily #2}}\hfill
 \ApCol{.216}{\ApGo{rie-en-#1}{\(\displaystyle #3\)}}\hfill\ApCol{.565}{#4}\par\vspace{11pt}}
\ApBegin{rie-notation}{0}{Reading the notation}{Riemann\enspace / \enspace 1 of 2}
\ApStart
\noindent The first column opens the AI-transcribed original. The symbol opens the English page. The forms below are those of the cited printings. Modern equivalents appear only as explanations.\par
\SectionLine{Surfaces and functions}
\SignLine{R-0021}{Works 5}{O,\ Q}{Points representing the values \(z=x+yi\) and \(w=u+vi\) in the two planes.}
\SignLine{R-0024}{Works 8}{m}{The number of sheets in a cycle. The order of the winding is \(m-1\).}
\SignLine{R-0084}{Works 68}{P}{The exponents and branch values in the array specify the function.}
\SignLine{R-0120}{Works 104}{T'}{A surface made simply connected by cuts. Values at corresponding points of the cut edges may differ.}
\SectionLine{The prime-counting paper}
\SignLine{R-0161}{Works 145}{\WRprod,\ \Wsum}{Product over the primes and sum over the positive integers in the opening formula. Neither sign carries printed limits.}
\SignLine{R-0161}{Works 145}{\varPi(s-1)}{Factorial function. In modern gamma notation this value is \(\Gamma(s)\).}
\SignLine{R-0162}{Works 146}{\int_\infty^\infty}{The endpoints refer to the path around the origin described in the text.}
\SignLine{R-0163}{Works 147}{\xi(t),\ tt}{The variable satisfies \(s=\tfrac12+ti\). The repeated letter in the cosine integral means \(t^2\).}
\SignLine{R-0164}{Works 148}{F(x)}{The prime count is averaged across a jump. The next page uses a lower-case letter for a different function.}
\SignLine{R-0165}{Works 149}{f(x)}{The weighted sum starts with \(F(x)+\tfrac12 F(x^{1/2})\). The inversion on \ApGo{rie-en-R-0168}{p.~152} distinguishes the two letters.}
\SignLine{R-0167}{Works 151}{\Wsum\nolimits^{\alpha}}{A high index denotes the variable of summation. The accompanying integral has lower limit \(x\).}
\ApFinish{rie-notation}
\ApBegin{rie-signs}{1}{Signs and conventions}{Riemann\enspace / \enspace 2 of 2}
\ApStart
\SectionLine{Later papers and Dedekind's explanations}
\SignLine{R-0373}{Works 357}{\varPi(n)}{The argument and recurrence identify the factorial function. Its shape is close to the product sign.}
\SignLine{R-0458}{Works 442}{a\Wconj a'}{The vertical line through the two bars expresses complex conjugacy.}
\SignLine{R-0473}{Works 457}{(x),\ E(x)}{The first sign denotes a residue of least absolute value, with a special convention at half-integers. The second denotes the greatest integer at most \(x\).}
\SignLine{R-0473}{Works 457}{\cos\tfrac{x^2}{2},\ \sin\varTheta^2}{\raisebox{12pt}[0pt][0pt]{\hypertarget{rie-squares}{}}The exponent belongs to the function: \((\cos\tfrac{x}{2})^2\) and \((\sin\varTheta)^2\). So on pp.~308, 332 and 457--459, and on p.~80 of the supplements. A small circle\,\Ring\ at the first such place on each of these pages leads here.}
\SignLine{R-0482}{Works 466}{1^z}{Dedekind writes \(1^z\) for \(e^{2\pi iz}\) in his explanation of the fragments.}
\SignLine{R-0482}{Works 466}{\omega,\ \eta(\omega)}{Here \(\omega=K'i/K\) is the complex ratio of periods and \(\eta\) is given by an infinite product.}
\SignLine{R-0542}{Works 526}{m_1,\ m_2}{Masses attached to the material points. The indices on the coordinates and forces identify the same points.}
\SectionLine{Supplements and Paris selection}
\SignLine{N-0588}{Suppl. 6}{\varepsilon,\ \varepsilon'}{The two rows of a theta characteristic. A prime distinguishes the second row.}
\SignLine{N-0677}{Suppl. 95}{\alpha:\beta:\gamma:\delta}{Proportions in the transformation of four parameters. The second set of parameters carries primes.}
\SignLine{N-0696}{Suppl. 114}{\text{W.-S., S.-S.}}{Winter and summer semesters in the lecture list. The repeated signs carry entries down the columns.}
\SignLine{F-0022}{Paris XVII}{x+iy}{The complex variable in Klein's account of Riemann's work.}
\SignLine{F-0166}{Paris 125}{\psi,\ \chi}{The numerator and denominator of the expression for \(s'\) in the extract from Laugel's translation.}
\SectionLine{Brackets and quotations}
\noindent Square brackets in the German text are the editors' additions to Riemann's papers, and the English keeps them. The French and Latin quotations stay in their language in the English text too; the English that follows such a quotation in square brackets belongs to this translation. In the English text a paper of Riemann's has the same English title in the contents, at its head and where it is cited. Other works are cited by their titles as printed.\par
\ApFinish{rie-signs}

\ApBegin{rie-terms}{0}{Glossary}{Riemann\enspace / \enspace 1 / 16}
{\small Select a source expression or its English rendering to open the corresponding passage. The numbers in brackets lead to English references for the terms and their uses. Printed page numbers belong to the cited edition. Works, Suppl. and Paris distinguish the three editions.\par}\medskip
\ApLabel
\ApItem{1}{rie-orig-R-0019}{Grössenoperationen}{rie-en-R-0019}{operations on quantities}{Works 3}{1}{}
\ApItem{2}{rie-orig-R-0020}{Differentialquotient}{rie-en-R-0020}{differential quotient}{Works 4}{2}{The derivative is introduced here as a quotient of differentials.}
\ApItem{3}{rie-orig-R-0021}{Abbildung}{rie-en-R-0021}{mapping}{Works 5}{3}{}
\ApItem{4}{rie-orig-R-0023}{Flächentheile}{rie-en-R-0023}{parts of the surface}{Works 7}{4}{}
\ApItem{5}{rie-orig-R-0024}{Windungspunkt}{rie-en-R-0024}{winding point}{Works 8}{5}{An m-sheet winding has order m$-$1.}
\ApItem{6}{rie-orig-R-0025}{einfach zusammenhängend}{rie-en-R-0025}{simply connected}{Works 9}{6}{}
\ApItem{7}{rie-orig-R-0025}{Flächentheile}{rie-en-R-0025}{parts of the surface}{Works 9}{4}{}
\ApItem{8}{rie-orig-R-0025}{Querschnitt}{rie-en-R-0025}{cross-cut}{Works 9}{7}{}
\ApItem{9}{rie-orig-R-0025}{Querschnitte}{rie-en-R-0025}{cross-cuts}{Works 9}{7}{}
\ApItem{10}{rie-orig-R-0027}{Ordnung des Zusammenhangs}{rie-en-R-0027}{order of connectivity}{Works 11}{6}{}
\ApItem{11}{rie-orig-R-0034}{Zweigpunkt}{rie-en-R-0034}{branch point}{Works 18}{8}{}
\ApItem{12}{rie-orig-R-0044}{schlicht}{rie-en-R-0044}{sheetwise}{Works 28}{4}{The surface may have several sheets.}
\ApItem{13}{rie-orig-R-0049}{Grenzbedingung}{rie-en-R-0049}{boundary condition}{Works 33}{9}{}
\ApItem{14}{rie-orig-R-0055}{Grenz- und Unstetigkeitsbedingungen}{rie-en-R-0055}{boundary and discontinuity conditions}{Works 39}{3}{}
\ApItem{15}{rie-orig-R-0063}{Dirichlet'sches Princip}{rie-en-R-0063}{Dirichlet's principle}{Works 47}{9}{}
\ApItem{16}{rie-orig-R-0065}{disponible Ladung}{rie-en-R-0065}{available charge}{Works 49}{10}{}
\ApItem{17}{rie-orig-R-0065}{Rückstand}{rie-en-R-0065}{residual charge}{Works 49}{10}{}
\ApItem{18}{rie-orig-R-0065}{Spannungselectricität}{rie-en-R-0065}{electrostatic charge}{Works 49}{11}{}
\ApItem{19}{rie-orig-R-0066}{ponderabel}{rie-en-R-0066}{ponderable}{Works 50}{12}{}
\ApItem{20}{rie-orig-R-0067}{phoronomische Gleichung}{rie-en-R-0067}{phoronomic equation}{Works 51}{13}{In this context, the continuity equation for electric charge.}
\ApFinish{rie-terms}
\ApBegin{app-R-g2}{1}{Glossary   Works 52--Works 103}{Riemann\enspace / \enspace 2 / 16}
\ApLabel
\ApItem{21}{rie-orig-R-0068}{Stromausgleichung}{rie-en-R-0068}{steady current}{Works 52}{14}{}
\ApItem{22}{rie-orig-R-0069}{Spannung}{rie-en-R-0069}{tension}{Works 53}{15}{Here, the scalar electric potential.}
\ApItem{23}{rie-orig-R-0071}{Bleisuperoxyd}{rie-en-R-0071}{lead peroxide}{Works 55}{16}{Lead dioxide, PbO\textsubscript{2}.}
\ApItem{24}{rie-orig-R-0071}{Neusilber}{rie-en-R-0071}{German silver}{Works 55}{16}{}
\ApItem{25}{rie-orig-R-0071}{Nobili'schen Farbenringe}{rie-en-R-0071}{Nobili's colored rings}{Works 55}{16}{}
\ApItem{26}{rie-orig-R-0072}{Einströmungspunkt}{rie-en-R-0072}{point of inflow}{Works 56}{17}{}
\ApItem{27}{rie-orig-R-0075}{halbconvergent}{rie-en-R-0075}{semiconvergent}{Works 59}{18}{Here, asymptotic series.}
\ApItem{28}{rie-orig-R-0081}{Cylinderfunctionen}{rie-en-R-0081}{cylinder functions}{Works 65}{19}{}
\ApItem{29}{rie-orig-R-0084}{einändrig oder monodrom}{rie-en-R-0084}{single-valued or monodromic}{Works 68}{8}{}
\ApItem{30}{rie-orig-R-0084}{Verzweigungswerth}{rie-en-R-0084}{branch value}{Works 68}{20}{}
\ApItem{31}{rie-orig-R-0086}{Grössengebiete}{rie-en-R-0086}{domains of quantities}{Works 70}{21}{}
\ApItem{32}{rie-orig-R-0087}{Ufer}{rie-en-R-0087}{bank}{Works 71}{22}{}
\ApItem{33}{rie-orig-R-0093}{Transcendente}{rie-en-R-0093}{transcendental function}{Works 77}{21}{}
\ApItem{34}{rie-orig-R-0106}{Blatt}{rie-en-R-0106}{sheet}{Works 90}{5}{}
\ApItem{35}{rie-orig-R-0106}{Verzweigungsstelle}{rie-en-R-0106}{branch place}{Works 90}{5}{}
\ApItem{36}{rie-orig-R-0107}{vollständiges Differential}{rie-en-R-0107}{exact differential}{Works 91}{23}{Here, locally exact (closed in modern terminology).}
\ApItem{37}{rie-orig-R-0109}{Querschnitt}{rie-en-R-0109}{cross-cut}{Works 93}{7}{}
\ApItem{38}{rie-orig-R-0112}{Grenz- und Unstetigkeitsbedingungen}{rie-en-R-0112}{boundary conditions and conditions of discontinuity}{Works 96}{24}{The title spells out the two sets of conditions. Compare p. 39.}
\ApItem{39}{rie-orig-R-0114}{unstetig von der ersten Art / unstetig von der zweiten Art}{rie-en-R-0114}{discontinuous of the first kind / discontinuous of the second kind}{Works 98}{24}{The distinction here concerns finiteness of the Dirichlet integral.}
\ApItem{40}{rie-orig-R-0119}{unendlich klein von der ersten Ordnung}{rie-en-R-0119}{infinitely small of the first order}{Works 103}{2}{}
\ApFinish{app-R-g2}
\ApBegin{app-R-g3}{1}{Glossary   Works 105--Works 146}{Riemann\enspace / \enspace 3 / 16}
\ApLabel
\ApItem{41}{rie-orig-R-0121}{Integrale erster Gattung}{rie-en-R-0121}{integrals of the first kind}{Works 105}{25}{}
\ApItem{42}{rie-orig-R-0121}{Periodicitätsmoduln}{rie-en-R-0121}{moduli of periodicity}{Works 105}{26}{Periods in modern terminology.}
\ApItem{43}{rie-orig-R-0122}{Integrale dritter Gattung}{rie-en-R-0122}{integrals of the third kind}{Works 106}{25}{}
\ApItem{44}{rie-orig-R-0122}{Integrale zweiter Gattung}{rie-en-R-0122}{integrals of the second kind}{Works 106}{25}{}
\ApItem{45}{rie-orig-R-0126}{Verzweigungspunkt}{rie-en-R-0126}{branch point}{Works 110}{8}{}
\ApItem{46}{rie-orig-R-0126}{Windungspunkt}{rie-en-R-0126}{winding point}{Works 110}{5}{}
\ApItem{47}{rie-orig-R-0135}{Klasse}{rie-en-R-0135}{class}{Works 119}{25}{}
\ApItem{48}{rie-orig-R-0136}{Moduln}{rie-en-R-0136}{moduli}{Works 120}{25}{}
\ApItem{49}{rie-orig-R-0141}{congruent}{rie-en-R-0141}{congruent}{Works 125}{27}{Congruence with respect to the period lattice.}
\ApItem{50}{rie-orig-R-0143}{Stellenzeiger}{rie-en-R-0143}{indices}{Works 127}{27}{}
\ApItem{51}{rie-orig-R-0161}{complexen Veränderlichen}{rie-en-R-0161}{complex variable}{Works 145}{28}{}
\ApItem{52}{rie-orig-R-0161}{Function}{rie-en-R-0161}{function}{Works 145}{28}{}
\ApItem{53}{rie-orig-R-0161}{Häufigkeit}{rie-en-R-0161}{frequency}{Works 145}{29}{}
\ApItem{54}{rie-orig-R-0161}{Häufigkeit der Primzahlen}{rie-en-R-0161}{frequency of prime numbers}{Works 145}{29}{}
\ApItem{55}{rie-orig-R-0161}{Primzahlen}{rie-en-R-0161}{Prime Numbers}{Works 145}{28}{}
\ApItem{56}{rie-orig-R-0161}{Product}{rie-en-R-0161}{product}{Works 145}{28}{}
\ApItem{57}{rie-orig-R-0161}{reelle Theil}{rie-en-R-0161}{real part}{Works 145}{28}{}
\ApItem{58}{rie-orig-R-0162}{einwerthig}{rie-en-R-0162}{single-valued}{Works 146}{28}{}
\ApItem{59}{rie-orig-R-0162}{Grössengebiet}{rie-en-R-0162}{domain of quantities}{Works 146}{28}{}
\ApItem{60}{rie-orig-R-0162}{Unstetigkeitswerth}{rie-en-R-0162}{value of discontinuity}{Works 146}{28}{Value of the variable at which the integrand is discontinuous.}
\ApFinish{app-R-g3}
\ApBegin{app-R-g4}{1}{Glossary   Works 146--Works 174}{Riemann\enspace / \enspace 4 / 16}
\ApLabel
\ApItem{61}{rie-orig-R-0162}{vieldeutigen Function}{rie-en-R-0162}{many-valued function}{Works 146}{28}{}
\ApItem{62}{rie-orig-R-0163}{Potenzen von tt}{rie-en-R-0163}{powers of tt}{Works 147}{28}{The notation tt denotes t\textsuperscript{2}.}
\ApItem{63}{rie-orig-R-0164}{Dichtigkeit}{rie-en-R-0164}{density}{Works 148}{28}{}
\ApItem{64}{rie-orig-R-0164}{Dichtigkeit der Wurzeln}{rie-en-R-0164}{density of the roots}{Works 148}{28}{}
\ApItem{65}{rie-orig-R-0164}{Wurzeln}{rie-en-R-0164}{roots}{Works 148}{28}{}
\ApItem{66}{rie-orig-R-0165}{sprungweise Aenderung}{rie-en-R-0165}{jump}{Works 149}{28}{}
\ApItem{67}{rie-orig-R-0167}{Arcus}{rie-en-R-0167}{argument}{Works 151}{28}{}
\ApItem{68}{rie-orig-R-0168}{nicht periodischen Glieder}{rie-en-R-0168}{nonperiodic terms}{Works 152}{28}{}
\ApItem{69}{rie-orig-R-0172}{Combinationstönen}{rie-en-R-0172}{combination tones}{Works 156}{30}{}
\ApItem{70}{rie-orig-R-0172}{ebener Luftwellen von endlicher Schwingungsweite}{rie-en-R-0172}{Plane Air Waves of Finite Amplitude}{Works 156}{30}{}
\ApItem{71}{rie-orig-R-0173}{specifische Wärme}{rie-en-R-0173}{specific heat}{Works 157}{31}{}
\ApItem{72}{rie-orig-R-0174}{mechanische Aequivalent der Wärme}{rie-en-R-0174}{mechanical equivalent of heat}{Works 158}{31}{}
\ApItem{73}{rie-orig-R-0176}{vollständiges Differential}{rie-en-R-0176}{exact differential}{Works 160}{32}{}
\ApItem{74}{rie-orig-R-0179}{Gleichgewichtsstörung}{rie-en-R-0179}{disturbance of equilibrium}{Works 163}{30}{}
\ApItem{75}{rie-orig-R-0180}{Verdichtungsstösse}{rie-en-R-0180}{compression shocks}{Works 164}{30}{}
\ApItem{76}{rie-orig-R-0180}{Verdichtungswellen}{rie-en-R-0180}{compression waves}{Works 164}{30}{}
\ApItem{77}{rie-orig-R-0180}{Verdünnungswellen}{rie-en-R-0180}{rarefaction waves}{Works 164}{30}{}
\ApItem{78}{rie-orig-R-0181}{Unstetigkeitsstelle}{rie-en-R-0181}{place of discontinuity}{Works 165}{33}{Here the discontinuity moves with the shock.}
\ApItem{79}{rie-orig-R-0188}{Grenzbedingungen}{rie-en-R-0188}{boundary conditions}{Works 172}{30}{}
\ApItem{80}{rie-orig-R-0190}{Quadratur}{rie-en-R-0190}{quadrature}{Works 174}{30}{}
\ApFinish{app-R-g4}
\ApBegin{app-R-g5}{1}{Glossary   Works 178--Works 239}{Riemann\enspace / \enspace 5 / 16}
\ApLabel
\ApItem{81}{rie-orig-R-0194}{Klang}{rie-en-R-0194}{timbre}{Works 178}{34}{}
\ApItem{82}{rie-orig-R-0198}{gleichartigen flüssigen Ellipsoides}{rie-en-R-0198}{homogeneous fluid ellipsoid}{Works 182}{35}{}
\ApItem{83}{rie-orig-R-0198}{Hauptaxen}{rie-en-R-0198}{principal axes}{Works 182}{36}{}
\ApItem{84}{rie-orig-R-0203}{augenblicklichen Rotationen}{rie-en-R-0203}{instantaneous rotations}{Works 187}{36}{}
\ApItem{85}{rie-orig-R-0205}{Erhaltung der Flächen}{rie-en-R-0205}{conservation of areas}{Works 189}{37}{Historical expression for conservation of angular momentum.}
\ApItem{86}{rie-orig-R-0205}{Erhaltung der Rotation}{rie-en-R-0205}{conservation of rotation}{Works 189}{38}{}
\ApItem{87}{rie-orig-R-0206}{lebendigen Kraft}{rie-en-R-0206}{vis viva}{Works 190}{37}{}
\ApItem{88}{rie-orig-R-0207}{unveränderlichen Ebene}{rie-en-R-0207}{invariable plane}{Works 191}{37}{}
\ApItem{89}{rie-orig-R-0209}{Reciprocitätssatz}{rie-en-R-0209}{reciprocity theorem}{Works 193}{35}{Dedekind's theorem concerning adjoint ellipsoidal motions.}
\ApItem{90}{rie-orig-R-0217}{Hauptschnitte}{rie-en-R-0217}{principal section}{Works 201}{39}{}
\ApItem{91}{rie-orig-R-0218}{mechanischen Kraft}{rie-en-R-0218}{mechanical energy}{Works 202}{39}{}
\ApItem{92}{rie-orig-R-0220}{Sattelwerth}{rie-en-R-0220}{saddle value}{Works 204}{40}{Value at a saddle point.}
\ApItem{93}{rie-orig-R-0221}{Schwingungen}{rie-en-R-0221}{oscillations}{Works 205}{36}{}
\ApItem{94}{rie-orig-R-0228}{Verschwinden}{rie-en-R-0228}{Vanishing}{Works 212}{41}{}
\ApItem{95}{rie-orig-R-0229}{Modulsystemen}{rie-en-R-0229}{systems of moduli}{Works 213}{41}{Systems of periods with respect to which the theta congruence is taken.}
\ApItem{96}{rie-orig-R-0235}{Querschnitten}{rie-en-R-0235}{cross-cuts}{Works 219}{42}{}
\ApItem{97}{rie-orig-R-0240}{Derivirten}{rie-en-R-0240}{derivatives}{Works 224}{43}{}
\ApItem{98}{rie-orig-R-0243}{Darstellbarkeit}{rie-en-R-0243}{Representability}{Works 227}{44}{}
\ApItem{99}{rie-orig-R-0255}{bestimmten Integrals}{rie-en-R-0255}{Definite Integral}{Works 239}{45}{}
\ApFinish{app-R-g5}
\ApBegin{app-R-g6}{1}{Glossary   Works 240--Works 291}{Riemann\enspace / \enspace 6 / 16}
\ApLabel
\ApItem{100}{rie-orig-R-0256}{Schwankung}{rie-en-R-0256}{oscillation}{Works 240}{46}{}
\ApItem{101}{rie-orig-R-0264}{Differentialquotient}{rie-en-R-0264}{derivative}{Works 248}{47}{}
\ApItem{102}{rie-orig-R-0276}{Maxima und Minima}{rie-en-R-0276}{maxima and minima}{Works 260}{47}{}
\ApItem{103}{rie-orig-R-0288}{mehrfach ausgedehnte Grösse}{rie-en-R-0288}{multiply extended magnitude}{Works 272}{48}{}
\ApItem{104}{rie-orig-R-0289}{Bestimmungsweisen}{rie-en-R-0289}{modes of determination}{Works 273}{48}{}
\ApItem{105}{rie-orig-R-0290}{Quanta}{rie-en-R-0290}{quanta}{Works 274}{48}{}
\ApItem{106}{rie-orig-R-0293}{Linienelements}{rie-en-R-0293}{line element}{Works 277}{48}{}
\ApItem{107}{rie-orig-R-0294}{eben}{rie-en-R-0294}{flat}{Works 278}{48}{}
\ApItem{108}{rie-orig-R-0295}{Krümmungsmass}{rie-en-R-0295}{measure of curvature}{Works 279}{48}{}
\ApItem{109}{rie-orig-R-0296}{Linienelements}{rie-en-R-0296}{of the line element}{Works 280}{48}{}
\ApItem{110}{rie-orig-R-0296}{Mannigfaltigkeiten}{rie-en-R-0296}{manifolds}{Works 280}{48}{}
\ApItem{111}{rie-orig-R-0297}{vollständiger Differentialien}{rie-en-R-0297}{exact differentials}{Works 281}{32}{}
\ApItem{112}{rie-orig-R-0300}{Unbegrenztheit und Unendlichkeit}{rie-en-R-0300}{unboundedness, infinity}{Works 284}{48}{}
\ApItem{113}{rie-orig-R-0302}{bindenden Kräften}{rie-en-R-0302}{binding forces}{Works 286}{48}{}
\ApItem{114}{rie-orig-R-0304}{Differentialquotienten}{rie-en-R-0304}{derivatives}{Works 288}{47}{}
\ApItem{115}{rie-orig-R-0304}{elektrisches Massentheilchen}{rie-en-R-0304}{electric mass particle}{Works 288}{49}{Historical particle model of electricity.}
\ApItem{116}{rie-orig-R-0304}{strahlenden Wärme}{rie-en-R-0304}{radiant heat}{Works 288}{50}{}
\ApItem{117}{rie-orig-R-0305}{specifischen Stromintensitäten}{rie-en-R-0305}{specific current intensities}{Works 289}{51}{Current intensities per unit cross-sectional area, corresponding to current densities in modern usage.}
\ApItem{118}{rie-orig-R-0306}{particulares Integral}{rie-en-R-0306}{particular integral}{Works 290}{52}{}
\ApItem{119}{rie-orig-R-0307}{Fortpflanzungszeit}{rie-en-R-0307}{time of propagation}{Works 291}{53}{}
\ApFinish{app-R-g6}
\ApBegin{app-R-g7}{1}{Glossary   Works 294--Works 323}{Riemann\enspace / \enspace 7 / 16}
\ApLabel
\ApItem{120}{rie-orig-R-0310}{Grössengebiet}{rie-en-R-0310}{domain of quantities}{Works 294}{54}{}
\ApItem{121}{rie-orig-R-0310}{Modulsystem}{rie-en-R-0310}{system of moduli}{Works 294}{54}{A period vector.}
\ApItem{122}{rie-orig-R-0310}{Periodicitätsmodul}{rie-en-R-0310}{modulus of periodicity}{Works 294}{54}{Here an individual component of a period vector.}
\ApItem{123}{rie-orig-R-0312}{Inhalt des periodisch sich wiederholenden Gebiets}{rie-en-R-0312}{measure of the periodically repeated domain}{Works 296}{54}{Volume of a fundamental region for the period lattice.}
\ApItem{124}{rie-orig-R-0314}{cilindro omogeneo retto ellisoidale}{rie-en-R-0314}{homogeneous right elliptical cylinder}{Works 298}{55}{}
\ApItem{125}{rie-orig-R-0315}{Posto}{rie-en-R-0315}{Putting}{Works 299}{56}{}
\ApItem{126}{rie-orig-R-0315}{valore di diramazione}{rie-en-R-0315}{branch value}{Works 299}{57}{}
\ApItem{127}{rie-orig-R-0315}{via dell' integrazione}{rie-en-R-0315}{path of integration}{Works 299}{58}{}
\ApItem{128}{rie-orig-R-0317}{Fläche vom kleinsten Inhalt}{rie-en-R-0317}{Surface of Least Area}{Works 301}{59}{}
\ApItem{129}{rie-orig-R-0318}{Functionaldeterminante}{rie-en-R-0318}{functional determinant}{Works 302}{60}{Jacobian determinant.}
\ApItem{130}{rie-orig-R-0318}{Querschnitte}{rie-en-R-0318}{cross-cuts}{Works 302}{61}{}
\ApItem{131}{rie-orig-R-0320}{Poldistanz}{rie-en-R-0320}{polar distance}{Works 304}{62}{}
\ApItem{132}{rie-orig-R-0322}{vollständiges Differential}{rie-en-R-0322}{exact differential}{Works 306}{52}{}
\ApItem{133}{rie-orig-R-0324}{in den kleinsten Theilen ähnlich}{rie-en-R-0324}{similar to one another in their smallest parts}{Works 308}{63}{An expression for infinitesimal similarity (conformality).}
\ApItem{134}{rie-orig-R-0324}{Linearelement}{rie-en-R-0324}{line element}{Works 308}{64}{}
\ApItem{135}{rie-orig-R-0327}{Krümmungsmass}{rie-en-R-0327}{measure of curvature}{Works 311}{64}{Gaussian curvature.}
\ApItem{136}{rie-orig-R-0328}{Arcus}{rie-en-R-0328}{argument}{Works 312}{58}{}
\ApItem{137}{rie-orig-R-0332}{ganze Function}{rie-en-R-0332}{polynomial}{Works 316}{65}{}
\ApItem{138}{rie-orig-R-0333}{ganze Function}{rie-en-R-0333}{polynomial}{Works 317}{65}{}
\ApItem{139}{rie-orig-R-0339}{einändrig}{rie-en-R-0339}{single-valued}{Works 323}{58}{}
\ApFinish{app-R-g7}
\ApBegin{app-R-g8}{1}{Glossary   Works 330--Works 354}{Riemann\enspace / \enspace 8 / 16}
\ApLabel
\ApItem{140}{rie-orig-R-0346}{Hebung}{rie-en-R-0346}{cancellation}{Works 330}{66}{}
\ApItem{141}{rie-orig-R-0349}{elliptischen Integrale erster Gattung}{rie-en-R-0349}{elliptic integrals of the first kind}{Works 333}{67}{}
\ApItem{142}{rie-orig-R-0351}{conforme Abbildung}{rie-en-R-0351}{conformal mapping}{Works 335}{63}{}
\ApItem{143}{rie-orig-R-0354}{feineren Sinnesorgane}{rie-en-R-0354}{More Delicate Sense Organs}{Works 338}{68}{}
\ApItem{144}{rie-orig-R-0354}{psychophysische}{rie-en-R-0354}{psychophysical}{Works 338}{68}{The adjective refers back to Grundlage (foundation).}
\ApItem{145}{rie-orig-R-0357}{Bogengängen}{rie-en-R-0357}{semicircular canals}{Works 341}{69}{}
\ApItem{146}{rie-orig-R-0358}{Klang}{rie-en-R-0358}{timbre}{Works 342}{70}{}
\ApItem{147}{rie-orig-R-0358}{Klangcurve}{rie-en-R-0358}{timbre curve}{Works 342}{71}{Riemann's term for a curve defined using the logarithm of the rate of pressure change or of its square.}
\ApItem{148}{rie-orig-R-0358}{Labyrinthwasser}{rie-en-R-0358}{labyrinth fluid}{Works 342}{69}{The rendering 'fluid of the labyrinth' is also used on this page.}
\ApItem{149}{rie-orig-R-0358}{Paukenhöhle}{rie-en-R-0358}{tympanic cavity}{Works 342}{69}{}
\ApItem{150}{rie-orig-R-0360}{Steigbügelplatte}{rie-en-R-0360}{footplate of the stapes}{Works 344}{69}{}
\ApItem{151}{rie-orig-R-0361}{Schneckenfenster}{rie-en-R-0361}{cochlear window}{Works 345}{69}{Round window.}
\ApItem{152}{rie-orig-R-0361}{Vorhofsfenster}{rie-en-R-0361}{vestibular window}{Works 345}{69}{Oval window.}
\ApItem{153}{rie-orig-R-0362}{Ambos-Paukengelenk}{rie-en-R-0362}{incudotympanic articulation}{Works 346}{72}{}
\ApItem{154}{rie-orig-R-0362}{Pyramidenknochen}{rie-en-R-0362}{petrous pyramid}{Works 346}{69}{Petrous portion of the temporal bone.}
\ApItem{155}{rie-orig-R-0363}{Ambos-Hammergelenk}{rie-en-R-0363}{incudomalleolar joint}{Works 347}{69}{}
\ApItem{156}{rie-orig-R-0366}{hinteren Paukenfelltasche}{rie-en-R-0366}{posterior pouch of the tympanic membrane}{Works 350}{73}{}
\ApItem{157}{rie-orig-R-0366}{Linsenbeines}{rie-en-R-0366}{lenticular bone}{Works 350}{74}{The lenticular process of the incus in modern anatomical terminology.}
\ApItem{158}{rie-orig-R-0369}{Differentialquotienten}{rie-en-R-0369}{derivatives}{Works 353}{52}{The historical name for derivatives in the discussion of orders of differentiation.}
\ApItem{159}{rie-orig-R-0370}{Ableitung}{rie-en-R-0370}{derivation / derivative}{Works 354}{75}{The operation itself and its result, respectively.}
\ApFinish{app-R-g8}
\ApBegin{app-R-g9}{1}{Glossary   Works 362--Works 406}{Riemann\enspace / \enspace 9 / 16}
\ApLabel
\ApItem{160}{rie-orig-R-0378}{System von Werthen}{rie-en-R-0378}{system of values}{Works 362}{75}{}
\ApItem{161}{rie-orig-R-0380}{correspondirende Werthe}{rie-en-R-0380}{corresponding values}{Works 364}{75}{}
\ApItem{162}{rie-orig-R-0383}{electrischen Bindungsapparaten}{rie-en-R-0383}{electrical condensers}{Works 367}{51}{}
\ApItem{163}{rie-orig-R-0384}{Spannungselectricität}{rie-en-R-0384}{electrostatic charge}{Works 368}{76}{The same word as on p. 49. Here the excess or deficiency of electricity varies in time.}
\ApItem{164}{rie-orig-R-0384}{Stromintensität}{rie-en-R-0384}{current intensity}{Works 368}{51}{In the stated equations the term is used for a vector whose components correspond to current densities.}
\ApItem{165}{rie-orig-R-0386}{antelectrische Kraft}{rie-en-R-0386}{antielectric force}{Works 370}{76}{A coefficient introduced by Riemann in his theory of electricity.}
\ApItem{166}{rie-orig-R-0387}{Rückstandsbildung}{rie-en-R-0387}{formation of residual charge}{Works 371}{77}{}
\ApItem{167}{rie-orig-R-0389}{disponible Ladung}{rie-en-R-0389}{available charge}{Works 373}{76}{}
\ApItem{168}{rie-orig-R-0389}{verborgene Rückstand}{rie-en-R-0389}{latent residual charge}{Works 373}{77}{}
\ApItem{169}{rie-orig-R-0393}{Beharrungszustandes}{rie-en-R-0393}{steady state}{Works 377}{51}{}
\ApItem{170}{rie-orig-R-0395}{Verzweigungswerthe}{rie-en-R-0395}{branch values}{Works 379}{57}{}
\ApItem{171}{rie-orig-R-0396}{Coefficientensystems}{rie-en-R-0396}{system of coefficients}{Works 380}{78}{Matrix of a linear substitution.}
\ApItem{172}{rie-orig-R-0397}{einändrig}{rie-en-R-0397}{single-valued}{Works 381}{58}{}
\ApItem{173}{rie-orig-R-0400}{ganze Functionen}{rie-en-R-0400}{polynomials}{Works 384}{65}{The coefficients are polynomials in x.}
\ApItem{174}{rie-orig-R-0408}{conductibilitates resultantes}{rie-en-R-0408}{resultant conductivities}{Works 392}{79}{Coefficients of the conductivity tensor.}
\ApItem{175}{rie-orig-R-0409}{formae adjunctae}{rie-en-R-0409}{adjoint forms}{Works 393}{78}{}
\ApItem{176}{rie-orig-R-0411}{expressiones characteristicas}{rie-en-R-0411}{characteristic expressions}{Works 395}{79}{}
\ApItem{177}{rie-orig-R-0419}{mensura curvaturae}{rie-en-R-0419}{measure of curvature}{Works 403}{64}{}
\ApItem{178}{rie-orig-R-0421}{kürzesten Linien}{rie-en-R-0421}{shortest lines}{Works 405}{80}{Geodesics in this context.}
\ApItem{179}{rie-orig-R-0422}{Centralcoordinaten}{rie-en-R-0422}{central coordinates}{Works 406}{80}{Corresponding to normal coordinates after normalization of the quadratic form at the centre.}
\ApFinish{app-R-g9}
\ApBegin{app-R-g10}{1}{Glossary   Works 424--Works 442}{Riemann\enspace / \enspace 10 / 16}
\ApLabel
\ApItem{180}{rie-orig-R-0440}{ridotta}{rie-en-R-0440}{convergent}{Works 424}{81}{}
\ApItem{181}{rie-orig-R-0441}{indice del valore complesso}{rie-en-R-0441}{point representing the complex value}{Works 425}{61}{}
\ApItem{182}{rie-orig-R-0441}{rami}{rie-en-R-0441}{branches}{Works 425}{58}{}
\ApItem{183}{rie-orig-R-0444}{Integrationsweg}{rie-en-R-0444}{path of integration}{Works 428}{58}{}
\ApItem{184}{rie-orig-R-0447}{Potentialfunction}{rie-en-R-0447}{potential function}{Works 431}{82}{}
\ApItem{185}{rie-orig-R-0448}{Grenzflächen der Convergenz}{rie-en-R-0448}{limiting surfaces of convergence}{Works 432}{83}{The boundaries of the convergence regions of the indicated expansions.}
\ApItem{186}{rie-orig-R-0448}{Kugelfunctionen}{rie-en-R-0448}{spherical harmonics}{Works 432}{83}{}
\ApItem{187}{rie-orig-R-0449}{complexen Grösse}{rie-en-R-0449}{complex quantity}{Works 433}{84}{}
\ApItem{188}{rie-orig-R-0451}{particularen Integralen}{rie-en-R-0451}{particular integrals}{Works 435}{85}{Particular solutions of the differential equation.}
\ApItem{189}{rie-orig-R-0452}{ganze elliptische Integrale}{rie-en-R-0452}{complete elliptic integrals}{Works 436}{86}{}
\ApItem{190}{rie-orig-R-0452}{viertes Element}{rie-en-R-0452}{fourth element}{Works 436}{87}{The argument z of the Gauss hypergeometric series, in historical terminology.}
\ApItem{191}{rie-orig-R-0453}{elliptische Coordinate}{rie-en-R-0453}{elliptic coordinates}{Works 437}{88}{Three-dimensional ellipsoidal coordinates in modern terminology.}
\ApItem{192}{rie-orig-R-0453}{Leitungsfähigkeit}{rie-en-R-0453}{conductivity}{Works 437}{89}{Thermal conductivity in the heat equation.}
\ApItem{193}{rie-orig-R-0453}{Wärmebewegung}{rie-en-R-0453}{motion of heat}{Works 437}{90}{}
\ApItem{194}{rie-orig-R-0456}{einfach ausgebreiteten}{rie-en-R-0456}{single-sheeted}{Works 440}{91}{}
\ApItem{195}{rie-orig-R-0456}{Erzeugenden}{rie-en-R-0456}{generators}{Works 440}{92}{The straight rulings of the cylindrical surface.}
\ApItem{196}{rie-orig-R-0457}{Periodicitätsmoduln}{rie-en-R-0457}{moduli of periodicity}{Works 441}{91}{Periods of an integral.}
\ApItem{197}{rie-orig-R-0458}{conjugirt imaginäre Grössen}{rie-en-R-0458}{complex conjugate quantities}{Works 442}{84}{}
\ApItem{198}{rie-orig-R-0458}{conjugirt imaginären Werth}{rie-en-R-0458}{complex conjugate value}{Works 442}{84}{}
\ApItem{199}{rie-orig-R-0458}{harmonischen Pol}{rie-en-R-0458}{harmonic pole}{Works 442}{93}{The point obtained by inversion in the indicated circle.}
\ApFinish{app-R-g10}
\ApBegin{app-R-g11}{1}{Glossary   Works 445--Works 488}{Riemann\enspace / \enspace 11 / 16}
\ApLabel
\ApItem{200}{rie-orig-R-0461}{Fläche vom kleinsten Inhalt}{rie-en-R-0461}{surface of least area}{Works 445}{94}{}
\ApItem{201}{rie-orig-R-0462}{Querschnitt}{rie-en-R-0462}{cross-cut}{Works 446}{91}{}
\ApItem{202}{rie-orig-R-0462}{Umkehrpunkt der Normale}{rie-en-R-0462}{point at which the normal reverses its direction of motion}{Works 446}{95}{In the spherical image of the normal along a side of the polygon.}
\ApItem{203}{rie-orig-R-0471}{Modulfunctionen}{rie-en-R-0471}{Modular Functions}{Works 455}{96}{}
\ApItem{204}{rie-orig-R-0473}{numerus surdus}{rie-en-R-0473}{irrational number}{Works 457}{97}{Latin terminology.}
\ApItem{205}{rie-orig-R-0482}{complexe Periodenverhältniss}{rie-en-R-0482}{complex ratio of periods}{Works 466}{98}{}
\ApItem{206}{rie-orig-R-0482}{Erläuterungen}{rie-en-R-0482}{explanations}{Works 466}{98}{Richard Dedekind's commentary on Riemann's fragments XXVIII.}
\ApItem{207}{rie-orig-R-0485}{relativen Primzahlen}{rie-en-R-0485}{relatively prime numbers}{Works 469}{97}{}
\ApItem{208}{rie-orig-R-0486}{complementären Transformation}{rie-en-R-0486}{complementary transformation}{Works 470}{96}{The period-ratio transformation $\omega$ $\mapsto$ $-$1/$\omega$.}
\ApItem{209}{rie-orig-R-0488}{vollständiges Restsystem}{rie-en-R-0488}{complete residue system}{Works 472}{98}{}
\ApItem{210}{rie-orig-R-0492}{Gefährte (socius)}{rie-en-R-0492}{companion (socius)}{Works 476}{99}{A fraction with the same denominator and numerator the inverse of the given numerator modulo that denominator.}
\ApItem{211}{rie-orig-R-0495}{begrenzend}{rie-en-R-0495}{bounding}{Works 479}{100}{Constituting a boundary in the ambient space.}
\ApItem{212}{rie-orig-R-0495}{Einstreck}{rie-en-R-0495}{one-dimensional extent}{Works 479}{100}{Riemann's historical vocabulary for dimensional pieces in analysis situs.}
\ApItem{213}{rie-orig-R-0495}{n-Streck}{rie-en-R-0495}{n-dimensional extent}{Works 479}{100}{Riemann's historical vocabulary for dimensional pieces in analysis situs.}
\ApItem{214}{rie-orig-R-0495}{Zweistrecks}{rie-en-R-0495}{two-dimensional extent}{Works 479}{100}{Riemann's historical vocabulary for dimensional pieces in analysis situs.}
\ApItem{215}{rie-orig-R-0496}{Zusammenhang}{rie-en-R-0496}{connectivity}{Works 480}{100}{Degree of connectivity in the specified dimension in this fragment.}
\ApItem{216}{rie-orig-R-0497}{Vielstreck}{rie-en-R-0497}{multidimensional extent}{Works 481}{100}{Riemann's historical vocabulary for dimensional pieces in analysis situs.}
\ApItem{217}{rie-orig-R-0499}{p-fach unendlichen Theta-Reihe}{rie-en-R-0499}{p-fold Infinite Theta Series}{Works 483}{101}{The multiple theta series now commonly called the Riemann theta function.}
\ApItem{218}{rie-orig-R-0501}{Functionaldeterminante}{rie-en-R-0501}{functional determinant}{Works 485}{102}{Jacobian determinant.}
\ApItem{219}{rie-orig-R-0504}{Abel'sche Functionen}{rie-en-R-0504}{Abelian functions}{Works 488}{103}{Here Riemann uses the term for locally defined radical functions formed as square roots.}
\ApFinish{app-R-g11}
\ApBegin{app-R-g12}{1}{Glossary   Works 488--Works 519}{Riemann\enspace / \enspace 12 / 16}
\ApLabel
\ApItem{220}{rie-orig-R-0504}{Charakteristik}{rie-en-R-0504}{characteristic}{Works 488}{101}{}
\ApItem{221}{rie-orig-R-0507}{ganze Function}{rie-en-R-0507}{polynomial}{Works 491}{65}{}
\ApItem{222}{rie-orig-R-0510}{Gruppencharakteristik}{rie-en-R-0510}{group characteristic}{Works 494}{103}{The componentwise sum modulo two of the characteristics of the pair.}
\ApItem{223}{rie-orig-R-0520}{Moduln der Classe}{rie-en-R-0520}{moduli of the class}{Works 504}{103}{}
\ApItem{224}{rie-orig-R-0524}{Eidolologie}{rie-en-R-0524}{eidolology}{Works 508}{104}{Herbart's study of the possibility and limits of knowledge, also called eidology.}
\ApItem{225}{rie-orig-R-0524}{Erkenntnisstheorie}{rie-en-R-0524}{epistemology}{Works 508}{105}{}
\ApItem{226}{rie-orig-R-0524}{Naturphilosophie}{rie-en-R-0524}{natural philosophy}{Works 508}{106}{}
\ApItem{227}{rie-orig-R-0524}{Synechologie}{rie-en-R-0524}{synechology}{Works 508}{107}{Herbart's metaphysical study concerned with continuity, space and time.}
\ApItem{228}{rie-orig-R-0525}{Geistesmasse}{rie-en-R-0525}{mental mass}{Works 509}{108}{Riemann's historical philosophical terminology.}
\ApItem{229}{rie-orig-R-0525}{materiellen Trägers}{rie-en-R-0525}{material bearer}{Works 509}{109}{}
\ApItem{230}{rie-orig-R-0525}{Vorstellungen}{rie-en-R-0525}{ideas}{Works 509}{110}{}
\ApItem{231}{rie-orig-R-0527}{Erdseele}{rie-en-R-0527}{soul of the earth}{Works 511}{111}{The historical philosophical conception discussed by Riemann in connection with Fechner.}
\ApItem{232}{rie-orig-R-0527}{Zweckmässigkeit}{rie-en-R-0527}{purposiveness}{Works 511}{112}{}
\ApItem{233}{rie-orig-R-0529}{elastischen Flüssigkeiten}{rie-en-R-0529}{elastic fluids}{Works 513}{113}{Historical term for gases, distinguished from liquid fluids.}
\ApItem{234}{rie-orig-R-0531}{Beseeltheit eines Dinges}{rie-en-R-0531}{that a thing possesses a soul}{Works 515}{111}{}
\ApItem{235}{rie-orig-R-0532}{Zweck- und Wirkungsbezügen}{rie-en-R-0532}{relations of end and effect}{Works 516}{109}{}
\ApItem{236}{rie-orig-R-0534}{Weltregierung}{rie-en-R-0534}{government of the world}{Works 518}{114}{In these notes associated with a God acting in time.}
\ApItem{237}{rie-orig-R-0534}{Willkür}{rie-en-R-0534}{free choice}{Works 518}{115}{}
\ApItem{238}{rie-orig-R-0535}{Grenzmethode}{rie-en-R-0535}{method of limits}{Works 519}{116}{}
\ApFinish{app-R-g12}
\ApBegin{app-R-g13}{1}{Glossary   Works 520--Works 548}{Riemann\enspace / \enspace 13 / 16}
\ApLabel
\ApItem{239}{rie-orig-R-0536}{Correlativbegriffen}{rie-en-R-0536}{correlative concepts}{Works 520}{116}{}
\ApItem{240}{rie-orig-R-0537}{Erklärungsweisen}{rie-en-R-0537}{modes of explanation}{Works 521}{109}{}
\ApItem{241}{rie-orig-R-0539}{quantitative Verhältnisse}{rie-en-R-0539}{quantitative relations}{Works 523}{109}{}
\ApItem{242}{rie-orig-R-0540}{Agens}{rie-en-R-0540}{agent}{Works 524}{117}{}
\ApItem{243}{rie-orig-R-0540}{Realgrund}{rie-en-R-0540}{real ground}{Works 524}{118}{}
\ApItem{244}{rie-orig-R-0541}{Trägheitsgesetz}{rie-en-R-0541}{law of inertia}{Works 525}{109}{}
\ApItem{245}{rie-orig-R-0542}{Molecularmechanik}{rie-en-R-0542}{Molecular Mechanics}{Works 526}{109}{}
\ApItem{246}{rie-orig-R-0544}{Gesammtaction}{rie-en-R-0544}{total action}{Works 528}{109}{}
\ApItem{247}{rie-orig-R-0545}{ponderablen Atome}{rie-en-R-0545}{ponderable atoms}{Works 529}{109}{Atoms of the ordinary mass-bearing matter in Riemann's historical distinction.}
\ApItem{248}{rie-orig-R-0545}{raumerfüllende Stoff}{rie-en-R-0545}{space-filling substance}{Works 529}{109}{Riemann's hypothetical medium in this natural-philosophical fragment.}
\ApItem{249}{rie-orig-R-0546}{Hauptdilatationen}{rie-en-R-0546}{principal dilatations}{Works 530}{119}{The quantities G\textsubscript{1} $-$ 1, G\textsubscript{2} $-$ 1, G\textsubscript{3} $-$ 1 defined in the fragment.}
\ApItem{250}{rie-orig-R-0547}{Kraftmoment}{rie-en-R-0547}{moment of force}{Works 531}{109}{Here used in the expression for a change of shape of a particle of substance.}
\ApItem{251}{rie-orig-R-0548}{strahlende Wärme}{rie-en-R-0548}{radiant heat}{Works 532}{109}{}
\ApItem{252}{rie-orig-R-0549}{beschleunigende Kraft}{rie-en-R-0549}{accelerating force}{Works 533}{109}{The field quantity that produces the same acceleration at a point in space for each mass placed there.}
\ApItem{253}{rie-orig-R-0550}{Potentialfunction}{rie-en-R-0550}{potential function}{Works 534}{82}{}
\ApItem{254}{rie-orig-R-0552}{Wellensystem}{rie-en-R-0552}{system of waves}{Works 536}{109}{}
\ApItem{255}{rie-orig-R-0554}{vollständigen Differential}{rie-en-R-0554}{exact differential}{Works 538}{82}{}
\ApItem{256}{rie-orig-R-0562}{Habilitation}{rie-en-R-0562}{habilitation}{Works 546}{120}{Postdoctoral university qualification for independent teaching.}
\ApItem{257}{rie-orig-R-0562}{Privatdocent}{rie-en-R-0562}{Privatdozent}{Works 546}{121}{Historical academic status of a lecturer authorized to teach independently.}
\ApItem{258}{rie-orig-R-0564}{electrischen Rückstand}{rie-en-R-0564}{residual charge}{Works 548}{122}{}
\ApFinish{app-R-g13}
\ApBegin{app-R-g14}{1}{Glossary   Works 548--Suppl. 43}{Riemann\enspace / \enspace 14 / 16}
\ApLabel
\ApItem{259}{rie-orig-R-0564}{Probevorlesung}{rie-en-R-0564}{trial lecture}{Works 548}{120}{}
\ApItem{260}{rie-orig-R-0567}{ausserordentlichen Professor}{rie-en-R-0567}{extraordinary professor}{Works 551}{121}{Historical German academic rank.}
\ApItem{261}{rie-orig-R-0568}{Abel'schen Functionen}{rie-en-R-0568}{Abelian functions}{Works 552}{103}{}
\ApItem{262}{rie-orig-R-0570}{ordentlichen Professor}{rie-en-R-0570}{ordinary professor}{Works 554}{121}{Historical academic rank of a full professor.}
\ApItem{263}{rie-orig-R-0571}{Preisaufgabe}{rie-en-R-0571}{prize problem}{Works 555}{123}{}
\ApItem{264}{rie-orig-R-0572}{Verschwinden der Theta-Functionen}{rie-en-R-0572}{vanishing of the theta functions}{Works 556}{103}{}
\ApItem{265}{rie-orig-N-0583}{Periodizitätsmoduln}{rie-en-N-0583}{moduli of periodicity}{Suppl. 1}{124}{}
\ApItem{266}{rie-orig-N-0583}{Zerlegung}{rie-en-N-0583}{decomposition}{Suppl. 1}{125}{}
\ApItem{267}{rie-orig-N-0589}{Charakteristik}{rie-en-N-0589}{characteristic}{Suppl. 7}{126}{}
\ApItem{268}{rie-orig-N-0592}{Querschnitte}{rie-en-N-0592}{cross-cuts}{Suppl. 10}{127}{}
\ApItem{269}{rie-orig-N-0594}{ganze Funktionen}{rie-en-N-0594}{polynomials}{Suppl. 12}{65}{The degrees are given explicitly.}
\ApItem{270}{rie-orig-N-0594}{zusammenhängenden}{rie-en-N-0594}{connected}{Suppl. 12}{127}{}
\ApItem{271}{rie-orig-N-0597}{Dimension}{rie-en-N-0597}{degree}{Suppl. 15}{128}{Degree of a polynomial in this context.}
\ApItem{272}{rie-orig-N-0602}{Gruppencharakteristik}{rie-en-N-0602}{group characteristic}{Suppl. 20}{129}{Characteristic encoding a system of factors under continuation across the cuts.}
\ApItem{273}{rie-orig-N-0602}{zur selben Gruppe gehörig}{rie-en-N-0602}{members of the same group}{Suppl. 20}{129}{}
\ApItem{274}{rie-orig-N-0609}{Klassenmoduln}{rie-en-N-0609}{class moduli}{Suppl. 27}{130}{}
\ApItem{275}{rie-orig-N-0614}{Thetamoduln}{rie-en-N-0614}{theta moduli}{Suppl. 32}{126}{The parameters of theta functions associated with their periods.}
\ApItem{276}{rie-orig-N-0615}{Normalintegralen}{rie-en-N-0615}{normal integrals}{Suppl. 33}{131}{}
\ApItem{277}{rie-orig-N-0617}{Integrale erster Gattung}{rie-en-N-0617}{integrals of the first kind}{Suppl. 35}{131}{}
\ApItem{278}{rie-orig-N-0625}{identisch verschwinden}{rie-en-N-0625}{vanish identically}{Suppl. 43}{132}{}
\ApFinish{app-R-g14}
\ApBegin{app-R-g15}{1}{Glossary   Suppl. 60--Suppl. 99}{Riemann\enspace / \enspace 15 / 16}
\ApLabel
\ApItem{279}{rie-orig-N-0642}{azygetisch}{rie-en-N-0642}{azygetic}{Suppl. 60}{129}{}
\ApItem{280}{rie-orig-N-0646}{Funktionaldeterminante}{rie-en-N-0646}{functional determinant}{Suppl. 64}{133}{A Jacobian determinant.}
\ApItem{281}{rie-orig-N-0649}{Verzweigungspunkt}{rie-en-N-0649}{branch point}{Suppl. 67}{134}{}
\ApItem{282}{rie-orig-N-0650}{logarithmischer Integrale}{rie-en-N-0650}{logarithmic integrals}{Suppl. 68}{134}{In this passage the integrals of the differential equation with logarithmic terms.}
\ApItem{283}{rie-orig-N-0651}{bestimmte Integrale}{rie-en-N-0651}{Definite Integrals}{Suppl. 69}{135}{}
\ApItem{284}{rie-orig-N-0651}{Umlauf}{rie-en-N-0651}{circuit}{Suppl. 69}{136}{A closed path traversed around a point.}
\ApItem{285}{rie-orig-N-0652}{lineare Verbindung}{rie-en-N-0652}{linear combination}{Suppl. 70}{134}{}
\ApItem{286}{rie-orig-N-0656}{Doppelumlaufintegrale}{rie-en-N-0656}{double-circuit integrals}{Suppl. 74}{136}{Double-loop contour integrals of the Pochhammer type.}
\ApItem{287}{rie-orig-N-0659}{partikuläre Lösungen}{rie-en-N-0659}{particular solutions}{Suppl. 77}{134}{}
\ApItem{288}{rie-orig-N-0662}{ganzen elliptischen Integrale}{rie-en-N-0662}{complete elliptic integrals}{Suppl. 80}{137}{}
\ApItem{289}{rie-orig-N-0662}{vollständiges Differential}{rie-en-N-0662}{exact differential}{Suppl. 80}{138}{}
\ApItem{290}{rie-orig-N-0664}{Exponentendifferenzen}{rie-en-N-0664}{differences of exponents}{Suppl. 82}{139}{}
\ApItem{291}{rie-orig-N-0664}{symmetrisch-kongruente sphärische Dreiecke}{rie-en-N-0664}{symmetrically congruent spherical triangles}{Suppl. 82}{134}{Triangles corresponding by reflection across a common side.}
\ApItem{292}{rie-orig-N-0665}{ganze rationale Funktion}{rie-en-N-0665}{polynomial}{Suppl. 83}{65}{}
\ApItem{293}{rie-orig-N-0676}{Kreisbogendreiecken}{rie-en-N-0676}{circular-arc triangles}{Suppl. 94}{134}{}
\ApItem{294}{rie-orig-N-0677}{Klassenmoduln}{rie-en-N-0677}{class moduli}{Suppl. 95}{130}{}
\ApItem{295}{rie-orig-N-0677}{Mathematische Noten}{rie-en-N-0677}{Mathematical Notes}{Suppl. 95}{140}{}
\ApItem{296}{rie-orig-N-0679}{Doppeltangenten}{rie-en-N-0679}{bitangents}{Suppl. 97}{141}{}
\ApItem{297}{rie-orig-N-0681}{Schnittkurve}{rie-en-N-0681}{curve of intersection}{Suppl. 99}{142}{}
\ApItem{298}{rie-orig-N-0681}{totalen einfachen Differentials}{rie-en-N-0681}{total simple differential}{Suppl. 99}{143}{}
\ApFinish{app-R-g15}
\ApBegin{app-R-g16}{1}{Glossary   Suppl. 100--Paris 128}{Riemann\enspace / \enspace 16 / 16}
\ApLabel
\ApItem{299}{rie-orig-N-0682}{Verzweigungsschnitte}{rie-en-N-0682}{branch cuts}{Suppl. 100}{144}{}
\ApItem{300}{rie-orig-N-0685}{transcendent normierten}{rie-en-N-0685}{transcendentally normalized}{Suppl. 103}{131}{Here the normalization is specified by periods of the integrals of the first kind.}
\ApItem{301}{rie-orig-N-0687}{Thetafunktionen}{rie-en-N-0687}{Theta Functions}{Suppl. 105}{126}{}
\ApItem{302}{rie-orig-N-0688}{Periodizitätsmodul}{rie-en-N-0688}{periodicity modulus}{Suppl. 106}{124}{}
\ApItem{303}{rie-orig-N-0692}{Integrallogarithmus}{rie-en-N-0692}{logarithmic integral}{Suppl. 110}{145}{The special function li.}
\ApItem{304}{rie-orig-N-0692}{semikonvergente Reihen}{rie-en-N-0692}{semiconvergent series}{Suppl. 110}{146}{Also called asymptotic series in this usage.}
\ApItem{305}{rie-orig-N-0696}{Verzeichnis}{rie-en-N-0696}{List}{Suppl. 114}{147}{}
\ApItem{306}{rie-orig-F-0014}{une fonction uniforme}{rie-en-F-0014}{a single-valued function}{Paris IX}{148}{}
\ApItem{307}{rie-orig-F-0025}{courants permanents}{rie-en-F-0025}{steady currents}{Paris XX}{149}{}
\ApItem{308}{rie-orig-F-0025}{ordre de connexion}{rie-en-F-0025}{order of connectivity}{Paris XX}{127}{In this address the order counts the cross-cuts that leave the surface in one piece.}
\ApItem{309}{rie-orig-F-0025}{sections transverses}{rie-en-F-0025}{cross-cuts}{Paris XX}{127}{}
\ApItem{310}{rie-orig-F-0025}{surfaces minima}{rie-en-F-0025}{minimal surfaces}{Paris XX}{150}{}
\ApItem{311}{rie-orig-F-0031}{fonctions automorphes}{rie-en-F-0031}{automorphic functions}{Paris XXVI}{151}{}
\ApItem{312}{rie-orig-F-0034}{problème de contour}{rie-en-F-0034}{boundary-value problem}{Paris XXIX}{152}{}
\ApItem{313}{rie-orig-F-0036}{variété triplement étendue}{rie-en-F-0036}{triply extended manifold}{Paris XXXI}{153}{A three-dimensional manifold.}
\ApItem{314}{rie-orig-F-0166}{fonction entière}{rie-en-F-0166}{polynomial}{Paris 125}{65}{Here the finite degree is specified. Compare the German text on p. 115.}
\ApItem{315}{rie-orig-F-0166}{fonction uniforme}{rie-en-F-0166}{single-valued function}{Paris 125}{43}{}
\ApItem{316}{rie-orig-F-0166}{points de ramification}{rie-en-F-0166}{branch points}{Paris 125}{154}{}
\ApItem{317}{rie-orig-F-0168}{fonctions algébriques de z ramifiées}{rie-en-F-0168}{algebraic functions of z that branch}{Paris 127}{154}{}
\ApItem{318}{rie-orig-F-0169}{intégrales de deuxième et de troisième espèces}{rie-en-F-0169}{integrals of the second and third kinds}{Paris 128}{155}{}
\ApFinish{app-R-g16}
\ApBegin{app-R-bib}{0}{English references}{Riemann\enspace / \enspace 1 / 12}
{\small References give parallels in English mathematical, historical and specialist literature. Some document a concept under a different name. The number returns to the first relevant glossary entry. Select \textit{Source} to open the work or its catalogue record.\par}\bigskip
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{1}{James Harkness and Frank Morley, A Treatise on the Theory of Functions (Macmillan, 1893), pp. 8–14 (fundamental operations and functions).}{https://books.google.com/books/about/A_Treatise_on_the_Theory_of_Functions.html?id=kJltAAAAMAAJ}{1}
\ApBib{2}{Richard Dedekind and Heinrich Weber, Theory of Algebraic Functions of One Variable, translated by John Stillwell (AMS and LMS, 2012), §§15 and 23 (orders and differential quotients).}{https://books.google.com/books/about/Theory_of_Algebraic_Functions_of_One_Var.html?id=Qxte2mhlEOYC}{2}
\ApBib{3}{Bernhard Riemann, Collected Papers, translated by Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper I, Foundations for a General Theory of Functions of a Complex Variable.}{https://zbmath.org/1101.01013}{3}
\ApBib{4}{Reinhold Remmert, From Riemann Surfaces to Complex Spaces, Séminaires et Congrès 3 (1998), pp. 203–241, §1.1 (Riemann's covering principle).}{https://smf.emath.fr/publications/riemann-surfaces-complex-spaces}{4}
\ApBib{5}{H. F. Baker, Abelian Functions: Abel's Theorem and the Allied Theory of Theta Functions (Cambridge University Press, 1897), chapter I, §2 (places and sheets of a Riemann surface).}{https://assets.cambridge.org/97805214/98777/excerpt/9780521498777_excerpt.pdf}{5}
\ApBib{6}{François Lê, “Are the genre and the Geschlecht one and the same number?” An inquiry into Alfred Clebsch's Geschlecht, Historia Mathematica 53 (2020), pp. 71–107 (Riemann's notion of connectivity).}{https://math.univ-lyon1.fr/~fle/Accueil_files/Article_genus_postprint.pdf}{6}
\ApBib{7}{A. R. Forsyth, Theory of Functions of a Complex Variable (Cambridge University Press, 1893), pp. 312 ff. (simple and multiple connection and cross-cuts).}{https://archive.org/details/theoryoffunction00fors}{8}
\ApBib{8}{A. R. Forsyth, Theory of Functions of a Complex Variable (Cambridge University Press, 1893), chapter I (single-valued, monodromic and branch points).}{https://archive.org/details/theoryoffunction00fors}{11}
\ApBib{9}{L. D. Kudryavtsev, Dirichlet principle, Encyclopedia of Mathematics (English online edition).}{https://encyclopediaofmath.org/wiki/Dirichlet_principle}{13}
\ApBib{10}{Friedrich Kohlrausch, An Introduction to Physical Measurements, translated by T. H. Waller and H. R. Procter, 2nd English ed. (J. \& A. Churchill, 1883), p. 252 (Quantity of Electricity in a Leyden Jar).}{https://openlibrary.org/works/OL43425488W/An_introduction_to_physical_measurements_with_appendices_on_absolute_electrical_measurement_etc}{16}
\ApBib{11}{James Clerk Maxwell, A Treatise on Electricity and Magnetism, vol. 1 (Clarendon Press, 1873), part I (Electrostatics).}{https://doi.org/10.3931/e-rara-8841}{18}
\ApBib{12}{Bernhard Riemann, Collected Papers, translated by Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper II (distribution of electrical charge in ponderable bodies).}{https://zbmath.org/1101.01013}{19}
\ApBib{13}{W. H. Besant, Phoronomy, Nature 45 (1892), pp. 462–463 (historical terminology for kinematics).}{https://doi.org/10.1038/045462b0}{20}
\ApFinish{app-R-bib}
\ApBegin{app-R-b2}{1}{English references   14--26}{Riemann\enspace / \enspace 2 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{14}{James Clerk Maxwell, A Treatise on Electricity and Magnetism, vol. 1 (Clarendon Press, 1873), part II, chapters VI–IX (distribution of currents and conduction).}{https://doi.org/10.3931/e-rara-8841}{21}
\ApBib{15}{T. O'Conor Sloane, The Standard Electrical Dictionary (New York, 1892), entry Tension.}{https://www.gutenberg.org/ebooks/26535}{22}
\ApBib{16}{T. O'Conor Sloane, The Standard Electrical Dictionary (New York, 1892), entries Nobili's Rings, German Silver and Battery, Peroxide of Lead.}{https://www.gutenberg.org/ebooks/26535}{23}
\ApBib{17}{Leopoldo Nobili, Memoirs on Colours in General, and Particularly on a New Chromatic Scale Deduced from Metallochromy for Scientific and Practical Purposes, Scientific Memoirs, ed. Richard Taylor, vol. 1 (English translation, 1837), opening experimental description.}{https://en.wikisource.org/wiki/Scientific_Memoirs/1/Memoirs_on_Colours_in_general\%2C_and_particularly_on_a_new_Chromatic_Scale_deduced_from_Metallochromy_for_Scientific_and_Practical_Purposes}{26}
\ApBib{18}{E. T. Copson, Asymptotic Expansions (Cambridge University Press, 1965), §1.1, p. 3 (semiconvergent series).}{https://assets.cambridge.org/97805216/04826/excerpt/9780521604826_excerpt.pdf}{27}
\ApBib{19}{F. W. J. Olver and L. C. Maximon, Bessel Functions, NIST Digital Library of Mathematical Functions (2010–), chapter 10, §10.2(ii), Cylinder Functions.}{https://dlmf.nist.gov/10.2}{28}
\ApBib{20}{Ernesto Girondo and Gabino González-Diez, Introduction to Compact Riemann Surfaces and Dessins d'Enfants (Cambridge University Press, 2012), §1.1 (basic definitions, including branch values).}{https://books.google.com/books/about/Introduction_to_Compact_Riemann_Surfaces.html?id=2SoLO_jknL4C}{30}
\ApBib{21}{Bernhard Riemann, Collected Papers, translated by Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper IV (the theory of functions represented by the hypergeometric series).}{https://zbmath.org/1101.01013}{31}
\ApBib{22}{Peter V. Dovbush and Steven G. Krantz, A Second Course in Complex Analysis (Chapman \& Hall/CRC, 2026), chapter 4, p. 120 (banks of a branch cut).}{https://www.routledge.com/A-Second-Course-in-Complex-Analysis/Dovbush-Krantz/p/book/9781041197140}{32}
\ApBib{23}{Encyclopedia of Mathematics (English online edition), entry Differential on a Riemann surface (closed and exact differentials).}{https://encyclopediaofmath.org/wiki/Differential_on_a_Riemann_surface}{36}
\ApBib{24}{Bernhard Riemann, Collected Papers, translated by Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper VI, part 3 (discontinuity and boundary conditions).}{https://zbmath.org/1101.01013}{38}
\ApBib{25}{James Harkness and Frank Morley, A Treatise on the Theory of Functions (Macmillan, 1893), pp. 427–446 (Abelian integrals and class-moduli).}{https://books.google.com/books/about/A_Treatise_on_the_Theory_of_Functions.html?id=kJltAAAAMAAJ}{41}
\ApBib{26}{A. R. Forsyth, Theory of Functions of a Complex Variable (Cambridge University Press, 1893), §§224–238 (moduli of periodicity and special kinds of Abelian integrals).}{https://archive.org/details/theoryoffunction00fors}{42}
\ApFinish{app-R-b2}
\ApBegin{app-R-b3}{1}{English references   27--39}{Riemann\enspace / \enspace 3 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{27}{B. Deconinck, Multidimensional Theta Functions, NIST Digital Library of Mathematical Functions (2010–), chapter 21, §§21.2–21.3 (definitions and periodicity).}{https://dlmf.nist.gov/21}{49}
\ApBib{28}{Bernhard Riemann, On the Number of Prime Numbers less than a Given Quantity, translated by David R. Wilkins, preliminary version, December 1998.}{https://www.claymath.org/wp-content/uploads/2023/04/Wilkins-translation.pdf}{51}
\ApBib{29}{Bernhard Riemann, Collected Papers, translated by R. Baker, C. Christenson and H. Orde, Kendrick Press, 2004, paper VII, p. 135, distribution of prime numbers.}{https://zbmath.org/1101.01013}{53}
\ApBib{30}{Bernhard Riemann, On the Propagation of Plane Air Waves of Finite Amplitude, translated by U. Parpart and S. Bardwell, International Journal of Fusion Energy 2, no. 3 (1980), pp. 1–24.}{https://www.wlym.com/archive/oakland/docs/1980IJFE.pdf\#page=4}{69}
\ApBib{31}{James Clerk Maxwell, Theory of Heat, 1871, Thermodynamics, pp. 168 ff.}{https://upload.wikimedia.org/wikipedia/commons/b/b8/J._Clerk_Maxwell._Theory_of_Heat_\%281871\%29.pdf\#page=181}{71}
\ApBib{32}{Encyclopedia of Mathematics, Differential form, section on exact forms and exterior differentiation.}{https://encyclopediaofmath.org/wiki/Differential_form}{73}
\ApBib{33}{D. I. Ketcheson, R. J. LeVeque and M. J. del Razo, Riemann Problems and Jupyter Solutions, SIAM, 2020, chapter on the Euler equations of gas dynamics.}{https://www.clawpack.org/riemann_book/html/Euler.html}{78}
\ApBib{34}{Stephen McAdams, The Perceptual Representation of Timbre, in Timbre: Acoustics, Perception, and Cognition, 2019, chapter 2.}{https://doi.org/10.1007/978-3-030-14832-4_2}{81}
\ApBib{35}{S. Chandrasekhar, Ellipsoidal Figures of Equilibrium, Yale University Press, 1969, Dirichlet's problem, Dedekind's theorem and the Riemann ellipsoids.}{https://search.worldcat.org/title/Ellipsoidal-figures-of-equilibrium/oclc/57269}{82}
\ApBib{36}{E. J. Routh, An Elementary Treatise on the Dynamics of a System of Rigid Bodies, Macmillan, 1869, principal axes, rotations and small oscillations.}{https://books.google.com/books?id=Qzk7AQAAMAAJ}{83}
\ApBib{37}{Ludwik Silberstein, Vectorial Mechanics, Macmillan, 1913, pp. 65 and 79, conservation of areas, vis viva and the invariable plane.}{https://upload.wikimedia.org/wikipedia/commons/e/ed/Vectorial_mechanics_\%28IA_vectorialmechani00silbrich\%29.pdf}{85}
\ApBib{38}{Hermann von Helmholtz, On Integrals of the Hydrodynamical Equations, which Express Vortex-Motion, translated by P. G. Tait, Philosophical Magazine, series 4, 33 (1867), pp. 485–512.}{https://doi.org/10.1080/14786446708639824}{86}
\ApBib{39}{Bernhard Riemann, Collected Papers, translated by R. Baker, C. Christenson and H. Orde, Kendrick Press, 2004, paper X, motion of a homogeneous fluid ellipsoid.}{https://zbmath.org/1101.01013}{90}
\ApFinish{app-R-b3}
\ApBegin{app-R-b4}{1}{English references   40--52}{Riemann\enspace / \enspace 4 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{40}{D. D. Sokolov et al., Saddle point, Encyclopedia of Mathematics.}{https://encyclopediaofmath.org/wiki/Saddle_point}{92}
\ApBib{41}{H. F. Baker, Abelian Functions: Abel's Theorem and the Allied Theory of Theta Functions, Cambridge University Press, 1897 (1995 reprint), chapter X, especially §§175–188.}{https://assets.cambridge.org/97805214/98777/toc/9780521498777_toc.pdf}{94}
\ApBib{42}{E. G. Goluzina et al., Limit elements, Encyclopedia of Mathematics, the discussion of sections or cross cuts.}{https://encyclopediaofmath.org/wiki/Limit_elements}{96}
\ApBib{43}{Encyclopedia of Mathematics, Analytic function, complex differentiation and analyticity.}{https://encyclopediaofmath.org/wiki/Analytic_function}{97}
\ApBib{44}{Bernhard Riemann, On the Representation of a Function by a Trigonometric Series, in Collected Papers, translated by R. Baker, C. Christenson and H. Orde, Kendrick Press, 2004, pp. 219–256.}{https://zbmath.org/1101.01013}{98}
\ApBib{45}{Encyclopedia of Mathematics, Riemann integral, definition of the definite integral.}{https://encyclopediaofmath.org/wiki/Riemann_integral}{99}
\ApBib{46}{A. A. Konyushkov et al., Oscillation of a function, Encyclopedia of Mathematics.}{https://encyclopediaofmath.org/wiki/Oscillation_of_a_function}{100}
\ApBib{47}{Encyclopedia of Mathematics, Differential calculus, derivatives and extrema.}{https://encyclopediaofmath.org/wiki/Differential_calculus}{101}
\ApBib{48}{Bernhard Riemann, On the Hypotheses which lie at the Bases of Geometry, translated by William Kingdon Clifford, Nature 8 (1873), pp. 14–17, 36–37, transcribed by D. R. Wilkins, December 1998.}{https://www.kurims.kyoto-u.ac.jp/EMIS/classics/Riemann/WKCGeom.pdf}{103}
\ApBib{49}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XIV.}{https://zbmath.org/1101.01013}{115}
\ApBib{50}{John Tyndall, Heat as a Mode of Motion, 3rd ed. (1868), lectures on radiant heat.}{https://darwin-online.org.uk/converted/pdf/1868_Tyndall_Heat_mode_motion_A6175.pdf}{116}
\ApBib{51}{James Clerk Maxwell, A Treatise on Electricity and Magnetism, vol. I (1873), electrostatics and electrokinematics, including Art. 329 on dielectric absorption.}{https://www.cambridge.org/core/books/treatise-on-electricity-and-magnetism/130A7181ECAB0C990FBC2B88341A4141/listing}{117}
\ApBib{52}{George Boole, A Treatise on Differential Equations (Macmillan, 1859), differential coefficients, exact differential equations and particular integrals.}{https://books.google.com/books/about/A_Treatise_on_Differential_Equations.html?id=cjYNAAAAYAAJ}{118}
\ApFinish{app-R-b4}
\ApBegin{app-R-b5}{1}{English references   53--65}{Riemann\enspace / \enspace 5 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{53}{James Clerk Maxwell, A Treatise on Electricity and Magnetism, vol. II (1873), ch. XX, electromagnetic theory of light.}{https://doi.org/10.1017/CBO9780511709340}{119}
\ApBib{54}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XV, periodic functions of several variables.}{https://zbmath.org/1101.01013}{120}
\ApBib{55}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XVI, letter to Betti.}{https://zbmath.org/1101.01013}{124}
\ApBib{56}{GLOBAL Italian–English Dictionary (K Dictionaries, 2018), entry 'porre'.}{https://dictionary.cambridge.org/it/dizionario/italiano-inglese/porre}{125}
\ApBib{57}{Ernesto Girondo and Gabino González-Diez, Introduction to Compact Riemann Surfaces and Dessins d’Enfants (Cambridge University Press, 2012), ch. 1, branch values.}{https://doi.org/10.1017/CBO9781139048910}{126}
\ApBib{58}{F. W. J. Olver et al. (eds.), NIST Digital Library of Mathematical Functions, §1.10, Functions of a Complex Variable, and §1.9, Complex Numbers.}{https://dlmf.nist.gov/1.10}{127}
\ApBib{59}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XVII, minimal surfaces.}{https://zbmath.org/1101.01013}{128}
\ApBib{60}{Arthur Cayley, The Collected Mathematical Papers, vol. XII (Cambridge University Press, 1897), paper 825, A Memoir on the Abelian and Theta Functions, p. 121.}{https://archive.org/details/collectedmathema12cayluoft}{129}
\ApBib{61}{Andrew Russell Forsyth, Theory of Functions of a Complex Variable (Cambridge University Press, 1893), geometrical representation of complex quantities and connection of surfaces, p. 312.}{https://archive.org/details/theoryoffunction00fors}{130}
\ApBib{62}{Daniel A. Murray, Spherical Trigonometry for Colleges and Secondary Schools (Longmans, Green, 1902), ch. I, polar distance.}{https://archive.org/details/sphericaltrigono00murrrich}{131}
\ApBib{63}{E. P. Dolzhenko, Conformal mapping, Encyclopedia of Mathematics (Springer/EMS, online edition).}{https://encyclopediaofmath.org/wiki/Conformal_mapping}{133}
\ApBib{64}{Carl Friedrich Gauss, General Investigations of Curved Surfaces of 1827 and 1825, trans. James Caddall Morehead and Adam Miller Hiltebeitel (Princeton, 1902), 1827 §§5–6, 12.}{https://www.gutenberg.org/ebooks/36856}{134}
\ApBib{65}{NIST Digital Library of Mathematical Functions, §1.11, Zeros of Polynomials.}{https://dlmf.nist.gov/1.11}{137}
\ApFinish{app-R-b5}
\ApBegin{app-R-b6}{1}{English references   66--78}{Riemann\enspace / \enspace 6 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{66}{Collins English Dictionary, online edition, entry 'cancel', mathematical sense.}{https://www.collinsdictionary.com/dictionary/english/cancel}{140}
\ApBib{67}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 4th ed. (Cambridge University Press, 1927), ch. XXII, elliptic integrals of the first kind, pp. 515ff.}{https://assets.cambridge.org/97805215/88072/index/9780521588072_index.pdf}{141}
\ApBib{68}{Gustav Theodor Fechner, Elements of Psychophysics (1860), §§VII and XVI, trans. Herbert Sidney Langfeld (1912), measurement and psycho-physical processes of sensation.}{https://psychclassics.yorku.ca/Fechner/}{143}
\ApBib{69}{Henry Gray, Anatomy of the Human Body, 20th ed., ed. Warren H. Lewis (Lea \& Febiger, 1918), Temporal Bone and The Organ of Hearing (Middle Ear and Internal Ear).}{https://www.biodiversitylibrary.org/bibliography/20311}{145}
\ApBib{70}{Andrew Bell, Bryn Davies and Habib Ammari, Bernhard Riemann, the Ear, and an Atom of Consciousness, Foundations of Science 27 (2022), 855–873, discussion of Klang.}{https://doi.org/10.1007/s10699-021-09813-1}{146}
\ApBib{71}{Bernhard Riemann, The Mechanism of the Ear, trans. David Cherry, Robert Gallagher and John Sigerson, Fusion 6(3) (1984), 31–38, §2.}{https://www.wlym.com/archive/fusion/fusion/19840910-fusion.pdf}{147}
\ApBib{72}{Hermann von Helmholtz, The Mechanism of the Ossicles and the Membrana Tympani, trans. James Hinton (New Sydenham Society, 1874), §6, p. 134 (incudo-tympanic articulation).}{https://upload.wikimedia.org/wikipedia/commons/3/38/The_surgical_diseases_of_the_ear_\%28IA_cu31924012165506\%29.pdf}{153}
\ApBib{73}{Anton von Tröltsch, Treatise on the Diseases of the Ear, Including the Anatomy of the Organ, trans. D. B. St. John Roosa, 2nd American ed. (1869), p. 32, The Posterior and Anterior Pouch.}{https://archive.org/details/treatiseondisea00trlt}{156}
\ApBib{74}{Wade Chien, Clarinda Northrop, Stephen Levine, Ben Z. Pilch, William T. Peake, John J. Rosowski and Saumil N. Merchant, Anatomy of the Distal Incus in Humans (2009), discussion of the lenticular process and historical anatomy.}{https://pmc.ncbi.nlm.nih.gov/articles/PMC2774412/}{157}
\ApBib{75}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XIX, fractional differentiation.}{https://zbmath.org/1101.01013}{159}
\ApBib{76}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XX, theory of residual charge.}{https://zbmath.org/1101.01013}{163}
\ApBib{77}{John Hopkinson, The Residual Charge of the Leyden Jar, Philosophical Transactions of the Royal Society of London 166 (1876), pp. 489–494.}{https://assets.cambridge.org/97811074/55993/excerpt/9781107455993_excerpt.pdf}{166}
\ApBib{78}{Maxime Bôcher, with E. P. R. Duval, Introduction to Higher Algebra (Macmillan, 1907), matrices and §54, The Adjoint Quadratic Form and Other Invariants.}{https://books.google.com/books/about/Introduction_to_Higher_Algebra.html?hl=en&id=j0gNAAAAYAAJ&output=html_text}{171}
\ApFinish{app-R-b6}
\ApBegin{app-R-b7}{1}{English references   79--90}{Riemann\enspace / \enspace 7 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{79}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde (Kendrick Press, 2004), paper XXII, conduction of heat.}{https://zbmath.org/1101.01013}{174}
\ApBib{80}{Luther Pfahler Eisenhart, Riemannian Geometry (Princeton University Press, 1926), p. 53, Riemannian normal and geodesic coördinates.}{https://books.google.com/books/about/Riemannian_Geometry.html?hl=en&id=kUttAAAAMAAJ&output=html_text}{178}
\ApBib{81}{F. W. J. Olver et al. (eds.), NIST Digital Library of Mathematical Functions, §1.12(ii), Convergents.}{https://dlmf.nist.gov/1.12.ii}{180}
\ApBib{82}{James Clerk Maxwell, A Treatise on Electricity and Magnetism, vol. 1, 1873, Preliminary, arts. 16–17 (potentials and exact differentials).}{https://www.cambridge.org/core/books/treatise-on-electricity-and-magnetism/130A7181ECAB0C990FBC2B88341A4141/listing}{184}
\ApBib{83}{Oliver D. Kellogg, Foundations of Potential Theory, 1929, development in series of spherical harmonics (p. 141) and convergence on the surface of the sphere (p. 256).}{https://doi.org/10.1007/978-3-642-90850-7}{185}
\ApBib{84}{E. T. Whittaker and G. N. Watson, A Course of Modern Analysis, 3rd ed., 1920, ch. I (complex numbers).}{https://mathshistory.st-andrews.ac.uk/Extras/Watson_books/}{187}
\ApBib{85}{Andrew R. Forsyth, A Treatise on Differential Equations, 6th ed., 1928, discussion of particular integrals and linear differential equations.}{https://books.google.com/books/about/A_Treatise_on_Differential_Equations.html?id=hQgZ94-coocC}{188}
\ApBib{86}{F. W. J. Olver et al., eds., NIST Digital Library of Mathematical Functions, online edition (accessed December 20, 2026), ch. 19, section 19.2, Legendre elliptic integrals.}{https://dlmf.nist.gov/19.2}{189}
\ApBib{87}{F. W. J. Olver et al., eds., NIST Digital Library of Mathematical Functions, online edition (accessed December 20, 2026), ch. 15, section 15.2(i), Gauss series.}{https://dlmf.nist.gov/15.2}{190}
\ApBib{88}{F. W. J. Olver et al., eds., NIST Digital Library of Mathematical Functions, online edition (accessed December 20, 2026), ch. 29, section 29.18(ii), ellipsoidal coordinates.}{https://dlmf.nist.gov/29.18}{191}
\ApBib{89}{H. S. Carslaw, Introduction to the Mathematical Theory of the Conduction of Heat in Solids, 2nd ed., 1921, thermal conductivity and the heat equation.}{https://openlibrary.org/books/OL6337319M/Introduction_to_the_mathematical_theory_of_the_conduction_of_heat_in_solids}{192}
\ApBib{90}{Joseph Fourier, The Analytical Theory of Heat, trans. Alexander Freeman, 1878, ch. II, Equation of the Movement of Heat.}{https://field.biodiversitylibrary.org/item/58161}{193}
\ApFinish{app-R-b7}
\ApBegin{app-R-b8}{1}{English references   91--103}{Riemann\enspace / \enspace 8 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{91}{Heinrich Durège, Elements of the Theory of Functions of a Complex Variable, With Especial Reference to the Methods of Riemann, trans. George E. Fisher and Isaac J. Schwatt from the 4th German ed., 1896, connected surfaces, moduli of periodicity and cross-cuts.}{https://books.google.com/books/about/Elements_of_the_Theory_of_Functions_of_a.html?id=xVmqAAAAIAAJ}{194}
\ApBib{92}{Manfredo P. do Carmo, Differential Geometry of Curves and Surfaces, 1976, section on ruled surfaces and cylinders (rulings).}{https://zbmath.org/0326.53001}{195}
\ApBib{93}{Lars V. Ahlfors, Complex Analysis, 3rd ed., 1979, ch. 3, section 3.3, symmetry and reflection in circles.}{https://zbmath.org/0395.30001}{199}
\ApBib{94}{William H. Meeks III and Joaquín Pérez, A Survey on Classical Minimal Surface Theory, 2012, basic theory, Gauss map and Weierstrass representation.}{https://doi.org/10.1090/ulect/060}{200}
\ApBib{95}{Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde, 2004, paper XXVII, fragment on minimal surfaces.}{https://zbmath.org/1101.01013}{202}
\ApBib{96}{F. W. J. Olver et al., eds., NIST Digital Library of Mathematical Functions, online edition (accessed December 20, 2026), ch. 23, sections 23.15 and 23.18, modular functions and modular transformations.}{https://dlmf.nist.gov/23.18}{203}
\ApBib{97}{G. H. Hardy and E. M. Wright, An Introduction to the Theory of Numbers, 6th ed., 2008, elementary number theory, congruences and irrational numbers.}{https://academic.oup.com/book/54489}{204}
\ApBib{98}{Hans Rademacher and Emil Grosswald, Dedekind Sums, 1972, chs. 2, 4 and 6 (reciprocity, modular transformations and the history of Dedekind's commentary).}{https://doi.org/10.5948/UPO9781614440161}{205}
\ApBib{99}{Carl Friedrich Gauss, Disquisitiones Arithmeticae, trans. Arthur A. Clarke, 1965, art. 77.}{https://www.jstor.org/stable/j.ctt1cc2mnd}{210}
\ApBib{100}{Charles A. Weibel, History of Homological Algebra, in I. M. James, ed., History of Topology, 1999, section Riemann and Betti (discussion of Streck, boundaries and connectivity).}{https://doi.org/10.1016/B978-044482375-5/50029-8}{211}
\ApBib{101}{F. W. J. Olver et al., eds., NIST Digital Library of Mathematical Functions, online edition (accessed December 20, 2026), ch. 21, section 21.2, Riemann theta functions and characteristics.}{https://dlmf.nist.gov/21.2}{217}
\ApBib{102}{A. V. Tsiganov, On tensor invariants for integrable cases of Euler, Lagrange and Kovalevskaya rigid body motion, Izvestiya: Mathematics 89 (2025), 372–398, discussion of functional determinants (p. 376).}{https://www.mathnet.ru/php/archive.phtml?jrnid=im&option_lang=eng&paperid=9618&wshow=paper}{218}
\ApBib{103}{H. F. Baker, Abel's Theorem and the Allied Theory, Including the Theory of the Theta Functions, 1897, section 7 (moduli), ch. X (theta functions), ch. XIII (radical functions and characteristics), and section 103 (integral functions of finite dimension).}{https://archive.org/details/abeltheoralltheor00bakerich}{219}
\ApFinish{app-R-b8}
\ApBegin{app-R-b9}{1}{English references   104--116}{Riemann\enspace / \enspace 9 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{104}{Harold B. Dunkel, Herbart, Johann Friedrich (1776–1841), Encyclopedia of Philosophy, 1967, bibliography updated 2005, section Eidolology.}{https://www.encyclopedia.com/humanities/encyclopedias-almanacs-transcripts-and-maps/herbart-johann-friedrich-1776-1841}{224}
\ApBib{105}{Erhard Scholz, Herbart's Influence on Bernhard Riemann, Historia Mathematica 9 (1982), 413–440, epistemology and science.}{https://doi.org/10.1016/0315-0860(82)90106-9}{225}
\ApBib{106}{Umberto Bottazzini and Rossana Tazzioli, Naturphilosophie and Its Role in Riemann's Mathematics, Revue d'histoire des mathématiques 1 (1995), 3–38, especially section 2.}{https://www.numdam.org/item/RHM_1995__1_1_3_0/}{226}
\ApBib{107}{Frederick C. Beiser, Johann Friedrich Herbart: Grandfather of Analytic Philosophy, 2022, ch. 12, General Metaphysics.}{https://doi.org/10.1093/oso/9780192849854.003.0013}{227}
\ApBib{108}{José Ferreirós, Riemann's Habilitationsvortrag at the Crossroads of Mathematics, Physics, and Philosophy, in J. Ferreirós and J. Gray, eds., The Architecture of Modern Mathematics, 2006, discussion of the psychological fragments (pp. 77–79).}{https://philpeople.org/profiles/jose-ferreiros/publications?app=philpapers}{228}
\ApBib{109}{Bernhard Riemann, Philosophical Fragments, trans. David Cherry, 21st Century Science \& Technology 8(4), winter 1995–96, 50–62, parts I–III.}{https://21sci-tech.com/highlights/hilt19.html}{229}
\ApBib{110}{Bernhard Riemann, On Psychology and Metaphysics: Being the Philosophical Fragments of Bernhard Riemann, trans. C. J. Keyser, The Monist 10 (1900), 198–215.}{https://doi.org/10.5840/monist19001029}{230}
\ApBib{111}{Frederick C. Beiser, Gustav Theodor Fechner, Stanford Encyclopedia of Philosophy, 2020, sections 4–5 (plant souls and the soul of the universe).}{https://plato.stanford.edu/entries/fechner/}{231}
\ApBib{112}{Immanuel Kant, Critique of the Power of Judgment, trans. Paul Guyer and Eric Matthews, 2000, Analytic of the Teleological Power of Judgment.}{https://www.cambridge.org/core/books/abs/critique-of-the-power-of-judgment/first-division-analytic-of-the-teleological-power-of-judgment/5CBF3F53F8E99AF8F6EEF72E22BFE903}{232}
\ApBib{113}{Antoine Lavoisier, Elements of Chemistry, trans. Robert Kerr, 1790, part I, ch. IV (elastic fluids).}{https://www.gutenberg.org/files/30775/30775-h/30775-h.htm}{233}
\ApBib{114}{Charles Hodge, Systematic Theology, vol. I, 1871, chapter on Providence, government of God.}{https://ccel.org/ccel/hodge/theology1/theology1.iv.xi.ii.html}{236}
\ApBib{115}{Immanuel Kant, The Metaphysics of Morals, trans. Mary Gregor, ed. Lara Denis, 2nd ed., 2017, Introduction (choice and will).}{https://assets.cambridge.org/97811070/86395/excerpt/9781107086395_excerpt.pdf}{237}
\ApBib{116}{Detlef Laugwitz, Bernhard Riemann 1826–1866: Turning Points in the Conception of Mathematics, trans. Abe Shenitzer, 1999, sections 4.4.3 and 4.6 (p. 333), method of limits and correlative concepts.}{https://doi.org/10.1007/978-0-8176-4777-3}{238}
\ApFinish{app-R-b9}
\ApBegin{app-R-b10}{1}{English references   117--129}{Riemann\enspace / \enspace 10 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{117}{Andrew Bell et al., Bernhard Riemann, the Ear, and an Atom of Consciousness, Foundations of Science 27 (2022), 855–873, section 8 (agency and mind-masses).}{https://doi.org/10.1007/s10699-021-09813-1}{242}
\ApBib{118}{Immanuel Kant, Theoretical Philosophy, 1755–1770, trans. David Walford and Ralf Meerbote, 1992, Attempt to Introduce the Concept of Negative Magnitudes into Philosophy, General Remark (real and logical grounds, Ak. 2:202).}{https://users.manchester.edu/facstaff/ssnaragon/kant/Helps/WritingsData.htm}{243}
\ApBib{119}{Edward L. Nichols and William S. Franklin, The Elements of Physics, vol. I, Mechanics and Heat, 1896, art. 117 (principal stretches or dilatations).}{https://upload.wikimedia.org/wikipedia/commons/b/bd/The_elements_of_physics._A_college_text-book_\%28IA_elementsofphysic01nichrich\%29.pdf\#page=99}{249}
\ApBib{120}{John Derbyshire, Prime Obsession: Bernhard Riemann and the Greatest Unsolved Problem in Mathematics, 2003, ch. 8 (habilitation and trial lecture).}{https://www.nationalacademies.org/read/10532/chapter/10}{256}
\ApBib{121}{Einar Hille, Mathematics and Mathematicians from Abel to Zermelo, Mathematics Magazine 26 (1953), 127–146, section 2 (German academic system), as excerpted in MacTutor.}{https://mathshistory.st-andrews.ac.uk/Extras/Whos_who_1852/}{257}
\ApBib{122}{Michael Faraday, Experimental Researches in Electricity, vol. I, 1839, art. 1249 (residual charge of the Leyden jar).}{https://museufaraday.tecnico.ulisboa.pt/Books/Experimental\%20Researches\%20in\%20Electricity\%2C\%20Volume\%201\%2C\%20by\%20Michael\%20Faraday.html}{258}
\ApBib{123}{Richard Dedekind, Life of Bernhard Riemann, in Bernhard Riemann, Collected Papers, trans. Roger Baker, Charles Christenson and Henry Orde, 2004, biographical appendix.}{https://zbmath.org/1101.01013}{263}
\ApBib{124}{Felix Klein, On Riemann’s Theory of Algebraic Functions and Their Integrals, translated by Frances Hardcastle, 1893, treatment of moduli of periodicity.}{https://books.google.com/books?id=QJY5AQAAMAAJ}{265}
\ApBib{125}{H. F. Baker, Abel’s Theorem and the Allied Theory, Including the Theory of the Theta Functions, 1897, ch. XVI, §§291–293 (products of theta functions and addition theorems).}{https://archive.org/details/abeltheoralltheor00bakerich}{266}
\ApBib{126}{NIST Digital Library of Mathematical Functions, online edition, §21.2 (Riemann theta functions, period matrices and characteristics), accessed December 20, 2026.}{https://dlmf.nist.gov/21.2}{267}
\ApBib{127}{François Lê, Are the genre and the Geschlecht one and the same number? An inquiry into Alfred Clebsch’s Geschlecht, postprint, April 2020, discussion of Riemann’s connectivity and cross-cuts.}{https://math.univ-lyon1.fr/~fle/Accueil_files/Article_genus_postprint.pdf}{268}
\ApBib{128}{Edgar Dehn, Algebraic Equations: An Introduction to the Theories of Lagrange and Galois, Columbia University Press, 1930, ch. I, Integral Function.}{https://doi.org/10.7312/dehn90220-003}{271}
\ApBib{129}{H. F. Baker, Abel’s Theorem and the Allied Theory, Including the Theory of the Theta Functions, 1897, ch. XVII, §§294–305 (groups of characteristics and azygetic systems).}{https://archive.org/details/abeltheoralltheor00bakerich}{272}
\ApFinish{app-R-b10}
\ApBegin{app-R-b11}{1}{English references   130--142}{Riemann\enspace / \enspace 11 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{130}{Norbert A’Campo, Lizhen Ji and Athanase Papadopoulos, On the Early History of Moduli and Teichmüller Spaces, 2016, discussion of Riemann’s moduli of the class, pp. 11–12.}{https://arxiv.org/abs/1602.07208}{274}
\ApBib{131}{H. F. Baker, Abel’s Theorem and the Allied Theory, Including the Theory of the Theta Functions, 1897, ch. II, §§15–22 (normal integrals of the first kind and dependence on the choice of period loops).}{https://archive.org/details/abeltheoralltheor00bakerich}{276}
\ApBib{132}{H. F. Baker, Abel’s Theorem and the Allied Theory, Including the Theory of the Theta Functions, 1897, ch. X, §§181 and 188 (identical vanishing of the theta function).}{https://archive.org/details/abeltheoralltheor00bakerich}{278}
\ApBib{133}{Arthur Cayley, A Memoir on the Abelian and Theta Functions, in The Collected Mathematical Papers, vol. XII, Cambridge University Press, 1897, p. 121 (functional determinant).}{https://www.cambridge.org/core/books/abs/collected-mathematical-papers/825-a-memoir-on-the-abelian-and-theta-functions/09C87EF8AB29170BECD7BF10D9120ABD}{280}
\ApBib{134}{Jeremy J. Gray, Linear Differential Equations and Group Theory from Riemann to Poincaré, 2nd ed., Birkhäuser, 2000, ch. I (Riemann’s P-function), ch. II (logarithmic terms), and ch. III (Schwarz’s triangles and reflection).}{https://link.springer.com/book/10.1007/978-0-8176-4773-5}{281}
\ApBib{135}{NIST Digital Library of Mathematical Functions, online edition, §15.6 (integral representations of hypergeometric functions), accessed December 20, 2026.}{https://dlmf.nist.gov/15.6}{283}
\ApBib{136}{Arthur Erdélyi, Hypergeometric Functions of Two Variables, Acta Mathematica 83 (1950), 131–164, p. 136 (double circuits of Pochhammer–Jordan type).}{https://doi.org/10.1007/BF02392635}{284}
\ApBib{137}{NIST Digital Library of Mathematical Functions, online edition, §19.2 (Legendre’s integrals, complete and incomplete), accessed December 20, 2026.}{https://dlmf.nist.gov/19.2}{288}
\ApBib{138}{William E. Boyce and Richard C. DiPrima, Elementary Differential Equations and Boundary Value Problems, 10th ed., 2012, §2.6 (exact equations and integrating factors).}{https://zbmath.org/1275.34001}{289}
\ApBib{139}{NIST Digital Library of Mathematical Functions, online edition, §15.10(i) (fundamental solutions and differences of exponents), accessed December 20, 2026.}{https://dlmf.nist.gov/15.10}{290}
\ApBib{140}{Merriam-Webster Dictionary, entry note, noun, online edition, accessed December 20, 2026.}{https://www.merriam-webster.com/dictionary/note}{295}
\ApBib{141}{H. F. Baker, Abel’s Theorem and the Allied Theory, Including the Theory of the Theta Functions, 1897, ch. XIII, §§246–249 (bitangents of a plane quartic curve).}{https://archive.org/details/abeltheoralltheor00bakerich}{296}
\ApBib{142}{George Salmon, A Treatise on the Analytic Geometry of Three Dimensions, 1882, p. 308 (curve of intersection of two surfaces).}{https://books.google.com/books?id=BTkNAAAAYAAJ}{297}
\ApFinish{app-R-b11}
\ApBegin{app-R-b12}{1}{English references   143--155}{Riemann\enspace / \enspace 12 / 12}
\ApStart\fontsize{10.25}{12.6}\selectfont
\ApBib{143}{Oscar Zariski, Algebraic Surfaces, first ed. 1935, reprint 1995, chapter on simple and double integrals on an algebraic surface.}{https://link.springer.com/book/10.1007/978-3-642-61991-5}{298}
\ApBib{144}{NIST Digital Library of Mathematical Functions, online edition, §15.2 (branches and branch cuts of hypergeometric functions), accessed December 20, 2026.}{https://dlmf.nist.gov/15.2}{299}
\ApBib{145}{NIST Digital Library of Mathematical Functions, online edition, §6.2(i) (logarithmic integral), accessed December 20, 2026.}{https://dlmf.nist.gov/6.2}{303}
\ApBib{146}{I. S. Gradshteyn and I. M. Ryzhik, Table of Integrals, Series, and Products, 7th ed., 2007, §0.330 (asymptotic or semiconvergent series).}{https://mathtable.com/gr/index.html}{304}
\ApBib{147}{Merriam-Webster Dictionary, entry list, noun, online edition, accessed December 20, 2026.}{https://www.merriam-webster.com/dictionary/list}{305}
\ApBib{148}{Lars V. Ahlfors, Complex Analysis, 3rd ed., 1979, p. 70 (single-valued branches of analytic functions).}{https://zbmath.org/0395.30001}{306}
\ApBib{149}{Horace Lamb, Hydrodynamics, 6th ed., Cambridge University Press, 1932, treatment of steady liquid motion in two dimensions.}{https://ci.nii.ac.jp/ncid/BA60160268}{307}
\ApBib{150}{Encyclopedia of Mathematics, online edition, entry Minimal Surface, accessed December 20, 2026.}{https://encyclopediaofmath.org/wiki/Minimal_surface}{310}
\ApBib{151}{Encyclopedia of Mathematics, online edition, entry Automorphic Function, accessed December 20, 2026.}{https://encyclopediaofmath.org/wiki/Automorphic_function}{311}
\ApBib{152}{Richard Courant and David Hilbert, Methods of Mathematical Physics, vol. II: Partial Differential Equations, Interscience, 1962, discussion of boundary value problems and Green’s functions.}{https://books.google.com/books?id=1RAJAQAAIAAJ}{312}
\ApBib{153}{Bernhard Riemann, On the Hypotheses Which Lie at the Bases of Geometry, translated by William Kingdon Clifford, 1873, discussion of triply extended magnitudes and manifoldness.}{https://mathshistory.st-andrews.ac.uk/Extras/Riemann_geometry/}{313}
\ApBib{154}{H. F. Baker, Abelian Functions: Abel's Theorem and the Allied Theory of Theta Functions, Cambridge University Press, 1897 (1995 reprint), chapter I, algebraic functions and Riemann surfaces.}{https://assets.cambridge.org/97805214/98777/excerpt/9780521498777_excerpt.pdf}{316}
\ApBib{155}{H. F. Baker, Abelian Functions: Abel's Theorem and the Allied Theory of Theta Functions, Cambridge University Press, 1897 (1995 reprint), chapters I–VIII, the theory of Abelian integrals.}{https://assets.cambridge.org/97805214/98777/toc/9780521498777_toc.pdf}{318}
\ApFinish{app-R-b12}
\newcommand{\MisRow}[5]{\noindent\ApCol{.052}{\footnotesize\sffamily #1}\hfill\ApCol{.115}{\footnotesize\sffamily #2}\hfill\ApCol{.262}{#3}\hfill\ApCol{.262}{#4}\hfill\ApCol{.262}{\footnotesize #5}\par}
\newcommand{\MisItem}[5]{\MisRow{\raisebox{12pt}[0pt][0pt]{\hypertarget{sic-#1}{}}#1}{#2}{\ApGo{rie-orig-sic-#1}{#3}}{\ApGo{rie-en-sic-#1}{#4}}{#5}\vspace{5.5pt}}
\newcommand{\MisLabel}{\ApStart\fontsize{10.5}{12.7}\selectfont
{\sffamily\bfseries\footnotesize\color{AppInk}\MisRow{}{Page}{Print}{Meant}{Reason}}\vspace{4pt}\ApRule\medskip}
\ApBegin{rie-misprints}{0}{Misprints of the print}{Riemann\enspace / \enspace 1 / 9}
{\small A small circle\,\Ring\ in the texts leads to this list. The original keeps the reading of the print, and the English gives the reading that is meant. Select an expression to go back to the original (print) or to the English (meant). Every entry was looked up in the scan. The right reading comes from a calculation, from the sentence itself or from the same formula elsewhere in the book, and the last column says why. Old spellings are not listed, and differences of punctuation only are put right in the English without a mark. Works, Suppl. and Paris distinguish the three editions.\par}\medskip
\MisLabel
\MisItem{1}{Works\enspace 8}{\(a_1\)}{\(a_1'\)}{The sheets on the right carry a prime, as a few lines below.}
\MisItem{2}{Works\enspace 26}{\(O\)}{\(O'\)}{The circle goes around the branch point \(O'\), where \(z=z'\).}
\MisItem{3}{Works\enspace 35}{zunächt}{zunächst}{}
\MisItem{4}{Works\enspace 48}{\(\int\limits_r^R \frac{a}{\varrho}\, d\varrho > a\,(\log R - \log r)\)}{\(\int\limits_r^R \frac{a}{\varrho}\, d\varrho = a\,(\log R - \log r)\)}{\(a\) is constant, so the integral has exactly this value.}
\MisItem{5}{Works\enspace 52}{metallischcn}{metallischen}{}
\MisItem{6}{Works\enspace 60}{\(-\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\cdots\)}{\(+\sum\frac{(1\pdot 3\Wdots{3}\overline{2m-1})^2}{m!}\cdots\)}{With the minus sign \(\frac{\partial u}{\partial r}\) would not vanish for \(r=c\).}
\MisItem{7}{Works\enspace 60}{\(-\frac{e^{\frac{\pi}{2\beta}(r-2c)}}{\sqrt{r}}\sum\cdots\)}{\(+\frac{e^{\frac{\pi}{2\beta}(r-2c)}}{\sqrt{r}}\sum\cdots\)}{The same sign as in the formula for \(u\) above.}
\MisItem{8}{Works\enspace 61}{\(\int\left(r\,\frac{\partial u}{\partial z}\,dr-r\,\frac{\partial u}{\partial z}\,dz\right)\)}{\(\int\left(r\,\frac{\partial u}{\partial z}\,dr-r\,\frac{\partial u}{\partial r}\,dz\right)\)}{Only so is the form a complete differential.}
\MisItem{9}{Works\enspace 65}{\(\left(\frac{x}{2}\right)^{-2m}\)}{\(\left(\frac{x}{2}\right)^{2m}\)}{With \(x=2iq\) this has to give the series for \(F(q)\) on p.~64, which has \(q^{2m}\).}
\MisItem{10}{Works\enspace 66}{Uebereinstimmuug}{Uebereinstimmung}{}
\MisItem{11}{Works\enspace 68}{Coordination}{Coordinaten}{}
\MisItem{12}{Works\enspace 73}{\(\alpha^{\beta'}\)}{\(\alpha_{\beta'}\)}{The index stands below, as in the equation three lines further on.}
\MisItem{13}{Works\enspace 81}{\((1-xs)^{-a-\beta'-\gamma}\)}{\((1-xs)^{-\alpha-\beta'-\gamma}\)}{So repeated in the note on p.~86.}
\MisItem{14}{Works\enspace 87}{\(a_{\gamma}\)}{\(\alpha_{\gamma}\)}{One of the coefficients \(\alpha\) in (3) on p.~73.}
\MisItem{15}{Works\enspace 95}{\(n\)fach zusammenhängend}{\((n+1)\)fach zusammenhängend}{By p.~94, \(n\) cross-cuts make an \((n+1)\)-ply connected surface simply connected.}
\MisItem{16}{Works\enspace 104}{\(\int\Bigl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}\Bigr)+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\Bigr)\,dT\)}{\(\int\Bigl(\Bigl(\frac{\partial\alpha}{\partial x}-\frac{\partial\beta}{\partial y}\Bigr)^{2}+\Bigl(\frac{\partial\alpha}{\partial y}+\frac{\partial\beta}{\partial x}\Bigr)^{2}\Bigr)\,dT\)}{Three brackets open and four close.}
\MisItem{17}{Works\enspace 113}{könneu}{können}{}
\ApFinish{rie-misprints}
\ApBegin{rie-mis-2}{1}{Misprints   Works 115--Works 209}{Riemann\enspace / \enspace 2 / 9}
\MisLabel
\MisItem{18}{Works\enspace 115}{\(z = \gamma\) und \(s = \delta\)}{\(z = \delta\) und \(s = \gamma\)}{In \(\psi(\gamma,\delta)\) the first letter is the value of \(s\); so below, \(s=\gamma_\varrho\), \(z=\delta_\varrho\).}
\MisItem{19}{Works\enspace 117}{Fuuctionen}{Functionen}{}
\MisItem{20}{Works\enspace 117}{\(\alpha_1 w_1 + \alpha_2 w_2 + \alpha_p w_p + \text{const.}\)}{\(\alpha_1 w_1 + \alpha_2 w_2 + \cdots + \alpha_p w_p + \text{const.}\)}{The sum has \(p\) terms.}
\MisItem{21}{Works\enspace 119}{\(F(\overset{n_1}{s_1},\ \overset{m_1}{z_1})=0\)}{\(F_1(\overset{n_1}{s_1},\ \overset{m_1}{z_1})=0\)}{The equation between \(s_1\) and \(z_1\) is \(F_1=0\).}
\MisItem{22}{Works\enspace 123}{\(\frac{dw}{dz}\)}{\(\frac{dw}{d\zeta}\)}{\(\zeta\) is now the independent variable; the sum below contains \(\frac{dw^{(1)}}{d\zeta}\).}
\MisItem{23}{Works\enspace 128}{\(v^{2v_p}\)}{\(e^{2v_p}\)}{The series goes by the quantities \(e^{2v_\mu}\).}
\MisItem{24}{Works\enspace 134}{\(\eta_{p-1}\)}{\(\eta_{p+1}\)}{The \(p-1\) points are those of the sum from \(p\) to \(2p-2\) in the next line.}
\MisItem{25}{Works\enspace 154}{\(2\,\zeta(s)=\pi i\,\varPi(-s)\int\)}{\(2\,\zeta(s)=\frac{i}{\pi}\,\varPi(-s)\int\)}{From the formula on p.~146 and \(\sin\pi s\,\varPi(s-1)\varPi(-s)=\pi\).}
\MisItem{26}{Works\enspace 155}{\(\sum\limits_{1,\,\infty}^{x}\)}{\(\sum\limits_{1,\,\infty}^{n}\)}{Above the sign stands the letter that is summed over.}
\MisItem{27}{Works\enspace 175}{\(\int\limits_{x_{r'}}^{x}\)}{\(\int\limits_{x_{r'}}^{x_{s'}}\)}{The integral goes from \((c,r^{\prime})\) to \((c,s^{\prime})\), as in the equation below.}
\MisItem{28}{Works\enspace 176}{Ettinghausen}{Ettingshausen}{The physicist Andreas von Ettingshausen.}
\MisItem{29}{Works\enspace 180}{\(\left(-\left(\frac{\sigma\mu^{-2}}{2}\right)\right)^{n}\)}{\(\left(-\left(\frac{\sigma\mu}{2}\right)^{2}\right)^{n}\)}{Only so does the series satisfy the differential equation.}
\MisItem{30}{Works\enspace 180}{\(\varPi\left(n+\frac{1}{k}-1\right)\)}{\(\varPi\left(n+\frac{1}{k-1}-1\right)\)}{The coefficients follow from one another by the factor \(n+\frac{1}{k-1}-1\).}
\MisItem{31}{Works\enspace 186}{\(\frac{\partial\eta'}{dt}\)}{\(\frac{\partial\eta'}{\partial t}\)}{A partial derivative, as in the rows above and below.}
\MisItem{32}{Works\enspace 189}{Intergrale}{Integrale}{}
\MisItem{33}{Works\enspace 204}{\(\frac{c}{a}\) diesen Werth überschreitet}{\(\tau'^2\) diesen Werth überschreitet}{The coefficient is negative for \(\frac{c}{a}<0{,}303327\), that is, when \(\tau^{\prime2}\) exceeds the value named last (Probable.)}
\MisItem{34}{Works\enspace 209}{\(\delta y_{,}^2\)}{\(\delta g_{,}^2\)}{Named \(\delta g_{,}\) in the line before.}
\ApFinish{rie-mis-2}
\ApBegin{rie-mis-3}{1}{Misprints   Works 209--Works 303}{Riemann\enspace / \enspace 3 / 9}
\MisLabel
\MisItem{35}{Works\enspace 209}{\(E=0\)}{\(E>0\)}{In case (I) \(c<a<b\), so that the determinant has the sign opposite to that of \(E\).}
\MisItem{36}{Works\enspace 210}{\((b^2+4bc+c^2)]\)}{\((b^2+4bc+c^2)\)}{No bracket was opened.}
\MisItem{37}{Works\enspace 210}{\(1-\frac{\omega}{\omega}\)}{\(1-\frac{\omega_{,}}{\omega}\)}{The term would be 0; the row below has the same pair with \(\omega\) and \(\omega_{,}\) exchanged.}
\MisItem{38}{Works\enspace 223}{\(\vartheta'_\nu\left(\overset{p}{\underset{1}{\varrho}}(r_\varrho)\right)\)}{\(\vartheta'_\nu\left(\overset{p}{\underset{1}{\varrho}}(t_\varrho)\right)\)}{With \(r\) the denominator would vanish for \(m>1\); compare §~4, (4).}
\MisItem{39}{Works\enspace 246}{\(\frac{\sin 3\,a}{3\,\alpha}\)}{\(\frac{\sin 3\,\alpha}{3\,\alpha}\)}{The argument is \(3\alpha\), as in the denominator.}
\MisItem{40}{Works\enspace 247}{\(\left(\frac{\sin(n-1)\alpha}{(n-1)\alpha}\right)\)}{\(\left(\frac{\sin(n-1)\alpha}{(n-1)\alpha}\right)^2\)}{The two parts have to add up to the general term on p.~246.}
\MisItem{41}{Works\enspace 250}{\(\sin(\mu\pm n)\,(x-\alpha)\)}{\(\sin(\mu\pm n)\,(x-a)\)}{The cosine beside it has \(a\).}
\MisItem{42}{Works\enspace 252}{\(A_1+A_2+\cdots A_n\)}{\(A_1+A_2+\cdots+A_n\)}{A sum.}
\MisItem{43}{Works\enspace 253}{\(A^0\)}{\(A_0\)}{The constant \(A_0\) of the series.}
\MisItem{44}{Works\enspace 261}{\(\sqrt{2\,\psi''(a)}\)}{\(\sqrt{2\,\psi''(\alpha)}\)}{As in the line above.}
\MisItem{45}{Works\enspace 266}{charakterischen}{charakteristischen}{}
\MisItem{46}{Works\enspace 267}{\(\sin\mu\,(x-\alpha)\)}{\(\sin\mu\,(x-a)\)}{\(a\) as in every other term.}
\MisItem{47}{Works\enspace 269}{unendlieh}{unendlich}{}
\MisItem{48}{Works\enspace 269}{\(F(t)-c't\)}{\(F(t)-C't\)}{The constant \(C'\) of note (5).}
\MisItem{49}{Works\enspace 270}{\((-1)^n\,\mu^2\)}{\((-1)^{n+1}\,\mu^2\)}{\(\sin\mu(x-t)=(-1)^n\cos\mu(a-t)\) for \(x=a+\pi\), \(\mu=n+\frac12\), and the factor before it is \(-\mu^2\).}
\MisItem{50}{Works\enspace 270}{\(\lambda_2'(\pi)=\lambda_1'(-\pi)\)}{\(\lambda_2'(\pi)=-\lambda_1'(-\pi)\)}{From \(\lambda_2(t)=-\lambda(t-2\pi)\), as in the equation before it.}
\MisItem{51}{Works\enspace 271}{Genochi}{Genocchi}{The mathematician Angelo Genocchi.}
\MisItem{52}{Works\enspace 271}{Genochi}{Genocchi}{As above.}
\MisItem{53}{Works\enspace 276}{ein erräumlichen Figur}{einer räumlichen Figur}{}
\MisItem{54}{Works\enspace 291}{\(F\left(t-\frac{r}{\alpha}, \tau\right)\)}{\(F\left(\tau-\frac{r}{\alpha}, \tau\right)\)}{The integrand as a function of \(\tau\); so quoted lower on the page.}
\MisItem{55}{Works\enspace 296}{\(m_2\)}{\(m_3\)}{The next display needs the common divisor of \(\theta_1\) and \(m_3\).}
\MisItem{56}{Works\enspace 303}{Eiusetzung}{Einsetzung}{}
\ApFinish{rie-mis-3}
\ApBegin{rie-mis-4}{1}{Misprints   Works 306--Works 365}{Riemann\enspace / \enspace 4 / 9}
\MisLabel
\MisItem{57}{Works\enspace 306}{das}{dass}{}
\MisItem{58}{Works\enspace 310}{\(\frac{dx_1}{\partial\log\eta_1}\)}{\(\frac{\partial x_1}{\partial\log\eta_1}\)}{A partial derivative.}
\MisItem{59}{Works\enspace 319}{\(\frac{1}{k_1}\)}{\(\frac{1}{k_1'}\)}{The function that is differentiated stands in the denominator.}
\MisItem{60}{Works\enspace 322}{\((t'-c)^{-\beta}\)}{\((t'-b)^{-\beta}\)}{By (9) the second term is \(\frac{1}{\eta^{\prime}}\).}
\MisItem{61}{Works\enspace 323}{\(\frac{dv}{d\eta}=\varphi(t)\)}{\(\frac{dv}{dt}=\varphi(t)\)}{By (c), since \(k_1\frac{dk_2}{dt}-k_2\frac{dk_1}{dt}=\frac{dv}{d\eta}\,\frac{d\eta}{dt}\).}
\MisItem{62}{Works\enspace 327}{\(c^{\pm\frac{3\pi i}{4}}\)}{\(e^{\pm\frac{3\pi i}{4}}\)}{As in the first expression.}
\MisItem{63}{Works\enspace 328}{stimmt ... für \(\left(\frac{du}{d\log\eta}\right)^2\) Zur}{stimmt ... für \(\left(\frac{du}{d\log\eta}\right)^2\) überein. Zur}{The verb lacks its second part and the sentence its full stop (Probable.)}
\MisItem{64}{Works\enspace 332}{\((-q)^{1}\)}{\((-q)^{\frac{1}{2}}\)}{The two left sides multiplied give \(-q\).}
\MisItem{65}{Works\enspace 335}{Fragments XXV}{Fragments XXVI}{It was XXV in the first edition and is XXVI in this one.}
\MisItem{66}{Works\enspace 337}{\(\alpha_0\)}{\(a_0\)}{The coefficients of \(f\) are \(a_s\).}
\MisItem{67}{Works\enspace 337}{\(l_0+\frac{7}{16}\,\alpha_0\)}{\(l_0+\frac{1}{16}\,a_0\)}{By comparison of the terms with \(a_0c_1\) in (7).}
\MisItem{68}{Works\enspace 337}{\(\alpha_1\)}{\(a_1\)}{The coefficients of \(f\) are \(a_s\).}
\MisItem{69}{Works\enspace 337}{\(\alpha_1\)}{\(a_1\)}{The coefficients of \(f\) are \(a_s\).}
\MisItem{70}{Works\enspace 337}{\(\alpha_2\)}{\(a_2\)}{The coefficients of \(f\) are \(a_s\).}
\MisItem{71}{Works\enspace 349}{wenigsteus}{wenigstens}{}
\MisItem{72}{Works\enspace 353}{1. VI.}{t. VI.}{The letter for tome, not a figure (Probable.)}
\MisItem{73}{Works\enspace 360}{leichstesten}{leichtesten}{}
\MisItem{74}{Works\enspace 361}{\(\varPi(\nu-n)\)}{\(\varPi(-\nu-n)\)}{Only so is the derivative right.}
\MisItem{75}{Works\enspace 362}{Entwicklnng}{Entwicklung}{}
\MisItem{76}{Works\enspace 362}{von \(k\) bis \(x\)}{von \(x\) bis \(k\)}{\(p_\mu\) vanishes for \(k=x\); so the left side of the next equation (Probable.)}
\MisItem{77}{Works\enspace 364}{\(\frac{h^\nu}{\varPi(n)}\)}{\(\frac{h^\nu}{\varPi(\nu)}\)}{The term \(n=0\) between the two sums.}
\MisItem{78}{Works\enspace 365}{\(\varPi(\mu-\varrho)\)}{\(\varPi(\mu-\nu)\)}{The value of \(\int_0^1(1-y)^{-\nu-1}y^{\mu}\,dy\) contains \(\varPi(\mu-\nu)\).}
\ApFinish{rie-mis-4}
\ApBegin{rie-mis-5}{1}{Misprints   Works 366--Works 414}{Riemann\enspace / \enspace 5 / 9}
\MisLabel
\MisItem{79}{Works\enspace 366}{\(\int_0^1\frac{y^{\mu-\nu}-y}{1-y}\,dt\)}{\(\int_0^1\frac{y^{\mu-\nu}-1}{1-y}\,dy\)}{From the line above by \(t=x(1-y)\).}
\MisItem{80}{Works\enspace 366}{wennn}{wenn}{}
\MisItem{81}{Works\enspace 368}{\(\frac{\partial^2 u}{d z^2}\)}{\(\frac{\partial^2 u}{\partial z^2}\)}{A partial derivative.}
\MisItem{82}{Works\enspace 373}{\(u_{-\alpha}\)}{\(u_{-a}\)}{The coatings are the planes \(x=a\) and \(x=-a\).}
\MisItem{83}{Works\enspace 376}{\(\pm\frac{d\mu}{d\tau}\)}{\(\pm\frac{d\mu}{d\tau}\,d\tau\)}{A quantity for the time element \(d\tau\) contains this factor; the next sentence calls it \(\pm d\mu\) (Probable.)}
\MisItem{84}{Works\enspace 378}{\(=\left(\frac{\partial u}{\partial x}+\frac{\partial\varrho}{\partial x}\right)\)}{\(=-\left(\frac{\partial u}{\partial x}+\frac{\partial\varrho}{\partial x}\right)\)}{With the values given above the bracket is \(e^a+e^{-a}\).}
\MisItem{85}{Works\enspace 383}{\((x-g)^{-\varrho}\)}{\((x-g)^{-\bar\varrho}\)}{The exponents were named \(\bar\mu,\bar\nu,\dots,\bar\varrho\).}
\MisItem{86}{Works\enspace 387}{\(+\cdots\omega^n X_0y^{(n)}\)}{\(+\cdots+\omega^n X_0y^{(n)}\)}{A summand.}
\MisItem{87}{Works\enspace 389}{\(y_2,\ y_2\cdots y_2^{(n)}\)}{\(y_2,\ y_2'\cdots y_2^{(n)}\)}{The column of the first derivatives.}
\MisItem{88}{Works\enspace 393}{differerentialis}{differentialis}{}
\MisItem{89}{Works\enspace 394}{\(b\,d\alpha^2+2c'\,d\alpha\,d\beta+a\,d\beta^2\)}{\(b\,d\alpha^2-2c'\,d\alpha\,d\beta+a\,d\beta^2\)}{Only so do the terms in \(\frac{\partial^2u}{\partial\alpha^{\prime2}}\) and \(\frac{\partial^2u}{\partial\beta^{\prime2}}\) vanish.}
\MisItem{90}{Works\enspace 401}{\(\Sigma\alpha_{\iota,\iota'}\,dx\,dx_{\iota'}\)}{\(\Sigma\alpha_{\iota,\iota'}\,dx_\iota\,dx_{\iota'}\)}{The first index is missing.}
\MisItem{91}{Works\enspace 402}{\(\frac{\partial b_{\iota,\iota}}{\partial s_{\iota''}}\)}{\(\frac{\partial b_{\iota,\iota'}}{\partial s_{\iota''}}\)}{Formula (3), differentiated.}
\MisItem{92}{Works\enspace 402}{\(\delta'\sum b_{\iota,\iota'}\,ds_\iota\,ds_{\iota'}\)}{\(\delta'\sum b_{\iota,\iota'}\,ds_\iota\,\delta s_{\iota'}\)}{An expression linear in \(d\) and in \(\delta\); so in (III) on p.~410.}
\MisItem{93}{Works\enspace 403}{\(\delta s^\iota\)}{\(\delta s_\iota\)}{The index stands below.}
\MisItem{94}{Works\enspace 409}{in der der durch}{in der durch}{}
\MisItem{95}{Works\enspace 411}{\(2\sum_\iota a_{\iota,\iota'}\,ddx_\iota\)}{\(2\sum_\iota a_{\iota,\nu}\,ddx_\iota\)}{The free index on the right is \(\nu\).}
\MisItem{96}{Works\enspace 411}{\(2\sum_\iota a_{\iota,\iota'}\,d\delta x_\iota\)}{\(2\sum_\iota a_{\iota,\nu}\,d\delta x_\iota\)}{The free index on the right is \(\nu\).}
\MisItem{97}{Works\enspace 411}{\(2\sum_\iota a_{\iota,\iota'}\,\delta\delta x_\iota\)}{\(2\sum_\iota a_{\iota,\nu}\,\delta\delta x_\iota\)}{The free index on the right is \(\nu\).}
\MisItem{98}{Works\enspace 412}{\(\delta x_\iota{}'\)}{\(\delta x_{\iota'}\)}{The prime belongs to the index.}
\MisItem{99}{Works\enspace 412}{\(c'_i\)}{\(c'_\iota\)}{As in (11).}
\MisItem{100}{Works\enspace 414}{\(ds=E\,dp^2+2F\,dp\,dq+G\,dq^2\)}{\(ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2\)}{The square of the line element.}
\MisItem{101}{Works\enspace 414}{deren Anfangsrichtung}{deren Anfangsrichtungen}{The verb is in the plural (Probable.)}
\ApFinish{rie-mis-5}
\ApBegin{rie-mis-6}{1}{Misprints   Works 425--Works 525}{Riemann\enspace / \enspace 6 / 9}
\MisLabel
\MisItem{102}{Works\enspace 425}{divieni}{diviene}{}
\MisItem{103}{Works\enspace 433}{\(1+\varrho\varepsilon^{\psi i}\)}{\(1+\varrho e^{\psi i}\)}{The addition of \(a\) leaves the denominator as it is.}
\MisItem{104}{Works\enspace 436}{\(-\left(\frac{\varrho+\frac{1}{\varrho}}{2}\right)^2\)}{\(-\left(\frac{\varrho-\frac{1}{\varrho}}{2}\right)^2\)}{The quantity is \(-tt\) with \(t=\frac12\bigl(\varrho-\frac{1}{\varrho}\bigr)\).}
\MisItem{105}{Works\enspace 437}{elliptische Coordinate}{elliptische Coordinaten}{}
\MisItem{106}{Works\enspace 438}{\(\frac{\partial\mu}{\partial\nu}\)}{\(\frac{\partial u}{\partial\nu}\)}{\(\mu\) and \(\nu\) are independent of one another.}
\MisItem{107}{Works\enspace 441}{\(F\)}{\(T\)}{The surface is called \(T\).}
\MisItem{108}{Works\enspace 443}{\(\frac{d^2y'_1}{d\zeta'_1{}^2}\)}{\(\frac{d^2y'_1}{d\zeta'^2}\)}{There is only one variable \(\zeta^{\prime}\).}
\MisItem{109}{Works\enspace 446}{unendlichen fernen}{unendlich fernen}{}
\MisItem{110}{Works\enspace 458}{\(-\frac{2}{9}\operatorname{tg}\frac{3x^{2}}{2}\)}{\(-\frac{2}{9}\log\operatorname{tg}\frac{3x^{2}}{2}\)}{By (49); every term of the closing sum has log~tg.}
\MisItem{111}{Works\enspace 463}{\(=\sum_{0,n-1}[\log(1+\alpha^{m(2r+1)})-\log(1+\alpha^{-m(2r+1)})]\)}{\(=2\sum_{0,n-1}[\log(1+\alpha^{m(2r+1)})-\log(1+\alpha^{-m(2r+1)})]\)}{For \(n=m=1\) the series gives \(\pi i\), the line as printed half of it; the next line is right.}
\MisItem{112}{Works\enspace 463}{\(E\left(\frac{m(2s+1}{4n}\right)\)}{\(E\left(\frac{m(2s+1)}{4n}\right)\)}{A bracket is not closed.}
\MisItem{113}{Works\enspace 465}{\(\sum_{1,2n}^{t}\)}{\(\sum_{1,4n}^{t}\)}{The sum goes over all \(4n\) roots of unity, as the factor \(\frac{1}{4n}\) shows; so in case 2).}
\MisItem{114}{Works\enspace 477}{\(\frac{(m,n)}{u}\)}{\(\frac{(m,n)}{n}\)}{By (32).}
\MisItem{115}{Works\enspace 482}{in Aufsatz}{ein Aufsatz}{}
\MisItem{116}{Works\enspace 485}{\(\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota} a_{\iota,\iota'}x_\iota x_{\iota'}\)}{\(\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota'} a_{\iota,\iota'}x_\iota x_{\iota'}\)}{The summand contains \(\iota\) and \(\iota^{\prime}\).}
\MisItem{117}{Works\enspace 485}{\(\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota} a_{\iota,\iota'}x_\iota x_{\iota'}\)}{\(\sum_{1}^{p}{}^{\iota}\sum_{1}^{p}{}^{\iota'} a_{\iota,\iota'}x_\iota x_{\iota'}\)}{The summand contains \(\iota\) and \(\iota^{\prime}\).}
\MisItem{118}{Works\enspace 495}{\(\varphi=f+2\lambda y\xi\)}{\(\varphi=-f+2\lambda y\xi\)}{The next formula needs \(-f=x\xi+y\eta-z\zeta\) (Probable.)}
\MisItem{119}{Works\enspace 504}{\(\frac{y}{\beta(1-\gamma\alpha)}\)}{\(\frac{\eta}{\beta(1-\gamma\alpha)}\)}{Only \(\xi,\eta,\zeta\) occur, as in the radical for \((k_1)\).}
\MisItem{120}{Works\enspace 508}{Hypothe}{Hypothese}{}
\MisItem{121}{Works\enspace 524}{Betrebungen}{Bestrebungen}{}
\MisItem{122}{Works\enspace 525}{region}{région}{}
\ApFinish{rie-mis-6}
\ApBegin{rie-mis-7}{1}{Misprints   Works 526--Suppl. 73}{Riemann\enspace / \enspace 7 / 9}
\MisLabel
\MisItem{123}{Works\enspace 526}{\(\left(\frac{d^2 z_\iota}{dt^2}\right)\)}{\(\left(\frac{d^2 z_\iota}{dt^2}\right)^2\)}{The squares of the display above, multiplied out.}
\MisItem{124}{Works\enspace 527}{\(\tfrac{1}{4}\sum((d\,\frac{dx_\iota}{dt})^2+\)}{\(\tfrac{1}{4}\sum m_\iota((d\,\frac{dx_\iota}{dt})^2+\)}{The function multiplied here has the masses as factors, and so has the sum further down (Probable.)}
\MisItem{125}{Works\enspace 535}{Differentalquotient}{Differentialquotient}{}
\MisItem{126}{Works\enspace 538}{\(\Bigl[\sum\ldots-cc\Bigl[\ldots\Bigr]dx_1\)}{\(\Bigl[\sum\ldots-cc\Bigl[\ldots\Bigr]\Bigr]dx_1\)}{Two brackets open and one closes.}
\MisItem{127}{Suppl.\enspace 2}{\(\varphi(2v,\cdots,2v_\nu,\cdots,2v_p)\)}{\(\varphi(2v_1,\cdots,2v_\nu,\cdots,2v_p)\)}{As on the left.}
\MisItem{128}{Suppl.\enspace 7}{\(m_\mu-\frac{\varepsilon_\mu}{1}\)}{\(m_\mu-\frac{\varepsilon_\mu}{2}\)}{As in the other factor and in the text below.}
\MisItem{129}{Suppl.\enspace 8}{\(2(\alpha_{p-1}+\beta_{p-1})\)}{\(2(\alpha_{p-1}-\beta_{p-1})\)}{The difference of the two equations above; only so does \(2^p\) follow.}
\MisItem{130}{Suppl.\enspace 11}{vor}{von}{}
\MisItem{131}{Suppl.\enspace 16}{in den den}{in den}{}
\MisItem{132}{Suppl.\enspace 18}{Substition}{Substitution}{}
\MisItem{133}{Suppl.\enspace 26}{\(X_1X_2^{(2)}\cdots X_{2p-2}^{(2p-3)}\)}{\(X_1X_2^{(1)}\cdots X_{2p-2}^{(2p-3)}\)}{As in the numerator and in (5).}
\MisItem{134}{Suppl.\enspace 28}{\(-\frac14\left(\sum\right)^2a_{\mu,\mu'}\)}{\(-\frac14\left(\sum\right)^2a_{\mu,\mu'}\varepsilon_\mu^{(c)}\varepsilon_{\mu'}^{(c)}\)}{The exponent has to vanish together with \((c)\); compare p.~47.}
\MisItem{135}{Suppl.\enspace 40}{\(\frac12\varepsilon_1^{\prime a_\nu}+\frac12\sum\varepsilon_\mu^{a_\nu}a_{\mu,1}\)}{\(\frac12\varepsilon_1^{\prime a_\nu}\pi i+\frac12\sum\varepsilon_\mu^{a_\nu}a_{\mu,1}\)}{A half period; complete on p.~46.}
\MisItem{136}{Suppl.\enspace 46}{\((a_1)+(a_2)\cdots+(a_{2p+1})\)}{\((a_1)+(a_2)+\cdots+(a_{2p+1})\)}{A sum.}
\MisItem{137}{Suppl.\enspace 49}{\(\prod^{p-1-2m}(z-a)\)}{\(\sqrt{\prod^{p-1-2m}(z-a)}\)}{The root of the product is meant; see (1) on p.~35 (Probable.)}
\MisItem{138}{Suppl.\enspace 50}{\(\varepsilon_{\mu,\mu'}^{a_\nu}\)}{\(\varepsilon_{\mu'}^{a_\nu}\)}{A characteristic has one number for each cross-cut; so on p.~46.}
\MisItem{139}{Suppl.\enspace 58}{\((k'),(l),(m')\)}{\((k'),(l'),(m')\)}{\((l^{\prime})=(n)+(k)+(m)\) by p.~55.}
\MisItem{140}{Suppl.\enspace 72}{\(s^\alpha(1-s)^b(1-xs)^c\)}{\(s^a(1-s)^b(1-xs)^c\)}{The integrand is that of \(P(a,b,c,x)\).}
\MisItem{141}{Suppl.\enspace 73}{\(\frac{\partial P(d,c,b,x)}{\partial a}\)}{\(\frac{\partial P(a,b,c,x)}{\partial a}\)}{The derivative that the next display computes.}
\ApFinish{rie-mis-7}
\ApBegin{rie-mis-8}{1}{Misprints   Suppl. 74--Suppl. 106}{Riemann\enspace / \enspace 8 / 9}
\MisLabel
\MisItem{142}{Suppl.\enspace 74}{\(\frac{(-1)^m}{\varPi(-1-b)\,\varPi(-1-c)}\)}{\(\frac{(-1)^{m-1}}{\varPi(-1-b)\,\varPi(-1-c)}\)}{The part with the finite sum is subtracted, and the derivative of \(\frac{\sin\pi(c+d)}{\pi}\) is \((-1)^m\).}
\MisItem{143}{Suppl.\enspace 74}{\((-1)^n\,\frac{\varPi(n+a)\cdots}{\varPi(m+n)}\,x^n\)}{\((-1)^{n-1}\,\frac{\varPi(n+a)\cdots}{\varPi(m+n)}\,x^n\)}{Follows from the sign of the finite sum above.}
\MisItem{144}{Suppl.\enspace 75}{\(P_8\)}{\(P_4\)}{After \(P_1,P_2,P_3\) comes the fourth integral.}
\MisItem{145}{Suppl.\enspace 75}{\(F(\delta+1,-\beta,\gamma+\delta+2,x)\)}{\(F(\delta+1,-\alpha,\gamma+\delta+2,x)\)}{The second parameter becomes \(\beta+\gamma+\delta+2=-\alpha\).}
\MisItem{146}{Suppl.\enspace 78}{\(x^{\alpha-\alpha_{\prime}}\)}{\(x^{\alpha-\alpha'}\)}{The quotient of two series that begin with \(x^{\alpha}\) and \(x^{\alpha^{\prime}}\).}
\MisItem{147}{Suppl.\enspace 79}{\(\frac{dz}{dx}=\frac{Y_1Y_2'-Y_2Y_1'}{Y_2{}^2}\)}{\(\frac{dz}{dx}=-\frac{Y_1Y_2'-Y_2Y_1'}{Y_2{}^2}\)}{On p.~78 \(z\) is the quotient \(\frac{Y_1}{Y_2}\).}
\MisItem{148}{Suppl.\enspace 80}{\(d\varTheta^2+\sin\varTheta^2d\varphi\)}{\(d\varTheta^2+\sin\varTheta^2d\varphi^2\)}{So in the ratio below.}
\MisItem{149}{Suppl.\enspace 81}{\(1/c'\)}{\(-1/c'\)}{Opposite points of the sphere have the values \(c\) and \(-1/c^{\prime}\); so on p.~309 of the Works.}
\MisItem{150}{Suppl.\enspace 86}{herührende}{herrührende}{}
\MisItem{151}{Suppl.\enspace 87}{\((1-xs)^{\alpha-\beta-\gamma}\)}{\((1-xs)^{-\alpha-\beta'-\gamma}\)}{So in the formula on p.~70 and on p.~81 of the Works.}
\MisItem{152}{Suppl.\enspace 89}{\(\frac{d}{ds}(v(\alpha-1)f'(s)+g(s))\)}{\(\frac{d}{ds}(v((\alpha-1)f'(s)+g(s)))\)}{As in the expression three lines below.}
\MisItem{153}{Suppl.\enspace 91}{\(-\frac{1}{\pi}\log k^2\)}{\(-\frac{1}{\pi}K\log k^2\)}{\(K^{\prime}\) grows like \(-\frac12\log k^2\), and \(K=\frac{\pi}{2}\) for \(k^2=0\) (Probable.)}
\MisItem{154}{Suppl.\enspace 97}{\((ab)[(cd)-(ca)-(cb)]\)}{\((ab)[(cd)-(ca)-(cb)]^2\)}{All terms are of the third degree.}
\MisItem{155}{Suppl.\enspace 102}{\(-2(13)\) in the row (43), column \(\alpha\)}{\(+2(13)\)}{Worked out from the first table; the row (12) has the same change.}
\MisItem{156}{Suppl.\enspace 102}{\(-2(23)\) in the row (24), column \(\alpha\)}{\(+2(23)\)}{Worked out from the first table.}
\MisItem{157}{Suppl.\enspace 102}{\(-2(23)\) in the row (24), column \(\beta\)}{\(+2(23)\)}{Worked out from the first table.}
\MisItem{158}{Suppl.\enspace 105}{Göttingen, Januar 1865}{Pisa, Januar 1865}{So on p.~108 for the same sheet; Riemann was in Italy at the time.}
\MisItem{159}{Suppl.\enspace 106}{\(b_\nu^{(\alpha+\beta)}\)}{\(b_{\nu'}^{(\alpha+\beta)}\)}{The modulus \(c_{\nu,\nu^{\prime}}^{(\beta)}\) has two indices.}
\ApFinish{rie-mis-8}
\ApBegin{rie-mis-9}{1}{Misprints   Suppl. 106--Paris 125}{Riemann\enspace / \enspace 9 / 9}
\MisLabel
\MisItem{160}{Suppl.\enspace 106}{\(w_\nu^{(\alpha+\beta)}\)}{\(w_{\nu'}^{(\alpha+\beta)}\)}{The modulus \(c_{\nu^{\prime},\nu}^{(-\beta)}\) has two indices.}
\MisItem{161}{Suppl.\enspace 106}{\(b'_\mu\)}{\(b_\mu\)}{The cuts of \(P\) are \(a_\nu\), \(b_\nu\) (Probable.)}
\MisItem{162}{Suppl.\enspace 106}{umgeändert}{ungeändert}{The permutation carries the closed system into itself.}
\MisItem{163}{Suppl.\enspace 106}{\(a_1^{(3)}\)}{\(a_2^{(3)}\)}{The label under it is \(b_2^{(3)}\).}
\MisItem{164}{Suppl.\enspace 106}{1}{\(\pi i\)}{The sum of the \(w_\nu^{(\alpha)}\) is \(u_\nu\), which has the modulus \(\pi i\).}
\MisItem{165}{Suppl.\enspace 107}{\(b_{\nu,\nu'}^{(\alpha)}\)}{\(b_{\nu,\nu'}^{(\varkappa)}\)}{\(\alpha\) is summed over.}
\MisItem{166}{Suppl.\enspace 107}{\(\nu>1,\cdots,p-1\)}{\(\nu=1,\cdots,p-1\)}{\(\nu\) begins with 1.}
\MisItem{167}{Paris\enspace XXVII}{pourrrait}{pourrait}{}
\MisItem{168}{Paris\enspace XXXI}{n'est pas indifférent}{est indifférent}{Klein's German text says that the content remains a matter of indifference (“gleichgültig bleibt”).}
\MisItem{169}{Paris\enspace 125}{\(z = \gamma\), \(s = \delta\)}{\(z = \delta\), \(s = \gamma\)}{The same exchange as on p.~115 of the Works; below, \(s=\gamma_\rho\), \(z=\delta_\rho\).}
\ApFinish{rie-mis-9}
\ApBegin{rie-clifford}{0}{An earlier translation beside ours}{Riemann\enspace / \enspace 1 / 2}
\ApStart\fontsize{10.5}{12.9}\selectfont
{\small William Kingdon Clifford translated Riemann's lecture on the hypotheses of geometry (paper XIII) for \emph{Nature} 8 (1873), nos.~183 and 184, pp.~14--17, 36, 37; the translation stands again in his \emph{Mathematical Papers} (1882), pp.~55--71, and is quoted from there. Our translator was not given it. The page numbers lead to our English.\par}\vspace{8pt}
\noindent\ApCol{.483}{\sffamily\bfseries\footnotesize\color{AppInk}Clifford, 1873}\hfill\ApCol{.483}{\sffamily\bfseries\footnotesize\color{AppInk}This edition}\par\vspace{3pt}\ApRule\vspace{6.5pt}
\noindent\ApCol{.483}{It is known that geometry assumes, as things given, both the notion of space and the first principles of constructions in space. She gives definitions of them which are merely nominal, while the true determinations appear in the form of axioms. The relation of these assumptions remains consequently in darkness; we neither perceive whether and how far their connection is necessary, nor, \emph{a priori}, whether it is possible.\enspace{\footnotesize\sffamily (p.~55)}}\hfill\ApCol{.483}{As we know, geometry takes both the concept of space and the first fundamental concepts for constructions in space as given. It gives only nominal definitions of them, while what really determines them appears in the form of axioms. How these assumptions are related is left in the dark; we do not see whether, and how far, their connection is necessary, nor, a priori, whether it is possible.\enspace{\footnotesize\sffamily (\ApGo{rie-en-R-0288}{Works 272})}}\par\vspace{6.5pt}\ApRule\vspace{6.5pt}
\noindent\ApCol{.483}{These matters of fact are---like all matters of fact---not necessary, but only of empirical certainty; they are hypotheses. We may therefore investigate their probability, which within the limits of observation is of course very great, and inquire about the justice of their extension beyond the limits of observation, on the side both of the infinitely great and of the infinitely small.\enspace{\footnotesize\sffamily (p.~56)}}\hfill\ApCol{.483}{Like all facts, these facts are not necessary, but only empirically certain; they are hypotheses; so we can investigate their probability, which within the limits of observation is admittedly very high, and judge from it whether they may be extended beyond the limits of observation, toward the immeasurably large as well as toward the immeasurably small.\enspace{\footnotesize\sffamily (\ApGo{rie-en-R-0289}{Works 273})}}\par\vspace{6.5pt}\ApRule\vspace{6.5pt}
\noindent\ApCol{.483}{On the other hand, so few and far between are the occasions for forming notions whose specialisations make up a \emph{continuous} manifoldness, that the only simple notions whose specialisations form a multiply extended manifoldness are the positions of perceived objects and colours. More frequent occasions for the creation and development of these notions occur first in the higher mathematic.\enspace{\footnotesize\sffamily (p.~57)}}\hfill\ApCol{.483}{By contrast, occasions for forming concepts whose modes of determination form a continuous manifold are so rare in ordinary life that colors and the positions of objects of sense are probably the only simple concepts whose modes of determination form a multiply extended manifold. It is only in higher mathematics that there is more frequent occasion to create and develop these concepts.\enspace{\footnotesize\sffamily (\ApGo{rie-en-R-0290}{Works 274})}}\par\vspace{6.5pt}\ApRule\vspace{6.5pt}
\ApFinish{rie-clifford}
\ApBegin{rie-clifford-2}{1}{An earlier translation beside ours, continued}{Riemann\enspace / \enspace 2 / 2}
\ApStart\fontsize{10.5}{12.9}\selectfont
\noindent\ApCol{.483}{\sffamily\bfseries\footnotesize\color{AppInk}Clifford, 1873}\hfill\ApCol{.483}{\sffamily\bfseries\footnotesize\color{AppInk}This edition}\par\vspace{3pt}\ApRule\vspace{6.5pt}
\noindent\ApCol{.483}{In the extension of space-construction to the infinitely great, we must distinguish between \emph{unboundedness} and \emph{infinite extent}, the former belongs to the extent relations, the latter to the measure-relations. That space is an unbounded three-fold manifoldness, is an assumption which is developed by every conception of the outer world; according to which every instant the region of real perception is completed and the possible positions of a sought object are constructed, and which by these applications is for ever confirming itself. The unboundedness of space possesses in this way a greater empirical certainty than any external experience.\enspace{\footnotesize\sffamily (p.~67)}}\hfill\ApCol{.483}{In extending spatial constructions into the immeasurably large, we must distinguish unboundedness from infinity: the former belongs to relations of extension, the latter to metric relations. That space is an unbounded triply extended manifold is an assumption used in every conception of the external world. It is by this assumption that at every moment we fill out the domain of actual perceptions and construct the possible positions of an object we are looking for, and in these uses it is continually confirmed. The unboundedness of space therefore has greater empirical certainty than any external experience.\enspace{\footnotesize\sffamily (\ApGo{rie-en-R-0300}{Works 284})}}\par\vspace{6.5pt}\ApRule\vspace{6.5pt}
\noindent\ApCol{.483}{Either therefore the reality which underlies space must form a discrete manifoldness, or we must seek the ground of its metric relations outside it, in binding forces which act upon it.\enspace{\footnotesize\sffamily (p.~69)}}\hfill\ApCol{.483}{Thus either the reality underlying space must form a discrete manifold, or the ground of the metric relations must be sought outside it, in binding forces acting on it.\enspace{\footnotesize\sffamily (\ApGo{rie-en-R-0302}{Works 286})}}\par\vspace{6.5pt}\ApRule\vspace{6.5pt}
\noindent\ApCol{.483}{This leads us into the domain of another science, of physic, into which the object of this work does not allow us to go to-day.\enspace{\footnotesize\sffamily (p.~69)}}\hfill\ApCol{.483}{This leads us across into the domain of another science, the domain of physics, which the nature of today's occasion hardly allows us to enter.\enspace{\footnotesize\sffamily (\ApGo{rie-en-R-0302}{Works 286})}}\par\vspace{6.5pt}\ApRule\vspace{6.5pt}
\vspace{8pt}{\sffamily\bfseries\color{AppInk}What the translator was asked}\par\vspace{4pt}
\noindent The English is by an AI model, GPT-6.2 Sol. It had the whole text around every paragraph, a glossary and instructions of about three pages. Their main points: every sentence is translated in full, and nothing is added. The voice stays the author's: the translator is to imagine the author speaking today, so that a reader of today understands every sentence at once. The original imagery stays. The English is exactly as formal as the author meant to sound. Technical terms follow the glossary. The displayed formulas are put back by a program, which also compares the others with the original. The full instructions are in the file \mbox{how\_it\_was\_made.yaml}, which goes with this edition.\par
\ApFinish{rie-clifford-2}
\endgroup

\clearpage\normalfont\normalsize
\Book{rie-sources}{0}{Sources and readings}\Banner{EDITORIAL APPENDIX}{Sources and readings}\begingroup\small
\SectionLine{The Leipzig editions}
\noindent Bernhard Riemann, \emph{Gesammelte mathematische Werke und wissenschaftlicher Nachlass}, second edition, revised by Heinrich Weber with the collaboration of Richard Dedekind (Leipzig, B.~G. Teubner, 1892). Dedekind wrote the explanations of paper XXVIII and the biographical sketch. The frontispiece reproduces the portrait and signature in the University of Toronto copy.\par
\medskip
\noindent\emph{Nachträge}, edited by Max Noether and Wilhelm Wirtinger (Leipzig, B.~G. Teubner, 1902). The preface identifies the editors' respective contributions to the arrangement of the manuscripts and lecture notes. The papers retain their own signatures.\par
\medskip
\noindent\href{https://archive.org/details/gesammeltemathem00riemuoft}{\textcolor{Sea}{University of Toronto copy, including the supplements}}\par
\noindent For comparison, see the copies at \href{https://archive.org/details/bernhardriemann00riemgoog}{\textcolor{Sea}{Michigan (1892)}} and \href{https://archive.org/details/bernhardriemann01riemgoog}{\textcolor{Sea}{Stanford (1892 and 1902)}}.
\SectionLine{The Paris edition}
\noindent \emph{Œuvres mathématiques de Riemann}, translated by Léonce Laugel (Paris, Gauthier-Villars et fils, 1898). The opening texts and the extract from paper VI follow the University of Michigan copy. Laugel's own note on p.~128 bears his initials. Charles Hermite wrote the preface. Félix Klein delivered the address in Vienna on September 27, 1894. The English rendering of the address follows its French text.
\SectionLine{Printed readings}
\noindent The translation keeps the notation of each printing, with the editors' brackets, the numbers of the displays and the signed notes. The glossary gives the local sense of a term. In 169 places the print has a misprint. A small circle\,\Ring\ marks them in both texts: the original keeps the reading of the print, the English gives the reading that is meant, and the \Go{rie-misprints}{list of misprints} gives the reason. All of those in the German volume and the supplements were looked up in the Toronto copy and in one or two others, from Michigan and Stanford, since a sign can be missing in a single copy. The monogram in the printer's device on the Paris title page is indistinct in the copy used; it is set in \textcolor{Reading}{russet}.\par
\SectionLine{Transcription and translation}
\noindent The AI transcription was made with Claude Opus 5.5 at extra-high effort. The English of the running text is by GPT-6.2 Sol at reasoning effort max, translated in whole paragraphs from the original, and for the passages in which somebody speaks with a page on how Riemann and each of the other authors talk. Most headings and the words inside the formulas are by the same model at reasoning effort ultra. What stands beside the running text, that is, the notes to headings, Riemann’s outlines of three papers, the texts beside figures, a table and the four pages from the French edition, was translated by Claude Opus 5.6 at effort max. GPT-6.3 Astra at maximum reasoning effort compared selected passages with the scans and prepared the bilingual reader.
\par\smallskip
\noindent Claude Opus 5.6 at effort high and medium read every paragraph of the English beside the original. To see how much such a reading catches, 73 mistakes had been put in on purpose; it found 70. The same model at effort high looked for the misprints, and at effort max it decided on every correction and checked the misprints on the page. Twelve pages chosen at random and the four with the most primes were compared with the scan sign by sign, and no sign, digit, prime or word was wrong. The transcription as a whole has not been compared with the print a second time.
\SectionLine{Translation and source files}
\noindent The source files record the edition, scan position, item and printed page at each margin number. Use the printed page in the third column of the glossary to compare passages. A short guide to translating the \LaTeX{} into other languages is in the \href{https://github.com/KokunoYumeto/riemann-collected-works}{\textcolor{Sea}{repository on GitHub}}, with the sources.\par
\SectionLine{Rights}
\noindent This edition draws on the printings of 1892, 1898 and 1902 and quotes W. K. Clifford’s translation of 1873. All of them are in the public domain in the European Union and in the United States. The historical texts retain their original attribution. Any rights we hold in the new AI transcription, English translation and editorial material are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\textcolor{Sea}{CC0 1.0}}.\par
\endgroup\IndexBottom
\end{document}